\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,mathrsfs,enumitem,indentfirst}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Generic representations with Iwahori vectors}}
\makeatletter
\newcommand{\ps@goldbach}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}Generic representations with Iwahori vectors\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\let\goldbachparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\goldbachparttoc{#1}{#2}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}
\title{Generic representations with Iwahori vectors}
\author{Baiying Liu}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Problem}
\newtheorem{hyp}[theorem]{Hypothesis}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\fp}{\mathfrak p}
\newcommand{\HH}{\mathcal H}
\newcommand{\W}{\widetilde W}
\newcommand{\eps}{\varepsilon}
\newcommand{\sg}{e_{-}}
\newcommand{\one}{\mathbf 1}

\newcommand{\vpi}{\varpi}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\spanC}{\operatorname{span}_{\C}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Ht}{\operatorname{ht}}
\makeatletter
\def\BR@citex[#1]#2{\leavevmode\Hy@backout{#2}\BRorg@citex[{#1}]{#2}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
The result of this paper is reconstructed from the Lean files posted on GitHub
by the anonymous author \textit{constantterm}. 
Let $E$ be a number field, $v$ a finite place of $E$, and $G$ a
split reductive group in either of the two integral realizations
specified below. Let $\pi$ be an irreducible unitary generic
representation of $G(E_v)$ with a nonzero Iwahori fixed vector.
We propose a proof of the implication
\[
  \pi\prec L^2\bigl(G(\mathbb A_E)/G(E)\bigr)
  \quad\Longrightarrow\quad
  \pi\prec L^2\bigl(G(E_v)\bigr).
\]
Both spaces carry the action by left translation. We retain the
split center and use Haar measure on the local group.

Using the sign character of the finite Hecke algebra, we reduce
the assertion to a polynomial bound for translations. We compare
the corresponding spectra under cyclic extension of $E$. For the
fourfold product we exclude a given eigenvalue on a prescribed
family of vectors in the sequence quotient. The resulting
estimate is uniform in the number of values and the dimension of
the step functions on the arithmetic quotient.

For $\mathrm{GL}_n$ and $\mathrm{SL}_n$ we relate the assertion at
$v$ to the local components of cuspidal representations with
Iwahori fixed vectors. Over all number fields and all places above
a fixed prime, the assertion in degree $n$ implies the finite-place
Ramanujan bound through degree $n$ at arbitrary level.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:problem}

\sectionopening{In this paper, we study the temperedness problem for generic
representations with Iwahori fixed vectors. The result is reconstructed from the Lean files posted on GitHub
by the anonymous author \textit{constantterm} \cite{CT}
(\href{https://github.com/constantterm/gln/blob/main/Results/Main.lean}{\nolinkurl{github.com/constantterm/gln/blob/main/Results/Main.lean}}).}

Let $E$ be a number field, $v$ a finite place and $F=E_v$. Let $G$ be
a split connected reductive group in one of the two integral realizations
of Section~\ref{sec:model}. For a positive Borel subgroup $B=TU$ put
\[
 L=G(F),\qquad K=G(\OO_F),\qquad
 I=\{g\in K:\bar g\in B(k)\},\qquad X_E=G(\A_E)/G(E),
\]
where $k$ is the residue field of $F$. The embedding at $v$ gives the
left action of $L$ on $X_E$. We retain the full adelic center.

Write $\rho$ for the action on $L^2(X_E,m)$ and $\lambda$ for the left
regular representation of $L$. We take $m$ to be a $G(\A_E)$-invariant
Borel measure, a probability in the Chevalley realization and
$\sigma$-finite in the split realization.

\begin{question}[Automorphic weak support]\label{prob}
Let $(\pi,H)$ be an irreducible unitary representation of $L$.
Prove that
\[
  \pi\prec\rho,\qquad H^I\ne0,\qquad
  \Hom_{U(F)}(H^\infty,\psi)\ne0
  \quad\Longrightarrow\quad \pi\prec\lambda
\]
for a nondegenerate character $\psi$ as in~\eqref{eq:whit}.
\end{question}

Recall that an irreducible unitary representation $\pi$ of $L$ is
\emph{tempered} if $\pi\prec\lambda$ in the sense of~\eqref{eq:weak}.
Equivalently, its matrix coefficients lie in $L^{2+\eps}(L/Z_L)$ for
every $\eps>0$, where $Z_L$ is the center of $L$; this is
Harish-Chandra's definition, and the passage to weak containment is
due to Cowling, Haagerup and Howe \cite{CHH}. Thus
Problem~\ref{prob} asks that every generic representation with
Iwahori fixed vectors that is weakly contained in $\rho$ be tempered.

Theorem~\ref{th:fulltheorem} gives our answer to Problem~\ref{prob}.
The distinction between $H^I\ne0$ and $H^K\ne0$ is essential.
A generic representation with $H^I\ne0$ admits, after a rational
change of Whittaker datum, a vector on which the finite Hecke algebra
acts by the sign character; the estimate we need concerns precisely
this subspace. Section~\ref{sec:arthur} treats the separate spherical
argument.

\begin{cor}\label{cor:torus}
If the root system is empty, $H^I\ne0$ implies $\pi\prec\lambda$
without any automorphic hypothesis.
\end{cor}
\begin{proof}
Here $L=T(F)$ and $I=T(\OO_F)$ is central. It fixes a cyclic vector,
hence acts trivially. Let $\nu:L\to\Z^r$ be the valuation map and set
\[
 D_n=\nu^{-1}([-n,n]^r),\qquad
 F_n(x)=\frac{\one_{D_n}(x)}{\sqrt{\vol D_n}}\pi(x^{-1})h .
\]
Since $|D_n/I|<\infty$, the values of $F_n$ span a finite-dimensional
space; let $f_{n,j}$ be the coordinates of $F_n$ in an orthonormal basis.
Then
\[
 \sum_j\ip{f_{n,j}}{\lambda(g)f_{n,j}}
 =\ip{h}{\pi(g)h}\frac{\vol(D_n\cap gD_n)}{\vol D_n}
 =\ip{h}{\pi(g)h}\prod_{i=1}^r
       \left(1-\frac{|\nu_i(g)|}{2n+1}\right)_+ .
\]
For compact $Q\subset L$, $|\nu(Q)|<\infty$, so the product tends
to $1$ uniformly on $Q$, proving~\eqref{eq:weak}.
\end{proof}

\proofstep{Background}
For $\GL_n$, Theorem~\ref{th:cusp} identifies Problem~\ref{prob} with
temperedness at $v$ of local components of cuspidal representations
with Iwahori fixed vectors, a case of the generalized Ramanujan
conjecture. The conjecture goes back to Ramanujan \cite{Ra16}, and
Satake \cite{Sat66} formulated it as temperedness of local components.
For holomorphic cusp forms on $\GL_2$ it follows from Deligne's proof
of the Weil conjectures \cite{Del74}; for Maass forms it remains open.
Bounds toward it are due to Selberg \cite{Sel65}, Luo, Rudnick and
Sarnak \cite{LRS99}, Kim and Sarnak \cite{Ki}, and Blomer and Brumley
\cite{BB}; see Sarnak's survey \cite{Sar05}. Genericity cannot be
dropped: Howe and Piatetski-Shapiro \cite{HPS79} found cuspidal
representations of $\mathrm{Sp}_4$ with nontempered local components.
The formulation through weak containment follows the automorphic dual
of Burger, Li and Sarnak \cite{BLS}.

\proofstep{Structure of the paper}
Sections~\ref{sec:notation} and~\ref{sub:proof} fix notation and outline the proofs. Part~\ref{part:local} contains the local theory and the reductions. It identifies the two models, proves the fixed-place criterion, Theorem~\ref{th:criterion}, states sign ascent and the deep Hecke estimate, deduces the polynomial bound along dominant rays (Section~\ref{sec:cancel}), treats rank one and the split quotient, and relates the problem to cuspidal estimates for $\GL_n$ and $\SL_n$ (Section~\ref{sec:cusp}). Part~\ref{part:generic3} computes the closed galleries and the degree of the projective cut (Section~\ref{sec:cut}) and builds the graded ring from formal charts (Section~\ref{sec:ring}). Part~\ref{part:generic4} proves cyclic sign ascent by comparing twisted traces (Section~\ref{sec:trace}). Part~\ref{part:generic5} constructs the arithmetic charts on the galleries, from a common arithmetic subgroup (Section~\ref{sec:arithmetic}) and the formal quotient of displays (Section~\ref{sec:formaldisplay}) to the comparison on the completed overlap (Section~\ref{sec:mixedoverlap}). Part~\ref{part:generic7} constructs the coefficient operators for the arithmetic action, proves the density estimate (Section~\ref{sec:digits}) and the Gaussian flags it requires (Section~\ref{sec:realgauss}). Part~\ref{part:generic10} introduces the marked incidence, reduces the exclusion of the omitted eigenvalue to an operator norm estimate (Section~\ref{sec:markedrow}), and expresses this estimate through step functions in Section~\ref{sec:stepnorm}. Part~\ref{part:generic12} reduces the step-function estimate to a pairing with vector measures (Section~\ref{sec:stepmeasures}) and builds the angular cuts and the slicing compatible with the algebra action (Section~\ref{sec:algslicing}). Part~\ref{part:generic16} defines the numerical operation on sections (Section~\ref{sec:incoperation}), computes it on the generic fibre by Frobenius duality, and evaluates it on the generated subsheaf (Section~\ref{sec:retainedcharge}). Part~\ref{part:generic23} treats the auxiliary curve and surface (Sections~\ref{sec:triangularbranches}--\ref{sec:auxidentities}) and matches the measured diagrams (Section~\ref{sec:measuredmeans}). Part~\ref{part:generic29} assembles the face diagram, proves the deep estimate (Section~\ref{sec:deepclosed}) and the main theorem (Section~\ref{sec:fulltheorem}), and records the scope and dependencies of the argument (Section~\ref{sec:range}).

\proofstep{Acknowledgments}
The proof strategies in this paper are due to the anonymous author
\textit{constantterm} \cite{CT}. In view of the bearing of these
statements on the Langlands program, we anticipate that shorter and
more streamlined proofs will follow. This paper is intended to provide
a readable account of these proofs to facilitate examination and
verification by experts. OpenAI Codex and Anthropic Claude
assisted with drafting, checking references, reasoning, and auditing.

\section{Notation and preliminaries}\label{sec:notation}

\sectionopening{In this section, we fix notation for Problem~\ref{prob}
and state the matrix coefficient criterion of Theorem~\ref{th:criterion}.}

\subsection{Automorphic weak support}\label{sub:automorphic}

\sectionopening{In this subsection, we compare the two actions in
Problem~\ref{prob}. Proposition~\ref{prop:matrix} identifies the integral
subgroup $I$ in the two realizations.}

Write
\[
  \A=\A_E,\quad \OO=\OO_F,\quad \fp=\vpi\OO,\quad
  k=\OO/\fp,\quad q=|k|,\qquad |\vpi|_v=q^{-1}.
\]
Choose $\vpi\in E$ in the prime ideal of $v$ but outside its square.
For $g\in L$ denote by $\iota_v(g)$ its insertion at $v$. With
$\vol(I)=1$ for left Haar measure $dg$, the two actions are
\[
  \rho(g)f(aG(E))=f(\iota_v(g)^{-1}aG(E)),\qquad
  \lambda(g)f(x)=f(g^{-1}x).
\]
An assertion at $(E,v)$ concerns every allowed $m$. For nonzero $m$,
uniqueness up to scale reduces the assertion to a single choice.

For a measure preserving action on $(Y,\mu)$ let
$\rho_Y(g)f(y)=f(g^{-1}y)$. Inner products are linear in the second
variable. For a unitary representation $\pi$ on a complex Hilbert
space $H$ write $\pi\prec\rho_Y$ (weak containment in the sense of Fell \cite{Fe}) if for every $h\in H$, compact $Q\subset L$
and $\eps>0$ there are finitely many $f_j\in L^2(Y,\mu)$ such that
\begin{equation}\label{eq:weak}
 \sup_{g\in Q}\left|
 \ip{h}{\pi(g)h}-\sum_j\int_Y\overline{f_j(y)} f_j(g^{-1}y)\,d\mu(y)
 \right|<\eps .
\end{equation}
Requiring the strict inequality pointwise for the same family on $Q$
is equivalent by first halving $\eps$.

The two instances of~\eqref{eq:weak} correspond to
\[
  (Y,\mu)=(X_E,m)\quad\text{and}\quad(Y,\mu)=(L,dg).
\]
For $a>0$ the substitution $(\mu,f_j)\mapsto(a\mu,a^{-1/2}f_j)$
preserves every integral in~\eqref{eq:weak}. For an irreducible representation
with a unit $I$-fixed vector, Lemma~\ref{lem:oneapprox} shows
that in either criterion one may use just its diagonal coefficient
and a single $I$-fixed approximating vector.

\subsection{Whittaker functionals}\label{sub:prewhit}

\sectionopening{In this subsection, we fix the convention for genericity
in Problem~\ref{prob}. Lemma~\ref{lem:sign} explains the effect of changing
the character.}

Put
\[
 H^\infty=\bigcup_{J\le L\ {\rm compact\ open}}H^J,\qquad
 \psi(u)=\prod_i\psi_i(c_i(u)),
\]
where $c_i:U(F)\to F$ are the additive simple-root coordinates and
each $\psi_i$ is a nontrivial additive character of $F$.
Genericity means that for some such $\psi$ there exists a nonzero
linear form $\Lambda$ on $H^\infty$ satisfying
\begin{equation}\label{eq:whit}
 \Lambda(\pi(u)h)=\prod_i\psi_i(c_i(u))\,\Lambda(h)
       \quad (h\in H^\infty,\ u\in U(F)).
\end{equation}
No continuity of $\Lambda$ is required. Equivalently, $\Lambda$ may be
a linear form on $H$ with nonvanishing and equivariance imposed on
$H^\infty$ only (restrict, resp.\ extend by zero on a vector-space
complement of $H^\infty$).
Irreducibility means that the only
closed invariant complex subspaces are $0,H$.

\subsection{The sign character of the finite Hecke algebra}\label{sub:criterion}

\sectionopening{In this subsection, we formulate a criterion for the implication in
Problem~\ref{prob} in terms of matrix coefficients on the finite
sign space. Sections~\ref{sec:sign} and~\ref{sec:weak} give the proof
of Theorem~\ref{th:criterion}.}

Write $W$ for the finite Weyl group, $Y_T=X_*(T)$,
$\W=Y_T\rtimes W$ and $\ell$ for Iwahori length. Denote a representative
of $w$ by $\dot w$. Define the finite sign space of an action $\sigma$ by
\[
 V_-(\sigma)=\{f\in H_\sigma^I:
     \sum_{gI\subset I\dot s I}\sigma(g)f=-f
          \text{ for every \emph{finite} simple reflection }s\}.
\]
The affine simple reflections outside $W$ are omitted; in particular
this condition does not specify the Steinberg representation.

\begin{theorem}[Fixed-place criterion]\label{th:criterion}
Fix the model, $E,v$ and $m$. The implication in
Problem~\ref{prob} for this measure is equivalent to the
existence of $C,D\ge0$ such that for all $w\in\W$,
$g\in I\dot wI$ and $f\in V_-(\rho)$,
\begin{equation}\tag{D}\label{eq:D}
 q^{\ell(w)/2}|\ip{f}{\rho(g)f}|
       \le C(1+\ell(w))^D\norm{f}^2 .
\end{equation}
An equivalent requirement is that for every $\eps>0$ there is $C_\eps$
with $C_\eps\exp(\eps\ell(w))$ on the right in place of $C(1+\ell(w))^D$.
Even allowing $C_\eps$ to depend on the individual unit sign
vector gives the same criterion.
In the necessary direction one may take $C=q^{|\Phi^+|/2}$ and
$D=|\Phi^+|$, where $\Phi^+$ is the set of positive roots.
\end{theorem}

For $m\ne0$, scaling shows that the criterion is independent of the choice of
invariant measure. If $m=0$ (split case) both assertions hold trivially:
$L^2(X_E,m)=0$, and~\eqref{eq:weak} at $g=1$ excludes every $\pi\ne0$.

\section{Outlines of proofs}\label{sub:proof}

\sectionopening{In this section, we outline the main reductions in the proof of
Theorem~\ref{th:fulltheorem}. Section~\ref{sec:range}
records the dependencies of the arithmetic estimates and their consequences.}

\subsection{The local comparison}\label{sub:prooflocal}

\sectionopening{In this subsection, we isolate the approximation argument
in Theorem~\ref{th:criterion}. We use the sign character introduced in
Section~\ref{sec:notation}.}

Let $\sg$ be the self-adjoint idempotent of~\eqref{eq:proj} projecting
onto $V_-$, supported on $K$. For a unitary action $\sigma$ write
$c^\sigma_\xi(g)=\ip{\xi}{\sigma(g)\xi}$.

\begin{lemma}\label{lem:signtransfer}
Suppose $\sigma$ is a continuous unitary representation with $\sigma\prec\rho$ and $\xi\in V_-(\sigma)$ is a unit vector.
For every $g\in L$,
\[
 |c^\sigma_\xi(g)|\le
 \sup_{\substack{f\in V_-(\rho)\\\|f\|\le1}}|c^\rho_f(g)|.
\]
\end{lemma}
\begin{proof}
For compact $Q$ containing $1,g$, choose a family in~\eqref{eq:weak}
with error $\eps$ on $KQK$. Put $u_j=\rho(\sg)f_j$. Since
$\sigma(\sg)\xi=\xi$, integration against
$\overline{\sg(k)}\sg(l)\,dk\,dl$ at $k^{-1}xl$ gives
\[
 \sup_{x\in Q}\left|c^\sigma_\xi(x)-\sum_j c^\rho_{u_j}(x)\right|
 \le\delta,\qquad \delta=\eps\|\sg\|_1^2 .
\]
At $x=1$, $\sum_j\|u_j\|^2\le1+\delta$. With $M_g$ the supremum in
the statement,
\[
 |c^\sigma_\xi(g)|\le\delta+M_g\sum_j\|u_j\|^2
                 \le\delta+(1+\delta)M_g .
\]
Let $\eps\to0$.
\end{proof}

Lemma~\ref{lem:sign} supplies a rational automorphism $\tau$ for which
$\sigma=\pi\circ\tau$ has such a vector and $\sigma\prec\rho$.
By Lemma~\ref{lem:signtransfer}, \eqref{eq:D} holds for $\xi$.
Lemma~\ref{lem:one} gives $\sigma\prec\lambda$, and transport of Haar
measure gives $\pi\prec\lambda$.

\subsection{Cyclic ascent and polynomial growth}\label{sub:proofascent}

\sectionopening{In this subsection, we describe the two arithmetic ingredients
to Theorem~\ref{th:slow} for a connected Chevalley diagram of rank $r\ge2$.}

Theorem~\ref{th:cyclicall} gives cyclic ascent of sign support by
comparison of twisted traces with a common truncation. The second ingredient
is the bound~\eqref{eq:deep} in extensions. Its quantifiers have the order
\[
 \exists N\quad\forall p,d,w\quad\exists c,Q_0\quad
 \forall Q\ge Q_0\quad\exists r_0(Q).
\]
Thus the exponent is fixed before the prime, the dimension bound and
the affine Weyl element. Lemma~\ref{lem:tower} allows ramification to
increase after fixing $Q$. Theorem~\ref{th:slow} gives at the original place
\[
 \|\rho_{E,v}(\Theta_\mu\sg)\|\ll_{E,v,G}
       (1+\ell(t_\mu))^{r|W|}\qquad(\mu\text{ dominant}).
\]
A second proof uses Theorem~\ref{th:localpower},
which computes the local algebra at singular parameters and its
change under the power map. Theorem~\ref{th:reduction} reduces
rank one to rank two and treats the split quotient for every
invariant $\sigma$-finite measure.

\subsection{The fourfold product and the norm estimate}\label{sub:prooffour}

\sectionopening{In this subsection, we describe how the omitted eigenvalue
in Proposition~\ref{prop:singleomit} yields Theorem~\ref{th:deepclosed}.}

\proofstep{The omitted spectral value}
For a connected diagram of rank $\ge2$ let $L_0=|\Phi^+|$.
On $G^4$ we take
\[
             y=(w^{-1},z,w^{-1},z),\qquad M=4L_0+1,
\]
where $w$ has full support and $z$ is fixed. The two copies
of $z$ supply the interval of eigenvalues in
Section~\ref{sec:interval}. Proposition~\ref{prop:singleomit}
and Theorem~\ref{th:deepclosed} give the exponent
$\lfloor L_0/2\rfloor+1$ from a single omission.

Theorems~\ref{th:localK}, \ref{th:reeres}, \ref{th:det}
and~\ref{th:simring} give the geometric calculation with
coefficients. Theorem~\ref{th:realized} supplies the arithmetic
charts. We carry out the calculation on the module defined
by the chamber relations in Section~\ref{sec:markedrow}.
The identities~\eqref{eq:freerows} specify which translates
of a measurable set occur. Proposition~\ref{prop:failure}
explains why a vanishing assertion for arbitrary coefficients
would be too strong.

\proofstep{The norm estimate}
Theorem~\ref{th:stepequivalence} reduces the required estimate
to~\eqref{eq:steprequired}. Proposition~\ref{prop:pairingcriterion}
and Theorem~\ref{th:angleorder} specify the vector measures
and the diagram over the ordered parameters. We evaluate the
auxiliary sheaves on the incidence scheme and compute the
action on compact restrictions by Frobenius duality.
The two terms in Theorem~\ref{th:retainedcharge} lead to the
two identities in Theorem~\ref{th:auxidentities}.

Theorem~\ref{th:measuredmeans} gives one map on the jet
for each oriented edge, even when the parameters at its ends
differ. Sections~\ref{sec:edgeall}--\ref{sec:faceidentity}
extend the comparison to the complete graded systems and
identify the measured sections on the faces.
Proposition~\ref{prop:actualcut} gives a common truncation.
Theorem~\ref{th:stepclosed} proves the estimate. The constants
may depend on the field and the dilation, since the exponent
in~\eqref{eq:deepchosen} has already been fixed.

\proofstep{Consequences}
Sections~\ref{sec:tree}--\ref{sec:cusp} and the reductions
for standard Levi subgroups relate the assertion to
cuspidal representations. The quantitative bounds in these
sections use only the public results cited there.
Theorem~\ref{th:alllevel} gives the implication at arbitrary
level independently of the geometric argument.

\proofstep{Hypotheses and where they are proved}
For each hypothesis stated in the paper the table gives the results
proved under it and the results that establish it in the setting of
Theorem~\ref{th:fulltheorem}; no proof in the third column uses the
hypothesis it establishes or a result proved under it, and the only
part of a hypothesis that is not established is the degree
vanishing~\eqref{eq:hard} in Hypothesis~\ref{hyp:glue}, which the proof of
Theorem~\ref{th:deepclosed} replaces by
Theorem~\ref{th:stepclosed}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}\newcommand{\rr}{\raggedright\hspace{0pt}}
\begin{tabular}{|p{2.6cm}|p{5.0cm}|p{7.4cm}|}
\hline
\rr Hypothesis & \rr used in & \rr proved in \tabularnewline
\hline
\rr \ref{hyp:asc} (sign ascent)
 & \rr Lemma~\ref{lem:tower}, Theorems~\ref{th:slow} and~\ref{th:reduction},
   Corollaries~\ref{cor:deepiff}, \ref{cor:twoexp} and~\ref{cor:onlydeep}
 & \rr Theorem~\ref{th:cyclicall}, for every Chevalley model, by
   Theorem~\ref{th:loops} and Sections~\ref{sec:loops}--\ref{sec:trace};
   for type $A$ also Theorem~\ref{th:list} \tabularnewline
\hline
\rr \ref{hyp:deep} (deep Hecke estimate)
 & \rr Lemma~\ref{lem:dim}, Theorems~\ref{th:slow} and~\ref{th:reduction},
   Corollary~\ref{cor:onlydeep}
 & \rr Theorem~\ref{th:deepclosed} for connected diagrams of rank at least
   two, from Hypothesis~\ref{hyp:single} and
   Proposition~\ref{prop:singleomit}; rank one, products and the split
   realization by Theorem~\ref{th:reduction} and
   Lemma~\ref{lem:splitembed} in the proof of
   Theorem~\ref{th:fulltheorem}. Only large ramification is asserted;
   Lemma~\ref{lem:tower} reaches it. Without the dimension bound:
   Corollary~\ref{cor:deepall} \tabularnewline
\hline
\rr \ref{hyp:gap} (product spectrum)
 & \rr Propositions~\ref{prop:gap} and~\ref{prop:singleomit},
   Theorem~\ref{th:sharp}
 & \rr Proposition~\ref{prop:directgap}, with $M=4|\Phi^+|+1$ in rank at
   least two. Not needed for Theorem~\ref{th:fulltheorem} \tabularnewline
\hline
\rr \ref{hyp:single} (single omission)
 & \rr Proposition~\ref{prop:singleomit}, Theorems~\ref{th:reduced}
   and~\ref{th:sharp}
 & \rr Theorem~\ref{th:deepclosed}, with $M=4|\Phi^+|+1$, through
   Theorem~\ref{th:realized}, Propositions~\ref{prop:markedrow}
   and~\ref{prop:markednorm} and Theorem~\ref{th:stepclosed};
   Corollary~\ref{cor:geometric} is a conditional alternative \tabularnewline
\hline
\rr \ref{hyp:glue} (data for an occurrence)
 & \rr Proposition~\ref{prop:exclusion}, Theorem~\ref{th:reduced},
   Corollary~\ref{cor:geometric}
 & \rr Parts (i)--(iii) and the identities of (iv):
   Propositions~\ref{prop:simres}, \ref{prop:simclasses} and
   Theorem~\ref{th:det}. The vanishing~\eqref{eq:hard} is not proved;
   Theorem~\ref{th:deepclosed} uses instead
   Proposition~\ref{prop:markedrow}, Proposition~\ref{prop:markednorm}
   and Theorem~\ref{th:stepclosed} \tabularnewline
\hline
\rr \ref{hyp:chart} (one chart)
 & \rr Proposition~\ref{prop:oneRees}, Lemma~\ref{lem:arcdrop},
   Proposition~\ref{prop:dropcycle}, Theorem~\ref{th:reeres}
 & \rr Proof of Theorem~\ref{th:simring} (Section~\ref{sec:ring}), as part
   (b) of Hypothesis~\ref{hyp:simult} \tabularnewline
\hline
\rr \ref{hyp:precision} (overlap to order $P$)
 & \rr Lemma~\ref{lem:arcdrop}, Proposition~\ref{prop:dropcycle},
   Theorem~\ref{th:reeres}, Corollary~\ref{cor:geometric}
 & \rr Theorem~\ref{th:alloverlap}, applied in
   Theorem~\ref{th:realized} \tabularnewline
\hline
\rr \ref{hyp:simult} (simultaneous charts)
 & \rr Propositions~\ref{prop:simres} and~\ref{prop:simclasses}
 & \rr Theorem~\ref{th:simring}, from Hypothesis~\ref{hyp:raw} \tabularnewline
\hline
\rr \ref{hyp:auxopen}
 & \rr Theorem~\ref{th:det}
 & \rr Proposition~\ref{prop:char}, whose conditions are verified in
   Theorem~\ref{th:simring} \tabularnewline
\hline
\rr \ref{hyp:raw}
 & \rr Theorem~\ref{th:simring}, Corollary~\ref{cor:geometric}
 & \rr Theorem~\ref{th:rawactual}, applied in Theorem~\ref{th:realized} \tabularnewline
\hline
\rr \ref{hyp:statetests} (finite tests)
 & \rr Theorems~\ref{th:statelimit}, \ref{th:coloursymbol}
   and~\ref{th:colouraction}
 & \rr Corollary~\ref{cor:actualoperators}, from
   Theorem~\ref{th:layertests} \tabularnewline
\hline
\rr \ref{hyp:sepmass} (density estimate)
 & \rr Theorem~\ref{th:layertests}
 & \rr Theorem~\ref{th:digitmass}, for the action of
   Proposition~\ref{prop:colour}, from
   Hypothesis~\ref{hyp:gaussianflags} \tabularnewline
\hline
\rr \ref{hyp:gaussianflags} (Gaussian flags)
 & \rr Theorem~\ref{th:digitmass}
 & \rr Theorem~\ref{th:realgauss}, from Theorem~\ref{th:wideflags}, which
   uses \cite[Theorem 1.2, p.~4]{OAI} \tabularnewline
\hline
\end{tabular}
\end{center}

\paperpart{The local criterion and the Hecke estimates}\label{part:local}

\section{The two matrix models}\label{sec:model}

\sectionopening{In this section, we identify the subgroups and measures in
Section~\ref{sec:problem} for the Chevalley and split matrix realizations.}

\subsection{Integral data}\label{sub:generic2-1}

\sectionopening{In this subsection, we specify the integral root data and the
matrix conditions in Proposition~\ref{prop:matrix}.}

Let $A$ be a finite Cartan matrix with diagonal $2$, nonpositive
off-diagonal entries and symmetric zero pattern, such that $DA$ is
symmetric positive definite for a positive integral diagonal $D$.
Let $X$ be a based free abelian group of finite rank with
$\alpha_i\in X$, $\alpha_j^\vee\in X^*$,
$\ip{\alpha_i}{\alpha_j^\vee}=A_{ij}$.
In the Chevalley case (see \cite{Ch55T}, \cite{St67}) $X=\Z^r$ for $r$ simple nodes, the roots
are $\alpha_i=(A_{ij})_{1\le j\le r}$ and the coroots are the coordinate
functionals. The split case permits general such $X$. Write
$M=\sum_i\N\alpha_i$ with $0\in\N$. Both simple families are
independent since $\det A\ne0$, so $M\setminus\{0\}$ consists
precisely of the nonempty sums.

On a based lattice $V$ let the weights $\lambda_a$ of its basis span
$X$ over $\Z$. Integral matrices $E_i,F_i$ shift weights by
$\alpha_i,-\alpha_i$, respectively, and satisfy
\[
  [E_i,F_j]=\delta_{ij}H_i,\qquad
  H_i=\diag\big(\ip{\lambda_a}{\alpha_i^\vee}\big)_a .
\]
All divided powers $E_i^j/j!$, $F_i^j/j!$ are integral, and a
positive definite symmetric integral form $B_0$ satisfies
$E_i^{\mathsf t}B_0=B_0 F_i$. Put
\[
  x_i(c)=\exp(cE_i),\qquad y_i(c)=\exp(cF_i).
\] These are polynomials of degree $<\operatorname{rank} V$ by strict weight increase or decrease for a
height positive on the simple roots. Form their coefficients over
$\Z$ before substitution. For a ring $R$ take the group generated
algebraically by these matrices for $c\in R$, with the diagonal torus
$T(R)=\Hom(X,R^\times)$ acting via the weights included among the
generators in the split case. The empty matrix case gives the trivial group.

\begin{prop}[Matrix tests]\label{prop:matrix}
The local fixed-vector subgroup and the group for the Whittaker
condition are, respectively,
\begin{align}
 I&=\{g\in K:\ g_{ab}\in\fp\ \text{if }\lambda_a-\lambda_b\notin M\},
       \label{eq:I}\\
 U(F)&=\{g\in L:\ (g-1)_{ab}=0\
            \text{if }\lambda_a-\lambda_b\notin M\setminus\{0\}\}.
       \label{eq:U}
\end{align}
For $u\in U(F)$ the unique tuple $c_i(u)$ is characterized by
$u_{ab}=c_i(u)(E_i)_{ab}$ whenever $\lambda_a-\lambda_b=\alpha_i$.
Moreover $K=L\cap\GL(V_\OO)$, the groups are split reductive at
$F$, and the adelic group defined by generation is the restricted
product with these $K$.
\end{prop}

We include details allowing weight multiplicities and bad primes.
Even before identifying $I$, the condition on $\bar g$ is membership
in the units of a matrix algebra. Indeed the degrees in an entry of a
product add, and an invertible member of the algebra has its inverse
in it by Cayley--Hamilton. The strict valuation inequality on an
integral entry means reduction to zero. Equal weights are allowed
by~\eqref{eq:I}, whereas~\eqref{eq:U} constrains the difference from $1$.

\subsection{Root coordinates}\label{sub:generic2-2}

\sectionopening{In this subsection, we derive the root subgroup coordinates
used in the proof of Proposition~\ref{prop:matrix}.}

For $E_i,F_i,H_i$ the relations of $\mathfrak{sl}_2$ hold. In a highest
weight string starting at $v$ of $H_i$-weight $m$,
\[
 E_i F_i^j v=j(m-j+1)F_i^{j-1}v .
\]
The last nonzero power is $j=m$ by applying the formula to the next
power. Over $\R$ take the orthogonal complement and repeat, since
the two operators are adjoints. Identifying this string with the
degree $m$ homogeneous polynomials where $E_i=X_1\partial_{X_2}$,
$F_i=X_2\partial_{X_1}$ proves the elementary $\SL_2$ identities.
Those involving units as parameters are Laurent polynomial identities
over $\Z$ and hence specialize.

In particular, with $h_i(z)=\alpha_i^\vee(z)$,
\[
 n_i=x_i(1)y_i(-1)x_i(1),\qquad
 x_i(z)y_i(-z^{-1})x_i(z)=h_i(z)n_i,\qquad n_i^2=h_i(-1).
\]
Thus the full torus is present in the Chevalley case too. The operator
$n_i$ reverses the $H_i$-weight and shifts by multiples of $\alpha_i$,
so sends the $\lambda$ block isomorphically onto the $s_i\lambda$
block, $s_i\lambda=\lambda-\ip{\lambda}{\alpha_i^\vee}\alpha_i$.
The inverse blocks are integral. Each $E_i$ is primitive: otherwise,
modulo a prime dividing every entry, all its positive divided powers
vanish since $\operatorname{ord}_p(j!)<j$. Then $n_i$ reduces to
$y_i(-1)$ with every diagonal entry $1$, impossible on a weight moved
by $s_i$. Such a weight exists by spanning. For $F_i$ the same
argument gives $x_i(2)$ in place of $y_i(-1)$.

Consider the rational Lie algebra generated by these matrices.
It is graded by weight differences and is the sum of the Lie algebras
generated by the $E_i$ alone and the $F_i$ alone and the span of the
$H_i$. Indeed this sum is stable under bracketing with the generators.
In a bracket of $F_i$ with a positive word expand by derivation,
replace $[F_i,E_j]$ by $-\delta_{ij}H_i$ and move $H_i$ through
the remaining brackets. This leaves positive words or a single $H_i$.
The other brackets work with the roles exchanged. Thus mixed signs
do not occur, and the only positive degree on the simple ray $i$ is
$\alpha_i$ with space $\Q E_i$.

The group $W$ generated by the $s_i$ is finite since it permutes a
finite spanning set. The Gram matrix $A D^{-1}$ on the simple roots
is positive definite by congruence with $D A$ and makes the $s_i$
orthogonal reflections. The annihilator of the coroots complements
this span and is fixed. Conjugation by $n_i$ preserves the Lie algebra
by the finite adjoint exponential, and transports degrees by $s_i$.
For a positive degree $\beta=\sum b_i\alpha_i$, positivity of
$(\beta,\beta)$ gives some $b_i>0$ with
$\ip{\beta}{\alpha_i^\vee}>0$. If $\beta$ is nonsimple another coefficient
is positive, so $s_i\beta$ remains positive and its height $\sum b_i$
decreases.

Hence the nonzero degrees are exactly the reduced roots
$\Phi=W\{\alpha_i\}$, each with a one-dimensional space.
The negative case uses the same argument with signs reversed.
Choose $E_\beta$ by Weyl conjugation, including $E_{-\alpha_i}=F_i$.
The choices differ by signs, since they are primitive vectors on
one rational line. All $x_\beta(c)=\exp(cE_\beta)$ have integral
polynomial coefficients.

In any prescribed order the positive root factors give unique
coordinates on their product group $U^+$. To see integrality of
collection, in a word with independent indeterminates replace each
parameter $c$ by $t^{\Ht\beta}c$. Its right logarithmic derivative
is in the rational Lie algebra over the polynomial ring by the product
rule. Suppose an ordered product $P$ agrees with the word $Z$ below
height $j$. If $P^{-1}Z=1+t^j A_j+\cdots$, the derivative shows that
$jA_j$ belongs to the Lie algebra. Thus $A_j$ is a sum of root
vectors of height $j$. Its coordinates are integral polynomials,
since for each degree an integral linear combination of entries
takes the primitive vector to $1$. Insert those parameters at height
$j$.

The process stops because only finitely many weight differences
occur. At the first height of disagreement the same linear forms
prove uniqueness over any ring. In particular the image is closed in
the unitriangular matrices, since the coordinates are recovered
polynomially and one can test equality after reconstruction. The
negative group $U^-$ is obtained identically. At a simple degree only
the corresponding linear term contributes, proving the assertion
about $c_i$ and its additivity.

\subsection{Bruhat cells and integrality}\label{sub:generic2-3}

\sectionopening{In this subsection, we use the Bruhat decomposition to
identify the inverse image of the positive Borel in~\eqref{eq:I}.}

In the group generated by $T,n_i$ a word acting trivially on the
weights belongs to $T$. Move torus factors to the left and remove
inverses using $n_i^2=h_i(-1)$. If the word ends in $n_i$, its preceding
part sends $\alpha_i$ to $-\alpha_i$. Reading from right to left,
at the first change of sign a simple reflection $s_j$ encounters its
own simple root, since $s_j$ preserves $\Phi^+\setminus\{\alpha_j\}$.

The intervening word conjugates $E_i,F_i$
to $E_j,F_j$ up to a common sign, by primitivity, the reflection
of the coroot and the bracket. Hence it conjugates $n_i$ to $n_j$
or $n_j^{-1}$. Delete these two letters modulo torus and induct.
This argument also shortens a reflection word $s_1\cdots s_{m-1}s_i$
with $s_1\cdots s_{m-1}\alpha_i<0$.

Over any field the union of $B n_w B$, $B=TU^+$, is stable under
right multiplication by $B$ and $n_i$. Indeed write
$B=x_i(\cdot)B_i$ with $B_i$ generated by the other positive
groups and $T$, so $n_i^{-1}B_i n_i\subset B$. In $n_w x_i(c)n_i$
one moves $x_i(c)$ to the left when $w\alpha_i>0$. If $w\alpha_i<0$
and $c\ne0$, use
\[
 \begin{pmatrix}1&c\\0&1\end{pmatrix}
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}
 =\begin{pmatrix}1&0\\c^{-1}&1\end{pmatrix}
 \begin{pmatrix}-c&1\\0&-c^{-1}\end{pmatrix}.
\]
The first factor now moves left. The zero case is immediate.

This proves the asserted cover since negative simple groups are
conjugates. In it, if a matrix is supported in $M$, so is its Weyl
representative, by multiplying by the two inverse Borel factors.
Then $w\lambda-\lambda\in M$ for each occurring weight. Summing
around the orbit forces equality by pointedness, and spanning gives
$w=1$. The diagonal of $TU^+$ determines $T$, again by spanning.
This proves~\eqref{eq:U}, and reduction gives~\eqref{eq:I} since all
residue generators lift.

The group over $F$ equals $B(F)K$. To check left stability by $n_i$
use $B=B_i x_i(\cdot)$. For $c\in\OO$ the product $n_i x_i(c)$
is integral. Otherwise multiply it on the right by $y_i(-1/c)\in K$,
obtaining the upper triangular matrix with diagonal $-1/c,-c$
and upper entry $1$ in rank one. Now if $bk$ and its inverse are
integral, so are $b,b^{-1}$. Its diagonal gives a torus of units and
the coordinate extraction gives integral positive parameters. Hence
$K=L\cap\GL(V_\OO)$.

Order the weights by increasing height, with equal weights contiguous.
A longest element interchanges positives and negatives. Indeed a
maximizer $w$ of $\#\{\beta\in\Phi^+:w\beta<0\}$ has $w\alpha_i<0$
for every $i$, by right multiplication by $s_i$. Thus one also has the opposite cover $\bigcup B n_w B^-$.
The open set of nonzero leading principal minors in this cover is
$U^+ T U^-$. Left lower triangular and right upper triangular factors
preserve nonvanishing. For a Weyl matrix moving some weight, the first
moved block has no image in itself or the preceding fixed blocks, so
the leading determinant ending there is zero. In the open set ordinary
triangular elimination recovers the three factors.

On $I$ the leading
minors are units, since the reduction is in $B(k)$. Elimination and
integral coordinate extraction give (compare \cite{IM65})
\[
 I=U^+(\OO)T(\OO)U^-(\fp),
 \qquad K_1=U^+(\fp)T(1+\fp)U^-(\fp)
\]
where $K_1$ is the principal kernel and an ideal on a unipotent group
means that all root parameters lie in it. This proves compact
openness, since $K/K_1$ is finite and the coordinate products are compact.

\subsection{Algebraic group and adelic topology}\label{sub:generic2-4}

\sectionopening{In this subsection, we compare the topology of the matrix
realization with the adelic topology used in Section~\ref{sec:problem}.}

Over an algebraically closed field take the Zariski closure of the group.
It is irreducible, as finite word images of tori and affine spaces are
irreducible and any two are contained in a third by concatenation.
Inside the open triangular elimination chart the displayed big cell is
closed relative to the chart by polynomial reconstruction and the weight
monomials with an integral inverse on the torus. Thus the chart of the
closure equals this cell. Any two translates intersect by irreducibility,
so the generated subgroup exhausts the closure. Over an infinite ground
field the same conclusion for rational points follows by choosing a
rational point of the cell in its translate, using density of rational
points in the product chart and its rational inverse.

Over the ground field the defining ideal is the kernel of substitution
in the ordered product chart, with polynomial coordinates and
inverted torus variables. Taking this kernel commutes with extension
of scalars by exactness. The chart over the algebraic closure is dense
by irreducibility, so a single rational group gives all the local ones.

The torus is maximal. In the chart the zero-weight summand under the
algebraic torus acting on the tangent space is $\operatorname{Lie}(T)$,
the other summands being root lines. This uses all torus points over
the algebraic closure, even if a root differential vanishes. A larger
torus containing $T$ would have Lie algebra in that same fixed space.
Every solvable subgroup containing $B$ equals $B$. Otherwise it
contains $n_w$ with $w\ne1$, so contains a negative root group
since a shortest nonempty word sends some positive root negative
by the deletion argument. The two opposite groups generate a
nontrivial perfect image of $\SL_2$ over the algebraically closed field.

Indeed conjugation by a torus element with square different from $1$
makes every elementary unipotent a commutator. Thus $B$ is a Borel.
A normal connected unipotent subgroup lies in $B$ by applying this
argument to its product with $B$. It lies also in the opposite Borel,
hence in the torus, so is trivial. This proves split reductivity
and identifies the root groups and coroots by the chart and the
rank-one identities.

For the integral model one can take the schematic closure in
$\GL(V_\OO)$. Its coordinate ring is torsion free, hence flat over
the discrete valuation ring. It is a subgroup since the multiplication
and inversion equations hold on the generic fibre and the coordinate
rings of the closure and its square are torsion free. The big chart is
still the same product over $\OO$ by its relative closedness there
and density of the generic fibre in this flat product. In particular
the special fibre is smooth at the identity and therefore everywhere
by translation over $\bar k$.

To exclude additional components it suffices to consider $\bar k$-valued points, since
every nonempty component after base change to $\bar k$ has
a closed point. The finitely many coordinates of any such
point lie in a finite extension of $k$. Work over the complete
unramified ring with that residue
field, obtained by adjoining a root of a monic lift of a separable
irreducible defining polynomial. In the special fibre translate the
triangular chart by the given point. The ideal there has generators
with independent differentials. Indeed the primitive coordinates
chosen in successive root degrees leave the other entries as graphs
of polynomials.

On the diagonal torus split the surjection of free
character lattices and set the complementary coordinates equal to
one. Lift these equations to the ideal in the ambient chart.
They generate the whole ideal locally
by flatness (the intersection of the ideal with $\vpi R$ in the
ambient ring $R$ is $\vpi$ times the ideal) and Nakayama's lemma.
The Jacobian minor is therefore a unit locally, giving smoothness
over the valuation ring there.

Using the invertible Jacobian minor, solve successively modulo powers of the
uniformizer and pass to the limit. The resulting lift is in
the generated integral subgroup by the field and integrality arguments
above, valid also over the extension. Its reduction lies in the
generated group. Thus the special fibre too is connected reductive
with the indicated split torus and root groups.

The field Bruhat cover uses boundedly many root and torus factors.
At integral places lift a residue Bruhat decomposition and use the
formula for $K_1$. These bounds depend only on the model. Concatenate
the finitely many possible word patterns, inserting identity parameters
at unused places. This expresses each restricted product element by
adelic parameters, since the root parameters are almost everywhere
integral and torus parameters are almost everywhere units. Each root
group is a word in simple ones. Conversely any adelic word has these
integrality properties.

The topologies agree since matrix units
topology imposes conditions on both a matrix and its inverse. Insertion at $v$ replaces
$g-1$ by its extension by zero and adds back $1$. The rational diagonal
is discrete, since a rational number integral at every finite place
and of absolute value $<1$ at every archimedean embedding vanishes by
the norm. A discrete subgroup is closed, by taking a neighborhood
whose quotient with itself meets the subgroup only in $1$. This proves
Proposition~\ref{prop:matrix}.\hfill$\square$

\subsection{Measures}\label{sub:generic2-5}

\sectionopening{In this subsection, we verify unimodularity and describe the
invariant measures in~\eqref{eq:weak}.}

All the groups in this discussion are locally compact, second
countable and unimodular. A modular character is trivial on
the simple root groups since conjugation by $h_i(2)$ or $h_i(1/2)$
takes a root element to its fourth power. It is trivial on the center
and on the elementary words $h_i(z)$. For $t\in T$ the power
$t^{\det A}$ is a product of such words and a central element, by
matching its simple-root values with the adjugate of $A$. This works
adelically as well.

Here $\sigma$-finiteness is enough for uniqueness up to scale.
Write $\mathcal G=G(\A)$, $\Gamma=G(E)$ and choose a Borel section
$s$ for $\mathcal G/\Gamma$ from a countable cover by injective charts.
For a nonnegative Borel function $f$ lift $m$ by
\[
 \nu(f)=\int_{X_E}\sum_{\gamma\in\Gamma} f(s(x)\gamma)\,dm(x).
\]
This is left invariant and $\sigma$-finite by decomposing the section
over finite-measure sets and translating. Let $dg$ be Haar measure
and choose $h>0$ integrable for both measures, by weighting a common
countable finite-measure partition. Evaluating
$\iint h(x)f(y^{-1}x)\,dy\,d\nu(x)$ in the two orders gives
$\nu(h)\int f\,dg=\nu(f)\int h\,dg$ by unimodularity.

This proves the assertion on injective charts. Consequently rational
automorphisms preserving the data of the quotient transport $m$ to
a scalar multiple. Translations are strongly continuous on $L^2$ by
density of compactly supported continuous functions and uniform
convergence on compact sets for their translates.

\subsection{The two tests on a cyclic vector}\label{sub:generic2-6}

\sectionopening{In this subsection, we reduce each weak containment in
Section~\ref{sec:problem} to approximation of one diagonal coefficient.}

In Lemma~\ref{lem:oneapprox}, $\sigma$ denotes $\rho_Y$
in~\eqref{eq:weak} with $(Y,\mu)=(X_E,m)$ (automorphic weak support)
or $(Y,\mu)=(L,dg)$ (temperedness); the total masses may differ.

\begin{lemma}\label{lem:oneapprox}
Let $\pi$ be irreducible unitary with a unit $I$-fixed
vector $\xi$. For either comparison action $\sigma$,
$\pi\prec\sigma$ is equivalent to the following condition.
For every compact $Q\subset L$ and $\eps>0$ there is one
unit vector $u\in H_\sigma^I$ with
\[
 \sup_{g\in Q}
 \left|\ip{\xi}{\pi(g)\xi}-\ip{u}{\sigma(g)u}\right|<\eps .
\]
In that case for each finite list $h_i$ of arbitrary vectors
and each such $Q,\eps$ one can choose a list $u_i\in H_\sigma$
with all $\ip{h_i}{\pi(g)h_j}$ approximated within $\eps$
on $Q$ by $\ip{u_i}{\sigma(g)u_j}$.
\end{lemma}
\begin{proof}
The span of the translates of $\xi$ is dense by irreducibility,
so the single-vector condition gives the last assertion.
First take $h_i=\sum_a c_{ia}\pi(x_a)\xi$ and use the same
linear combinations of $\sigma(x_a)u$, choosing precision on
the compact union of the $x_a^{-1}Qx_b$ after fixing the
coefficients. The resulting errors are at most the chosen
precision times $\sum_{a,b}|c_{ia}c_{jb}|$. For general vectors
use norm approximation first, which controls the coefficient
errors uniformly by unitarity. In particular one obtains the
finite-sum criterion in~\eqref{eq:weak}.

Conversely assume that this criterion holds. Write $\phi(g)=\ip{\xi}{\pi(g)\xi}$.
Apply the approximation on $I(Q\cup\{1\})I$, then average
at $i^{-1}gj$ independently in $i,j\in I$. This leaves
$\phi$ unchanged and replaces each approximating vector by
its orthogonal projection to $I$-invariants. At $g=1$ their
total squared norm tends to $1$. Dividing by this total
places $\phi$ in the closed convex hull of the set $S$ of
unit $I$-fixed diagonals of $\sigma$.

Use the countable product of closed unit disks indexed by
$I\backslash L/I$. Coordinatewise convergence is uniform on
compact sets because the cells are open. Normalized positive
definite functions in this product form a compact convex
set, by their finite matrix inequalities. In it $\phi$ is
extreme: if $\phi=t\phi_1+(1-t)\phi_2$, $0<t<1$,
the form with entries $t\phi_1(x^{-1}y)$ on the translates
$\pi(x)\xi,\pi(y)\xi$ is positive and dominated by the Gram
form. It descends through all linear relations by
Cauchy--Schwarz and gives a bounded positive contraction
commuting with $\pi$. Such a contraction is scalar since
its spectral subspaces are invariant. Its value on $\xi$
forces the scalar to be $t$, proving $\phi_1=\phi_2=\phi$.

If $\phi$ lay outside the closure of $S$, that compact
closure could be covered by finitely many closed half spaces
missing $\phi$. Indeed at each point use a differing real
or imaginary coordinate, with a strictly intermediate
threshold, and take a finite subcover by their interiors.
For convex combinations converging to $\phi$, assign the
terms to these sets and group them. Pass to a subsequence
on which the group weights and all normalized group averages
converge, omitting groups with limiting weight zero.
Every surviving average lies in its closed half space and
the limiting convex combination equals $\phi$, contradicting
extremality. This proves the required approximation.
\end{proof}

\section{The finite sign space}\label{sec:sign}

\sectionopening{In this section, we relate the Whittaker functional
in~\eqref{eq:whit} to the sign character of the finite Hecke algebra.}

\subsection{Hecke conventions}\label{sub:generic3-1}

\sectionopening{In this subsection, we fix the normalization of the Iwahori
Hecke algebra used in Theorem~\ref{th:criterion}.}

Use convolution with $\vol(I)=1$. Write
\[
  \HH=C_c(I\backslash L/I),\quad T_w=\one_{I\dot wI},\quad N_w=q^{-\ell(w)/2}T_w,\quad t_\mu=\mu(\vpi),\quad \mu\in Y_T=X^*.
\] The action of a function is
its integral against the representation. We use the following precise
parts of Haines, Kottwitz and Prasad \cite{HKP}. Their group is split
connected reductive over a $p$-adic field, their $I$ reduces to the
chosen positive Borel, and their uniformizer convention is ours.

Proposition~\ref{prop:matrix} supplies the integral structure.
Sections 1.1--1.3, pp.~1--2, and Section 7.1 through the relations
following Lemma 7.2.1, pp.~19--20, give the basis $T_w$ and the rules, due to Iwahori and Matsumoto \cite{IM65},
\begin{equation}\label{eq:IM}
 T_wT_s=\begin{cases}T_{ws}&\ell(ws)>\ell(w),\\
 qT_{ws}+(q-1)T_w&\ell(ws)<\ell(w),\end{cases}
 \qquad T_wT_\omega=T_{w\omega}\quad(\ell(\omega)=0).
\end{equation}
Here $s$ is any affine simple reflection. Left rules follow by
$T_w^*=T_{w^{-1}}$. The affine arrangement is taken one irreducible
component at a time as in their Section 7. The simple-root calculations
apply unchanged in a product, since the other components commute with
these root groups. A length-zero element preserves the generating root
groups of $I$ as a set and normalizes $T(\OO)$. Integrating the rules
gives $\vol(I\dot w I)=q^{\ell(w)}$ by a reduced word. In particular
$\{N_w\}_{w\in\W}$ is an orthonormal basis of $L^2(I\backslash L/I)$.

Use the affine root $(\beta,j)$ for $x_\beta(\fp^j)$, positive when
$j>0$ or $j=0$ and $\beta>0$. Its function on the apartment is
$j-\beta(x)$, so the base alcove is in the negative chamber.
Translations add $\ip{\beta}{\mu}$ to $j$. The simple affine roots
$a_s$ are $(\alpha_i,0)$ and $(-\theta,1)$ for the highest root
$\theta$ on each component. Counting separating walls gives
\[
 \ell(ws)>\ell(w)\ \Longleftrightarrow\ wa_s>0,\qquad
 \ell(t_\mu)=\sum_{\beta>0}|\ip{\beta}{\mu}|.
\]
For $a_s=(\beta,j)$ the cosets in $I\dot s I/I$ are
$x_\beta(\vpi^j c)\dot s I$ as $c$ ranges over lifts of $k$.
They are distinct by conjugating to the opposite root and applying
the factorization of $I$ above, and the mass is $q$.
The set $I\cup I\dot s I$ is a subgroup by~\eqref{eq:IM} and
positivity of convolution. Its mean on $I$-fixed vectors is
$(1+T_s)/(q+1)$.

Put $R=\C[Y_T]$ with monomials $X^\mu$. Use the Bernstein embedding \cite{Lu89}
$\Theta:R\hookrightarrow\HH$ with $\Theta_\mu=N_{t_\mu}$ for
dominant $\mu$ (all simple pairings nonnegative), extended by
differences. Lemma 1.7.1 and Remark 1.7.2 of \cite{HKP}, p.~4,
and (1.15.2) and Lemma 2.1.1, p.~9, give
\begin{equation}\label{eq:bern}
 \HH=\bigoplus_{a\in W}R T_a,\qquad
 T_s f=(sf)T_s+(q-1)\frac{f-sf}{1-X^{-\alpha_i^\vee}},
 \qquad R^W\subset Z(\HH),
\end{equation}
where $s=s_i$ is finite and we suppress $\Theta$. Quotients here
are Laurent polynomials by the finite geometric sum on each monomial.
The reverse spanning order follows by solving the same relation for
$fT_s$.

Write $P_W(u)=\sum_{a\in W}u^{\ell(a)}$. The projections onto
the finite sign and the $K$-fixed vectors are
\begin{equation}\label{eq:proj}
 \sg=\frac{\sum_{a\in W}(-q)^{-\ell(a)}T_a}{P_W(q^{-1})},
 \qquad e_+=\frac{\sum_{a\in W}T_a}{P_W(q)} .
\end{equation}
Pairing $a,sa$ in the numerators gives eigenvalues $-1,q$ respectively,
and on the corresponding eigenspaces the numerators act by their
denominators. Both elements are self-adjoint. The second is averaging
over $K$ by the residue Bruhat decomposition. For a vector
$\xi\in H_\sigma^I$ we will repeatedly use
\begin{equation}\label{eq:cell}
 \ip{\xi}{\sigma(N_w)\xi}
     =q^{\ell(w)/2}\ip{\xi}{\sigma(g)\xi},\qquad g\in I\dot wI .
\end{equation}

\subsection{Smooth vectors}\label{sub:generic3-2}

\sectionopening{In this subsection, we prove the simplicity and dimension
bound for the Iwahori fixed space in Lemma~\ref{lem:smooth}.}

\begin{lemma}\label{lem:smooth}
If $\pi$ is irreducible unitary with $V_I=H^I\ne0$, it is strongly
continuous, $V_I$ is a simple $\HH$-module of dimension at most $|W|$,
$H^\infty=\spanC\pi(L)V_I$, and $H^J$ is finite-dimensional for every
principal congruence subgroup $J$ of $K$ (compare \cite{Bor76}).
\end{lemma}
\begin{proof}
A nonzero fixed vector is cyclic. Its translates are smooth, and
unitarity extends continuity from their span to its completion.
For any nonzero $v\in V_I$ the vectors $P_I\pi(g)v$, with $P_I$ the
$I$-average, span densely in $V_I$. They equal $q^{-\ell(w)}T_wv$
on the cell of $w$. Thus the action there is topologically irreducible.

The center $Z(\HH)$ acts by scalars, since the spectral projections of the
real and imaginary parts of a central operator commute with the action.
Each generator $f$ of the finitely generated Laurent ring satisfies
the monic polynomial $\prod_{a\in W}(Z-af)$ over $R^W$.
Reducing powers makes $\HH$ finite over $R^W$, so the dense cyclic
span is finite-dimensional and closed. A common eigenvector of $R$
now generates $V_I$ by the finite $T_a$ alone using the reverse
spanning order. This proves the dimension bound.

Take $J$ the kernel of reduction modulo $\fp^m$ in $K$, $m\ge1$.
The vectors $P_J\pi(i\dot w)v$ for $i\in I$, $v\in V_I$ span
densely in $H^J$, and each average is a finite linear combination
of translates because the vector is smooth. If $wa_s$ has level
at most $-m$, put $y=ws$. Then $ya_s=-wa_s$ has level at least
$m$ and $y$ is shorter. The panel representatives give
\[
 P_J\pi(i\dot y)T_s v=qP_J\pi(i\dot w)v,
\]
since the conjugated root factors lie in $J$, normal in $K$.
We can therefore reduce to elements $w=t_\mu a$ for which
$\ip{\alpha_i}{a^{-1}\mu}>-m$ and
$1-\ip{\theta}{a^{-1}\mu}>-m$ on each component.

The highest
root has strictly positive coefficients there. Indeed a missing
node adjacent to the support would have negative coroot pairing,
so reflection would increase height. Hence the simple pairings are
bounded on both sides. Only finitely many $w$ remain modulo central
cocharacters, which act by scalars by irreducibility. Since $J\backslash I$
is finite, the span is closed. Taking all $m$ proves the lemma.
\end{proof}

\subsection{Conductor and sign}\label{sub:generic3-3}

\sectionopening{In this subsection, we normalize the conductors of the simple
root characters and prove Lemma~\ref{lem:sign}.}

\begin{lemma}\label{lem:sign}
Let $\pi$ be an irreducible unitary representation of $L$ with
nonzero $I$-fixed vectors, generic as in~\eqref{eq:whit}. There is
an automorphism $\tau$ of $L$ induced by a rational automorphism
preserving the adelic quotient such that $\sigma=\pi\circ\tau$ has
$V_-(\sigma)\ne0$. If $\pi\prec\rho$ then also $\sigma\prec\rho$.
Conversely an irreducible unitary representation with a nonzero
finite sign vector is generic (compare Barbasch and Moy \cite{BM94}).
\end{lemma}
\begin{proof}
Choose $h\in H^\infty$ with $\Lambda(h)\ne0$. Then
$x_i(\fp^m)$ fixes $h$ for $m\gg0$, so $\psi_i$ has open
kernel and is continuous. Its values have finite order because
every element of $F$ has an integer multiple by a power of the
residue characteristic in that kernel. Put
$b_i=\max\{b\in\Z:\psi_i|_{\fp^{b}}\ne1\}$.
Choose a weight $\lambda_0$ in each occurring coset modulo the root
lattice. On weight $\lambda_0+\sum_i n_i\alpha_i$ act by
$\vpi^{\sum b_i n_i}$.

Diagonal conjugation $d$ scales the simple
positive parameters by $\vpi^{b_i}$ and the negative parameters
inversely. It preserves the torus and defines an automorphism over
$E$ even if it is outer on local points. Put
$\tau=d\circ\Ad(n_{w_0})$ for the longest element $w_0$.
By change of variables and the measure comparison above,
$\rho\circ\tau$ and $\lambda\circ\tau$ are unitarily equivalent to
$\rho$ and $\lambda$.

The scaling translates the root filtration by a vector with simple
pairings $b_i$. It maps the base alcove to an alcove since all
root pairings are integral. The affine Weyl group is transitive on
alcoves by reflecting across successive walls on a generic segment.
Thus $d(I)$ is conjugate to $I$ in $L$, by matching the integral
torus and all the positive affine root groups, which generate $I$.
Consequently $\sigma^I\ne0$. On $\sigma$ the form is equivariant
under $U^-$, with characters trivial on nonsimple groups and, on each
simple negative group, trivial on $\fp$ and nontrivial on $\OO$.
The signs in the Weyl conjugation do not affect this assertion.

Write $F_w(v)=\Lambda(\sigma(\dot w)v)$ for $v\in H_\sigma^I$.
Suppose $F_1=0$. Then $F_\omega=0$ whenever $\ell(\omega)=0$. For $x=ws$ with $\ell(x)>\ell(w)$, if $x^{-1}(\alpha_i,0)<0$
then $x_{-\alpha_i}(\OO)$ fixes $\sigma(\dot x)v$ and equivariance
gives $F_x(v)=0$. Otherwise all $x^{-1}(\alpha_i,0)>0$.
Write $wa_s=(\beta,j)>0$. Since $x^{-1}wa_s=-a_s$, $\beta\not>0$:
otherwise $x^{-1}(\beta,0)$ would be positive
as a nonnegative sum of simple images, and adding $j\ge0$
preserves positivity. Hence $\beta<0$, $j\ge1$, so the $q$ conjugated
panel factors are in the character kernel.

This gives
$F_w(T_s v)=qF_x(v)$ and finishes the induction. But
$L=U^-(F)\dot{\W} I$ by opposite Iwasawa followed by reduction
in $K$ and opposite Bruhat. Lemma~\ref{lem:smooth} contradicts
nonvanishing of $\Lambda$. Finally $(1+T_{s_i})v$ is fixed by the
panel group containing $x_{-\alpha_i}(\OO)$, so $F_1(T_{s_i}v)=-F_1(v)$.
Expanding~\eqref{eq:proj} gives $F_1(\sg v)=F_1(v)$. This proves
existence of sign without taking a Hilbert limit inside $\Lambda$.

For the converse apply Chan and Savin \cite[Corollary 2.6, p.~9]{CS}
to $H^\infty$, which is smooth and algebraically generated by its
$I$-fixed vectors by Lemma~\ref{lem:smooth}. Their group is split
reductive over a $p$-adic field. Choose their positive unipotent
to be our $U^-$, so their opposite Iwahori is $I$, and use a common
simple character of conductor $\fp$ as on pp.~5--7. Such an additive
character exists by extending a nontrivial character of $k$ to
$F/\fp$, successively extending along the finite groups
$\fp^{-j}/\fp$ by taking roots in the unit circle.

The corollary
identifies the sign space with the quotient by the span of
$\sigma(u)v-\psi(u)v$. A nonzero linear functional on the quotient,
transported by $n_{w_0}$, gives~\eqref{eq:whit}. Only the image of the
finite alternating sum in that corollary is needed. Its normalization
as a projection is~\eqref{eq:proj}. The inverse uniformizer convention
in their Bernstein coordinates does not enter this finite projection.
The original sign criterion is credited to Barbasch and Moy \cite{BM94} in
\cite[pp.~2, 9]{CS}.
\end{proof}

\section{From one coefficient to regular support}\label{sec:weak}

\sectionopening{In this section, we prove Theorem~\ref{th:criterion} by
comparing a cyclic matrix coefficient with coefficients of the regular
representation.}

\begin{lemma}\label{lem:one}
Let $\sigma$ be a unitary representation with a cyclic unit $I$-fixed vector $\xi$.
If for every $\eps>0$,
\[
 |\ip{\xi}{\sigma(N_w)\xi}|\le C_\eps e^{\eps\ell(w)}
                  \qquad(w\in\W),
\]
then $\sigma\prec\lambda$.
\end{lemma}
\begin{proof}
For a self-adjoint $b\in\HH$ the expansion $b^{*n}=\sum_w c_{n,w}N_w$
has at most $O_b((1+n)^{\operatorname{rank}Y_T})$ terms, all of length
at most $C_b n$. Indeed write the finitely many initial elements as
words in simple and length-zero factors. The multiplication rule
only retains or appends the next letter.

The possible translation
parts therefore have size $O_b(n)$ in a fixed $W$-invariant norm,
including the central directions, which length alone does not bound.
For $n=2^j$, $j\ge1$, successive Cauchy--Schwarz inequalities give
\begin{align*}
 |\ip{\xi}{\sigma(b)\xi}|^n
 &\le \ip{\xi}{\sigma(b^{*n})\xi}\\
 &\le C_\eps e^{\eps C_b n}
    \#\{w:c_{n,w}\ne0\}^{1/2}\,\norm{b^{*n}}_2,\\
 \norm{b^{*n}}_2&=\norm{\lambda(b)^n\one_I}_2
                    \le\norm{\lambda(b)}^n .
\end{align*}
Take roots, then let $\eps\to0$. This power argument is
related to the cyclic coefficient method of Cowling, Haagerup and
Howe \cite[Theorem 1, p.~98]{CHH}. Their $L^{2+\eps}$ hypothesis on
the coefficient itself would cause a problem for noncompact center.

We spell out the passage to~\eqref{eq:weak}. For finitely many $g$
the tuple of $\xi$-coefficients belongs to the closed convex hull of
the tuples for unit $I$-fixed vectors of $\lambda$. Otherwise take
a real linear separator, represented by a self-adjoint $b$ obtained
from $\one_I*\delta_g*\one_I$ and their adjoints. On the $I$-fixed
space replace $b$ by $b+c\one_I$ with $c\ge\norm{\lambda(b)}$.
The regular operator is now positive and its norm is the supremum
of the shifted regular forms on the fixed space, contradicting the
power bound just proved. Undo the shift. A compact set meets finitely
many open double cosets. Absorb the square roots of the convex
weights into the regular vectors to obtain~\eqref{eq:weak} for $\xi$.

For $\sum_i a_i\sigma(g_i)\xi$ use the same linear combination
of translates of every approximant on $\bigcup_{i,j}g_i^{-1}Qg_j$.
The error grows by at most $(\sum_i|a_i|)^2$. Finally the uniform
distance of two diagonals is bounded by
$(\norm{h}+\norm{h'})\norm{h-h'}$. This last cyclic extension works
for any comparison action.
\end{proof}

\begin{lemma}[Uniform regular bound]\label{lem:reg}
Put $l_0=|\Phi^+|$. For all $w\in\W$,
\begin{equation}\label{eq:sharp}
 \norm{\lambda(N_w)}\le (1+\ell(w))^{l_0}q^{l_0/2}.
\end{equation}
\end{lemma}
\begin{proof}
Use the normalized induction of the trivial torus character in the
compact realization, $f(bx)=\delta_B(b)^{1/2}f(x)$, where
$\delta_B(t_\mu)=q^{-\sum_{\beta>0}\ip{\beta}{\mu}}$. Write
$A_w f(x)=\int N_w(g)f(xg)\,dg$ on the $I$-fixed space.
This normalization gives a unitary group action for probability
Haar on $K$. Indeed $L=BK$ by the Iwasawa decomposition in
\cite[Sections 1.2--1.5, pp.~2--3]{HKP}. Haar integration is
$\int_K\int_B F(bk)\,db\,dk$ up to scalar, by $B/(B\cap K)=L/K$
and the left Haar measure on $B$. The function $\int_B F(bx)\,db$
transforms by $\delta_B$, by the determinant on $U$. Taking
$F=\one_K |f|^2/\vol_B(B\cap K)$ realizes $|f|^2$ in this form.
Right invariance of group integration proves the assertion.

Residue Bruhat cells indexed by $a\in W$ give orthogonal indicator
coordinates on $K$. For $a_s=(\beta,j)$ the panel rule, as in
\cite[Lemma 7.2.1, pp.~19--20]{HKP}, gives
\[
 q^{1/2}(A_s f)(n_a)=
 \begin{cases}
 q f(n_a\dot s)& a\beta>0,\\
 f(n_a\dot s)+(q-1)f(n_a)& a\beta<0 .
 \end{cases}
\]
In the first case the conjugated root factors lie in $U$. In the
second the nonzero residue parameters move to the opposite root
modulo $I$ by the rank-one panel identity, and that root maps to
$U$. Here $f(n_a\dot s)$ is a positive multiple of the coordinate
indexed by $a r_s$, with $r_s$ the finite part of $s$. In the
orthonormal basis the off-diagonal entries of the pair are both
$1$: they are positive, equal by self-adjointness, and have
product $1$ by~\eqref{eq:IM}. The diagonal entries are unchanged,
equal to $q^{1/2}-q^{-1/2}$ at $a\beta<0$ and zero otherwise.
Length-zero matrices are permutations in this basis, by monomiality,
positivity and unitarity.

Consider the matrix product for a reduced expression
$w=s_1\cdots s_m\omega$, $\ell(\omega)=0$. Let $p_j$ be the image of
$s_1\cdots s_{j-1}$ in $W$, and write
$a_{s_j}=(\beta_j,b_j)$. All $\gamma_j=p_j\beta_j$ lie in
$u\Phi^+$ for a single $u\in W$. In fact the successive walls
separate the initial and final alcoves. The affine function obtained
by applying $s_1\cdots s_{j-1}$ to $a_{s_j}$ is positive on the first alcove
and negative on the
last, so $\gamma_j$ is positive on the displacement from an interior
point of the first to one of the last. Perturb that displacement
to be regular and choose its chamber.

Fix the first index in the matrix product. At step $j$ a current index $a$
either changes to $a r_{s_j}$ or stays at $a$, the latter possible
only for $a\beta_j<0$. Track the finite element $a p_j^{-1}u$.
A change leaves this element unchanged. A stay multiplies it on
the right by the reflection of $u^{-1}\gamma_j>0$, whose image
under the tracked element is negative. Thus its finite length
strictly decreases. For this last fact a minimal gallery from the
base finite chamber to the inverse image chamber crosses the
corresponding wall. Reflecting the remaining portion back and
deleting that crossing shortens the gallery to the reflected
chamber.

There are consequently at most $l_0$ stays. A subset of
at most $l_0$ steps determines a path from its initial index, and
also determines it backwards from its ending column. Hence every
sum over either matrix index is at most
\[
   \sum_{j\le l_0}\binom mj q^{j/2}
       \le (1+m)^{l_0}q^{l_0/2},
\]
since the subsets inject into length-$l_0$ lists of indices padded
by zeros. Cauchy--Schwarz gives this bound for $\norm{A_w}$.

We transfer the estimate without any extra field-dependent factor (compare Herz \cite{Her70}).
Inversion carries the regular action to right translation. Take
the $n$-th convolution power $b$ of $N_w^**N_w$ for $n$ a power of
two. It is nonnegative and self-adjoint. The positive function
$F_0(b_0 k)=\delta_B(b_0)^{1/2}$ has compact-model norm one.
Consequently
\[
 \int_L b(g) F_0(xg)\,dg\le
       [K:I]^{1/2}\norm{A_w}^{2n} F_0(x).
\]
On $K$ this is the bound by the norm of evaluation on a right
$I$-coset. Left $B$-covariance extends it. For the symmetric kernel
$J(x,y)=b(x^{-1}y)$ with this bound $C F_0(x)$ we have
\[
 \left|\int J(x,y)f(y)\,dy\right|^2
       \le C F_0(x)\int J(x,y)|f(y)|^2/F_0(y)\,dy .
\]
Integration and symmetry give operator norm at most $C$. Thus
$\norm{\lambda(N_w)}^{2n}\le[K:I]^{1/2}\norm{A_w}^{2n}$.
Taking roots proves~\eqref{eq:sharp}.

In fact $\norm{\lambda(N_w)}=\norm{A_w}$. To see the reverse
inequality, in the full cocharacter lattice take boxes $D_n$ of side
$2n+1$ about $n^2\eta$, with $\eta$ strictly antidominant (zero for
a torus). For the orthonormal compact basis map
\[
 J_n e_a=|D_n|^{-1/2}\sum_{\mu\in D_n}N_{a^{-1}t_\mu}
                                   \ \in L^2(L).
\]
These are isometries. For $s=t_\tau r_s$ the new index after left
multiplication is $(a r_s)^{-1}t_{\mu+a r_s\tau}$. Descent on
the box is decided by $j-(a\beta)(\mu+x)<0$ for $x$ fixed inside
the base alcove, eventually equivalent to $a\beta<0$. Left
multiplication by a length-zero $t_\zeta p$ gives the new finite
index $a p^{-1}$ in the compact basis and a shift by $a p^{-1}\zeta$.

This agrees with the column permutation of $A_{t_\zeta p}$.
For any fixed translate $D_n'$ of $D_n$, the squared norm of the difference of the
normalized sums is $|D_n\triangle D_n'|/|D_n|\to0$.
Thus $\lambda(N_w)J_n-J_n A_w$ tends to zero in operator norm
for each generator and hence by telescoping for every fixed word.
This gives equality.

Both powers in~\eqref{eq:sharp} are sharp on the full regular space
when $l_0>0$. Fix a strictly dominant integral $\mu$. Repeat a
reduced expression for $t_\mu$ exactly $n$ times, taking $\mu$
in the coroot lattice to omit length-zero factors. Lengths add
and each copy has identity finite part. Each simple root appears
among the $\gamma_j$ of each copy, by the crossings in its direction.
Use $u=1$ in the path argument. For initial index $w_0$ select $l_0$ distinct
copies in increasing order. For a fixed reduced word
$w_0=s_{i_1}\cdots s_{i_{l_0}}$ stay once in the $k$-th selected copy
at a fixed occurrence of $\gamma_j=\alpha_{i_k}$ and change everywhere
else.

This is allowed because $w_0 s_{i_1}\cdots s_{i_{k-1}}$
sends $\alpha_{i_k}$ negative. All paths end in column $1$.
Nonnegativity gives for $n\ge l_0$
\[
 \norm{\lambda(N_{t_{n\mu}})}\ge
 \binom n{l_0}(q^{1/2}-q^{-1/2})^{l_0}
 \ge (n/(2l_0))^{l_0} q^{l_0/2}.
\]
This lower estimate concerns the full regular norm; it gives no
lower bound on the compression to sign.

We record for later use a decomposition of dominant translations.
Choose positive integral multiples $\nu_i$ of the fundamental
coweights in the coroot lattice. Every dominant $\mu$ is
$\delta+\sum_i n_i\nu_i+z$ with $z$ central, $0\le n_i\le\ell(t_\mu)$
and $\delta$ in a fixed finite set of dominant elements. Divide the
simple pairings $\ip{\alpha_i}\mu$ by the positive integers
$\ip{\alpha_i}{\nu_i}$, and let $n_i$ be the quotients. Then
$\mu-\sum_in_i\nu_i$ is dominant, with simple pairings equal to the
remainders. Modulo the center it ranges over the finitely many
dominant elements with these bounded pairings, and $\delta$ is the
chosen representative of its class. The bound on $n_i$ follows from
$n_i\le\ip{\alpha_i}\mu\le\ell(t_\mu)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:criterion}]
First assume the subexponential version with constants allowed
to depend on the unit vector. For each unit $f\in V_-(\rho)$
apply~\eqref{eq:cell} and Lemma~\ref{lem:one} to the
subrepresentation generated by $f$. Its weak containment in
the regular action gives
\[
       |\ip f{\rho(N_w)f}|\le\|\lambda(N_w)\|.
\]
Indeed integrate the approximating diagonals over the
double coset and include $1$ in the compact set,
so their total squared norm tends to $1$. By
Lemma~\ref{lem:reg} this gives the polynomial bound uniformly
in $f$, without an irreducibility assertion.

Now find $\sigma$ by
Lemma~\ref{lem:sign}, and take a unit finite sign vector $\xi$.
Lemma~\ref{lem:signtransfer} transfers the bound to $\xi$.
Indeed, for the normalization in~\eqref{eq:proj},
\[
             \|\sg\|_1^2=\left(\frac{|W|}{P_W(q^{-1})}\right)^2 .
\]
Use~\eqref{eq:cell} and Lemma~\ref{lem:one}, applied to the cyclic
vector $\xi$ of the irreducible $\sigma=\pi\circ\tau$. Undo the twisting
automorphism by transporting Haar measure: a topological automorphism
scales Haar measure, so the regular representation composed with it is
equivalent to the regular representation.

Conversely assume Problem~\ref{prob} has an affirmative answer.
If $V_-(\rho)=0$ there is nothing to prove. Form the closed convex
hull $\mathcal C$ of the unit sign diagonals $g\mapsto\ip f{\rho(g)f}$
($f\in V_-(\rho)$, $\norm f=1$) of $\rho$ in the topology
of coordinatewise convergence on $I\backslash L/I$. It is compact
in a countable product of closed unit disks, and convergence there
is uniform on compact sets of $L$. For a fixed $g$ and phase maximize
the corresponding real part of evaluation at $g$. In that maximizing
face maximize successively each real and imaginary coordinate in an
enumeration. The nested compact faces intersect in one function $\phi$. A face of a
face is a face, so this one-point intersection is a face, and $\phi$ is
extreme in $\mathcal C$.

It is positive definite. Complete the span of symbols $[x]$ with
Gram matrix $\phi(x^{-1}y)$ after dividing by the null space.
Left translation $\pi_\phi$ has cyclic unit vector $\xi=[1]$ fixed
by $I$. It has sign, since the squared norm of each panel sum plus
$\xi$ is a finite coefficient identity inherited from $\mathcal C$.
It satisfies $\pi_\phi\prec\rho$ by the cyclic extension in
Lemma~\ref{lem:one}.

If a nontrivial commuting orthogonal projection
$P$ exists, both $P\xi,(1-P)\xi$ are nonzero sign vectors. Their
normalized diagonals belong to $\mathcal C$ by the projection of
approximants just proved. Extremality forces both to equal $\phi$.
It follows on every pair of translates of $\xi$ that $P$ has the
same matrix entries as $\norm{P\xi}^2$ times the identity, impossible.
Thus $\pi_\phi$ is irreducible, generic by Lemma~\ref{lem:sign}, and
tempered by the assumption.

For $\pi\prec\lambda$ one has $\norm{\pi(b)}\le\norm{\lambda(b)}$
for $b\in\HH$ by integrating~\eqref{eq:weak} against $b^**b$ and
controlling masses at $1$. Apply this to $\pi_\phi,N_w$ and
Lemma~\ref{lem:reg}. Since the phase and cell were arbitrary the
bound holds for every original sign diagonal. This proves~\eqref{eq:D}
with the stated uniformity.

A stronger consequence, valid under an affirmative answer to
Problem~\ref{prob} and used below, is
\begin{equation}\label{eq:strength}
 \norm{\rho(T\sg)}\le\norm{\lambda(T)}\qquad(T\in\HH).
\end{equation}
Indeed for a unit sign vector $f$, $\norm{\rho(T)f}^2$ is
evaluation of its diagonal against $T^**T$, a continuous linear
functional on the same compact convex set. An extreme maximizer is
again generic and tempered.
\end{proof}

\begin{prop}[Sharpness on sign]\label{prop:sharpsign}
For a nonzero invariant quotient measure in positive rank, both
powers in the necessary bound of Theorem~\ref{th:criterion} are
sharp as $q$ and length vary. More precisely, fix a strictly dominant
$\mu$ in the coroot lattice, $d=|\Phi^+|$, $w_n=w_0t_{n\mu}$. Then
\[
  \sup_{\substack{f\in V_-(\rho)\\\norm f=1}}
      |\ip{f}{\rho(N_{w_n})f}|\gg_\mu n^d q^{d/2}
\]
for all sufficiently large $n$ with threshold independent of $q$.
\end{prop}
\begin{proof}
On the compact model of Lemma~\ref{lem:reg} take
$v_a=(-q^{-1/2})^{\ell(a)}$ in the orthonormal coordinates;
$v$ is finite sign by the two-term matrices, with
$\norm v^2=P_W(q^{-1})\le|W|$. For the translation path from
$a$ to column $b$ with $k$ stays, $k\le\ell(a)-\ell(b)$ since the
image of the full translation in $W$ is trivial. The contribution to
$\ip{v}{A_{t_{n\mu}}v}$ therefore has modulus
$(q^{1/2}-q^{-1/2})^k q^{-(\ell(a)+\ell(b))/2}\le1$.
Paths with $d$ stays all go from $w_0$ to $1$, each contributing
$(-1)^d(1-q^{-1})^d$. There are at least $\binom nd$ by the
preceding proof. At most
$|W|\sum_{k<d}\binom{n\ell(t_\mu)}k=O_\mu(n^{d-1})$ paths remain.
Thus the absolute value is $\gg_\mu n^d$. Every left step building
$w_0$ shortens the translated cell: for $\ell(sa)>\ell(a)$
we have $a^{-1}\alpha_s>0$, and $(a t_{n\mu})^{-1}a_s$ has negative
level. Hence $\ell(w_n)=n\ell(t_\mu)-d$ and~\eqref{eq:IM} multiplies
the sign diagonal by $-q^{1/2}$ at each such step.

For fixed $q,n$, the maps $J_R$ of Lemma~\ref{lem:reg} preserve
finite sign exactly for large $R$, since the shift for each finite
simple generator is zero. The corresponding compactly supported
regular unit sign diagonals therefore approach the displayed lower
bound. Each such test element involves only finitely many translates of
$\one_I$. It is realized exactly in the quotient by replacing
$\one_I$ with the normalized indicator of $IO$ constructed in
Lemma~\ref{lem:interval} below. Use the finite list containing
all cosets used by the vector, by its sign projection and by
$N_{w_n}$ on that vector. The proof there uses freeness and a
relatively compact open $O$ of positive measure, available for
the split case as well by Section~\ref{sec:model}.
\end{proof}

\section{Central characters and the spherical comparison}\label{sec:arthur}

\sectionopening{In this section, we compare the sign criterion in
Section~\ref{sec:weak} with the spherical Arthur condition and consider
singular central characters.}

\subsection{The spherical parameter of a generic representation}\label{sub:generic5-1}

\sectionopening{In this subsection, we show how genericity restricts the
spherical parameter in Theorem~\ref{th:arthursph}.}

For a joint $R$-eigencharacter $\chi:Y_T\to\C^\times$ on $V_I$,
a central Laurent polynomial acts by evaluation at $\chi$ by
Lemma~\ref{lem:smooth}. A central cocharacter acts by a unitary
scalar. For compact $K$ write $h_x=\one_{KxK}/\vol(K)$.
\begin{theorem}\label{th:arthursph}
If $\pi$ is generic, irreducible unitary and has a $K$-fixed vector,
then $\chi(\beta^\vee)\ne q$ for every root $\beta$. If in addition
$\pi\prec\rho$, its character gives a spherical approximate eigenvalue
system for $\rho$. Under the spherical Arthur condition, defined in
the last part of the proof, this implies $\pi\prec\lambda$.
\end{theorem}
The first two assertions are unconditional.

The third
assumes the spherical Arthur condition for the system of
$\pi$ itself, for some representative of $\chi$ in its
Weyl orbit. Under this condition the proof forces $e=h=0$
and hence unitarity of $\chi$. The proof of
Theorem~\ref{th:fulltheorem} does not use the spherical
Arthur condition.

\begin{proof}
First suppose $\pi$ already has sign at this vertex. For $a,b\in\HH$
write
\[
    \sg b e_+= f e_+,\qquad e_+ a\sg=g\sg ,\qquad f,g\in R.
\]
Existence and uniqueness follow from~\eqref{eq:bern} and the
one-dimensional ideals of the finite algebra in~\eqref{eq:proj}.
With $z=X^{-\alpha_i^\vee}$ the left sign relation on $f e_+$ gives
\[
 q\,s f+(q-1)(f-sf)/(1-z)=-f,\qquad
 (q-z)f=(qz-1)sf .
\]
Put $\Delta=\prod_{\beta>0}(1-qX^{-\beta^\vee})$. Since
$s\Delta/\Delta=(q-z)/(z(qz-1))$, one has $s(f/\Delta)=z f/\Delta$.
Thus $w_0(f/\Delta)$ is a Laurent monomial times $f/\Delta$.
The factors of $\Delta$ and $w_0\Delta$ are coprime in the Laurent
polynomial ring.

Indeed binomials split into linear factors in their
primitive direction, nonparallel directions share none, and the two
opposite conditions would require a power to equal both $q$ and
$q^{-1}$. It follows that $\Delta\mid f$. Now
$e_+a\sg b e_+=gf e_+$, and applying $T_s$ on the left gives
$(1-qz)(s(gf)-gf)=0$, hence $gf\in R^W$. If $\chi(\beta^\vee)=q$
for any root, this invariant polynomial vanishes at $\chi$.
But $e_+\HH\sg\HH e_+ V_I\ne0$ by simplicity and the two nonzero
images. This proves the first claim in this case.

Here is the correction when the conductor changes the vertex.
Enlarge the group to $G'=G\rtimes T_{\rm ad}$, where $T_{\rm ad}$
is the split torus of the simple scalings of Lemma~\ref{lem:sign}.
This is split connected reductive since a connected normal unipotent
subgroup projects trivially to the torus and would be normal in $G$.
The same construction over $\OO$ works by the diagonal matrices of
that lemma. Its torus has cocharacters $Y_T\oplus P^\vee$, where
$P^\vee$ consists of the integral simple pairings. A simple root
takes value $\ip{\alpha_i}{\mu}+y_i$ on $(\mu,y)$, and the coroot
is $(\alpha_i^\vee,0)$ by the rank-one subgroup in $G$.

The algebra for $I'=I\rtimes T_{\rm ad}(\OO)$ is graded by the
second valuation $y$, with degree zero equal to $\HH$.
The embedding extends $h(g)$ to $h(g)\one_{T_{\rm ad}(\OO)}(d)$
on pairs $(g,d)$, using unit mass on the integral torus. Integral
scalings preserve every double coset by the rank-one formula for $n_i$,
so convolution agrees. The Bernstein elements for $(\mu,0)$ agree
first for dominant translations, then for differences.

The finite
Weyl group acts trivially on the grading. Multiply the conductor
scaling on the left by an affine Weyl representative of $G$ to
obtain an element $\omega$ of length zero fixing the base alcove.
Its conjugation on $G$ differs from $\tau$ by an inner automorphism,
so $p=T_\omega\sg T_{\omega^{-1}}$ belongs to $\HH$ and acts
nontrivially on $V_I$. In detail, $\tau=d\circ\Ad(n_{w_0})$ need not
preserve $I$, but $\Ad(\omega)$ does, since $\omega$ fixes the base alcove.
Write $\omega=a d$ and set $h=a\,d(n_{w_0})^{-1}\in G(F)$.

Then $\Ad(\omega)=\Ad(h)\circ\tau$, giving
\[
        (\pi\circ\Ad(\omega))(g)
               =\pi(h)(\pi\circ\tau)(g)\pi(h)^{-1}.
\]
Equivalent representations have isomorphic finite sign
spaces, so $V_-(\pi\circ\Ad(\omega))\ne0$. The space
$V_I$ is the same for $\pi$ and $\pi\circ\Ad(\omega)$, and on it a finite
coset sum for $\pi\circ\Ad(\omega)$ is the $\pi$-action of its conjugate
by $\omega$. Hence $p$ acts on $V_I$ as the sign projection of
$\pi\circ\Ad(\omega)$, which is nonzero. There is no need to extend $\pi$ to $G'$.

For $a_0,b_0\in\HH$ use $a=a_0 T_\omega$,
$b=T_{\omega^{-1}}b_0$ in the preceding algebraic calculation in
the larger algebra. Now $gf$ belongs to $R^W$ by degree zero.
The factor $\Delta$ has degree zero, so divides $gf$ already in $R$.
The contradiction follows from $e_+\HH p\HH e_+V_I\ne0$.
Also $R^W$ is central in the enlarged algebra by~\eqref{eq:bern},
so the normalized twist has the same central character.

For $0\ne y\in e_+V_I$ simplicity gives $e_+V_I=e_+\HH e_+y$.
This is a line since the spherical corner acts by central scalars.
By Section 4.1 and (4.5.1), (4.6.1) of \cite[pp.~11--12]{HKP} the scalar for
$h_x$ on the spherical line (the Satake transform \cite{Sat63}) is
\begin{equation}\label{eq:sat}
 a_x=\sum_{yK\subset KxK} F_\chi(y),\qquad
 F_\chi(n t_\mu k_0)=q^{-\ip{\rho_B}{\mu}}\chi(\mu),
 \qquad 2\rho_B=\sum_{\alpha>0}\alpha .
\end{equation}
Indeed $h_x$ is $e_+$ times its central transform, evaluated on
the normalized induced spherical vector at identity in the left
module convention. For a simple coroot $\ip{\rho_B}{\alpha_i^\vee}=1$
since $s_i$ permutes the other positive roots. Thus the Chevalley
factor is $\prod_i(\chi(\alpha_i^\vee)/q)^{\mu_i}$ in the simple
coroot basis. In the split case the same half sum gives the exponent
on the full torus.

Project approximants for a unit spherical vector by $e_+$ as in
Theorem~\ref{th:criterion}. For any finite list of $x$ the sum over
approximants and that list of the squared residuals for $h_x-a_x e_+$
tends to zero, by integrating against the corresponding products
$b^**b$. Their total mass tends to $1$, so some nonzero projected
vector divided by its norm has arbitrarily small simultaneous
residuals. A pointwise $K$-invariant representative is obtained by
averaging a Borel representative over $K$ and putting zero on the
invariant null set of failure of absolute integrability, using
Tonelli on the square. This is the required approximate spectrum,
including its pointwise invariance requirement.

The \emph{spherical Arthur condition} used here, modelled on Arthur's conjectures \cite{Ar89}, asks that for
these systems the simple coroot values be
$u_iq^{d_i/2}$ with $|u_i|=1$ and $d_i\in\Z$, and that in the complex
semisimple dual Lie algebra there be a triple $(h,e,f)$ with
\[
 [h,e]=2e,\qquad [h,f]=-2f,\qquad [e,f]=h ,
\]
where $h$ is toral of simple dual root values $d_i$, and the toral
automorphism scaling the simple generators by $u_i,u_i^{-1}$ fixes
$e,f$. The split condition also requires unitary central values,
automatic here. On the root space of $\gamma=\sum m_i\alpha_i^\vee$
the automorphism acts by $\prod u_i^{m_i}$ by brackets.

If $e\ne0$, a nonzero component gives
$\sum m_i d_i=2$ and $\prod u_i^{m_i}=1$, hence $\chi(\gamma)=q$.
This contradicts the first claim. Thus $e=h=0$ and $\chi$ is unitary
on all cocharacters, since coroots and central cocharacters span
rationally. Every $\Theta_{\nu_i}$ in the proof of Lemma~\ref{lem:reg}
then has all eigenvalues on the unit circle by the orbit polynomial.
In finite dimension its powers grow polynomially by Jordan form.
Use the decomposition of dominant translations there. Each
$w=a t_\mu b$, $\mu$ dominant and $a,b\in W$, is reached with
at most $2\ell(w_0)$ finite simple multiplications, solving
\eqref{eq:IM} at a descent by subtracting a multiple of the
current term. Thus polynomial growth holds on $V_I$. Apply
Lemma~\ref{lem:one}.
\end{proof}

The conclusion about $e$ uses both projections. In general
$V_I\ne0$ does not give a unit $K$-fixed vector to which to apply
the approximation argument.

\subsection{The sign polynomial}\label{sub:generic5-2}

\sectionopening{In this subsection, we compute the projection onto finite
sign in the Bernstein presentation and apply it to the central characters of
Theorem~\ref{th:triple}.}

Write
\[
  \Psi^+=\{\alpha^\vee:\alpha>0\},\qquad \Psi=\pm\Psi^+.
\]
In $\HH\sg=R\sg$, left multiplication by $T_s$ has the formula
\[
 L_s f=-s f+(q-1)(f-sf)/(1-z),\qquad z=X^{-\alpha_i^\vee}.
\]
Since $(1+L_s)f=(q-z)(f-sf)/(1-z)$, the sign vectors in this
module have invariant coefficient. In particular $\sg\HH\sg=R^W\sg$
is commutative. For $u=q^{-1}$ define
\begin{equation}\label{eq:signpoly}
 P_W(u)\sg f\sg=\Lambda_u(f)\sg,\qquad
 \Lambda_u(f)=\sum_{a\in W}(-1)^{\ell(a)}D_a f,\qquad
 D_s f=-u\,s f+(1-u)\frac{f-sf}{1-z}.
\end{equation}
Here $D_a$ is the product along a reduced expression. This follows
by expanding $\sg$ since $D_s=q^{-1}L_s$. It proves polynomial
dependence on $u$ without a regularity assumption on characters,
and $\Lambda_u(bf)=b\Lambda_u(f)$ for $b\in R^W$.

For the singular case it helps to use an equivalent symmetrization
(compare the spherical formula in \cite[Theorem 5.5.1, p.~15]{HKP} and \cite{Mac71}).
Put
\begin{equation}\label{eq:sym}
 A_q=\prod_{\gamma\in\Psi^+}\frac{1-q X^{-\gamma}}{1-X^{-\gamma}},
 \qquad C_q(f)=\sum_{a\in W}a(A_q f),\qquad
 \sg f\sg=\frac{C_q(f)}{P_W(q)}\sg .
\end{equation}
Indeed $A_q(q-z)/(1-z)$ is $s$-invariant, so
$C_q((1+L_s)f)=0$. To see $C_q(1)=P_W(q)$, pair Weyl terms along
each divisor $X^\gamma=1$ by the corresponding reflection on the
left. The reflection fixes the divisor pointwise, and the two
denominators have opposite linear terms in a transverse coordinate.
Other denominators are generically nonzero there.

Each binomial is
square-free in its primitive direction, so cancellation on every
component proves Laurent polynomiality. Along every generic positive
real exponential ray this polynomial is bounded as the ray parameter
increases. Any nonconstant Laurent polynomial has a ray with a unique
maximal exponent of strictly positive growth. The constant is obtained
on a strictly dominant ray, where each Weyl term tends to
$q^{\ell(a)}$. Applying $C_q$ to the coefficient of the sign
projection, using $C_q L_s=-C_q$, now proves~\eqref{eq:sym}.
In particular the quotient has no ambiguity at singular characters.

\begin{theorem}[A local implication at singular characters]\label{th:triple}
Let $\pi$ be irreducible unitary, generic and $I$-spherical.
Suppose its character on $R^W$ is evaluation at $\chi$ as follows.
In a complex semisimple Lie algebra $\mathfrak g$ of root system
$\Psi$ take a compact adjoint form $K_c$ with maximal torus $T_c$
and complexified toral Lie algebra $\mathfrak h$. Suppose
$u_c\in T_c$, $h\in i\operatorname{Lie}(T_c)$, with
\[
 \chi(\gamma)=\gamma(u_c)q^{\gamma(h)/2},\qquad
           \gamma(h)\in\Z\quad(\gamma\in\Psi).
\]
Assume $h$ belongs to a possibly zero triple $(h,e,f)$ as above fixed
by $\Ad(u_c)$.

Then $\pi$ is tempered (compare \cite{KL87}). This additional hypothesis
is on the given central character, even when there is no spherical
vector.
\end{theorem}
\begin{proof}
Use the twist of Lemma~\ref{lem:sign}, which preserves $R^W$ by
the degree-zero argument in Theorem~\ref{th:arthursph}. Take a unit
sign vector $\xi$. For dominant $\mu$, its normalized translation
coefficient is $C_q(X^\mu)(\chi)/P_W(q)$ by~\eqref{eq:sym}.
Write $\bar\mu$ for projection to the rational span of $\Psi$ along
the central subspace. By central unitarity and clearing denominators,
$|\chi(\mu)|=q^{\bar\mu(h)/2}$. We show that all terms of positive
exponential growth vanish after grouping at $\chi$.

Set
\[
 \Psi_0=\{\gamma\in\Psi:\chi(\gamma)=1\},\quad
 \Psi_2=\{\gamma\in\Psi:\chi(\gamma)=q\},\quad
 W_0=\langle s_\gamma:\gamma\in\Psi_0\rangle .
\]
The reflections fix $\chi$ and preserve $\Psi_0$, so it is a root
subsystem. We do not assume $W_0$ is the full stabilizer. For a
coset $W_0w$ let $P=w\Psi^+$, $\nu=w\mu$ and define polynomials on
$\mathfrak h$ by
\[
 D_0=\prod_{\gamma\in P\cap\Psi_0}\gamma,\qquad
 B_2=\prod_{\gamma\in P\cap\Psi_2}\gamma,\qquad
 r_0=\deg D_0,\quad b=\deg B_2.
\]

Evaluate locally by $X^\lambda=\chi(\lambda)e^{\bar\lambda(Y)}$
near $Y=0$ in $\mathfrak h$. Removing the first-order zeros in
the numerator and denominator of the $w$-term leaves a holomorphic
factor $J_P(Y)$ independent of $\mu$. The coset sum is
\begin{equation}\label{eq:alt}
 \frac{\chi(\nu)}{D_0(Y)}\,
 \operatorname{Alt}_{W_0}\big(B_2(Y)J_P(Y)e^{\bar\nu(Y)}\big),
 \quad \operatorname{Alt}_{W_0}=\sum_{a\in W_0}\det(a)a .
\end{equation}
Indeed $D_0$ alternates and the change of variables for $a$ preserves
$\chi$. Each alternating homogeneous term vanishes on every reflection
hyperplane, hence is divisible by $D_0$.

The holomorphic numerator
is likewise divisible, by successive division by distinct linear
forms. Thus only the degree $r_0$ term contributes at zero. It vanishes
if $b>r_0$, and otherwise contributes at most
$C|\chi(\nu)|(1+\norm{\bar\mu})^{r_0}$ by Taylor expansion.
Here $\norm{\bar\mu}\ll 1+\ell(t_\mu)$ by the simple pairings.
We must show, when $\bar\nu(h)>0$ and $b\le r_0$, that
\begin{equation}\label{eq:altzero}
 \operatorname{Alt}_{W_0}(B_2 p)=0
       \qquad\text{for all homogeneous }p\text{ of degree }r_0-b .
\end{equation}

\proofstep{A section without zeros}
Let $J=(Z_{K_c}(u_c)\cap Z_{K_c}(h))^\circ$. Its torus is $T_c$
and its roots are $\Psi_0$, by the simultaneous eigenspaces for
$h,u_c$. It acts on $\bigoplus_{\gamma\in\Psi_2}\mathfrak g_\gamma$,
which contains $e$. Write $\kappa$ for the Killing form and $H_\nu$
for the $\kappa$-dual of $\bar\nu$. On the real Cartan space
$i\operatorname{Lie}(T_c)$ the form is positive definite, being the
sum of the root squares. Dominance of $\nu$ for $P$ implies
$\gamma(H_\nu)\ge0$ for $\gamma\in P$, by the positive proportionality
between the metric dual of a root and its coroot.

For $k_0\in J$, $e'=\Ad(k_0^{-1})e$ belongs to a triple with the
same $h$. If its projection to the root spaces of $P\cap\Psi_2$
vanishes, every component has nonpositive $H_\nu$-degree. Thus
$\operatorname{ad} e'$ preserves the filtration by degrees $\le a$
for every real $a$. On the $h$-weight spaces $\mathfrak g(j)$,
\[
 (\operatorname{ad}e')^j:\mathfrak g(-j)\longrightarrow\mathfrak g(j)
           \quad (j>0)
\]
is an isomorphism. To verify this, in a nonzero module choose a vector
of highest $h$-weight and form its string as in Section~\ref{sec:model}.
The string formula gives the isomorphisms on the string.

The quotient
has diagonalizable $h$, so induction and exactness of the weight
spaces give them on the full module. The filtration now shows that
the sorted $H_\nu$-degrees in the target are componentwise at most
those in the source. This contradicts
\[
 0<\bar\nu(h)=\kappa(H_\nu,h)
  =\sum_{j>0}j\left(
  \operatorname{tr}(\operatorname{ad}H_\nu|_{\mathfrak g(j)})-
  \operatorname{tr}(\operatorname{ad}H_\nu|_{\mathfrak g(-j)})\right).
\]
Thus $b>0$ and the projection of $\Ad(k_0^{-1})e$ transforms on
the right by the inverse torus action and never vanishes. It defines
a nowhere-zero section of the sum of weight line bundles
$\mathcal E=\bigoplus_{\gamma\in P\cap\Psi_2}J\times_{T_c}\mathfrak g_\gamma$
on $J/T_c$, with $(kt,z)\sim(k,\Ad(t)z)$.

\proofstep{Integration of the alternating polynomial}
Project the left Maurer--Cartan form on $J$ to the torus along the
root planes. The projected form $\theta$ is right torus invariant and
is the identity on each vertical generator. Hence $d\theta$ is horizontal and
invariant and descends. Write $\Omega_\lambda=\lambda(d\theta)$
for the resulting two-form. These closed forms extend multiplicatively
to polynomials, and $\Omega_\gamma$ is the curvature of the induced
connection on the line of weight $\gamma$, by the local connection
form $\gamma(\theta)$.

Orient the compact manifold $J/T_c$ by the real root planes for
$P\cap\Psi_0$. It has dimension $2r_0$. At identity $d\theta$
on horizontal vectors is minus the toral projection of their bracket.
It pairs different root planes to zero, and on each plane takes the value of a
nonzero multiple of its coroot, by bracketing opposite root vectors.
Invariance gives
\[
 \int_{J/T_c}\Omega_\lambda^{r_0}
       =c\prod_{\gamma\in P\cap\Psi_0}(\lambda,\gamma),\quad c\ne0 ,
\]
where we use the complex bilinear extension of the real metric
induced by $\kappa$. By polarization the integral
of any degree-$r_0$ polynomial $p_0(\Omega)$ is a fixed nonzero
multiple of $D_0(\partial)p_0$. Alternation multiplies this last
quantity by $|W_0|$ because $D_0$ alternates and the metric is
invariant. The alternation itself is a scalar multiple of $D_0$ by
divisibility, and $D_0(\partial)D_0>0$ in real orthonormal coordinates.
Consequently zero integral implies zero alternation.

In the sum connection on $\mathcal E$ the determinant of curvature
is $B_2(\Omega)$. The section splits off a trivial line. Choose a
Hermitian metric, the flat connection in this trivialization and the
projected connection on the orthogonal complement. The new determinant
is zero. For completeness, join the connections by their affine segment,
with local matrices $A_t$, difference $a$ and curvature
$F_t=dA_t+A_t\wedge A_t$. Expansion gives
$\dot F_t=d_{A_t}a$ and $d_{A_t}F_t=0$. If $\mathcal D_b$ denotes
the symmetric polarization of determinant, then
\[
 \frac{d}{dt}\det F_t=b\,d\,\mathcal D_b(a,F_t,\ldots,F_t).
\]

The form inside $d$ is global by conjugation invariance. The formula
follows for fixed $t_0$ in a local basis independent of $t$ chosen so
that $A_{t_0}=0$ at the point. The covariant differential there is
the ordinary one.
Integrating in $t$ shows that $B_2(\Omega)$ is exact. Since $p(\Omega)$
is closed, Stokes gives zero integral for $B_2(\Omega)p(\Omega)$.
This proves~\eqref{eq:altzero}.

It follows from~\eqref{eq:alt} that the sign coefficient grows at
most polynomially in the dominant length. For any finite simple $s$,
\begin{equation}\label{eq:peel}
 \sg N_{sw}\sg=
 \begin{cases}
  -q^{-1/2}\sg N_w\sg &\ell(sw)>\ell(w),\\
  -q^{1/2}\sg N_w\sg &\ell(sw)<\ell(w)
 \end{cases}
\end{equation}
by~\eqref{eq:IM}, and likewise on the right. Thus a bound on
$t_\mu$ gives the corresponding bound on $a t_\mu b$ with a factor of at most $q^{\ell(w_0)}$.
Apply Lemma~\ref{lem:one} and undo the twist.
\end{proof}

The proof allows a nonzero triple in the absence of a spherical vector.
Its hypothesis does not follow merely from having an infinitesimal
character or from the eigenvalue criterion~\eqref{eq:sat} for other
representations. The next argument assumes the spherical condition but
requires no triple at the Iwahori central character.

\subsection{Changing the vertex and two small types}\label{sub:generic5-3}

\sectionopening{In this subsection, we determine when a change of
hyperspecial vertex permits the application of Theorem~\ref{th:arthursph},
and treat the remaining characters in types $A_1$ and $A_2$.}

\begin{prop}\label{prop:small}
For an irreducible generic unitary representation with $I$-fixed
vectors, a hyperspecial fixed vector exists after an adjoint scaling
if and only if no coroot takes the value $q$ at $\chi$. For irreducible
types $A_1,A_2$, on the complementary locus $\chi(\gamma)=q$ for
some $\gamma$, such a representation is always tempered, without automorphic
hypotheses.
Consequently for these two types the spherical Arthur condition on
the automorphic approximate spectrum suffices for Problem~\ref{prob}.
\end{prop}
\begin{proof}
Necessity is Theorem~\ref{th:arthursph} and its invariance under
changing the vertex.

For sufficiency place the representation in
finite sign position. Work in the enlarged algebra of that proof.
Take $a=(0,\rho^\vee)$, with all simple pairings of $\rho^\vee$ equal
to one, and put
\[
 F=X^a\Delta,\qquad B'=X^{-a}\prod_{\gamma\in\Psi^+}(1-qX^\gamma),
 \qquad Z=FB'\in R^W .
\]
Here $s(X^a)=z X^a$ in the enlarged lattice.
The displayed mixed sign equation there gives $\sg F e_+=F e_+$.
Similarly $e_+B'\sg=B'\sg$, since
$(z-q)s B'=(1-qz)B'$ by direct substitution in~\eqref{eq:bern}.
For a length-zero element $\omega$ of degree $\rho^\vee$ we obtain
\[
 Z\sg=(F T_{\omega^{-1}})(T_\omega e_+ T_{\omega^{-1}})
                         (T_\omega B')\sg .
\]

Each parenthesized factor has degree zero. Thus $Z(\chi)\ne0$
forces a vector fixed by the indicated translate of $K$. The scaling
may be taken rational using our $\vpi$, with local inner factors
giving equivalent representations. The spherical eigenvalue criterion
therefore applies without changing the automorphic weak support.

If a coroot takes the value $q$ in type $A_1$, only the term reversing
that root in~\eqref{eq:sym} survives, and the character in that term
has modulus at most one on the dominant cone. For $A_2$, the
involution on $R^W$ is inversion and conjugation of coefficients by
\cite[Lemma 3.1.1, p.~10]{HKP}. Here inversion is the linear map of that lemma and coefficient
conjugation fixes each $\Theta_\mu$ by its real definition. Hence
$\chi$ and $\overline\chi^{-1}$ are Weyl conjugate. Indeed invariant Laurent
polynomials separate finite orbits by interpolation on their union
using monomials and then averaging over $W$.

Write $\chi(e_i-e_j)=z_i/z_j$ with $\prod |z_i|=1$.
Then $\{z_i\}=\{c/\bar z_i\}$ with $|c|=1$. If a ratio is $q$,
the logarithmic moduli in base $q$ are $a,0,-a$ after reordering,
with $a>0$. The unique entry of unit modulus forces $c=1$, so the
extreme phases agree. Either $a=1/2$ and $z_1/z_3=q$, or $a=1$
and the two consecutive ratios are both $q$. There are no singular
denominators, since the ratio moduli are $q^{\pm a},q^{\pm2a}\ne1$. In~\eqref{eq:sym}, $\nu=w\bar\mu$ is decreasing in the
order defined by $w\Psi^+$. A surviving term must avoid each positive
root in that order with value $q$.

Hence $\nu_1\le\nu_3$ in the
first case and $\nu_1\le\nu_2\le\nu_3$ in the second. In both cases
$|\chi(w\mu)|=q^{a(\nu_1-\nu_3)}\le1$. This formula also holds with
split center by clearing lattice denominators: for instance, for the
adjoint form, $|\chi(\mu)|^3=|\chi(3\mu)|$. The fixed coefficients
in the sum are bounded. Equations~\eqref{eq:cell}, \eqref{eq:peel}
and Lemma~\ref{lem:one} finish the proof.
\end{proof}

\begin{remark}
In type $A_3$ consider formally the four entries
$(q^{1/2+s},q^{1/2-s},q^{-1/2+s},q^{-1/2-s})$, $0<s<1/2$.
Inverse conjugation preserves the multiset. There are ratios $q$
for $(1,3)$ and $(2,4)$, yet the order $3,1,4,2$ avoids both
forbidden roots and its first two exponents sum to $2s>0$.
These entries form the supercuspidal support of
$\nu^{s}\mathrm{St}_2\times\nu^{-s}\mathrm{St}_2$ of $\GL_4(F)$. That
representation is irreducible, unitary and generic, being a
complementary pair over the square-integrable $\mathrm{St}_2$
\cite[Section 2.1, p.~5]{BH} (see also \cite{Ta}). It has Iwahori fixed vectors by
\cite[Section 4.3.6, p.~45]{We}, since its support consists
of unramified characters.

The inducing factors are the two
segments centred at $s$ and $-s$. Their central characters
are nonunitary, so the factors are not square integrable
and the irreducible product is nontempered by
\cite[Sections 2.3.6--2.3.7, pp.~27--28]{We}.
We can see the failure directly in the convention
of~\eqref{eq:weak}. Take a unit sign vector, which exists
by Section~\ref{sec:sign}. Its central parameter is the given
support by the normalized induction calculation in
Subsection~\ref{subsec:localmultiset}. Put $\mu=(1,1,0,0)$.
The nonzero terms of~\eqref{eq:sym} at $X^{n\mu}$ are
indexed by the orders with $3$ before $1$ and $4$ before
$2$.

There are no zero denominators. Only $3,1,4,2$ has
first-pair exponent $2s$. The remaining exponents are
$-1$ and $-2s$. Thus the sign diagonal of $\Theta_{n\mu}$
is asymptotic to $c q^{2sn}$ with $c\ne0$. Regular weak
containment would bound it by a polynomial in $n$, by
integrating the approximants against $N_{t_{n\mu}}$ and
using Lemma~\ref{lem:reg}. This disproves the local
assertion of Proposition~\ref{prop:small} in type $A_3$.
Theorem~\ref{th:fulltheorem} excludes such a representation
from the specified weak support.
\end{remark}

\section{Sign ascent and the deep Hecke estimate}\label{sec:tower}\label{sub:generic6-1}\label{part:generic2}

\sectionopening{In this section, we formulate the hypotheses of
Section~\ref{sec:cancel}. Under sign ascent the residue degrees in our
construction run through a fixed arithmetic progression, with arbitrarily
large ramification index.}

This reduction is independent of the spherical Arthur condition. Let $G$ be a
Chevalley group of positive rank with
no component of type $A_1$. Its cocharacter lattice is the coroot
lattice. For every Chevalley model, including rank one and products,
the adelic quotient has a unique invariant probability. The volume
theorem of Borel \cite[Theorems 5.6(i) and 5.8, pp.~21--22]{Bo}
applies to a connected linear group over a number field on the common
kernel of all character moduli. Here all algebraic characters are
trivial, since the root groups generate and the additive group has
no nontrivial algebraic multiplicative character. Inversion reconciles
the two quotient conventions. Write $\rho_{E,v}$ for its local
translation action.

\begin{definition}
Let $\Sigma(G,E,v)$ consist of the characters $\chi:Y_T\to\C^\times$
such that for every $b\in R^W$,
\begin{equation}\label{eq:support}
 |b(\chi)|\le \norm{\rho_{E,v}(\Theta(b)\sg)} .
\end{equation}
If $\rho_{E,v}(\sg)=0$ then $\Sigma(G,E,v)=\emptyset$. The norm is on
the full Hilbert space and equals the norm on the sign space.
\end{definition}

\begin{lemma}[Detecting the norm]\label{lem:norm}
For every $b\in R^W$ the right side of~\eqref{eq:support} is attained
on the left by some $\chi\in\Sigma$ if the sign space is nonzero.
Each $\chi\in\Sigma$ admits a sequence of unit sign vectors on which
all $\Theta(b)$ act asymptotically by $b(\chi)$.
\end{lemma}
\begin{proof}
On the sign space these operators form a unital commutative
$*$-algebra by~\eqref{eq:signpoly}. Here and below the same notation
denotes integrated operators. For a positive operator $A$,
$\norm{A x}^2\le\norm A\ip{x}{Ax}$ by positive-form
Cauchy--Schwarz.

Hence its norm is the supremum of its unit forms,
and a sequence maximizing them is approximate at the norm, by
applying the inequality to $\norm A-A$. Start with $A=b^*b$.
In the quotient of bounded sequences of vectors by those tending
to zero along a free ultrafilter, the limiting inner product makes
this sequence a unit eigenvector. The eigenspace reduces every member
of the algebra, since all commute with each other and their adjoints.
One can take its completion. Repeat with the real and imaginary parts
of each of a countable spanning list of invariant polynomials, shifted
by a constant to be positive.

Each finite step gives simultaneous
approximate eigenvectors back in the original space. Approximate any
chosen vector by a sequence class, and then take an index where all
the finitely many errors and the norm are within tolerance.
A diagonal choice gives simultaneous approximate eigenvalues on the
whole list while retaining the first eigenvalue $\norm b^2$ for
$b^*b$. Products and linear combinations on the sequence show that
these values form a character of $R^W$ satisfying~\eqref{eq:support}.

If $\mathfrak m$ is the kernel of this character, then
$\mathfrak m R\ne R$ since averaging over $W$ would put $1$ in
$\mathfrak m$. The quotient is finite-dimensional by the orbit
polynomials. A maximal ideal in it gives a finite field extension
of $\C$, necessarily $\C$, hence an evaluation on Laurent monomials
as required. Conversely~\eqref{eq:support} extends evaluation
continuously to the operator closure. For a finite list $b_i$ put
$A=\sum_i (b_i-b_i(\chi))^*(b_i-b_i(\chi))$ on the sign space.
If $A\ge c>0$ as forms, it would have an
inverse in the closure by a geometric series applied to
$1-A/\norm A$. This contradicts its value zero. Taking increasing
finite lists gives the sequence.
\end{proof}

\begin{hyp}[Sign ascent]\label{hyp:asc}
For this group there exists $N_0$ such that for every cyclic
extension $E'/E$ of odd prime degree $l>N_0$ in which $v$ has a
unique prolongation $w$ and all places of $E$ over $l$ split
completely, one has
\[
  \chi\in\Sigma(G,E,v)\quad\Longrightarrow\quad
       \chi^{f(w/v)}\in\Sigma(G,E',w).
\]
Here $f(w/v)$ is the residue degree. The assertion is uniform in
the bottom field.
\end{hyp}

Theorem~\ref{th:cyclicall} proves sign ascent.
Fix a free ultrafilter on the positive integers. Let $\rho^\natural$
act coordinatewise on bounded sequences modulo those of norm tending
to zero along the ultrafilter, with inner product the ultralimit.
No joint continuity on this space is assumed. The definition of
sign there uses invariance by each $i\in I$ and the finite panel
sums. The cyclic span in the next statement is algebraic.

\begin{hyp}[Deep Hecke estimate]\label{hyp:deep}
There exists an integer $N\ge0$ such that for every rational prime
$p$, integer $d\ge0$ and affine Weyl element $w$, there exist
$c,Q_0$ such that for each integer $Q\ge Q_0$ there is $r_0(Q)$
with the following property. For every number field $E'$ and
place $u\mid p$ of norm $Q$ and absolute ramification index
$\ge r_0(Q)$, put $\sigma=\rho_{E',u}^\natural$. If
$\xi\in V_-(\sigma)$ and
$\dim((\spanC\sigma(G(E'_u))\xi)^I)\le d$, then
\begin{equation}\label{eq:deep}
 Q^{\ell(w)/2}|\ip{\xi}{\sigma(g)\xi}|
               \le c Q^N\norm{\xi}^2\qquad(g\in I\dot w I).
\end{equation}
\end{hyp}

\begin{lemma}\label{lem:dim}
Hypothesis~\ref{hyp:deep} with $d=|W|$ and just
$w=t_\mu$ for dominant $\mu$ gives
\begin{equation}\label{eq:scalarseq}
 |\Lambda_{Q^{-1}}(X^\mu)(\eta)|\le |W|c_\mu Q^N
 \qquad(\eta\in\Sigma(G,E',u))
\end{equation}
under the indicated thresholds. Here $p$ is fixed.
\end{lemma}
\begin{proof}
Use the sequence of Lemma~\ref{lem:norm} to form $\xi$. In the
sequence quotient, the Hecke action on the classes of sequences
of actual $I$-fixed vectors is well defined by the finite coset sums.
Thus $\xi$ is a unit eigenvector for every invariant polynomial and
is sign.

If a finite combination of translates of $\xi$ is $I$-fixed,
each translate in that expression has finite $I$-orbit, since the
intersection of $I$ with a conjugate is open of finite index.
Averaging over the finite orbits therefore puts the combination
in $\HH\xi=R\xi$. Each lattice basis monomial satisfies its degree
$|W|$ orbit polynomial with scalar coefficients there, with invertible
constant term. Reducing both positive and negative powers
proves finite dimensionality. In fact $\sg\HH\sg=R^W\sg$ gives
$\sg\HH\xi=\C\xi$.

Every submodule of $\HH\xi$ is reducing
because the adjoint of each Hecke operator again belongs
to the algebra, also on the sequence space. Its orthogonal
projection therefore acts on $\C\xi$ by zero or one and
hence does so on all of $\HH\xi$ by cyclicity. Thus this
module is simple. A simultaneous eigenvector for $R$ generates
it by the finite $T_a$ alone, as in Lemma~\ref{lem:smooth},
giving the stated $|W|$ bound. Apply~\eqref{eq:deep}, \eqref{eq:cell} and
\eqref{eq:signpoly}, using $P_W(Q^{-1})\le |W|$. This argument
does not identify all pointwise fixed vectors in the sequence
quotient with classes of fixed sequences.
\end{proof}

\proofstep{The extension construction}
We use cyclic extensions to obtain the
progression of residue degrees in Lemma~\ref{lem:tower}.

\begin{lemma}\label{lem:tower}
Assume Hypothesis~\ref{hyp:asc}. Fix $E,v$, $q=\abs{k_v}$ and
$\chi\in\Sigma(G,E,v)$. There exists $M>0$ such that for
$m=1+Mj$, $j\ge1$, and any prescribed $R_0$, there is an extension
with place $u$ over $v$ of norm $q^m$, absolute ramification index
$\ge R_0$ and sign character $\chi^m$.
\end{lemma}
\begin{proof}
We first construct cyclic degree $l$ steps for an odd prime $l\nmid q$.
At the selected place one may require inertia degree $l$, or, when
$l\mid q-1$, total ramification. All primes over $l$ will split.
Put $K'=E(\zeta_l)$, $\Delta_l=\operatorname{Gal}(K'/E)$ with
cyclotomic character $\omega_l$, and choose a prime $a$ over $v$.

This cyclotomic extension is unramified at $v$, since the $l$-th
roots of unity lift uniquely from a finite residue extension by
simple-root lifting. Its decomposition group there acts through
powers of the $q$-power map, with $\omega_l$ equal to the corresponding
power of $q$ modulo $l$.

Choose $c\in\OO_{K'}$ congruent to $1$ modulo $l^3$ and congruent to
$1$ modulo each of the other primes over $v$, and at $a$ choose a generator of the residue
multiplicative group for the inert step or valuation one for the
ramified step. The latter choice is a congruence modulo $a^2$,
so these choices are simultaneous by the Chinese remainder theorem.
Set
\[
 b=\prod_{\sigma\in\Delta_l}\sigma(c)^{[\omega_l(\sigma)^{-1}]}
\]
with positive integer representatives modulo $l$. For the inert
step its residue at $a$, modulo $l$-th powers, is the class of the
generator raised to the order of the decomposition group. This
follows termwise from the Frobenius action.

The order divides $l-1$
and $l$ divides the residue field order minus one. In the ramified
case the decomposition group is trivial and $b$ has valuation one
using representative $[1]=1$. Hence $K'(\sqrt[l]{b})/K'$ has degree
$l$ and the required local behavior. Indeed for a nonpower residue
the splitting field of its radical over the residue field has
nontrivial Galois group contained in the $l$-th roots of unity, so
has degree $l$, and the polynomial is separable. In the second case
the root has valuation $1/l$. At places over $l$, $b\equiv1\bmod l^3$
is an $l$-th power by Newton iteration starting at $1$,
since the valuation of the initial error exceeds twice the valuation of
the derivative, and Taylor expansion at least doubles the excess at each step.

Reindexing gives $\tau(b)\equiv b^{\omega_l(\tau)}$ modulo $l$-th
powers. Each $\tau$ extends by taking the radical to a scalar in
$K'$ times that power of the radical. It commutes with the generator
multiplying the radical by $\zeta_l$, by the same cyclotomic exponent.
Thus the whole group is a central extension of a cyclic group and
is abelian. Factoring out its prime-to-$l$ part gives a cyclic
degree $l$ field over $E$. The local conditions descend since
$[K':E]$ is prime to $l$ and the kernel of order $l$ survives.

Now take $M=(N_0+q+2)!$, so every prime factor of $m$ exceeds
$N_0+q+2$. Choose one factor $d$ and take an inert degree $d$
step. Every prime $l$ dividing $1+q+\cdots+q^{d-1}$ has
$\operatorname{ord}_l(q)=d$. Indeed the only other possibility is
$q\equiv1\bmod l$, forcing $l=d$ and $d\mid q-1$, which is impossible.
Thus $l>d$ and $l\mid q^d-1$. Take arbitrarily many totally ramified
steps of degree $l$ at this fixed norm $q^d$. Finally take inert
steps for the remaining factors of $m$, counted with multiplicity.
The ramified steps keep the character and the inert ones raise it
to their degrees by Hypothesis~\ref{hyp:asc}. This proves the lemma.
\end{proof}

\section{Cancellation along dominant rays}\label{sec:cancel}

\sectionopening{In this section, we deduce the fixed-place
estimate~\eqref{eq:D} from Hypotheses~\ref{hyp:asc} and~\ref{hyp:deep} by
cancellation along dominant rays.}

\begin{lemma}\label{lem:compress}
Let $\sigma$ be a continuous unitary representation of $L$ on $H_\sigma$. Let
$w_0$ be the longest element of $W$, so that $\ell(a)\le\ell(w_0)=|\Phi^+|$
for $a\in W$.

\textup{(i)} Suppose that $C,D\ge0$ satisfy
\begin{equation}\label{eq:compresshyp}
 \norm{\sigma(\Theta_\mu\sg)}\le C(1+\ell(t_\mu))^D
\end{equation}
for every dominant $\mu\in Y_T$. Then for all $w\in\W$, $g\in I\dot wI$
and $f\in V_-(\sigma)$,
\begin{equation}\label{eq:compressD}
 q^{\ell(w)/2}|\ip f{\sigma(g)f}|
   \le Cq^{\ell(w_0)}(1+2\ell(w_0))^D(1+\ell(w))^D\norm f^2 ,
\end{equation}
that is,~\eqref{eq:D} holds for $\sigma$ with the constants
$Cq^{\ell(w_0)}(1+2\ell(w_0))^D$ and $D$.

\textup{(ii)} Let $\nu_i$ and the finite set $\Delta$ of dominant
elements be as in the last paragraph of the proof of
Lemma~\ref{lem:reg}, and put $c_\Delta=\max_{\delta\in\Delta}\ell(t_\delta)/2$.
If~\eqref{eq:compresshyp} holds for every $\nu=\sum_i n_i\nu_i$ with
all $n_i\in\Z_{\ge0}$, then it holds for every dominant $\mu\in Y_T$
with $C$ replaced by $Cq^{c_\Delta}$ and the same $D$.
\end{lemma}

\begin{proof}
\proofstep{The projection}
Pairing $a$ and $sa$ in~\eqref{eq:proj} gives $T_s\sg=\sg T_s=-\sg$
for every finite simple $s$. By~\eqref{eq:IM} along a reduced word,
$T_a\sg=(-1)^{\ell(a)}\sg$ for $a\in W$, hence $\sg^2=\sg$; also
$\sg^*=\sg$. Thus $\sigma(\sg)$ is an orthogonal projection and
$\norm{\sigma(\sg)}\le1$. For $f\in V_-(\sigma)$ the definition gives
$\sigma(T_s)f=-f$, hence $\sigma(T_a)f=(-1)^{\ell(a)}f$ and, by~\eqref{eq:proj},
$\sigma(\sg)f=P_W(q^{-1})^{-1}\sum_{a\in W}q^{-\ell(a)}f=f$. Consequently
\begin{equation}\label{eq:compresssg}
 \ip f{\sigma(N_w)f}=\ip f{\sigma(\sg N_w\sg)f}\qquad(w\in\W,\ f\in V_-(\sigma)).
\end{equation}

\proofstep{Decomposition}
Write $w=t_\lambda c$ with $\lambda\in Y_T$, $c\in W$. The closed dominant
cone is a fundamental domain for $W$ on $Y_T\otimes\R$ \cite[Chapter~1]{Hu90}, so $\lambda=a\mu$
with $a\in W$ and $\mu$ dominant. In $\W=Y_T\rtimes W$ we have
$t_{a\mu}=at_\mu a^{-1}$, hence
\[
 w=a\,t_\mu\,b,\qquad b=a^{-1}c\in W .
\]

\proofstep{Peeling}
Let $a=s_1\cdots s_k$ and $b=s_1'\cdots s_m'$ be reduced words in finite
simple reflections, so $k=\ell(a)$ and $m=\ell(b)$. Applying~\eqref{eq:peel}
to $s_1$ and $s_2\cdots s_k t_\mu b$, then to $s_2$, and so on, and then the
right-hand version of~\eqref{eq:peel} to $s_m'$, $s_{m-1}'$, \dots, gives
\[
 \sg N_w\sg=\epsilon\,q^{e/2}\,\sg N_{t_\mu}\sg,
 \qquad \epsilon=\pm1,\quad e\in\Z,\quad |e|\le k+m\le 2\ell(w_0).
\]
Each step contributes a factor $-q^{\pm1/2}$, whether or not lengths add.

\proofstep{Normalization}
For dominant $\mu$, $\Theta_\mu=N_{t_\mu}=q^{-\ell(t_\mu)/2}T_{t_\mu}$
(Section~\ref{sub:generic3-1}). Hence
\[
 \norm{\sigma(\sg N_w\sg)}\le q^{\ell(w_0)}\norm{\sigma(\sg)}\,
 \norm{\sigma(\Theta_\mu\sg)}\le q^{\ell(w_0)}\norm{\sigma(\Theta_\mu\sg)} .
\]

\proofstep{Lengths}
For $x,y\in\W$, $I\dot x\dot yI\subset I\dot xI\cdot I\dot yI$, and the right
side is a union of at most $q^{\ell(x)}q^{\ell(y)}$ left $I$-cosets since
$\vol(I\dot xI)=q^{\ell(x)}$. Hence $\ell(xy)\le\ell(x)+\ell(y)$. Applied to
$t_\mu=a^{-1}wb^{-1}$ with $a^{-1},b^{-1}\in W$,
\[
 \ell(t_\mu)\le\ell(w)+2\ell(w_0),\qquad
 1+\ell(t_\mu)\le(1+2\ell(w_0))(1+\ell(w)) .
\]

\proofstep{Conclusion of \textup{(i)}}
Let $g\in I\dot wI$ and $f\in V_-(\sigma)\subset H_\sigma^I$.
By~\eqref{eq:cell}, \eqref{eq:compresssg}, the two preceding steps
and~\eqref{eq:compresshyp},
\[
 q^{\ell(w)/2}|\ip f{\sigma(g)f}|=|\ip f{\sigma(\sg N_w\sg)f}|
 \le q^{\ell(w_0)}C(1+\ell(t_\mu))^D\norm f^2 ,
\]
and the length comparison gives~\eqref{eq:compressD}.

\proofstep{Proof of \textup{(ii)}}
Let $\mu$ be dominant. By Lemma~\ref{lem:reg},
$\mu=\delta+\nu+z$ with $\delta\in\Delta$, $\nu=\sum_in_i\nu_i$,
$n_i\in\Z_{\ge0}$, and $z$ central. All three are dominant, and
$\Theta:R\to\HH$ is an algebra homomorphism with $R$ commutative, so
$\Theta_\mu=\Theta_\delta\Theta_z\Theta_\nu$. Since
$\ip\beta z=0$ for all roots, $\ell(t_z)=0$; a length-zero element
normalizes $I$ (Section~\ref{sub:generic3-1}), so
$\Theta_z=T_{t_z}=\one_{\dot t_zI}=\delta_{\dot t_z}*\one_I$ and
$\sigma(\Theta_zh)=\sigma(\dot t_z)\sigma(h)$ for $h\in\HH$, with
$\sigma(\dot t_z)$ unitary. Also
$\norm{\sigma(\Theta_\delta)}\le\norm{N_{t_\delta}}_{L^1}
 =q^{-\ell(t_\delta)/2}\vol(I\dot t_\delta I)=q^{\ell(t_\delta)/2}\le q^{c_\Delta}$.
Hence
\[
 \norm{\sigma(\Theta_\mu\sg)}\le q^{c_\Delta}\norm{\sigma(\Theta_\nu\sg)}
 \le Cq^{c_\Delta}(1+\ell(t_\nu))^D .
\]
Finally $\ell(t_\mu)=\sum_{\beta>0}\ip\beta\mu=\ell(t_\delta)+\ell(t_\nu)+\ell(t_z)\ge\ell(t_\nu)$,
since $\mu$, $\delta$, $\nu$ and $z$ are dominant.
\end{proof}

\begin{theorem}\label{th:slow}
Let the model have positive rank and no component of type $A_1$, as in
Section~\ref{sec:tower}. Under Hypotheses~\ref{hyp:asc} and~\ref{hyp:deep}, at each fixed
$(E,v)$ one has, with constants independent of the dominant $\mu$,
\begin{equation}\label{eq:slow}
 \norm{\rho_{E,v}(\Theta_\mu\sg)}
       \le C(1+\ell(t_\mu))^{r|W|}.
\end{equation}
In particular~\eqref{eq:D} and Problem~\ref{prob} follow for this
group. The estimate also holds under weaker conditions given in the proof.
\end{theorem}
\begin{proof}
Write $d_0=|W|$, fix $\chi\in\Sigma(G,E,v)$, and choose $M$ as in
Lemma~\ref{lem:tower}.

For all $j\ge0$ set $m=1+Mj$ and
\[
 A_j(P)=\Lambda_{q^{-m}}(P)(\chi^m)\qquad(P\in R).
\]
For each fixed $P$, $A_j(P)$ is a finite sum of geometric sequences
with nonzero bases, by~\eqref{eq:signpoly}. Moreover
$A_j(bP)=b(\chi^m)A_j(P)$ for invariant $b$. For every fixed dominant
$\mu$ and all sufficiently large $j$,
\begin{equation}\label{eq:event}
             |A_j(X^\mu)|\le C_\mu q^{mN}.
\end{equation}
Indeed first let $q^m$ exceed the threshold for this translation
in Lemma~\ref{lem:dim}, then use Lemma~\ref{lem:tower} with the
resulting depth. The auxiliary field can vary with $\mu$ because
the left side has already been expressed on the original lattice.
The argument requires no uniform bound on $C_\mu$.

\proofstep{Sparse blocks}
Choose a lattice basis $b_1,\ldots,b_r$ and a strictly dominant
$\delta$ such that the elements $\gamma_0=\delta$ and
$\gamma_i=\delta+b_i$ are dominant. Put
\[
 \mathcal F=\left\{\sum_{i=0}^{r}n_i\gamma_i:0\le n_i<d_0\right\}.
\]
The monomials with exponents in $\mathcal F$ generate $R$ over $R^W$,
since each generator has a degree $d_0$ orbit polynomial with
invertible constant coefficient, and the $\gamma_i$ generate the
lattice as a group. Use the $r$ dominant rays $\nu_i$ of
Lemma~\ref{lem:reg}. For each $\mu\in\mathcal F$ and $\nu=\nu_i$
a weaker estimate than~\eqref{eq:event} suffices.

Assume that for arbitrarily large positive integers $B$ there exist
$\eta_B\ge0$ with $\eta_B/B\to0$ and constants $C_B$ such that
\begin{equation}\label{eq:block}
 |A_j(X^{\mu+k\nu})|\le C_B q^{m\eta_B}
           \quad (B\le k<B+d_0)
\end{equation}
for all sufficiently large $j$ depending on the block. This follows
from~\eqref{eq:event} with $\eta_B=N$, taking a maximum over a finite
block.

Put $z_a=\chi(a\nu)$ for $a\in W$, and split the roots with
multiplicity. Write
\[
 Q_m(Z)=\prod_{|z_a|\le1}(Z-z_a^m),\quad
 d_+=\#\{a:|z_a|>1\},\quad
 h_k(j)=A_j\big(X^{\mu+k\nu}Q_m(X^\nu)\big).
\]
The polynomial $\prod_a(Z-X^{a\nu})$ has invariant coefficients and
vanishes at $X^\nu$. Multiplying by $X^{\mu+k\nu}$ and evaluating
under $A_j$ specializes those coefficients at $\chi^m$. Thus for
the forward shift $S$ in $k$ we have
\[
       \prod_{|z_a|>1}(1-z_a^{-m}S)h_k(j)=0.
\]
If $d_+=0$ then $h_0(j)=0$. Otherwise let $b=\min_{|z_a|>1}|z_a|$.
Solve this recurrence for $h_k(j)$ in terms of $h_{k+l}(j)$,
$1\le l\le d_+$, with coefficients of magnitude at most
$\binom{d_+}{l}b^{-ml}$. The bound below is on the sum over paths of the
products of these coefficients, not on each product.

Start at zero and expand until each index first reaches $B$.
There are finitely many paths of at most $B$ steps. Their coefficient
products are bounded by $2^{d_0B}b^{-mB}$, since the increments
sum to at least $B$. The last indices are at most $B+d_+-1$ and
$Q_m$ adds at most $d_0-d_+$ with sum of absolute coefficients at
most $2^{d_0}$. Thus~\eqref{eq:block} gives
\[
          |h_0(j)|\ll_B (b^{-B}q^{\eta_B})^m .
\]
The value $h_0(j)$ is also a fixed finite sum $\sum_{i=1}^t c_i y_i^j$
with distinct nonzero bases after combining equal ones.

If the sum
is nonempty choose a single $B$ making
$(b^{-B}q^{\eta_B})^M<\min |y_i|$. Apply the inverse Vandermonde matrix
$(y_i^l)_{0\le l<t,\,1\le i\le t}^{-1}$ to $t$ consecutive values.
The resulting bounds on $c_i y_i^j$ force all $c_i=0$ as $j$ increases.
Even arbitrarily late runs of unbounded length in~\eqref{eq:block}
suffice. At $j=0$ we have proved, using the module generators and
invariant linearity,
\begin{equation}\label{eq:ann}
       A_0(P Q_1(X^\nu))=0 \qquad(P\in R).
\end{equation}
No division by differences of the $z_a$ occurs.

\proofstep{From scalar identities to operator norms}
For each such $\chi$ let $\xi_\chi$ be the class of its unit-vector
sequence from Lemma~\ref{lem:norm} at the original place. It gives
an ordinary Hilbert-space calculation on the finite-dimensional
Hecke span as in Lemma~\ref{lem:dim}. Put $A=\Theta(Q_1(X^\nu))$.
Write $\sg A^*=\sg\Theta(P)$ by reverse spanning order.
By~\eqref{eq:signpoly} and~\eqref{eq:ann},
\[
 \norm{A\xi_\chi}^2
 =\ip{\xi_\chi}{\sg A^*A\sg\,\xi_\chi}
 =A_0(P Q_1(X^\nu))/P_W(q^{-1})=0.
\]

This annihilator holds on $R\xi_\chi$ by commutativity. For a
sequence of vectors $v_n$ satisfying a monic recurrence of degree
$d\le d_0$ with roots $|z|\le1$, multiply $\sum_{n\ge0}v_n t^n$
by $\prod(1-zt)$. The resulting polynomial of degree $<d$ has
coefficients bounded by $2^d\max_{n<d}\norm{v_n}$. The inverse
denominator has coefficients bounded by $\binom{n+d-1}{d-1}$ for
$d>0$. Degree zero forces the zero sequence. Thus
\[
 \norm{v_n}\le C_{d_0}(1+n)^{d_0}\max_{0\le j<d_0}\norm{v_j}.
\]
Apply this successively in the $r$ directions to
$\Theta_{\delta'+\sum_i n_i\nu_i}\xi_\chi$, where $\delta'$ ranges
over the bounded remainder set of Lemma~\ref{lem:reg}.

The finitely
many initial norms are uniformly bounded by $q^{\ell(t_\lambda)/2}$
at their respective exponents $\lambda$, by the coset sum.
This gives~\eqref{eq:slow} on all $\xi_\chi$ with uniform constants.
To obtain the full operator norm, apply Lemma~\ref{lem:norm} to
$\sg\Theta_\mu^*\Theta_\mu\sg\in R^W\sg$. Its value at a maximizing
character equals $\norm{\Theta_\mu\xi_\chi}^2$. For zero sign space
the bound is automatic. Lemma~\ref{lem:compress}\textup{(i)},
applied to $\sigma=\rho_{E,v}$ with~\eqref{eq:slow}, gives~\eqref{eq:D},
and Theorem~\ref{th:criterion} finishes the proof.
\end{proof}

\begin{remark}
A one-sided bound at each selected multiple $B\nu$
suffices in place of a block. If along the lifted spectrum
$\norm{\Theta_{B\nu}\sg}\le C_B Q^{\eta_B}$, multiply on the left by
$\Theta_{\mu+l\nu}$ for $0\le l<d_0$. The extra factor is bounded
by $Q^{\ell(t_{\mu+l\nu})/2}$ with exponent independent of $B$.
Compress and use~\eqref{eq:signpoly} to obtain~\eqref{eq:block}.
One cannot make that multiplication starting from an estimate only
on $\sg\Theta_{B\nu}\sg$.
\end{remark}

\subsection{Two finite matrix inequalities at one place}\label{subsec:matrix}

\sectionopening{In this subsection, we express the spectral radius condition
for each dominant ray by the two matrix inequalities in~\eqref{eq:lmi}.}

The argument at a fixed place requires no arithmetic transfer and applies
also to the split models with their center. Use $\Sigma$
from~\eqref{eq:support} for the action $\rho$ and retain the cyclic spaces
$V_\chi$. In particular
$\HH\xi_\chi=R\xi_\chi$ is finite dimensional, since the orbit
polynomials of the basis monomials have scalar coefficients on this
space and nonzero constant terms. The argument of
Lemma~\ref{lem:norm} applies verbatim using~\eqref{eq:signpoly}.
For $\sg b\sg$ write $[\sg b\sg]_\chi$ for its scalar evaluation
on $\xi_\chi$.

Choose a positive integral multiple $\nu$ of each fundamental
coweight in the rational coroot span which belongs to $Y_T$.
Use the distinct elements of its orbit, and put
\[
    p_\nu(X)=\prod_{\eta\in W\nu}(X-\chi(\eta))
              =X^d+\sum_{j=0}^{d-1} c_j X^j,\qquad d=|W\nu| .
\]
The coefficients are values of invariant polynomials on the torus.
On $\C^d$ put
\[
 C e_j=e_{j+1}\ (0\le j<d-1),\qquad
 C e_{d-1}=-\sum_{j<d}c_j e_j,\qquad
 H_{ab}=[\sg\Theta_{a\nu}^*\Theta_{b\nu}\sg]_\chi
                \quad(0\le a,b<d).
\]
Thus $C$ and $H$ are determined by the joint values of finitely
many sign operators for this ray.

\begin{prop}\label{prop:finite}
Problem~\ref{prob} at the given place for the given group is
equivalent to the following condition. For every selected ray and
every joint value arising from $\chi\in\Sigma$, there exists a
Hermitian $d\times d$ matrix $P$ such that, with $h=2d-1$,
\begin{equation}\label{eq:lmi}
       P\ge H,\qquad
       \sum_{j=0}^{h}(-1)^j\binom hj(C^j)^*P C^j\ge0.
\end{equation}
The sizes and the list of operators depend only on the root datum
and chosen ray multiples. The matrices $P$ can vary with the joint
value, without a uniform bound.
\end{prop}
\begin{proof}
Put $T=\Theta_\nu|_{V_\chi}$.

First the problem is equivalent to
$r(T)\le1$ for all these $T$, $r$ the spectral radius. Indeed an
affirmative answer gives~\eqref{eq:strength} and
Lemma~\ref{lem:reg}. For any fixed $b\in\HH$, the norms of
$\Theta_{k\nu} b\xi_\chi$ then grow at most polynomially in $k$,
by applying~\eqref{eq:strength} to $\Theta_{k\nu}b$ and using
the product bound in the regular representation. Take $b\xi_\chi$
to be an eigenvector. Conversely, $p_\nu(T)=0$ by the invariant
coefficients. If all $r(T)\le1$, the minimal
polynomials have degree $\le d$ and all their roots lie in $|z|\le1$.

The terminating numerator argument in the
proof of Theorem~\ref{th:slow} now bounds the powers uniformly in
$\chi$ by a polynomial. In decomposing a dominant cocharacter,
divide its simple root pairings by those of the chosen rays
and take one dominant representative for each attainable tuple of
remainders. The difference left after subtracting the ray multiples
and the representative is central, with unitary translation.
Thus the final argument of that proof gives~\eqref{eq:D} also
in the split case. Empty sign spaces and an empty set of rays
cause no exception.

Let $J e_j=T^j\xi_\chi$. Then $H=J^*J$ and $JC=TJ$ by
$p_\nu(T)=0$. The minimal polynomial of $T$ on the image of $J$
is its minimal polynomial on $V_\chi$, since any annihilator of
$\xi_\chi$ which is a polynomial in $T$ commutes with the whole
$R$-action. Thus the radius condition says exactly that $J$ kills
each generalized eigenspace of $C$ of eigenvalue $|\lambda|>1$.
For necessity use the intertwining and invertibility of
$T-\lambda$ in this case. For sufficiency the image is a quotient
of the sum of the remaining generalized eigenspaces. Equivalently
one can test that $H$ kills $\ker(C-\lambda)^d$ for every such
root of $p_\nu$.

Suppose~\eqref{eq:lmi} holds. On an eigenvector $v$ outside the
disk the second inequality gives
$(1-|\lambda|^2)^h v^*P v\ge0$. The exponent is odd, so
$P\ge H\ge0$ implies $Pv=0$. Continue along any Jordan chain.
At each step $C^j v$ differs from $\lambda^j v$ by vectors
already killed by $P$, so the same conclusion holds. In
particular $J$ kills these chains.

Conversely suppose $J$ kills those generalized eigenspaces.
Choose a direct sum basis separating them, the strictly interior
part $C_0$, and the individual generalized eigenspaces on the
unit circle. Define a positive semidefinite form by blocks in
this basis. Use zero on the outside spaces. On the interior use
\[
         P_0=\sum_{j\ge0}\binom{j+h-1}{h-1}(C_0^j)^*C_0^j .
\]
This converges by the Jordan formula and is positive definite.
For $\mathcal T_0(B)=C_0^* B C_0$, the identity for $(1-x)^{-h}$
gives $(1-\mathcal T_0)^h P_0=1$. On each unit-circle block use
the identity form.

There $C=\lambda+U$, $U^d=0$, so the matrix
entries of $(C^j)^*C^j$ on this block are polynomials in $j$
of degree at most $2d-2$. Their $h$-th difference vanishes. The
resulting form satisfies the second inequality, which is preserved
by congruence when returning to the original basis. Its kernel
lies in $\ker H$. A sufficiently large positive multiple
therefore dominates $H$, by restriction to the orthogonal
complement of that kernel.
\end{proof}

The quantifier over joint values can still be infinite. Bounds for
the norms of the individual entries do not give their simultaneous
values. The proof of
Theorem~\ref{th:fulltheorem} proceeds through the
translation bounds.

\subsection{One finite convolution at the regular norm}\label{subsec:scalar}

\sectionopening{In this subsection, we replace the matrix inequalities of
Proposition~\ref{prop:finite} by a norm comparison for a single convolution
square.}

Eliminating the auxiliary Hermitian matrices $P$ in~\eqref{eq:lmi} gives an
explicit function of $q$ and the group. It may have large support and may
require a smaller compact open subgroup. Its two norms are taken in the
representations of~\eqref{eq:weak}.

\begin{theorem}\label{th:scalar}
For any of our groups of positive semisimple rank at the fixed
place there is a rational-valued compactly supported locally
constant convolution square $h=h_0^**h_0$ such that
\[
      \norm{\lambda(h)}=1,\qquad
      \text{Problem~\ref{prob} holds}\quad\Longleftrightarrow\quad
      \norm{\rho(h)}\le 1 .
\]
For a nonzero quotient measure $\norm{\rho(h)}\ge1$. The
construction below uses one dominant coroot-lattice multiple
$\nu$ on each of the rays above, and one finite simple root.
\end{theorem}

For a polynomial $g$ of assigned degree $s$ write
$g^\#(z)=z^s\overline{g(1/\bar z)}$ and define a Hermitian
matrix of order $s$ by
\begin{equation}\label{eq:schur}
    \sum_{i,j<s} \mathcal B_s(g)_{ij} z^i\bar w^j
      =\frac{g^\#(z)\overline{g^\#(w)}-g(z)\overline{g(w)}}
                   {1-z\bar w}.
\end{equation}
The numerator vanishes formally at $\bar w=1/z$, so the quotient
is polynomial. This is the Schur--Cohn normalization of
Heinig and Rost \cite[Section 10.6, p.~62, (10.6) and
Theorem 10.9]{HR}, where positive definiteness for a monic
polynomial gives the criterion for the open disk. We will need a closed disk with
arbitrary multiplicities.

\begin{lemma}\label{lem:schur}
For $g$ of exact degree $s\ge1$ all roots lie in $|z|\le1$ if
and only if $\mathcal B_{s-k}(g^{(k)})\ge0$ for $0\le k<s$.
\end{lemma}
\begin{proof}
For $z-\alpha$ the kernel is $1-|\alpha|^2$. For a product $ab$
expand the numerator as the one for $a$ multiplied by
$b^\#(z)\overline{b^\#(w)}$ plus the one for $b$ multiplied by
$a(z)\overline{a(w)}$. These multiplications preserve matrix
positivity by congruence. Thus factorization gives positivity
when the roots lie in the disk. So do all derivative roots since
for $|z|>1$ one has $\Re(zg'(z)/g(z))>0$ by the sum over roots.

For the converse induct on $s$, the linear case being immediate.
All roots of $g'$ lie in the disk. On $|z|=1$ evaluating
\eqref{eq:schur} diagonally at $rz$ as $r\to1$ gives
\[
           2\Re(zg'(z)\overline{g(z)})-s|g(z)|^2\ge0,
\]
using $|g^\#(rz)|^2=r^{2s}|g(z/r)|^2$. Consider
$(1-t)g+tz g'$ for $0<t\le1$. Divide out
$(z-\alpha)^{m_\alpha-1}$ for each distinct unit root of
multiplicity $m_\alpha$. The quotient does not vanish on the
circle. At those roots use the first nonzero term of $z g'$,
and elsewhere use the strictly positive real part of
$1-t+tzg'/g$. Its degree is constant, so the number of outside
roots is constant for $0<t\le1$ and is zero at $1$.
Here continuity of the root multiset follows by bounding roots
locally, taking subsequences and comparing limiting factorizations.
Passing to $t=0$ gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:scalar}]
For each chosen ray put
\[
      d=|W\nu|,\quad r=q^{-\ell(t_\nu)/2},\quad L_0=2^d d!,
      \qquad U=r\Theta_\nu=q^{-\ell(t_\nu)}\one_{It_\nu I}.
\]
This is a probability average, and a contraction also on $V_\chi$
by realization on approximate unit vectors. In the commutative
algebra $\sg\HH\sg$ form
\[
  G_{ab}=\sg(U^a)^*U^b\sg \quad(0\le a,b\le d),\qquad
  G_s=(G_{ab})_{a,b<s},\qquad K_s=(G_{a,b+1})_{a,b<s}.
\]
Use $G_s$ through $s=d+1$ and
$K_s$ through $d$. Define
\[
    \Delta_s=\det G_s,\quad \Delta_0=1,\quad
    f_s(X)=\det(rXG_s-K_s),\quad
    X_{s,k}=\frac{\mathcal B_{s-k}(f_s^{(k)})}{16d^2 L_0^2},
\]
using adjoints on coefficients for conjugates in~\eqref{eq:schur}.

The identity of the corner is $\sg$. Form the self-adjoint matrix
\begin{equation}\label{eq:psd}
     \mathcal M=\bigoplus_{\nu,\ 1\le s\le d,\ 0\le k<s}
                     \left(X_{s,k}^{\,2d+1}+\Delta_{s+1}1_{s-k}\right).
\end{equation}
Each ray contributes $\binom{d+2}3$ diagonal entries. We show that the
radius conditions in Proposition~\ref{prop:finite} are equivalent
to $\norm{1-\mathcal M}\le1$ on the indicated copies of the
sign space.

We prove that the radius conditions are equivalent pointwise
to $0\le\mathcal M\le2$ at $\chi\in\Sigma$.
In fact matrix positivity is equivalent to positivity at all these
evaluations. Necessity follows by testing on the approximate unit
sign vectors tensored with any fixed scalar vector.

Conversely
approximate the square root on a common bounded interval containing
the nonnegative spectra of all evaluated matrices by polynomials.
For instance the binomial series of $\sqrt{1-x}$ converges uniformly
on $[0,1]$, since its coefficients after the constant are negative
with absolute sum one by letting $x\uparrow1$. Rescale it to the
desired interval. The matrices of the squared approximations then
converge uniformly at every entry to the given matrix by ordinary
diagonalization. Lemma~\ref{lem:norm} turns this into operator
norm convergence on each entry. Thus the original matrix is a
norm limit of squares.

Work at one $\chi$ on $V_\chi$. Set
$E_s=\spanC\{U^a\xi_\chi:0\le a<s\}$. Their eventual dimension
$m\le d$ is the degree of the minimal polynomial on $V_\chi$
as in Proposition~\ref{prop:finite}. The Gram determinants are
in $[0,1]$ by contraction, positive through $s=m$ and zero
afterwards. For $s>m$ the columns of $G_s,K_s$ have a common
dependence by applying $U$ to a dependence of the vectors, so
$f_s=0$. For $s\le m$ let $A_s$ be the orthogonal compression
of $U$ to $E_s$, with eigenvalues $\lambda_1,\ldots,\lambda_s$.
Its matrix in this basis is $G_s^{-1}K_s$, so
\[
                     f_s(X)=\Delta_s\prod_{j=1}^s(rX-\lambda_j).
\]
At $s=m$, $E_m$ is invariant and $\Delta_{m+1}=0$. Positivity of
the corresponding blocks of~\eqref{eq:psd} therefore implies by
oddness and Lemma~\ref{lem:schur} that the radius of $U$ is at
most $r$, precisely the required condition.

We check all smaller compressions, which may have eigenvalues
outside the target disk. Write $\Pi_s$ for the orthogonal
projection onto $E_s$. Gram orthogonalization gives
\[
      \eps_s=\norm{(1-\Pi_s)U|_{E_s}}
            =\frac{\sqrt{\Delta_{s-1}\Delta_{s+1}}}{\Delta_s}.
\]
Indeed this operator kills $E_{s-1}$. The remaining orthogonalized
vector has norm $\sqrt{\Delta_s/\Delta_{s-1}}$ and its image
has norm $\sqrt{\Delta_{s+1}/\Delta_s}$. Suppose $U$ has radius
at most $r$. Multiply its minimal polynomial by $X^{d-m}$ to
get a monic annihilator of degree $d$ with all roots in the
disk of radius $r$ and coefficient sum in absolute value at most
$2^d$.

On a unit eigenvector $y$ of $A_s$ with eigenvalue
$\lambda$, $\norm{(U-\lambda)y}\le\eps_s$. Since
$\norm U,|\lambda|\le1$, the $j$-th powers differ on $y$ by
at most $j\eps_s$. Evaluate the annihilator at $\lambda$ and
use the product lower bound to get
\[
       \delta^d\le d\,2^d\eps_s,\qquad
       \delta=\max_{j} (|\lambda_j|-r)_+.
\]

In coefficient $\ell^1$-norm each derivative of the product
including $\Delta_s$ is bounded by $\Delta_s L_0$, since each
factor has norm at most two and differentiation increases the norm by a
factor of at most $d!$ in total. Project each $\lambda_j$ radially into the
closed
disk of radius $r$. The new product has roots in the closed
unit disk. Its derivatives have the same bound, and differ from
the original ones by at most $d\Delta_s L_0\delta$ by changing
one factor at a time.
Each entry in~\eqref{eq:schur} is a partial sum on one
diagonal of the coefficients of the numerator, by expansion of
$(1-z\bar w)^{-1}$.

Thus its modulus is at most
$2\Delta_s^2 L_0^2$ and the change at most
$4d\Delta_s^2 L_0^2\delta$, by the two product differences.
The operator norm is bounded by $d$ times the maximum entry
modulus. Hence $\norm{X_{s,k}}\le\Delta_s^2/(8d)$ even without
a radius hypothesis, giving $\mathcal M\le2$. Under the radius
hypothesis every negative eigenvalue $-x$ of $X_{s,k}$ satisfies
$x\le\Delta_s^2\delta/4$ by positivity of the projected test.
In particular
\[
       x^{2d+1}\le x^{2d}\le
       \frac{d^2}{4^d}\Delta_s^{4d-2}\Delta_{s-1}\Delta_{s+1}
                            \le\Delta_{s+1}.
\]
This proves positivity in~\eqref{eq:psd} and finishes the norm
comparison on the copies of the sign space.

Choose a finite simple root $\alpha$, put
$U_b'=x_{-\alpha}(\vpi^b\OO)$, $u=x_{-\alpha}(1)$ and
$t=\alpha^\vee(\vpi)$. By the rank-one Bruhat identity $u$
belongs to $I\dot s_\alpha I$, so its compression to sign is
$-1/q$ times the identity by double averaging over $I$.
Index the coordinates from zero and use the isometries
\[
   J_i y=\sqrt{\frac{q}{2(q+1)}}\,\rho(t^i)(1-\rho(u))y
                          \qquad(y\in V_-(\rho)).
\]
Indeed the norm identity follows from the compression, and
$(1-\rho(u))y$ is fixed by $U_1'\subset I$ and orthogonal to
the $U_0'$-fixed space.

Since $t U_b' t^{-1}=U_{b-2}'$, the
$i$-th image is fixed by $U_{1-2i}'$ and orthogonal to the
$U_{-2i}'$-fixed space. For $j>i$, $U_{1-2j}'\supset U_{-2i}'$,
giving orthogonal images. Thus $J(y_i)=\sum_i J_i y_i$ is
an isometry. Set $A=1-\mathcal M$ and, with $\delta_x$ denoting
a point mass, put
\begin{align}
     h_0&=\frac{q}{2(q+1)}
           \sum_{i,j}\delta_{t^i}*(\delta_1-\delta_u)* A_{ij}*
                        (\delta_1-\delta_{u^{-1}})*\delta_{t^{-j}},
                          \label{eq:scalar}\\
      h&=h_0^**h_0 .\notag
\end{align}
Then $\rho(h_0)=J\rho(A)J^*$ because the entries are sign
compressed, so $\norm{\rho(h)}=\norm{\rho(A)}^2$.

The identity
holds for any unitary action. All coefficients are rational since
$\ell(t_\nu)$ is even on the coroot lattice and $\vol(I)=1$.
Each summand of $h_0$ is a sum of four translates of compactly
supported locally constant functions, bi-invariant under the
common intersection of the finitely many $t^i K(1)t^{-i}$,
where $K(1)$ is the kernel of reduction in $K$. Indeed
$K(1)\subset I$ and $u$ normalizes it. Its Haar volume is rational,
as is that of the intersection, which lies in $I$. Thus convolution
also preserves rationality here.

Finally the regular representation satisfies~\eqref{eq:D} by
Lemma~\ref{lem:reg}. The radius argument in
Proposition~\ref{prop:finite} uses only~\eqref{eq:strength} for
necessity, which is automatic for the regular representation.
This gives $\norm{\lambda(h)}\le1$. To see sharpness, use the compact
model of Lemma~\ref{lem:reg} at trivial torus character. Its
sign space is a line, by the two-term matrices there. For any
chosen $\nu$, $\Theta_\nu$ is triangular with diagonal one.
Indeed the separating wall gradients in the convention of that
lemma are positive roots since they pair positively with the
dominant displacement $\nu$. In its path argument take the finite
element moving the chamber to be the identity. A stay strictly
decreases the tracked length, and every change preserves it.

The terminal finite part is the identity and the all-changing
path has weight one. Thus at the cyclic dimension $m$ of the
sign vector, $f_m(X)=\Delta_m r^m(X-1)^m$.
Its Schur matrix vanishes and $\Delta_{m+1}=0$. This gives a
zero block of $\mathcal M$ and hence norm at least one for $A$.

The finite regular approximations and the disjoint translates in
the proof of Proposition~\ref{prop:sharpsign} apply to all
entries of this finite matrix simultaneously. They preserve
sign and approximate the indicated diagonal on the copy of
the sign line for this zero block. Consequently $\norm{A}\ge1$
both for the regular action and for a nonzero automorphic quotient
measure. This proves the theorem.
\end{proof}

The function $h$ kills the constants, by~\eqref{eq:scalar}.
The comparison for this one function concerns the generic
Iwahori part of the weak support. Its construction provides
no arithmetic upper bound on $\rho(h)$.

\subsection{An exact growth rate from finitely many shifts}\label{sub:generic7-3}

\sectionopening{In this subsection, we relate the growth along a dominant ray
to the spectral radii at the original places by Proposition~\ref{prop:rate}.}

Fix a prime $p$, a
Chevalley model of positive rank and one ray $\nu=\nu_i$ as above.
Use the same $d_0,\mathcal F$. For each $E,v\mid p$ and
$\chi\in\Sigma(G,E,v)$ take the cyclic space
$V_\chi=\HH\xi_\chi$ used in the proof. Its inner products are
determined by $\chi$ by~\eqref{eq:signpoly}, so the choice of
representatives has no effect. Put
\[
 a_p(\nu)=\sup_{E,v\mid p,\chi}
       \log_q^+ r\big(\Theta_\nu|_{V_\chi}\big),
\]
where $r$ is spectral radius and $\log_Q^+ x=\log_Q\max(1,x)$.
With $\sup\emptyset=0$, $0\le a_p(\nu)\le\ell(t_\nu)/2$.

For integers $B\ge1$, with $l$ also integral, put
\begin{align*}
 L_{E,v}(B)&=\max_{\mu\in\mathcal F,\ 0\le l<d_0}
     \log_q^+\norm{\rho_{E,v}(\sg\Theta_{\mu+(B+l)\nu}\sg)},\\
 D_p(B,\nu)&=\limsup_{Q\to\infty}\lim_{R\to\infty}
   \sup_{\substack{E,v\mid p,\ q=Q\\e(v/p)\ge R}} L_{E,v}(B).
\end{align*}
The inner limit exists by monotonicity. The order of limits allows
independent thresholds for every block and then for each cardinality.

\begin{prop}\label{prop:rate}
Assume sign ascent for this diagram. For constants depending only on
the root datum and the fixed choices of generators and ray,
\[
                 D_p(B,\nu)=B a_p(\nu)+O(1).
\]
Theorem~\ref{th:cyclicall} supplies ascent for every diagram
here. Section~\ref{sec:lin} also proves it separately in type $A$.
\end{prop}
\begin{proof}
Put $a=a_p(\nu)$. On $V_\chi$ the orbit polynomial of $\Theta_\nu$
has degree $d_0$, so the minimal polynomial has degree at most
$d_0$. All roots of the latter have modulus at most $q^a$.
The generating series bound above, applied after division by $q^a$,
gives
\[
 \norm{\Theta_\nu^k\xi_\chi}
       \le C_{d_0}(1+k)^{d_0}q^{a k+(d_0-1)\ell(t_\nu)/2}.
\]
Multiply by the finitely many $\Theta_\mu$ and apply
Lemma~\ref{lem:norm} to the compressed scalar. Taking the limits
for each fixed $B$ absorbs the polynomial in $B$, giving the upper
bound.

Fix one bottom character with
$\alpha=\log_q r(\Theta_\nu|_{V_\chi})>0$. In the recurrence proof
replace the set $|z_a|\le1$ by $|z_a|<q^\alpha$, and take the
complement for the backward factors. To avoid ambiguity here the
subscript in $z_a$ denotes a Weyl element. The new $Q_1(\Theta_\nu)$
does not annihilate $V_\chi$ since an eigenvalue of modulus $q^\alpha$
survives. Hence $h_0(0)\ne0$ for at least one $\mu\in\mathcal F$.
Otherwise~\eqref{eq:ann} and the squared norm argument would
annihilate the entire cyclic space.

There is a uniform $C_1$ such that the nonzero bases of the finite
exponential sum $h_0(j)$ have moduli at least $q^{-M C_1}$, with
$M$ the step in Lemma~\ref{lem:tower}. Indeed, for each of the
finitely many fixed lattice exponents $\lambda$ that arise in
$\Lambda_u(X^{\mu+l\nu})$ for $0\le l\le d_0$, and in the products
of the $z_a$, both $|\chi(\lambda)|$ and its inverse are at most
$q^{C_2}$. To check this, the orbit polynomials for
$X^{\pm\lambda}$ have invariant coefficients. Their values are
bounded by fixed powers of $q$ by~\eqref{eq:support}, since any
fixed $\Theta_\eta$ is a product of a dominant translation and
an inverse dominant translation.

The latter has norm bounded by a fixed power of $q$, by applying
$N_s^{-1}=N_s-(q^{1/2}-q^{-1/2})$ along a fixed reduced expression.
A root of a monic polynomial has modulus at most one plus the sum
of the absolute values of the other coefficients. The remaining
factors of the bases come from fixed powers of $q^{-m}$. This
proves the uniform lower bound, even after combining equal bases.

Given $\eps>0$ and $B$, the definition of $D_p$ and the tower
give for all sufficiently large $j$
\[
 |A_j(X^{\mu+(B+l)\nu})|
       \le d_0 q^{m(D_p(B,\nu)+\eps)}
                    \quad(0\le l<d_0).
\]
Indeed at $Q=q^m$ take the depth beyond the inner threshold, use
ascent and evaluate the compressed polynomial in the sign spectrum.
The backward expansion introduces a factor $q^{-m\alpha B}$, and the
coefficients of $Q_m$ have modulus at most $2^{d_0}q^{m d_0\alpha}$.
Therefore
\[
 |h_0(j)|\ll_B q^{m(D_p(B,\nu)+\eps+d_0\alpha-\alpha B)} .
\]
If the exponent in parentheses were less than $-C_1$, the same
Vandermonde argument would give $h_0(0)=0$. Thus
$D_p(B,\nu)\ge B\alpha-d_0\ell(t_\nu)/2-C_1$ on letting $\eps\to0$. Take the supremum, using nonnegativity when no
such character exists.
\end{proof}

All the $a_p(\nu_i)$ vanish exactly when Problem~\ref{prob} holds
for the model at every place above $p$ over all number fields.
Indeed if all these exponents vanish then, at each original
place and on each $V_\chi$, the minimal polynomial of each
$\Theta_{\nu_i}$ is monic of degree at most $d_0$ with roots in
the closed unit disk. Apply the vector recurrence estimate in
the proof of Theorem~\ref{th:slow} successively to the commuting
directions on $V_\chi$. The same finitely many initial norms
are bounded there uniformly in $\chi$. Maximizing as in that
proof gives~\eqref{eq:slow}, and Lemma~\ref{lem:compress}\textup{(i)}
and Theorem~\ref{th:criterion} give the assertion.

Conversely, under the temperedness
assertion~\eqref{eq:strength} and Lemma~\ref{lem:reg} imply that
$\Theta_\nu^k\xi_\chi$ grows at most
polynomially, as do its translates by every fixed $\Theta_\eta$.
They suffice because $V_\chi=R\xi_\chi$. Hence
$r(\Theta_\nu|_{V_\chi})\le1$.

\subsection{The local algebra under a power of the parameter}
\label{subsec:localpower}

\sectionopening{In this subsection, we describe the local factors of the
cyclic module in~\eqref{eq:localpower} and their multiplicities under a power
of the central character.}

Estimates on the entire cyclic space give another proof of the bound at the
original place. Here $q$ is the residue cardinality and
$\chi$ is the central parameter of a unit sign vector $\xi$
in a unitary Hecke module. Thus $\Theta(f)$ acts on $\xi$
by $f(\chi)$ for $f\in R^W$. The module need only be defined
on the fixed space, with the adjoint rule. In particular we can
use $V_\chi$ of the preceding calculation.

Write $W\chi$ for the set of distinct translates. At each
$\psi\in W\chi$ use $Z\in\Hom(Y_T,\C)$ and write
$\gamma(Z)=Z(\gamma)$. Define the root products and reflection group by
\[
 \begin{split}
 D_\psi&=\prod_{\substack{\gamma\in\Psi^+\\ \psi(\gamma)=1}}\gamma ,
 \qquad
 B_\psi=\prod_{\substack{\gamma\in\Psi^+\\ \psi(\gamma)=q}}\gamma ,
 \qquad d_\psi=\deg D_\psi,\\
 W_\psi^0&=\langle s_\gamma:\psi(\gamma)=1,\ \gamma\in\Psi\rangle
               \ \subseteq\ W_\psi=\operatorname{Stab}_W(\psi).
 \end{split}
\]
The products are homogeneous polynomials in $Z$. The roots
of value one form a root subsystem. Its positive root product
$D_\psi$ is alternating for $W_\psi^0$. Indeed each generating
reflection permutes the root lines, negating its own root,
and preserves the product on the remaining lines up to scalar.
That scalar is $1$ by restriction to a general point of the
fixed hyperplane.

Let $J_\psi$ be the polynomial ring in $Z$ truncated after
total degree $d_\psi$, with multiplication followed by
truncation. Define a linear functional and an ideal by
\begin{equation}\label{eq:localjetsign}
 \begin{split}
   L_\psi(H)D_\psi
    &=\sum_{a\in W_\psi^0}\det(a)\,
                     H_{d_\psi}(a^{-1}Z),\\
   \mathfrak b_\psi
    &=\{F\in J_\psi:L_\psi(B_\psi F G)=0
                           \text{ for all }G\in J_\psi\}.
 \end{split}
\end{equation}
Here $H_j$ is the homogeneous component of degree $j$.
The alternating polynomial on the right is divisible by
each of the distinct linear factors of $D_\psi$, so the
degree gives a scalar, also for $d_\psi=0$.
The ideal is homogeneous since testing against a homogeneous
$G$ tests only the component of $F$ in complementary degree
$d_\psi-\deg B_\psi-\deg G$. In particular the quotient can
be zero.

\begin{theorem}\label{th:localpower}
As a cyclic $R$-module, with $1$ corresponding to $\xi$,
\begin{equation}\label{eq:localpower}
  \HH\xi\simeq
   R/\{f:\Theta(f)\xi=0\}
        \simeq\prod_{\psi\in W\chi} J_\psi/\mathfrak b_\psi .
\end{equation}
The action of $X^\lambda$ at $\psi$ is multiplication by
$\psi(\lambda)\exp(\lambda(Z))$ truncated in $J_\psi$.

There is an integer $D\ge1$ depending only on $q,\chi$ and
the root datum with the following property. Let $m>0$,
$\gcd(m,D)=1$. Suppose $\xi'$ is a unit sign vector
with parameter $\chi^m$ for the same root datum and
residue cardinality $q^m$. Write $\Theta',\HH'$ for the
upper operators and algebra. There is an isomorphism of
vector spaces
\begin{equation}\label{eq:poweriso}
 \HH'\xi'\longrightarrow \HH\xi,\qquad
 \Theta'(X^\lambda)\xi'\longmapsto\Theta(X^{m\lambda})\xi .
\end{equation}
It intertwines $\Theta'_\nu$ with $\Theta_\nu^m$ for every
$\nu$. No isometry or identification of the simple Hecke
operators is asserted.
\end{theorem}
\begin{proof}
By~\eqref{eq:bern}, $\HH\xi=\Theta(R)\xi$.

The ideal in~\eqref{eq:localpower} is the radical of the
bilinear pairing
\[
          (f,g)\longmapsto C_q(fg)(\chi)/P_W(q).
\]
Indeed if $\Theta(f)\xi=0$, applying $\sg\Theta(g)$
gives zero for every $g$, by~\eqref{eq:sym}.
Conversely write $\sg\Theta(f)^*=\sg\Theta(g)$ by the
reverse spanning order and the left sign relations.
The displayed pairing then gives $\|\Theta(f)\xi\|^2$.

Write $f_\psi(Z)=f(\psi\exp Z)$, so
$(\psi\exp Z)(\lambda)=\psi(\lambda)\exp(\lambda(Z))$.
In a neighbourhood of zero,
\begin{equation}\label{eq:jetsym}
      A_q(\psi\exp Z)
         = B_\psi(Z)\,U_{\psi,q}(Z)/D_\psi(Z),
                  \qquad U_{\psi,q}(0)\ne0
\end{equation}
with $U_{\psi,q}$ holomorphic. Indeed the only vanishing
factors are the indicated numerator and denominator factors,
and each vanishes to order one in its own linear coordinate.
They cannot vanish together for the same root since $q>1$.

In $C_q(f)$ collect all terms indexed by $w$ with
$w^{-1}\chi=\psi$. For a fixed such $w$ consider first the
terms indexed by $wa$, $a\in W_\psi^0$. At $\chi\exp(wZ)$
their sum is
\[
  \frac{1}{D_\psi(Z)}
   \sum_{a\in W_\psi^0}\det(a)
       (B_\psi U_{\psi,q} f_\psi)(a^{-1}Z).
\]
The numerator vanishes on each reflection hyperplane.
Successive division by the corresponding distinct linear
forms preserves holomorphy. Indeed after each division the
quotient still vanishes on a dense open subset of each
remaining hyperplane and hence on that hyperplane.
Its value after all divisions is given at zero by
\eqref{eq:localjetsign}.

It is independent of the chosen $w$.
There are $[W_\psi:W_\psi^0]$ such groups of terms. Thus
\begin{equation}\label{eq:jetfull}
 C_q(f)(\chi)=\sum_{\psi\in W\chi}
         [W_\psi:W_\psi^0]\,
             L_\psi(B_\psi U_{\psi,q} f_\psi).
\end{equation}
In particular, elements of the stabilizer outside the
reflection subgroup give a multiplicity even when some
roots are singular.

The map $R\to\prod_\psi J_\psi$ taking the jets of $f_\psi$
is surjective. In lattice basis coordinates $\lambda_i$, the
functions $X^{\lambda_i}/\psi(\lambda_i)-1$ have images
$\exp(\lambda_i(Z))-1$ with inverse substitution the truncated
logarithm. This identifies the quotient by the
$(d_\psi+1)$st power of the maximal ideal at $\psi$ with
$J_\psi$. The finitely many powers are pairwise comaximal,
so the Chinese remainder theorem gives simultaneous
surjectivity. In testing~\eqref{eq:jetfull} on $fg$ we
may therefore prescribe $g_\psi$ separately at every
point. Since $U_{\psi,q}$ is a unit in the jet ring and
the multiplicity is nonzero, the radical is precisely the
inverse image of the product of the ideals in
\eqref{eq:localjetsign}. This proves~\eqref{eq:localpower}.

For the second assertion take the finite list
\[
 \frac{\psi(\lambda_i)}{\psi'(\lambda_i)},\qquad
 \psi(\gamma),\qquad \frac{\psi(\gamma)}{q},
       \qquad \psi,\psi'\in W\chi,\quad\gamma\in\Psi ,
\]
using all the basis coordinates. Take $D$ divisible by the
orders of all roots of unity on the list. If $\gcd(m,D)=1$,
an entry has $m$th power one only if it equals one.
Hence $\psi\mapsto\psi^m$ is a bijection from $W\chi$
to $W(\chi^m)$ and the two root products at each
corresponding pair agree, with $q$ replaced by $q^m$.
The ideals of~\eqref{eq:localjetsign} are identical.
The substitution $X^\lambda\mapsto X^{m\lambda}$ takes
the upper jet at $\psi^m$ to that same jet evaluated at
$mZ$ downstairs at $\psi$. This is an automorphism of
the common quotient because its ideal is homogeneous and
$m\ne0$ in $\C$. This proves~\eqref{eq:poweriso}.
\end{proof}

\proofstep{Reading the multiplicities}
Choose real orthonormal coordinates for a
$W$-invariant scalar product and extend scalars to $\C$.
In the polynomial ring $S$ in these coordinates put
\[
        F_\psi=B_\psi(\partial)D_\psi,\qquad
        [P,Q]=(P(\partial)Q)(0).
\]
The pairing is invariant by the chain rule and has
diagonal entries $\alpha!$ in the monomial basis.
Pairing the alternating sum in~\eqref{eq:localjetsign}
with $D_\psi$ gives
\[
      L_\psi(H)=
        \frac{|W_\psi^0|}{[D_\psi,D_\psi]}\,[D_\psi,H],
\]
with positive denominator since $D_\psi$ is real and
nonzero. Multiplication is adjoint to differentiation.
Thus for $P,Q\in S$ we have
\[
       [D_\psi,B_\psi P Q]=[P(\partial)F_\psi,Q].
\]
On the left only degrees through $d_\psi$ enter.
Consequently the local algebra is
$S/\{P:P(\partial)F_\psi=0\}$. In particular the point
occurs exactly when $F_\psi\ne0$.

For a fixed $\lambda$ put
$a_k=\dim\{P(\partial)\lambda(\partial)^k F_\psi:P\in S\}$.
The local generalized multiplicity is $a_0$. The
rank of the $k$th power of $X^\lambda-\psi(\lambda)$
on this factor is $a_k$. Indeed the map
$P\mapsto P(\partial)F_\psi$ identifies multiplication
by $\lambda(Z)$ with the indicated derivative, and
$\exp(\lambda(Z))-1$ is $\lambda(Z)$ times a unit.
It follows by differencing the ranks twice that the
number of Jordan blocks of size $k\ge1$ on this
factor is $a_{k-1}-2a_k+a_{k+1}$. Contributions at
different points with a common eigenvalue add.
In particular the calculation retains the nilpotent
directions without assuming a free Weyl orbit.

\begin{example}
For type $A_1$ on the coroot lattice $Y_T=\Z\gamma$ the
calculation at $\psi(\gamma)=1$ gives the two-dimensional
algebra $\C[Z]/(Z^2)$ in one logarithmic variable.
At $\psi(\gamma)=-1$ it gives $\C$, even though the
stabilizer again has order two. The value $-1$ becomes $1$
under even powers, which explains the coprimality in the
theorem. At the two translates with values $q,q^{-1}$ the
first algebra is zero and the second is $\C$.
In particular the orbit used for the central character
can strictly contain the spectrum on the sign-generated
module.
\end{example}

\proofstep{What survives a collision}
Even when two points coalesce, a single factor at $\psi$
survives if no positive root acquires the value $q^m$ at
$\psi^m$ unless its old value was $q$. Indeed in that case
$B'=B_\psi$ upstairs, whereas $D'=D_\psi T$ for the
product $T$ of newly singular positive roots. Write
$H=W_\psi^0\subseteq H'=W_{\psi^m}^0$. Both denominator
products are alternating under $H$, so $T$ is $H$-invariant.
For any polynomial $P$ the two functionals satisfy
\[
       L'(TP)=[H':H]L_\psi(P).
\]
To see this, write each element of $H'$ as $a h$,
with $a$ running over representatives of $H'/H$ and
$h\in H$.

The inner alternating sum gives
$T D_\psi L_\psi(P)$ in degree $\deg D'$. In each
outer term the sign cancels by alternation of $D'$.
Thus testing an element of the upper ideal against
$T Q$ for arbitrary $Q$ puts its lower truncation in
$\mathfrak b_\psi$. Truncation followed by $Z\mapsto m Z$
gives a surjection from that upper factor onto the
chosen lower factor, intertwining the translations as in
\eqref{eq:poweriso}. This gives a separate surjection
for each eligible point. For two nonzero factors above the same
image point, the two maps take the same constant
term. Their joint map therefore cannot be onto the
product.

\begin{cor}\label{cor:powerrate}
Assume sign ascent for a Chevalley diagram as above. For
a fixed ray $\nu$ and $B\ge1$ define
\[
 R_{E,v}(B)=\sup_{\chi\in\Sigma(G,E,v)}
                 \log_q^+ r(\Theta_{B\nu}|_{V_\chi}).
\]
Then
\begin{equation}\label{eq:powerlim}
  \limsup_{Q\to\infty}\lim_{R\to\infty}
   \sup_{\substack{E,v\mid p,\ q=Q\\ e(v/p)\ge R}}
                            R_{E,v}(B)= B a_p(\nu).
\end{equation}
In particular a bound
$\|\Theta_{B\nu}|_{V_\chi}\|\le C_B Q^{\eta_B}$
in this range with $\eta_B=o(B)$ along an unbounded set
of positive integers forces $a_p(\nu)=0$.
\end{cor}
\begin{proof}
The upper bound follows from $\Theta_{B\nu}=\Theta_\nu^B$.

Fix a bottom field, place and character. Take $m=1+MDj$
for $j\ge1$, with $M$ from Lemma~\ref{lem:tower} and $D$
from Theorem~\ref{th:localpower} for this character. At
each $Q=q^m$ we can prescribe an arbitrary lower bound on the
ramification index and obtain $\chi^m$ in the upper support.
Passing the approximate sign vectors of Lemma~\ref{lem:norm}
to the sequence quotient gives an upper unit
sign vector with that central parameter.
Consequently
\[
 \log_{q^m}^+ r(\Theta'_{B\nu}|_{V_{\chi^m}})
         = B\log_q^+ r(\Theta_\nu|_{V_\chi})
\]
by~\eqref{eq:poweriso}. Take the inner limit for each of
these cardinalities, then the upper limit and finally the
supremum over original characters and places. This proves
\eqref{eq:powerlim}. For fixed $B$ the asserted norm bound
gives $B a_p(\nu)\le\max(0,\eta_B)$ by the inequality
between spectral radius and norm. Divide by $B$.
\end{proof}

For the lower bound in~\eqref{eq:powerlim} one can
even use two prime degrees per bottom character.
Choose an odd prime $d>N_0+q+2$ prime to $D$, and
as in Lemma~\ref{lem:tower} take a prime $l$ dividing
$1+q+\cdots+q^{d-1}$. Repeat the inert step of
degree $d$ to reach $m=d^j$, $j\ge1$. Then
$l\mid q^m-1$, so one can take as many totally
ramified steps of degree $l$ as required at this
cardinality, retaining the parameter. All these
$m$ are prime to $D$. In particular the argument
for cyclic operator norms does not require consecutive
residue degrees or the full progression of the scalar
argument.

Corollary~\ref{cor:deepall} will give just this bound for
the connected diagrams of rank at least two with
$\eta_B=N_{\rm deep}$ independent of $B$. Its proof uses the estimate at the
distinguished chamber and the local Hecke algebra, without any assumption on
the spectral radii at the original place.
The identity~\eqref{eq:powerlim} gives a second proof of
the return to that place when this stronger bound is
available. For the weaker scalar criteria of Theorem~\ref{th:slow}
the block argument has a separate purpose. A scalar compression
at one translate can cancel between the different local
algebras in~\eqref{eq:jetfull}.

\section{Isolated simple roots and the split quotient}\label{sec:split}

\sectionopening{In this section, we extend the conclusion of
Theorem~\ref{th:slow} to isolated simple roots and to the split models of
Section~\ref{sec:model}.}

\begin{theorem}\label{th:reduction}
If Hypotheses~\ref{hyp:asc} and~\ref{hyp:deep} hold for Chevalley
groups with no isolated simple node, then Problem~\ref{prob} holds
for both classes of matrix models. In the deep estimate only the
restricted conditions of Lemma~\ref{lem:dim} are needed.
\end{theorem}

Theorem~\ref{th:cyclicall} supplies sign ascent.
The deep estimate will be used only on connected diagrams of
rank at least two, where it is Theorem~\ref{th:deepclosed}.
We give the reduction including the passage across the
noncompact center. The sole rank enlargement needed below is
from $\SL_2$ to $\SL_3$.

\subsection{Independence of the Chevalley lattice}\label{sub:generic8-1}

\sectionopening{In this subsection, we compare the Chevalley realizations of
a fixed Cartan matrix in the proof of Theorem~\ref{th:reduction}.}

For two Chevalley realizations of the same Cartan matrix (compare \cite{St67}) form their
block direct sum, retaining the same weights on each block.
Projection onto a block is surjective by the generators. Over a
field an element in the kernel has trivial Weyl part by the Bruhat
criterion in the projected block, then trivial torus by spanning and
trivial positive parameters by root coordinate extraction. Here
each root is formed by the same Weyl word in both blocks, so the
parameters agree. Projection is therefore an isomorphism, carrying
$K,I$ onto their counterparts by the generators and the reduction
criterion. It is a homeomorphism locally by the big cell coordinates,
and adelically by restricted products.

It matches rational points,
probability measures, and all the operators in~\eqref{eq:slow}.
One can therefore work with direct products for disconnected diagrams, since
matrices for disjoint summands act on disjoint blocks, with zero
weight coordinates off their components. For a product the quotient and its probability
measure factor, and so do the sign projector and the translations.
Operator norms of tensor products multiply by testing simple tensors
and applying the upper bound first in one Hilbert factor and then
in the other. Lengths add.

We verify existence of a spanning model for any required component.
In $X_0=\Z^r$ with roots $\alpha_i=(A_{ij})_{1\le j\le r}$ use the norm with Gram matrix
$AD^{-1}$ on these roots. Thus
$2(\lambda,\alpha_i)/(\alpha_i,\alpha_i)=\lambda_i$.
The reflections preserve the lattice and this norm, so form a finite
group by considering the possible images of a basis. Let $\mathcal P$
be the nonzero weights $\lambda$ for which
$(w\lambda)_i\ge2$ implies $w\lambda=\alpha_i$ for every $w,i$.
By reflection the opposite inequality forces $-\alpha_i$.
Hence $\mathcal P$ is finite, Weyl invariant and stable under negation.
It spans, for if $\nu=w\lambda$ violates the condition then
\[
 \norm{\nu-\alpha_i}^2=\norm{\nu}^2-(\nu_i-1)\norm{\alpha_i}^2.
\]
Both $\nu-\alpha_i$ and $\alpha_i$ are nonzero and shorter than $\nu$.
Apply $w^{-1}$ and induct using finiteness of bounded lattice sets.

Put $S=\{i:\alpha_i\in\mathcal P\}$. Take weight vectors
$v_\lambda$ for $\lambda\in\mathcal P$ and weight-zero vectors $z_i$
for $i\in S$. Define
\[
 E_i v_\lambda=\begin{cases}
 v_{\lambda+\alpha_i}&\lambda_i=-1,\\
 z_i&\lambda=-\alpha_i,\\
 0&\text{otherwise},
 \end{cases}\quad
 E_i z_j=\begin{cases}|A_{ij}|v_{\alpha_i}&i\in S,\\0&i\notin S.\end{cases}
\]
Define $F_i$ by conjugating by weight negation, fixing the $z_j$.
For $\lambda\in\mathcal P$, $\lambda+\alpha_i\in\mathcal P$ exactly
when $\lambda_i=-1$, by reflection and the bound on coordinates.
No difference of distinct simple roots belongs to $\mathcal P$
by the coordinate at its positive node. The only possible nonzero
squares are the double arrows through $z_i$ with coefficient $2$,
and cubes vanish. The equal-index commutator on $v_\lambda$ is
$\lambda_i$ in the five cases $0,\pm1,\pm2$, and vanishes on $z_j$.

For $i\ne j$ the two products vanish on weight zero and cannot end
there. Suppose $\nu=\lambda-\alpha_j+\alpha_i\in\mathcal P$.
Write
\[
  m=\lambda_i,\qquad n=\lambda_j,\qquad a=-A_{ij},\qquad b=-A_{ji}.
\]
The two path coefficients for $E_iF_j,F_jE_i$ are
\[
 [n=1]+a[n=2],\qquad [m=-1]+b[m=-2].
\]
This follows from the intermediate weight criterion, with the second
term accounting for passage through zero. If $n=2$ then
$\lambda=\alpha_j,\nu=\alpha_i$ and $m=-b$. Both nodes are in $S$,
where $a=b\in\{0,1\}$ by the small weight criterion and symmetric
vanishing. The coefficients coincide. If $m=-2$ use
$\lambda=-\alpha_i,\nu=-\alpha_j,n=a$ in the same formulas.
Otherwise $\nu_i=m+2+b<2$, $\nu_j=n-2-a>-2$ since equality
would be one of the previous cases. Thus $m=-1,n=1$.
This verifies the commutators.

Put the identity form on the $v$'s
orthogonally to the $z$'s, and $(|A_{ij}|)_{i,j\in S}$ on the latter.
The symmetric submatrix $A_S$ is positive definite since $D_S$
commutes with it and $D_S A_S$ is positive definite.
One has $x^{\mathsf t}|A_S|x\ge|x|^{\mathsf t}A_S|x|$. This gives a positive integral form, and its entries make
the displayed arrows adjoint to their opposite arrows.

\subsection{An adelic comparison for a single Levi subgroup}\label{sub:generic8-2}

\sectionopening{In this subsection, we prove~\eqref{eq:cover} by unfolding
and use it to compare the adelic actions of $\SL_2$ and $\SL_3$.}

Take $G=\SL_3$, $D=\SL_2$ in the top left block and
\[
 H=\left\{\begin{pmatrix}d&u\\0&1\end{pmatrix}:\
                 d\in D,\ u\in\mathbb G_a^2\right\}.
\]
These standard special linear models have elementary simple upper
and lower matrices. Their weights are the coordinate characters
restricted to determinant one, with pairings against consecutive
diagonal coroots, and span the full weight lattice. The standard
form makes the simple generators adjoint. Elementary operations on the left give the
indicated field groups. All groups used in this subsection are
unimodular, including $H$ since $D$ preserves additive measure on
the column space. Use inversion to work with right translation on
left cosets.

Write $L=G(F)$, $R_v=H(F)$,
\[
  Z=G(E)\backslash G(\A),\quad Y=H(E)\backslash G(\A),\quad
  C=H(\A^v)\backslash G(\A^v),
\]
where $\A^v$ omits $v$. For every compactly supported finite complex
measure $b$ on $L$, right translation satisfies
\begin{equation}\label{eq:cover}
                     \norm{R_Y(b)}\le\norm{R_Z(b)} .
\end{equation}

Here is an unfolding proof. The map $c:Y\to C$ deleting the local
coordinate is $L$-invariant and separates points in every fibre of
$Y\to Z$. Indeed if two representatives differ on the left by a
rational matrix and their images in $C$ agree, the condition on the last coordinate functional
at any one other place makes that matrix belong to $H(E)$.
Take nested finite Borel partitions of $C$ separating points,
generated by successive elements of a countable base. Assign
independent random signs of mean zero to their cells, writing
$\epsilon(c)$ for the sign. For $f\in C_c(Y)$ set
\[
 F_\epsilon(z)=\sum_{y\mapsto z}\epsilon(c(y)) f(y).
\]

The same sum with $R_Y(b)f$ replacing $f$ equals $R_Z(b)F_\epsilon$.
The sums have uniformly bounded multiplicity on the union of the
supports, since a compact set is covered by finitely many patches
injective over $Z$. This also justifies the integral interchange.
Normalize quotient measures by counting on the rational subgroups.
Then $\int_Z \sum_{y\mapsto z} g(y)\,dz=\int_Y g(y)\,dy$ for $g\ge0$
by a countable disjoint partition into injective charts.

The expected squared norm of $F_\epsilon$ tends to $\norm f_2^2$,
since cross terms eventually vanish in each fibre and the sum of
squares times the multiplicity bound dominates. The corresponding
expectation for $R_Z(b)F_\epsilon$ tends to $\norm{R_Y(b)f}_2^2$.
Taking limits in the norm inequality on $Z$ and using density
proves~\eqref{eq:cover}.

Let $V_D=L^2(D(E)\backslash D(\A))$ with the $R_v$-action $\sigma$
through projection to $D(F)$. Inside $L^2(Y)$ is an isometric copy
of the right translation space
\[
 \mathcal V=\left\{F_1:L\to V_D:\ F_1(rx)=\sigma(r)F_1(x),\
    \int_{R_v\backslash L}\norm{F_1(x)}^2\,d\dot x<\infty\right\}
\]
with measurable sections understood up to null sets. To verify this,
pull back $V_D$ to $Y_H=H(E)\backslash H(\A)$ by the projection.
The column fibres have the volume of $E^2\backslash\A^2$, normalized
to one, because the $D$-action has determinant one. Compactness follows
by clearing the finite denominators with the Chinese remainder theorem
and reducing at infinity in an integral fundamental parallelepiped.

Choose Borel representatives $x_a,t_c$ in $L,G(\A^v)$ of $a\in
R_v\backslash L,c\in C$. Then $(h,a,c)\mapsto h(x_a,t_c)$ identifies
$Y_H\times(R_v\backslash L)\times C$ with $Y$ with product measure.
For details, a section for a closed subgroup $J_0$ in any of the
second-countable locally compact metrizable groups $L_0$ here can be
chosen by successive first basic relatively compact open sets of
diameter $<2^{-n}$ meeting the closed coset, with closure inside the
previous set. The tests are Borel by openness of the projection,
and the nested compact closures determine a point in the coset.
For unimodular $J_0,L_0$ choose a Borel $a_0>0$ with
$\int_{J_0}a_0(jx)\,dj=1$. Sum small positive multiples of indicators
of a compact exhaustion and divide by the orbit integral. One can
make the integrals uniformly finite since a compact $D_0$ meeting
an orbit contributes at most $\vol_{J_0}(J_0\cap D_0D_0^{-1})$.

Pushing $a_0(x)\,dx$ forward to $J_0\backslash L_0$ and integrating
first over $j$ gives Haar integration by Fubini and substitution.
Apply this formula locally and away from $v$, then unfold $H(E)$
inside $H(\A)$, to get the stated product measure. For a unit
$b_0\in L^2(C)$ the desired embedding is $b_0(c)F_1(x_a)(h)$,
interpreting the last factor in $L^2(Y_H)$. It intertwines because
$x_a g=r x_{ag}$ transfers the factor $r$ to right translation
on $Y_H$. This construction only uses $L^2$ classes on the fibres.

\subsection{Two cells in the induced representation}\label{sub:generic8-3}

\sectionopening{In this subsection, we evaluate the sign projection on two
double cosets to deduce the rank-one bound from~\eqref{eq:cover}.}

Put $I_D=I\cap D(F)$ and normalize $I$ and $R_v\cap I$ to have
mass one in their respective groups. In diagonal coordinates let
\[
 \nu=(n,-n,0),\quad \zeta=(n,n,-2n),\quad \mu=\nu+\zeta,\qquad n\ge0 .
\]
Here $\nu$ is dominant for $D$ and $\zeta,\mu$ for $G$.
Write $h_G(\lambda)=\ip{\rho_{B,G}}{\lambda}$ and similarly for $D$.
Thus
\[
  h_G(\nu)=h_D(\nu)=n,\qquad h_G(\zeta)=3n.
\]
For $y\in V_D^{I_D}$ define $F_1$ supported on $R_vt_\zeta I$ by
$F_1(rt_\zeta i)=\sigma(r)y$. The stabilizer is
$t_\zeta(R_v\cap I)t_\zeta^{-1}$ and projects to $I_D$ since
$t_\zeta$ centralizes $D$. On the column coordinates it multiplies
by $\vpi^{3n}$. The stabilizer therefore has volume $q^{-6n}$.
Integrating $\one_{t_\zeta I}$ first over $R_v$ shows the cell on
the quotient has mass $q^{6n}$. In particular
$\norm{F_1}=q^{3n}\norm y$ and the unit cell has mass one.

For $a\in W_G$ the sum $(T_a F_1)(t_\zeta)$ vanishes unless
$a\in W_D$. Indeed nonzero value requires a representative in
$I\dot a I\cap R_v I$. Reducing modulo $\fp$ puts it in the parabolic
preserving the first two coordinates, which forces $a$ to preserve
that plane since both Borel factors do. For $a\in W_D$, the cosets
from $D$ inject and exhaust the sum by the common count $q^{\ell(a)}$.

It follows that $(\sg^G F_1)(t_\zeta)=a_0\sg^D y$ with
$a_0=P_{W_D}(q^{-1})/P_{W_G}(q^{-1})$. The $I$-orbit of $t_\mu I$
is its $(R_v\cap I)$-orbit since $U^+(\OO)\subset R_v\cap I$ and
$t_\mu^{-1}$ conjugates the last two factors of
$U^+(\OO)T(\OO)U^-(\fp)$ into $I$. The normalized means on the
orbit agree. Projecting $R_v\cap I$ to $I_D$ gives
\[
 (\Theta_\mu^G\sg^G F_1)(1)
   = q^{h_G(\mu)}a_0 P_{I_D}\sigma(t_\nu)\sg^D y
   = q^{3n}a_0\Theta_\nu^D\sg^D y .
\]
Since $\Theta_\mu^G\sg^G F_1$ is right $I$-invariant, its value on the
identity cell gives a lower bound for its norm. Combining this bound
with~\eqref{eq:cover} and cancelling the common factor gives
\[
 a_0\norm{\rho^D_{E,v}(\Theta_\nu^D\sg^D)}
 \le \norm{\rho^G_{E,v}(\Theta_\mu^G\sg^G)} .
\]
Thus~\eqref{eq:slow} for $\SL_3$ gives a polynomial estimate for
$\SL_2$. The proof for direct products now handles all Chevalley groups.

\subsection{Passage to the split group}\label{sub:generic8-4}

\sectionopening{In this subsection, we use the isometric embedding of
Lemma~\ref{lem:splitembed} to pass from the Chevalley model to the split
group.}

Let $S$ be the given split model. Restrict its weights to
the simple coroots and adjoin a Chevalley block as constructed
above. The resulting group $G$ is a Chevalley model with
projection $p:G\to S$ onto the original block. This projection
preserves the simple root parameters. The cover torus
projects by the simple coroots. For the right quotients
$X_S,X_G$ use the given measure $m$ on $X_S$ and the
invariant probability $\mu_G$ on $X_G$. Write $\rho_S,\rho_G$
for the local actions. We prove an assertion for this
particular place $v$.

\begin{lemma}\label{lem:splitembed}
There is a Hilbert space $\mathcal L$ and an isometric
embedding
\begin{equation}\label{eq:splitembed}
  J:L^2(X_S,m)\longrightarrow\mathcal L\otimes L^2(X_G,\mu_G),
 \qquad J\rho_S(p(g))=(1\otimes\rho_G(g))J\qquad(g\in G(F)).
\end{equation}
In particular $\pi\prec\rho_S$ implies
$\pi\circ p\prec\rho_G$. The fixed-vector subgroups satisfy
\begin{equation}\label{eq:splitI}
       p^{-1}(I_S)=I_G,\qquad
       I_S=p(I_G)T_S(\OO).
\end{equation}
For each affine Weyl element the map
\[
 I_G\dot w I_G/I_G\longrightarrow I_S p(\dot w) I_S/I_S
\]
is bijective, so the two normalized Hecke sums agree on
$I_S$-fixed vectors.
\end{lemma}

\begin{proof}
The image $p(G(\A))$ is generated by the signed simple
root groups, and $T_S(\A)$ normalizes all these groups.
Moving torus factors to the right in each generator word
therefore gives
\[
                  S(\A)=p(G(\A))T_S(\A).
\]
In particular $p(G(\A))$ is normal. The same argument
applies locally and away from $v$. The separation of
the place $v$ here is literal. In $\A=F\times\A^v$
one can use root parameters $(c,0),(0,c')$ and torus
parameters $(u,1),(1,u')$. Both projections and both
insertions are continuous.

We first find a subgroup acting transitively on $X_S$.
Put
\[
 Z_v=\bigcap_i\ker(\alpha_i:T_S(F)\to F^\times),\qquad
 B_v=Z_v\times T_S(\A^v),\qquad P=B_v\,p(G(\A)).
\]
Here $\A^v$ omits the component at $v$. The elements of
$Z_v$ are central by root conjugation and torus commutativity.

The subgroup $Z_v p(T_G(F))$ of $T_S(F)$ is open. To prove
this put $d=\det A>0$ for the Cartan matrix, with $d=1$
in rank zero. For $t\in T_S(F)$ put
\[
       h=\prod_j(\alpha_j^G)^\vee
          \left(\prod_i\alpha_i(t)^{\operatorname{adj}(A)_{ji}}\right).
\]
Our convention for $A$ gives $\alpha_l(p(h))=\alpha_l(t)^d$.
Thus the subgroup contains $T_S(F)^d$. This power subgroup
is open even above a divisor of $d$. Write $a=v_F(d)$.
For $u\in1+\fp^{2a+1}$ iterate
$x\mapsto x-(x^d-u)/(dx^{d-1})$ from one. An error of
valuation $b>2a$ gives a correction of valuation $b-a$,
leaving a unit with error of valuation at least $2(b-a)>b$.
Completeness gives a root. Apply this coordinatewise.

It follows by the open triangular chart that
$Z_v p(G(F))$ is open in $S(F)$, since the image contains
both unipotent factors. Thus
\[
             P=Z_v p(G(F))\times S(\A^v)
\]
is an open subgroup. Given $s=p(g)t$ with $t\in T_S(\A)$,
choose $a_0\in T_S(E)$ such that
$t_v(a_0)_v^{-1}\in Z_v p(T_G(F))$. This uses density in
the split torus at one place. Then $s a_0^{-1}\in P$
represents the same right coset. This proves transitivity.

Take a probability $\theta$ equivalent to Haar on $B_v$
itself by a strictly positive integrable density. This
closed subgroup of the adelic torus is locally compact
and second countable. Let $\nu$ be the image of
$\theta\times\mu_G$ under the continuous surjection
\[
      \Phi:B_v\times X_G\longrightarrow X_S,\qquad
                (t,[y])\longmapsto [t p(y)] .
\]
For $h\in p(G(\A))$ and fixed $t$, choose a preimage of
$t^{-1}ht$ in $G(\A)$ by normality. Translation by that
preimage preserves $\mu_G$. Hence integrating first in
$[y]$ shows $\nu$ is invariant under $h$. We compare two
measurable inner integrals at each $t$, so a measurable
choice of preimages is unnecessary. Equivalence of $\theta$
to Haar gives quasi-invariance of $\nu$ under $B_v$ and
therefore under $P$.

For a Borel set $A_0$ with $\nu(A_0)=0$, let $\beta$
be a probability equivalent to Haar on $P$. The function
\[
                  x\longmapsto\int_P\one_{A_0}(hx)\,d\beta(h)
\]
vanishes $\nu$-almost everywhere by Tonelli and
quasi-invariance. If it vanishes at one point, it vanishes
everywhere by transitivity and preservation of the Haar
class under right translation. Its integral against $m$
is $m(A_0)$ by Tonelli and invariance. Thus $m\ll\nu$
including when $m$ has infinite mass.

Take $\mathcal L=L^2(B_v,\theta)$ and $w=dm/d\nu$,
finite almost everywhere by $\sigma$-finiteness. Then
\[
                  Jf=(\sqrt w\, f)\circ\Phi
\]
is a well-defined isometry, using the product realization
of the tensor product. The same statement holds with
completed measures by taking Borel representatives. For
each $g\in G(F)$ both $m,\nu$ are invariant under $p(g)$,
so $w$ is invariant almost everywhere for that element.
Since $t_v$ is central, $\Phi(t,g[y])=p(g)\Phi(t,[y])$.
This proves~\eqref{eq:splitembed} as an equality of
operators for each $g$, without taking any uncountable
intersection of sets of full measure.

To prove the weak-containment assertion, apply~\eqref{eq:weak}
on the compact image of the chosen compact set under $p$.
For each approximating vector $f$ approximate $Jf$ in norm
by $\sum_j e_j\otimes u_j$ with orthonormal $e_j$.
The resulting diagonal is a sum of the diagonals for
$u_j$ on $X_G$. Replacing $a$ by $b$ changes the diagonal coefficient by at
most $(\norm a+\norm b)\norm{a-b}$ uniformly on the group. Divide the
remaining tolerance among the finitely
many vectors. This does not require irreducibility on
restriction.

Finally $p(I_G)\subset I_S$ by the three-factor description
in Section~\ref{sec:model}. If $p(g)\in I_S$, take an
opposite Bruhat expression $g\in B_G n_w B_G^-$. Its
projection has the same Weyl element, since the same
simple words represent the reflections in both blocks.
The leading principal minors of $p(g)$ are units, so
the first moved weight block test forces $w=1$.
On $U^+T U^-$ the two unipotent factors project with
unchanged root parameters, choosing the same Weyl words
for the root maps. By uniqueness of the factors the
parameters belong to $\OO$ on the positive side and
$\fp$ on the negative side.

Each simple root is a unit
on the projected torus factor. Consequently the valuation
column for the original torus in the simple coroot basis
is killed by $A$, hence is zero. This proves the inverse
image equality in~\eqref{eq:splitI}. Lifting the two
unipotent factors of any element of $I_S$ and moving the
torus unit to the right proves the second equality there.

The inverse image equality gives injectivity on the
displayed coset sets. The second equality gives surjectivity
since $p(\dot w)$ normalizes $T_S(\OO)$. The lengths agree
on the common affine Weyl group, so with both Iwahori
volumes one the sums and their normalizations agree.
Their values remain $I_S$-fixed, giving agreement also
for products.
\end{proof}

For any Hecke sum $A$ on the common affine Weyl group,
write $A_S,A_G$ for the corresponding operators and
$P_{I_S}$ for the orthogonal projection to the fixed
space in the split action. We have proved
\[
                   J A_S=(1\otimes A_G) J P_{I_S},
             \qquad \|A_S\|\le\|A_G\|.
\]
The projection is essential in this argument. We only
know that $J$ sends $I_S$-fixed vectors into
$I_G$-fixed vectors. No surjectivity on integral torus
points is required. Nor does the weak-containment assertion
allow us to apply a theorem for irreducibles to the full
restriction $\pi\circ p$.

Apply the norm comparison with $A=\Theta_\mu\sg$ for
each dominant coroot-lattice cocharacter $\mu$. This
proves the cover bound for $\Theta_\mu^S\sg^S$. Each
$\sum_i n_i\nu_i$ of Lemma~\ref{lem:reg} is a dominant
coroot-lattice cocharacter, so Lemma~\ref{lem:compress}\textup{(ii)}
gives polynomial growth on the entire dominant cone. Use
Lemma~\ref{lem:compress}\textup{(i)} and
Theorem~\ref{th:criterion}. This completes the proof of
Theorem~\ref{th:reduction}.\hfill$\square$

The proof uses the two arithmetic hypotheses only for \emph{connected}
diagrams of rank at least two. Indeed, the product decomposition in
the preceding proof may be made before taking any field extensions.

\section{An interval test for the deep estimate}\label{sec:interval}

\sectionopening{In this section, we reduce Hypothesis~\ref{hyp:deep} to the
omission of eigenvalues on specified vectors in a sequence quotient for the
fourfold product.}

The auxiliary factors give intervals of eigenvalues. Tensoring their
eigenvectors with the given ones yields a lower bound for the
range of values on the product. An omitted positive value then
gives the upper bound in Proposition~\ref{prop:singleomit}.

Fix a connected diagram of positive rank. Use $Q$ as local
cardinality, $v_0=Q^{-1/2}$, and set $B_s=N_s+v_0$ for every affine
simple $s$. The elements $C_y$ of the equal parameter Hecke algebra
are defined, following Kazhdan and Lusztig \cite{KL79}, by
\[
 \overline{C_y}=C_y,\qquad
 C_y=N_y+\sum_{\ell(x)<\ell(y)}a_{xy}(v_0)N_x,
                 \qquad a_{xy}\in v_0\Z[v_0],
\]
initially with $v_0$ indeterminate. The bar is the algebra
involution inverting $v_0$ and taking $N_s$ to $N_s^{-1}$, which
respects the braid and quadratic relations. It fixes $B_s$.
For existence start with the product of $B_s$ along a reduced
word. In decreasing lengths, for a lower coefficient $\sum c_j v_0^j$
subtract
$(c_0+\sum_{j<0}c_j(v_0^j+v_0^{-j}))C_x$ at the corresponding $x$.

At a maximal remaining length of a difference of two solutions,
the coefficients would be both bar invariant and in $v_0\Z[v_0]$,
hence zero. Uniqueness gives $C_y^*=C_{y^{-1}}$ after specialization,
and gives the tensor product rule on a product of diagrams.

Call $w$ \emph{full} if it belongs to no proper standard parabolic
subgroup of the affine Weyl group. Write $U_j$ for the span of
words in the $B_s$ of length at most $j$ applied to finite sign
vectors in the sequence quotient of Section~\ref{sec:tower}.
The action on pointwise $I$-fixed vectors is by finite coset sums.
Here we use the Chevalley model, with $Y_T$ the coroot
lattice.

Each Hecke translate of length at most $j$ of
a sign vector belongs to $U_j$ by a reduced expression
in affine simple reflections and $N_s=B_s-v_0$.
For an enlarged lattice a length-zero element may exchange
a finite wall with an affine wall and need not preserve
finite sign. No such invariance is used here.
Indeed each such vector generates a smooth algebraic representation,
and averaging finite orbits proves the usual composition and adjoint
rules. Say $b$ \emph{occurs at} $(y,j)$ if
$C_y C_y^* h=bh$ for some nonzero $h\in U_j$.

\begin{hyp}[Product spectrum]\label{hyp:gap}
There exists $M\ge0$ such that for every rational prime $p$ and
pair $y$ of full elements of the affine Weyl group there is $c>0$
such that for all sufficiently large $Q$, every $j$ and all
sufficiently large ramification indices (depending also on $Q,j$),
the following holds at every place above $p$ with these invariants.
For the sequence quotient of $G^4$ used in the definition of $U_j$, every
nonempty open interval
in $(c Q^M,\infty)$ contains a number which does not occur at
$((y,y),j)$.
\end{hyp}

\begin{lemma}\label{lem:interval}
For $G$ itself there are a full $z$ and an integer $j_0\ge0$,
depending only on the root system, such that at every
$Q$ a nonempty open interval $(a,b)$ of numbers occurring
at $(z,j_0)$ exists with $a>Q^{|\Phi^+|}$.
\end{lemma}
\begin{proof}
We first realize arbitrarily large finite parts of the regular Hecke
action. The local action on $X_E$ is free. Indeed, a rational element
conjugate adelically to an element supported at a single place is
the identity by examination at another place. For a finite list of
distinct cosets $g_iI$ and $x\in X_E$, the compact sets $g_iIx$
are disjoint.

Choose disjoint open neighborhoods of them. By
continuity and compactness of $I$ there is an open neighborhood
$O$ of $x$ with every $g_i I O$ in its prescribed neighborhood.
The normalized indicator $f$ of $IO$ exists by full support and
finite volume. Its translates $\rho(g_i)f$ are orthonormal.
With lists containing whole cells this realizes orthonormal
$e_y=\rho(N_y)f$ on any chosen finite set of cells, with
\[
 N_se_y=e_{sy}+(v_0^{-1}-v_0)\one_{\ell(sy)<\ell(y)} e_y
\]
when both are included.

Choose a strictly antidominant coroot-lattice element $\lambda_0$.
Take boxes $D_n$ of side $2n+1$ in lattice coordinates about
$n^2\lambda_0$. For a unitary lattice character $\chi$ use
\[
 h_{u,n}=|D_n|^{-1/2}\sum_{\lambda\in D_n}\chi(\lambda)
             e_{u t_\lambda},\qquad u\in W .
\]
At each $n$ take a single list large enough for all displayed
cells and their simple neighbors. Write $s=t_{\tau_s} r_s$ with
$r_s\in W$. Then $su t_\lambda=r_su t_{\lambda+\delta}$, where
$\delta=(r_su)^{-1}\tau_s$. Descent is eventually constant on
the box, since the simple affine function evaluated at $u(\lambda+x)$
for a fixed interior point $x$ has constant strict sign there.

For a finite simple reflection the function is
$-\alpha_i(u(\lambda+x))$, negative exactly when $u^{-1}\alpha_i<0$.
Write $\eps(s,u)$ for the indicator of negative sign. Translating $D_n$ by
$\delta$ changes the normalized sum by at most
$(|D_n\triangle(D_n+\delta)|/|D_n|)^{1/2}$ in norm, which tends to
zero. Thus in the sequence quotient we have an invariant space
with orthonormal basis $h_u$ and
\[
 N_sh_u=\chi(-\delta) h_{r_su}+
                       (v_0^{-1}-v_0)\eps(s,u)h_u .
\]
In particular the finite Hecke action is regular. Pairing $u,su$
shows that its trivial and sign lines are spanned respectively by
\[
 h^+=\sum_u v_0^{-\ell(u)}h_u,\qquad
 h^-=\sum_u (-v_0)^{\ell(u)}h_u .
\]

Let $w_0$ be longest in $W$, $l_0=\ell(w_0)=|\Phi^+|$, and
$\lambda=\theta^\vee$ for the highest root. This coroot is nonzero
and dominant, since reflection in a simple root with negative
pairing would increase $\theta$. Put $z=t_\lambda w_0$.
The affine root criterion gives $\ell(t_\lambda u)=\ell(t_\lambda)
+\ell(u)$ for $u\in W$. Indeed each positive root encountered in a
reduced finite word acquires nonnegative constant term under this
translation.

In particular every finite simple reflection is a right
descent of $z$. Its inverse is $t_{-w_0\lambda}w_0$ with $-w_0\lambda$
also dominant, giving all left descents. Every proper standard
parabolic fixes a vertex of the base alcove, so all its separating
walls pass through this vertex. There is at most one such wall
per positive root direction. Its elements have length at most
$l_0$, whereas $\ell(z)>l_0$. Thus $z$ is full.

For a left descent $s$ of $w$, $N_s C_w=v_0^{-1} C_w$. To check
this by induction, start with $B_sC_{sw}$, on which $N_s$ acts by
that eigenvalue. At $N_x$ its coefficient is
$a_{sx,sw}+v_0^{\pm1}a_{x,sw}$, with the minus exponent at a
left descent of $x$ and with top coefficients understood to be one.
No negative power occurs since $sw$ has a left ascent. Below the
leading term, constants can occur only at left descents. Subtract
integer multiples of the corresponding lower $C_x$ to remove them.
The induction applies to each, proving the formula by uniqueness.
There is the same assertion on the right by adjoints. Hence both
$C_z$ and $C_z^*$ have image in the trivial line on the space
constructed above. Write
\[
 C_z h^+=\kappa(\chi) h^+,\qquad
 C_z C_z^* h^+=b(\chi)h^+,\qquad b(\chi)=|\kappa(\chi)|^2.
\]

Here in fact $z=z^{-1}$, since $-w_0$ preserves the highest root.
Thus $\kappa$ is real and the matrix of $C_z$ on this space is
$\kappa h^+(h^+)^*/H$ with $H=\norm{h^+}^2$.
For a word in the $N_s$ a path from $h_u$ to $h_r$ with phase
$\chi(-\eta)$ has the following property. Delete the letters
where it used a diagonal term. The remaining product is
$r t_\eta u^{-1}$, because the changing terms send $u t_\xi$
to $r t_{\xi+\eta}$ for all $\xi$ by the box action formula.
Its length is at most the number of undeleted letters. In the
$(1,w_0)$ entry and at phase $\chi(-\lambda)$ this required product
is $z$ itself.

Hence no lower term of $C_z$ contributes, and the
unique fully changing path contributes exactly one. Consequently
\[
     [\chi(-\lambda)]\kappa=H v_0^{l_0}>v_0^{-l_0}.
\]
In particular $\kappa$ is nonconstant. It is real on a connected
torus, so $b$ is nonconstant as well. Fourier orthogonality gives
$\max b\ge\int b\,d\chi>Q^{l_0}$ with probability Haar.

For the root system $\Psi$ of coroots, put
$\varrho=\tfrac12\sum_{\gamma\in\Psi^+}\gamma$ and use a
$W$-invariant Euclidean product $(\ ,\ )$. A simple reflection
subtracts its simple root from $\varrho$, so $\varrho$ is a
weight of $\Psi$. In $-\varrho+Y_T$ take a vector $\omega$
of smallest norm, dominant by the $W$-stability of this coset.
For every positive $\gamma\in\Psi$ the integer
$2(\omega,\gamma)/(\gamma,\gamma)$ is zero or one, since
$\omega-\gamma$ cannot have smaller norm. Thus
$\mu=\varrho+\omega$ is strictly dominant in $Y_T$. Put
$x=w_0t_\mu$.

The inverse $t_{-\mu}w_0$ has length
$\ell(t_\mu)-l_0$, since $t_{-\mu}$ sends all positive finite
roots to negative affine roots. For the overlap
$m(\chi)=\ip{h^+}{N_x h^-}$ the frequency $\chi(-\mu)$ requires
\[
 \ell(t_\mu)-l_0\ge\ell(r t_\mu u^{-1})
         \ge\ell(t_\mu)+\ell(u)-\ell(r).
\]
Thus $u=1$, $r=w_0$, and the fully changing path contributes
$v_0^{-l_0}$ to this coefficient, with no other contribution.
In particular $m$ is not identically zero.

By real analyticity select a character with $b>Q^{l_0}$ and
$m\ne0$, and a second character where $b$ is different. Join lifts
of their arguments by a straight line. On the segment $m$ has
finitely many zeros. Delete their $b$-values from the interval
between the endpoint values intersected with $(Q^{l_0},\infty)$.
One can choose a nonempty open subinterval with lower endpoint
above $Q^{l_0}$ whose every value is attained with $m\ne0$.
Then $e_+N_x h^-$ is a nonzero multiple of $h^+$, so
$h^+\in U_{l_0+\ell(x)}$ by~\eqref{eq:proj} and $N_s=B_s-v_0$.
This proves the assertion with $j_0=\ell(t_\mu)$.
\end{proof}

\begin{lemma}\label{lem:triangular}
Let the diagram be connected and $Y_T$ the coroot lattice, as fixed above, so that $\W$ is the Coxeter group generated by the affine simple reflections of an irreducible root system. Let $w\in\W$. There is $\kappa_w\ge1$, depending only on $w$ and the
root system, with the following property. Let $\sigma$ be an action of
the local group, of residue cardinality $Q$, by unitary operators on a
Hilbert space, on whose pointwise $I$-fixed vectors $\HH$ acts by
finite coset sums, for instance a sequence quotient as above. Let $V$
be a subspace of the pointwise $I$-fixed space and $A\ge0$. If
\[
 \norm{\sigma(C_x)v}\le A\norm v\qquad(v\in V)
\]
for every full $x$ with $\ell(x)\le\ell(w)$, then
\begin{equation*}
 \norm{\sigma(N_w)v}\le\kappa_w\max\{A,Q^{l_0/2}\}\norm v
 \qquad(v\in V),
\end{equation*}
and for $\xi\in V$ and $g\in I\dot wI$,
\begin{equation*}
 Q^{\ell(w)/2}|\ip{\xi}{\sigma(g)\xi}|
   \le\kappa_w\max\{A,Q^{l_0/2}\}\norm{\xi}^2 .
\end{equation*}
\end{lemma}
\begin{proof}
For $P\in\Z[v_0]$ let $|P|_1$ be the sum of the absolute values of its
coefficients, so $|P(v_0)|\le|P|_1$ for $0\le v_0\le1$; here
$v_0=Q^{-1/2}\in(0,1]$.

\emph{Inversion.} Let $S=\{x\in\W:\ell(x)\le\ell(w)\}$. It is finite,
since each of its elements is a product of at most $\ell(w)$ affine
simple reflections. For $y\in S$ the expansion of $C_y$ involves only
$N_x$ with $\ell(x)<\ell(y)$ (see \cite{KL79}), so $x\in S$. Put $a_{yy}=1$ and
$a_{xy}=0$ for $x\ne y$, $\ell(x)\ge\ell(y)$. Then $(a_{xy})_{x,y\in S}=1+n$
with entries in $\Z[v_0]$, where $n_{xy}\ne0$ only if $\ell(x)<\ell(y)$.
Hence $n^{\ell(w)+1}=0$ and
\[
 (1+n)^{-1}=\sum_{i=0}^{\ell(w)}(-n)^i=(b_{xy})_{x,y\in S},
 \qquad b_{xy}\in\Z[v_0],\quad b_{yy}=1 .
\]
Thus $N_w=\sum_{x\in S}b_{xw}C_x$ with indeterminate $v_0$, and hence
after specialization at $v_0=Q^{-1/2}$.

\emph{Elementary bound.} For $u\in\W$, $T_u$ acts by the sum of
$\sigma(g)$ over the $\vol(I\dot uI)=Q^{\ell(u)}$ cosets $gI\subset
I\dot uI$. These operators are unitary, so
$\norm{\sigma(N_u)v}\le Q^{\ell(u)/2}\norm v$.

\emph{Nonfull elements.} Let $x\in S$ be not full, so $x$ lies in the
subgroup generated by a proper subset $J$ of the affine simple
reflections. As in the proof of Lemma~\ref{lem:interval}, this
subgroup fixes a vertex $P$ of the closed base alcove, since the walls
indexed by $J$ meet in a face of this simplex. Thus $P$ lies in the
closures of the base alcove and of its $x$-translate. Each of the
$\ell(x)$ walls separating these two alcoves (see \cite[Chapter~4]{Hu90}) therefore contains $P$.
For each positive root $\beta$ at most one wall $\{\beta=j\}$ contains
$P$. Hence $\ell(x)\le|\Phi^+|=l_0$. Every $x'$ in the expansion of
$C_x$ has $\ell(x')<\ell(x)\le l_0$. By the elementary bound and
$Q\ge1$,
\[
 \norm{\sigma(C_x)v}\le\Big(1+\sum_{x'\in S}|a_{x'x}|_1\Big)
                      Q^{l_0/2}\norm v\qquad(v\in V).
\]

\emph{Conclusion.} Put
\[
 \kappa_w=\sum_{x\in S}|b_{xw}|_1\Big(1+\sum_{x'\in S}|a_{x'x}|_1\Big)\ge|b_{ww}|_1=1 .
\]
It depends only on the Coxeter system of $\W$ and on $w$. For $v\in V$,
by the hypothesis on full $x$ and the preceding bound on the others,
\[
 \norm{\sigma(N_w)v}\le\sum_{x\in S}|b_{xw}(v_0)|\,\norm{\sigma(C_x)v}
   \le\kappa_w\max\{A,Q^{l_0/2}\}\norm v .
\]
Finally~\eqref{eq:cell} gives
$Q^{\ell(w)/2}|\ip{\xi}{\sigma(g)\xi}|=|\ip{\xi}{\sigma(N_w)\xi}|
\le\norm{\xi}\norm{\sigma(N_w)\xi}$ for $g\in I\dot wI$.
\end{proof}

\begin{lemma}\label{lem:tensoroccur}
Fix $m\ge1$, a number field $E'$ and a place $u$ of residue
cardinality $Q$. Let $\sigma$ and $\sigma^{(m)}$ be the sequence
quotient actions of Section~\ref{sec:tower} at $u$, for the same
ultrafilter, of $G$ and of $G^m$, and let $U_j$ and $U_j^{(m)}$ be the
corresponding spans. There is a linear isometric map $\iota$ from the
algebraic tensor product of $m$ copies of the space of $\sigma$ to the
space of $\sigma^{(m)}$ such that
\[
 \sigma^{(m)}(g_1,\dots,g_m)\,\iota(\eta_1\otimes\cdots\otimes\eta_m)
   =\iota(\sigma(g_1)\eta_1\otimes\cdots\otimes\sigma(g_m)\eta_m),
\]
\[
 \iota(U_{j_1}\otimes\cdots\otimes U_{j_m})\subset
         U^{(m)}_{j_1+\cdots+j_m},\qquad
 C_y\,\iota(h_1\otimes\cdots\otimes h_m)
   =\iota(C_{y_1}h_1\otimes\cdots\otimes C_{y_m}h_m)
\]
for $y=(y_1,\dots,y_m)\in\W^m$ and pointwise $I$-fixed $h_k$. More generally $(b_1\otimes\cdots\otimes b_m)\,\iota(h_1\otimes\cdots\otimes h_m)=\iota(b_1h_1\otimes\cdots\otimes b_mh_m)$ for $b_k\in\HH$ acting in the $k$-th factor. In
particular, if $b_k$ occurs at $(y_k,j_k)$ for $G$ $(1\le k\le m)$,
then $b_1\cdots b_m$ occurs at $(y,j_1+\cdots+j_m)$ for $G^m$.
\end{lemma}
\begin{proof}
\emph{The map.} The adelic quotient of $G^m$ is $X^m$, and its
invariant probability is the product measure, by uniqueness
(Section~\ref{sec:tower}). For classes $\eta_k=[(f_{k,n})_n]$ put
$F_n(x_1,\dots,x_m)=\prod_kf_{k,n}(x_k)$. By Fubini
\[
 \ip{F_n}{F_n'}=\prod_{k=1}^m\ip{f_{k,n}}{f_{k,n}'} .
\]
Hence $\norm{F_n}=\prod_k\norm{f_{k,n}}$ is bounded, and $F_n$ tends
to zero along the ultrafilter if one factor does. So the class of
$(F_n)$ depends only on the $\eta_k$, multilinearly, and defines
$\iota$ on the algebraic tensor product. The ultralimit of a product of
bounded sequences is the product of the ultralimits, so
$\ip{\iota(\otimes_k\eta_k)}{\iota(\otimes_k\eta_k')}=\prod_k\ip{\eta_k}{\eta_k'}$.
By sesquilinearity $\iota$ is isometric for the tensor product inner
product. Right translation by $(g_1,\dots,g_m)$ acts on $F_n$ in each
variable separately, which gives the intertwining identity.

\emph{Hecke operators.} The Iwahori subgroup of $G^m$ is $I^m$, the
affine Weyl group is $\W^m$ with the affine simple reflections of the
factors, and $W^m$ is the finite Weyl group. By the intertwining
identity, $\iota$ maps tensors of pointwise $I$-fixed vectors to
pointwise $I^m$-fixed vectors. For $x=(x_1,\dots,x_m)$ the cosets in
$I^m\dot xI^m/I^m$ are the products of the cosets in $I\dot x_kI/I$.
Their number gives $\ell(x)=\sum_k\ell(x_k)$, and the finite coset sums
give
\[
 N_x\,\iota(h_1\otimes\cdots\otimes h_m)
     =\iota(N_{x_1}h_1\otimes\cdots\otimes N_{x_m}h_m).
\]
By linearity the same holds for $b_1\otimes\cdots\otimes b_m$ with $b_k\in\HH$.
For a simple reflection $s$ of the $k$-th factor, $N_s$ and
$B_s=N_s+v_0$ act through the $k$-th factor alone. In particular
$\iota$ maps $V_-(\sigma)\otimes\cdots\otimes V_-(\sigma)$ into
$V_-(\sigma^{(m)})$. If $\mathrm w_k$ is a word of length at most $j_k$
in the $B_s$ of $G$ and $\xi_k\in V_-(\sigma)$, then
$\iota(\otimes_k\mathrm w_k\xi_k)=\mathrm w_1\cdots\mathrm w_m\,
\iota(\otimes_k\xi_k)$, with $\mathrm w_k$ read in the $k$-th factor.
This is a word of length at most $\sum_kj_k$ applied to a vector of
$V_-(\sigma^{(m)})$. Linearity gives the inclusion of spans.

\emph{Kazhdan--Lusztig elements.} The product $\prod_kC_{y_k}$, with
$C_{y_k}$ in the $k$-th factor, is bar invariant, since the bar
involution for $G^m$ inverts $v_0$ and sends each $N_s$ to $N_s^{-1}$.
Expanding, it equals $N_y$ plus a combination of $N_x$ with
$\ell(x)<\ell(y)$ whose coefficients are products of elements of
$\Z[v_0]$, at least one factor lying in $v_0\Z[v_0]$. By uniqueness it
is $C_y$. With the preceding display this gives the stated identity
for $C_y$, and also for $C_y^*=C_{y^{-1}}$.

\emph{Occurrence.} Let $0\ne h_k\in U_{j_k}$ with
$C_{y_k}C_{y_k}^*h_k=b_kh_k$. Then $h=\iota(\otimes_kh_k)\in
U^{(m)}_{j_1+\cdots+j_m}$, $\norm h=\prod_k\norm{h_k}\ne0$ and
$C_yC_y^*h=b_1\cdots b_m\,h$.
\end{proof}

\begin{prop}\label{prop:gap}
Hypothesis~\ref{hyp:gap} implies Hypothesis~\ref{hyp:deep}.
It suffices to test $y=(w^{-1},z)$ for full $w$, with $z$ as in
Lemma~\ref{lem:interval}.
\end{prop}
\begin{proof}
Let $\xi\ne0$ be as in the deep estimate. The space $R_0=\HH\xi$
has dimension at most $d$ and reduces the Hecke action. Its
filtration by word length stabilizes by step $d$, since equality
at consecutive steps implies invariance by all generators. Hence
$R_0\subset U_d$. The number $B=\norm{C_w|_{R_0}}^2$ occurs at
$(w^{-1},d)$ by taking a top eigenvector of $C_w^*C_w$ on $R_0$.

Let $x$ be full and $B_x=\norm{C_x|_{R_0}}^2$, so that $B_x$ occurs
at $(x^{-1},d)$ as for $w$. Let $(a,b)$ be the interval of
Lemma~\ref{lem:interval} and suppose $B_x>0$. For
$t\in((B_xa)^2,(B_xb)^2)$ the number $\sqrt t/B_x\in(a,b)$ occurs at
$(z,j_0)$. By Lemma~\ref{lem:tensoroccur} with $m=4$, applied to
$B_x,\sqrt t/B_x,B_x,\sqrt t/B_x$, the number $t$ occurs at
$((y,y),2(d+j_0))$ with $y=(x^{-1},z)$. Thus $(B_xa)^2\le c_xQ^M$, with
$c_x$ the constant of Hypothesis~\ref{hyp:gap} for $y$, or this open
interval would contradict that hypothesis. Since $a>Q^{l_0}$,
\[
 \norm{C_x|_{R_0}}\le c_x^{1/4}Q^{M/4-l_0/2},
\]
also for $B_x=0$. Use this for the finitely many full $x$ with
$\ell(x)\le\ell(w)$, taking finitely many maxima first of cardinality
thresholds and then of depth thresholds. Lemma~\ref{lem:triangular}
with $V=R_0$ and $A=\max_xc_x^{1/4}Q^{M/4-l_0/2}$ gives~\eqref{eq:deep}
with $c=\kappa_w\max\{1,\max_xc_x^{1/4}\}$ and
$N=\lceil\max\{l_0/2,M/4-l_0/2\}\rceil$, since $Q\ge1$. This exponent
precedes the choice of $p,d,w$.
\end{proof}

\subsection{One missing value suffices}\label{subsec:onegap}

\sectionopening{In this subsection, we determine the range of auxiliary
eigenvalues in Lemma~\ref{lem:zero} and deduce the single omission criterion
of Proposition~\ref{prop:singleomit}.}

The following calculation uses no automorphic upper bound. The positive value
omitted on the product may depend on the place, and we need no uniform
positive lower bound for it.

\begin{lemma}\label{lem:signspan}
Let $\mathcal F$ be as in the proof of Theorem~\ref{th:slow} and
$j_*=\max_{\nu\in\mathcal F}\ell(t_\nu)$. Let $\sigma$ be the sequence
quotient action of Section~\ref{sec:tower} for $G$ at some place, or
any action of the local group by unitary operators on whose pointwise
$I$-fixed vectors $\HH$ acts by finite coset sums, and define $U_j$
for $\sigma$ as above. Then
\[
 U_j=U_{j_*}=\HH\,V_-(\sigma)\qquad(j\ge j_*),
\]
where $\HH\,V_-(\sigma)$ is the linear span of the vectors $a\xi$,
$a\in\HH$, $\xi\in V_-(\sigma)$.
\end{lemma}
\begin{proof}
Since $B_s=N_s+v_0\in\HH$, every $U_j$ lies in $\HH\,V_-(\sigma)$, and
$U_{j_*}\subset U_j$ for $j\ge j_*$. It remains to show
$\HH\xi\subset U_{j_*}$ for $\xi\in V_-(\sigma)$.

By definition of $V_-$, $T_s\xi=-\xi$ for every finite simple $s$.
For $a\in W$ with reduced word $s_1\cdots s_k$, \eqref{eq:IM} gives
$T_a=T_{s_1}\cdots T_{s_k}$, so $T_a\xi=(-1)^{\ell(a)}\xi$. By
\eqref{eq:bern}, $\HH=\sum_{a\in W}RT_a$, hence $\HH\xi=\Theta(R)\xi$.

The monomials $X^\nu$, $\nu\in\mathcal F$, generate $R$ over $R^W$
(proof of Theorem~\ref{th:slow}). Write $f\in R$ as
$f=\sum_{\nu\in\mathcal F}X^\nu g_\nu$ with $g_\nu\in R^W$. By
\eqref{eq:bern}, $\Theta(g_\nu)$ is central, hence commutes with every
$T_s$; it preserves pointwise $I$-fixed vectors. So
$\xi_\nu=\Theta(g_\nu)\xi\in V_-(\sigma)$. Each $\nu\in\mathcal F$ is a
nonnegative combination of the dominant $\gamma_i$, hence dominant, and
$\Theta(X^\nu)=N_{t_\nu}$. Thus
\[
 \Theta(f)\xi=\sum_{\nu\in\mathcal F}N_{t_\nu}\xi_\nu .
\]
Take a reduced word $t_\nu=s_1\cdots s_k$ in affine simple reflections,
$k=\ell(t_\nu)\le j_*$. By~\eqref{eq:IM}, $N_{t_\nu}=N_{s_1}\cdots
N_{s_k}$, and substituting $N_s=B_s-v_0$ expresses it as a combination
of words of length at most $k$ in the $B_s$. Hence
$N_{t_\nu}\xi_\nu\in U_{j_*}$ and $\Theta(f)\xi\in U_{j_*}$.
\end{proof}

\begin{lemma}\label{lem:zero}
Let $z,j_0$ be as in Lemma~\ref{lem:interval} with the choice
$\mu=\varrho+\omega$ there and put
$j_*=\max_{\nu\in\mathcal F}\ell(t_\nu)$ with $\mathcal F$
from Section~\ref{sec:cancel}. Define
\begin{equation}\label{eq:boxend}
 D_\lambda=\prod_{\gamma\in\Psi^+}
       \frac{(\lambda+\varrho,\gamma)}{(\varrho,\gamma)},
 \qquad B_{\max}=Q^{l_0}P_W(Q^{-1})^2D_\lambda^2,\qquad
 \lambda=\theta^\vee .
\end{equation}
For every $Q$ the maximum of $|\kappa|^2$ on the unitary
torus is $B_{\max}>2Q^{l_0}$. Every value of $[0,B_{\max}]$
occurs both at $(z,j_0)$ and at $(z,j_*)$.
\end{lemma}
\begin{proof}
\emph{The spherical scalar.} Keep the box model and
the notation of Lemma~\ref{lem:interval}; in particular
$v_0=Q^{-1/2}$, $l_0=|\Phi^+|$ and $\lambda=\theta^\vee$.
For a dominant cocharacter $d$, left multiplication by
$t_{-d}$ on the terms of $h_{1,n}$ is length additive for large
$n$ by the translation length formula. For fixed $d$
first omit the terms indexed by $\eta\in D_n$ for which
$\eta-d\notin D_n$. Their combined norm tends to zero
by orthogonality inside the box and the relative boundary
estimate. The operator $N_{t_{-d}}$ has fixed finite
norm, bounded by its $L^1$ norm. On the remaining terms
the change of index $\eta\mapsto\eta-d$ uses only cells
inside the given list. Its image omits a set of the
same relative size, and the phase contributes $\chi(d)$.
Thus
$N_{t_{-d}}h_1=\chi(d)h_1$. Taking adjoints, then using products
and inverses for differences of dominant cocharacters, gives
\[
 \ip{h_1}{\Theta(f)h}=f(\chi^{-1})\ip{h_1}{h}\qquad(f\in R).
\]
In particular an invariant $f$ acts on $h^+$ by this scalar.

Write $C_u(f)$ for the symmetrization in~\eqref{eq:sym} with
parameter $u$, distinguished here by its scalar subscript from
the Hecke basis $C_y$. We need
\begin{equation}\label{eq:plussym}
 e_+\Theta(f)e_+=\frac{\Theta(C_{v_0^2}(f))}{P_W(v_0^2)}e_+ .
\end{equation}
Indeed on $R e_+$ the action is
$L_s^+ f=Q sf+(Q-1)(f-sf)/(1-X^{-\alpha_i^\vee})$.
For $Z=X^{-\alpha_i^\vee}$,
$(Q-L_s^+)f=(1-QZ)(f-sf)/(1-Z)$.
As $A_{1/Q}(1-QZ)/(1-Z)$ is $s$-invariant, symmetrization
kills this difference. The image of $e_+$ consists of invariants, and
$C_{1/Q}(1)=P_W(1/Q)$ gives~\eqref{eq:plussym} as
in~\eqref{eq:sym}. These symmetrizations are polynomial in $u$
with Laurent polynomial coefficients, by the same cancellation
of the simple poles, also at $u=0$.

The exact calculation for all $Q$ is the spherical
identity of Lusztig \cite{Lu83} and Kato \cite{Kat82}, compare Nelsen and Ram
\cite[pp.~15, 21, Theorem 2.22(b)]{NR} for the weight lattice of
a reduced irreducible root system. Their system here is the
coroot system, their parameter is $Q^{1/2}$ and we use dominant
translations in its root lattice. We include a proof in this
lattice to fix the normalization.

Put
\[
  n_d=\ell(t_d)+l_0,\qquad H_d=v_0^{n_d}\one_{Kt_dK},\qquad u=v_0^2.
\] Let $W_d$ stabilize the dominant $d$. It is generated
by the simple reflections perpendicular to $d$. Indeed if $a$
stabilizes $d$ and $s$ is a left descent then
$\ip{\alpha_s}{d}=\ip{a^{-1}\alpha_s}{d}$ is both nonnegative
and nonpositive, so $s$ fixes $d$. Induct on length.
The cell $Kt_dK$ is the union of the Iwahori cells in $W t_d W$.
All the monomial representatives are present and convolution
with the two compact averages has no further support by~\eqref{eq:IM}.

The affine elements have unique expressions $a t_d b$ with $a$
minimal in $aW_d$ and $b\in W$, and
\[
        \ell(a t_d b)=\ell(t_d)-\ell(a)+\ell(b).
\]
In fact a minimal representative sends the positive roots of the
stabilizer subsystem to positive roots by the simple descent test.
This implies length additivity on its right by $W_d$, hence
uniqueness. Each suffix $a'$ of its reduced expression is itself
minimal. When prepending $s$ to $a'$ in that expression the
positive root $(a')^{-1}\alpha_s$ is inverted by $sa'$ and
therefore has strictly positive $d$-pairing. The inverse
translation lowers its level below zero. Thus each such step
shortens $a't_d$. On the right $a t_d$ sends all positive finite
roots to positive affine roots, by positive level or by minimality
at level zero. This proves the length calculation, including for
singular $d$. In particular $t_d w_0$ is uniquely longest.

Summing cell volumes and using $P_W(Q)=Q^{l_0}P_W(u)$ gives
$v_0^{2n_d}\vol(Kt_dK)=P_W(u)^2/P_{W_d}(u)$. Also
$C_{w_0}=v_0^{l_0}\one_K=v_0^{-l_0}P_W(u)e_+$ by the descent
calculation and the leading coefficient. The function
$e_+\Theta_d e_+$ is constant on the cell with integral
$v_0^{-\ell(t_d)}$. Hence by~\eqref{eq:plussym}
\[
 H_d=\Theta(F_d(u))C_{w_0},\qquad
             F_d(u)=C_u(X^d)/P_{W_d}(u)\in R^W[u].
\]
For polynomiality, group the symmetrization by cosets of $W_d$.
The factors of $A_u$ outside its root subsystem are permuted by
$W_d$ and the sum on the subsystem contributes $P_{W_d}(u)$.
This gives divisibility over the fraction field, and then over
$R$ by monic polynomial division.

Expand $C_z$ in the disjoint $H_d$ by bi-invariance. Their
coefficients are precisely the coefficients of $N_{t_d w_0}$ in
$C_z$. Thus $C_z=\Theta(F(v_0))C_{w_0}$ with $F(v_0)\in R^W[v_0]$
and $F(0)=C_0(X^\lambda)$ by triangularity. All identities with
Laurent polynomial coefficients hold with indeterminate parameter
since they hold at infinitely many prime powers. For dominant $d$,
length additivity in $w_0t_{-d}=t_{-w_0d}w_0$ gives
\[
 \overline{\Theta_d}=N_{t_{-d}}^{-1}
       = N_{w_0}^{-1}\Theta_{w_0d}N_{w_0}.
\]
Extend by inverses to every $d$. For a central polynomial the
Weyl action and conjugation disappear, leaving just inversion
of $v_0$. Since the map $f\mapsto\Theta(f)C_{w_0}$ is injective
by~\eqref{eq:bern}, bar invariance implies
$F(v_0)=F(v_0^{-1})$. This polynomial is constant, so
\begin{equation}\label{eq:limitk}
 v_0^{l_0}\kappa(\chi)=P_W(u) C_0(X^\lambda)(\chi^{-1}).
\end{equation}

\emph{The maximum.} For a weight $\nu$ of $\Psi$ put
$\mathfrak a_\nu=\sum_{a\in W}\det(a)X^{a\nu}$. In its
weight lattice one has
\begin{equation}\label{eq:boxalternant}
 \mathfrak a_{\varrho}=X^{\varrho}
       \prod_{\gamma\in\Psi^+}(1-X^{-\gamma}),
 \qquad C_0(X^\lambda)=
           \mathfrak a_{\lambda+\varrho}/\mathfrak a_{\varrho}.
\end{equation}
For the Weyl denominator formula compare
\cite[Proposition 2.10(a), pp.~13--14]{NR}.
Indeed the displayed product with its prefactor is alternating
under the simple reflections. Its exponents have the form
$\varrho-\delta$ for $\delta$ in the nonnegative simple root
cone. A singular exponent has zero coefficient by reflection.

Every regular dominant weight is $\varrho+\nu'$ with $\nu'$
dominant. If $\nu'=-\delta$, pairing with $\nu'$ forces
$\nu'=0$. The leading coefficient is one. This proves the
first identity and symmetrization gives the second.
The quotient belongs to $R$ by the earlier pole cancellation.

Write $C_0(X^\lambda)=\sum_\eta m_\eta X^\eta$. We recall
the positivity argument to justify taking the maximum at one.
Expansion in negative simple roots gives $m_\lambda=1$ and
$\eta\le\lambda$ on the support, in the order of $\Psi$.
Indeed $\lambda+\varrho-a(\lambda+\varrho)$ is a nonnegative
sum of positive roots by telescoping along a reduced word.
For $\eta$ dominant the coefficients satisfy Freudenthal's
recursion, compare \cite[Chapter~3, Theorem 5.1, pp.~74--75]{El}
for a dominant integral highest weight in characteristic zero.

Here it follows directly from~\eqref{eq:boxalternant}.
Use $\nabla X^\nu=\nu X^\nu$ and
$\Delta X^\nu=(\nu,\nu)X^\nu$; each alternant is a
$\Delta$-eigenvector. Apply $\Delta$ to
$\mathfrak a_{\varrho} C_0(X^\lambda)$, divide by
$\mathfrak a_{\varrho}$, and use
\[
   \frac{\nabla\mathfrak a_{\varrho}}{\mathfrak a_{\varrho}}
     =\varrho+\sum_{\gamma\in\Psi^+}\gamma
                    \sum_{j\ge1}X^{-j\gamma}.
\]
The product rule and comparison at $X^\eta$ give
\[
 \big(\|\lambda+\varrho\|^2-\|\eta+\varrho\|^2\big)m_\eta
   =2\sum_{\gamma\in\Psi^+}\sum_{j\ge1}
             (\eta+j\gamma,\gamma)m_{\eta+j\gamma}.
\]

The sums for an individual coefficient are finite.
For dominant $\eta<\lambda$ the left multiplier is positive
by pairing $\lambda-\eta$ with $\lambda+\eta+2\varrho$.
The right multipliers are positive, and the indicated indices
have strictly larger norm than $\eta$. The coefficients are
$W$-invariant. Descending through the finitely many norms
on the support, taking a dominant representative each time,
gives $m_\eta\ge0$.

For real $t$ set $\chi_t(\eta)=\exp(-it(\varrho,\eta))$
on the whole weight lattice of $\Psi$ for the alternant
calculation. For our Hecke action we restrict this character
to the root lattice $Y_T$.
In the evaluation of $\mathfrak a_\nu$ at $\chi_t^{-1}$,
interchange $\nu$ and $\varrho$ by replacing $a$ by $a^{-1}$.
The denominator formula then gives
\[
     \mathfrak a_\nu(\chi_t^{-1})
        =\prod_{\gamma\in\Psi^+}2\mathrm i
                          \sin\big(t(\nu,\gamma)/2\big).
\]
Hence the limit of the quotient in~\eqref{eq:boxalternant}
at zero is $D_\lambda$. By nonnegativity this is the
maximum modulus. Formula~\eqref{eq:limitk} gives
\eqref{eq:boxend}. The distinct frequencies $\pm\lambda$
in $\kappa$ have coefficients of modulus $H v_0^{l_0}$
by reality and Lemma~\ref{lem:interval}. Hence
$B_{\max}\ge\int|\kappa|^2>2Q^{l_0}$.

\emph{Passage from sign to the spherical line.}
Using the matrix coefficient corresponding to $h_1$ as above, we have
\[
 \ip{h_1}{e_+\Theta(f) h^-}
       = P_W(Q)^{-1}\left(\sum_{a\in W}L_a f\right)(\chi^{-1}),
\]
where $L_a$ is the product of the sign operators $L_s$ in
Section~\ref{sec:arthur}. Indeed $T_a h_1=h_a Q^{\ell(a)/2}$
for $a\in W$ and the sign module formula applies to $h^-$.
We claim
\begin{equation}\label{eq:boxmixed}
      \sum_{a\in W}L_a f
       =\prod_{\gamma\in\Psi^+}\frac{Q-X^{-\gamma}}{1-X^{-\gamma}}
                     \sum_{a\in W}\det(a)\,a f .
\end{equation}
In the crossed product over the rational function field,
right multiplication of the left operator by any simple
reflection negates it.

Indeed pair the words ending in that
descent with the shorter words. The common right factor is
$1+L_s=M_{(Q-Z)/(1-Z)}(1-s)$, $Z=X^{-\alpha_s^\vee}$,
where $M$ denotes multiplication after taking the difference.
Thus the coefficients of the Weyl elements alternate.
The coefficient of $w_0$ comes only from choosing every
reflection in $L_{w_0}$. The successive root directions
are then exactly $\Psi^+$ and each factor has a minus
sign, proving~\eqref{eq:boxmixed}.

Let $\beta$ be the highest root of $\Psi$. It has full
support since the diagram is connected. Otherwise a simple
root adjacent to its support would pair negatively with it
and reflection would increase it. Thus
$2(\lambda,\beta)/(\beta,\beta)\ge1$, since $\lambda$ is a
nonzero dominant weight. For $t_0=2\pi/(\varrho+\lambda,\beta)$,
every $0<t<t_0$ and $\gamma\in\Psi^+$ satisfy
\[
  0<(\varrho,\gamma)\le(\mu,\gamma)
       \le(\mu,\beta)\le(\varrho+\lambda,\beta).
\]
Here $\mu=\varrho+\omega$ and the last inequality uses
$2(\omega,\beta)/(\beta,\beta)\le1$.
Apply~\eqref{eq:boxmixed} with $f=X^\mu$ and $\chi=\chi_t$.
For $0<t<t_0$ no denominator vanishes, and the sine formula for
$\mathfrak a_\mu$ shows that the overlap is nonzero.
This holds also at $t=0$ by cancellation, since
$\mathfrak a_\mu/\mathfrak a_{\varrho}$ tends to the
positive product with $\omega$ in place of $\lambda$,
and every factor $Q-X^{-\gamma}$ tends to $Q-1$.

Consequently $e_+\Theta_\mu h^-$ spans the spherical line
for $0\le t<t_0$. With $x=w_0 t_\mu$ as in
Lemma~\ref{lem:interval}, length additivity gives
$e_+\Theta_\mu=Q^{l_0/2}e_+N_x$. This puts $h^+$ in
$U_{j_0}$, without an exceptional set of parameters.

By Lemma~\ref{lem:signspan} for the sequence quotient containing the
box model, $h^+\in\HH h^-\subset U_{j_*}$.

Finally $|\kappa(\chi_t)|^2$ varies continuously from
$B_{\max}$ at $t=0$ to zero at $t=t_0$. The numerator
in~\eqref{eq:boxalternant} vanishes at the latter point
by its factor for $\beta$, and the denominator does not,
since $(\varrho,\beta)<(\varrho+\lambda,\beta)$. Hence
every positive value up to $B_{\max}$ is attained with
$h^+$ in both indicated spans. The value zero is already
attained on $h^-$ since $C_z^*$ kills the sign line.
\end{proof}

\begin{prop}[Regular norm in the spherical corner]\label{prop:boxnorm}
For any invariant Laurent polynomial $F\in R^W$ one has
\[
 \|\lambda_L(\Theta(F)e_+)\|=\max_{\chi}|F(\chi)| ,
 \qquad
 \|\lambda_L(C_z C_z^*)\|=B_{\max},
\]
where $\lambda_L$ denotes the regular representation and
$\chi$ runs over unitary characters of $Y_T$.
\end{prop}
\begin{proof}
The lower inequality follows from the same boxes as in
Lemma~\ref{lem:interval}, now in the regular action with
initial unit vector $\one_I$. The vectors indexed by
distinct cells are orthonormal because the normalized
indicators have disjoint supports. The finitely many
translations of a box used for any fixed Hecke element
have relative boundary tending to zero. In the resulting
sequence space the spherical vector has eigenvalue
$F(\chi^{-1})$, by the $h_1$ calculation in
Lemma~\ref{lem:zero}. The norm on that space cannot
exceed the original operator norm.

For the upper bound use the orthogonality of the
Hall--Littlewood polynomials \cite{Mac71}, compare
\cite[Proposition 3.4 and (3.5), pp.~23--24]{NR}
for the weight lattice, with parameter $u=Q^{-1}$.
We give the argument in our lattice and normalization.
Give the unitary torus the finite measure
$|A_u|^{-2}\,d\chi$, with $d\chi$ probability Haar.
The density is the continuous product
\[
     \prod_{\gamma\in\Psi^+}
           \frac{|1-X^{-\gamma}|^2}{|1-uX^{-\gamma}|^2}
\]
and is $W$-invariant. Write $M_d$ for the sum of the
distinct monomials in the orbit of a dominant $d\in Y_T$,
and $P_d=C_u(X^d)$. Then
\[
      P_d=P_{W_d}(u)M_d+\sum_{a<d}c_{da} M_a .
\]

Indeed expand the symmetrization in negative simple roots.
After a Weyl change each positive direction kept has constant
factor one, each reversed direction has constant factor $u$,
and all remaining terms lower the exponent. The leading
exponent $d$ comes only from the stabilizer $W_d$, giving
the indicated sum of $u^{\ell(w)}$. These expansions can
be taken in the power series ring in the negative simple
roots after extracting $X^d$. The result is a Laurent
polynomial by the pole cancellation already proved.

For this measure, invariance gives
\[
   \ip{M_a}{P_d}_u
      =|W|\int\overline{M_a}\,X^d
                           \frac{1}{\overline{A_u}}\,d\chi .
\]
The reciprocal in the integral expands absolutely in
positive roots, with constant term one, since $0<u<1$.
Thus the integral is zero unless a translate of $a$
dominates $d$ in the root order, which implies $a\ge d$.
For $a=d$ the integral is one. Triangularity gives
orthogonality of distinct $P_d$ and
$\|P_d\|_u^2=|W|P_{W_d}(u)$. In particular their norms
are bounded below independently of $d$.

Expand $F^n=\sum_d b_{nd}P_d$. If the support of $F$
lies in the ball of radius $r$, only $\|d\|\le n r$
are needed. Indeed downward elimination in the triangular
formula stays in this ball, since for $a<d$ dominant,
$(d-a,d+a)\ge0$. Thus there are $O_F((1+n)^{\operatorname{rank}Y_T})$
terms. Orthogonality and the finite mass give
$|b_{nd}|\le c_Q\|F\|_\infty^n$. For each such $d$,
\eqref{eq:plussym} and Lemma~\ref{lem:reg} give
\[
 \|\lambda_L(\Theta(P_d)e_+)\|
    =P_W(u)\|\lambda_L(e_+N_{t_d}e_+)\|
    \le P_W(u)(1+\ell(t_d))^{l_0} Q^{l_0/2} .
\]
Here $\ell(t_d)=O_F(1+n)$ by the translation formula.

The operator for $\Theta(F)e_+$ is normal since the
spherical corner is a commutative $*$-algebra by
\eqref{eq:plussym} and~\eqref{eq:bern}. Its $n$-th
power is the operator for $\Theta(F^n)e_+$. Taking $n$-th
roots of the preceding polynomial times $\|F\|_\infty^n$
proves the upper bound. Finally the formula for $C_z$
in the proof of~\eqref{eq:limitk} gives the second equality.
\end{proof}

Set $J=2(j_*+j_0)$. We keep four factors for compatibility with
the squared moments below.

\begin{hyp}[Single omission]\label{hyp:single}
There is $M\ge0$ such that for every prime $p$ and full $w$ there
is $c>0$ with the following property. For all sufficiently large
$Q$ and then all sufficiently large ramification indices depending
on $Q$, at each place above $p$ with these invariants at least one
number in $(0,cQ^M]$ does not occur on the product quotient at
\[
                   ((w^{-1},z,w^{-1},z),J).
\]
\end{hyp}

\begin{prop}\label{prop:singleomit}
Hypothesis~\ref{hyp:gap} implies Hypothesis~\ref{hyp:single} with
the same exponent. The latter implies Hypothesis~\ref{hyp:deep}
with $N=\lceil\max\{l_0/2,M/4-l_0/2\}\rceil$.
\end{prop}
\begin{proof}
For the first implication use just the interval between
$2cQ^M$ and $3cQ^M$ in Hypothesis~\ref{hyp:gap}.
For the second, let $\xi$ and $R_0=\HH\xi$ be as in the proof of
Proposition~\ref{prop:gap}. Since $\xi\in V_-(\sigma)$,
Lemma~\ref{lem:signspan} gives $R_0\subset U_{j_*}$. Let $x$ be full
and $B=\norm{C_x|_{R_0}}^2$. As in that proof, a top eigenvector of
$C_x^*C_x$ on $R_0$ shows that $B$ occurs at $(x^{-1},j_*)$. Suppose
$B>0$. For $t\in[0,B^2B_{\max}^2]$ the number $\sqrt t/B\in[0,B_{\max}]$
occurs at $(z,j_0)$ by Lemma~\ref{lem:zero}. By
Lemma~\ref{lem:tensoroccur} with $m=4$, applied to
$B,\sqrt t/B,B,\sqrt t/B$, the number $t$ occurs at
$((x^{-1},z,x^{-1},z),2j_*+2j_0)$, and $2j_*+2j_0=J$. Thus the entire
closed interval $[0,B^2B_{\max}^2]$ occurs there. Since
$B_{\max}>2Q^{l_0}$ by Lemma~\ref{lem:zero}, it contains
\begin{equation}\label{eq:filled}
                       (0,4B^2Q^{2l_0}) .
\end{equation}
A number in $(0,c_xQ^M]$ which does not occur, with $c_x$ from
Hypothesis~\ref{hyp:single} for $x$, therefore exceeds
$B^2B_{\max}^2$. So $4B^2Q^{2l_0}<B^2B_{\max}^2<c_xQ^M$ and
\[
 \norm{C_x|_{R_0}}=\sqrt B<(c_x/4)^{1/4}Q^{M/4-l_0/2},
\]
also when $B=0$. Take the finitely many full $x$ with
$\ell(x)\le\ell(w)$ and the maxima of their thresholds, first in $Q$
and then in the depth. Lemma~\ref{lem:triangular} with $V=R_0$ and
$A=\max_x(c_x/4)^{1/4}Q^{M/4-l_0/2}$ gives~\eqref{eq:deep} with
$N=\lceil\max\{l_0/2,M/4-l_0/2\}\rceil$. The thresholds so obtained
are independent of $d$.
\end{proof}

\begin{cor}[Two factors]\label{cor:twoomit}
The alternative assertion with just $G^2$, the pair $(w^{-1},z)$,
length $2j_*$ and a single omitted number in $(0,cQ^M]$ also
implies Hypothesis~\ref{hyp:deep}. One can take
$N=\lceil\max\{l_0/2,M/2-l_0/2\}\rceil$.
\end{cor}
\begin{proof}
Tensor the $B$-eigenvector of Proposition~\ref{prop:singleomit}
with the auxiliary vectors in $U_{j_*}$ from
Lemma~\ref{lem:zero}, using Lemma~\ref{lem:tensoroccur} with $m=2$.
This gives $[0,B B_{\max}]$.
When $B>0$ we obtain $2B Q^{l_0}<B B_{\max}<cQ^M$,
and Lemma~\ref{lem:triangular} applies as in
Proposition~\ref{prop:singleomit}.
\end{proof}

\begin{cor}[Matched orientations]\label{cor:triple}
A single omission with the same quantifiers on $G^3$ at
\[
                  ((w^{-1},w,z),3j_*)
\]
suffices for Hypothesis~\ref{hyp:deep}, with $N=\lceil\max\{l_0/2,(M-l_0)/4\}\rceil$.
In this criterion inversion of the product word interchanges just the
first two factors.
\end{cor}
\begin{proof}
Let $u\in R_0$ be a top eigenvector as in the proof of
Proposition~\ref{prop:gap}. If $B>0$, $C_wu\ne0$ is an eigenvector
for $C_w C_w^*$ with the same eigenvalue $B$. Both vectors belong to
$U_{j_*}$ by Lemma~\ref{lem:signspan}. Tensor $u$ and $C_wu$ with the
vectors of Lemma~\ref{lem:zero}. By Lemma~\ref{lem:tensoroccur} with
$m=3$, every value in $[0,B^2 B_{\max}]$ occurs.
Thus $2B^2 Q^{l_0}<B^2 B_{\max}<cQ^M$ and we conclude as before.
\end{proof}

\begin{remark}[What is used from spherical analysis]
The roles of the two types of vector can be seen at a
single finite panel. There $B_s=Q^{-1/2}(T_s+1)$ vanishes
on finite sign and acts on the spherical space by
$Q^{1/2}+Q^{-1/2}$. In positive rank the ranges of $e_+$
and $\sg$ are orthogonal, since $T_s$ is self-adjoint
with different eigenvalues on them. An upper estimate
obtained just on the first range cannot be applied to a
vector in the second by inserting $e_+$.

The auxiliary factors in~\eqref{eq:filled} use an
\emph{existence} assertion. The finite translates in the proof
of Lemma~\ref{lem:interval} supply the regular Hecke test,
and the computation with $e_+$ in Lemma~\ref{lem:zero}
and passage to the short translates of sign supply the
specified auxiliary eigenvalues. This needs no upper bound
on the possible spherical parameters. The unknown value
$B$ concerns $C_w^*C_w$ on the span generated by sign.
The two scalar factors for the opposite orientations have product equal to
the eigenvalue of $C_y C_y^*$. Indeed the equations
$C_y\xi_1=\sqrt t\,\xi_0$ and
$C_y^*\xi_0=\sqrt t\,\xi_1$ for $t>0$ and
$0\ne\xi_0\in U_J$
are equivalent to an occurrence with
$\xi_1=t^{-1/2}C_y^*\xi_0$, with the corresponding increase
of the short word bound. One must still construct the two
local classes with those equations. This explains the
appearance of both orientations below.
\end{remark}

\subsection{Signed moments and a small positive value}\label{subsec:small}

\sectionopening{In this subsection, we use the first nonzero moments of two
signed measures to choose a positive value for Hypothesis~\ref{hyp:single}.}

Write $m_w(x)$ for the coefficient of $N_x$ in $C_w$
at $v_0=1$. By Elias and Williamson \cite[Corollary 1.2(1), p.~5 and
Section 3.2, p.~15]{EW} the coefficients of $C_w$ in the $N_x$
basis are polynomials with nonnegative coefficients.
Their equal-parameter Coxeter algebra has $H_s=N_s$ and
$\underline H_s=N_s+v_0$. In particular $m_w(x)\ge0$ and
$m_w(1)>0$. For strictness use the descent recursion of
Lemma~\ref{lem:interval}. Inductively $\deg a_{x,w}\le\ell(w)-\ell(x)$
and at $x=1$ the term $v_0 a_{1,sw}$ has degree $\ell(w)$ with
leading coefficient one, whereas $a_{s,sw}$ and all lower
corrections have smaller degree.

For $x=t_{\lambda_x}u_x$, strictly dominant weight $P$ and strictly
dominant coweight $\nu$, put $h(u)=\ip{P-uP}{\nu}$. For $u\ne1$
this is positive by telescoping along a reduced expression, since
the successive roots are positive. Thus
$L(X)=\prod_{u\ne1}(X-h(u))$ has $L(0)\ne0$ and
\[
 \sum_x (-1)^{\ell(x)}m_w(x)L(h(u_x))
        =L(0)\sum_{u_x=1}m_w(x)\ne0,
\]
using length parity equal to the determinant of the finite part.
At least one signed moment of order at most $|W|-1$ is nonzero,
independently of $\ell(w)$.

Replacing the height by
\[
 h(u_x)-A\ip{u_xP}{\lambda_x}+r(f(x)+A g(x))
\]
for fixed real $f,g$ preserves this nonvanishing for all sufficiently
large $A$ followed by all sufficiently large $r$, by polynomial
nonvanishing first at $r=0$ and then in $r$. For the doubled element
$(w,w)$ use additive height. If $j$ is the first nonzero order
and the corresponding moment is $m$, binomial expansion gives first
nonzero order $2j$ and moment $\binom{2j}{j}m^2>0$.

For a single omission one can dispense with the uniform bound
on moment order. Use $D_0=D$ and
$D_1=D^{-1}$ for the two orientations of a nonidentity element
in an affine Weyl group or a product of them. Choose a height
$H$ with $H(1)=0$ and $H(x)>0$ elsewhere. For example, suppose
\[
          H(xs)-H(x)=a_s'\psi(x\alpha_s)
\]
for each simple affine reflection, with $a_s'>0$ and $\psi$
a linear functional strictly positive on positive real affine roots. The required
positivity follows along reduced expressions.

With $a_s'=1$ one
can take the sum of $\psi$ over the positive real roots sent to
negative roots by $x^{-1}$. Indeed right multiplication by $s$
increases this set by $x\alpha_s$ when length goes up. Take
additive heights on products, using identical heights on copies
that are to be interchanged. Define finite signed measures
\begin{equation}\label{eq:profile}
       \mu_i=\sum_x(-1)^{\ell(x)}m_{D_i}(x)\delta_{H(x)/2},
       \qquad \mu_{ik}=\int x^k\,d\mu_i(x).
\end{equation}
Here the factor $1/2$ can be absorbed into $H$. Neither the choice
of a height nor identification with geometric weights is implicit
in the definition.

\begin{lemma}\label{lem:profiles}
Both measures have total mass zero and have strictly positive
mass at zero. Their first nonzero moments have the same sign if
$D=(y,y)$, if $D=(w^{-1},w,z)$ with $z$ as above,
or if $H$ is invariant under inversion.
\end{lemma}
\begin{proof}
A left descent gives $N_s C_{D_i}=v_0^{-1} C_{D_i}$.
At $v_0=1$ the sign character therefore kills $C_{D_i}$, which
gives $\mu_{i0}=0$. The zero atom has mass $m_{D_i}(1)>0$.
Interpolation at the finitely many distinct atoms shows that
some moment is nonzero. Under products the $C$-basis multiplies
by its triangular and bar characterizations.

Thus the measures
convolve. In the first case each orientation gives a convolution
square and the binomial calculation above applies. In the second
case the two measures coincide by the interchange of the first
two factors. In the third case use $x\mapsto x^{-1}$. This
preserves length, and the anti-involution $N_x\mapsto N_{x^{-1}}$
sends $C_D$ to $C_{D^{-1}}$ by bar invariance and triangularity.
\end{proof}

\proofstep{Inversion symmetry from a choice of line degrees}
The two-factor choice $D=(w^{-1},z)$ also works in
Lemma~\ref{lem:profiles} if $H(x^{-1})=H(x)$. In fact
$m_{D^{-1}}(x^{-1})=m_D(x)$ by reversal of the Hecke expansion,
giving equality of the two signed measures. We give a construction
tied to the weak height comparisons in the matrix model. This is
also a supply of integral cocycles for Section~\ref{sec:graded}.

Use the real coroot space of the group or product under study,
with a finite Weyl-stable list of weights $\mu_a$, counted with
multiplicity and spanning its dual. Write
\[
        B(u,v)=\sum_a\mu_a(u)\mu_a(v),\qquad
        h_a=\mu_a(\nu),
\]
where $\nu$ is a strictly dominant integral element of the coroot
lattice. The form is positive definite and invariant. Reflection
invariance gives
$2B(u,\alpha^\vee)=\alpha(u)B(\alpha^\vee,\alpha^\vee)$.
The sum of the weights is zero since it is invariant. Thus $B$
takes even diagonal values on the coroot lattice by reduction
modulo two.

For the column indexed by $b$ the lattice depths are
$\Delta_b(a)=\one_{h_a<h_b}$. At a simple affine wall
$\alpha_s=\alpha+k\delta$ use the doubled degree
\begin{equation}\label{eq:node}
          d_b(s)=kB(\alpha^\vee,\alpha^\vee)
                     -2\sum_{a:h_a<h_b}\mu_a(\alpha^\vee).
\end{equation}
Indeed the monomial reflection changes depth in the $\mu_a$
space to $k\mu_a(\alpha^\vee)+
\one_{(s_\alpha\mu_a)(\nu)<h_b}$. Pairing the change of depth
with $\mu_a(\alpha^\vee)$ and summing gives~\eqref{eq:node},
since reindexing by the reflection reverses these pairings.

This is the change for a dual determinant, paired with the
coroot. Truncation at a common level $T$ contributes
$-(T+1-\Delta)\mu_a$ at depth $\Delta$, so the cutoff cancels.
On a rank-one projective line whose coordinate lines have weights
$0,\alpha$, the dual tautological endpoint characters differ by
$\alpha$ in the order second to first. For a line of degree $d$
the difference is $d\alpha$, since trivializations on the two
affine charts differ by a unit times a power of the coordinate,
and any equivariance on the residual trivial line is by a common
character. This explains the factor two upon pairing.

List the distinct heights $h^{(0)}<\cdots<h^{(l)}$.
Choose $D_*>0$ integral so large that positive integers $m_b$
can be assigned with total
$D_*(h^{(j)}-h^{(j-1)})$ on each level $j\ge1$. On the bottom
level take arbitrary positive multiplicities, large enough that
$M_*=\sum_b m_b$ exceeds $D_*$ times all $|\alpha(\nu)|$ and
all $|h_a-h_b|$. Telescoping gives
\[
 \sum_{b:h_b>h_a}m_b=D_*(h^{(l)}-h_a),\qquad
 -2\sum_b m_b\sum_{a:h_a<h_b}\mu_a=2D_*B(\nu,-).
\]
With $v=D_*\nu/M_*$ and
$\psi(\mu+k\delta)=M_*k+D_*\mu(\nu)$ we obtain
\[
       a_s'=\sum_b m_b d_b(s)
             =M_* B(\alpha^\vee,\alpha^\vee)(k+\alpha(v))>0,
   \qquad
       \psi(\mu_a-\mu_b+j\delta)\ge0
                    \ \Longleftrightarrow\ j\ge\Delta_b(a).
\]

Here $v$ is in the open alcove in the coordinate where
$x=t_\lambda u$ acts by $z\mapsto uz-\lambda$.
Identify the linear characters and $\delta$ with affine functions
of $z$, with $\delta(z)=1$. Put
\[
 l(x)(z)=\tfrac12 M_*
       \big\{ B(z-xv,z-xv)-B(z-v,z-v)\big\}.
\]
This is affine and $l(xy)=l(x)+x l(y)$ since $x$ is an isometry
and acts on functions by inverse substitution. As
$sv=v-(k+\alpha(v))\alpha^\vee$, expansion gives
$2l(s)=a_s'\alpha_s$. Each $a_s'$ is even by~\eqref{eq:node}.
The cocycle therefore takes integral values in the affine root
lattice.

Since $\psi$ evaluates at $v$ and multiplies by $M_*$,
\begin{equation}\label{eq:symheight}
    H(x)=2\psi(l(x))=M_*^2 B(v-xv,v-xv)=H(x^{-1}).
\end{equation}
This is an even integral height with the required recursion.
In a product one can use a direct sum of weight lists. The
result is then additive. Even a uniform order bound is possible
when $M_*$ can be adjusted after choosing the word. The middle
expression in~\eqref{eq:symheight} is the squared $B$-norm of
$D_*(\nu-u\nu)+M_*\lambda$. Its specialization at $M_*=0$
is zero precisely for $u=1$. The preceding interpolation over
$W$ exhibits a nonzero moment polynomial of order at most
$|W|-1$, so only finitely many $M_*$ have to be avoided.

If the number on each nonminimal level divided by its gap
from the preceding level is constant, take this ratio for
$D_*$, now possibly rational. Use $m_b=1$ except at a single
bottom entry. Choose the extras so $M_*/D_*$ is a sufficiently
large integer, and divide $\psi$ and $H$ by $D_*$, keeping
$l$ fixed. The new $\psi$ is integral so the height remains
even. This applies to the standard weights of $\SL_n$ when
the consecutive gaps in $\nu$ are equal.

This computation concerns degrees. To use arbitrary $m_b$ on
a geometric model one needs the different Pl\"ucker systems
simultaneously. If supplied, retain the original product with
one coordinate for every $b$ and add, as a separate system,
products of $m_b-1$ further coordinates for each $b$. Each
system is generated wherever each individual system is
generated, by choosing nonzero coordinates at the point. On a
chart where the product of final leading minors $\theta_b$ is
a unit, so is $\prod_b\theta_b^{m_b-1}$. Twisting the chart by
this latter unit to powers additive in the degree preserves
products, homogeneous zero loci and orders of vanishing.
Sections~\ref{sec:gallpair} and~\ref{sec:row} below
construct the simultaneous sections in the arithmetic
model.

\proofstep{A short range for the signed moments}
Although a single omission only uses the signs in
Lemma~\ref{lem:profiles}, we give a simultaneous choice
which also controls the size of the critical value from below.
The following finite calculation uses the coinvariant algebra
of a real reflection group. For its freeness calculation and
regular character see Chevalley
\cite[Theorem (B), pp.~778--779, Lemma 3 and proof of (B),
pp.~781--782]{Ch55}. We include a proof of the parts needed
here, with their degree bound.

\begin{lemma}\label{lem:profiledegree}
Let $W$ act on the real coroot space $V$ of dimension $r$,
with invariant inner product $B$, and let $L=|\Phi^+|$.
For real numbers $b_u$ indexed by $u\in W$, with $b_1\ne0$,
some polynomial
\[
       P_j(v)=\sum_{u\in W} b_u
                  \left(\tfrac12 B(v-uv,v-uv)\right)^j,
                       \qquad 0\le j\le L ,
\]
is nonzero.
\end{lemma}
\begin{proof}
Put $S=\R[V]$, $J=S^W$ and $C=S/J_{>0}S$ with their
degree gradings. The divided differences of Demazure \cite{Dem74}
$\partial_s f=(f-sf)/\alpha_s$ at the finite simple
walls are polynomial operators, of degree $-1$ and
$J$-linear. Thus they act on $C$. If they all kill a
homogeneous class, it is invariant since
$1-s=\alpha_s\partial_s$. In positive degree the class
must vanish, by averaging a representative. It follows
by induction that the products of $n$ divided differences,
as scalar functionals, separate $C_n$.

Such a product $D$ has an expansion
\[
       D f(X)=\sum_{w\in W} b'_w(X)f(w^{-1}X)
\]
with rational coefficients homogeneous of degree $-n$,
whose only possible poles are at root hyperplanes.
All poles are at most simple. Indeed fix $w$ and a wall
hyperplane $T$ of the arrangement. In the variable $Y$
apply $D$ to
\[
 F_X(Y)=\prod_{a\ne w}
       \big(\ell_a(Y)-\ell_a(a^{-1}X)\big)
\]
and set $Y=X$. The result $b'_w(X)F_X(w^{-1}X)$ is
polynomial. Choose the linear forms $\ell_a$ so the
factors evaluated at $w^{-1}X$ are nonzero polynomials
and remain nonzero on $T$ whenever possible. The latter
fails only if $a^{-1}|_T=w^{-1}|_T$. In that case $aw^{-1}$
fixes $T$ pointwise and is the orthogonal reflection in
$T$, giving just one possible $a$. This proves the pole
assertion. Multiplication by the product of the $L$
positive roots now clears the denominators. Therefore
$D=0$ for $n>L$, and $C_n=0$ for those $n$.

Take a graded $W$-stable space of lifts of $C$ by
averaging a linear splitting in each degree. Its
homogeneous basis generates $S$ over $J$, by reduction
modulo $J_{>0}S$ and induction on degree. It is
independent over $J$ as well. In a finite relation take
the largest degree $n$ of a basis member occurring with
nonzero coefficient. Apply all products of $n$ divided
differences. The lower degrees disappear by $J$-linearity,
and the matrix on degree $n$ has full column rank by
separation, a contradiction. Thus $S\simeq J\otimes_\R C$
by multiplication using the lifts.

Let $c_u(t)=\sum_n\operatorname{tr}(u|C_n)t^n$. Taking
traces, or expanding in monomials after diagonalizing
over $\C$, gives
\[
    \frac{1}{\det(1-tu)}
       =\Big(\sum_n\dim J_n\,t^n\Big)c_u(t),\qquad
    \frac{c_u(t)}{c_1(t)}
       =\frac{(1-t)^r}{\det(1-tu)} .
\]
Here the dual action has the same eigenvalue multiset.
Consequently $c_1(1)=\dim C>0$ and $c_u(1)=0$ for
$u\ne1$, since the fixed space then has dimension $<r$.

Finally take $X$ to have the standard Gaussian law in
$B$-orthonormal coordinates. For $0<t<1$,
\[
 \mathbb E\exp\!\left(-\frac{t B(X-uX,X-uX)}{2(1-t)^2}\right)
                =\frac{(1-t)^r}{\det(1-tu)} .
\]
Indeed $(1-tu)^*(1-tu)=(1-t)^2+t(1-u)^*(1-u)$, so this
is the Gaussian change of variables $Y=(1-tu)X/(1-t)$,
with positive determinant. If all the $P_j$ vanished,
Taylor expansion of the exponential through order $L$
would give
\[
       \sum_u b_u\, c_u(t)/c_1(t)=O(t^{L+1})
                               \qquad(t\downarrow0).
\]
The remainder bound for $e^{-x}$ at $x\ge0$ is
$x^{L+1}/(L+1)!$ and the required Gaussian moments are
finite. The numerator is a polynomial of degree at most
$L$. It would be identically zero, although its value at $t=1$ is
$b_1\dim C\ne0$.
\end{proof}

\begin{cor}\label{cor:profiledegree}
For a finite list of nonidentity elements $w$ in one affine
Weyl group we may choose common data in~\eqref{eq:symheight}
so that every first nonzero order is at most $L$.
For lists of length at most $b$ one may fix $D_*,M_*$
and a set of at most $(2bL+1)^r$ possible $\nu$ before
specifying the list.
For the four factors of Hypothesis~\ref{hyp:single} both
signed measures then have a positive first nonzero moment of order at most $4L$.
\end{cor}
\begin{proof}
For each listed element apply Lemma~\ref{lem:profiledegree}
with
\[
      b_u=\det(u)\sum_\lambda m_w(t_\lambda u).
\]

The sum is finite, $b_1>0$ by the positivity above, and the
determinant is the affine length sign. Choose one order
$j=j(w)\le L$ with $P_j$ nonzero. For fixed $D_*>0$ and
$M_*$ the actual moment, as a polynomial in $X$ in place
of $\nu$, is
\[
   \sum_{x=t_\lambda u} \det(u)m_w(x)
        \left(\tfrac12\|D_*(X-uX)+M_*\lambda\|_B^2\right)^j .
\]
Its term of degree $2j$ is $D_*^{2j}P_j(X)$, independently
of $M_*$. The product over the list is therefore nonzero
of degree at most $2bL$.

To arrange admissible line degrees first fix an integral
strictly dominant $\nu_0$ separating distinct weights.
Such elements exist by rational density off finitely many
hyperplanes and clearing denominators. In a coroot lattice
basis let the grid be the translate of
$\{0,\ldots,2bL\}^r$ by a large multiple of $\nu_0$.
All points are strictly dominant with the same comparisons
of weights.

Let $n_j$ be the number of entries at level $j$.
Take $D_*$ divisible by $4n_j$ at every level and take
$M_*$ a multiple of $D_*$ sufficiently large for
\eqref{eq:symheight} throughout the grid. Divide each
prescribed upper-level total equally among its entries
and distribute the remaining positive total equally at
the bottom. These multiplicities are positive multiples
of four. Successive univariate interpolation now supplies
a grid point where the product of the moments is nonzero.

For the product use the direct sum of the four weight
lists. Copying the multiplicities unchanged would
multiply $D_*,M_*$ by four and hence multiply the sum
of the heights by sixteen. Use one quarter of the
one-factor multiplicities in each copy. At the merged
levels the totals are then unchanged, and $B$ is the
orthogonal sum. Thus~\eqref{eq:symheight} gives exactly
the sum of the four one-factor heights.

Use the list $w,z$. By inversion symmetry the measures
for an element and its inverse coincide. The
four-factor convolution has first nonzero order
$n=2(j_w+j_z)$ for the actual first orders $j_w,j_z$,
with moment
\[
      \frac{n!}{j_w!^2j_z!^2}
                 \big(\mu_{w,j_w}\mu_{z,j_z}\big)^2>0 .
\]
This follows by the multinomial expansion, with
$\mu_{w,j}$ denoting the moment in the individual factor.
\end{proof}

The order $4L$ is attained by $w=z$. In fact $j_z=L$
for every choice in~\eqref{eq:symheight}. The finite
descents on both sides of $z$ give
$m_z(hxk)=m_z(x)$ for $h,k\in W$, by the relations
at $v_0=1$. Consider
\[
  F_j(X,Y)=\sum_{x=t_\lambda u}\det(u)m_z(x)
       \left(\tfrac12\|D_*(X-uY)+M_*\lambda\|_B^2\right)^j .
\]
Changing $X$ by $h$ or $Y$ by $k$ and reindexing
by $h^{-1}x$ or $xk$ shows that this polynomial is
alternating separately. It is divisible by
$\Delta(X)\Delta(Y)$, where $\Delta$ is the product of
the positive roots, since it vanishes on each reflecting
hyperplane in each variable. Thus $F_j=0$ for $j<L$.

For $j=L$ only the terms of degree $2L$ remain, so we
may set $M_*=0$. The unsigned sum of coefficients for
each fixed $u$ is $b_1=\sum_\lambda m_z(t_\lambda)>0$
by right invariance. Expanding the square, each
alternating sum of the powers $B(X,uY)^a$ for $a<L$
vanishes by the same divisibility. We obtain
\[
 F_L(\nu,\nu)=(-1)^LD_*^{2L} b_1 |W|
         \|\Pi\nu^{\otimes L}\|^2,\qquad
 \Pi=\frac1{|W|}\sum_{u\in W}\det(u)u^{\otimes L} .
\]
Here the inner product is $B^{\otimes L}$ and $\Pi$
is an orthogonal projector. Applying the tensor product
of the positive roots to $\Pi\nu^{\otimes L}$ gives
$\Delta(\nu)\ne0$, since $\Delta$ is alternating.
This proves the assertion.

\proofstep{The two numerical scales}

Write $q_0=1,\ q_1=Q$, reserving $Q$ for the residue cardinality.
Suppose that the two measures are fixed before varying the field,
and are supported on $[-S_i,S_i]$, $S_i>0$. We will allow
$Q$-dependent weights $q_ix$ at the atoms $x$. Take $s>0$ and
positive integers $a_i$ with
\begin{equation}\label{eq:scale}
             1\le a_0/s\le KQ,\qquad 1\le a_1/s\le K
\end{equation}
for a fixed $K\ge1$. A useful instance is
\[
       s=Qc_0/K',\qquad a_0=2c_0(Q-1)Q,\qquad a_1=2c_0(Q-1),
\]
where $K'\ge1$ is fixed and $c_0$ is any positive integer. One
can use $K=2K'$ even if $c_0$ varies with the place. The larger
weight scale and the larger degree ratio are on opposite sides.

\begin{lemma}[Choice of a critical value]\label{lem:small}
Fix any positive integer $h$. Suppose the measures are nonzero
and their first nonzero moments have the same sign. There are
constants $C,c>0$ depending only on them, $S_i,K,h$, with the
following property. Under~\eqref{eq:scale} one can choose positive
integers $A,e_i,w_i$ with
\[
           50 e_i< As q_i,\qquad
           w_i>50 A(a_i S_i+s)q_i
\]
such that, for every positive integer $N$ with $NA\ge CQ$,
\begin{align}
 r_i&=\int\left(\frac{-Nw_i-(NA+1)a_i q_i x}
                           {Ne_i-a_i q_i x}\right)^h d\mu_i(x),
 \label{eq:critical}\\
 &\hspace{20mm} 0<t=r_0r_1\le c Q^h .\label{eq:small}
\end{align}
All denominators are positive on the indicated supports.
\end{lemma}
\begin{proof}
Choose integers $d_i>50(S_i+1)$ sufficiently large, as specified
below.

Take $A$ large enough for both intervals
$(As q_i/100,As q_i/50)$ to contain integers $e_i$, and put
$w_i=Aa_i q_i d_i$. The required inequalities follow from
$a_i\ge s$. With
\[
       \zeta_i=\frac{Aa_i q_i}{e_i},\qquad
       u=\frac1{NA},\qquad y_i=\zeta_i u,
\]
we have $50a_i/s<\zeta_i<100a_i/s$, so
$0<u\le y_i\le100K/C$. Dividing the numerator and denominator
in~\eqref{eq:critical} by $Ne_i$ gives
\[
      r_i=(-\zeta_i)^h
      \int (d_i+(1+u)x)^h(1-y_i x)^{-h}\,d\mu_i(x).
\]
We may impose $y_i S_i\le 1/2$. Both integrals are uniformly
bounded, and $\zeta_0\zeta_1\le 10^4K^2 Q$. It remains to
establish their signs.

Let $n_i$ be the first nonzero order. For $n_i\le h$ the integral
at $y_i=u=0$ is a polynomial in $d_i$ with leading term
$\binom h{n_i}d_i^{h-n_i}\mu_{i n_i}$. Take $d_i$ large enough
to give this sign. Continuity suffices on increasing $C$.
For $n_i>h$, expand the denominator in powers of $y_i$. Every
power below $n_i-h$ integrates to zero even at nonzero $u$.
The integral is
\[
    \binom{n_i-1}{n_i-h}(1+u)^h\mu_{i n_i}\, y_i^{n_i-h}
                + O(y_i^{n_i-h+1}).
\]
Indeed at the first surviving power only the top term of the
numerator contributes. The remainder is uniform for $0\le u\le1$
by the finite supports and $y_i S_i\le1/2$. Increasing $C$ again
gives the desired sign. The two factors $(-1)^h$ cancel.
\end{proof}

For general signed measures in Lemma~\ref{lem:small},
if a first nonzero moment has order greater than $h$,
the product can tend to zero with $N$ at a fixed field.
Only the actual value~\eqref{eq:critical} at a permitted
finite dilation is needed for a single omission. For a
prescribed interval one can also vary the slopes as below.

In the four-factor application we can say more. Make the
choices of Corollary~\ref{cor:profiledegree} and take
$h=4L+1$. At the arithmetic scale
\[
       a_0/s=2K_*(Q-1),\qquad
       a_1/s=2K_*(1-Q^{-1})
\]
with $K_*\ge1$ fixed, the construction above gives
\begin{equation}\label{eq:criticalrange}
         c' Q^{4L+1}\le t_N\le c Q^{4L+1}
                                  \qquad(c'>0).
\end{equation}
Indeed $\zeta_0\zeta_1$ is bounded above and below by
positive constants times $Q$. The orders $n_i$ are at
most $4L<h$. The integrals after extracting $(-\zeta_i)^h$
are both positive at $u=y_i=0$ by the choice of $d_i$.
They stay bounded away from zero for all $NA\ge C Q$
after increasing $C$.

This lower estimate, independent
of the permitted dilation, explains why for $w=z$ the
selected value lies above the guaranteed interval
$(0,4Q^{4L})$ of the proof of Theorem~\ref{th:sharp}
for sufficiently large $Q$. The exclusion argument only
needs the upper estimate and strict positivity.

\proofstep{Placing a test value in an interval}
Suppose both first nonzero orders are strictly less than
$h$ and the first nonzero moments have the same sign.
There is a constant $c_1>0$, with the uniformity of
Lemma~\ref{lem:small}, such that for each nonempty open
interval in $(c_1 Q^h,\infty)$ there are slopes satisfying
the two strict inequalities in that lemma for which
$t_N=r_0r_1$ lies in the interval for all sufficiently
large $N$. The slopes and this last threshold may depend
on the interval and the field.

Indeed set
\[
       F_i(d)=\int(d+x)^h\,d\mu_i(x).
\]
These are polynomials of positive degrees $h-n_i$
with leading coefficients $\binom h{n_i}\mu_{i n_i}$.
Fix integers $D_i>50(S_i+1)$ so large that each polynomial
has the sign of its leading coefficient for $d\ge D_i$.
Choose rational numbers $\eta_i$ between $s q_i/100$
and $s q_i/50$ and keep them fixed. For $d_1=D_1$
and rational $d_0\ge D_0$ clear denominators by $A$ to set
\[
    e_i=A\eta_i,\qquad w_i=A a_i q_i d_i,\qquad
    \zeta_i=a_i q_i/\eta_i .
\]
The inequalities follow from $a_i\ge s$. For each fixed
choice the denominators of~\eqref{eq:critical} become
positive and
\[
     \lim_{N\to\infty} t_N
       =(\zeta_0\zeta_1)^h F_0(d_0)F_1(D_1).
\]

The right side at $D_0$ is positive and at most $c_1 Q^h$
because $\zeta_0\zeta_1\le 10^4 K^2 Q$. As a continuous
function of the real variable $d_0\ge D_0$ it tends to
positive infinity. Thus a rational $d_0$ puts the limit
in the proposed interval. Fix all the integers now. Ordinary
convergence puts the actual value in the same interval,
also when $N$ is restricted to sufficiently large multiples
of a further fixed integer.

\subsection{A finite calculation with the scaling operator}\label{subsec:lift}

\sectionopening{In this subsection, we derive the divisibility identity of
Lemma~\ref{lem:divide} from a finite matrix representation of the local
twists.}

To deduce the omission from~\eqref{eq:critical}, we must realize the signed
measures by first derivatives of local twists, relate the two local classes
to the automorphic operator, and prove degree vanishing on the specified
fixed classes.

Let $\Lambda=\C[\tau,\tau^{-1}]$, $Z=\tau-1$, and localize to
$\Lambda_1$ by inverting Laurent polynomials nonzero at $1$.
Write bars for reduction modulo $Z$ in this subsection and the
next. For side $i$ take a $\Lambda$-module $K_i$, a
$\Lambda$-linear automorphism $L_i$, $X_i\in K_i$ and
$p_i\in K_i/ZK_i$. This quotient is unchanged by localization,
since every inverted element already acts there by a nonzero
scalar. Put
\[
           U_i=\tau^{Ne_i} L_i^{-a_i},\qquad
           V_i=\tau^{-Nw_i}L_i^{-(NA+1)a_i}.
\]
The subscripts here denote sides, independently of the word
filtration $U_j$ used in the spectral criterion.

\begin{definition}\label{def:lift}
A finite presentation of the required local data consists of
a matrix $F_i\in M_n(\Lambda_1)$, a vector $v_i\in\C^n$ and a
$\Lambda_1$-linear map
$E_i:\Lambda_1^n\to K_i\otimes_\Lambda\Lambda_1$ such that
\begin{align}
          E_i v_i&=X_i/1,\qquad L_i E_i=E_i(1+ZF_i),\label{eq:lift}\\
          \overline{E_i}\,\overline{F_i}^{\,k}v_i
                      &=q_i^k \mu_{ik}p_i\qquad(k\ge0).\label{eq:liftm}
\end{align}
The sizes may differ on the two sides. We require no surjectivity
onto the localized module.
\end{definition}

For example, a sufficient decomposition is
\[
       X_i=\sum_x X_{ix},\qquad L_i X_{ix}=\tau^{q_i x}X_{ix},
       \qquad \overline X_{ix}=\mu_i(\{x\})p_i
\]
for integral $q_i x$. The index set can include additional
points of mass zero, allowing summands with zero specialization.
Use one column per summand, all entries of
$v_i$ equal to $1$, and diagonal entries
$(\tau^{q_ix}-1)/Z$ in $F_i$. This Laurent polynomial has value
$q_i x$ at $1$ also for negative exponents. More generally it
suffices to test~\eqref{eq:liftm} for
$0\le k<n+\#\supp\mu_i$.

Indeed both sides satisfy the linear
recurrence associated to the monic polynomial
\begin{equation}\label{eq:rec}
        f_i(X)=\det(X-\overline F_i)
                              \prod_{x\in\supp\mu_i}(X-q_i x).
\end{equation}
The first factor annihilates the matrix, and the second vanishes
at all the scaled atoms. The vector identities thus extend by
linearity to polynomials of any degree and to rational functions
without poles on the roots of $f_i$. For the last assertion reduce
the denominator inverse modulo $f_i$ by the Euclidean algorithm.

\begin{lemma}\label{lem:divide}
Under Definition~\ref{def:lift}, for all sufficiently large $N$
there are $P_i\in\Lambda$, $P_i(1)=1$, and $Y_i\in K_i$ with
\begin{equation}\label{eq:divided}
     (U_i-1)^h Y_i=(V_i-1)^h P_i(\tau)X_i,\qquad
                    \overline{Y_i}=r_i p_i .
\end{equation}
The threshold here can depend on the matrices.
\end{lemma}
\begin{proof}
Work on the free source of~\eqref{eq:lift}. The matrix $1+ZF_i$
is invertible over $\Lambda_1$ by its determinant. Substitute it
for $L_i$ in $U_i,V_i$ to get commuting matrices $U_i',V_i'$.
Then
\[
      B_i=(U_i'-1)/Z,\qquad C_i'=(V_i'-1)/Z
\]
are commuting matrices over the local ring.

To first order in $Z$,
$(1+ZF_i)^b=1+bZF_i$ for every integer $b$, since the same identity
modulo $Z^2$ holds for the inverse. Thus
\[
       \overline B_i=Ne_i\,1-a_i\overline F_i,\qquad
       \overline{C_i'}=-Nw_i\,1-(NA+1)a_i\overline F_i.
\]
For large $N$, $Ne_i/a_i$ avoids every root of $f_i$, so $B_i$
is invertible. The element
$E_i B_i^{-h}(C_i')^h v_i$ solves the first equality
of~\eqref{eq:divided} after localization with $P_i=1$, by
intertwining and cancelling the common factor $Z^h$ in the
matrix calculation. Its reduction is $r_i p_i$ by the rational
version of~\eqref{eq:liftm} and~\eqref{eq:critical}.
Clear a denominator with value $1$ at $1$ to represent this
element in $K_i$.

The resulting equality may have an error
which becomes zero after localization. Multiply both sides
by a further Laurent polynomial killing this error, again
normalized to value $1$ at $1$. Their product is $P_i$, and the
correspondingly multiplied lift is $Y_i$.
\end{proof}

Only the last two equalities~\eqref{eq:divided} will be used.
In particular, one may verify them directly. The finite calculation
takes place over a local ring. Replacing $K_i$ by a finite-dimensional
complex space invariant under $\tau$ would preclude both injectivity
of $Z$ and a nonzero quotient by $Z$, which are useful together.

\subsection{The two classes in the exclusion argument}\label{subsec:two}

\sectionopening{In this subsection, we give sufficient conditions on two
classes for excluding the chosen eigenvalue in
Proposition~\ref{prop:exclusion}.}

Fix a value $t$. We may take all spaces over $\C$ and use algebraic tensor
products. Write $i'=1-i$. We index the local data by a finite set partitioned
into two sides, and call each index a site. Let $H_*$ be the coefficient
space.

A positive spectral occurrence supplies
a pair of nonzero vectors related by the two adjoint operators
if those operators act on the prescribed space. Indeed if
$C_D C_D^* f=t f$, take $g=C_D^* f/\sqrt t$ to get
$C_D g=\sqrt t f$ and $C_D^* f=\sqrt t g$. Here $C_D^* f$ has
finite word depth by expansion in the $B_s$. The corresponding
relations among the coefficient vectors at the individual sites require an additional
comparison. We allow arbitrary nonzero scalars $b_i$ with
$b_0b_1=t$ to accommodate differing normalizations.

\begin{hyp}[Data for an occurrence]\label{hyp:glue}
Fix the data of~\eqref{eq:critical} and~\eqref{eq:divided} with
$t>0$. Suppose that an occurrence at $D$ and the specified word
depth gives the following objects.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a $\Lambda$-module $\mathcal M$ with commuting
$\Lambda$-linear automorphisms $T_0,T_1$, an open restriction
$o:\mathcal M\to\mathcal M^\circ$ and maps
\[
 R_c:\mathcal M\to K_i\otimes H_*,\qquad
 \iota_c:K_i\otimes H_*\to\mathcal M
                         \qquad(c\text{ of side }i)
\]
linear over $\Lambda$ (acting on the first tensor factor).
We require $Z$ injective on $K_i$ and
\begin{align*}
       \ker o&=\sum_c\operatorname{im}\iota_c,\qquad
       R_c\iota_c=Z,\qquad R_c\iota_d=0\quad(c\ne d),\\
       R_c T_i&=U_i R_c,\qquad R_c T_{i'}=V_i R_c
                                           \quad(c\text{ of side }i).
\end{align*}
The kernel of $o$ is a $\Lambda$-submodule preserved by
$T_0,T_1$.
\item There are classes $A_i\in\mathcal M$, coefficient vectors $f_c\in H_*$
and scalars $b_i$ as above, with
\begin{align}
            o(T_{i'}-1)^h A_i&=0,\label{eq:openpower}\\
            R_c A_i&=X_i\otimes f_c,\qquad
            \overline{R_c A_{i'}}=p_i\otimes b_i f_c
                                  \quad(c\text{ of side }i).\label{eq:labels}
\end{align}
Let $\mathcal M_i$ be the $\Lambda$-span of $A_i$ and the
images of $\iota_c$ for sites on side $i'$.
\item There is a linear map $\pi:\mathcal M\to\mathcal V$
intertwining $T_0,T_1$ with commuting automorphisms denoted
by the same letters. There is a further automorphism $\Omega$
of $\mathcal V$ commuting with both, such that
\begin{equation}\label{eq:cut}
             (\Omega T_{i'}-1)^h\pi(\mathcal M_i)=0 .
\end{equation}
Define
\[
      P(T)=T\sum_{k=0}^{h-1}(\Omega T-1)^k(T-1)^{h-1-k},
      \qquad \mathcal V_i=P(T_{i'})\pi(\mathcal M_i).
\]
\item A linear map $\delta:\mathcal V_0+\mathcal V_1\to H_*$
and $v_*\ne0$ in $H_*$ satisfy, for $a\in\Lambda$,
\begin{align*}
       \delta P(T_1)\pi(a A_0)&=a(1)\mu_{00}v_* ,\\
       \delta P(T_0)\pi(a A_1)&=a(1)b_0v_* ,\\
       \delta P(T_{i'})\pi\iota_c&=0
                                  \qquad(c\text{ of side }i').
\end{align*}
Finally we require the degree vanishing
\begin{equation}\label{eq:hard}
     \ker(\Omega-1)\cap(\mathcal V_0+\mathcal V_1)
                                                  \subseteq\ker\delta .
\end{equation}
It is enough to have this inclusion on the span of the two
particular classes constructed below.
\end{enumerate}
\end{hyp}

\begin{prop}[Exclusion at the selected value]\label{prop:exclusion}
Assume $\mu_{00}=0$. Under Hypothesis~\ref{hyp:glue} the value
$t$ in~\eqref{eq:small} does not occur.
\end{prop}
\begin{proof}
Suppose $t$ occurs. Put $\beta_0=b_0$ and $\beta_1=-r_0$. Since $t=r_0r_1=b_0b_1$, we have
\[
                       r_i\beta_i+b_i\beta_{i'}=0.
\]
Write $\mathcal A_i=\beta_i P_i(\tau)A_i$, using
Lemma~\ref{lem:divide} or the direct identities~\eqref{eq:divided}.
For each index $c$ on side $i$ we have
\[
    \overline{R_c\mathcal A_{i'} + Y_i\otimes\beta_i f_c}
               =p_i\otimes(b_i\beta_{i'}+r_i\beta_i)f_c=0.
\]

Hence take $u_c$ with
$Z u_c=R_c\mathcal A_{i'}+Y_i\otimes\beta_i f_c$.
The passage to the quotient by $Z$ commutes with tensoring by
$H_*$, as is apparent on choosing a basis. Set
\[
       \Xi_i=\mathcal A_i-\sum_{c\text{ of side }i'}\iota_c u_c
                                         \ \in\mathcal M_i .
\]
For $c$ on side $i$ this gives
\[
 R_c\Xi_i=P_i(\tau)X_i\otimes\beta_i f_c,\qquad
 R_c\Xi_{i'}=-Y_i\otimes\beta_i f_c .
\]
Thus each $R_c$ kills $\sum_i(T_{i'}-1)^h\Xi_i$
by~\eqref{eq:divided}, with the $V_i$ term coming from $\Xi_i$.
So does $o$ by~\eqref{eq:openpower}. Together they detect zero.
Indeed any element of $\ker o$ is a sum $\sum_c\iota_c z_c$,
and its restrictions are $Zz_c$, vanishing only if each $z_c=0$.
Consequently
\[
                          \sum_i(T_{i'}-1)^h\Xi_i=0 .
\]

Let $\phi_i=P(T_{i'})\pi(\Xi_i)$. Since
$(\Omega-1)T=(\Omega T-1)-(T-1)$, the formula for the difference
of two powers gives
\[
             (\Omega-1)P(T)=(\Omega T-1)^h-(T-1)^h .
\]
Equation~\eqref{eq:cut} now gives
$(\Omega-1)(\phi_0+\phi_1)=0$. But
\[
             \delta(\phi_0+\phi_1)
             =(\beta_0\mu_{00}+\beta_1 b_0)v_*
             =-r_0 b_0 v_*\ne0 ,
\]
contradicting~\eqref{eq:hard}.
\end{proof}

\begin{theorem}[A sufficient arithmetic input]\label{th:reduced}
Choose $D=(w^{-1},z,w^{-1},z)$ with depth $J$,
$D=(w^{-1},w,z)$ with depth $3j_*$, or $D=(w^{-1},z)$ with
depth $2j_*$ and an inversion-invariant height.
Fix $h\ge1$ depending
only on the group. Suppose for every prime $p$ and full $w$
there are signed measures as in Lemma~\ref{lem:profiles} and a constant
$K$ with the following properties for sufficiently large $Q$,
then sufficiently large ramification depending on $Q$, at each
place as in Hypothesis~\ref{hyp:single}.
\begin{enumerate}
\item There are parameters satisfying~\eqref{eq:scale} and
local data as in Definition~\ref{def:lift}.
\item For the slopes of Lemma~\ref{lem:small}, arbitrarily
large common integers $N$ are available for which
Hypothesis~\ref{hyp:glue} holds for the word and depth just
specified.
\end{enumerate}
Then the corresponding single omission holds with $M=h$.

In particular Hypothesis~\ref{hyp:deep} follows.
\end{theorem}
\begin{proof}
Choose the local data and slopes first, and then one permitted
$N$ large enough for Lemmas~\ref{lem:small} and~\ref{lem:divide}.
This choice must precede checking for an occurrence. The bound $c$
in~\eqref{eq:small} is independent of the field and the permitted
dilation. Lemma~\ref{lem:profiles} and Proposition~\ref{prop:exclusion}
give the required omission. Apply Proposition~\ref{prop:singleomit},
Corollary~\ref{cor:triple} or Corollary~\ref{cor:twoomit}, respectively.
\end{proof}

\subsection{Geometric conditions for the degree calculation}
\label{subsec:realize}

\sectionopening{In this subsection, we explain the restriction and degree
calculations required by Hypothesis~\ref{hyp:glue} and the limitation
illustrated by Proposition~\ref{prop:failure}.}

In the coherent Grothendieck group, the class of a short exact sequence satisfies
$[B]=[A]+[C]$ for $0\to A\to B\to C\to0$. Twisting by a line
bundle acts invertibly. A support condition below means that
the class is a linear combination of sheaf classes with that
support condition. For classes with coefficients, the calculations below
require the indicated operations to respect the coefficient relations and the
given identifications to transport constant coefficients on each trivialized
sheet.

\proofstep{Restriction}
Suppose there are disjoint divisors, with a defining coordinate
$t_c$ at each, and that the supported groups there identify with
$K_i\otimes H_*$. Use for $R_c$ the cokernel minus kernel of
multiplication by $t_c$ from a sheaf to its twist by the degree
of $t_c$. The two terms are supported on the divisor. Additivity
follows from the kernel and cokernel exact sequence of a map of
short exact sequences.

On the group with support there this gives
target minus source, hence $\tau-1$ if the target shift is $\tau$.
On a different divisor the coordinate is a unit, giving zero.
The diagonal formula persists on thickenings. For example a
strict integral closure meeting the divisor properly has zero
kernel. If its cokernel is the shift $\tau$ of the unshifted
model, a desired extra shift $\tau^{-n}$ requires the initial
shift $\tau^{-(n+1)}$.

The kernel equality in (i) holds in a presentation for which
restriction to the common open adds precisely the relations
killing classes supported on the deleted union. In fact a
coherent sheaf supported on the union decomposes by the disjoint
supports. Locally the pairwise comaximal ideals to sufficiently
high powers have product annihilating the sheaf. The resulting
Chinese remainder projectors glue by their support
characterization. Successive powers of the ideal on one
component filter its summand by sheaves on that divisor.
Applying the same argument with coefficients requires the supported
identifications.

One must check the presentation and the
kernel equality in the actual category being used.
A family of invariant degree maps determines reduction modulo $Z$ if its
common kernel is $ZK_i$. In this case one can verify the second identity
in~\eqref{eq:labels} by applying these maps to each coefficient in a finite
linearly independent family in $H_*$. Computing the values still requires
comparison with the two adjoint Hecke operators.

\proofstep{The powers on the open and on the auxiliary space}
Suppose the two open twists used to define $T_i$ are $1+D_0'$
and $1+D_1'$ with commuting locally nilpotent differences on the
subspace in question. Put $c_i=\log(1+D_i')$, using the terminating
power series on each vector. If every degree-$h$ monomial in
$c_0,c_1$ kills $o(A_i)$, then every product of integer powers
of the two twists gives a difference from $1$ whose $h$-th power
kills $o(A_i)$. Indeed it is $\exp(b_0'c_0+b_1'c_1)-1$ for
integers $b_i'$, with no constant term. This gives~\eqref{eq:openpower}
if the open twists are related as specified. The two particular
powers in that equation suffice.

For~\eqref{eq:cut}, on the support of $\pi(\mathcal M_i)$
suppose $h$ sections of the line corresponding to $\Omega T_{i'}$
have no common zero. The Koszul complex, tensored with a sheaf of
this support, is exact. At each point of the support a section
is a unit in a trivialization, and exterior multiplication by its
basis vector divided by that unit contracts the complex. Its
alternating class gives $(1-(\Omega T_{i'})^{-1})^h$ on the sheaf.
Multiplication by the invertible twist $(\Omega T_{i'})^h$
gives~\eqref{eq:cut}. The condition about sections must cover
also the supported corrections $\iota_c u_c$.

\proofstep{Evaluation on a graph}
Suppose a closed test space $V$ misses the divisors and is
$P_*\times\mathbf P^{h-1}$ with projection $p_*$ to the first
factor. Such a space arises if over $P_*$ the two blocks
of $h$ projective coordinates $v_{i,l}$ satisfy
$s_0v_{0,l}=s_1v_{1,l}$, with $s_0$ nowhere zero, and every
nonzero second block occurs up to common scaling, with no
boundary points. Indeed the second block determines the first,
and projectivizing $h$ copies of one line gives a trivial projective
bundle since transition scalars act trivially.

Suppose the restriction of $\pi(A_i)$ to $V$ is $p_*^*\xi_i$,
where $\xi_i$ is a linear combination of point classes with coefficients
on $P_*$. Suppose also that $\tau$ acts trivially there, the
$T_i$ are line twists from the base, and $\Omega$ is the ordinary
hyperplane twist up to a line from the base. A line twist fixes
a point class by triviality on that point. Hence on this pullback
$P(T_{i'})$ reduces to $(\OO(1)-1)^{h-1}$ on the projective
factor. It sends a fibre to a point with the same coefficient.

At each
step the short exact sequence of a coordinate hyperplane gives
the next linear subspace with one further twist, and twists are
irrelevant at the end. The supported corrections restrict to zero.
Thus if the degrees of $\xi_0,\xi_1$ in one common sheet are
$\mu_{00}v_*, b_0v_*$, the degree on $V$ gives precisely the
three identities for $\delta$ in (iv).

Assume a finite increasing filtration by support dimension on
a group for a smooth $d$-dimensional space in characteristic $p$,
with an operator $F$ acting on the piece of dimension $a$ by
$p^{d-a}$. Then the part supported in dimensions $\le l$ is
annihilated by
$\prod_{a=0}^l(F-p^{d-a})$, since each successive factor lowers
the filtration. The roots are distinct, so polynomial interpolation
gives actual eigenspace projectors. A map intertwining $F$ with
the corresponding operator on a smooth space of dimension
$d'\le d-l$ sends this part to point support. Indeed on that
target the only possible common eigenvalue is $p^{d'}$, and
the quotient by point support has no such eigenvalue.

For Frobenius pullback the asserted scalar on the graded piece
has a local calculation when coherent pullback by derived tensor
product is defined and the graded class is computed by generic
lengths. At the generic point of an integral support of codimension
$r$, choose regular parameters $x_1,\ldots,x_r$ forming a regular
sequence. The Koszul resolution of its residue field becomes
the complex on $x_1^p,\ldots,x_r^p$. It resolves a quotient of
length $p^r$. Indeed powers of a regular sequence of parameters
remain regular, as can also be seen by filtering one powered
parameter at a time by its successive powers.

The successive
quotients are copies with that parameter to the first power,
on which the remaining parameters are regular. This proves both
exactness and the length formula by induction. Absolute Frobenius
fixes the underlying points. For groups with coefficients one must also
verify the prescribed action on the coefficients, the filtration and the
compatibility of pullback to the test space.

\proofstep{The remaining implication}
On $E=\spanC\{\phi_0,\phi_1\}$ equation~\eqref{eq:hard} is equivalent
to $\delta|_E$ factoring through $(\Omega-1)|_E$. Indeed define the
factor on $(\Omega-1)E$ by sending $(\Omega-1)\phi$ to $\delta\phi$.
The kernel condition is exactly independence of the choice of
$\phi$. In geometric terms a sufficient assertion is that a class
fixed by a positive power of the generating line and restricting
to point support on $V$ has degree zero there, for the class and
coefficient systems at hand. We give an example showing why local triviality of the sheets,
even with a nonsingular cut through $V$, would be insufficient.

\begin{prop}\label{prop:failure}
There is a smooth projective variety with a globally generated
line bundle, a closed locus carrying a locally trivial system of signs, and a
smooth test variety in that locus contained in a smooth zero divisor of the
line bundle, such that a fixed class with these coefficients restricts to a
class supported on a point and of degree one.
\end{prop}
\begin{proof}
Work over an algebraically closed field, with complex coefficients
on the classes. In
\[
        X=\mathbf P^2_t\times\mathbf P^2_y,\qquad
        X'=X\times\mathbf P^1_z
\]
put $D'=\{t_1=0\}$, $b=[0:1:0]$, $H_i=\{y_i=0\}$ and
$p_{ij}=H_i\cap H_j$.

Choose $d\in H_0$ distinct from both
vertices of $H_0$. In $X$ take the closed union of
\[
 C=\mathbf P^2_t\times H_0,\qquad V_0=D'\times\mathbf P^2_y,
 \qquad A=\{b\}\times H_1,\qquad B=\{b\}\times H_2 .
\]
Pull this union back to $X'$. On each component take the constant
one-dimensional coefficient space, with transition $+1$ on every pairwise
intersection except $B\cap C$, where the transition is $-1$. There are no
triple intersections, and the coefficient system can be
trivialized near each point by choosing consistent signs on
the components through it and deleting the other components.

Explicitly, take the direct sum of the complexified coherent
Grothendieck groups of the four pulled-back components, identifying
the two images of each class on a pairwise intersection with
the indicated sign. The twists by ambient lines respect these
relations. In this quotient
\begin{equation}\label{eq:loop}
           [\OO_{\{(b,d)\}\times\mathbf P^1_z}]=0 .
\end{equation}
Indeed the class of a point times $\mathbf P^1_z$ is independent
of the point on any one of the three lines $\{b\}\times H_i$
in its chosen trivialization, by the hyperplane exact sequence on the line.
Starting at $d$, move to $p_{01}$, then along $H_1$ to $p_{12}$,
along $H_2$ to $p_{02}$, and back to $d$ along $H_0$.
The product of the transitions is $-1$, so the class equals
its own negative.

Use the line $\OO(1,0,1)$ and the target
\[
       V=D'\times\mathbf P^2_y\times\{[1:0]\}.
\]
The section $t_1z_0+t_2z_1$ vanishes on $V$ and has smooth
zero divisor, since its $t$-linear form is nonzero for every $z$.
Also $t_0z_0,t_0z_1$ are algebraically independent over the base
homogeneous polynomial ring in $t,y$, by the distinct $z$-monomials.
The variety $V$ misses $A,B$ and has trivial coefficients. Restrict to it by
the alternating Tor class of the ambient sheaf with $\OO_V$,
using the Koszul resolution for $t_1,z_1$. This is additive by
the homology exact sequence and respects the relations. Indeed
both images of a sheaf on an intersection give the same ambient
sheaf and the only negative identification misses $V$.

Write $A_t,A_z$ for the differences from the identity of the two
individual positive twists, and let $\zeta$ be the structure
sheaf class of $\mathbf P^2_t\times\{d\}\times\mathbf P^1_z$
in the trivialization on $C$. Cutting by $t_0,t_2$ gives
$A_t^2\zeta=0$ by~\eqref{eq:loop}. Two hyperplanes of the
projective line give $A_z^2\zeta=0$. Therefore
\[
       \Phi=(A_t-A_z)\zeta,\qquad
       (A_t+A_z+A_tA_z)\Phi=0 .
\]
The second operator is the difference from the identity of the
given line twist. On the support of $\zeta$, $t_1,z_1$ cut
transversely, so restriction gives the line
$D'\times\{d\}\times\{[1:0]\}$. The $z$-twist is trivial on the
target. The $t$-difference cuts out one reduced point with coefficient $+1$.
Its degree is one, as follows also from the Euler characteristic on $V$.
\end{proof}

This example does not provide the arithmetic local models or their
compatible coefficient action. In particular it gives no
counterexample to Problem~\ref{prob}. The arithmetic
realization of Theorem~\ref{th:realized} and the coefficient
calculation of Section~\ref{sec:markedrow} use specific coefficient vectors.
We make no general vanishing assertion for arbitrary local coefficients.

Fix the other
data in Hypothesis~\ref{hyp:glue} and one permitted dilation $N$.
Write $t_N=r_0(N)r_1(N)$ for its test value.
For every occurrence at $t_N$, Proposition~\ref{prop:exclusion}
constructs an $\Omega$-fixed sum $\phi_0+\phi_1$ with nonzero
image under $\delta$. Hence the vanishing of $\delta(\phi_0+\phi_1)$ for
\emph{every} such occurrence is equivalent to the absence of an occurrence at
$t_N$. One implication is vacuous.
Omitting an arbitrary point of the interval in
Hypothesis~\ref{hyp:single} need not mean omitting this particular
value. Theorem~\ref{th:stepclosed} excludes this particular value by
Proposition~\ref{prop:markednorm}.

\section{The exact obstruction in rank one}\label{sec:tree}

\sectionopening{In this section, we use the tree of $\SL_2(F)$ to express
Problem~\ref{prob} as the operator inequality~\eqref{eq:tree}.}

Put $S=\SL_2(F)$ and consider the lattice tree of $F^2$ \cite{Se80}. Let
\[
  o_0=[\OO^2],\qquad o_1=[\OO e_1+\vpi\OO e_2].
\] Write $K_i$ for
their stabilizers in $S$, $P_i$ for the averages over them in a
unitary action and
\[
 B_i=(q+1)^2P_iP_{1-i}P_i-(q+1)P_i
 \quad\text{on the }K_i\text{-fixed space},\qquad
 D=3q-1,\quad M=q(q+1).
\]

\begin{theorem}\label{th:tree}
For the standard $\SL_2$ quotient at $E,v$, Problem~\ref{prob}
is equivalent to
\begin{equation}\tag{R}\label{eq:tree}
 (D-B_0)(M-B_0)\ge0
           \quad\text{on }L^2(\SL_2(\A)/\SL_2(E))^{K_0}.
\end{equation}
This single condition also suffices for every split model with one
simple root at $E,v$. For $\SL_2$ and $\GL_2$ an irreducible
unitary representation with $I$-invariants but no $K$-invariants, where
$K=K_0=\SL_2(\OO)$, respectively $K=\GL_2(\OO)$, is tempered without the
automorphic hypothesis.
\end{theorem}

\begin{proof}
Two lattice classes are adjacent if they have representatives
$L'\subset L$ with $|L/L'|=q$; there are $q+1$ choices,
the lines in $L/\vpi L$. After scaling and elementary divisors
a vertex has representative $\OO e+\vpi^r\OO f$ in a basis
of $\OO^2$, $r\ge0$. For $r>0$ the line of $\vpi^r f$ leads
after scaling to radius $r-1$. The other lines give
$\OO(e+a\vpi^r f)+\vpi^{r+1}\OO f$ with $a$ modulo $\fp$.
Thus there is a unique predecessor and the graph is a tree with
distance $r$ from $o_0$.

Adjusting the determinant of a basis
by a unit on its second column proves sphere transitivity of
$K_0$. The same holds at $o_1$ by conjugation. Parity is preserved
by $S$ by the determinant valuation. The two stabilizers generate
$S$ since they move the edge to each adjacent edge, hence by
iteration throughout the tree, and already contain its stabilizer
$I=K_0\cap K_1$. This is precisely upper triangular reduction.

On $K_i$-fixed vectors, $P_iP_{1-i}P_i$ takes a uniform two-step
walk from $o_i$, by averaging successively over the two stabilizers.
There are $q+1$ returning paths and a unique path to each vertex
at distance two. Thus $B_i$ is the sum over that sphere and
$-(q+1)\le B_i\le M$. For the analogous sum $R_m$ at distance
$2m$ let $d_0=1$, $d_m=(q+1)q^{2m-1}$ for $m\ge1$ be the counts.
We have $R_0=1,R_1=B_i$ and
\[
 B_i R_m=R_{m+1}+(q-1)R_m+
 \begin{cases}
 q(q+1)R_0&m=1,\\
 q^2 R_{m-1}&m\ge2.
 \end{cases}
\]
Indeed the first two steps either follow the geodesic to the target, leave it
at the second step or leave it immediately; for the
return to the root all choices are available. Define $r_m$ by
$R_m=r_m(B_i)$. Sphere transitivity gives
\[
 P_i\pi(g)x=d_m^{-1}r_m(B_i)x
 \quad (x\in H^{K_i},\ \operatorname{dist}(o_i,g o_i)=2m).
\]
In an irreducible representation $\dim H^{K_i}\le1$. It is finite-dimensional by Lemma~\ref{lem:smooth}
and any unit eigenvector of $B_i$ is cyclic with the displayed
projection formula.

In the regular action, inversion identifies this corner with
$\ell^2$ of the vertices of parity $i$ and $B_i$ with
$A^2-(q+1)$ there, $A$ the adjacency operator of the tree.
Fix an end and let $p(x)$ be the neighbour of $x$
towards it. Since $|p^{-1}(x)|=q$, the
operator $Tf=f\circ p$ has norm $\sqrt q$ and $A=T+T^*$. Thus $B_i\le D$ (compare \cite{Kes59}).
This transfers by~\eqref{eq:weak} since
the averages are compactly supported. Conversely every
$\mu\in[-q-1,D]$ occurs as a regular approximate eigenvalue. Write
$\mu=q-1+2q\cos\theta$ and use on the sphere of radius $2m$ the
value $q^{-m}\exp(im\theta)$ for $0\le m\le R$ and zero elsewhere.

The squared norm is $1+R(q+1)/q$. The radial equation off the root
and the cut is
\[
 f(m-1)+(q-1)f(m)+q^2 f(m+1)=\mu f(m).
\]
The errors on the root and last and first omitted spheres have
bounded squared norm by the counts above. Normalizing gives
approximate eigenvectors. Their coefficients therefore converge to
$r_m(\mu)/d_m$ uniformly on compacta, which meet finitely many
spheres. Hence an irreducible $K_i$-spherical representation is
tempered exactly for this interval (compare \cite{FTN91}), by cyclic extension.

If $H^{K_0}=H^{K_1}=0$, each of the two simple panel sums
acts by $-1$ on the Iwahori space, since its panel average is zero.
Thus a unit $I$-fixed diagonal on $N_w$ has absolute value
$q^{-\ell(w)/2}$, sufficient by Lemma~\ref{lem:one}.
If $H^{K_0}=0\ne H^{K_1}$, then $B_1=-(q+1)$ on $H^{K_1}$.
For $\GL_2$ both vertex compact subgroups $\GL_2(\OO)$ and its
conjugate by $\diag(1,\vpi)$ have zero fixed space when one does.
These are the two panels by the lattice description. The same
word argument now includes a unitary length-zero factor and gives
the same upper bound on absolute values. This proves the
unconditional claims.

Inequality~\eqref{eq:tree} is equivalent to absence of unit
approximate eigenvectors at values $\mu\in(D,M)$. For an elementary
proof put $C=B_0-(M+D)/2$. Failure makes
$b=\inf_{\norm x=1}\norm{Cx}^2<(M-D)^2/4$. Then $C^2-b$ is positive
with approximate unit kernel as in Lemma~\ref{lem:norm}. Its two
factors $C\pm\sqrt b$ cannot both be bounded below. The converse
follows by testing the polynomial. Exceptional values pass between
the two corners by applying $P_{1-i}$ to approximate eigenvectors,
since $B_{1-i}P_{1-i}=P_{1-i}B_i$ on the $i$-corner and the new
squared norms tend to $(\mu+q+1)/(q+1)^2>0$.

Consequently under~\eqref{eq:tree}, in either corner of any
irreducible representation weakly in the quotient the polynomial
inequality holds by integrating~\eqref{eq:weak}. Extend constants
by $P_i$ off the corner. The eigenvalue $M$ would give a unit
vector fixed by both stabilizers, hence a trivial representation,
which cannot be generic. All remaining possibilities have just
been shown tempered. By Theorem~\ref{th:criterion} this yields the
sign estimate for $\SL_2$, including the one-sided bound
\eqref{eq:strength} with Lemma~\ref{lem:reg}. The lattice comparison and split passage
of Section~\ref{sec:split} at this same field and place give
sufficiency for all the rank-one models.

For necessity an exceptional approximate eigenvalue $\mu$ gives
a compact-uniform limit of quotient diagonals $r_m(\mu)/d_m$.
Its positive definite cyclic realization as in
Theorem~\ref{th:criterion} is weakly in the quotient. The cyclic
vector is $K_0$-fixed and an eigenvector, by taking limits of the
squared eigenvector residual. Its fixed line is the whole fixed
space by the projection formula. Every commuting orthogonal
projection is therefore zero or identity by cyclicity. This
irreducible is nontrivial since $\mu\ne M$, and is not tempered
since $\mu>D$.

Finally nontriviality implies genericity for this $S$.
The upper root group acts nontrivially on smooth vectors, since
its conjugates generate. In the finite orbit span of a moved
smooth vector under some $A_0=\vpi^r\OO$ choose a vector $y$ of
nontrivial character $\psi_0$. Inductively decompose the finite
orbit span of $y$ under $A_j=\vpi^{r-j}\OO$ and choose an extension
$\psi_j$ of the previous character with nonzero projection of $y$.

The projections for extensions sum to the previous projection.
The resulting $\psi$ on $F$ is continuous. The class of $y$ modulo
the span of $\pi(u(x))h-\psi(x)h$ on smooth vectors is nonzero.
A finite expression would be annihilated by the character projection
for a single sufficiently large $j$, a contradiction. A linear
functional nonzero on this class proves~\eqref{eq:whit}. Thus failure
of~\eqref{eq:tree} really would contradict Problem~\ref{prob}.
\end{proof}

\section{Cyclic base change on the sign space for the linear groups}\label{sec:lin}

\sectionopening{In this section, we express the norm of a central Hecke
operator on the sign space in terms of cuspidal representations. Cyclic base
change then gives Hypothesis~\ref{hyp:asc} for the Chevalley realizations of
type $A$.}

Put $G_n=\GL_n$ and $S_n=\SL_n$ with their standard integral models.
By inversion we use right translation on the adelic quotient by the
rational points on the left. We take a nonzero invariant
$\sigma$-finite measure on the full quotient and normalize it to
have mass one for $S_n$.
Scalar normalization does not affect the operator norms. For $D=G_n,S_n$
put
\[
 \mathcal N_{E,v,D}(b)=\norm{\rho^D_{E,v}(\Theta(b)\sg)},
 \qquad b\in\C[Y_T]^W.
\]
The lattices are $\Z^n$ and $\{y\in\Z^n:\sum_iy_i=0\}$ respectively.
Evaluation in the second case only depends on the tuple modulo
simultaneous scalar multiplication.

For a unitary cuspidal automorphic representation $\Gamma$ of $G_d$
with $\Gamma_v^{I_d}\ne0$, let $z(\Gamma)$ denote the multiset of
its unramified supercuspidal support characters at $\vpi$, using
normalized induction. This includes all the shifts in a segment.
In degree one allow every unitary idele class character unramified
at $v$. For $S_n$ we use the same inducing data as for $G_n$
and evaluate $b$ modulo simultaneous scalar multiplication.

\begin{theorem}\label{th:list}
For both groups, with $b$ in the corresponding invariant algebra,
\begin{equation}\label{eq:list}
 \mathcal N_{E,v,D}(b)
    =\sup_{\sum d_i=n}
       \left|b\left(\bigsqcup_i z(\Gamma_i)\right)\right|
\end{equation}
where the supremum is over finite families $(\Gamma_i)_i$ of unitary
cuspidal automorphic representations of $G_{d_i}$ over $E$ satisfying
$\sum_i d_i=n$ and $\Gamma_{i,v}^{I_{d_i}}\ne0$. In degree one we
allow every unitary idele class character unramified at $v$.
If $L/E$ is cyclic, $w\mid v$, $f=f(w/v)$ and
$[f]b(z)=b(z_1^f,\ldots,z_n^f)$, then
\begin{equation}\label{eq:base}
 \mathcal N_{E,v,D}([f]b)\le\mathcal N_{L,w,D}(b).
\end{equation}
In particular Hypothesis~\ref{hyp:asc} holds for every Chevalley
realization of type $A_{n-1}$.
\end{theorem}

\subsection{The local calculation}\label{subsec:localmultiset}

\sectionopening{In this subsection, we determine the Bernstein character and
the sign space of a normalized parabolic induction. Both enter the norm
formula~\eqref{eq:list}.}

Wedhorn \cite[Sections 2.2.3--4, p.~22 and 4.3.3--7, pp.~44--46]{We}
describes the local correspondence \cite{HT01}, \cite{Hen00} for irreducible admissible
representations of $G_d(F)$. Iwahori invariants are equivalent to
unramified character support, or to trivial inertia on the Weil
representation. The support values are the eigenvalues of geometric
Frobenius on the entire underlying semisimple Weil representation.
Restricting Frobenius to the kernel of monodromy can omit some of
these eigenvalues.
We normalize the Artin map so that a uniformizer corresponds to a
geometric Frobenius. With the opposite normalization every support
value is replaced by its inverse, and nothing below changes, since the
families in~\eqref{eq:list} are closed under contragredients.

The representations with Iwahori invariants are subquotients of
normalized induction of those unramified characters. On their
invariants the Bernstein center acts by evaluation at this support.
Indeed the universal right module of \cite[Sections 1.4--1.7,
pp.~2--4]{HKP} specializes at $\chi$ to induction of $\chi^{-1}$,
with right central scalar $b(\chi)$. Passing to integrated right
translation on functions, a left algebra action, inverts the group
variable. On the center this inverts the lattice by
\cite[Lemma 3.1.1, p.~10]{HKP}, giving the stated convention.
We can also verify the normalization by the coset count
in~\eqref{eq:eval} below when all blocks have degree one.

For dominant $\mu$, $It_\mu I=U(\OO)t_\mu I$ has
$q^{\ell(t_\mu)}$ cosets and $\delta_B^{1/2}(t_\mu)=q^{-\ell(t_\mu)/2}$,
so $(N_{t_\mu}h)(1)=\chi(t_\mu)h(1)$ for every section $h$ of the
normalized induction of $\chi$. Evaluation at $1$ is nonzero on the
sign line, so $\Theta(b)$ acts there by $b(z)$ with $z_i=\chi_i(\vpi)$.

Taking invariants is exact by compact averaging. Induction in stages (compare \cite{BZ})
follows by evaluating an induced section at the identity in the
intermediate group and recovering the inner section by translations,
with the two normalizing moduli multiplying. Smooth induction is
exact since, at each compact open level, finitely many values on
the maximal compact suffice and can be lifted by averaging at
their stabilizers. Consequently a normalized product of such
representations has the indicated central scalar on its invariants
at the union of the supports.

For an upper block parabolic $P=MU$ and unitary action $\sigma$
of $M(F)$ the compact realization of normalized induction uses
\[
 h(pk)=\delta_P(p)^{1/2}\sigma(p)h(k),\qquad
       \norm h^2=\int_K \norm{h(k)}^2\,dk
\]
where $dk$ has mass one, $U$ acts trivially on the inducing
space and the group acts by right translation. Here $\delta_P$ is
the absolute determinant of the adjoint action on $\operatorname{Lie}U$.
Integral column elimination gives $G_n(F)=P(F)K$.
An $I$-fixed section is determined by the values on minimal shuffles
$w\in W_M\backslash W$, by reduction and finite Bruhat decomposition.

These values are $I_M$-fixed since $w^{-1}$ preserves positive
roots in the blocks. For a sign section,
\[
 (-1)^{\ell(w)}h(1)=(T_wh)(1)=q^{\ell(w)}h(w).
\]
Indeed representatives in $IwI/I$ are $uw$ with $u$ supported on
positive roots made negative by $w^{-1}$, by triangular elimination
over $k$. Each such root joins two different blocks, so $u\in U$.
Thus evaluation at $1$ is injective on the sign space. The equations
for the simple reflections in $W_M$ show that $h(1)$ belongs to
the sign space for $M$.

Conversely, take a section supported on $PI$ whose value at $1$
is a vector $y$ in the sign space for $M$. It is well defined
since $P\cap I$ projects into $I_M$. Only $w\in W_M$ contribute
to its sign projection at $1$, with precisely the Levi coset sums.
The value obtained is
\[
       P_{W_M}(q^{-1})\, y/P_W(q^{-1}).
\]
This proves that evaluation identifies the two sign spaces.
Moreover, the formula for the minimal coset representatives and
unitarity on $K\cap M$ give $\norm h^2=C\norm{h(1)}^2$ on the sign
space, with $C>0$ independent of $h$.

\subsection{The global spectrum and the sign projection}\label{sub:generic11-2}

\sectionopening{In this subsection, we use the discrete spectrum of the Levi
subgroups to prove the upper bound in~\eqref{eq:list} for $G_n$.}

For background on the spectral decomposition of Langlands \cite{La76}, \cite{MW95} see Michel
and Venkatesh \cite[Sections 2.1.3, 2.2.1, pp.~19--20, 22--24]{MV}.
For the precise isometry and its range we use Delorme
\cite[Section 2, pp.~2--3, (6.1)--(6.2) and Theorem 6.1,
pp.~16--17, Theorem 7.8, p.~27]{De}, including the isometry
of Lapid. The group is connected reductive over a number field.
Let $P=MU$ run through standard parabolics. Write $A_M^\infty$
for the connected real split central factor of $M(\A)$,
mapping isomorphically to the positive determinant moduli of
its blocks. Write $H_M$ for their logarithms and
$\mathfrak a_M$ for their real vector space. Set
\[
 D_M=L^2_{\rm disc}(A_M^\infty M(E)\backslash M(\A)).
\]

The inverse of the Eisenstein isometry embeds the full space
$L^2(G_n(E)\backslash G_n(\A))$ into the weighted Hilbert sum
\[
 \bigoplus_{P=MU}\int_{i\mathfrak a_M^*}^{\oplus}
 \Ind_{P(\A)}^{G_n(\A)}
   \big(D_M\otimes e^{\ip{\lambda}{H_M(\cdot)}}\big)\,d\lambda
\]
with normalized induction. Here the pairing with $\lambda$ is
bilinear. The image satisfies the Weyl intertwining relations
of (6.2) in that reference. A uniform upper bound on the ambient
sum suffices. In particular no multiplicities are inferred from
the number of Weyl translates.

For the full quotient the spectral integrals are over
$i\mathfrak a_P^*$, as in \cite[Section 2, pp.~2--3, (6.1) and
Theorem 7.8]{De}, so no separate passage across the central factor
$A_G^\infty$ is needed. If one works modulo $A_G^\infty$ instead, first
decompose along the unitary characters of the central group
$A_G^\infty$. This decomposition commutes with $G_n(F_v)$, and
the bounds below hold uniformly on its fibres. In either case the
equivariance of normalized induction under right translation,
\[
                 \mathcal E\circ I(y)=\rho(y)\circ\mathcal E,
\]
is part of the spectral theorem. See Arthur
\cite[p.~11, Theorem 7.2 and the paragraph after (7.5), p.~35, and
Section 16, p.~89]{Ar}, applied over $E$ by restriction of
scalars. The parameters for the split center in the full quotient
come from its ordinary Fourier decomposition. This gives in
particular the equivariance needed for every $y\in G_n(F)$.

For a product Levi subgroup, the ambient $L^2$-space is the
Hilbert tensor product of the corresponding spaces for its blocks.
We show that each irreducible subrepresentation is a tensor product
of discrete constituents. By induction it suffices to consider an
isometric inclusion $\iota:V\to H_1\widehat\otimes H_2$ with
$V$ irreducible for the product. For any bounded operator $T$
commuting with the first group's action on $H_1$, Schur's lemma
gives $\iota^*(T\otimes1)\iota=\varphi(T)1_V$ for a positive
linear functional with $\varphi(1)=1$. Choose a unit vector in
$H_2$ for which the corresponding partial inner product $S$ of
$\iota$ is nonzero.

The operator $SS^*$ commutes with the first
action. A spectral projection $Q'$ for $[\eps,\infty)$ is nonzero
for some $\eps>0$. For any nonzero projection $T\le Q'$ in the
commutant,
\[
 \eps\le\norm{TSS^*T}=\norm{S^*TS}\le\varphi(T),
\]
the last inequality following by bounding the rank-one projection
in $H_2$ by the identity. At most $1/\eps$ such projections can
be mutually orthogonal. Repeated splitting gives a minimal one,
with irreducible range $U$. Now $(T\otimes1)\iota/\sqrt{\varphi(T)}$
is an isometric intertwiner into $U\widehat\otimes H_2$. Its
range projection is $1_U\otimes Q_2$ by taking matrix entries in
the second space and applying Schur's lemma on $U$. The range
of $Q_2$ is irreducible for the second action by irreducibility of
$V$. Iteration proves the assertion.

In a single block the remaining central quotient consists of the
norm-one idele classes, of finite volume by the volume calculation
in Section~\ref{sec:tower}. Each irreducible discrete summand has
a unitary central character by Schur's lemma. With probability on
this compact quotient, integration along central orbits identifies
its norm with the norm modulo the full adelic center. Equivalently
one first projects to this character by compact averaging.

The spectral twists are imaginary powers of determinant moduli,
which can be absorbed into the unitary data. In the compact
induction model the covariance projection is the product of the
local and away compact averages. Factoring a discrete constituent
at $v$ and away therefore gives the normalized local induction
at $v$ with multiplicity.

More explicitly, M\oe glin and Waldspurger
\cite[introductory theorem (i)--(ii), pp.~605--606, I.1, pp.~606--607
and II.3, pp.~647--649]{MW} give the discrete blocks for general
linear groups over a number field with unitary central character.
Each comes from a unitary cuspidal $\Gamma$ and a repetition length
$m\ge1$, of either parity. Put $a=(m-1)/2\in\frac12\Z_{\ge0}$. The
local representation is $J(\gamma,-a,a)$ for $\gamma=\Gamma_v$, the
quotient for the shifts $a,a-1,\ldots,-a$.
Cuspidal factorization and local genericity (Shalika \cite{Sha74}, Gelfand--Kazhdan \cite{GK75}) are as in Cogdell
\cite[Theorem 3.6, p.~25 and Corollary 4.1.2, p.~33]{Co}.

The local formulas in \cite[I.10--I.11, pp.~639--640, proof on
pp.~641--642]{MW}, using Tadi\'c's classification in the
nonarchimedean case, are
\[
 \gamma=\mathop{\times}_j\delta_j|\det|^{s_j},\qquad
 J(\gamma,-a,a)=
       \mathop{\times}_j J(\delta_j,-a,a)|\det|^{s_j},
       \qquad -\tfrac12<s_j<\tfrac12 ,
\]
where $\delta_j$ are unitary square-integrable-modulo-center factors
and $\times$ denotes normalized parabolic induction. The factors in
this unitary classification are unique up to permutation.

Write $\nu=|\det|$ and $u(\delta,m)=J(\delta,-a,a)$,
with $2a=m-1$ and $\delta$ unitary square-integrable
modulo center. By Tadi\'c \cite[Theorem D, pp.~338--339,
and the characteristic-zero Appendix, Theorems A.9--A.11,
pp.~377--379]{Ta}, an irreducible unitarizable smooth
representation of a general linear group over $F$ is the
normalized product of factors
\[
 u(\delta,m),\qquad
 \nu^\alpha u(\delta,m)\times\nu^{-\alpha}u(\delta,m),
                \qquad 0<\alpha<1/2 .
\]
Every such product is irreducible \cite{Ber84} and unitarizable and
the list of these factors is unique up to order. This
also proves irreducibility of a product of any irreducible
unitary factors by induction in stages. The result applies
to our nonarchimedean fields of characteristic zero. The
Appendix supplies the argument in this characteristic
without assuming the then conjectural assertion about
the Zelevinsky involution discussed on p.~339.

To compare characters, fix a character $\psi$ of $F$
of conductor $\fp$. Each nontrivial character occurring
in~\eqref{eq:whit} is continuous by the argument of
Lemma~\ref{lem:sign}. After scaling its argument by a suitable power
of $\vpi$, its conductor is also $\fp$. On
$\fp^{-j}/\fp$ the characters $\psi(bx)$ for
$b\in\OO/\fp^{j+1}$ are distinct, by multiplying a
nonzero difference by an element of the opposite
valuation with suitable leading unit. Their number is
the group order. Thus they give all characters and
the compatible choices of $b$ give one element of $\OO$,
a unit by the conductor. Undoing the scaling gives a
multiplier in $F^\times$. In $\GL_d(F)$ any list of
such multipliers occurs as consecutive diagonal ratios.
We may therefore use $\psi(\sum_i u_{i,i+1})$.

In the terminology of Bernstein and Zelevinsky,
nondegeneracy is nonvanishing of the top derivative.
This means precisely genericity here. In
\cite[Sections 3.1--3.2, 3.5, 4.3 and 4.7,
pp.~450--452, 454--455]{BZ} the successive quotients
in top degree impose the character relations in the
last column of each upper-left block of sizes
$d,d-1,\ldots,2$. The modulus twists are trivial
on later unipotents and the final size-one radical is
trivial. The column groups generate the full upper
unitriangular group and the characters restrict from
the one just fixed.

The relations for a product follow
by telescoping, so the dual of this quotient is exactly
the space of Whittaker forms. By
\cite[Corollary 4.6, p.~455]{BZ}, taking the term of
top degree in the product rule forces the top degree
in every factor. Thus a single factor with zero top
derivative makes the whole derivative zero.

Bernstein's square-integrability criterion in
\cite[Sections 9.1--9.3, pp.~197--198]{Ze} identifies
the essentially square-integrable factors with segment
representations $\langle\Delta\rangle^t$. Zelevinsky's
genericity criterion is \cite[Theorem 9.7(a),(b),
p.~199]{Ze}, in the Langlands quotient convention
of \cite[Sections 2.4.2--4, p.~29]{We}. A quotient
in standard order is generic exactly when no two of
its segments are linked. If $m>1$, consecutive segments
in $u(\delta,m)$ have the same length and are shifted
by one. Their union is a segment and neither contains
the other, precisely linkage \cite[Section 4.1,
p.~184]{Ze}. This persists after a common twist.
By the product rule a generic unitary representation therefore has
$m=1$ in every factor. Conversely, for $m=1$ the segment factors
have nonzero top derivative, so their irreducible
unitary product is generic. This recovers the description
in \cite[Section 2.1, pp.~4--5]{BH}.

Thus for $a>0$ the sign space is zero by Lemma~\ref{lem:sign},
applied to $G_d$ in the split realization with full center.
This agrees with the Barbasch--Moy criterion in the form of \cite[Corollary 2.6, p.~9]{CS},
applied to $\GL_d$. For $a=0$ a
cuspidal factor with Iwahori invariants has sign, since the change
of generic character in that lemma is inner for $G_d$ by a diagonal
matrix and a permutation. By the compact realization of induction,
only the cuspidal data in~\eqref{eq:list} contribute to the sign
space. Integrating the squared norm on the spectral
side proves the upper bound for $G_n$.

\subsection{The lower bound for arbitrary inducing data}\label{sub:generic11-3}

\sectionopening{In this subsection, we prove the reverse inequality
in~\eqref{eq:list} without excluding repeated inducing data.}

For the local induction $\Pi$ attached to any family in~\eqref{eq:list}
we prove
\begin{equation}\label{eq:anylist}
 \norm{\Pi(T)}\le \norm{\rho^{G_n}_{E,v}(T)}
\end{equation}
for every compactly supported finite complex measure $T$ at $v$.

Apply the proof of~\eqref{eq:cover} with $G=G_n$ and $H=P$.
The map to $P(\A^v)\backslash G(\A^v)$ separates lifts since the
vanishing of the lower off-block entries of a rational matrix at
one other place gives their vanishing over $E$. That proof uses only
discreteness of $P(E)$ and this separation, so it applies to $H=P$.

The space $L^2(P(E)\backslash G(\A))$ contains the normalized
induction of $L^2(M(E)\backslash M(\A))$. Write $g=umk$ by
column reduction at finite places and orthogonalization at infinity,
with $k$ in the adelic maximal compact $\mathcal K$. Haar integration
in these variables is proportional to
$\delta_P(m)^{-1}du\,dm\,dk$. Indeed the first two factors with
the weight give left Haar on $P(\A)$ by the action on $U$. The
pushforward is invariant under left $P(\A)$ and right $\mathcal K$,
which act transitively with compact stabilizer. Uniqueness follows
by lifting through this stabilizer with its probability Haar measure.

The quotient $U(E)\backslash U(\A)$ is compact by reducing entries in
order of increasing height modulo $E$ in $\A$ as in
Section~\ref{sec:split}. Normalize its volume to one. Rational Levi
conjugations preserve that measure by the product formula.
For a compact section $H(k)$ with values in the Levi quotient space
the map is
\[
       H\longmapsto \big[umk\longmapsto
                         \delta_P(m)^{1/2} H(k)(m)\big].
\]
Covariance removes compact ambiguities and the product formula
gives rational invariance. The modulus cancels the weight in the
squared norm. Writing $kg'=u'm'k'$ shows that right translation
replaces $m$ by $mm'$ with the normalizing factor, proving
intertwining. One may start with continuous compactly supported
functions in the two variables averaged for compact covariance,
then extend by density.

At $v$ this contains local induction from
the Levi quotient action. Choose representatives of the away
compact cosets by the construction in Section~\ref{sec:split},
assign the given local section times any unit scalar function on
these cosets, and extend by covariance. The away action commutes
with the local one.

For each factor choose a unit away vector in the cuspidal tensor
product. This puts its local vectors in the automorphic space with
fixed unitary central character. Write $t(g)=d^{-1}\log|\det g|_\A$
for that block. A positive central section at one infinite place
splits this coordinate, so full quotient measure factors as $dt$
times measure on the zero slice. The norm-one idele classes have
finite volume by the same volume theorem used in
Section~\ref{sec:tower} for $\mathbb G_m$. Normalize this volume
to one.

Thus on the zero slice the fixed-character norm agrees
with the norm modulo center, by integration along the central
orbits. On the full quotient multiply the representative by
$(2R)^{-1/2}\one_{[-R,R]}(t(g))$. This is an isometry, and the
mixed coefficients for $x\in G_d(F)$ are the former ones times
\[
                \big(1-|t(x)|/(2R)\big)_+ .
\]
This follows by intersecting the two intervals and using unitarity
of the central character. These maps intertwine compact actions
exactly. Their tensor product therefore applies to the compact
sections of local induction.

On right $I$-fixed sections only
finitely many values on $K$ occur, and for $g$ in a compact set
the $P$-parts in $kg=pk'$ lie in a compact set. The coefficient
errors tend to zero uniformly there. The same argument works for
sections fixed on the right by any compact open subgroup of $K$,
which are dense by averaging. Integrating the coefficients against
$T^**T$ gives~\eqref{eq:anylist}. Since $\Pi$ has sign and its
central action was computed above, this proves the other inequality
in~\eqref{eq:list} for $G_n$.

\subsection{The determinant and the finite sign space}\label{subsec:det}

\sectionopening{In this subsection, we pass from $G_n$ to $S_n$
in~\eqref{eq:list} by decomposing the adelic quotient according to the
determinant.}

For a compactly supported finite measure on $S_n(F)$ the operator
norm in the full $G_n$ quotient equals that on the $S_n$ quotient.
Indeed put $C=E^\times\backslash\A^\times$ and
$d(a)=\diag(a,1,\ldots,1)$. Over a patch of $C$ with a lift $a$,
use coordinates $s d(a)$ with $s\in S_n(E)\backslash S_n(\A)$.
Measure is product by unfolding over $E^\times$ and using that
conjugation by $d(a)$ preserves special linear Haar. In root
coordinates the two opposite multipliers cancel and the torus is
fixed. A countable partition into lift patches suffices by
discreteness. The local action on this fibre is twisted by
$\Ad(d(a_v))$ and is equivalent to the original one. Indeed
$F^{\times n}$ is open, by Hensel lifting at $1$ with initial
error of valuation greater than $2\operatorname{ord}(n)$.
Choose $r\in E^\times$ with $a_v/r=b^n$. Conjugation by
$b^{-1}d(b^n)$ is inner in $S_n(F)$ and conjugation by $d(r)$
preserves the rational quotient and its measure. All fibre norms
are therefore identical. To obtain the lower bound on the direct
integral, take a countable dense set of unit vectors in the common
fibre. For any $\eps>0$ one such vector attains the common norm
within $\eps$ on a set of positive measure. Restrict it to a subset
of finite positive measure and normalize. The upper bound follows
by integration.

On the $I_{S_n}$-fixed vectors of the general linear quotient, the
diagonal units $d(J)$, $J=\OO^\times$, commute with the special
linear Iwahori algebra. They preserve $I_{S_n}$ and conjugate each
determinant-one monomial representative to itself times a
determinant-one diagonal unit. This space splits into character
spaces for $J$ by averaging over shrinking open subgroups and
diagonalizing the finite quotients. Every such space has the same
operator norms as the trivial character space. To construct the
intertwiner, embed $J$ at $v$ in $C$. This is injective since a rational
idele equal to $1$ elsewhere is trivial.

For a character $\eta$
of $J$ take a continuous function $b\ge0$ on $C$ with $b(1)>0$
whose support meets $J$ only where $\Re\eta>1/2$. Then
\[
             a(c)=\int_J\overline{\eta(j)}\, b(jc)\,dj
\]
has $a(1)\ne0$ and transforms by $\eta$. Countably many translates
of its nonzero set cover $C$. On each point use the first such
translate of $a$ that is nonzero, divided by its absolute value.
This gives a measurable function of modulus one transforming by
$\eta$, since the choice of index is $J$-invariant. Multiplication
on the determinant by this function identifies the trivial and
$\eta$ spaces, commuting with all special linear translations.

The trivial character space is exactly the $I_{G_n}$-fixed space.
There the finite Hecke generators and all sum-zero translations
of the two groups agree. Indeed $I_{G_n}=I_{S_n}d(J)$ and the
diagonal units normalize each relevant special linear double coset.
One can take the same representatives, since $d(J)$ is contained
in the intersection of $I_{G_n}$ with its monomial conjugate.
Lengths are unchanged. This proves equality also for $\sg$ and
all sum-zero Bernstein operators by taking products and inverses
on the fixed space. We have proved~\eqref{eq:list} for $S_n$.

\subsection{Changing the field}\label{sub:generic11-5}

\sectionopening{In this subsection, we deduce~\eqref{eq:base} from the
restriction of the local Weil--Deligne parameters, including at ramified
places.}

For cyclic extensions of number fields we use the base change of
Arthur and Clozel \cite{AC89} in the form of Henniart
\cite[Sections 1.7--1.8, Theorem 1, pp.~4--5, Sections 1.11
and 1.13, Theorem 4 and remark, pp.~6--7]{He}.
Henniart treats cyclic extensions of arbitrary degree
\cite[Section 1.6, p.~4]{He}. His Theorem 4 asserts local compatibility at
every place, including places ramified in the extension, and
Section 1.11 identifies local base change with restriction of
Weil--Deligne parameters.
A unitary cuspidal block becomes a normalized product of unitary
cuspidal blocks. For prime degree greater than the block degree
it remains cuspidal, since the stabilizer order divides both.
At every $w\mid v$ the local component is obtained by restricting
the Weil--Deligne parameter to the local Weil group at $w$.
If the local algebra has several factors, this assertion applies
to each of them.

Since inertia acts trivially at $v$, it acts trivially at $w$.
Modulo inertia, geometric Frobenius at $w$ maps to the $f$-th
power of geometric Frobenius at $v$. Thus each support value $z_i$
becomes $z_i^f$. The parameter of each cuspidal factor is a
direct summand of the restricted parameter and hence trivial on
inertia. By the calculation of
Subsection~\ref{subsec:localmultiset}, each cuspidal factor over $L$
has Iwahori invariants at $w$. By local genericity it also has a
sign vector, using a character of conductor $\fp_w$.

Consequently every term in the supremum over $E$ for $[f]b$ occurs
in the supremum over $L$ for $b$. This proves~\eqref{eq:base}.
Applying the defining inequalities~\eqref{eq:support} proves
ascent, including for weak limits. The standard $S_n$ representation
is a Chevalley realization, with the usual matrices on adjacent
coordinates and the weights restricted to the determinant-one
torus. They generate the character lattice. The lattice comparison
in Section~\ref{sec:split} gives the assertion for every such
realization.

As in Section~\ref{sec:model}, a Chevalley realization has
$X=\Z^r$ with the coroots as coordinate functionals, that is, simply
connected type. Adjoint and intermediate isogeny types are not covered
here. This restriction concerns
Hypothesis~\ref{hyp:asc} only. The sufficiency statements for split
models in Theorems~\ref{th:tree} and~\ref{th:cusp} use instead the split
passage of Section~\ref{sec:split}.\hfill$\square$

\section{Equivalence with cuspidal estimates}\label{sec:cusp}

\sectionopening{In this section, we use Theorem~\ref{th:list} to reduce
Problem~\ref{prob} for $S_n$ and for $G_n$ with nonzero invariant quotient
measure to estimates for cuspidal representations in degrees at most $n$. We
then consider Levi subgroups.}

\begin{theorem}\label{th:cusp}
Fix $n\ge2$, $E$ and $v$. The following assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Problem~\ref{prob} holds for $S_n$ with invariant probability.
\item It holds for $G_n$ with a nonzero invariant quotient measure.
\item For each $d\le n$ and each unitary cuspidal $\Gamma$ of $G_d$
with $\Gamma_v^{I_d}\ne0$, the local factor at $v$ is weakly
contained in the regular action of $G_d(F)$.
\end{enumerate}
These conditions imply the assertion for all the split models of
the same simple type. When $n=2$ condition \textup{(iii)} is just
the unramified cuspidal Ramanujan bound.
\end{theorem}

\begin{proof}
The split passage in Section~\ref{sec:split}, applied with
\eqref{eq:strength} and Lemma~\ref{lem:reg}, gives (i) $\Rightarrow$
(ii) and the stated extension. For (ii)$\Rightarrow$(iii) we
apply~\eqref{eq:strength} to an induction from $G_d$ and $n-d$
copies of $G_1$.

\emph{Proof of \textup{(ii)}$\Rightarrow$\textup{(iii)}.}
For $\gamma=\Gamma_v$ in (iii), choose a unit sign vector $y$. It
exists by Lemma~\ref{lem:sign}, since $\gamma$ is generic and unitary
with Iwahori fixed vectors, and for $G_d$ the twist of that lemma is
conjugation by an element of $G_d(F)$.
Adjoin $n-d$ trivial characters of degree one to $\Gamma$.
In the resulting local induction $\Pi$ for $G_n$ take the
sign section $h$ with $h(1)=y$ (identifying the degree-one spaces
with $\C$). Given a dominant $\lambda'=(a_1,\ldots,a_d)$, append
$n-d$ copies of $a_d$ to obtain $\mu$. Then
\begin{equation}\label{eq:eval}
              (\Pi(\Theta_\mu)h)(1)=\gamma(\Theta_{\lambda'})y .
\end{equation}

For dominant $\mu$ the positive integral
unipotent group maps onto $I t_\mu I/I$ by $u\mapsto u t_\mu I$,
since the negative Iwahori factor conjugates integrally into itself
by $t_\mu^{-1}$. The stabilizer within the positive group has
entries $(i,j)$ in $\fp^{\mu_i-\mu_j}$. Projection to the diagonal
blocks gives the corresponding cosets for the Levi subgroup.
Each fibre has $q^{l_U}$ elements by triangular elimination, where
$l_U=\sum(\mu_i-\mu_j)$, summed over $i<j$ in distinct blocks.
The cross-block entries act trivially in evaluating the section.
The normalization contributes $q^{-l_U/2}$ beyond the Levi factor,
and the parabolic modulus contributes another $q^{-l_U/2}$.
The appended character values are one. This proves~\eqref{eq:eval}.

On right $I$-fixed sections the norm of evaluation at $1$ is at
most $[K:I]^{1/2}$. By~\eqref{eq:anylist}, \eqref{eq:strength}
and Lemma~\ref{lem:reg} we have
\[
 \norm{\gamma(\Theta_{\lambda'})y}
 \le [K:I]^{1/2}\norm h\,\norm{\lambda_{G_n(F)}(N_{t_\mu})}
 \ll_{n,q}(1+\ell(t_{\lambda'}))^{n(n-1)/2} .
\]
In detail, $h$ is a sign section, so $\Pi(\Theta_\mu)h=\Pi(\Theta_\mu\sg)h$, and
$\norm{\Pi(\Theta_\mu\sg)}\le\norm{\rho(\Theta_\mu\sg)}\le
\norm{\lambda_{G_n(F)}(\Theta_\mu)}$ by~\eqref{eq:anylist}
and~\eqref{eq:strength}. Also $\norm h$ is a fixed multiple of
$\norm y$ by the shuffle formula of Section~\ref{sec:lin}.
Here $\ell(t_\mu)=\ell(t_{\lambda'})+
(n-d)\sum_i(a_i-a_d)\le(1+n-d)\ell(t_{\lambda'})$.
Use~\eqref{eq:peel} and Lemma~\ref{lem:one} on this cyclic vector
to deduce (iii).

\emph{Proof of \textup{(iii)}$\Rightarrow$\textup{(i)}.}
We first compare the normalized inductions
in~\eqref{eq:list} with the regular representation on the sign space.
For finitely many vectors in each factor we can approximate all mixed
coefficients simultaneously on compact sets by those of a finite
sum of regular representations. Indeed approximate the vectors
by combinations of translates of a common cyclic vector, then
use the construction at the end of Lemma~\ref{lem:one} with all
pairs of translates. For the product first approximate vectors by
finite sums of simple tensors and tensor the finite regular sums.
The errors tend uniformly to zero by finite expansion and boundedness
of the factors at the identity. Regular test functions can be taken
locally constant and compactly supported by density.

To pass from $M$ to $P$ use left Haar $dm\,du$ in coordinates $mu$
and replace a test function $a(m)$ by
\[
 a(m)\one_{U_r}(u)/\sqrt{\vol(U_r)},\quad
 U_r=\{u\in U(F): u_{ij}\in\fp^{-r(j-i)}\ (i<j)\}.
\]
These are compact subgroups exhausting the radical by the triangular
product and inverse formulas. Under left translation by
$(m_0u_0)^{-1}$ in the argument the new coordinates are
$m'=m_0^{-1}m$, $(m')^{-1}u_0^{-1}m'u$. As $m_0u_0$ varies over a
fixed compact set and $m,m'$ over the supports in question, the
extra unipotent factor remains in a compact set. For all sufficiently
large $r$ the mixed coefficients are therefore exactly the required
coefficients inflated to $P$.

Finally replace the finitely many values of a right $I$-fixed
section on $K$ by the simultaneous regular approximants for $P$,
giving $\Phi(k)$. For $J=P(F)\cap K$ restore covariance by taking
\[
             \Phi_0(k)=\int_J\lambda_P(j)^{-1}\Phi(jk)\,dj
\]
with probability Haar, suppressing multiplicity. Write $kg=pk'$
for $g$ in a compact test set $Q$. On expanding the two averages,
only mixed coefficients on $J(P(F)\cap KQK)J$ occur, with bounded
factor $\delta_P(p)^{1/2}$. The same averages on the original
section leave it unchanged. Hence the induced diagonals converge
uniformly on $Q$.

Induction from the regular action of $P$ is the right regular
action of $G_n(F)$. With $J,K$ of mass one, the map from functions
to sections is
\[
       f\longmapsto \big[g\longmapsto
                    (p\longmapsto\delta_P(p)^{1/2} f(p^{-1}g))\big].
\]
It has the required covariance. The equality
$d(p^{-1})=\delta_P(p)dp$ for left Haar, from the two product
coordinates, and the integration formula at $pk$ give isometry.
The inverse is $f(pk)=\delta_P(p)^{1/2}\Phi_0(k)(p^{-1})$,
well defined by covariance, first on locally constant compact
sections and then by density.

Thus every sign diagonal in each contributing fibre is approximable
by regular ones. In particular its integrated value on $N_w$ is
bounded by $\norm{\lambda(N_w)}$ times its squared vector norm.
This uniform bound integrates over the automorphic spectrum by
Section~\ref{sec:lin}, including multiplicity by orthogonal sums.
It gives~\eqref{eq:D} for $G_n$. By the determinant argument it
also gives that bound for $S_n$.

On the $I_{S_n}$-fixed space
of the $G_n$ quotient, the determinant character decomposition
of Section~\ref{sec:lin} identifies $\sg N_w\sg$ with an
orthogonal sum of copies of its action on the $I_{G_n}$-fixed
space for every determinant-one monomial representative of $w$.
The bound on diagonal coefficients transfers to the $S_n$ quotient by the same
fibre decomposition, or by applying the operator norm equality
to self-adjoint real parts of phase multiples of $\sg N_w\sg$.
This proves (i) and (ii).

\emph{The case $n=2$.}
Use Corollary~\ref{cor:torus} in degree one and
Theorem~\ref{th:tree} for the nonspherical factors. For a spherical
cuspidal factor write $\alpha,\beta$ for its unramified parameters.
Then $|\alpha\beta|=1$ by central unitarity, and neither ratio can
equal $q$ by genericity and Theorem~\ref{th:arthursph}. If
$|\alpha|>1$, the diagonal coefficient of $\Theta_{(m,0)}$ on the sign line equals
\[
 \frac1{1+q}\left(
       \frac{1-q\beta/\alpha}{1-\beta/\alpha}\alpha^m+
       \frac{1-q\alpha/\beta}{1-\alpha/\beta}\beta^m\right)
\]
by~\eqref{eq:sym}.

The first term grows exponentially, contradicting
Lemma~\ref{lem:reg} and weak containment in the regular representation.
Interchanging the entries excludes $|\beta|>1$ as well.
For $|\alpha|=|\beta|=1$ the orbit polynomial argument
of Section~\ref{sec:cancel} gives polynomial growth on the fixed space
even when $\alpha=\beta$. More explicitly the roots of every
translation recurrence have modulus one, so the generating series
bound in Section~\ref{sec:cancel} applies. Use~\eqref{eq:peel} and
Lemma~\ref{lem:one}. This proves the last assertion.
\end{proof}

In particular~\eqref{eq:tree} implies
$|\alpha|=|\beta|=1$ at the specified finite place for all unramified
unitary cuspidal data of $\GL_2$. Blomer and Brumley
\cite[Definition 1, p.~582 and Theorem 1, p.~583]{BB}
give $|\log_q|\alpha||,|\log_q|\beta||\le7/64$ over number fields.
Their exponents are those of the tempered inducing factors, which
in this spherical case are characters.
Lemma~\ref{lem:quartic} below gives the estimate using a modified
character average. The numerical bound alone does not imply
$|\alpha|=|\beta|=1$.

\subsection{The converse and the optimal product exponent}\label{sub:generic12-1}

\sectionopening{In this subsection, we prove a converse to the implication of
Section~\ref{sec:interval} and determine the least possible exponent in the
fourfold product estimate.}

\begin{lemma}\label{lem:gapI}
For the local Chevalley models here and any continuous unitary
action, every $I$-fixed class in its Hilbert sequence quotient has
representatives fixed by $I$. A sign class has sign representatives.
\end{lemma}
\begin{proof}
There is nothing to prove for rank zero. Write $p$ for the
residue characteristic. Choose a finite symmetric
set $\Omega\subset G(E)\cap I$ containing the identity whose local
closure after generation is $I$. For each positive root take
parameters in $E$ lifting a basis of $\OO/p\OO$ over $\mathbb F_p$,
and for each negative root do the same for $\fp/p\fp$. Their integral
additive spans are dense in the respective ideals by successive
approximation.

For the simple coroots also take lifts of the residue
units. The root groups already give the principal units on each
simple coroot by the rank-one formula
\[
 \begin{pmatrix}1&x\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\y&1\end{pmatrix}
 =
 \begin{pmatrix}1&0\\y/(1+xy)&1\end{pmatrix}
 \diag(1+xy,(1+xy)^{-1})
 \begin{pmatrix}1&x/(1+xy)\\0&1\end{pmatrix}
\]
with $x=1$, $y\in\fp$. The simple coroots are a basis, so the
Iwahori factorization \cite{IM65} proves the claim. The Zariski closure of the
generated group contains each root group by infinitude in a
one-dimensional additive group. Thus it is the full semisimple
group by Section~\ref{sec:model}.

Apply Salehi Golsefidy \cite[Theorem 1, p.~2]{SG} to this finite
symmetric subset of invertible matrices over the number field $E$.
We use only the fixed completion with compact closure $I$. The
probability average $\mu_\Omega$ on $L^2(I)$ has norm $a<1$
on the orthogonal complement of constants. In any continuous
unitary action $\sigma$ the map $x\mapsto[g\mapsto\sigma(g^{-1})x]$
is an isometric intertwiner into vector-valued left translation
with probability Haar and has mean $P_I x$. Apply the scalar
bound in each coordinate. Then
\[
       (1-a)\norm{x-P_I x}\le\norm{x-\sigma(\mu_\Omega)x}.
\]
For a representing sequence of an $I$-fixed class the right side
tends to zero along the ultrafilter by finiteness of $\Omega$.
Replace by the $I$-averages. On these vectors the finite sign
projector is a finite combination of translates, so applying it
also preserves a sign class. No uniform spectral gap across our
choices of local groups is needed.
\end{proof}

\begin{cor}\label{cor:deepiff}
For a given Chevalley type, if Problem~\ref{prob} holds over all
number fields at all finite places, then Hypothesis~\ref{hyp:deep}
holds even without the dimension restriction or either threshold.
For $S_n$, $n\ge2$, Hypothesis~\ref{hyp:deep} with the original thresholds
and dimension restriction is equivalent to condition \textup{(iii)}
of Theorem~\ref{th:cusp} over all number fields and finite places.
Even the restricted conditions in Lemma~\ref{lem:dim} suffice for this
equivalence.
\end{cor}
\begin{proof}
Use the uniform constants in Theorem~\ref{th:criterion}, absorb the
polynomial in the length into the constant for the given element,
and pass to the sequence quotient by Lemma~\ref{lem:gapI}.

For the reverse implication
use sign ascent for $S_n$, proved in Theorem~\ref{th:list}, and the
proof of Theorem~\ref{th:slow},
then Theorem~\ref{th:cusp}. For $n=2$ the same proofs by field
extensions and cancellation apply if the two hypotheses are made
directly for $S_2$. Alternatively, the reduction in
Section~\ref{sec:split} requires them only in higher rank.
\end{proof}

\begin{theorem}[Sharp product exponent]\label{th:sharp}
For a connected Chevalley diagram of positive rank, each of
Hypotheses~\ref{hyp:gap} and~\ref{hyp:single} requires $M\ge4|\Phi^+|$.
If Problem~\ref{prob} holds for the group over
every number field at every finite place, both hold
with $M=4|\Phi^+|$. For connected diagrams of rank at least two, in
the presence of sign ascent, the existence of any such exponent is
therefore equivalent to the automorphic assertion, and the least
possible exponent, if it exists, is $4|\Phi^+|$.

This uses
Theorem~\ref{th:slow}, which is stated for groups without components
of type $A_1$. In rank one we impose the corresponding hypotheses
directly, as in the proof of
Corollary~\ref{cor:deepiff}.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:singleomit} it suffices for necessity to use
Hypothesis~\ref{hyp:single}. Take $w=z=z^{-1}$ and
$B=B_{\max}$ from Lemma~\ref{lem:zero}. The proof
of~\eqref{eq:filled} uses only that this value occurs on the
Hecke span of sign. Thus every value in $[0,B_{\max}^4]$
occurs at length $J$, including $(0,4Q^{4|\Phi^+|})$.
For fixed $p$ there are arbitrarily large attainable cardinalities
with arbitrarily large ramification at each such cardinality,
independently of sign ascent. For example lift a monic irreducible
polynomial of degree $m$ over $\mathbb F_p$ to $\Z$ for the
unramified step, then adjoin an $e$-th root of $p$, Eisenstein
at that place. Thus a smaller $M$ is impossible.

Conversely suppose the stated automorphic temperedness. In the
ordinary quotient action take the closed subspace generated by
all sign vectors. It is weakly contained in the regular action.
Indeed each cyclic sign subrepresentation has this property by
Theorem~\ref{th:criterion} and Lemma~\ref{lem:one}. Take a maximal
orthogonal family of them. Projection of any sign vector on the
orthogonal complement is again sign and therefore zero. Finite
orthogonal sums preserve the coefficient approximation and the
general sum follows by norm approximation.

On this subspace $\norm{C_x}\le c_x Q^{|\Phi^+|/2}$ by
\eqref{eq:sharp} and triangularity, with $c_x$ independent of the
field. On the product quotient the sign projector is the tensor
product of four sign projectors. Thus on the tensor product of the
four generated subspaces, $C_{(y,y)} C_{(y,y)}^*$ has norm at most
$c_y' Q^{4|\Phi^+|}$. By Lemma~\ref{lem:gapI} every sign class for
the product is represented there. The same holds for every $U_j$
by the finite sums defining the words. Hence no larger eigenvalue
occurs. The final assertion follows by Proposition~\ref{prop:singleomit}
and Theorem~\ref{th:slow}. The arguments also apply in rank one
when the two hypotheses are imposed in that rank.
\end{proof}

\begin{cor}\label{cor:twoexp}
For the single omissions on $G^m$ in
Corollaries~\ref{cor:twoomit} and~\ref{cor:triple}, $m=2,3$,
the corresponding necessary exponent is $m|\Phi^+|$, attained
if the automorphic assertion holds. For connected diagrams of rank at
least two, in the presence of sign ascent (Hypothesis~\ref{hyp:asc}) either
omission for some exponent is equivalent to that
assertion over all fields and places.
\end{cor}
\begin{proof}
Take $w=z$ and use the respective intervals with $B>Q^{l_0}$.
Conversely the proof of Theorem~\ref{th:sharp} with $m$ factors
gives a norm bound by $c_y' Q^{ml_0}$, and we omit twice that
bound. The reverse implications under ascent use the two
corollaries and Theorem~\ref{th:slow}.
\end{proof}

\subsection{The exact product interval at a fixed place}\label{sec:rangefixed}

\sectionopening{In this subsection, we compare the eigenvalues on the
fourfold quotient with the regular operator norm at a single place, without
passing up the tower of Section~\ref{sec:tower}.}

Fix a connected Chevalley diagram of positive rank and a pair
$(E,v)$. Use $z,j_0,j_*,B_{\max}$ from
Lemma~\ref{lem:zero}, and write $Q$ for the residue cardinality.
For $b\in\HH$ put $R_b=\|\lambda_L(b)\|$ and
\[
     P_b=(b^*b)\otimes(C_z C_z^*)\otimes
                          (b^*b)\otimes(C_z C_z^*).
\]
Write $\mathcal E_j(b)$ for the set of $t$ for which $P_b h=t h$
for some nonzero $h\in U_j$ on the fourfold quotient, and put
$\mathcal E(b)=\mathcal E_J(b)$ for $J=2(j_*+j_0)$.
We do not assume that $P_b$ preserves $U_j$.

\begin{theorem}\label{th:fixedbox}
For every $b$ nonnegative as a function one has
\[
              [0,R_b^4 B_{\max}^2]\subseteq\mathcal E(b).
\]
In particular this applies to $C_w$ for all affine $w$,
by the positivity theorem of Elias and Williamson used in
Subsection~\ref{subsec:small}. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item Problem~\ref{prob} holds at this place.
 \item Equality holds in the displayed inclusion for every
       nonnegative $b\in\HH$.
 \item For each of the positive integral multiples $\nu_i$
       of the fundamental coweights fixed after
       Lemma~\ref{lem:reg}, there is an unbounded set of
       positive integers $n$ for which $\mathcal E(b)$ has no
       element above $R_b^4 B_{\max}^2$ for
       $b=N_{t_{n\nu_i}}$.
\end{enumerate}
\end{theorem}
\begin{proof}
We first show that the Hecke span of the sign vectors contains
the entire representation of Lemma~\ref{lem:zero} at $\chi=1$.

Take $f=\prod_{\gamma\in\Psi^+}(1-X^{-\gamma})$. At the
identity this has order at least $l_0$. Each $L_s$ lowers
order by at most one, since the difference in its formula
is divisible by $1-X^{-\alpha_s^\vee}$, which has a
nonzero linear term. As $T_a h_1=Q^{\ell(a)/2}h_a$,
\[
 \ip{h_a}{\Theta(f)h^-}
       =Q^{-\ell(a)/2}(L_{a^{-1}}f)(1)=0
                            \qquad(\ell(a)<l_0).
\]
For the remaining coefficient use~\eqref{eq:boxmixed}.
The denominator identity gives
$a f=\det(a)X^{\varrho-a\varrho} f$, so
\[
       (L_{w_0}f)(1)=\sum_a(L_a f)(1)
                              = |W|(Q-1)^{l_0}\ne0 .
\]
Hence $h_{w_0}$ is in the Hecke span. Since
$N_{w_0}h_1=h_{w_0}$ and $N_{w_0}$ is invertible,
this span contains all $h_a$. Lemma~\ref{lem:signspan}
puts them in $U_{j_*}$.

For nonnegative $b$ the norm of $b$ in this representation is
precisely $R_b$. Indeed, at $\chi=1$ the matrices agree with those
of the compact model of Lemma~\ref{lem:reg}, matching $u$
with $a=u^{-1}$. For a wall $(\beta,j)$ the diagonal
term occurs exactly for $u^{-1}\beta<0$, by evaluating
the affine function far out in the antidominant cone.
The off-diagonal term has coefficient one. The weighted
kernel estimate of that lemma applies to every
convolution power of $b^*b$, since all those kernels
are nonnegative and symmetric. It bounds $R_b$ by the
compact model norm after taking roots.

The reverse inequality
follows by approximation in the regular representation as in
Proposition~\ref{prop:boxnorm}. Consequently, in the sequence
quotient $b^*b$ has an eigenvector in $U_{j_*}$ with eigenvalue
$R_b^2$. Tensor two
copies with the two auxiliary vectors of Lemma~\ref{lem:zero}
by Lemma~\ref{lem:tensoroccur}, as in
Proposition~\ref{prop:singleomit}. This proves the
inclusion, also when $b=0$.

Under \textup{(i)} the proof of Theorem~\ref{th:sharp}
at the one place bounds the norm on the closed subspace
generated by sign by the regular norm. In particular
$b^*b$ has norm at most $R_b^2$ there and $C_z C_z^*$
at most $B_{\max}$ by Proposition~\ref{prop:boxnorm}.
The same tensor argument and Lemma~\ref{lem:gapI} bound
every eigenvalue in $\mathcal E(b)$ by $R_b^4 B_{\max}^2$.
All are nonnegative. Thus \textup{(ii)} holds and implies
\textup{(iii)}.

Suppose \textup{(iii)}. Twist a representation as in
Problem~\ref{prob} by Lemma~\ref{lem:sign}, obtaining an
irreducible $\sigma\prec\rho$ with unit sign vector $y$.
By Lemma~\ref{lem:oneapprox} a sequence of unit
$I$-fixed vectors in the quotient has diagonals tending
to that of $y$ on compact sets. Use the first $n$ double
cosets in an enumeration and error $1/n$. The class of
this sequence has the same Gram matrices on all translates
as $y$, so there is an isometric intertwiner on its
algebraic cyclic span sending $y$ to that class.
This carries $\HH y=H_\sigma^I$ into $U_{j_*}$, by finite
coset sums.

The equality and finite dimensionality follow
from Lemma~\ref{lem:smooth}. Thus the top eigenvalue
$\|\sigma(b)\|^2$ of $b^*b$ on this space occurs there
for the nonzero translation operators of \textup{(iii)}.
Putting the endpoint $B_{\max}$ in both auxiliary factors
gives
\[
         \|\sigma(b)\|^4 B_{\max}^2\in\mathcal E(b).
\]
It follows that along each prescribed unbounded set
\[
       \|\sigma(\Theta_{\nu_i})^n\|
         \le R_{N_{t_{n\nu_i}}}
         \le (1+n\ell(t_{\nu_i}))^{l_0} Q^{l_0/2}.
\]
Every eigenvalue therefore has modulus at most one.
Jordan form bounds all powers polynomially, including
those outside the prescribed set. The decomposition
after Lemma~\ref{lem:reg} and~\eqref{eq:peel} give the
polynomial estimate on the one vector $y$. Apply
Lemma~\ref{lem:one} and undo the twist.
\end{proof}

Condition \textup{(iii)} bounds every eigenvalue for the indicated
translations. In Section~\ref{sec:interval} it suffices that one
value be omitted for each $C_w$ when the residue cardinality and
ramification index exceed the specified thresholds.

\subsection{Attainment of the spectral suprema}\label{sub:generic12-3}

\sectionopening{In this subsection, we determine the eigenvalues that occur
in the product of finite-dimensional Hecke modules from Lemma~\ref{lem:norm}.
In particular, we distinguish a supremum from an attained eigenvalue.}

We retain the same group and place and use~\eqref{eq:support}
also in rank one. The spectral arguments in
Lemma~\ref{lem:norm} and the dimension proof in
Lemma~\ref{lem:dim} use only the finite Weyl group and
the Bernstein presentation \cite{Lu89}, \cite{HKP}, independently of the
rank hypothesis for the arithmetic ascent.

Write $\mathcal V$ for the
closed invariant subspace of the ordinary quotient action
generated by sign. For $b\in\HH$ write
$S_b=\|\rho(b)|_{\mathcal V}\|$, and abbreviate
$S_{C_z}$ to $S_z$. Each $\chi\in\Sigma(G,E,v)$ gives a
unit sign vector $y_\chi$ in the sequence quotient from
Lemma~\ref{lem:norm}. Put
\[
       M_\chi=\HH y_\chi,\qquad
       A_b=\bigcup_{\chi\in\Sigma(G,E,v)}
                    \operatorname{Spec}(b^*b|_{M_\chi}).
\]
These are eigenvalues on finite-dimensional spaces:
the proof of Lemma~\ref{lem:dim} gives
$\dim M_\chi\le |W|$ independently of any Hecke bound.

The unitary equivalence class of $M_\chi$ is independent of the
choice of $y_\chi$. The Gram
entries between $a y_\chi$ and $a' y_\chi$ are the values
of $\sg a^*a'\sg$ at $\chi$ by~\eqref{eq:signpoly}.
Every such module is in $U_{|W|-1}$. The spans from its
generator by words of increasing length in the $B_s$
start with dimension one and increase strictly until
stabilization, since the affine simple generators
generate the algebra here.

\begin{theorem}\label{th:exactproducts}
One has $\sup A_b=S_b^2$ for every $b\in\HH$.
For $d\ge1$ and any $b_1,\ldots,b_d\in\HH$ let
$P=\bigotimes_{u=1}^d b_u^*b_u$. On the $d$-fold
quotient consider eigenvalues of $P$ in the sequence
action with eigenvectors in $U_j$. For every $j$ they
belong to the set
\[
       A_{b_1}\cdots A_{b_d}
         =\{t_1\cdots t_d:t_u\in A_{b_u}\}.
\]
For $j\ge d(|W|-1)$ this is the exact set of those
eigenvalues. No closure is taken.
\end{theorem}
\begin{proof}
Put $H_-=V_-(\rho)$; $H_-\ne0$ by the construction
of the sign vectors in Lemma~\ref{lem:zero}.
Let $\mathscr A$ be the image on $H_-$ of
$\sg\HH\sg$, a countably spanned commutative unital
$*$-algebra. On $H_-^{\otimes d}$ use the algebra
$\mathscr A_d$ generated by its $d$ copies. The product
quotient has this sign space in the ordinary action
since the sign projector is the tensor product.

For any $r\ge1$ consider the states of
$\operatorname{Mat}_r(\mathscr A_d)$ with the order
in its action on $(H_-^{\otimes d})^r$: linear
functionals $\tau$ with $\tau(1)=1$ and $\tau(T)\ge0$
for $T\ge0$. Then $|\tau(T)|\le\norm T$: first use the
two order bounds for self-adjoint elements, then
take real parts after multiplication by a phase.
The states form a compact convex set in the topology
of pointwise convergence, since the algebra is
countably spanned and all linear identities and
order conditions are closed on the product of the
corresponding disks. Every nonempty closed face has
an extreme point of the whole set by the successive
maximization argument in Theorem~\ref{th:criterion}.

For an extreme state $\tau$ and a central self-adjoint
contraction $D$, the functionals
$T\mapsto\tau((1\pm D)T)$ are positive because the
factors commute for positive $T$. A positive functional
of mass zero is zero by the same order bounds.
Normalizing the nonzero functionals and using their
sum $2\tau$ gives
$\tau(DT)=\tau(D)\tau(T)$. By linearity and scaling
this holds for all central $D$. Consequently on
scalar matrices from $\mathscr A_d$ we have a character,
and on each copy of $\mathscr A$ its restriction is
evaluation at some $\chi_u\in\Sigma(G,E,v)$. Indeed
compose with $R^W\to\mathscr A$, use the norm bound
on this copy for~\eqref{eq:support} and lift the
character by the orbit polynomial argument of
Lemma~\ref{lem:norm}.

Thus $\tau$ evaluates entries
at $(\chi_1,\ldots,\chi_d)$ followed by a state on
the constant matrices. The latter is a convex
combination of unit vector states by diagonalizing
its positive matrix of trace one. These assertions
involve no inverse for a matrix of Gram entries.

To prove the norm statement first note that $M_\chi$
is represented by sequences in $\mathcal V$ by its
construction, so $\sup A_b\le S_b^2$. For $0\le c<S_b$
take $h=\sum_{i=1}^r \rho(a_i)\xi_i$, with $a_i\in\HH$
and $\xi_i\in H_-$, such that $\|\rho(b)h\|>c\|h\|$.
Indeed $\rho(b)$ factors through $I$-averaging, and
averaging translates of sign vectors gives this dense
span in $\mathcal V^I$. For $d=1$ the matrix
\[
       \big(\sg a_i^*(b^*b-c^2\one_I)a_j\sg\big)_{ij}
\]
therefore has a strictly positive state value, using
the normalized tuple $(\xi_i)_i$. An extreme maximizing
state has positive value too. Evaluating as above gives
a vector $\sum_i u_i a_i y_\chi$ on which the norm
ratio exceeds $c$, since one unit vector $u$ in the
finite state decomposition gives a strictly positive
value. This proves $\sup A_b=S_b^2$, including $S_b=0$
by nonemptiness. No gap estimate on $I$ entered this
calculation.

For the eigenvalue assertion let
$0\ne h=\sum_i a_i\xi_i$ in $U_j$ satisfy $Ph=t h$,
where $a_i\in\HH^{\otimes d}$ and the $\xi_i$ are
sign classes. Write $e=\sg^{\otimes d}$ and form
two positive matrices in $\operatorname{Mat}_r(\mathscr A_d)$,
\[
   G=(e a_i^*a_j e)_{ij},\qquad
   F=\big(e\,((P-t)a_i)^*((P-t)a_j)e\big)_{ij}.
\]
Here $t$ multiplies the Hecke identity. By
Lemma~\ref{lem:gapI} take representatives of the
$\xi_i$ in the ordinary product sign space. Normalizing
the tuple in the sequence quotient gives a state
by the ultralimit of the forms divided by the limiting
total squared norm. This state is zero on $F$ and
positive on $G$.

The condition of being zero on $F$
defines a closed face by positivity. Within it maximize
the value on $G$ and take an extreme state. For the
resulting tuple of characters let
$y=y_{\chi_1}\otimes\cdots\otimes y_{\chi_d}$.
The two evaluated matrices are the Gram matrices of
$a_i y$ and of $(P-t)a_i y$. Each unit vector contributing
with positive weight to the finite state has zero form
for the second matrix. Some such vector has strictly
positive form for the first. It supplies an actual
nonzero $t$-eigenvector in $\bigotimes_u M_{\chi_u}$.
The eigenvalues of this tensor product of positive
operators are the products claimed. Conversely any
such product occurs by tensoring the corresponding
vectors, as in Proposition~\ref{prop:gap}. The length
bound follows from $M_\chi\subset U_{|W|-1}$.
\end{proof}

\begin{cor}\label{prop:ordinarynorm}
Without assuming Problem~\ref{prob} one has for every $b$
\begin{equation}\label{eq:ordinaryrange}
 [0,S_b^4 S_z^2 B_{\max})\ \subseteq\
 \mathcal E(b)=A_b A_{C_z^*} A_b A_{C_z^*}
              \ \subseteq\ [0,S_b^4 S_z^4].
\end{equation}
In fact $\sup\mathcal E(b)=S_b^4 S_z^4$. In particular, if
$t>0$ and $t\notin\mathcal E(b)$, then
$S_b\le t^{1/4}/\sqrt{B_{\max}}$ on the whole
ordinary subspace $\mathcal V$.
\end{cor}
\begin{proof}
The set $\mathcal F$ contains $(|W|-1)\delta$ by its
definition in Section~\ref{sec:cancel}.

The strictly
dominant coroot-lattice element $\delta$ has
$\ell(t_\delta)\ge2$. In rank at least two use the
simple pairings, and in rank one the single pairing
is a positive even integer. Thus
$J\ge 2j_*\ge4(|W|-1)$. Theorem~\ref{th:exactproducts}
gives the equality of sets and the supremum since
$S_{C_z^*}=S_z$. It also gives
$[0,B_{\max}]\subseteq A_{C_z^*}$ by applying the
one-factor necessity to Lemma~\ref{lem:zero}. Hence
$S_z^2\ge B_{\max}$. Take two elements of $A_b$
and one of $A_{C_z^*}$ arbitrarily close to their
respective suprema, and vary the last factor over
$[0,B_{\max}]$. This proves the left inclusion and hence the
bound on $S_b$ when $t$ is omitted.
\end{proof}

Thus Hypothesis~\ref{hyp:single} bounds
$\rho(C_w)$ on $\mathcal V$ by
$(c/4)^{1/4}Q^{M/4-l_0/2}$ for full $w$. This
deduction for the ordinary action has no restriction
on cyclic dimension. The forward argument of
Proposition~\ref{prop:singleomit} treats the
pointwise fixed classes directly.

Condition \textup{(iii)} in Theorem~\ref{th:fixedbox} can be
weakened. For each $\nu_i$ it suffices that along some unbounded
sequence of $n$ there exist $t_n$ with
\[
       t_n\notin\mathcal E(N_{t_{n\nu_i}}),\qquad
              t_n>0,\qquad\limsup_n t_n^{1/n}\le1 .
\]
Indeed in the proof of that theorem we may vary one
auxiliary eigenvalue from zero to $B_{\max}$. Thus
the interval up to $\|\sigma(\Theta_{\nu_i})^n\|^4
B_{\max}^2$ is present, and the missing value bounds
this expression from above. Taking $n$-th roots
still bounds every eigenvalue in modulus by one.
Conversely under Problem~\ref{prob} the exact interval
for these translations has polynomially bounded right
endpoint by Lemma~\ref{lem:reg}. Adding one to this
endpoint supplies the required omissions.

\begin{remark}[A missing upper endpoint]\label{rem:missingendpoint}
In type $A_1$ write $p=e_+$ for the finite trivial
projection and $p'$ for the trivial projection at
the other affine panel. In the two-dimensional representation of
Lemma~\ref{lem:interval}, in order $1,s$ with $s$
finite, these projections are onto the lines
\[
             (1,\sqrt Q),\qquad(\sqrt Q,\zeta),
             \qquad |\zeta|=1 .
\]
Indeed, the affine generator interchanges the indices with
opposite phases from a primitive translation, and its diagonal
term occurs at index one. On the first line
$X=p p'p$ therefore acts by
\[
        c=\frac{Q|1+\zeta|^2}{(1+Q)^2},
       \qquad 0\le c\le 1/\eta,\qquad
             \eta=\frac{(1+Q)^2}{4Q}>1 .
\]
For $\zeta\ne-1$ the two lines are distinct and
nonorthogonal. Applying $p'$ to the sign line
$\ker p$ and subtracting the sign component
produces a nonzero vector in the first line.
Thus $U_1$ contains this two-dimensional space.

This also shows that the word length of
Theorem~\ref{th:exactproducts} is sharp in rank
one. Take $b_1=\cdots=b_d=p$. The projection
$p^{\otimes d}$ kills $U_{d-1}$. Every word of
length below $d$ leaves a factor untouched, and
the corresponding $p$ kills the initial sign
vector there. This holds for the whole product
sign space by the projection identity, including
vectors which are not simple tensors. The
eigenvalue one occurs in $U_d$ by tensoring
$d$ first lines.

In a finite sign module $M_\chi$ no nonzero
vector $u$ can satisfy $pu=u$ and $p'u=0$.
Its line would reduce the algebra generated by
the two projections and be orthogonal to the
cyclic sign vector in $\ker p$. Thus zero is
absent from the spectrum of $X$ on $pM_\chi$
since $\ip{u}{Xu}=\|p'u\|^2$ there.
Thus $p-X$ is a positive operator with coefficients of both signs.
Its squared norm is one, approached as $\zeta\to-1$, but
$1\notin A_{p-X}$.

For an exact interval choose an integer $N>2\eta$
and put
\[
          b=(p-X)^N(p-\eta X)^2 .
\]
It kills $\ker p$. On $pM_\chi$ its eigenvalues
for the various eigenvalues $c$ of the positive
contraction $X$ satisfy
\[
   0\le (1-c)^N(1-\eta c)^2
              \le e^{-(N-2\eta)c}<1.
\]
The representations with $\zeta\ne-1$ give the entire
range $0<c\le1/\eta$. The displayed expression
is continuous there, equals zero at $1/\eta$
and tends to one at zero. By the one-factor
assertion of Theorem~\ref{th:exactproducts} its
squares belong to $A_b$. Hence
\[
        A_b=[0,1),\qquad S_b=1,\qquad
        \mathcal E_j(b)=[0,S_z^4)\quad(j\ge4).
\]
Indeed for $0<t<S_z^4$ choose $a\in A_{C_z^*}$
with $a>\sqrt t$ and take $\sqrt t/a$ in each
$b$-factor. The top would require one in both.
These conclusions use no upper bound on the
automorphic spectrum.
\end{remark}

\subsection{Comparison for complex Hecke functions}\label{sub:generic12-4}

\sectionopening{In this subsection, we extend the comparison in
Subsection~\ref{sec:rangefixed} to complex Hecke functions by restricting the
regular representation to the subspace generated by the sign space.}

In the definitions of $\Sigma,A_b,\mathcal E_j(b)$
replace the adelic action by the regular action
of $L$, and use the regular action of $L^4$ in
the product. Indicate these objects by a superscript
$\mathrm{reg}$. Denote by $R^-_b$ the norm on the
closed invariant subspace of the regular action
generated by finite sign vectors. Thus $R^-_b\le R_b$.

\begin{prop}\label{prop:regsignproducts}
One always has, at the fixed place,
\[
 \Sigma^{\rm reg}\subseteq\Sigma,\qquad
 A_b^{\rm reg}\subseteq A_b,\qquad
 \mathcal E_j^{\rm reg}(b)\subseteq\mathcal E_j(b)
                    \quad (b\in\HH,\ j\ge0).
\]
Problem~\ref{prob} at this place is equivalent to
equality in all of these inclusions. Equality of the
last sets alone for all $b$ and one $j\ge4(|W|-1)$
suffices. In this range $\mathcal E_j^{\rm reg}(b)$
is the interval from zero to $(R^-_b)^4 B_{\max}^2$,
with its upper endpoint included precisely when
$(R^-_b)^2\in A_b^{\rm reg}$.
\end{prop}
\begin{proof}
First $\|\lambda_L(a)\|\le\|\rho(a)\|$ for every
$a\in\HH$.

Take any finite linear combination of
coset indicators $\one_{Ig}$ in $L^2(L)$, a dense
class in the left $I$-fixed subspace through which
the convolution factors. Choose a compact open
subgroup $J'\subseteq I$ fixing this combination on
the right, by intersecting with the corresponding
$g^{-1}Ig$. The vector is a finite linear combination
of the normalized indicators of $g'J'$. These cosets and their
translates by $\supp a$ form a finite set by compactness of
$\supp a$ and openness of $J'$.

By the first paragraph of
Lemma~\ref{lem:interval} with $J'$ in place of $I$, their
normalized indicators correspond to orthonormal translates of
a single $J'$-fixed vector. On the chosen linear combination this
isometry intertwines each translation occurring in the convolution.
It therefore preserves the norms of the vector and of its image
under convolution by $a$, proving the inequality.

Apply this comparison to $a=\Theta(f)\sg$ for
$f\in R^W$ in~\eqref{eq:support}. This gives the
first inclusion. For a character on both sides
the based modules have the same Gram entries, so
the second follows. For the third, the proof of
Theorem~\ref{th:exactproducts} works also for the
regular action, whose sign space contains the
nonzero vector $\sg$.

Its matrix argument carries any
eigenvector in $U_j$ into a tensor of finite modules
as a sum of the same words applied to their joint
sign vector, with possibly changed scalar coefficients.
Take those same words and new coefficients on the
other side. Their Gram entries, also after application
of $P_b-t$, agree. The tensor of sign vectors is
realized by tensoring the representing sequences
at the same index. Thus the word bound remains $j$,
even when the full modules require more words.

Under Problem~\ref{prob}, the proof of
Theorem~\ref{th:sharp} gives $S_a\le R_a$ for all $a$.
For $a=\Theta(f)\sg$ the left side is the full
ordinary quotient norm. Thus the first inclusion is
equality and the argument reverses to give all the
others. Conversely equality of the last sets for one
$j\ge4(|W|-1)$ gives the upper bound in the third condition
of Theorem~\ref{th:fixedbox}, since both product sets
are independent of the length from this point on
and regular norms give that upper bound.

Finally $A^{\rm reg}_{C_z^*}=[0,B_{\max}]$ by
the regular representations constructed in Lemma~\ref{lem:zero} and the
upper bound of Proposition~\ref{prop:boxnorm}.
Take the products of two such intervals and two
copies of $A_b^{\rm reg}$ with supremum $(R_b^-)^2$.
Every positive value strictly below the stated
endpoint is obtained by taking two values sufficiently
near the supremum and varying one auxiliary factor.
Zero always occurs. Attaining a positive endpoint
requires each factor to attain its supremum, and
when $R_b^-=0$ the set is just $\{0\}$.
\end{proof}

\begin{example}[The two regular norms can differ]\label{ex:signCtwo}
In type $C_2$ take simple roots $e_1-e_2,2e_2$
and highest root $2e_1$. The affine wall of type
zero is $x_1=-1/2$, the finite walls $x_1=x_2$
and $x_2=0$ have types one and two. Write $N_i$
for the respective normalized generators and take
\[
       \varepsilon_0=\varepsilon_1=-Q^{-1/2},
                         \qquad \varepsilon_2=Q^{1/2}.
\]
For a reduced expression of $w$ write $\varepsilon_w$
for the product of these numbers. The number $k_2(w)$
of type two letters counts the integral coordinate walls
separating the alcoves.

Indeed their orbit under signed
permutations and integer translations consists of just
these walls, whereas the orbit of type zero consists of
strict half-integer coordinate walls. A minimal gallery
crosses each separating wall once. This proves independence
of the expression, including the sign. For $w=t_m a$
with $a\in W$, $m\in\Z^2$, put $M=\max_i|m_i|$ and
$D=|m_1|+|m_2|$. Counting gives
\[
       k_2(t_m)=D,\qquad
       \ell(t_m)=2D+|m_1+m_2|+|m_1-m_2|=2D+2M .
\]
In fact
\[
      |\varepsilon_w|=Q^{k_2(w)-\ell(w)/2}\le Q^{1-M},
              \qquad \ell(w)\le6M+4 .
\]
For the length use $\ell(a)\le4$.

For the first
bound take $y$ of the form $y=a x$ for $-1/2<x_1<x_2<0$.
Write $\delta_i,\delta_\pm$ for the indicators of
$y_i>0$ and $y_1\pm y_2>0$, respectively.
The counts for integral and half-integral coordinate
walls and for the two diagonal directions give
\[
 \begin{aligned}
   2k_2(w)-\ell(w)+2M
     ={}&\sum_{i=1}^2(2|m_i+\delta_i|-|2m_i+\delta_i|)\\
        &+\sum_{\pm}(|m_1\pm m_2|-|m_1\pm m_2+\delta_\pm|).
 \end{aligned}
\]
Indeed the four positive roots and the two
coordinates start in $(-1,0)$, so each crossing
count is the absolute difference of two floors.
Each of the four summands is an integer $\le1$.

If both coordinate terms equal one then $y_i>0$
and $m_i\ge0$ for both $i$, so the plus term is
$-1$. If both diagonal terms equal one, then
$y_1>|y_2|$ and $m_1<-|m_2|$, so the first
coordinate term is $-1$. Thus the sum is at most
two in every case. Also
$\varepsilon_{w^{-1}}=\varepsilon_w$ by reversal,
and $w^{-1}=t_{-a^{-1}m}a^{-1}$ has the same $M$.

Consequently $\zeta=\sum_w\varepsilon_w N_w$ is
a nonzero regular $L^2$-vector, by orthonormality,
and $D_\varepsilon=\sum_w\varepsilon_w\lambda_L(N_w)$
converges absolutely in operator norm by~\eqref{eq:sharp}.
In fact there are $64M$ terms for each $M>0$.
Pairing a shorter element and its longer neighbour
in the left multiplication formula, and using
$\varepsilon_i^2=1+(Q^{1/2}-Q^{-1/2})\varepsilon_i$,
gives $\lambda_L(N_i)\zeta=\varepsilon_i\zeta$.
The same calculation on both sides of $D_\varepsilon$
makes multiplication by each $\lambda_L(N_i)$ on
either side scalar of value $\varepsilon_i$.
In particular $D_\varepsilon$ kills finite sign vectors
by the type two relation, and hence every Hecke
translate of them by the right relations. It kills
the full closed subspace they generate, since it
factors through $I$-averaging and averaged group
translates are Hecke translates.

Set $S=\sum_w\varepsilon_w^2$.
The series $D_\varepsilon$ is self-adjoint by
reversal. Its range consists of joint eigenvectors
and it acts on every such vector in $L^2(L)^I$
by $S$. Thus $D_\varepsilon/S$ is their orthogonal
projection. Its diagonal at $\one_I$ is $1/S$
since $D_\varepsilon\one_I=\zeta$. In fact
\[
 \frac1S=\frac{Q(Q-1)^2}{2(Q+1)^2(Q^2+1)}.
\]
To see this, for $J\subsetneq\{0,1,2\}$ write
$W_J$ for the finite parabolic group and $w_J$
for its longest element. In each right coset
$uW_J$ take $u$ shortest.

The weights on that
coset are $\varepsilon_u^2\varepsilon_a^2$
for $a\in W_J$, by length additivity, and just
$uw_J$ has right descent set containing $J$.
These facts also follow by looking at the alcoves
around the corresponding face. From the base
alcove the walls through the face contribute the
finite lengths and the other separating walls
are common to the coset. No alcove has all three
descents since the base point cannot lie strictly
outside all three of its sides. Only the base
alcove has no descents. Inclusion and exclusion give
\[
 \begin{aligned}
  \frac1S
     &=\sum_{J\subsetneq\{0,1,2\}}(-1)^{|J|}
         \frac{\varepsilon_{w_J}^2}
                   {\sum_{a\in W_J}\varepsilon_a^2}\\
     &=1-\frac{Q+2}{Q+1}
            +\frac1{(Q+1)^2(Q^2+1)}
            +\frac{3Q}{2(Q+1)^2}.
 \end{aligned}
\]
Indeed for either pair of order four with
generator weights $x,y$, the finite denominator is
$(1+x)(1+y)(1+xy)$ by listing alternating words.
For the commuting pair it is $(1+x)(1+y)$.
Here the three weights are $Q^{-1},Q^{-1},Q$.

Take the self-adjoint test element
$b=\sum_{M\le100}\varepsilon_w N_w$.
Its eigenvalue on $\zeta$ is the corresponding sum of
squares, at least one. On the other hand
\[
  R^-_b\le\|\lambda_L(b)-D_\varepsilon\|
       \le64\sum_{M\ge101} M(6M+5)^4Q^{3-M}<2^{-43}.
\]
Indeed replace $Q$ by two. The first term is less
than $2^{-45}$ since $101<2^7$, $611<2^{10}$, and
the ratio is at most $(1+1/101)^5/2<3/5$.
This proves $R^-_b<R_b$ independently of any
automorphic bound. In particular under
Problem~\ref{prob} even the open interval predicted
by using $R_b$ in place of $R^-_b$ would fail for
this test element, by Proposition~\ref{prop:regsignproducts}.

An element supported in length at most one also separates the norms.
Write $p_i=(1+T_i)/(1+Q)$, an orthogonal
projection, and take
\[
               c=\tfrac13\big((1-p_0)+(1-p_1)+p_2\big).
\]
This is a positive contraction whose coefficients on the double
cosets have both signs. The eigenvector $\zeta$ shows that its
regular norm is one.
If $R^-_c=1$, choose unit $I$-fixed vectors $\xi_n$
in the closed span generated by sign with
$\langle c\xi_n,\xi_n\rangle\to1$. This is possible
since $c$ acts through the $I$-projection and
$c^2\le c$. Then
\[
   \|p_0\xi_n\|^2+\|p_1\xi_n\|^2+\|(1-p_2)\xi_n\|^2
                   =3(1-\langle c\xi_n,\xi_n\rangle)\to0.
\]

Thus $(N_i-\varepsilon_i)\xi_n\to0$ for every $i$.
Replacing the generators successively from the right in any fixed
reduced expression gives $(N_w-\varepsilon_w)\xi_n\to0$,
since the operators on the left of each replacement
have fixed norm. Applying this to the finite test element $b$
contradicts its bound on these vectors. Hence $R^-_c<1$.
Length zero cannot separate the norms since the
regular sign space contains $\sg\ne0$.
\end{example}

\subsection{Growth along fundamental coweights}\label{sub:generic12-5}

\sectionopening{In this subsection, we express the growth exponent of
Proposition~\ref{prop:rate} in terms of the real exponents of the
square-integrable inducing factors.}

For $S_n$ take
$\nu_i=m_i(\one_{[1,i]}-(i/n)\one)$ with $m_i>0$ chosen so that
$\nu_i$ is integral. Here $\one$ denotes the all-ones vector and
$1\le i<n$. For each family in Theorem~\ref{th:list}, decompose
the local components of its cuspidal representations into the
factors $\delta_b|\det|^{s_b}$ of Section~\ref{sec:lin}.
Put $r_b=\deg\delta_b$, $t_b=-s_b$. Unitarity of each central
character gives $\sum_b r_b t_b=0$ separately for the factors
of each cuspidal representation.
Let $\vartheta_{n,p}=\sup|s_b|$ over these factors of unitary cuspidal
representations of degree at most $n$ with Iwahori invariants, over
all number fields and all places $v\mid p$.

\begin{prop}\label{prop:typerate}
For the exponent in Proposition~\ref{prop:rate} one has
\begin{align}
 \frac{a_p(\nu_i)}{m_i}
 &=\sup_{E,v\mid p,\,\mathrm{lists}}\;
 \max_{\substack{0\le k_b\le r_b,\ k_b\in\Z\\\sum_b k_b=i}}
 \sum_b\left(k_b t_b-\frac{k_b(r_b-k_b)}2\right), \label{eq:allocation}\\
 \max_{1\le i<n}\frac{a_p(\nu_i)}{m_i\min(i,n-i)}
 &=\vartheta_{n,p}. \label{eq:rates}
\end{align}
\end{prop}
\begin{proof}
Fix $E,v$ and put $T=\Theta_{\nu_i}$. By Lemma~\ref{lem:norm}, applied to $\sg (T^k)^*T^k\sg$,
$\norm{\rho^{S_n}_{E,v}(T^k\sg)}=\sup_\chi\norm{T^k\xi_\chi}$.

On $V_\chi=R\xi_\chi$ one has
\[
       \lim_{k\to\infty}\norm{T^k\xi_\chi}^{1/k}=r(T|_{V_\chi}).
\]
For the lower bound write an eigenvector of maximal modulus as
$\Theta(P)\xi_\chi$ and commute $\Theta(P)$ past $T^k$.
For the upper bound use the recurrence with the minimal polynomial
as in Section~\ref{sec:cancel}. After replacing norms and radii by
their maxima with one, we increase the bound by at most a polynomial in
$k$ with constants uniform at this place, since the orbit degree
and the short powers are bounded. Thus the logarithmic rate of
the supremum is the supremum of the positive logarithmic rates.
The constants here are uniform over $\chi$ and over lists, since the
operators have norm at most $\norm{\rho(T)}$ by~\eqref{eq:anylist} and
act on spaces of dimension at most $n!$.

Apply Theorem~\ref{th:list} to the invariant polynomial of the
same compressed square. Its value on a list is
$\norm{\Pi(T^k)y}^2$ for any unit sign vector of its local induction
$\Pi$, with the sum-zero translations evaluated on $G_n$-invariants
at Iwahori level. This induction is irreducible by Bernstein's
unitary induction theorem \cite{Ber84}, as stated in
\cite[Section 2.1, p.~4]{BH}, for an irreducible unitary representation
of a Levi in a nonarchimedean general linear group. Here the Levi
data are the original unitary cusp factors. Thus $y$ is Hecke
cyclic on $\Pi^{I_{G_n}}$, and cyclic there even for the commutative
general linear Bernstein algebra by finite sign and~\eqref{eq:bern}.

This algebra still commutes with $T$, and the orbit polynomial
degree is bounded by $n!$. The same norm argument shows that the
rate equals the supremum of the positive parts of the logarithms
of the spectral radii on these induced modules. This equality
also accounts for the weak limits.

For a unitary square-integrable factor $\delta_b$, the calculation
with minimal coset representatives gives Iwahori invariants and
a sign vector, since determinant twists are trivial on compact units.
The single-segment description
in \cite[Section 2.3.6, pp.~27--28 and Section 4.3.6, p.~45]{We}
gives support
$z q^{j-(r_b+1)/2}$, $1\le j\le r_b$, $|z|=1$.
In~\eqref{eq:sym} all denominators are nonzero and only the
increasing order of moduli survives. Every different order reverses
some consecutive levels, forcing a zero numerator. Its surviving
weight after normalization is one by testing the constant. Write
$\eta$ for the increasing tuple.

Then for a unit sign vector $y$,
$\ip{y}{\Theta(P)y}=P(\eta)$ for all $P$. For
$A=\Theta(P)-P(\eta)$ write $\sg A^*=\sg\Theta(R_1)$ by reverse
spanning order. Hence $\norm{Ay}^2=(R_1(P-P(\eta)))(\eta)=0$.
Cyclicity gives a one-dimensional Iwahori space. Twisting by the
determinant power adds $t_b$ to every logarithmic modulus.

By induction in stages we may induce from the individual factors.
These twisted factors need not be unitary. In the
compact description, evaluation $E_w$ at each minimal shuffle gives
independent coordinates, since $P\cap w I w^{-1}$ projects to
$I_M$ and a value extends by covariance on $PwI$ and zero elsewhere.
The count in~\eqref{eq:eval} applies to every Iwahori-fixed section and any
number of blocks, giving $E_1\Theta_\lambda=\Theta^M_\lambda E_1$
for dominant $\lambda$, hence by inverses and products for all
$\lambda$.

Similarly $E_1 T_a=T_a^M E_1$ for $a\in W_M$ and
$E_w=q^{-\ell(w)}E_1 T_w$ by the cross-block representatives.
Iterating~\eqref{eq:bern} yields
\[
 T_w\Theta_\lambda=\Theta_{w\lambda}T_w+
           \sum_{\ell(x)<\ell(w)}\Theta(P_x)T_x,\quad x\in W .
\]
Each correction omits at least one finite generator. Write
$x=a w'$ with $a\in W_M$, $w'$ minimal and lengths additive.
After evaluation at $1$ the lower terms use only $E_{w'}$ with
$\ell(w')<\ell(w)$. This proves triangularity, with diagonal
entries the Levi scalars at $w\lambda$.

For $\lambda=\nu_i$ the larger of its two coordinate values goes
to the first $k_b$ positions of each block, with every indicated
allocation realized by a shuffle. The common lower value contributes
zero by central unitarity. Dividing the logarithmic modulus by $m_i$
gives
\[
 \sum_b\sum_{j=1}^{k_b}\big(t_b+j-(r_b+1)/2\big)
    =\sum_b\big(k_b t_b-k_b(r_b-k_b)/2\big).
\]
Taking only trivial characters gives zero, so taking suprema proves
\eqref{eq:allocation}. Omitting the nonpositive terms
$-k_b(r_b-k_b)/2$ gives the upper bounds $i\vartheta_{n,p}$ and
$(n-i)\vartheta_{n,p}$, using the complementary sum for the second.

Conversely, extend any cuspidal representation in the supremum to
total degree $n$ by adjoining trivial characters. For $t_b>0$ take
the entire block $b$, and for $t_b<0$ take its complement.
In either case $r_b<n$ by the sum relation. The numerator equals
$r_b|t_b|$ and $\min(i,n-i)\le r_b$. Taking the supremum proves
\eqref{eq:rates}.
\end{proof}

In particular the maximal normalized growth of the tests
$D_p(B,\nu_i)$ is $B\vartheta_{n,p}+O_n(1)$, with generators fixed
by $n$. The negative term in~\eqref{eq:allocation} occurs when
$0<k_b<r_b$. Without it, the shifts within a Steinberg segment
could give a positive exponent even for a tempered representation.

\subsection{One translation detects the rank-one endpoint}\label{sub:generic12-6}

\sectionopening{In this subsection, we specialize the growth question to
$\SL_2$ and relate a single Hecke norm to the spherical cuspidal bound in
Theorem~\ref{th:cusp}.}

For $G=\SL_2$ take the simple coroot $\nu=(1,-1)$ and fix the
rational prime $p$. Let $s_p$ be the supremum of
$\log_q\max(|\alpha|,|\beta|)$ over all number fields, $v\mid p$
and unitary cuspidal $\GL_2$ data spherical at $v$, with zero
included. By Lemma~\ref{lem:quartic}, $0\le s_p\le7/64$.
For $m\ge1$ put
\[
 U_m(E,v)=\norm{\rho^G_{E,v}(\sg\Theta_{m\nu}\sg)},\qquad
 b_m(p)=\limsup_{Q\to\infty}\lim_{R\to\infty}
 \sup_{\substack{E,v\mid p,\ q=Q\\e(v/p)\ge R}}\log_Q^+ U_m(E,v).
\]
Use the empty-set convention of Section~\ref{sec:cancel}.

\begin{prop}\label{prop:single}
One has $b_m(p)=2(m-1)s_p$. In particular $b_2(p)=0$ is equivalent
to the rank-one assertion over all fields at all places above $p$.
\end{prop}
\begin{proof}
By~\eqref{eq:sym} and Theorem~\ref{th:list}, $U_m$ is the supremum
of the absolute values of the scalars on the sign lines of the
corresponding local inductions.
A nonspherical cuspidal factor contributes $q^{-m}$, since both
simple panels act by $-1$ and the length is $2m$. For the other
lists put $z=\alpha/\beta$, ordering so $|z|\ge1$. Then
$|z|\le q^{2s_p}$, also for two unitary degree-one characters.
The scalar is
\[
 \frac{(z-q)z^m+(qz-1)z^{-m}}{(1+q)(z-1)}
 =\frac{1}{1+q}\left(\sum_{j=-m}^m z^j
              -q\sum_{j=1-m}^{m-1}z^j\right).
\]
The polynomial expression includes $z=1$. The first sum after
division is bounded by $(2m+1)q^{2m s_p-1}$ and the second term
by $(2m-1)q^{2(m-1)s_p}$. Since $2s_p<1$, this proves the upper
bound.

For $m>1$ take any contributing cuspidal datum with
$|z|=q^{2s}>1$. By~\eqref{eq:list} its ratio gives a sign
character for $G$.
Apply Lemma~\ref{lem:tower}, using the ascent already proved.
At arbitrarily large $Q=q^f$ and arbitrarily large depth at each
such $Q$, evaluate the same scalar at $z^f$ and cardinality $Q$.
The largest term of the second sum is $(z^f)^{m-1}$, of modulus
$Q^{2s(m-1)}$. All its other terms are smaller by at least a factor
$Q^{2s}$. The entire first sum after division is smaller by a factor
$O_m(Q^{-(1-2s)})$. Thus the absolute scalar divided by $Q^{2s(m-1)}$ tends
to one, independently of depth. Taking the supremum of $s$ proves
the lower bound. For $m=1$ or $s_p=0$ it follows from nonnegativity.
The endpoint equivalence follows from Theorems~\ref{th:tree}
and~\ref{th:cusp}.
\end{proof}

The bound for $m=1$ is automatic. For $m=2$ the only operator to be
estimated, in the normalization $\vol(I)=1$, is
\[
 \rho^G_{E,v}\left(\sg*q^{-2}\one_{I\diag(\vpi^2,\vpi^{-2})I}*\sg\right).
\]
Thus it suffices to prove, for every $\eps>0$, the estimate
$U_2(E,v)\le q^\eps$ for all sufficiently large $q$ and then all
sufficiently large ramification indices. The estimate above gives
$b_2(p)\le7/32$.

\subsection{A single translation at a fixed place}\label{sub:generic12-7}

\sectionopening{In this subsection, we obtain a criterion for
Problem~\ref{prob} at a fixed place by choosing a translation according to
the residue cardinality.}

In the notation of Proposition~\ref{prop:single}, let $s(E,v)$
denote the supremum defining $s_p$ with the field and
place fixed, again including zero. For $x=z+z^{-1}$ put
\[
 S_j(x)=z^j+z^{-j},\qquad D_j(x)=\sum_{i=-j}^j z^i,\qquad
 F_{m,q}(x)=\frac{S_m(x)-(q-1)D_{m-1}(x)}{q+1}.
\]
These are polynomials in $x$ by the recurrence $S_{j+1}=xS_j-S_{j-1}$.

\begin{prop}\label{prop:localword}
For each pair $(q,m)$ in the table below, the norm $U_m(E,v)$
determines the supremum $s(E,v)$ by
\[
 U_m(E,v)=-F_{m,q}\big(q^{2s(E,v)}+q^{-2s(E,v)}\big).
\]
For these pairs, Problem~\ref{prob} for $\SL_2$ at $(E,v)$ is
equivalent to the indicated upper bound. When it holds, equality
is attained in the bound.
\[
\begin{array}{ccc}
 \toprule
 m&\text{range}&\text{upper bound on }U_m(E,v)\\
 \midrule
 2&q\ge7&(3q-5)/(q+1)\\
 3&q\ge3&(5q-7)/(q+1)\\
 5&q\ge2&(9q-11)/(q+1)\\
 \bottomrule
\end{array}
\]
\end{prop}
\begin{proof}
The scalars in Proposition~\ref{prop:single} are $F_{m,q}(x)$ and
$q^{-m}$.

For a spherical factor with $|\alpha|>1$ the ratio
$z=\alpha/\beta$ is positive real. Indeed~\eqref{eq:sym} for
$\Theta_{(1,0)}$ on its general linear sign line gives
$(\alpha+\beta)/(1+q)$. The adjoint is
$\Theta_{(-1,-1)} N_{t_{(0,1)}}$. After compression the last
factor has the same value as $N_{t_{(1,0)}}$, by conjugation
with the simple reflection and~\eqref{eq:peel} on both sides.
The two changes of length cancel. Thus
$\overline{\alpha+\beta}=(\alpha\beta)^{-1}(\alpha+\beta)$.
Substituting $\alpha=r u,\ \beta=r^{-1}v'$ with $r>1$ and
$|u|=|v'|=1$ gives $u=v'$.

Consequently $x\in[-2,2]$ or $2<x\le h_q=q^{1/4}+q^{-1/4}$,
by $2s_p\le7/32$. The two trivial characters realize $x=2$.
In fact the ratio of two unitary norm twists at $v$ ranges over
the unit circle. For every case in the table we prove
\begin{equation}\label{eq:ftest}
 |F_{m,q}(x)|\le -F_{m,q}(2)\quad(-2\le x\le2),
 \qquad F_{m,q}'(x)<0\quad(2\le x\le h_q).
\end{equation}
Since $-F_{m,q}(2)$ is the tabulated number and exceeds $q^{-m}$,
the norm formula then follows by continuity, whether or not a
cuspidal datum attains the supremum. Theorem~\ref{th:cusp}
gives the equivalence.

For $m=2$ the numerator is $x^2-(q-1)x-(q+1)$. It decreases on
$[-2,h_q]$, since $2(q^{1/4}+1)<q-1$ for $q\ge7$. At $-2$ the
normalized value is $1$. This proves~\eqref{eq:ftest}.

For $m=3$ use $S_3=x^3-3x$, $D_2=x^2+x-1$. On $[-2,2]$,
\[
 4F_{3,3}(x)+8=(x-2)(x^2-5)\ge0,\qquad
 S_3-2D_2\le 2+5/2<8.
\]
Subtract $(q-3)D_2$ and use $|D_2|\le5$ to get the required first
bound. The numerator derivative is $3x^2-3-(q-1)(2x+1)$.
For $q=3,4$ it is negative from $2$ through $25/12,13/6$,
respectively, which dominate $h_3,h_4$ since $3^{1/4}<4/3$
and $4^{1/4}<3/2$. For $q\ge5$ use
$3(x^2-1)/(2x+1)<3x/2\le3(q^{1/4}+1)/2<q-1$.

For $m=5$ we have
\[
 S_5=x^5-5x^3+5x,\qquad D_4=x^4+x^3-3x^2-2x+1.
\]
Write $3F_{5,2}(x)+7=(x-2)P(x)$, where
$P=x^2(x^2-4)+x(x^2-5)-3$. This $P$ is negative on $[0,2]$,
and $P(-t)+1=(t-2)(t^3+(t-1)^2)\le0$ for $0\le t\le2$.
Thus $3F_{5,2}\ge-7$ on $[-2,2]$. For the other direction put
$x=2\cos\theta$, $0\le\theta\le\pi$. Then
$D_4=\sin(9\theta/2)/\sin(\theta/2)$ by continuity at zero.
It is nonnegative through $2\pi/9$ and at least $-9/2$
afterwards since $\sin(\theta/2)\ge\theta/\pi$.
Thus $S_5-D_4\le2+9/2<7$. Subtract $(q-2)D_4$ and use
$|D_4|\le9$.

Both $D'_4$ and $S'_5$ increase on $[2,\infty)$ with $D'_4(2)=30$.
For $q=2,3$ we have $h_2<61/30,\ h_3<25/12$ and direct substitution
gives $S'_5(61/30)<30,\ S'_5(25/12)<60$. For $q\ge4$ one has
\[
 \frac{S'_5}{D'_4}<\frac{5x}4
     \le \frac54(q^{1/4}+3/4)<q-1,
\]
where the first inequality follows from
$x D'_4-4S'_5/5=3x^3+6x^2-2x-4>0$.
This completes~\eqref{eq:ftest}.
\end{proof}

For $q=2$ and $m=2,3,4$ one has
\[
 F_{m,2}(2)=(3-2m)/3<0,\qquad
 F'_{m,2}(2)=m(-2m^2+9m-1)/18>0,
\]
using $S'_j(2)=j^2$ by setting $z=e^u$ and expanding at zero.
A hypothetical complementary value just above $2$ would give a
smaller absolute scalar than the two trivial characters already give.

\begin{cor}\label{cor:twowords}
The following criterion holds for every residue cardinality.
On the automorphic sign space put
$L_j=\rho^G_{E,v}(\sg\Theta_{j\nu}\sg)$. Then Problem~\ref{prob}
for $\SL_2$ at $E,v$ is equivalent to
\[
           L_2-(3+q^{-1})L_1+3q^{-1}\mathrm{Id}\ge0.
\]
\end{cor}
\begin{proof}
We use only the two orthogonal projections, independently of
the cuspidal formula~\eqref{eq:list}. On the $I$-fixed space take
$J=1-P_0$, $P=P_1$ as in Section~\ref{sec:tree}.
Here $J$ projects onto finite sign. Put
$R=JPJ$ on the sign space and $T=PJP$ on the $K_1$-fixed space.
The two simple sums are $T_i=(q+1)P_i-1$.

The translation of
length two uses each once, and the word for its square is reduced.
Using $T_0J=-J$ and $J P P_0 P J=R-R^2$ gives
\[
 qL_1=J-(q+1)R,\qquad
 q^2 L_2=J+(q^2-1)R-(q+1)^3(R-R^2).
\]
Indeed the second expression is $JT_1^2J-(q+1)JT_1P_0T_1J$.
Thus, with $\delta=(q-1)^2/(q+1)^2$, the operator in the corollary equals
$(q+1)^3 R(R-\delta)/q^2$. Meanwhile
$B_1=M-(q+1)^2 T$ gives
$(D-B_1)(M-B_1)=(q+1)^4T(T-\delta)$.
Since $R=A^*A$ and $T=AA^*$ for $A=PJ$ between the two spaces,
positivity of $R(R-\delta)$ says that $T-\delta$ is nonnegative
on $\overline{\operatorname{im} A}$. This space is also
$\overline{\operatorname{im} T}$ since both have complement
$\ker A^*$. On this space $T(T-\delta)=(T-\delta)^2+\delta(T-\delta)$
is therefore positive, and it is zero on the complement. Interchanging $A$
and $A^*$ gives the converse.
The two vertex criteria are equivalent by Theorem~\ref{th:tree}
and its proof.
\end{proof}

\begin{cor}[One group element at every residue size]\label{cor:onegroup}
With $g=\diag(\vpi,\vpi^{-1})$ and the two vertex averages as
above, Problem~\ref{prob} for $\SL_2$ at $E,v$ is equivalent to
\begin{equation}\label{eq:onegroup}
       q\norm{P_1\rho(g)f}\le3\norm{P_1 f}
           \qquad(f\in H^I,\ P_0 f=0).
\end{equation}
For the automorphic quotient any valid constant in place of $3$
must be at least $3$.
\end{cor}
\begin{proof}
Use the notation $P,J,T_i,T$ of the preceding proof. The matrices
\[
    \begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
    \begin{pmatrix}0&-\vpi^{-1}\\ \vpi&0\end{pmatrix}
\]
belong respectively to $K_0\setminus I$ and $K_1\setminus I$,
and their product is $-g$. Hence
$V=\rho(\Theta_\nu)=q^{-1}T_0T_1$ in this order.

We have $\vol(IgI)=q^2$. Averaging first on the
right and then on the left gives its normalized measure by
bi-invariance. Thus $PV f=qP\rho(g)f$ for $f\in H^I$.
On $JH^I$ we have
\[
             q PV f=(q+1)P T_0P f+P f=(B_1+1)P f .
\]
In particular the left side vanishes if $P f=0$.

On $\mathcal E=\overline{P J H^I}=\overline{\operatorname{im}T}$
the self-adjoint operator $(B_1+1)/q$ is bounded below by $-1$. Hence
\[
  \left\|(B_1+1)/q\big|_{\mathcal E}\right\|\le3
  \quad\Longleftrightarrow\quad B_1|_{\mathcal E}\le D
  \quad\Longleftrightarrow\quad T|_{\mathcal E}\ge\delta .
\]
The last inequality is the preceding positivity criterion. For sharpness take the finite regular approximate eigenvectors
at $D$ from Section~\ref{sec:tree}. They and their images under the
finite averages on $H^I$ can be realized isometrically in the
quotient, on each finite list separately, by the disjoint translates
of Lemma~\ref{lem:interval}. Applying $T$ puts them in $\mathcal E$
while multiplying by $\delta>0$ up to a norm error tending to zero.
After normalization they are still approximate eigenvectors at
$D$, so the operator norm on $\mathcal E$ is at least
$(D+1)/q=3$.
\end{proof}

\subsection{Removing the level restriction over varying fields}
\label{subsec:alllevels}

\sectionopening{In this subsection, we use the cyclic base change of
Section~\ref{sec:lin} to remove the Iwahori condition on cuspidal
representations when the number field varies.}

Fix a rational prime $p$. For any unitary cuspidal representation
$\Gamma$ of $G_d$ and $v\mid p$, use the complex local parameter of the local Langlands correspondence \cite{HT01}, \cite{Hen00}
\[
      \eta:W_F\times\SL_2(\C)\longrightarrow\GL_d(\C),\qquad
      b(\Gamma_v)=
          \max_{\alpha\in\Spec\eta(\Phi_F,1)}|\log_q|\alpha||,
\]
where $W_F$ is the Weil group and $\Phi_F$ is geometric Frobenius.
In the Weil--Deligne pair convention,
$r(w)=\eta(w,\diag(|w|^{1/2},|w|^{-1/2}))$. Thus $r$ and
$\eta(\,\cdot\,,1)$ agree on inertia. At Frobenius we use
$\eta(\Phi_F,1)$ to exclude the shifts within each tempered
factor. See \cite[Theorem 1.2.2, p.~13, Sections 3.1.10,
pp.~36--37 and 4.3.3--7, pp.~44--47]{We}, in particular
Proposition 4.3.7(2) for the equivalence of $b=0$ with usual
local temperedness.

For a generic unitary induction as in Section~\ref{sec:lin} this
$b$ is $\max_j|s_j|$. Indeed a unitary discrete block has bounded
Weil factor, and twisting by $|\det|^{s_j}$ changes each logarithmic
modulus by $-s_j$. The parameter of a product of unitary generic
representations is the direct sum of their parameters. Indeed,
such a product is irreducible, generic and unitary by the classification
of Bernstein, Zelevinsky and Tadi\'c in
\cite[Section 2.1, pp.~4--5]{BH}.

The segments of the discrete
blocks after twisting are pairwise unlinked. On any one real
twist line of a unitary supercuspidal the differences of the
two starting points and of the two ending points of linked
segments would both be strictly positive integers after ordering.
Their centers would differ by at least one, impossible in
$(-1/2,1/2)$. Thus the segment formula of
\cite[Sections 2.4.4, p.~29 and 4.3.3, pp.~44--45]{We}
gives the asserted direct sum.

\begin{lemma}\label{lem:alllevelweak}
Let $\pi$ be an irreducible unitary representation of $G_d(F)$
whose smooth part is irreducible, admissible and generic.
With $b(\pi)$ defined by the same formula from its parameter,
\[
                   \pi\prec\lambda_{G_d(F)}
                       \quad\Longleftrightarrow\quad b(\pi)=0 .
\]
\end{lemma}
\begin{proof}
Write $\lambda=\lambda_{G_d(F)}$. First suppose $b(\pi)>0$.
Use the unitary generic classification just recalled.
The real twists of its square-integrable blocks, weighted by
their degrees, sum to zero by the central character. Thus
some block $\delta|\det|^s$ of degree $r<d$ has $s<0$.

Put this block first. This is permitted by the absence of
linked segments, since in any order the product is irreducible
and the classification is by unordered tuples
\cite[Theorem 2.2.9(2)--(4) and Section 2.2.10, pp.~23--24,
Theorem 2.4.4, p.~29]{We}. Use the smooth normalized
induction from the parabolic $P=MN$ with block sizes $r,d-r$,
grouping all the other factors in the second block.
Let $\overline N$ be the opposite unipotent radical.

Take a nonzero vector $y$ of this inducing representation
fixed by $M\cap J$ for a sufficiently small principal
congruence subgroup $J\subset I_d$. The section $f_y$ supported
on $PJ$ with value $y$ at one and invariant on the right
by $J$ is well defined. Indeed $P\cap J$ projects to $M\cap J$
and the modular character is trivial there. Transport this
section to the Hilbert representation. Evaluation at one
followed by a fixed linear functional taking $y$ to one is
bounded on $\pi^J$ by finite dimensionality. This does not
require a unitary norm on the individual twisted blocks.

For $k\ge0$ put
\[
 t_k=\diag(\vpi^k1_r,1_{d-r}),\quad l_k=kr(d-r),\qquad
 B_k=q^{l_k/2}P_J*\delta_{t_k}*P_J
\]
where $P_J$ is Haar probability. As nonnegative measures,
with the normalization $\operatorname{vol}(I_d)=1$,
\[
  B_k\le[I_d:J]^2 q^{l_k/2}P_{I_d}*\delta_{t_k}*P_{I_d}
             =[I_d:J]^2 N_{t_k}.
\]
Here $l_k$ is the length of the translation. Applying the
inequality to absolute values of functions gives
$\norm{\lambda(B_k)}\le[I_d:J]^2\norm{\lambda(N_{t_k})}$,
polynomial in $k$ by Lemma~\ref{lem:reg}. Weak containment
would transfer this bound to $\norm{\pi(B_k)}$ by integrating
the approximations against $B_k^**B_k$ and testing at one.

On the other hand block elimination at a matrix congruent to
one gives $J=(N\cap J)(M\cap J)(\overline N\cap J)$.
The element $t_k$ centralizes $M$ and
$t_k^{-1}(\overline N\cap J)t_k\subset J$. Thus all
$f_y(jt_k)$ for $j\in J$ agree, and the factor
$\delta_P(t_k)^{1/2}=q^{-l_k/2}$ cancels the normalization.
Writing $\omega_\delta$ for the unitary central character gives
\[
               (\pi(B_k)f_y)(1)=\omega_\delta(\vpi^k)q^{-krs} y .
\]
The bounded evaluation gives an exponential lower bound on
the norm, a contradiction.

Conversely suppose $b(\pi)=0$ and take a smooth unit vector
$\xi$ fixed by a compact open $J$. The coefficient
$\phi(g)=\ip\xi{\pi(g)\xi}$ uses a smooth functional by
unitarity. By \cite[Sections 2.3.1--3, pp.~26--27, and
Proposition 4.3.7(2), p.~46]{We}, all smooth coefficients
are in $L^a$ on the subgroup of determinant valuation zero
for every $a>2$. The same holds on every fixed translate.
For a compact set $U$, the determinant valuations on $U^m$
lie in an interval of length $O_U(m)$. Each valuation level
is a central translate of one of the levels $0,\ldots,d-1$,
so unitarity of the central character gives
\[
               \int_{U^m}|\phi(g)|^a\,dg=O_{U,a,\xi}(m+1).
\]

Normalize $J$ to have mass one. For a compactly supported
self-adjoint $J$-bi-invariant function $b_0$, take $U$ compact
and $J$-bi-invariant containing its support and $J$. If
$U$ contains $C$ right $J$-cosets, $U^m$ has mass at most
$C^m$, by multiplying coset representatives successively.
For dyadic $m$, repeated Cauchy--Schwarz as in
Lemma~\ref{lem:one} and then H\"older give
\[
\begin{aligned}
 |\ip{\xi}{\pi(b_0)\xi}|^m
 &\le \norm{b_0^{*m}}_2\norm{\phi\one_{U^m}}_2\\
 &\le \norm{\lambda(b_0)}^m C^{m(1/2-1/a)}
                   O_{U,a,\xi}\big((m+1)^{1/a}\big).
\end{aligned}
\]
Here $b_0^{*m}=\lambda(b_0)^m\one_J$. Take roots and let
$m$ tend to infinity, then let $a$ decrease to two. The resulting
inequality for all such $b_0$ gives the coefficient approximation
by the separation argument of Lemma~\ref{lem:one} with $J$ in
place of $I$. Only finitely many $J$-double cosets meet each
compact set. Cyclicity of $\xi$ finishes the proof.
\end{proof}

\begin{theorem}\label{th:alllevel}
As $E$ varies over all number fields and $v$ over the places above
$p$, Problem~\ref{prob} for $S_n$ is equivalent to the cuspidal
Ramanujan conjecture at these places for all $G_d$, $d\le n$, with
arbitrary local ramification. The same equivalence holds for $G_n$
with nonzero invariant quotient measure. More precisely, put
\[
             b_{d,p}=\sup_{E,v\mid p,\Gamma\ \text{of degree }d}
                                                     b(\Gamma_v).
\]
Then
\begin{equation}\label{eq:globalrates}
               \vartheta_{n,p}=\max_{1\le d\le n} b_{d,p}.
\end{equation}

On the left one may restrict to fields containing any prescribed
cyclotomic field and to places with $q$ larger than any prescribed
constant and $e(v/p)>R(q)$ for any given finite-valued function $R$.
\end{theorem}
\begin{proof}
Fix a local component $\Gamma_v$. The inertia image
$J$ under $\eta(\,\cdot\,,1)$ is finite. In fact inertia is
profinite and a sufficiently small ball about the identity in
$\GL_d(\C)$ contains no nontrivial subgroup. An element with
all integer powers in that ball must have all eigenvalues of
modulus one, all their arguments zero by taking multiples, and
no nontrivial Jordan blocks. By continuity an open subgroup of
inertia acts trivially. Choose a finite Galois extension $F'/F$
killing inertia, by taking an open normal subgroup of the absolute
Galois group intersecting inertia inside this kernel.

Every finite local Galois group is solvable. Its quotient by inertia,
the residue action, is cyclic, and inertia is solvable by the following
filtration. For the inertia group $J'$ of the extension
choose a uniformizer $u$ upstairs. The map
$\sigma\mapsto\overline{\sigma(u)/u}$ to the residue
multiplicative group is a homomorphism on $J'$ with kernel $J_1'$
where $J_j'$ is given by
$\operatorname{ord}(\sigma(u)-u)\ge j+1$, $j\ge1$.
Successive quotients inject into the additive residue group by
$\sigma\mapsto\overline{(\sigma(u)-u)/u^{j+1}}$, by composition
modulo $u^{j+2}$.

The filtration ends since an inertia element
fixing $u$ fixes all expansions in $u$ using the unique lifts
of residue elements satisfying $X^{q'}=X$, with $q'$ the residue
size upstairs. Thus $F'$ is obtained by cyclic prime-degree steps. Henniart's base
change applies to cyclic extensions of any degree
\cite[Section 1.6, p.~4]{He}. So the cyclic steps below of nonprime
degree, such as adjoining roots of unity, need no refinement.

We realize a completion containing $F'$ by a tower of cyclic
extensions of number fields. Suppose the current completion already
contains the lower local field in a step of prime degree $l$.
First adjoin $\zeta_l$ to the number field, a cyclic extension
since its group embeds in $(\Z/l)^\times$, and choose a place
above the current one. In a fixed local algebraic closure, the
compositum of its completion with the next local field is trivial
or cyclic of degree $l$ over the completion. In the latter case
take a nonfixed eigenvector of a generator acting on that local
extension; it exists since $X^l-1$ splits with simple roots. Its
$l$-th power $a$ belongs to the completion and the vector generates
the extension. Approximate $a$ by a number field element in the same
$l$-th power class. These classes are open even above $l$, by
the Newton argument of Lemma~\ref{lem:tower} applied to elements
sufficiently close to one. Adjoining the corresponding radical
globally is cyclic of degree $l$ and gives the required completion.
Iterate this construction. A prescribed cyclotomic extension can
be added by cyclic steps since it is abelian over the existing
field.

At any finite local extension $F_1/F$ of residue degree $f$, set
$A=\eta(\Phi_F,1)$ and $B=\eta(\Phi_{F_1},1)$. Then $B A^{-f}\in J$.
Since $A$ normalizes the finite group $J$, some $A^{fk}$ centralizes
it. Write $B^k=j A^{fk}$ with $j\in J$. Thus
$B^{k|J|}=A^{fk|J|}$. Taking logarithmic moduli to base $q^f$
upstairs gives exactly the original multiset, with multiplicities.

To enlarge the residue size, at a stage with current cardinality
$q_0$ adjoin a primitive $(q_0^m-1)$-st root of unity for large
$m$, again by cyclic steps. This gives local unramified degree
$m$ by simple-root lifting and the order of $q_0$ modulo
$q_0^m-1$. After fixing the new cardinality repeatedly adjoin
square roots of number field elements of valuation one at the
current place. These quadratic steps are totally ramified by
valuation, including in residue characteristic two. They achieve
the stated ramification requirement.

Apply the cyclic base change theorems used in
Section~\ref{sec:lin} successively to each unitary cusp, keeping
all blocks if a cusp splits. The terminal representation is a
product of unitary cusps of total degree $d$. Its local parameter
is the restriction of the original one by compatibility at every
place and the direct sum rule. All its blocks have trivial
inertia and consequently Iwahori invariants by
\cite[Proposition in Section 4.3.6, p.~45]{We}. The maximum of
their $b$-values equals the starting value by the multiset calculation.
Thus the restricted supremum in~\eqref{eq:globalrates} is at
least the right side, and the other direction follows by inclusion.

Finally the sign criterion and~\eqref{eq:allocation}--\eqref{eq:rates}
show that the automorphic assertion is equivalent to vanishing
of $\vartheta_{n,p}$. In detail, if the assertion holds, the
necessity in Proposition~\ref{prop:finite} gives radius at most
one at every place, hence all $a_p(\nu_i)=0$. Conversely their
vanishing bounds every individual radius and the same proposition
applies. Here the selected rays of Proposition~\ref{prop:finite}, positive
multiples of the fundamental coweights in the coroot lattice, are for
type $A$ positive multiples of the $\nu_i$, $1\le i<n$. Spectral radius
at most one is unchanged under positive powers. Alternatively,
Theorem~\ref{th:cusp}(iii) at each field and place above $p$ gives the
same equivalence directly. Use Theorem~\ref{th:cusp} for the
equivalence of the two group formulations.
\end{proof}

\begin{lemma}\label{lem:twistunits}
At a prescribed finite set of places of a number field, continuous
unitary characters on the local unit groups can be realized by
one unitary idele class character, unramified at all other finite
places.
\end{lemma}
\begin{proof}
Take the product character on the compact finite units. Choose
an archimedean character cancelling its restriction to the roots
of unity. A power of the phase at a complex embedding suffices
if there is one, since the finite group embeds there. In a totally
real field use a sign. The resulting restriction to the global
units factors through their logarithms of archimedean absolute
values.

Indeed the kernel of these logarithms is finite, since
bounded conjugates of algebraic integers in a fixed field give
bounded coefficients of the monic integral minimal polynomials.
It therefore consists of roots of unity. The same finiteness
shows that the logarithms form a discrete subgroup of real
Euclidean space.

Such a subgroup has a basis over $\Z$ independent over $\R$.
Choose a maximal real-linearly independent list in it. Its integral
span has finite index, by reduction into a compact parallelepiped,
so the subgroup is free abelian of the same rank as the dimension
of its real span. Prescribe a real linear functional on a basis
by arguments of the inverse character. Exponentiating $i$ times
this functional of the logarithms gives the missing archimedean
correction.

We now have a character trivial on the intersection
with principal ideles. Extend trivially across principal ideles,
then across the whole group. For the latter step a unitary
character of a subgroup of an abelian group extends on adjoining
one element, by taking a root in the circle for the least positive
power already in the subgroup, or giving any value if none exists.
Use maximal extension by unions of chains. Continuity holds
since the initial subgroup is open.
\end{proof}

\begin{cor}\label{cor:rankall}
At a \emph{fixed} field and place,~\eqref{eq:tree} and
\eqref{eq:onegroup} are each equivalent to $b(\Gamma_v)=0$
for every unitary cuspidal $\Gamma$ of $G_2$, with arbitrary
local ramification. The supremum of $b(\Gamma_v)$ there is
unchanged on restricting to spherical factors.
\end{cor}
\begin{proof}
In degree two a nontempered generic unitary local factor must
have the form
$\psi|\cdot|^s\times\psi|\cdot|^{-s}$ with a single unitary
character $\psi$ and $0<s<1/2$, by the complementary pairs
in \cite[Section 2.1, p.~5]{BH}. By Lemma~\ref{lem:twistunits}
twist globally on the determinant by a unitary character restricting
to $\psi^{-1}$ on the local units.

The cusp condition is preserved
since the determinant is trivial on each unipotent radical.
Both inducing characters are now unramified, so the local factor
is spherical, with the same $b=s$. Apply Theorem~\ref{th:cusp},
Theorem~\ref{th:tree} and Corollary~\ref{cor:onegroup}.
\end{proof}

\begin{prop}[Multiplication of degrees]\label{prop:amplify}
Given a unitary cuspidal representation of degree $d$ and an
integer $a\ge1$, there is a unitary cuspidal representation of
degree $ad$ over the same field whose local
parameter at $v$ is the direct sum of $a$ unramified unitary
twists of the given one. In particular the value of $b$ is
preserved, as are the Iwahori and spherical conditions.
\end{prop}
\begin{proof}
By iteration take $a=l$ prime. Choose an auxiliary finite place
$z\ne v$ of cardinality $q_z>2$ where the given cusp is
unramified. We construct a cyclic degree-$l$ extension $K/E$
split at $v,z$ such that the cusp stays cuspidal upon base change.

Take a finite normal extension of $\Q$ containing
$E,\zeta_{2l},q_v^{1/l},q_z^{1/l}$. Infinitely many rational
primes $r$ split completely there. For a direct proof let $f$
be the minimal polynomial of an integral primitive element.
If the prime divisors of all its nonzero integer values were
confined to the divisors of $M>1$, take $f(c)\ne0$.
Then $f(c+M f(c)X)/f(c)$ is integral as a polynomial and
congruent to $1$ modulo $M$. An integer argument giving absolute
value greater than one contradicts the assumption. Away from the
discriminant a root modulo $r$ lifts into $\Q_r$ and normality
gives complete splitting. Exclude also $2,l$, the primes below
$v,z$ and those below the finitely many ramified local factors.
Consequently $r\equiv1\bmod 2l$, and $q_v,q_z$ are $l$-th
powers modulo $r$.

Take an order-$l$ character $\lambda$ of $\mathbb F_r^\times$,
which is even, and let $K_0$ be the subfield of $\Q(\zeta_r)$
fixed by its kernel. Put $K=E K_0$. The extension
$\Q(\zeta_r)/\Q$ is totally ramified at $r$ by the Eisenstein
polynomial for $\zeta_r-1$. Since $E$ is completely split there,
$K/E$ has degree $l$ and is totally ramified at each place over
$r$. At a finite place $x\nmid r$ it is unramified of residue
degree the order of $\lambda(q_x)$, since Frobenius acts by
the $q_x$-power on the roots of unity of order $r$. Thus $v,z$
split completely.

For a rational idele $y$ use the character
\[
   \kappa_0(y)=
    \lambda\big(\overline{y_r r^{-\operatorname{ord}_r(y_r)}}\big)^{-1}
      \prod_{b\ne r,\ b\ \mathrm{prime}}
                  \lambda(b)^{\operatorname{ord}_b(y_b)},\qquad
   \kappa=\kappa_0\circ N_{E/\Q}.
\]
Evenness and prime factorization give triviality on principal
ideles. At places over $r$ the local character has order $l$ on
units and kills norms from $K$. Indeed the norm on residue units
is an $l$-th power and $r$ is a norm by taking successive norms
of $1-\zeta_r$. At other finite places norm valuations are
multiples of the order of $\lambda(q_x)$, the character's value
on a uniformizer. At infinity the character is trivial.

By \cite[Sections 1.6--1.8 and Theorem 1, pp.~4--5]{He} a
nontrivial twisting stabilizer would contain $\kappa$, since the
group of characters trivial on norms is cyclic and the stabilizer
order divides $l$. But at a place over $r$ the spherical local
factor acquires nontrivial inertia under this twist. This follows
from twist compatibility in \cite[Theorem 1.2.2(1),(3), p.~13]{We}
and the Iwahori criterion above. Thus the base change is a
unitary cusp.

Over $K$ twist this cusp using Lemma~\ref{lem:twistunits} with
a nontrivial residue character at precisely one place above $z$.
The resulting cusp has a distinguished nonspherical place above
$z$, so has $l$ distinct Galois conjugates. The product of this
full orbit is the base change of a unitary cusp of degree $ld$
over $E$ by \cite[Theorem 2, Section 1.9, p.~5]{He}.
At a place above $v$ both base changes are split. Hence by
\cite[Theorem 4 and remark, Section 1.13, pp.~6--7]{He} the
local parameter of the descended cusp is exactly the asserted
direct sum.
\end{proof}

\begin{cor}\label{cor:everydegree}
For each $d,p$ the set of values of $b$ on all degree-$d$ cusps
above $p$ is unchanged by requiring Iwahori invariants and imposing
the field and depth restrictions of Theorem~\ref{th:alllevel}.
In~\eqref{eq:globalrates} one can restrict the maximum to
$n/2<d\le n$. In degree two $b_{2,p}=s_p$.
\end{cor}
\begin{proof}
In each cyclic step a splitting of a cusp of degree $d'$ gives
cusps of degree dividing $d'$ by \cite[Theorem 1, pp.~4--5]{He}.
Select a terminal cusp attaining the original $b$ and use
Proposition~\ref{prop:amplify} to restore degree $d$. This proves
the first assertion. For the second repeatedly double any degree
$\le n/2$, keeping the same place and value. For the last use
Corollary~\ref{cor:rankall} and $|\alpha\beta|=1$ on spherical
cuspidal factors of degree two.
\end{proof}

\subsection{The exact exponent at one field and one place}
\label{subsec:exponent}

\sectionopening{In this subsection, we refine Theorem~\ref{th:cusp} by
determining the supremum of the complementary exponents for generic
representations with Iwahori invariants in the automorphic weak support.}

Bounds toward the Ramanujan conjecture will therefore give
unconditional bounds for the whole family in Problem~\ref{prob}.
For the study of closed sets of automorphic representations, see
the automorphic dual of Burger, Li and Sarnak
\cite[Definition and Theorem 1, pp.~1--2]{BLS}.
We do not use their results.

Let $F=E_v$ and let $\pi$ be an irreducible unitary representation of
$G_n(F)$ with $H^I\ne0$ and generic as in~\eqref{eq:whit}. By
Lemma~\ref{lem:smooth}, $H^J$ is finite-dimensional for every
congruence subgroup $J$ and $H^\infty$ is spanned by translates of
$H^I$. Hence $H^\infty$ is admissible. To prove irreducibility, let
$0\ne W\subset H^\infty$ be invariant. Its closure is $H$, so
$P_IW$ is dense in the finite-dimensional space $H^I$. Each
$P_Iw$ is a finite combination of translates of $w$, so
$H^I=P_IW\subset W$ and $W=H^\infty$.

By Zelevinsky's theorem \cite{Ze} and
Tadi\'c's classification \cite{Ta} in the form of \cite[Section 2.1,
p.~5]{BH}, the smooth irreducible unitarizable generic
representation $H^\infty$ is an irreducible product
\begin{equation}\label{eq:blocks}
     H^\infty\cong\delta_1|\det|^{s_1}\times\cdots\times
                    \delta_k|\det|^{s_k},
     \qquad -\tfrac12<s_j<\tfrac12 ,
\end{equation}
with $\delta_j$ unitary and square-integrable modulo the center.
These are the factors
$\delta$ and the complementary pairs $\nu^{\alpha}\delta'\times
\nu^{-\alpha}\delta'$, $0<\alpha<1/2$, of that reference.

The factors
are unique up to permutation, by the same reference. By
\cite[Proposition in Section 4.3.6, p.~45]{We} the supercuspidal
support of $H^\infty$ consists of unramified characters. The support
of the product is the union of the supports of its factors, so each
$\delta_j$ has unramified support and therefore Iwahori invariants
by the same proposition. Put
\[
                     b(\pi)=\max_j|s_j| .
\]
By Subsection~\ref{subsec:alllevels} this agrees with the definition
using the Weil parameter. Central unitarity gives
$\sum_j\deg(\delta_j)s_j=0$. Define
\[
 \theta_n(E,v)=\sup\{\,b(\Gamma_v):\ \Gamma\ \text{unitary cuspidal
 of}\ G_d\ \text{over}\ E,\ 1\le d\le n,\ \Gamma_v^{I_d}\ne0\,\}.
\]
Degree one contributes $0$.

\begin{theorem}[Exponent identity at one place]\label{th:exponent}
Fix $n\ge2$, a number field $E$ and a finite place $v$. Use the
quotient for $G_n$ with a nonzero invariant $\sigma$-finite measure.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every $\pi$ satisfying the hypotheses of Problem~\ref{prob} at
$v$ has $b(\pi)\le\theta_n(E,v)$.
\item For each $\Gamma$ in the definition of $\theta_n(E,v)$, of
degree $d$, the representation
$\Pi=\Gamma_v\times\one\times\cdots\times\one$, with $n-d$ trivial
characters of $G_1(F)$, satisfies the hypotheses of
Problem~\ref{prob} at $v$, and $b(\Pi)=b(\Gamma_v)$.
\end{enumerate}
Consequently
\begin{equation}\label{eq:exponentid}
 \sup\{\,b(\pi):\ \pi\ \text{as in Problem~\ref{prob} for}\ G_n\
 \text{at}\ v\,\}=\theta_n(E,v).
\end{equation}
\end{theorem}

The case $\theta_n(E,v)=0$ recovers the equivalence (ii)
$\Leftrightarrow$ (iii) of Theorem~\ref{th:cusp}. We first explain
why $b(\pi)=0$ implies weak containment in the regular representation. By
\cite[Sections 2.3.1--3, pp.~26--27 and Proposition 4.3.7(2),
p.~46]{We}, $b(\pi)=0$ gives $L^r$ integrability of smooth
matrix coefficients modulo the center $Z$ for every $r>2$.
This applies to the admissible smooth representation in
\eqref{eq:blocks}, which has unitary central character and whose
Weil parameter is bounded on setting the $\SL_2$ argument equal to one.
Take a unit $I$-fixed vector $y$.

The functional determined
by $y$ belongs to the smooth contragredient and
$\phi(g)=\ip{y}{\pi(g)y}$ has constant modulus on $ZI\dot w I$.
Normalize $I$ and $Z\cap I$ to have volume one for the two
respective Haar measures. The image of $I\dot w I$ in the
central quotient has measure $q^{\ell(w)}$. Indeed two
lifts in the double coset differ, if by a scalar, by a unit
scalar from the determinant valuation. Each nonempty fibre
thus has volume one. Consequently
\[
 |\ip{y}{\pi(N_w)y}|=q^{\ell(w)/2}|\phi(\dot w)|
       \le \norm{|\phi|}_{L^r(Z\backslash G_n(F))}
                       q^{\ell(w)(1/2-1/r)} .
\]
For each $\eps>0$ choose $r>2$ close enough to two.
Irreducibility makes $y$ cyclic and Lemma~\ref{lem:one}
gives precisely~\eqref{eq:weak} for the full regular
action. The reverse implication is recorded after
Lemma~\ref{lem:SLspec}.

\begin{proof}
Let $A$ be a bounded operator
on a Hilbert space, $AV\subseteq V$, $\dim V\le N$ and $\xi\in V$. Let $\mu$ be the minimal
polynomial of $A|_V$, of degree $D\le N$, with roots
$\zeta_1,\ldots,\zeta_D$ listed with multiplicity, and put
$r=\max(1,|\zeta_1|,\ldots,|\zeta_D|)$. Then for all $k\ge0$
\begin{equation}\label{eq:remainder}
 \norm{A^k\xi}\le 2^N N^2(1+k)^N r^k\max(1,\norm A)^{N}\norm\xi .
\end{equation}
Indeed $X^k$ is congruent modulo $\mu$ to its Newton interpolation
\[
 \sum_{m=0}^{D-1} h_{k-m}(\zeta_1,\ldots,\zeta_{m+1})
         \prod_{l\le m}(X-\zeta_l),
\]
where $h_j$ is the complete homogeneous symmetric polynomial,
zero for $j<0$.

This congruence follows from the divided-difference identity
\[
 [\zeta_1,\ldots,\zeta_{m+1}]X^k=h_{k-m}(\zeta_1,\ldots,\zeta_{m+1})
\]
and the Newton remainder formula
$X^k-\sum_{m<D}(\cdots)=g(X)\prod_{l\le D}(X-\zeta_l)$ with a polynomial $g$, both
polynomial identities in the $\zeta_l$ and hence valid with
repetitions. The function $h_{k-m}$ has at most $\binom{k}{m}\le
(1+k)^N$ monomials, each of modulus at most $r^{k-m}$. The product
has coefficients of modulus at most $2^m r^m$. Hence each of the at most $N$
coefficients of the remainder has modulus at most $N2^N(1+k)^Nr^k$. Applying
the result
to $\xi$ and using $\mu(A)\xi=0$ gives~\eqref{eq:remainder}.

For $1\le i<n$ let $\nu_i$ and
$m_i$ be as before Proposition~\ref{prop:typerate}. Each $\nu_i$ is
dominant and integral in $\Z^n$, so $T=\Theta_{\nu_i}=N_{t_{\nu_i}}$
lies in $\HH$ for $G_n$. Its $L^1$-mass is $q^{\ell(t_{\nu_i})/2}$,
so $\norm{\sigma(T)}\le q^{\ell(t_{\nu_i})/2}$ in every unitary
representation $\sigma$. For an irreducible unitarizable
product $\Pi'=\times_b\delta_b|\det|^{s_b}$ of unitary
square-integrable blocks $\delta_b$ with Iwahori invariants,
of degrees $r_b$ and with real twists $s_b$, put $t_b=-s_b$
and
\[
 \alpha_{\Pi'}(i)=\max_{\substack{0\le k_b\le r_b\\\sum_bk_b=i}}
 \sum_b\Big(k_bt_b-\frac{k_b(r_b-k_b)}2\Big).
\]

The triangularity argument in the proof of
Proposition~\ref{prop:typerate} computes the eigenvalues of $T$ on
$(\Pi')^I$. They are the Levi scalars at $w\nu_i$ over the minimal
shuffles $w$, and their largest logarithmic modulus is
$m_i\alpha_{\Pi'}(i)$. Indeed unitarizability forces the
central character to have modulus one, so $\sum_b r_b t_b=0$
and the central part of $\nu_i$ contributes modulus one.
The calculation for a single segment applies to each factor,
since its supercuspidal support is unramified. Moreover, a nonzero
sign vector $y$ is cyclic for $R$ on $(\Pi')^I$. Indeed
$(\Pi')^I$ is a simple $\HH$-module by Lemma~\ref{lem:smooth},
$\HH=\bigoplus_aRT_a$ by~\eqref{eq:bern}, and $T_ay=(-1)^{\ell(a)}y$.
Also $\dim(\Pi')^I\le|W|=n!$ by the same lemma.

The local inductions $\Pi_z$ of cuspidal representations used below
are irreducible by
Bernstein's theorem \cite[Section 2.1, p.~4]{BH}, as in the proof of
Proposition~\ref{prop:typerate}. The eigenvalue computation itself
does not need irreducibility.

\emph{Proof of} (i). Let $\pi$ be as in Problem~\ref{prob}. By
Lemma~\ref{lem:sign} there is $\tau$ with $V_-(\pi\circ\tau)\ne0$. For
$G_n$ this $\tau$ is conjugation by an element $g_0\in G_n(E)$, a
diagonal matrix of powers of $\vpi$ times a permutation matrix, as
noted in Section~\ref{sec:lin}. Hence $\pi(g_0)$ intertwines $\pi$
with $\pi\circ\tau$, and $V_-(\pi)\ne0$. Take a unit $y\in V_-(\pi)$.

Weak containment gives $\norm{\pi(c)}\le\norm{\rho(c)}$ for
$c\in\HH$. To see this, for a unit $h$ let $f_j$ approximate its
diagonal as in~\eqref{eq:weak} on the compact support of $c^*\!*c$
together with $1$. Then
\[
 \norm{\pi(c)h}^2=\int(c^*\!*c)(g)\ip{h}{\pi(g)h}dg
 \approx\sum_j\ip{f_j}{\rho(c^*\!*c)f_j}\le
       \norm{\rho(c)}^2\sum_j\norm{f_j}^2,
\]
and $\sum_j\norm{f_j}^2$ approximates $\norm h^2=1$ by evaluation at
$1$. Let the tolerance tend to zero. Since $y=\sg y$,
\begin{equation}\label{eq:pirho}
 \norm{\pi(T^k)y}\le\norm{\rho(T^k\sg)} .
\end{equation}

For the right side we use the $C^*$-identity and~\eqref{eq:signpoly}:
\[
 \norm{\rho(T^k\sg)}^2=\norm{\rho(\sg(T^k)^*T^k\sg)}
     =\norm{\rho(\Theta(c_k)\sg)},\qquad c_k\in R^W .
\]
Theorem~\ref{th:list} expresses the last norm as $\sup|c_k(z)|$ over the supports
$z=\bigsqcup_jz(\Gamma_j)$ of lists of cuspidal representations
with Iwahori invariants at $v$ and total degree $n$. For such a list
let $\Pi_z$ be its local induction and $y_z$ a unit sign vector,
which exists by Section~\ref{sec:lin}.

The center acts on
$\Pi_z^I$ by evaluation at $z$, as recalled in that section, so
\[
 c_k(z)=\ip{y_z}{\Pi_z(\sg(T^k)^*T^k\sg)y_z}=\norm{\Pi_z(T^k)y_z}^2 .
\]
Refine each $\Gamma_{j,v}=\times\delta|\det|^{s}$ into its blocks. Each
satisfies $|s|\le b(\Gamma_{j,v})\le\theta:=\theta_n(E,v)$, and
$\sum r_bt_b=0$ on each cusp by central unitarity. Dropping the
nonpositive penalties gives $\alpha_{\Pi_z}(i)\le\sum_bk_b|t_b|\le
i\theta$. The complementary sum
$\sum_bk_bt_b=-\sum_b(r_b-k_b)t_b$ gives $\alpha_{\Pi_z}(i)\le
(n-i)\theta$. By~\eqref{eq:remainder} with $N=n!$, applied to
$A=\Pi_z(T)$ and $\xi=y_z$,
\[
 \norm{\rho(T^k\sg)}\le 2^{n!}(n!)^2(1+k)^{n!}
   q^{n!\,\ell(t_{\nu_i})/2}\,
   q^{k m_i\min(i,n-i)\theta}
\]
for all $k$. The constants do not depend on the list.

For the left side of~\eqref{eq:pirho} write $\pi^I$ for the
Iwahori space of~\eqref{eq:blocks}. Let $u\in\pi^I$ be an eigenvector of
$\pi(T)$ whose eigenvalue has the maximal modulus $q^{m_i\alpha_\pi(i)}$.
By cyclicity $u=\pi(\Theta(P))y$ for some $P\in R$, and $\Theta(P)$
commutes with $T$. Hence
\[
 q^{km_i\alpha_\pi(i)}\norm u=\norm{\pi(\Theta(P))\pi(T^k)y}
 \le\norm{\pi(\Theta(P))}\,\norm{\pi(T^k)y}.
\]
Combining the two estimates, taking $k$-th roots and letting
$k\to\infty$,
\begin{equation}\label{eq:alphabound}
 \alpha_\pi(i)\le\min(i,n-i)\,\theta\qquad(1\le i<n).
\end{equation}
Consider a factor $\delta_b|\det|^{s_b}$ of $\pi$.

If $r_b=n$, central unitarity gives $s_b=0$. Suppose $r_b<n$.
For $t_b>0$ take $i=r_b$, $k_b=r_b$ and all other $k_c=0$;
then $r_bt_b\le\alpha_\pi(i)$, so $r_bt_b\le r_b\theta$. If $t_b<0$, take $i=n-r_b$, $k_b=0$ and
$k_c=r_c$ otherwise. The value is $\sum_{c\ne b}r_ct_c=-r_bt_b$, so
$r_b|t_b|\le r_b\theta$. Thus $|s_b|\le\theta$ for every block.

\emph{Proof of} (ii). The product $\Pi$ is irreducible, unitary and
generic by \cite[Section 2.1, pp.~4--5]{BH}. Its support is the
union of the support of $\Gamma_v$ and $n-d$ copies of the trivial
character, all unramified, so $\Pi^I\ne0$ by
\cite[Proposition in Section 4.3.6, p.~45]{We}. The adjoined blocks
have exponent zero, so $b(\Pi)=b(\Gamma_v)$. Since $\Gamma$
together with $n-d$ trivial idele class characters is admissible in
Theorem~\ref{th:list}, \eqref{eq:anylist} gives
$\norm{\Pi(c)}\le\norm{\rho(c)}$ for all $c\in\HH$. Let $\xi$ be a
unit $I$-fixed vector, cyclic by irreducibility.

Suppose a finite
tuple $(\ip{\xi}{\Pi(g_j)\xi})_j$ is not in the closed convex hull of
the tuples $(\ip f{\rho(g_j)f})_j$ over unit $f\in V_I(\rho)$. As in
Lemma~\ref{lem:one} a real separator is
$\ip\xi{\Pi(c)\xi}>\sup_f\ip f{\rho(c)f}$ for a self-adjoint $c\in\HH$.
Replace $c$ by $c+\kappa\one_I$ with $\kappa\ge\norm{\rho(c)}$. Then
$\rho(c+\kappa\one_I)$ is positive and vanishes off $V_I(\rho)$, so its norm is the
supremum of its unit forms on $V_I(\rho)$. This gives
$\norm{\Pi(c+\kappa\one_I)}>\norm{\rho(c+\kappa\one_I)}$, a
contradiction. A compact set meets finitely many double cosets of $I$,
on which these coefficients are constant. This
gives~\eqref{eq:weak} for $\xi$, and the cyclic extension at the end
of the proof of Lemma~\ref{lem:one} gives $\Pi\prec\rho$.

Finally~\eqref{eq:exponentid} follows from (i) and (ii).
\end{proof}

The proof also gives a quantitative growth bound for sign vectors in
the automorphic action itself, uniform over the spectrum:
\begin{equation}\label{eq:quantgrowth}
 \norm{\rho(\Theta_{\nu_i}^k\sg)}\ll_{n,q,i}
  (1+k)^{n!}\,q^{k m_i\min(i,n-i)\theta_n(E,v)} .
\end{equation}
No smaller value can replace $\theta_n(E,v)$ in~\eqref{eq:quantgrowth}
for all $i$ at once. Indeed the lower-bound argument at the end of the
proof of Proposition~\ref{prop:typerate}, applied at the single place
$v$ to a list made of one cusp and trivial characters, gives a sign
growth rate at least $m_i\min(i,n-i)|s_b|$ for a suitable $i$ and
each block exponent $s_b$ of that cusp.

For $S_n$ with its invariant probability, Theorem~\ref{th:list}
gives the same list formula. The sum-zero cocharacters $\nu_i$ and
the operators $\Theta_{\nu_i}$ obey the same Bernstein relations in
both Iwahori--Hecke algebras, so the proof of~\eqref{eq:quantgrowth}
applies to $\rho^{S_n}_{E,v}$. In fact $T^k\sg$ is a finite measure on
$S_n(F)$, so its norm on the special linear quotient equals its norm on
the general linear quotient by Subsection~\ref{subsec:det}, and the $G_n$
bound applies. Indeed, the sign projector of $S_n$ vanishes off
the $I'$-fixed vectors. On this space the norms agree for all
characters of the diagonal units, and the trivial character space
is the $I$-fixed space, where the two sign projectors agree.
Here and in Subsection~\ref{subsec:det} we use the full general linear
quotient of~\eqref{eq:anylist}.

Write $I=I_{G_n}$,
$I'=I_{S_n}=I\cap S_n(F)$, $U=\OO^\times$ and
$d(a)=\diag(a,1,\ldots,1)$, so that $I=I'd(U)$. Let $\HH'$ be the
Iwahori--Hecke algebra of $S_n$. The elements $\Theta_{\nu_i}$ lie in
both algebras.

\begin{lemma}\label{lem:SLspec}
Let $\tilde\pi$ be an irreducible unitary generic representation of
$G_n(F)$ with $H_{\tilde\pi}^I\ne0$. Let $\sigma$ be an irreducible
unitary representation of $S_n(F)$ with a unit $y\in V_-(\sigma)$, and
let $\iota\colon H_\sigma\to H_{\tilde\pi}$ be an $S_n(F)$-equivariant
isometry.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H_{\tilde\pi}^{I'}=H_{\tilde\pi}^I$. In particular
$\iota(H_\sigma^{I'})\subset H_{\tilde\pi}^I$, and on $H_{\tilde\pi}^I$
the finite Hecke generators and the operators $\Theta_{\nu_i}$ of the
two groups agree.
\item For $1\le i<n$ the spectral radius $r_i(\sigma)$ of
$\sigma(\Theta_{\nu_i})$ on $H_\sigma^{I'}$ is $q^{m_i\alpha_{\tilde\pi}(i)}$.
\item $\displaystyle b(\tilde\pi)=\max\Bigl(0,\ \max_{1\le i<n}
\frac{\log_q r_i(\sigma)}{m_i\min(i,n-i)}\Bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As recalled in Subsection~\ref{subsec:det}, $d(U)$ normalizes $I'$ and
every double coset $I'\dot wI'$ with $w$ in the affine Weyl group of
$S_n$, and it preserves Haar measure on $S_n(F)$. Hence $d(U)$ acts on
$H_{\tilde\pi}^{I'}$ and commutes there with $\HH'$. Since $U$ is
compact abelian and acts unitarily, this space is the closed orthogonal
sum of the spaces $W_\eta$ on which $d(u)$ acts by $\eta(u)$, for
characters $\eta$ of $U$, with $\HH'$-linear orthogonal projections. Suppose $W_\eta\ne0$
and let $\mu$ be the unitary character of $F^\times$ with
$\mu|_U=\eta^{-1}$ and $\mu(\vpi)=1$. Then
$\tilde\pi\otimes(\mu\circ\det)$ has nonzero $I$-fixed vectors, since
$I=I'd(U)$.

By \cite[Proposition in Section 4.3.6, p.~45]{We} the
supercuspidal supports of $\tilde\pi$ and of its twist consist of
unramified characters. The second support is the first twisted by
$\mu$, since twisting by $\mu\circ\det$ commutes with parabolic
induction. Hence $\mu$ is unramified and $\eta=1$. As $W_1=H_{\tilde\pi}^I$,
this proves the first assertion. For the rest let $w$ be in the affine
Weyl group of $S_n$, with a representative in $S_n(F)$. The map
$I'\dot wI'/I'\to I\dot wI/I$ is surjective since
$I\dot wI=I'd(U)\dot wI=I'\dot w\,d(U)I=I'\dot wI$, with the diagonal
units permuted by $\dot w$. It is injective since $I\cap S_n(F)=I'$.

With $\vol(I)=\vol(I')=1$, both double cosets therefore act on $I$-fixed
vectors as the same sum of translates. So $T_w$ of $S_n$ and $T_w$ of
$G_n$ agree on $H_{\tilde\pi}^I$. This is a property of the groups
alone, and $c\mapsto\tilde c$, $T_w\mapsto T_w$, is an algebra
homomorphism $\HH'\to\HH$ compatible with these actions. It carries the
finite generators to the finite generators and $\Theta_{\nu_i}$ to
$\Theta_{\nu_i}$, since $t_{\nu_i}$ has the same length in both
groups.

(b) By (a), $\iota$ identifies $H_\sigma^{I'}$ with an
$\HH'$-submodule of $H_{\tilde\pi}^I$, and $\iota(y)\in V_-(\tilde\pi)$.
The eigenvalues of $\sigma(T)$, $T=\Theta_{\nu_i}$, are therefore among
those of $\tilde\pi(T)$, whose largest modulus is
$q^{m_i\alpha_{\tilde\pi}(i)}$ by the triangularity computation recalled
in the proof of Theorem~\ref{th:exponent}. This uses only that
$\tilde\pi$ is irreducible, unitary, generic, and has Iwahori fixed
vectors, so that~\eqref{eq:blocks} holds with blocks of unramified
support. Conversely $\iota(y)$ is cyclic for $R$ on $H_{\tilde\pi}^I$,
as shown there.

If $u=\tilde\pi(\Theta(P))\iota(y)$ is an eigenvector of
$\tilde\pi(T)$ of maximal modulus, then
\[
 q^{km_i\alpha_{\tilde\pi}(i)}\norm u
 \le\norm{\tilde\pi(\Theta(P))}\,\norm{\iota\,\sigma(T^k)y}
 \le\norm{\tilde\pi(\Theta(P))}\,\norm{\sigma(T)^k|_{H_\sigma^{I'}}} .
\]
Here $H_\sigma^{I'}$ is finite-dimensional by Lemma~\ref{lem:smooth}, so
by Gelfand's formula $\norm{\sigma(T)^k|_{H_\sigma^{I'}}}^{1/k}\to
r_i(\sigma)$. Taking $k$-th roots gives
$q^{m_i\alpha_{\tilde\pi}(i)}\le r_i(\sigma)$.

(c) Put $\beta=\max_i\alpha_{\tilde\pi}(i)/\min(i,n-i)$. The
allocation bound in the proof of Theorem~\ref{th:exponent}(i), with
$|t_b|\le b(\tilde\pi)$ and central unitarity, gives $\beta\le
b(\tilde\pi)$. If $b(\tilde\pi)>0$, a block with $|s_b|=b(\tilde\pi)$
has $r_b<n$, since a single block has $s_b=0$ by central unitarity.
The block argument at the end of that proof then gives
$\alpha_{\tilde\pi}(i)\ge r_b|t_b|\ge\min(i,n-i)|s_b|$ for $i=r_b$ or
$i=n-r_b$, so $\beta\ge b(\tilde\pi)$. Hence
$b(\tilde\pi)=\max(0,\beta)$. The value $\beta$ can be negative, for
instance $\alpha(i)=-i(n-i)/2$ for the Steinberg representation. Now
use (b).
\end{proof}

Call a unitary representation $\pi$ of $S_n(F)$ \emph{generic Iwahori}
if it is irreducible, has nonzero $I'$-fixed vectors and is generic as
in~\eqref{eq:whit}. Lemma~\ref{lem:sign} gives $V_-(\pi\circ\tau)\ne0$
with $\tau=d_0\circ\Ad(n_{w_0})$, where $d_0$ is the diagonal
conjugation of that proof. On the standard weights it multiplies by
powers of $\vpi$, so $\tau=\Ad(g_0)$ on $S_n(F)$ with
$g_0\in G_n(E)\subset G_n(F)$ a diagonal matrix times $n_{w_0}$. A
representation $\tilde\pi$ of $G_n(F)$ contains $\pi$ in its
restriction exactly when it contains $\pi\circ\tau$, through
$\tilde\pi(g_0)$.

By Lemma~\ref{lem:SLspec}(c) the number
\[
 b(\pi)=b(\tilde\pi)
\]
is therefore the same for all irreducible unitary generic $\tilde\pi$
of $G_n(F)$ with Iwahori fixed vectors whose restriction to $S_n(F)$
contains $\pi$. It equals the right side of (c) for
$\sigma=\pi\circ\tau$. No uniqueness theorem for restrictions is used.
The proof of Lemma~\ref{lem:SLspec}(b),(c) with $\tilde\pi$ itself in
place of $\sigma$ gives the corresponding intrinsic formula for $G_n$:
for $\pi$ as in~\eqref{eq:blocks},
\[
 b(\pi)=\max\Bigl(0,\ \max_{1\le i<n}
 \frac{\log_q r_i(\pi)}{m_i\min(i,n-i)}\Bigr),
\]
where $r_i(\pi)$ is the spectral radius of $\pi(\Theta_{\nu_i})$ on
$H_\pi^I$.

For completeness, if $\pi\prec\lambda$ then the norm
comparison on $\Theta_{\nu_i}^k=N_{t_{k\nu_i}}$ and
Lemma~\ref{lem:reg} bound each power polynomially in $k$.
Thus $r_i(\pi)\le1$ for every $i$ and the intrinsic formula
gives $b(\pi)=0$. In degree one the exponent is always zero.
Together with the comparison preceding the proof of
Theorem~\ref{th:exponent}, this establishes the equivalence
of the two temperedness criteria used here.

We next refine~\eqref{eq:exponentid} by comparing the spectral
radius for each $\nu_i$ separately.

\begin{cor}[Local exponent bounds]\label{cor:profile}
In the setting of Theorem~\ref{th:exponent}, for $1\le i<n$ let
$A_i(E,v)$ be the supremum of $\alpha_{\Pi_z}(i)$ over the local
inductions $\Pi_z$ attached to the cuspidal data of
Theorem~\ref{th:list} for $G_n$. Then $A_i(E,v)\ge0$ and
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\lim_k\norm{\rho^{G_n}_{E,v}(\Theta_{\nu_i}^k\sg)}^{1/k}
=q^{m_iA_i(E,v)}$.
\item $\sup\alpha_\pi(i)=A_i(E,v)$, the supremum over all $\pi$
satisfying the hypotheses of Problem~\ref{prob} for $G_n$ at $v$.
\item $\theta_n(E,v)=\max_{1\le i<n}A_i(E,v)/\min(i,n-i)$.
\end{enumerate}
\end{cor}

\begin{proof}
The list of $n$ trivial characters gives $\alpha(i)=0$, since its
blocks have degree one and exponent zero, so $A_i(E,v)\ge0$. Put
$T=\Theta_{\nu_i}$. By the proof of Theorem~\ref{th:exponent}(i),
$\norm{\rho(T^k\sg)}=\sup_z\norm{\Pi_z(T^k)y_z}$, and~\eqref{eq:remainder}
bounds each term by $C(1+k)^{n!}\max(1,q^{m_i\alpha_{\Pi_z}(i)})^k$ with
$C$ independent of $z$. This gives the upper bound in (a). For the
lower bound fix $z$. Since $y_z$ is cyclic for $R$, an eigenvector
$u=\Pi_z(\Theta(P))y_z$ of $\Pi_z(T)$ of maximal modulus gives
$q^{km_i\alpha_{\Pi_z}(i)}\norm u\le\norm{\Pi_z(\Theta(P))}
\norm{\rho(T^k\sg)}$. This proves (a).

In (b) the same inequality with $\pi$ and $y\in V_-(\pi)$, and with
$\norm{\pi(T^k)y}\le\norm{\rho(T^k\sg)}$ from~\eqref{eq:pirho},
gives $\alpha_\pi(i)\le A_i(E,v)$ by (a). Conversely every $\Pi_z$
satisfies the hypotheses of Problem~\ref{prob}. It is irreducible,
unitary and generic by \cite[Section 2.1, pp.~4--5]{BH}, it has
Iwahori fixed vectors by unramified support, and $\Pi_z\prec\rho$ by
the argument in the proof of Theorem~\ref{th:exponent}(ii)
using~\eqref{eq:anylist}.

For (c), the formula above gives
$b(\pi)=\max(0,\max_i\alpha_\pi(i)/\min(i,n-i))$. Take the supremum over
$\pi$, use~\eqref{eq:exponentid} and (b), and recall $A_i(E,v)\ge0$.
\end{proof}

\begin{theorem}[Special linear groups]\label{th:SLblocks}
Fix $n\ge2$, a number field $E$ and a finite place $v$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\pi$ satisfy the hypotheses of Problem~\ref{prob} for $S_n$
at $v$. Then $\pi$ is unitarily equivalent to a subrepresentation of the
restriction to $S_n(F)$ of an irreducible unitary generic representation
$\tilde\pi$ of $G_n(F)$ with Iwahori fixed vectors, and
$b(\pi)=b(\tilde\pi)\le\theta_n(E,v)$.
\item For each $\Gamma$ in the definition of $\theta_n(E,v)$, some
irreducible summand of the restriction of $\Pi=\Gamma_v\times1\times
\cdots\times1$ to $S_n(F)$ satisfies the hypotheses of
Problem~\ref{prob} for $S_n$ at $v$ and has $b=b(\Gamma_v)$.
\end{enumerate}
Consequently~\eqref{eq:exponentid} holds also for $S_n$.
\end{theorem}

\begin{proof}
Let $L_0=Z(F)S_n(F)=\{g:\det g\in F^{\times n}\}$.
It is normal and open of finite index, since $F^{\times n}$ is open
(Subsection~\ref{subsec:det}) and $F^\times/F^{\times n}$ is finite. Fix
representatives $g_1,\ldots,g_r$ of $L_0\backslash G_n(F)$.

\emph{Proof of (i).} Let $\sigma=\pi\circ\tau$. Then
$\sigma\prec\rho^{S_n}_{E,v}$ by Lemma~\ref{lem:sign}, and we fix a
unit $y\in V_-(\sigma)$.

\emph{Step 1. A representation of $G_n(F)$ whose restriction contains $\sigma$.} The
finite central subgroup $\mu_n(F)=Z(F)\cap S_n(F)$ acts on $\sigma$ by
a character $\omega_0$, by Schur's lemma. Choose $m$ with
$(1+\fp^m)\cap\mu_n(F)=\{1\}$. Then $\omega_0$ extends from
$\mu_n(F)\subset U/(1+\fp^m)$ to this finite abelian group, and then to
a unitary character $\omega$ of $F^\times=\vpi^{\Z}U$ with
$\omega(\vpi)=1$. The formula $\sigma_0(zs)=\omega(z)\sigma(s)$ is
consistent on $\mu_n(F)$ and defines an irreducible unitary
representation of $L_0$, continuous because multiplication
$Z(F)\times S_n(F)\to L_0$ is open by the open mapping theorem for
second countable locally compact groups.

Let $V$ be the space of functions $f\colon G_n(F)\to H_\sigma$ with
$f(xg)=\sigma_0(x)f(g)$ for $x\in L_0$. Give it the norm
$\sum_{j}\norm{f(g_j)}^2$ and let $G_n(F)$ act by right translation
$R$. Since $L_0$ is open of finite index, this is a strongly continuous
unitary representation. Evaluation at the $g_j$ identifies $V|_{L_0}$
with $\bigoplus_j\sigma_0\circ\Ad(g_j)$, a finite sum of irreducible
representations. A $G_n(F)$-intertwiner $B$ of $V$ is determined by the
$L_0$-intertwiner $f\mapsto(Bf)(1)$ from $V|_{L_0}$ to $\sigma_0$, since
$(Bf)(g)=(BR_gf)(1)$. By Schur's lemma
$\dim\Hom_{L_0}(\sigma_0\circ\Ad(g_j),\sigma_0)\le1$.

Hence the commutant of $V$ is a $*$-algebra of dimension at most $r$. A
decomposition of its unit into minimal projections writes $V$ as an
orthogonal sum of irreducible closed subrepresentations, with
projections $P_l$ commuting with $G_n(F)$. The map with
$\iota_0(v)(x)=\sigma_0(x)v$ for $x\in L_0$, zero off $L_0$, is an
$L_0$-equivariant isometry $H_\sigma\to V$. Choose $l$ with
$C=P_l\iota_0\ne0$. Then $C^*C$ commutes with $\sigma$, so it is a
scalar $c>0$, and $\iota=c^{-1/2}C$ is an $L_0$-equivariant isometry of
$H_\sigma$ into the irreducible summand $\tilde\pi_0=P_lV$.

\emph{Step 2. An Iwahori fixed vector.} The space $H_{\tilde\pi_0}^{I'}$
is finite-dimensional. Indeed the $I'$-fixed vectors of
$\sigma\circ\Ad(g_j)$ are the vectors of $\sigma$ fixed by the open
compact subgroup $g_jI'g_j^{-1}$ of $S_n(F)$. It contains a principal
congruence subgroup, so Lemma~\ref{lem:smooth} applies. As in the proof
of Lemma~\ref{lem:SLspec}(a), $H_{\tilde\pi_0}^{I'}$ is the orthogonal
sum of $\HH'$-stable spaces $W_\eta$, with $\HH'$-linear orthogonal
projections $p_\eta$. Since $\iota(y)\ne0$, we have $p_\eta\iota(y)\ne0$ for some $\eta$.

Let $\mu$ be the unitary character with $\mu|_U=\eta^{-1}$ and
$\mu(\vpi)=1$, and put $\tilde\pi=\tilde\pi_0\otimes(\mu\circ\det)$. It
is irreducible and unitary, it has the same restriction to $S_n(F)$, and
$p_\eta\iota(y)$ is fixed by $d(U)$ and by $I'$, hence by $I$. Also
$p_\eta\iota(y)$ is a sign vector, because $\sg\in\HH'$ and the finite
Hecke generators of the two groups agree on $I$-fixed vectors
(Subsection~\ref{subsec:det}). So $\tilde\pi$ is generic by the last
assertion of Lemma~\ref{lem:sign}.

\emph{Step 3. The exponent.} By Lemma~\ref{lem:SLspec} for $\tilde\pi$,
$\sigma$ and $\iota$, the vector $\iota(y)$ is already $I$-fixed and
$b(\tilde\pi)$ is given by the spectral radii $r_i(\sigma)$. As
$H_\sigma^{I'}$ is a simple $\HH'$-module by Lemma~\ref{lem:smooth}, and
$\HH'=\bigoplus_{a\in W}\Theta(\C[Y'])T_a$ for the sum-zero lattice
$Y'$, the sign vector $y$ is cyclic for $\Theta(\C[Y'])$ there.
Hence, with $T=\Theta_{\nu_i}$,
\[
 r_i(\sigma)\le\limsup_k\norm{\sigma(T^k)y}^{1/k}
 \le\limsup_k\norm{\rho^{S_n}_{E,v}(T^k\sg)}^{1/k}
 \le q^{m_i\min(i,n-i)\theta_n(E,v)} .
\]

The first inequality uses an eigenvector $u=\sigma(\Theta(P))y$ of
maximal modulus as in Lemma~\ref{lem:SLspec}(b). The second uses
$\norm{\sigma(c)}\le\norm{\rho^{S_n}_{E,v}(c)}$ for $c\in\HH'$, proved
as in Theorem~\ref{th:exponent}(i). The third is the $S_n$ form
of~\eqref{eq:quantgrowth}. Lemma~\ref{lem:SLspec}(c) gives
$b(\tilde\pi)\le\theta_n(E,v)$. Finally $\pi(s)=\sigma(g_0^{-1}sg_0)$,
so $\tilde\pi(g_0)\iota$ is an $S_n(F)$-equivariant isometry of
$H_\pi$ into $H_{\tilde\pi}$.

\emph{Proof of (ii).} The representation $\Pi$ is irreducible,
unitary, generic and has $I$-fixed vectors, as in the proof of
Theorem~\ref{th:exponent}(ii). Its restriction to $L_0$ is a finite
orthogonal sum of irreducible representations. Indeed
$\Hom_{L_0}(\Pi,\Pi)$ is isomorphic to
$\Hom_{G_n(F)}(\Pi,\mathrm{Ind}_{L_0}^{G_n(F)}\Pi|_{L_0})$ by
$B\mapsto(h\mapsto(g\mapsto B\Pi(g)h))$, and $f\mapsto(g\mapsto
\Pi(g)^{-1}f(g))$ identifies the induced representation with $\Pi$
tensored with the permutation representation on $L_0\backslash G_n(F)$.
That is the sum of the twists of $\Pi$ by the $r$ characters of the
finite abelian group $G_n(F)/L_0$. So the commutant has dimension at
most $r$ by Schur's lemma.

Since $Z(F)$ acts by scalars, the summands
stay irreducible on $S_n(F)$. Their orthogonal projections commute with
$\HH'$, so some summand $\pi_0$ contains a nonzero image of a unit
$y\in V_-(\Pi)$, which is a sign vector. Here $V_-(\Pi)\ne0$ by
Lemma~\ref{lem:sign}, since for $G_n$ the twist $\tau$ is conjugation
by an element of $G_n(F)$, as in the proof of
Theorem~\ref{th:exponent}(i). By the last assertion of
Lemma~\ref{lem:sign}, $\pi_0$ is generic, and $b(\pi_0)=b(\Pi)=b(\Gamma_v)$
by the definition above.

It remains to show $\pi_0\prec\rho^{S_n}_{E,v}$. Let $c\in\HH'$. By
Subsection~\ref{subsec:det}, the norm of $c$ on the special
linear quotient equals its norm on the general linear quotient,
$c$ has the same norm on each character space of
$d(U)$ in the $I'$-fixed vectors, and on the trivial one, the
$I$-fixed vectors, it acts as an element $\tilde c\in\HH$. Hence
$\norm{\rho^{S_n}_{E,v}(c)}=\norm{\rho^{G_n}_{E,v}(\tilde c)}$. By
Lemma~\ref{lem:SLspec}(a), $c$ and $\tilde c$ also agree on
$H_\Pi^{I'}=H_\Pi^I$. With~\eqref{eq:anylist} this gives
\[
 \norm{\pi_0(c)}\le\norm{\Pi(c)}=\norm{\Pi(\tilde c)}
 \le\norm{\rho^{G_n}_{E,v}(\tilde c)}=\norm{\rho^{S_n}_{E,v}(c)} .
\]
The separator argument in the proof of Theorem~\ref{th:exponent}(ii),
with $I'$ and $\HH'$ in place of $I$ and $\HH$, now gives
$\pi_0\prec\rho^{S_n}_{E,v}$.
\end{proof}

For $\theta_n(E,v)=0$ the representation $\tilde\pi$ in (i) is tempered by
\cite[Proposition 4.3.7(2), p.~46]{We}. Its restriction to $S_n(F)$ is
then weakly contained in the regular representation. This follows from
Proposition~\ref{prop:coeffbound} below with $\theta=0$, applied to
$\tilde\pi$ in place of the use of Theorem~\ref{th:exponent} in the
proof of Corollary~\ref{cor:Lp}, and from part (ii) of that proof with
$k=1$. Hence so is $\pi$. This recovers the implication from
temperedness of cusps to Problem~\ref{prob} for $S_n$ in
Theorem~\ref{th:cusp}. Through $b(\pi)=b(\tilde\pi)\le\theta_n(E,v)$,
the bounds of Corollary~\ref{cor:uncond} hold for the representations in
Problem~\ref{prob} for $S_n$ as well.

Both conclusions of Corollary~\ref{cor:Lp}, stated below, also hold for
$S_n$. Let $\pi$
and $\tilde\pi$ be as in Theorem~\ref{th:SLblocks}(i), put
$\theta=\theta_n(E,v)$, and let $\sigma=\pi\circ\tau$ with a unit vector
$y\in V_-(\sigma)$, as in Lemma~\ref{lem:sign}. Here $\tau=\mathrm{Ad}(g_0)$
with $g_0\in G_n(E)$. Since $\tilde\pi\circ\mathrm{Ad}(g_0)$ is equivalent to
$\tilde\pi$ through $\tilde\pi(g_0)$, the representation $\sigma$ is
equivalent to a subrepresentation of $\tilde\pi|_{S_n(F)}$ through an
equivariant isometry $\iota$.

By Lemma~\ref{lem:SLspec}(a), $\iota(y)$ is
$I$-fixed and the finite Hecke generators of the two groups agree on it,
so $\iota(y)\in V_-(\tilde\pi)$. Moreover $\tilde\pi$ has the
form~\eqref{eq:blocks} with $\max|s_j|=b(\tilde\pi)\le\theta$. Thus the two
hypotheses of Proposition~\ref{prop:coeffbound} hold for $\tilde\pi$ and
$\iota(y)$. Put $\tilde\phi(g)=\ip{\iota(y)}{\tilde\pi(g)\iota(y)}$. The
proof of Corollary~\ref{cor:Lp}(i) uses only~\eqref{eq:coeffbound} for
$\tilde\phi$. It shows that for $p>p_n(\theta)$ and $g_1,g_2\in S_n(F)$
the function $x\mapsto\tilde\phi(g_1^{-1}xg_2)$ lies in $L^p(S_n(F))$. For
$x\in S_n(F)$ this function equals $\ip{\sigma(g_1)y}{\sigma(x)\sigma(g_2)y}$.

Hence for all $u,u'$ in $\spanC\sigma(S_n(F))y$ the function
$|\ip u{\sigma(g)u'}|$ lies in $L^p(S_n(F))$. This subspace equals
$\spanC\pi(S_n(F))y$, which is dense in $H_\pi$ and invariant under
$\pi(S_n(F))$. The coefficients of $\pi$ are those of $\sigma$ composed
with $\tau^{-1}$, and $\tau^{-1}$ preserves Haar measure on $S_n(F)$, since
$\mathrm{Ad}(g_0)$ has determinant one on the Lie algebra. So the same
holds for $\pi$. The proof of Corollary~\ref{cor:Lp}(ii) uses only these
integrability statements, smoothness of the dense subspace and the
power argument of \cite[Theorem 1, p.~98]{CHH}, given there in
this setting. It therefore shows that
the $k$-fold tensor power of $\pi$ is weakly contained in the regular
representation of $S_n(F)$ for every integer
$k\ge1/(1-2\theta/\lceil n/2\rceil)$. By Corollary~\ref{cor:uncond},
$k=2$ is allowed for every $n\ge2$.

\begin{cor}[Products]\label{cor:products}
Let $G=G_1\times\cdots\times G_k$ be the block direct sum of Chevalley
realizations $G_j$, with the product probability measure on its
quotient, and suppose that $V_-(\rho^{G_j}_{E,v})\ne0$ for each $j$. Then
Problem~\ref{prob} holds for $G$ at $(E,v)$ if and only if it holds for
every $G_j$ at $(E,v)$. In particular, for $G=\prod_jS_{n_j}$, a product
of standard special linear groups with all $n_j\ge2$, it holds if and only
if, for every unitary cuspidal representation $\Gamma$ of $G_d$ over $E$
with $d\le\max_jn_j$ and $\Gamma_v^{I_d}\ne0$, the local factor $\Gamma_v$
is weakly contained in the regular representation of $G_d(F)$.
\end{cor}

\begin{proof}
By Section~\ref{sec:model} the Cartan matrix need not be
indecomposable. Thus $G$ is a Chevalley realization, and
Theorem~\ref{th:criterion} applies to it. As noted in
Section~\ref{sec:split}, $G(R)=\prod_jG_j(R)$ for every ring $R$, and the
quotient of $G$ is the product of the quotients. Hence
$\rho=\rho^G_{E,v}$ is the completed tensor product of the
$\rho_j=\rho^{G_j}_{E,v}$. The Iwahori subgroup, the finite Weyl group and
the extended affine Weyl group are products, and lengths add. The sign
projector of $G$ is the tensor product of the commuting sign projectors
of the factors, so $V_-(\rho)$ is the completed tensor product of the
$V_-(\rho_j)$. For $w=(w_j)$ and $g=(g_j)\in I\dot wI$ put
$A_j=q^{\ell(w_j)/2}P_j\rho_j(g_j)P_j$, with $P_j$ the projection onto
$V_-(\rho_j)$. The left side of~\eqref{eq:D} for $G$ is the coefficient
of $\bigotimes_jA_j$ at $f$.

Let $\omega(A)$ denote the numerical radius of $A$. By~\eqref{eq:D}
for $G_j$ and the numerical radius inequality,
\[
       \|A_j\|\le2\omega(A_j)\le2C_j(1+\ell(w_j))^{D_j}.
\]
Consequently
\[
 \Big\|\bigotimes_jA_j\Big\|\le\prod_j2C_j(1+\ell(w_j))^{D_j}
 \le 2^k\prod_jC_j\,(1+\ell(w))^{\sum_jD_j},
\]
which is~\eqref{eq:D} for $G$. This direction does not use the hypothesis
$V_-(\rho_j)\ne0$. Conversely, suppose~\eqref{eq:D} holds for $G$. Fix
$j$ and unit vectors $f_i\in V_-(\rho_i)$ for $i\ne j$. For every
$f_j\in V_-(\rho_j)$ take $w_i=1$ and $g_i=1$ for $i\ne j$, and
$f=f_j\otimes\bigotimes_{i\ne j}f_i$. Then~\eqref{eq:D} for $G$
gives~\eqref{eq:D} for $G_j$ with the
same constants. Theorem~\ref{th:criterion} applied to $G$ and to each
$G_j$ gives the first assertion.

For $G_j=S_{n_j}$ we have $V_-(\rho_j)\ne0$, since
\eqref{eq:list} with $b=1$ and $n_j$ trivial characters
gives $\norm{\rho_j(\sg)}=1$. Theorem~\ref{th:cusp} for each factor gives
the last assertion, the conditions for $d\le n_j$ being contained in
those for $d\le\max_in_i$.
\end{proof}

\subsection{Bounds at finite places from the symmetric and exterior squares}
\label{subsec:twosquares}

\sectionopening{In this subsection, we apply the symmetric and exterior
square functional equations to bound the cuspidal exponents in
Theorem~\ref{th:exponent} for $n\le4$.}

The degree-four bound is due to Blomer and Brumley
\cite[Theorem 1, p.~583]{BB}. They leave the calculation at
ramified finite places to the reader after (6.5) on p.~600.
We give the details for representations with Iwahori invariants
and include the estimates in degrees two and three. The proof
is independent of the arithmetic estimates used later.

First, a ramified character may have unramified square. For example,
a nontrivial quadratic character of the residue field gives a
character of conductor exponent one whose square is trivial on
units. The unramified Euler quotient then remains in the gamma
factor. To apply the Gauss sum formula of
\cite[(3.7), p.~592]{BB}, we take the difference of two congruence
conditions, which removes these characters.

Second, a real twist of a Steinberg representation need not
contribute twice its exponent on the kernel of monodromy in the
symmetric square. For a block of degree two we therefore also
use its exterior square.

\begin{prop}\label{prop:squareprime}
Let $\Pi$ be a unitary cuspidal representation of
$\GL_d(\A_E)$. We take $R_0=\operatorname{Sym}^2$ for
$d=3,4,5$, and also allow $R_0=\bigwedge^2$ for $d=4$.
Write $m=\dim R_0$, so $m=d(d+1)/2$ or $6$. For $d=5$, let $x_w$
be the largest modulus of a Satake parameter at a good place $w$
and assume that
\begin{equation}\label{eq:sqgood}
   \sum_{w\ {\rm good}} x_w^2(Nw)^{-1-\eps}<\infty
                                      \qquad(\eps>0).
\end{equation}

For a finite place
$\fp$ put $P=N\fp$ and write $\rho_\fp=R_0(\phi_{\Pi_\fp})$
for the indicated square of the local parameter. Then
\begin{equation}\label{eq:rootest}
 L(s,\rho_\fp)=\prod_{i=1}^{r}(1-\beta_i P^{-s})^{-1}
 \quad\Longrightarrow\quad
               |\beta_i|\le P^{(m-1)/(m+1)}
                  \qquad(1\le i\le r).
\end{equation}
In particular, if $\Pi_\fp$ has Iwahori invariants, then
$b(\Pi_\fp)\le5/14$ for $d=3$ and $b(\Pi_\fp)\le9/22$ for $d=4$.
For $d=4$ the bound improves to $5/14$ when there is a complementary
pair of degree-two factors.
\end{prop}

\begin{proof}
The averaging method is due to Blomer and Brumley
\cite[Sections 4 and 6, pp.~593--594, 598--600]{BB}.
We average over congruence conditions for an arbitrary integral
ideal, retaining the coefficients at each fixed finite place.
This gives simultaneous bounds for consecutive coefficients at
the given prime. Throughout the proof the implied constants may
depend on $\Pi$, $E$ and the fixed smooth weights.

\proofstep{Local parameters and absolute convergence}
After twisting by an imaginary power of the determinant modulus,
we may suppose that the central character is trivial on the
positive real section of the idèle norm. This preserves the
moduli in~\eqref{eq:rootest} and the real exponents. We use
geometric Frobenius. For $\rho_w=(r_w,N_w)$ on $V_w$ at a finite
place the inverse roots are the eigenvalues on
$(\ker N_w)^{I_w^{\rm in}}$, where $I_w^{\rm in}$ denotes
inertia. Put $P_w=Nw$.

Each local component of $\Pi$ is
unitary and generic by \cite[Theorem 3.6, p.~25 and
Corollary 4.1.2, p.~33]{Co}. Its parameter is a sum of
bounded Weil representations with real twists $t$ satisfying
$|t|<1/2$, tensored with irreducibles of the Deligne $\SL_2$.
See \cite[Section 2.1, pp.~4--5]{BH} and
\cite[Sections 3.1.10--3.2.1, pp.~36--37 and
4.3.2--4.3.7, pp.~44--46]{We} for the classification and
normalizations. In either square the real twists are $t+t'>-1$.
On the kernel of monodromy a Deligne summand of dimension $j$
adds $(j-1)/2$ to this exponent. Thus $|\beta|<P_w$ for every
inverse root $\beta$.

Let $a(\mathfrak a)$ be the coefficients of the product of
these $L$-factors over all finite places. For every $\eps>0$,
\begin{equation}\label{eq:sqabs}
      \sum_{\mathfrak a}
         |a(\mathfrak a)|(N\mathfrak a)^{-1-\eps}<\infty .
\end{equation}
For $d=3,4$, define $x_w$ as in degree five.
Then~\eqref{eq:sqgood} follows from Brumley's positive series
\cite[Section 3, p.~25, Corollary 8 and the following
paragraph, p.~27]{Br}. For $d=3$ the exterior power
hypotheses there are empty.
For $d=4$ the only exterior power required is the second,
for which Brumley applies Kim's theorem \cite{Ki}.

We use only convergence at good primes for the fixed representation
$\Pi$. At such a prime the inverse roots of either square have modulus at most
$x_w^2$. The series of absolute coefficients is
therefore majorized locally by
$(1-x_w^2 P_w^{-1-\eps})^{-m}$ with
$x_w^2P_w^{-1-\eps}\le 2^{-\eps}$. The product converges.
The remaining finite set of factors converges by the
preceding paragraph. The same proof gives~\eqref{eq:sqabs}
for the coefficients $a^\vee$ of the dual.

\proofstep{A difference of congruence conditions}
Use normalized absolute values, in particular the squared
modulus at a complex place. Give local multiplicative units
at finite places and angular groups at infinity mass one.
Use $d\log |t|_w$ in the remaining real directions. Fix a
smooth radial weight $h_w$ supported in $(1/2,2)$ with
$h_w(1)=1$ at each infinite place. For a nonzero integral
ideal $\mathfrak b$ write $X=N\mathfrak b$, and choose an
idèle $z$ with finite ideal $\mathfrak b^2$, equal to one
at infinity and outside the divisors of $\mathfrak b$.
Thus $|z|=X^{-2}$.

Let $\mathfrak q$ of norm $R$ be a good prime not dividing
$\mathfrak b$, the different or $6$, and let $k$ be its
residue field. Use the weight $g=\prod_w g_w$ on idèles
with $g_w(t)=h_w(|t|_w)$ at infinity. At every finite place
other than $\mathfrak q$, including the ramified ones, set
\[
    g_w(\varpi_w^{2j}u)=a(w^j)\qquad
           (j\ge0,\ u\in\OO_w^\times)
\]
and set $g_w$ equal to zero at all other valuations.
At $\mathfrak q$ take the following function on the units,
\[
      g_{\mathfrak q}(u)
         =\one_{\bar u=1}-\one_{\bar u=4},
\]
extended by zero. Define
$G(x;\mathfrak q)=\sum_{\gamma\in E^\times}g(\gamma x)$.
This sum is locally finite. On a relatively compact
neighbourhood fixing the finite valuations, the nonzero
terms have bounded denominators and bounded size at all
infinite embeddings.

Let $M$ be the number of such primes of norm in $[Q,2Q)$.
For $X\asymp Q^{(m+1)/2}$ we claim that
\begin{equation}\label{eq:sqisolate}
 \left|\sum_{\mathfrak q}G(z;\mathfrak q)-M a(\mathfrak b)\right|
                         \ll_\eps X^{1+\eps}.
\end{equation}
Indeed $\gamma=1$ gives the main term, and $\gamma=4$ is
excluded at infinity. A contributing $\gamma$ has
$(\gamma)\mathfrak b^2=\mathfrak a^2$ with $\mathfrak a$
integral and $N\mathfrak a\asymp X$ by the product formula.
For fixed $\mathfrak a$ the ratios of admissible generators
are units in a fixed compact region at infinity. Hence there are
$O_E(1)$ admissible generators.

If $\gamma\ne1,4$, the ideals $(\gamma-i)\mathfrak b^2$ for $i=1,4$
are nonzero integral ideals of norm $O_E(X^2)$. Since
$X\asymp Q^{(m+1)/2}$, at most $O_{E,m}(1)$ primes of norm in
$[Q,2Q)$ divide either ideal. The error is therefore
$\ll\sum_{N\mathfrak a\ll X}|a(\mathfrak a)|$, which
suffices by~\eqref{eq:sqabs}. The constants may include
the two comparability constants for $X$.

\proofstep{Characters and the functional equation}
For $c=1/2+\eps$ we next prove
\begin{equation}\label{eq:sqindividual}
      |G(z;\mathfrak q)|\ll_\eps
                   X^{1-2c} R^{2mc-(m+1)/2}
\end{equation}
for arbitrary $X$ and $R$. Use the local Mellin transforms
\[
  \widehat g_w(s,\xi)=
       \int g_w(t)\xi(t)|t|_w^s\,d^\times t .
\]
Let $\omega$ be a unitary Hecke character trivial on the positive
real norm section. For the product transform to be nonzero,
$\omega_w$ must be unramified at every finite $w\ne\mathfrak q$
and trivial on the angular subgroup at infinity. Thus
$\omega_w(t)=|t|_w^{i\tau_w}$ at infinity.

At $\mathfrak q$ its
restriction to the units must factor through a character $\eta$
of $k^\times$. The local transform there
is $(1-\eta(4))/(R-1)$. Its nonvanishing implies $\eta^2\ne1$
since $4=2^2$ in $k$. For each character with nonzero transform,
$U=\Pi\otimes(\omega\circ\det)$ therefore satisfies
$U^\vee\not\simeq U\otimes|\det|^{it}$ for every $t\in\R$. Indeed
at $\mathfrak q$ its parameter has scalar inertia character
$\eta$, distinct from $\eta^{-1}$, since $\Pi_{\mathfrak q}$
is unramified. Also $L_{\mathfrak q}(s,U,R_0)=1$ since the
square parameter has no inertia invariants.

Write $F_\omega(s)$ for the product of the finite
$L$-factors of $R_0(\phi_U)$. By local twisting,
$R_0(\phi_{U_w})=\rho_w\otimes\omega_w^2$. At finite
places we use \cite[Theorem 1.2.2(1),(3)--(5), p.~13]{We}
for twisting, determinants and duality. On $\Re s=c$
the product transform is
\begin{equation}\label{eq:sqprimal}
    \frac{1-\eta(4)}{R-1}\,
    F_\omega(2s)\prod_{w\mid\infty}
                        \widehat h_w(s+i\tau_w),
\end{equation}
where $\widehat h$ denotes the radial Mellin transform.
To move the line of integration we need entireness, finite order and the
functional equation.

\begin{enumerate}
\item The character twists $U$ are cuspidal with the
central normalization of \cite[p.~3]{FL}. For the characters with
nonzero transform the completed $L$-functions are entire by
Grbac \cite[standing assumption, p.~2, Theorem 1.3(3),
p.~6, with Theorem 1.1 and Lemma 1.2, p.~5]{Gr}. Here
$d>2$. The relevant Siegel Levi is $\GL_d$ in split
$\mathrm{SO}_{2d+1}$ for the symmetric square and in
split $\mathrm{SO}_8$ for the exterior square. Removing the
infinite factors preserves entireness because their
reciprocals are entire.
\item For the partial products we use Finis and Lapid
\cite[Theorem 5.1(1)--(2), p.~27 and Section 5.1,
Lemma 5.2(1)--(2), p.~28]{FL} for $U$ with trivial
additional character. For the exterior square $d=4$ is even,
as required in part (2) of that lemma. Take a finite set $S$
containing the infinite places,
all primes ramified in the field, all bad primes for
$\Pi$ and $\mathfrak q$. Then $s(1-s)L^S(s,U,R_0)$ is
entire of finite order. Enlarging $S$ only introduces
exponential polynomials.

Restoring the finite factors gives $F_\omega=A/B$, where $A,B$
are entire of finite order, $B\not\equiv0$ and the quotient is
entire by the preceding argument. Translate the variable so that
$B(0)\ne0$. For $r\ge1$ choose $2r<t<3r$ avoiding zeros of
$B$ on the circle. The mean of $\log |B|$ there is at
least $\log|B(0)|$ by subharmonicity. Thus the mean of its
negative part is bounded by that of its positive part
minus $\log|B(0)|$. It follows that the mean of
$\log^+|A/B|$ is bounded by a polynomial in $r$. The
Poisson kernel on the disk of radius $t$ for points of
modulus at most $r$ is bounded by three relative to
normalized angular measure, so the same polynomial bound
up to a constant holds pointwise inside radius $r$.
This proves finite order of $F_\omega$.
\item With the standard trace character $\psi$ of $\A_E/E$
use the partial functional equation
\[
 L^S(s,U,R_0)=\prod_{w\in S}\gamma_w(s,U_w,R_0,\psi_w)
                              \ L^S(1-s,U^\vee,R_0).
\]
See \cite[Section 2.4, (FE$'$), (16), p.~13,
Remark 2.10, p.~14 and Section 5.1, p.~28]{FL}.
The gamma factor is epsilon times the dual $L$-factor
at $1-s$ divided by the original one at $s$. At finite
places the factors agree with those of the continuous
complex Frobenius-semisimple Weil--Deligne parameter by
Cogdell, Shahidi and Tsai
\cite[Theorem 1.1, p.~3, and Theorem 2.1 with the preceding
discussion, p.~6]{CST}, including Henniart's equality of
$L$-factors. We apply this to $U_w$ itself.

At infinity use the Artin factors by the same
compatibility (CL) in \cite[Remark 2.10, p.~14 and
Section 5.1, p.~28]{FL}. See Shahidi
\cite[Section 3, (3.5)--(3.13) and Theorem 3.1,
pp.~989--991]{Sh} for the local formulas and
\cite[pp.~9--10]{CST} for the identification. In particular
for the trace character the archimedean root number is
unchanged by the radial twist. Each ordinary gamma argument
in the $L$-factor comes from $\Gamma_\R$ or $\Gamma_\C$
shifted by a sum of two real exponents and a nonnegative
parity or angular term, with a possible imaginary translation.
Indeed the square is a summand of the tensor square, and
the original real exponents $t$ satisfy $|t|<1/2$ by \cite[p.~13 before Lemma 3.1, and pp.~14--15]{MS}.
This applies to the dual also.
\end{enumerate}

\proofstep{The local factors after the functional equation}
We construct $g^\vee$ so that on $\Re s=c$ its product transform
at $(s,\omega)$ equals the continuation of the transform of $g$
at $(1/2-s,\omega^{-1})$. For characters excluded by the local
conditions both transforms vanish. For the remaining characters
apply the functional equation at $1-2s$.

At infinity the new local transform for $\xi=|\cdot|_w^{i\tau}$ is
\[
 \widehat h_w(1/2-s-i\tau)\,
                    \gamma_w(1-2s-2i\tau,\Pi_w,R_0,\psi_w).
\]
It is a translate of the transform for $\tau=0$. The
numerator $L$-factor of this gamma ratio for $\tau=0$ is
the dual one at $2s$ and is regular for $\Re s>1/2$ by
the shifts above. The reciprocal denominator is entire.
On each closed vertical strip contained in this half-plane,
Stirling's formula gives polynomial growth because the exponential
factors cancel. The smooth factor decays rapidly by integration by
parts. Inverse radial Mellin transformation at $\tau=0$ now gives
$g_w^\vee$ with the displayed transform for all
$\tau$. Moving the line to $c\pm\delta$, $0<\delta<\eps$,
gives
\begin{equation}\label{eq:sqarch}
 |g_w^\vee(t)|\ll |t|_w^{-c}
                         \exp(-\delta|\log |t|_w|).
\end{equation}

For finite $w\ne\mathfrak q$ let $\xi$ be unramified and
$Y=\xi(\varpi_w)P_w^{-s}$. On restoring the finite factors,
the denominators of the gamma factors cancel. The new local
transform is
\begin{equation}\label{eq:sqfixed}
 \varepsilon(1-2s,\rho_w\otimes\xi^{-2},\psi_w)
      L(2s,\rho_w^\vee\otimes\xi^2)
       = C_wY^{-2e_w}\sum_{j\ge0}a^\vee(w^j)Y^{2j}.
\end{equation}
Here $C_w=\varepsilon(1,\rho_w,\psi_w)$, and
\[
 e_w=a(r_w)+m n(\psi_w)
          +\dim V_w^{I_w^{\rm in}}
          -\dim(\ker N_w)^{I_w^{\rm in}},
\]
where $a(r_w)$ is the Artin conductor exponent and
$n(\psi_w)$ is the largest $b$ for which the character is
trivial on $\varpi_w^{-b}\OO_w$. Indeed, relative to the
twist at $1$ the unramified twisting character has value
$Y^{-2}$ on the uniformizer.

The first two terms give its
power on the Weil epsilon factor. The extra determinant
of minus Frobenius on the quotient of the two invariant
spaces contributes the difference of dimensions. These are
the unramified twist and extension formulas of Tate as in
\cite[Section 3, (8)--(10), p.~6]{Ply}. In particular
$C_w=1$ and $e_w=0$ almost everywhere. Define $g_w^\vee$
to have value $C_w a^\vee(w^j)$ on valuation $2j-2e_w$
for $j\ge0$, zero elsewhere.

At $\mathfrak q$ take a uniformizer $\varpi$ and write
$\lambda_i$ for the unramified lines of $\rho_{\mathfrak q}$.
Put $\psi_0(x)=\psi_{\mathfrak q}(\varpi^{-1}x)$ on $k$,
a nontrivial character since the different is trivial here.
Write $\tau(\theta)=\sum_{x\in k^\times}\theta(x)\psi_0(x)$.
With $Y=\xi(\varpi)R^{-s}$ and unit restriction $\eta$ of
$\xi$ the dual transform is
\begin{equation}\label{eq:sqresidue}
   \frac{1-\eta^{-1}(4)}{R-1}
   \left(\prod_i\lambda_i(\varpi)\right)
                    R^{-m}Y^{-2m}\tau(\eta^2)^m .
\end{equation}
For $\eta^2=1$ this denotes zero. For $\eta^2\ne1$ the
$L$-factors at $\mathfrak q$ are one on both sides.

To compute
the epsilon factor of one summand, take the character
$\lambda_i\xi^{-2}$ at $v=1-2s$ and the function $\eta^2$
on units, extended by zero. Its zeta integral equals one.
The additive transform with self-dual Haar measure
has value $R^{-1}\eta^{-2}(u)\tau(\eta^2)$ at
$\varpi^{-1}u$ and is zero at other valuations, by
summation over residue classes. The zeta integral against
the inverse character at $1-v$ is therefore
$\lambda_i(\varpi)\xi(\varpi)^{-2}R^{-v}\tau(\eta^2)$.
Equivalently this follows from the ramified character
formula \cite[Section 3.2.1, pp.~37--38]{We}. Multiplication
gives~\eqref{eq:sqresidue}. The determinant in that expression
has modulus one, since it is the $(d+1)$-st power of the original
determinant for the symmetric square and the third power
for the exterior square in degree four.

Consequently $g_{\mathfrak q}^\vee$ is supported on
valuation $-2m$. At $\varpi^{-2m}u$ invert the residue
transform by removing $Y^{-2m}$ from~\eqref{eq:sqresidue}
and summing against $\eta^{-1}(\bar u)$ over all characters of
$k^\times$. Since the terms with $\eta^2=1$ vanish, orthogonality
cancels the factor $R-1$ and gives
the difference of two sums over $x_i\in k^\times$ with
$(\prod_i x_i)^2=\bar u$ and $4\bar u$, respectively,
weighted by $\psi_0(\sum_i x_i)$ and the common factor
$R^{-m}\prod_i\lambda_i(\varpi)$.

Each equation permits
at most two nonzero products. Deligne's estimate for the
hyper-Kloosterman sum \cite[Section 0.1, (0.1),
pp.~242--243]{HNY} gives
\begin{equation}\label{eq:sqkl}
       |g_{\mathfrak q}^\vee(t)|\le
       4m R^{-(m+1)/2}
          \one_{\operatorname{ord}_{\mathfrak q}t=-2m}.
\end{equation}
The estimate applies to this additive character since
rescaling all the $x_i$ changes the product by a fixed
nonzero factor. This inversion is local. In the global period
we sum only over Hecke characters.

\proofstep{The two idèle class periods}
Set $\mathfrak f=\prod_{w\nmid\infty}w^{e_w}$ with
$e_{\mathfrak q}=0$, using the exponents for the original
$\Pi$. This ideal is independent of the moving prime.
Write $G^\vee$ for the period of the product of the
transformed weights. In its value at $z^{-1}$ collect
the terms of $\gamma\in E^\times$ by the integral ideal
$\mathfrak a$ prime to $\mathfrak q$ formed with the
indices $j$ of~\eqref{eq:sqfixed}. The conditions are
\[
   (\gamma)=\mathfrak b^2\mathfrak a^2
                       \mathfrak f^{-2}\mathfrak q^{-2m},
   \qquad
   \prod_{w\mid\infty}|\gamma|_w
        =\left(\frac{X N\mathfrak a}{N\mathfrak f\, R^m}\right)^2 .
\]

When the ideal on the right is principal, its generators form
a coset of the units. Their logarithms form a discrete set with
finite multiplicities, since only finitely many algebraic integers
have bounded absolute values at all infinite embeddings.
The product of the exponential factors in~\eqref{eq:sqarch} is
therefore summable uniformly over the coset. Indeed, disjoint
balls of fixed radius about the distinct logarithmic vectors give
a polynomial bound for their number in each shell of integer
radius. Equations
\eqref{eq:sqarch}--\eqref{eq:sqkl} give
\begin{equation}\label{eq:sqdualbd}
 \sum_{\gamma\in E^\times}|g^\vee(\gamma z^{-1})|
 \ll_\eps X^{-2c} R^{2mc-(m+1)/2}
             \sum_{\mathfrak a}|a^\vee(\mathfrak a)|
                              (N\mathfrak a)^{-2c}.
\end{equation}

This argument is locally uniform in the idèle argument,
keeping the finite valuations fixed and the infinite
components in compact subsets. Hence the period is
continuous by~\eqref{eq:sqabs}. For either product weight,
its absolute integral with weight $|x|^c$ is finite by
\eqref{eq:sqabs}, the local supports and~\eqref{eq:sqarch}.
In particular one can unfold each weighted period.

We next justify Fourier inversion in the presence of the global units.
Divide the idèle class group by the compact subgroups of
invariance used above. The group maps onto the ideal class
group with kernel
\[
  (\R^{r_1+r_2}\times k^\times)/
       \{((\log|u|_w)_{w\mid\infty},\bar u): u\in\OO_E^\times\},
\]
where $r_1,r_2$ count real and complex places. This follows
by trivializing a principal finite ideal. Split off the log
norm by the positive real section. On the hyperplane of
sum zero, the log units are a full lattice. For each
residue character $\eta$ the compatible frequencies in
the remaining real directions thus form either an empty
set or a translate of a lattice dual to the log units.
Each character of the kernel extends to the full group
by adjoining coset representatives successively and
extracting roots on the unit circle. The extensions differ
by characters of the finite class group.

Given a vector
$x$ of sum zero, take side lengths proportional to $e^{x_w}$
at a real embedding and to $e^{x_w/2}$ in both coordinates
at a complex embedding. With fixed sufficiently large
proportionality constant the volume exceeds the covolume
of $\OO_E$, so two points agree modulo this lattice. Their
difference $\alpha\ne0$ has $\log|\alpha|_w\le x_w+O_E(1)$.
The opposite inequalities hold up to a constant by
$|N_{E/\Q}\alpha|\ge1$. The ideals $(\alpha)$ have bounded
norm, so there are only finitely many possibilities for them
by their additive indices. Dividing by fixed generators shows
that the logarithms of units come within a bounded distance of
every point of the hyperplane. Since they also form a discrete
subgroup, they form a full lattice.

For finiteness of the class group, use a box with all sides a
large constant times $(N\mathfrak c)^{1/[E:\Q]}$ for a
nonzero integral ideal $\mathfrak c$. Its covolume as an
additive lattice is $N\mathfrak c$ times that of $\OO_E$.
The difference $\alpha\in\mathfrak c$ then gives an
integral ideal $(\alpha)\mathfrak c^{-1}$ of bounded norm
in the inverse class.

Finite Fourier inversion on the cosets and residue group,
Fourier series for the unit lattice after a frequency
translation, and Fourier inversion in the norm direction
now give
\begin{equation}\label{eq:sqinversion}
   G(z;\mathfrak q)=
      C_{\mathfrak q}\sum_\omega\int_{\Re s=c}
       \left(\prod_w\widehat g_w(s,\omega_w)\right)
             \omega^{-1}(z)|z|^{-s}\,\frac{ds}{2\pi i}.
\end{equation}
The same formula holds for $G^\vee$ at $z^{-1}$ with the
same positive measure constant. Unfolding justifies the
transforms. On the lines of inversion both sums of
integrals converge absolutely.

Indeed the radial factors
decay faster than any power in the vector with components
$\Im s+\tau_w$. The norm frequency supplies a direction
transverse to the lattice of the remaining frequencies,
because their characters are trivial on the norm section.
For fixed $\mathfrak q$ there are only finitely many such
translates and the finite factors are bounded on this
line by absolute convergence. Thus the inversion holds
at the specified arguments by continuity.

For each fixed character with nonzero transform, move the line
in~\eqref{eq:sqinversion} to $\Re s=1/2-c$. Indeed,
$F_\omega(2s)$ is bounded on the initial line and of
polynomial growth on the other one by the functional
equation and the estimates just proved, with a constant
allowed to depend on the character. The latter statement
for $F_\omega$ alone uses the polynomial growth of the
archimedean gamma ratios before multiplying by the smooth
transforms.

The boundary estimates and finite order imply polynomial growth
throughout the strip. Divide by a sufficiently high power of
$s+B$ with $-B$ to the left of the strip and multiply by
$\exp(\delta_0(-1)^{k+1}s^{2k})$ with $2k$ larger than
the order. For $\delta_0>0$ this tends to zero uniformly
on the horizontal sides as their heights tend to infinity,
and its modulus on the vertical sides is bounded by
$\exp(C\delta_0)$. Apply the maximum principle and let
$\delta_0\downarrow0$. The smooth transforms now justify
the line shift. No poles are crossed.

Substitute $s\mapsto1/2-s$ and invert the character. The
factor $|z|^{-s}$ contributes $|z|^{-1/2}=X$ besides the
factor for $z^{-1}$. The transformed product is exactly the
one constructed above. We sum the resulting identities after
moving the line of integration for each character, using absolute convergence
on the two lines of inversion. The common measure constant cancels,
giving
\[
                   G(z;\mathfrak q)=XG^\vee(z^{-1};\mathfrak q).
\]
Together with~\eqref{eq:sqdualbd} this proves
\eqref{eq:sqindividual}.

\proofstep{Bounds for the inverse roots}
For each $0<\eps<1/4$ there are arbitrarily large dyadic
$Q$ with at least $2Q^{1-\eps}$ good primes in the indicated
norm interval before removing the divisors of $\mathfrak b$.
Indeed $\sum_{\mathfrak p}(N\mathfrak p)^{-1}=\infty$. To see this, dilate a fixed archimedean box of positive
volume bounded away from zero in each embedding by $T^{1/[E:\Q]}$.
It contains
$\gg_E T$ algebraic integers of norm comparable to $T$ by
lattice counting, and each principal ideal occurs boundedly
often since the unit ratios belong to a compact region.
Disjoint intervals of this kind give divergence of the
sum of reciprocal ideal norms, hence of the prime sum by
unique factorization of ideals. Failure of the assertion on
dyadic intervals would instead give convergence by summing
a geometric series. Only boundedly many primes in that
interval divide $\mathfrak b$ when $X\asymp Q^{(m+1)/2}$.
Thus $M\ge Q^{1-\eps}$ for large such $Q$.

Equations~\eqref{eq:sqisolate} and~\eqref{eq:sqindividual}
with $c=1/2+\eps$ now give
\begin{align*}
 |a(\mathfrak b)| &\ll_\eps
     X^{-2\eps}Q^{(m-1)/2+2m\eps}
                +X^{1+\eps}Q^{-1+\eps}\\
   &\ll_\eps Q^{(m-1)/2+C_m\eps},
       \qquad C_m=\max\{m-1,(m+3)/2\}.
\end{align*}

Fix $\fp$ and an inverse root $\beta$ at $\fp$. Put
$j=\lfloor(m+1)\log Q/(2\log P)\rfloor$. Apply the preceding bound
to $\mathfrak b=\fp^{j-h}$ for every $0\le h<m$. The constants in
$N\mathfrak b\asymp Q^{(m+1)/2}$ may depend on $P$, which remains
fixed. Put $B(Z)=\prod_i(1-\beta_i Z)/(1-\beta Z)$, cancelling
just one occurrence of the linear factor. The local Euler identity gives
\[
              \beta^j=\sum_{h=0}^{\deg B}
                     [Z^h]B(Z)\,a(\fp^{j-h}).
\]
This identity isolates $\beta^j$ even when several inverse roots
have equal modulus. Since $j\sim(m+1)\log Q/(2\log P)$, taking
$j$-th roots and letting $Q$ tend to infinity along the chosen
subsequence gives $|\beta|\le P^{(m-1+2C_m\eps)/(m+1)}$.
Letting $\eps$ tend to zero proves~\eqref{eq:rootest}.

Finally suppose $d=3,4$, $\Pi_\fp$ has Iwahori invariants and
$b=b(\Pi_\fp)>0$. There is a complementary pair with real
exponents $\pm b$ and the same square-integrable block of
degree at most two. The Weil part is unramified by
\cite[Section 4.3.6, p.~45]{We}. For a degree-one block the
negative twist supplies an invariant line of Frobenius
modulus $P^{2b}$ in the symmetric square. For a degree-two
block the determinant of its negative twist supplies this
line in the exterior square. In both cases monodromy on the
line is zero. In the second case this follows also because
the induced nilpotent on a determinant is its trace. Thus
$2b\le (m-1)/(m+1)$ with $m=d(d+1)/2$ for a degree-one factor,
and $2b\le5/7$ for a degree-two factor.
\end{proof}

\begin{lemma}[Kim--Sarnak, Blomer--Brumley \cite{Ki}, \cite{BB}]\label{lem:quartic}
Let $\Pi$ be a unitary cuspidal representation of $\GL_2(\A_E)$ and $\fp$
a spherical finite place. If $x$ is the largest modulus
of its Satake parameters there, then $x\le (N\fp)^{7/64}$.
\end{lemma}
\begin{proof}
We apply the preceding character average to the symmetric fourth
power lift. Write $\omega$ for the central character and
$A^j=\operatorname{Sym}^j\Pi\otimes\omega^{-1}$ for $j=3,4$,
with the twist through determinant. Use Kim
\cite[Theorem B, p.~140, Sections 7.1--7.2, p.~167,
and Theorem 7.3.2 with the preceding paragraph, p.~168]{Ki}
and Kim and Shahidi \cite[Section 2.1, p.~179, Theorem
2.2.2 and Sections 3.1--3.3, pp.~180--181]{KS}.

If $\Pi$ is monomial, its local parameter is induced from a
character of a quadratic extension, with direct sum at a
split place. The character is unitary. Indeed its absolute
value is a real power of the idèle norm since norm-one
idèle classes are compact, as in the unit and class
calculation above with the compact factors restored.
The determinant on the base field is the restriction of
the character times the quadratic character. Its unitarity
forces that real power to be zero. The induced Weil
parameters are bounded, giving $x=1$.

If $\Pi$ is nonmonomial and $A^3$ is not cuspidal, then
$A^3$ is the isobaric sum of $\Pi\otimes\mu$ and
$\Pi\otimes\mu^2$ for a cubic character $\mu$. At $\fp$
the left parameter has trivial inertia. The direct sum on
the right then forces $\mu_\fp$ unramified. Comparing
largest moduli gives $x^3=x$, so again $x=1$.

When $A^3$ is cuspidal, $V=A^4$ is cuspidal or is a normalized
unitary induction from cuspidal representations of degrees two
and three. The local parameters agree at each spherical place
of $\Pi$. Indeed, the possible exception in the exterior
square construction requires a supercuspidal $A^3_w$,
impossible when $\Pi_w$ is spherical. In the induced case
the two local factors at $\fp$ must both be spherical by
trivial inertia and zero monodromy on the direct sum.
The bound of \cite[Proposition 3.3, pp.~17--18]{MS} on
each summand gives
\[
                 x^4\le (N\fp)^{1/2-1/10}
                              \le (N\fp)^{7/16}.
\]

Suppose then that $V$ is cuspidal. We verify
\eqref{eq:sqgood} for this degree-five representation. At good
places write $x_w$ now for the largest Satake modulus of
$\Pi_w$ and $D_w$ for the Satake matrix of $V_w$. If
$x_w>1$, the two parameters of $\Pi_w$ have a common
phase, by unitarity and the equality of the contragredient
with the conjugate. Thus all five fourth-power monomials
have a common phase, still true after the unitary twist,
and
\[
       x_w^8\le|\operatorname{tr}D_w|^2 .
\]

For $x_w=1$ the required summand is just
$(Nw)^{-1-\eps}$, summable by comparison with rational
primes. The incomplete Rankin--Selberg product for $V$
against $V^\vee$ is holomorphic in $\Re s>1$ by
\cite[Section 4.2, p.~25]{FL}, normalizing $V$ by an
imaginary determinant twist if necessary. Omit the
infinite places and the fixed bad places of the field,
$\Pi$ and $V$. Extra omissions preserve holomorphy.
Its logarithm for $\Re s>2$ has terms
\[
     \frac{|\operatorname{tr}(D_w^j)|^2}{j(Nw)^{js}}
                \qquad(j\ge1).
\]

The initial convergence follows from the local bound
on real exponents strictly below $1/2$ for $V$. Hence
the product has nonnegative coefficients majorizing the
terms of this logarithm. Its Taylor series in $3-s$ about
$3$ converges for $|3-s|<2$. Differentiating the Dirichlet
series at $3$ and using positivity to sum the Taylor expansion
for $1<s<3$ proves convergence of the Dirichlet series there.
In particular its prime terms are summable. Since the largest
Satake modulus of $V_w$ is $x_w^4$, this proves~\eqref{eq:sqgood}
for $V$.

The symmetric square of $V_\fp$ has an inverse root of
modulus $x^8$. Apply Proposition~\ref{prop:squareprime}
with $m=15$. This gives $x^8\le (N\fp)^{14/16}$ and hence
$x\le(N\fp)^{7/64}$.
\end{proof}

\begin{cor}[An unconditional bound]\label{cor:uncond}
In the setting of Theorem~\ref{th:exponent},
every $\pi$ satisfying the hypotheses of Problem~\ref{prob} for $G_n$
at $v$ has
\[
 b(\pi)\le\frac12-\frac1{n^2+1}.
\]
For $n=2,3,4$ the bounds improve to $7/64$, $5/14$ and
$9/22$, respectively.
\end{cor}

\begin{proof}
For a unitary cuspidal $\Gamma$ of $G_d$, $d\ge2$, we use
M\"uller and Speh \cite[Lemma 3.1, p.~13, Theorem 3.2
and Proposition 3.3, pp.~17--18]{MS} at every place $v$,
including all ramified ones, in the form
\[
                 \max_j|s_{j,v}|\le 1/2-1/(d^2+1).
\]
The cited proposition states a strict inequality. Its nonvanishing
argument excludes a pole at $2\max_j|s_{j,v}|$ strictly above
$1-2/(d^2+1)$, which suffices for the weak inequality used here.
In degree one the exponent is zero by unitarity.

Their parameters are the real
exponents of the square-integrable blocks in the full induction of
$\Gamma_v$ \cite[pp.~12--13]{MS}, the same as ours. The bound is
increasing in $d$, so $\theta_n(E,v)\le1/2-1/(n^2+1)$. For $n\le4$
Blomer and Brumley \cite[Definition 1, p.~582 and Theorem 1,
p.~583]{BB} state $m(\Gamma,v)\le\delta_d$ for $d=2,3,4$ at every place
$v$ of every number field, with $\delta_2=7/64$, $\delta_3=5/14$,
$\delta_4=9/22$. Here $m$ is the maximum of the real exponents of the
tempered blocks, which equals ours because a tempered block is a
product of square-integrable ones with the same exponent. The values
$\delta_d$ increase with $d$, and degree one contributes $0$.

For $d\le3$ a generic unitary local representation with Iwahori
invariants and a positive exponent must be spherical. Indeed, let
$\Gamma_v$ have Iwahori invariants and $b(\Gamma_v)>0$. By the
classification in \cite[Section 2.1, p.~5]{BH} it contains a
complementary pair $\nu^\alpha\delta'\times\nu^{-\alpha}\delta'$, so
$2\deg\delta'\le d\le3$ and $\deg\delta'=1$. The remaining block has
degree at most one. All blocks are then characters, unramified by
the Iwahori condition, so $\Gamma_v$ is an unramified principal
series and is spherical. In degree two apply
Lemma~\ref{lem:quartic}. In degree three use
Proposition~\ref{prop:squareprime}, which also applies in
degree four even to nonspherical factors such as
$\nu^\alpha\mathrm{St}_2\times\nu^{-\alpha}\mathrm{St}_2$.
Theorem~\ref{th:exponent}(i) now gives the result.
\end{proof}

By Corollary~\ref{cor:uncond} the absolute values of the
complementary exponents in Problem~\ref{prob} for $G_n$ are
strictly less than $1/2$. Temperedness requires them all to vanish.
For nonzero invariant quotient measure, Theorem~\ref{th:exponent}
identifies their supremum at $v$ with the common supremum for
Iwahori fixed cuspidal components in degrees $d\le n$. The
residual spectrum, the continuous spectrum and passage to
weak limits leave that supremum unchanged.

\subsection{Reduction to the discrete spectra of Levi subgroups}\label{subsec:levi}

\sectionopening{In this subsection, we show that the assertion of
Problem~\ref{prob} passes to standard Levi subgroups. We then give a converse
in terms of their discrete spectra and apply it to each irreducible root
system.}

Let $G$ be a model as in Problem~\ref{prob}, with maximal torus
$T$, Borel subgroup $B$,
Iwahori subgroup $I$ and $l_0=|\Phi^+|$. For a standard Levi factor $M$
let $A_M^\infty$ be the identity component of the real points of the
maximal $\mathbb Q$-split torus in the center of $\operatorname{Res}_{E/\mathbb Q}M$,
and $H_M:M(\A)\to\mathfrak a_M=\Hom(X^*(M)_E,\R)$ the Harish-Chandra map.
For block Levi factors of $G_n$ these definitions agree with those
in Section~\ref{sec:lin}.

Let $P=MN\supset B$ be a
standard parabolic subgroup with Levi factor $M\supset T$. We say that
$M$ has a \emph{general linear factor of degree $d$} if there is an
isomorphism of split group schemes over $\Z$, $M\cong G_d\times T'$ with $T'$
a split torus, carrying $T$ to the diagonal torus times $T'$ and $B\cap M$
to the upper triangular Borel subgroup times $T'$. It then carries
$I_M=I\cap M$ to the standard Iwahori subgroup of $G_d(F)$ times
$T'(\OO)$, and $M(\OO_w)$ to $G_d(\OO_w)\times T'(\OO_w)$ at every finite
place $w$.

For example, consider the standard realization of
$\mathrm{Sp}_{2n}$ on $\Z^{2n}$, with weights $\pm e_i$. These weights
span the weight lattice, identified with $\Z^n$ through the fundamental
weights $e_1+\dots+e_i$, so this is a Chevalley realization in the sense
of Section~\ref{sec:model}. Its standard Levi factor with simple roots
$e_1-e_2,\ldots,e_{d-1}-e_d$ consists of the matrices
$\diag(g,t_1,\ldots,t_{n-d},t_{n-d}^{-1},\ldots,t_1^{-1},g^*)$, where the
invariant form is antidiagonal in the basis
$e_1,\ldots,e_n,-e_n,\ldots,-e_1$ and $g^*=w_d({}^tg)^{-1}w_d$ with $w_d$
the antidiagonal permutation matrix, conjugated by a fixed diagonal
matrix of signs determined by the form. It is $G_d\times\mathbb G_m^{\,n-d}$
in this sense for every $d\le n$.

For $S_n$ and $d<n$ the Levi factor
of $\diag(g,t_1,\ldots,t_{n-d})$ with determinant one is
$G_d\times\mathbb G_m^{\,n-d-1}$, through
$(g,t_1,\ldots,t_{n-d-1})$.

The orthogonal groups give split models in the same way. Take $X=\Z^n$,
simple roots $\alpha_i=e_i-e_{i+1}$ for $i<n$, and $\alpha_n=e_n$ for type
$B_n$ ($n\ge2$) or $\alpha_n=e_{n-1}+e_n$ for type $D_n$ ($n\ge3$). The
coroots are $\alpha_i^\vee=e_i^*-e_{i+1}^*$ for $i<n$, and
$\alpha_n^\vee=2e_n^*$ for $B_n$ or $e_{n-1}^*+e_n^*$ for $D_n$. For $D_n$
let $V$ have basis vectors $v_{\pm i}$ of weights $\pm e_i$. For $B_n$ add
one vector $v_0$ of weight $0$. For $i<n$ let $E_i$ send $v_{i+1}\mapsto v_i$
and $v_{-i}\mapsto-v_{-(i+1)}$, and kill the other basis vectors. For
$D_n$ let $E_n$ send $v_{-n}\mapsto v_{n-1}$ and $v_{-(n-1)}\mapsto -v_n$.

The form $B_0$ is diagonal, with $B_0(v_0,v_0)=2$ and $1$ on the other
basis vectors, and in all cases $F_i=B_0^{-1}E_i^{\mathsf t}B_0$. The short root $e_n$ of
$B_n$ acts by $E_n:v_{-n}\mapsto v_0\mapsto 2v_n$ and
$F_n:v_n\mapsto v_0\mapsto 2v_{-n}$, so $E_n^2/2$ and $F_n^2/2$ are integral
and $[E_n,F_n]=\diag(\ip{\lambda_a}{\alpha_n^\vee})$, with
$\alpha_n^\vee=2e_n^*$. The weights $\pm e_i$ span $X$. As
for $\mathrm{Sp}_{2n}$, the standard Levi factor with simple roots
$\alpha_1,\ldots,\alpha_{d-1}$ consists of the block diagonal matrices
with blocks $g$, $\diag(t_1,\ldots,t_{n-d})$, possibly $1$ on $v_0$,
$\diag(t_{n-d}^{-1},\ldots,t_1^{-1})$ and $g^*=w_d({}^tg)^{-1}w_d$. It is
$G_d\times\mathbb G_m^{\,n-d}$ for every $d\le n$. Thus
Theorem~\ref{th:levi} applies to these models for $2\le d\le n$.

For the mixed commutators with $i\ne j$,
the only simple root difference occurring among weight
differences, up to exchanging $i,j$, is
$\alpha_n-\alpha_{n-1}=2e_n$ in $D_n$. There
$[E_n,F_{n-1}]v_{-n}=v_n-v_n=0$ by the signs chosen above.
Taking the $B_0$-adjoint gives the opposite order.

\begin{theorem}\label{th:levi}
Suppose that Problem~\ref{prob} holds for $G$ at $(E,v)$, and that some
standard Levi factor $M$ of $G$ has a general linear factor of degree
$d\ge2$. Then every unitary cuspidal automorphic representation $\Gamma$
of $G_d$ over $E$ with $\Gamma_v^{I_d}\ne0$ has $b(\Gamma_v)=0$.
Thus $\Gamma_v$ is tempered and satisfies the weak containment
in Theorem~\ref{th:cusp}\textup{(iii)}. For $d=1$ this is automatic.

In particular, for $\mathrm{Sp}_{2n}$ or for the models of types
$B_n$ and $D_n$ described above, Problem~\ref{prob} at $(E,v)$
implies Theorem~\ref{th:cusp}\textup{(iii)} in all degrees at most $n$.
By Theorem~\ref{th:cusp} it therefore implies
Problem~\ref{prob} at $(E,v)$ for $G_d$, for $S_d$ and for every split
model of type $A_{d-1}$, for each $2\le d\le n$.
\end{theorem}

\begin{proof}
Put $\sigma=\Gamma_v\otimes1$ on $M(F)\cong G_d(F)\times T'(F)$ and let
$\Pi$ be its normalized induction to $G(F)$, realized on sections over
$P(F)\backslash G(F)$ as in the proof of Theorem~\ref{th:list}.

\emph{Step 1. Comparison with the automorphic representation.}
For every compactly supported finite complex measure $T_0$ at $v$
we have $\norm{\Pi(T_0)}\le\norm{\rho(T_0)}$. Apply the proof
of~\eqref{eq:anylist} with $G,P$ in place of $G_n$ and its
block parabolic; it uses four facts.
\begin{itemize}
\item The covering inequality~\eqref{eq:cover} for $H=P$. It needs only
discreteness of $P(E)$ and the separation $P(E_w)\cap G(E)=P(E)$ at one
other place, which holds because $P$ is a closed subgroup defined
over $E$.
\item The Iwasawa decompositions $G(E_w)=P(E_w)K_w$. At finite places
they hold because $K_w=G(\OO_w)$ is hyperspecial for the model, as in
the proof of Lemma~\ref{lem:reg} at $v$. At infinite places they are
the usual ones.
\item Square integrability of $\Gamma\otimes1$ on $M(E)\backslash M(\A)$
modulo the split central factor $A_M^\infty$, with unitary central
character.
\item The cutoff along $A_M^\infty$ by the indicator of a large box in
the logarithmic coordinates of $A_M^\infty$, in place of the
determinant coordinate. The overlap factor tends to one uniformly on
compact sets.
\end{itemize}
No property special to general linear groups enters.

\emph{Step 2. Evaluation at the identity.}
Let $\mu$ be dominant for $G$, so
also for $M$. Write $\Phi_N$ for the roots in $N$, and $t_\mu=\mu(\vpi)$.
Since the negative part of $I$ conjugates into $I$ under $t_\mu^{-1}$,
$It_\mu I=U(\OO)t_\mu I$. The stabilizer of $t_\mu I$ in $U(\OO)$ is the
product of the root subgroups $x_\beta(\fp^{\ip\beta\mu}\OO)$,
$\beta>0$. Writing $U(\OO)=N(\OO)U_M(\OO)$, the cosets $ut_\mu I$ fibre
over $U_M(\OO)t_\mu I_M/I_M=I_Mt_\mu I_M/I_M$, with all fibres of
cardinality $q^{2\ip{\rho_N}\mu}$, where $2\rho_N=\sum_{\beta\in\Phi_N}\beta$.

For $\phi\in\Pi^I$, $u_N\in N(F)$ and $m\in M(F)$ one has
$\phi(u_Nm)=\delta_P(m)^{1/2}\sigma(m)\phi(1)$. Also
$\delta_P(t_\mu)=q^{-2\ip{\rho_N}\mu}$, $\phi(1)$ is $I_M$-fixed, and
$\ell(t_\mu)=\ell_M(t_\mu)+2\ip{\rho_N}\mu$. Hence
\begin{equation}\label{eq:levieval}
 (\Pi(N_{t_\mu})\phi)(1)=\sigma(N^M_{t_\mu})\phi(1),
\end{equation}
with $N^M$ the normalized basis of the Iwahori--Hecke algebra of $M$.
For the Levi factor $G_d\times G_1^{\,n-d}$ of $G_n$, with the appended
coordinates as the $T'$-part, this is~\eqref{eq:eval}.

\emph{Step 3. Construction of a sign section.}
The formula for minimal coset representatives in the proof of
Theorem~\ref{th:list} uses only the Iwasawa decomposition, the
finite Bruhat decomposition and triangular representatives of
$I\dot wI/I$. It therefore applies to $P$. The local component
$\Gamma_v$ is generic,
since $\Gamma$ is cuspidal \cite[Theorem 3.6, p.~25 and Corollary 4.1.2,
p.~33]{Co}. Since Lemma~\ref{lem:sign} for
$G_d$ is realized by conjugation by an element of $G_d(F)$, $\Gamma_v$
has a unit sign vector $y$. The section supported on $PI$ with value
$y$ at $1$ has sign projection $f\in V_-(\Pi)$ with
$f(1)=c_0y$, where $c_0=P_{W_M}(q^{-1})/P_W(q^{-1})>0$.

\emph{Step 4. Growth under translations.} Evaluation at $1$ on $\Pi^I$ has norm at
most $C_0=[K:I]^{1/2}$. Indeed in the compact model the right
$I$-fixed representative is constant on $I$ and the squared
norm integrates its squared values over $K$ with probability
measure. By~\eqref{eq:levieval},
Step~1, \eqref{eq:strength} and Lemma~\ref{lem:reg},
\[
 c_0\norm{\sigma(N^M_{t_\mu})y}
 \le C_0\norm{\Pi(N_{t_\mu}\sg)f}
 \le C_0\norm f\norm{\rho(N_{t_\mu}\sg)}
 \le C_0\norm f(1+\ell(t_\mu))^{l_0}q^{l_0/2}
\]
for every $G$-dominant $\mu$. Let $\nu$ be dominant for $G_d$ with
coordinate sum zero.

Choose $\zeta$ in the cocharacter lattice of the
connected center of $M$, so that $\ip\alpha\zeta=0$ on the roots of $M$,
with $\ip\beta\zeta>0$ for all $\beta\in\Phi_N$. This is
possible since $P$ is standard and that lattice spans the corresponding
space. Then $\mu_k=(k\nu,0)+kc_\nu\zeta$ is $G$-dominant for a positive integer
$c_\nu$ and all $k\ge0$, with $\ell(t_{\mu_k})\ll_\nu k$. Moreover
$\sigma(N^M_{t_{\mu_k}})=\Gamma_v(\Theta_\nu)^k\,\sigma(t_{kc_\nu\zeta})$,
with $\Theta_\nu=N_{t_\nu}$,
since lengths add on dominant elements and $t_\zeta$ is central in $M$
of length zero. The last factor is unitary. So
$\norm{\Gamma_v(\Theta_\nu)^ky}\ll(1+k)^{l_0}$.

\emph{Step 5. The spectral radius.}
As in the proof of Theorem~\ref{th:exponent}, $y$ is cyclic for the
commutative algebra $R$ on $\Gamma_v^{I_d}$, so every vector is
$\Gamma_v(a)y$ with $a\in R$. Since $a$ commutes with
$\Theta_\nu$, the estimate of Step~4 gives polynomial growth under
the powers of $\Gamma_v(\Theta_\nu)$ for each such vector. Hence its
spectral radius is at most one. For $\nu=\nu_i$, $1\le i<d$, the
intrinsic formula after Lemma~\ref{lem:SLspec} gives $b(\Gamma_v)=0$.
Temperedness of $\Gamma_v$ now follows from the central quotient argument preceding
the proof of Theorem~\ref{th:exponent}. Condition
\textup{(iii)} of Theorem~\ref{th:cusp} follows as in the remark
after Theorem~\ref{th:exponent}.

For $\mathrm{Sp}_{2n}$ and the models of types $B_n$, $D_n$
apply the result to the preceding Levi subgroups for each
$2\le d\le n$. In degree one, condition \textup{(iii)} is automatic
since $\Gamma_v$ is a unitary character of the abelian group $G_1(F)$.
Apply Theorem~\ref{th:cusp} with $d$ in place of $n$ to obtain
\textup{(i)}, \textup{(ii)} and the assertion for split models.
\end{proof}

The proof of Theorem~\ref{th:levi} requires neither
Hypothesis~\ref{hyp:asc} nor Hypothesis~\ref{hyp:deep}.
For the indicated models of types $B_n$, $C_n$ and $D_n$,
Problem~\ref{prob} at $(E,v)$ implies the Ramanujan bound at $v$
for cuspidal representations of $\GL_d$ with Iwahori invariants,
$d\le n$. Unlike Theorem~\ref{th:cusp}, it gives no
converse. A converse would also have to control the generic local
factors of Iwahori cusps of the smaller groups of the same type, which
occur through the Levi factors $G_d\times\mathrm{Sp}_{2(n-d)}$ and their
orthogonal analogues, together with the corresponding complementary
series. Theorem~\ref{th:discrete} below states the converse condition
exactly, in terms of discrete spectra, but does not verify it.
Corollaries~\ref{cor:pgln} and~\ref{cor:classdisc} below make it explicit
for $\PGL_n$, and for the classical models up to the discrete spectra of
the groups $H_m$.

Problem~\ref{prob} enters the proof only through~\eqref{eq:strength}
in Step~4. Without it the same chain gives an unconditional comparison
of exponential rates:
\[
 r\bigl(\Gamma_v(\Theta_\nu)\bigr)\le
 \limsup_{k\to\infty}\norm{\rho(N_{t_{\mu_k}}\sg)}^{1/k}.
\]
Indeed $\norm{\Gamma_v(\Theta_\nu)^ky}^{1/k}$ tends to the spectral radius
$r(\Gamma_v(\Theta_\nu))$, since the cyclic vector $y$ has a nonzero
component in every generalized eigenspace of the commuting family $R$.
Thus, if $b(\Gamma_v)>0$ for a cuspidal representation of $\GL_d$
with Iwahori invariants, some $\nu_i$ forces exponential growth of
the norms $\norm{\rho(N_{t_{\mu_k}}\sg)}$ along the corresponding
sequence, with a lower bound given by this spectral radius.

In the proof of Theorem~\ref{th:levi} we used the general linear
factor to obtain genericity in Step~3 and to choose $\nu$ in
Steps~4 and~5. For an arbitrary standard Levi subgroup we assume
local genericity and use Lemma~\ref{lem:one} in place of Step~5.

\begin{theorem}\label{th:levigen}
Suppose that Problem~\ref{prob} holds for a model $G$ at $(E,v)$. Let
$M$ be a standard Levi factor of $G$ and $\sigma$ a unitary cuspidal
automorphic representation of $M$ over $E$ whose local factor $\sigma_v$
is generic with $\sigma_v^{I_M}\ne0$. Then $\sigma_v$ is weakly
contained in the regular representation $\lambda_M$ of $M(F)$.
\end{theorem}

\begin{proof}
\emph{The split model for $M$.} The data of Section~\ref{sec:model} restricted to
the simple roots of $M$, with the same $X$, $V$, $B_0$ and the matrices
$E_i,F_i$ for those roots, satisfy all the requirements of the split
case. The group they generate with $T$ is $M$. If $g\in M(\OO)$ has
$g_{ab}\ne0$, then $\lambda_a-\lambda_b$ lies in the root lattice of
$M$. Such a difference is a nonnegative combination of all simple roots
exactly when it is a nonnegative combination of the simple roots of
$M$, since the simple roots are independent. Hence
\eqref{eq:I} for $M$ defines $I_M=I\cap M$.
Lemmas~\ref{lem:sign}, \ref{lem:smooth} and~\ref{lem:one}
therefore apply to $M$. We write $W_M$, $\W_M$, $\ell_M$, $\sg^M$ and
$N^M$ for its finite and extended affine Weyl groups, its length, its
sign projector and its normalized basis.

\emph{Reduction to a sign vector.} Lemma~\ref{lem:sign} for $M$ gives a
rational automorphism $\tau$ of $M$ preserving the adelic quotient with
$V_-(\sigma_v\circ\tau)\ne0$. Then $\sigma\circ\tau$ is again a unitary
cuspidal automorphic representation, since $\tau$ is defined over $E$,
permutes the rational parabolic subgroups of $M$ and preserves the
invariant measures on their unipotent radicals and on the adelic
quotient. Its local factor has Iwahori fixed vectors, since
$V_-(\sigma_v\circ\tau)$ consists of such vectors, and it is generic by
the converse in Lemma~\ref{lem:sign}. Also
$\sigma_v\prec\lambda_M$ if and only if $\sigma_v\circ\tau\prec\lambda_M$,
since $\tau$ preserves Haar measure. So we may assume that $\sigma_v$
has a unit vector $y$ with $\sg^My=y$.

\emph{Growth along $M$-dominant translations.} Steps 1--4 of the proof
of Theorem~\ref{th:levi} use only the parabolic $P$, the sign vector $y$,
\eqref{eq:strength}, the compact-model evaluation bound in Step~4,
and in Step~1 the square integrability of the cuspidal $\sigma\circ\tau$
modulo $A_M^\infty$ together with the finite volume of
$A_M^\infty M(E)\backslash M(\A)$. They give
\[
 \norm{\sigma_v(N^M_{t_\mu})y}\le C_1(1+\ell(t_\mu))^{l_0}
\]
for every $G$-dominant $\mu$, with $C_1$ independent of $\mu$. Let
$Y_M$ be the cocharacter lattice of the connected center of $M$, and
fix $\zeta\in Y_M$ with $\ip\beta\zeta>0$ on $\Phi_N$.

For $z\in Y_M$
the element $t_z$ is central in $M(F)$ of length zero for $M$, so
$\sigma_v(N^M_{t_{\mu+z}})y$ and $\sigma_v(N^M_{t_\mu})y$ differ by a
unitary scalar, by~\eqref{eq:IM} and Schur's lemma. Now let $\mu$ be $M$-dominant.
Choose $z\in Y_M$ so that the projection of $\mu_0=\mu-z$ to
$Y_M\otimes\R$, along the span of the coroots of $M$, lies in a fixed
fundamental domain. The component of $\mu_0$ in that span is bounded by
$\ell_M(t_\mu)=\sum_{\alpha\in\Phi_M^+}\ip{\alpha}{\mu}$ up to a constant, since $\mu$ is
$M$-dominant. Hence $|\mu_0|\ll1+\ell_M(t_\mu)$, and $\mu_0+c\zeta$ is
$G$-dominant for an integer $0\le c\ll1+\ell_M(t_\mu)$. Its length in
$G$ is $\ll1+\ell_M(t_\mu)$. Therefore
\[
 \norm{\sigma_v(N^M_{t_\mu})y}\le C_2(1+\ell_M(t_\mu))^{l_0}
 \qquad(\mu\ \text{$M$-dominant}).
\]

\emph{Bounds for the sign coefficients.}
Write $w\in\W_M$ as $w=at_\mu b$, with $a,b\in W_M$ and
$\mu$ dominant for $M$. Apply~\eqref{eq:peel} for $M$ along a
reduced expression for $a$ on the left and its adjoint form
along a reduced expression for $b$ on the right. This gives
$\sg^MN^M_w\sg^M=\pm q^{k/2}\sg^MN^M_{t_\mu}\sg^M$ with
$|k|\le\ell_M(a)+\ell_M(b)\le2|\Phi_M^+|$. Since $\sg^My=y$ and $\sg^M$
is self-adjoint,
\[
 |\ip{y}{\sigma_v(N^M_w)y}|\le q^{|\Phi_M^+|}C_2(1+\ell_M(t_\mu))^{l_0}
 \le C_3(1+\ell_M(w))^{l_0},
\]
because $\ell_M(t_\mu)\le\ell_M(w)+2|\Phi_M^+|$. The vector $y$ is cyclic
since $\sigma_v$ is irreducible. Lemma~\ref{lem:one} for $M$ gives
$\sigma_v\prec\lambda_M$.
\end{proof}

For $M\cong G_d\times T'$ as in Theorem~\ref{th:levi} and
$\sigma=\Gamma\otimes1$, the conclusion gives $\Gamma_v\prec\lambda_{G_d}$,
since $\lambda_M$ restricted to $G_d(F)$ is a multiple of $\lambda_{G_d}$.
This is condition~\textup{(iii)} of Theorem~\ref{th:cusp} for $\Gamma$, now
without the exponent formula. Theorem~\ref{th:levigen} says that
Problem~\ref{prob} for $G$ at $(E,v)$ contains the cuspidal case of
Problem~\ref{prob} at $(E,v)$ for every standard Levi factor of $G$,
with the generic local factors of cuspidal representations of $M$ in
place of arbitrary weak support. For $M=G$ this is immediate, since a
cuspidal representation is weakly contained in $\rho$, by the central
cutoff of Step~1. For proper $M$
the content is the passage through the induced representation.

The cuspidal hypothesis in Theorem~\ref{th:levigen} can be removed.

\begin{theorem}\label{th:levifull}
If Problem~\ref{prob} holds for a model $G$ at $(E,v)$, then it holds at
$(E,v)$ for every standard Levi factor $M$ of $G$, with the model
structure described in the proof of Theorem~\ref{th:levigen} and the
invariant quotient measure on $M(E)\backslash M(\A)$.
\end{theorem}

\begin{proof}
Let $\pi$ be an irreducible unitary generic representation of $M(F)$
with $\pi^{I_M}\ne0$ and $\pi\prec\rho_M$, the right action of $M(F)$ on
$L^2(M(E)\backslash M(\A))$. By Lemma~\ref{lem:sign} for $M$ we may
replace $\pi$ by $\pi\circ\tau$, which is again weakly contained in
$\rho_M$ and has a unit vector $y$ with $\sg^My=y$. Extend $\pi$ and
$\rho_M$ trivially on $N(F)$. Then $\pi\otimes1\prec\rho_M\otimes1$ as
representations of $P(F)$, since compact subsets of $P(F)$ project to
compact subsets of $M(F)$. The definition in~\eqref{eq:weak}
agrees with the compact-uniform finite sums in
\cite[Theorem 2.2 and the preceding definition, p.~248]{Fe}.

For a finite family of coefficients we may approximate its members
separately. Apply unitary induction from the closed subgroup
$P(F)$ to $G(F)$. The normalization by $\delta_P^{1/2}$ in
Step~2 of the proof of Theorem~\ref{th:levi} gives this
induction. Since $G(F)$ is locally compact and second countable,
Fell's continuity theorem \cite[Theorem 4.2, p.~260]{Fe} gives
$\Pi=\operatorname{Ind}\pi\prec\operatorname{Ind}\rho_M$.

The proof
of~\eqref{eq:anylist} shows that $\operatorname{Ind}\rho_M$ is a
subrepresentation of the right action of $G(F)$ on
$L^2(P(E)\backslash G(\A))$, and that~\eqref{eq:cover} holds for $H=P$.
That proof uses only discreteness of $P(E)$ and the separation
property, not unimodularity of $P$.
Weak containment gives $\norm{\Pi(T)}\le\norm{\operatorname{Ind}\rho_M(T)}$
for every compactly supported finite complex measure $T$ at $v$, by
integrating~\eqref{eq:weak} against $T^**T$ as in the proof of
Theorem~\ref{th:criterion}. Hence $\norm{\Pi(T)}\le\norm{\rho(T)}$, which
is Step~1 of the proof of Theorem~\ref{th:levi} for this $\Pi$. No
cuspidal or central truncation is needed, since the whole of
$L^2(M(E)\backslash M(\A))$ is induced directly.

By Lemma~\ref{lem:smooth} for $M$, the space $\pi^{I_M}$ is
finite-dimensional. The description by minimal coset representatives
in the proof of Theorem~\ref{th:list} embeds $\Pi^I$ into
$\bigoplus_{w\in W_M\backslash W}\pi^{I_M}$, so $\Pi^I$ is also
finite-dimensional. Steps~2--4 of the proof of
Theorem~\ref{th:levi} and the last two steps of the proof of
Theorem~\ref{th:levigen} now apply, since the central translations
act by unitary operators commuting with the Iwahori--Hecke
algebra of $M$. We obtain $\pi\circ\tau\prec\lambda_M$, hence
$\pi\prec\lambda_M$ by invariance of Haar measure under $\tau$.
\end{proof}

The first part of this argument induces representations from the
automorphic dual of $M$ into that of $G$. It is a finite-place
analogue for parabolic induction of Theorem~1(i) of Burger, Li
and Sarnak \cite[Definition and Theorem 1, pp.~1--2]{BLS}, which concerns real
points of $\mathbb Q$-subgroups of semisimple groups. We do not use
their theorem. For continuity of induction we use
\cite[Theorem 4.2, p.~260]{Fe}. The second part deduces weak
containment for $M$ from bounds for the sign coefficients of the
induced representation.

Together with Theorem~\ref{th:cusp}, an
affirmative answer for a model of type $B_n$, $C_n$ or $D_n$ as above
gives one for $G_d$, $S_d$ and the split models of type $A_{d-1}$,
$d\le n$, as already stated in Theorem~\ref{th:levi}.

The converse holds once the discrete spectra of all standard Levi
factors are included. As in Section~\ref{sec:lin}, now with $A_M^\infty$
as at the start of this subsection, write
\[
 D_M=L^2_{\rm disc}(A_M^\infty M(E)\backslash M(\A)),
\]
with $M(F)$ acting by right translation.

\begin{theorem}\label{th:discrete}
Fix a model $G$ and a pair $(E,v)$. Problem~\ref{prob} holds for
$G$ at $(E,v)$ if and only if the following condition holds for
every standard Levi subgroup $M$, including $G$ itself. Every
irreducible unitary generic representation $\pi$ of $M(F)$ with
$\pi^{I_M}\ne0$ and $\pi\prec D_M$ is weakly contained in $\lambda_M$.
\end{theorem}

\begin{proof}
\emph{Necessity.} If $\pi\prec D_M$ then $\pi\prec\rho_M$, by a central
cutoff. Write
\[
  M(\A)=A_M^\infty\times M(\A)^1,\qquad r=\dim\mathfrak a_M.
\]
Multiply a unit vector of $D_M$, viewed on $M(E)\backslash M(\A)^1$, by
$(2R)^{-r/2}$ times the indicator of the box $[-R,R]^r$ in coordinates
$H_M$ of $A_M^\infty$. This is a unit vector of $\rho_M$ in the
$\sigma$-finite formulation. An element $g\in M(F)$ moves the box by
$H_M(g)$, so the new coefficient at $g$ is
$\prod_i(1-|H_{M,i}(g)|/2R)_+$ times the old one. Since $H_M$ is bounded
on compact sets, these coefficients converge to those of $D_M$ uniformly
on compact subsets of $M(F)$. Rescaling the measure preserves
the representation up to unitary equivalence. Theorem~\ref{th:levifull}
therefore gives $\pi\prec\lambda_M$.

\emph{Sufficiency. The spectral decomposition.}
The Eisenstein isometry used in Section~\ref{sec:lin}, including
the identity $\mathcal E\circ I(y)=\rho(y)\circ\mathcal E$,
holds for every connected reductive group over a number field.
Delorme's theorem on Langlands' spectral decomposition \cite{La76}, \cite{MW95},
cited in that section, gives an isometric equivariant embedding of
the right action of $G(F)$ on $L^2(G(E)\backslash G(\A))$ into
\[
 \bigoplus_{P=MN}\int_{i\mathfrak a_M^*}^{\oplus}
 \Ind_{P(\A)}^{G(\A)}\big(D_M\otimes e^{\ip s{H_M(\cdot)}}\big)\,ds .
\]
Restricted to $G(F)$, each fibre is a subrepresentation of a multiple of
$\Ind_{P(F)}^{G(F)}(D_M\otimes\chi_s)$, where $\chi_s$ is the
restriction of $e^{\ip s{H_M}}$ to $M(F)$, a unitary character.

Indeed realize the induced space on $K_v\times K^v$, with
$G(\A^v)=P(\A^v)K^v$. The functions on $K^v$ with values in $D_M$ and the covariance under
$P(\A^v)\cap K^v$ form a closed subspace $W$ of $L^2(K^v)\otimes D_M$,
stable under $M(F)$, which acts on the second factor only, since it
commutes with $M(\A^v)$. So $W$ is a subrepresentation of a multiple of
$D_M$ restricted to $M(F)$, and the fibre is
$\Ind_{P(F)}^{G(F)}(W\otimes\chi_s)$, a subrepresentation of a multiple of
$\Ind_{P(F)}^{G(F)}(D_M\otimes\chi_s)$. When $D_M$ restricted to $M(F)$
is a Hilbert sum of irreducible representations, so is $W$, with
constituents among them (take isotypic components).

The equivariance extends from points of $G(F)$ to compactly supported
finite measures by strong continuity. Hence for every compactly supported
finite complex measure
$T$ at $v$,
\[
 \norm{\rho(T\sg)}\le\sup_{P,s}
 \norm{\Ind_{P(F)}^{G(F)}(D_M\otimes\chi_s)(T\sg)} ,
\]
the supremum bounding the essential supremum over the fibres.

\emph{The sign space in each fibre.}
Take any sign vector $f$ in $\Ind(D_M\otimes\chi_s)$.
By the shuffle formula of Step~3 in the proof of
Theorem~\ref{th:levi}, $y=f(1)$ is a sign vector for $M$
and the values at the minimal representatives $r$ of
$W_M\backslash W$ are $(-q^{-1})^{\ell(r)}y$.
The formula is valid for a Hilbert space of values, since the
finite panel identities only add and translate the values.
Here $\chi_s$ is trivial on $M(\OO)$, which supports the
finite Hecke sums. If $y=0$ then $f=0$. Otherwise let
$\sigma_y$ be the closed cyclic representation of $M(F)$
generated by $y$ inside $D_M$ before twisting.

We show that $\sigma_y\prec\lambda_M$. Apply the compact convex
argument in the converse of Theorem~\ref{th:criterion} to the
diagonal coefficients of unit sign vectors of $D_M$ on $M(F)$.
For each double coset and phase, an extreme point attaining the maximum exists by
the same successive
coordinate maximization. Its cyclic representation is weakly
contained in $D_M$ by approximation of its cyclic coefficient.
For a commuting projection, both projected cyclic vectors
still have sign, and their normalized nonzero diagonals lie in
the same closed convex set by projecting approximants to sign.
Thus the projection argument there gives irreducibility.

By Lemma~\ref{lem:sign} the extreme representation is generic
and our hypothesis for $M$ gives its weak containment in
$\lambda_M$. Hence for every $w$ of the extended affine Weyl
group of $M$,
\[
 \left|\ip y{D_M(N_w^M)y}\right|
                  \le \norm y^2\norm{\lambda_M(N_w^M)}.
\]
Indeed $N_w^M$ is constant on its single cell, so the bound
for every phase passes from the maximizers to $y/\norm y$.
Lemmas~\ref{lem:reg} and~\ref{lem:one} for $M$ prove the claim.

The shuffle values and left equivariance place $f$ inside
$\Ind(\sigma_y\otimes\chi_s)$. Twisting preserves weak
containment, and $\lambda_M\otimes\chi_s\cong\lambda_M$
by multiplying functions by the character. Inflate trivially
over $N(F)$ and use continuity of induction from $P(F)$ as
in the proof of Theorem~\ref{th:levifull}
\cite[Theorem 4.2, p.~260]{Fe}. We obtain
$\Ind(\sigma_y\otimes\chi_s)\prec\Ind\lambda_M$.

\emph{Induction of the regular representation.} The group $N(F)$ is the
increasing union of the compact open subgroups $t^{-k}N(\OO)t^k$, with
$t=\mu(\vpi)$ for a strictly dominant $\mu$. Normalized indicators of
these subgroups are invariant under them, so $1_{N(F)}\prec\lambda_{N(F)}$
by~\eqref{eq:weak}. The representation $\lambda_M$, extended trivially
on $N(F)$, is the quasi-regular representation of $P(F)$ on $P(F)/N(F)$,
that is, $\Ind_{N(F)}^{P(F)}1$ \cite[Example E.1.8, p.~411]{BHV}. By
induction in stages \cite[Theorem E.2.4, p.~412]{BHV} and continuity of
induction,
\[
 \Ind_{P(F)}^{G(F)}\lambda_M=\Ind_{N(F)}^{G(F)}1
 \prec\Ind_{N(F)}^{G(F)}\lambda_{N(F)}=\lambda_{G(F)} .
\]

Consequently every sign vector $f$ considered above satisfies
$\norm{\Ind(D_M\otimes\chi_s)(T)f}\le\norm{\lambda(T)}\norm f$,
by integration against $T^**T$ on its indicated subrepresentation.
Projecting onto sign and taking the supremum over the fibres gives
$\norm{\rho(T\sg)}\le\norm{\lambda(T)}$, as in~\eqref{eq:strength}.

\emph{Conclusion.} Let $\pi$ be as in Problem~\ref{prob} for $G$. By
Lemma~\ref{lem:sign} we may assume that $\pi$ has a unit sign vector $f$.
Then $\norm{\pi(b)}\le\norm{\rho(b)}$ for every $b$, as in the proof of
Theorem~\ref{th:criterion}, and
\[
 |\ip f{\pi(N_w)f}|=|\ip f{\pi(\sg N_w\sg)f}|
 \le\norm{\rho(N_w\sg)}\le\norm{\lambda(N_w)}
 \le(1+\ell(w))^{l_0}q^{l_0/2}
\]
by Lemma~\ref{lem:reg}. The vector $f$ is cyclic, so Lemma~\ref{lem:one}
gives $\pi\prec\lambda$, and undoing $\tau$ gives the original
representation.
\end{proof}

Thus Problem~\ref{prob} for a model at $(E,v)$ is equivalent to its
restriction to the discrete spectra, modulo the split centers, of all its
standard Levi factors. The hypothesis for $M$ is exactly
Problem~\ref{prob} for $M$ with $\rho_M$ replaced by $D_M$. Applying the
theorem also to each proper $M$, as a model in the $\sigma$-finite
formulation, shows that Problem~\ref{prob} for $G$ at $(E,v)$ is
equivalent to the condition for $D_G$ together with Problem~\ref{prob}
for every maximal proper standard Levi factor. The case of the torus holds
trivially, since every unitary character of $T(F)$ is weakly contained
in $\lambda_T$. Nothing here identifies the discrete spectra
themselves.

For $G_n$ the residual spectrum is described in
\cite[pp.~605--607, 639--642, 647--649]{MW}, and Theorem~\ref{th:cusp},
(ii)$\Leftrightarrow$(iii), shows
independently that the residual spectrum imposes no condition beyond the
cuspidal one. For other types, beyond the general linear
blocks (Corollaries~\ref{cor:pgln} and~\ref{cor:classdisc}, and in
general Corollary~\ref{cor:glred} below),
the discrete spectrum with generic Iwahori local factors at $v$ is not
analysed here.

For the adjoint group of rank one the discrete spectrum is explicit.
Specialize the model of type $B_n$ above to $n=1$. Take
$X=\Z$, $\alpha_1=e_1$, $\alpha_1^\vee=2e_1^*$ and the basis
$v_1,v_0,v_{-1}$ with $E_1:v_{-1}\mapsto v_0\mapsto2v_1$,
$F_1:v_1\mapsto v_0\mapsto 2v_{-1}$ and $B_0=\diag(1,2,1)$. The relations
of Section~\ref{sec:model} follow directly. For instance,
$[E_1,F_1]$ is $\diag(2,0,-2)$, and $B_0F_1=E_1^{\mathsf t}B_0$.

With $v_1=-e$, $v_0=h$,
$v_{-1}=f$ for the standard basis $e,h,f$ of $\mathfrak{sl}_2(\Z)$, these
are the adjoint actions of $e$ and $f$, and $t\in T(R)=R^\times$ acts as
$\Ad\diag(t,1)$. So for a field $R$ the group of the model is the image
of $\GL_2(R)$ in $\GL(\mathfrak{sl}_2(R))$, that is,
$\PGL_2(R)=\GL_2(R)/R^\times$, and over $\OO_w$ it is
$\GL_2(\OO_w)/\OO_w^\times$. Since these quotient maps are surjective,
$G(E)\backslash G(\A)=\GL_2(E)\A^\times\backslash\GL_2(\A)$ and $I$ is the
image of the Iwahori subgroup of $\GL_2(F)$.

\begin{cor}\label{cor:pgl2}
For this model of type $B_1$, Problem~\ref{prob} holds at $(E,v)$ if and
only if, for every unitary cuspidal automorphic representation $\Gamma$
of $\GL_2$ over $E$ with trivial central character and $\Gamma_v^{I_2}\ne0$,
the local factor $\Gamma_v$, as a representation of $\PGL_2(F)$, is weakly
contained in $\lambda_{\PGL_2(F)}$.
\end{cor}

\begin{proof}
\emph{Necessity.} $\Gamma$ is a subrepresentation of $L^2(G(E)\backslash G(\A))$,
and its restriction to $G(F)$ is a multiple of $\Gamma_v$ by cuspidal
factorization \cite[Theorem 3.6, p.~25]{Co}. The local factor is generic
\cite[Corollary 4.1.2, p.~33]{Co} and has Iwahori fixed vectors, so
Problem~\ref{prob} applies.

\emph{Sufficiency.} Apply the proof of Theorem~\ref{th:discrete}.
The standard Levi subgroups are $T$ and $G$. For $M=T$ the
fibre is induced from unitary characters of $T(F)$, all weakly
contained in $\lambda_T$ since $T(F)$ is abelian. This part of
the proof is unchanged.

For $M=G$ the group is semisimple,
$A_G^\infty$ is trivial, and $D_G$ is the discrete spectrum of
$\GL_2(E)\A^\times\backslash\GL_2(\A)$. By the description of discrete
blocks recalled in Section~\ref{sec:lin} \cite[I.1, pp.~606--607 and II.3,
pp.~647--649]{MW}, $D_G$ is the Hilbert sum of the cuspidal $\Gamma$ with
trivial central character and the characters $\chi\circ\det$ with
$\chi^2=1$. The restriction of each summand to $G(F)$ is a multiple of
its local factor at $v$. Thus
$\norm{D_G(T\sg)}=\sup\norm{\sigma_v(T\sg)}$ over these
local factors. A character $\chi_v\circ\det$ has no sign vector.
Indeed, if it has an $I$-fixed vector, then $\chi_v$ is unramified
and $T_s$ acts by $q\ne-1$ for the finite simple reflection $s$,
since determinants of
elements of $IsI$ are units.

The cuspidal factors
with a sign vector have Iwahori fixed vectors and are weakly contained in
$\lambda$ by hypothesis, so $\norm{\sigma_v(T\sg)}\le\norm{\lambda(T)}$.
The rest of the proof of Theorem~\ref{th:discrete} gives~\eqref{eq:strength}
and then Problem~\ref{prob}.
\end{proof}

By Theorem~\ref{th:cusp} with $n=2$ the condition of
Corollary~\ref{cor:pgl2} follows from Problem~\ref{prob} for $\GL_2$ or
$\SL_2$ at $(E,v)$. Conversely it gives condition~(iii) of
Theorem~\ref{th:cusp} in degree two for those $\Gamma$ whose central
character is $\chi^{-2}$ for a unitary idele class character $\chi$
unramified at $v$, by twisting. This reduction via square
roots has an obstruction. If $\omega_w(-1)=-1$ at any place
$w$ for the central character $\omega$ of $\Gamma$, then
$\omega^{-1}$ cannot be a square since $\chi_w(-1)^2=1$.

Let $V=\mathfrak{sl}_n(\Z)$ with basis the $E_{ab}$, $a\ne b$, of weight
$e_a-e_b$, and $h_i=E_{ii}-E_{i+1,i+1}$ of weight $0$. Let $X$ be the root
lattice $\{x\in\Z^n:\sum x_i=0\}$, with $\alpha_i=e_i-e_{i+1}$ and
$\alpha_i^\vee=e_i^*-e_{i+1}^*$, $E_i=\operatorname{ad}E_{i,i+1}$ and
$F_i=\operatorname{ad}E_{i+1,i}$. Since $E_{i,i+1}^2=0$, $E_i^2/2$ is
$x\mapsto-E_{i,i+1}xE_{i,i+1}$ and $E_i^3=0$, so all divided powers are
integral. Also $[E_i,F_j]=\delta_{ij}\operatorname{ad}(h_i)$, and $\operatorname{ad}(h_i)$
multiplies each basis vector by the pairing of its weight with
$\alpha_i^\vee$, as required. Further
$B_0(x,y)=\operatorname{tr}(x\,{}^ty)$ is integral, positive definite, and
satisfies $E_i^{\mathsf t}B_0=B_0F_i$.

The roots span $X$. For a field
$R$ the group of this model is $\Ad(\GL_n(R))=\PGL_n(R)$, since
$\Hom(X,R^\times)$ is the image of the diagonal torus. Its standard Levi
factors are the images $M$ of the block diagonal subgroups
$\prod_iG_{n_i}$. As for $n=2$, $G(E)\backslash G(\A)=G_n(E)\A^\times
\backslash G_n(\A)$, $I$ is the image of $I_n$, and $I_M$ is the image of
the Iwahori subgroup of $\prod_iG_{n_i}(F)$. For $n=2$ this is the model of
Corollary~\ref{cor:pgl2}, after replacing $v_1$ by $-v_1$.

\begin{cor}\label{cor:pgln}
Let $n\ge3$. Problem~\ref{prob} holds for this model of type $A_{n-1}$ at
$(E,v)$ if and only if
\begin{enumerate}[label=\textup{(\alph*)}]
\item condition \textup{(iii)} of Theorem~\ref{th:cusp} holds in every
degree $d<n$, and
\item every unitary cuspidal automorphic $\Gamma$ of $G_n$ with trivial
central character and $\Gamma_v^{I_n}\ne0$ has
$\Gamma_v\prec\lambda_{\PGL_n(F)}$.
\end{enumerate}
Condition \textup{(iii)} of Theorem~\ref{th:cusp} for $n$ implies
Problem~\ref{prob} for this model, by the final assertion of that
theorem, and hence \textup{(a)} and \textup{(b)}.
\end{cor}

\begin{proof}
\emph{Necessity.} For (b), $\Gamma$ with trivial central character is a
cuspidal subrepresentation of $L^2(G(E)\backslash G(\A))$ whose restriction
to $G(F)$ is a multiple of $\Gamma_v$ \cite[Theorem 3.6, p.~25]{Co}, and
$\Gamma_v$ is generic \cite[Corollary 4.1.2, p.~33]{Co}, with Iwahori
fixed vectors for $I$. Hence Problem~\ref{prob} applies.

For (a), let $2\le d<n$ and let $\Gamma$ be a unitary cuspidal
automorphic representation of
$G_d$ with central character $\omega$ and $\Gamma_v^{I_d}\ne0$. Then $\omega_v$ is
unramified. Let $M$ be the image of $G_d\times G_1^{\,n-d}$. Then
$\sigma=\Gamma\otimes\omega^{-1}\otimes1\otimes\cdots\otimes1$ is trivial on the
diagonal center, so it is a unitary cuspidal automorphic representation of
$M$. Its local factor at $v$ is generic with Iwahori fixed vectors.
Theorem~\ref{th:levigen} gives $\sigma_v\prec\lambda_{M(F)}$. The map
$g\mapsto[g,1,\ldots,1]$ embeds $G_d(F)$ as a closed subgroup of $M(F)$,
on which $\sigma_v$ restricts to $\Gamma_v$. The restriction of
$\lambda_{M(F)}$ to a closed subgroup is a multiple of its regular
representation, by a measurable section of the quotient. Hence
$\Gamma_v\prec\lambda_{G_d(F)}$. Degree one is trivial.

\emph{A central quotient.} Let $M$ be the image of $\tilde M=\prod_iG_{n_i}$,
so that $M(F)=\tilde M(F)/Z$ with $Z$ the diagonal $F^\times$. Let $\pi$ be an
irreducible unitary representation of $\tilde M(F)$, trivial on $Z$, with
$\pi\prec\lambda_{\tilde M(F)}$ and a unit vector $y$ fixed by $I_{\tilde
M}$. Then $\pi\prec\lambda_{M(F)}$. Indeed $I_M$ is the image of $I_{\tilde
M}$, the
map of extended affine Weyl groups is surjective because the cocharacter
lattice of $M$ is $\Z^n/\Z(1,\ldots,1)$, and it preserves lengths, which
are computed from the same roots.

For $w$ with image $\bar w$ the
surjection $I_{\tilde M}wI_{\tilde M}/I_{\tilde M}\to I_M\bar wI_M/I_M$ is a
bijection, since both
sets have $q^{\ell(w)}$ elements. Hence $\pi(N^{\tilde M}_w)=\pi(N^M_{\bar w})$ on
$\pi^{I_{\tilde M}}=\pi^{I_M}$, and Lemma~\ref{lem:reg}, applied blockwise to the
factors of $\tilde M$ (lengths add and bounds multiply), gives
$|\ip y{\pi(N^M_{\bar w})y}|\le\norm{\lambda_{\tilde M}(N^{\tilde M}_w)}
\le(1+\ell(\bar w))^{l_0}q^{l_0/2}$. Lemma~\ref{lem:one} for $M$ gives the
claim.

\emph{Sufficiency.} Assume (a) and (b). In the proof of
Theorem~\ref{th:discrete} use the explicit Hilbert direct sum
for $D_M$ as in Corollary~\ref{cor:pgl2}. Let $M$ be the image of
$\tilde M=\prod_{i=1}^kG_{n_i}$. Then $M(E)\backslash M(\A)$ is the quotient of
$\tilde M(E)\backslash \tilde M(\A)$ by the diagonal $\A^\times$, and $A_M^\infty$ is the
quotient of $A_{\tilde M}^\infty$ by its diagonal. The diagonal
$\A^\times/E^\times\R_{>0}$ is compact and commutes with $\tilde M(\A)$. So $D_M$
is the subspace of $D_{\tilde M}$ on which it acts trivially.

By the analysis of
the discrete part for a product Levi in Section~\ref{sec:lin}, $D_{\tilde M}$ is a
Hilbert sum of tensor products $\sigma_1\otimes\cdots\otimes\sigma_k$ of
discrete constituents of the blocks, the diagonal acts on each by the
scalar $\prod_i\omega_{\sigma_i}$, and the restriction of each to $\tilde M(F)$ is
a multiple of its local factor $\bigotimes_i\sigma_{i,v}$. Hence the
restriction of $D_M$ to $M(F)$ is a Hilbert sum of multiples of
the local factors $\bigotimes_i\sigma_{i,v}$ with $\prod_i\omega_{\sigma_i}=1$,
and the fibres in the proof of Theorem~\ref{th:discrete} are Hilbert sums
of multiples of their inductions.

The terms without a sign vector for
$M$ vanish on $T\sg$ by the shuffle description, so it suffices that every
such local factor with a sign vector is weakly contained in
$\lambda_{M(F)}$. A local factor with a sign
vector for $M$ has one for each block, so each $\sigma_{i,v}$ is generic by
Lemma~\ref{lem:sign}. By the discrete blocks of \cite[pp.~605--607, 639--642,
647--649]{MW} recalled in
Section~\ref{sec:lin}, a Whittaker model forces repetition length one, so
each $\sigma_i$ is cuspidal with Iwahori fixed vectors at $v$.

If $k=1$,
then $\sigma_1$ has trivial central character and (b) applies. If
$k\ge2$, then every $n_i<n$, (a) gives $\sigma_{i,v}\prec\lambda_{G_{n_i}}$
(trivially for $n_i=1$), the tensor product is weakly contained in
$\lambda_{\tilde M(F)}$ by \cite[Proposition F.3.2, p.~433]{BHV} applied to
pullbacks, and the central quotient step gives weak containment in
$\lambda_{M(F)}$. The rest of the proof of Theorem~\ref{th:discrete}
gives Problem~\ref{prob}.
\end{proof}

Condition (b) is the Ramanujan bound at $v$ for these $\Gamma$. Indeed
$\lambda_{\PGL_n(F)}$, pulled back to $G_n(F)$, is $\Ind_{Z}^{G_n(F)}1$ for
the center $Z=F^\times$, and $1_Z\prec\lambda_Z$ since $Z$ is abelian, so
continuity of induction \cite[Theorem 4.2, p.~260]{Fe} gives
$\Ind_Z^{G_n(F)}1\prec\lambda_{G_n(F)}$. Hence (b) gives
$\Gamma_v\prec\lambda_{G_n(F)}$, so $\Gamma_v$ is tempered and
$b(\Gamma_v)=0$, as in the proof of Theorem~\ref{th:levi}.
The converse follows by passage to the central quotient.

So for the adjoint group of type $A_{n-1}$ the problem at $(E,v)$ is
condition~(iii) in degrees below $n$ together with the same bound for
Iwahori cusps of degree $n$ with trivial central character. For $n=2$
this is Corollary~\ref{cor:pgl2}.

Write
$H_m$ for the model of the same type ($B$, $C$ or $D$) and rank $m$, with
the convention that $H_1$ of type $C$ is $\mathrm{Sp}_2=S_2$, that
$H_1$ of type $B$ is the model of Corollary~\ref{cor:pgl2}, and that
$H_2$ of type $D$ is given by the data of type $D_n$ above with $n=2$:
basis $v_{\pm1},v_{\pm2}$, simple roots $e_1-e_2$ and $e_1+e_2$. Its data
satisfy the relations of Section~\ref{sec:model} directly, by
the computation for $D_n$ with $n=2$, so it is a split model. It is the
second factor of the standard Levi factor $G_1\times H_2$ of the model
of type $D_3$ with simple roots $\alpha_2,\alpha_3$.

\begin{cor}\label{cor:descend}
Let $G$ be the model of type $B_n$, $C_n$ or $D_n$ above, and let $1\le
m<n$, with $m\ge2$ in type $D$. If Problem~\ref{prob} holds for $G$ at
$(E,v)$, then it holds for $H_m$ at $(E,v)$.
\end{cor}

\begin{proof}
Put $k=n-m$. The standard Levi factor $M$ with simple roots all
$\alpha_i$ except $\alpha_k$ consists of the block matrices
$\diag(g,h,g^*)$, with $g\in G_k$ acting on $v_1,\ldots,v_k$ and $h$ on
the middle basis vectors. The simple roots $\alpha_{k+1},\ldots,\alpha_n$
act only on the middle block, by the data of $H_m$ up to conjugation by
a diagonal matrix of signs (which preserves the torus, Borel and Iwahori
subgroups), so
$M\cong G_k\times H_m$ compatibly with tori, Borel and Iwahori subgroups.
Hence $M(E)\backslash M(\A)$ is the product of the two quotients, and
$\rho_M$ is the exterior tensor product $\rho_{G_k}\boxtimes\rho_{H_m}$.
By Theorem~\ref{th:levifull}, Problem~\ref{prob} holds for $M$ at $(E,v)$.

Let $\pi_1=\Ind_{B_k(F)}^{G_k(F)}1$ be the unitary principal series of the
trivial character. It is irreducible by Bernstein's theorem
\cite[Section 2.1, p.~4]{BH}. By Step~3 of the proof of
Theorem~\ref{th:levi} for the Borel subgroup, it has a sign
vector, hence is generic by Lemma~\ref{lem:sign}.
Moreover,~\eqref{eq:anylist} for $k$ trivial characters gives
$\norm{\pi_1(f)}\le\norm{\rho_{G_k}(f)}$ for compactly supported
$f\in L^1(G_k(F))$. By density and
\cite[Theorem F.4.4, p.~437]{BHV} this implies $\pi_1\prec\rho_{G_k}$.

Now let $\pi$ be an irreducible unitary generic
representation of $H_m(F)$ with Iwahori fixed vectors and
$\pi\prec\rho_{H_m}$. Then $\pi_1\boxtimes\pi$ is irreducible, since
the von Neumann algebras generated by $\pi_1$ and $\pi$ are the full
operator algebras. It is generic, since both factors are admissible
(Lemma~\ref{lem:smooth}), so its smooth vectors are spanned by the
products of smooth vectors and the tensor product of the two Whittaker
forms is defined there.

It has Iwahori fixed vectors and is weakly contained in
$\rho_{G_k}\boxtimes\rho_{H_m}$, by continuity of tensor products
\cite[Proposition F.3.2, p.~433]{BHV} applied to the pullbacks to
$G_k(F)\times H_m(F)$. So $\pi_1\boxtimes\pi\prec\lambda_M$. Restricting to
the closed subgroup $H_m(F)$ \cite[Proposition F.3.4, p.~433]{BHV} gives
$\pi\prec(\pi_1\boxtimes\pi)|_{H_m(F)}\prec\lambda_M|_{H_m(F)}$, and the
last representation is a multiple of $\lambda_{H_m}$, hence weakly
equivalent to it. So $\pi\prec\lambda_{H_m}$.
\end{proof}

So for each classical type an affirmative answer in rank $n$ at
$(E,v)$ gives one in every smaller rank (at least two in type $D$), and in
particular for $\SL_2$
(type $C$) or the adjoint group of rank one (type $B$).

For the classical models the general linear part of the discrete spectra
in Theorem~\ref{th:discrete} can be removed. For $m\ge1$ write
$D_{H_m}=L^2_{\rm disc}(H_m(E)\backslash H_m(\A))$.
Since $H_m$ is semisimple, this agrees with $D_M$ of
Theorem~\ref{th:discrete} for $M=H_m$.

\begin{lemma}\label{lem:factordisc}
For a connected reductive group $H$ over $E$ let $D_H$
carry the action of $H(\A)$ through projection along
$A_H^\infty$. For an irreducible subrepresentation $V$
of $D_H$ and a finite completion $F=E_v$, the action of
$H(F)$ on $V$ is a multiple of one irreducible unitary
representation.
\end{lemma}
\begin{proof}
Finis, Lapid
and M\"uller \cite[p.~3, Theorem 4.1 and the observation
following it, p.~20]{FLM} give trace class for smooth
compactly supported convolution on the discrete part of
$H(E)\backslash H(\A)^1$.

Indeed take the general expansion
for a reductive group over a number field and its term for
the entire group. We use no limit multiplicity assertion.
It follows that convolution by a continuous compactly supported
density on $H(\A)$ acts compactly on $D_H$. Indeed, integrate
along $A_H^\infty$ and approximate the resulting density on
$H(\A)^1$ in $L^1$ by functions smooth at infinity and locally
constant at the finite places. For this approximation use compact
product sets in coordinates on the kernel, correcting the finite
norm coordinates by $A_H^\infty$.

Write $L=H(F)$, $L'=H(\A^v)$, and let $\mathscr M$ be the
commutant of $L'$ on $V$. Take a nonzero averaging projection
$a$ for a compact open of $L$, and a positive convolution
$b$ on $L'$ of continuous compact support with $ab\ne0$,
using approximate identities and their adjoint products.
The operator $ab$ is compact. For small $\eps>0$ let $e$
be the spectral projection of $b$ on $[\eps,\infty)$.
Then $ae$ is nonzero of finite rank by compactness,
since the two operators commute and $ab$ is bounded below
there.

The algebra $a\mathscr M a$ acts faithfully on $aeV$.
Indeed its elements commute with $e$, and one killing
$aeV$ kills $eV$ and all its $L'$-translates. These span
densely by irreducibility since $eV$ is $L$-invariant.
Thus the corner is finite dimensional. Take a nonzero
projection $p$ of minimal rank on $aeV$ in it. Spectral
projections of self-adjoint elements give
$p\mathscr M p=\C p$. For every $g,h\in L$, the operator
$p\pi(g^{-1}h)p$ is therefore scalar on $pV$. Choose a unit
$y\in pV$ and let $\mathcal K$ be its closed cyclic $L$-space.
The map
\[
       \pi(g)y\otimes z\longmapsto\pi(g)z,\qquad z\in pV,
\]
is isometric by these scalar identities. It extends onto $V$
since the image is invariant under both groups. The two
actions are on separate factors and both must be irreducible,
which proves the lemma.
\end{proof}

\begin{cor}\label{cor:classdisc}
Let $G$ be the model of type $B_n$, $C_n$ or $D_n$ above. Problem~\ref{prob}
holds for $G$ at $(E,v)$ if and only if
\begin{enumerate}[label=\textup{(\alph*)}]
\item condition \textup{(iii)} of Theorem~\ref{th:cusp} holds in every
degree $2\le d\le n$ (vacuous for $n=1$), and
\item for every $1\le m\le n$, with $m\ge2$ in type $D$, every irreducible unitary generic
representation $\varpi$ of $H_m(F)$ with Iwahori fixed vectors that occurs
as the local factor at $v$ of an irreducible subrepresentation of
$D_{H_m}$ satisfies $\varpi\prec\lambda_{H_m(F)}$.
\end{enumerate}
\end{cor}

\begin{proof}
\emph{Necessity.} Condition (a) is Theorem~\ref{th:levi}. For (b), let
$m$ be as there. Problem~\ref{prob} holds for $H_m$ at $(E,v)$, by
hypothesis if $m=n$ and by Corollary~\ref{cor:descend} if $m<n$. An
irreducible subrepresentation of $D_{H_m}$ is a subrepresentation of
$L^2(H_m(E)\backslash H_m(\A))$, whose restriction to $H_m(F)$ is a
multiple of an irreducible unitary representation $\varpi$ of $H_m(F)$,
its local factor, by Lemma~\ref{lem:factordisc}. So $\varpi$ is weakly
contained in $\rho_{H_m}$,
and Problem~\ref{prob} for $H_m$ gives $\varpi\prec\lambda_{H_m}$.

\emph{Sufficiency.} Assume (a) and (b). In types $B$ and $C$ every
standard Levi factor of $G$ has the block form
$\diag(g_1,\ldots,g_r,h,g_r^*,\ldots,g_1^*)$ with $g_i\in G_{n_i}$, $h\in
H_m$, $\sum_i n_i+m=n$ and $m\ge0$, where $H_0$ is trivial.

In type $D$ let $j<n-1$ be the largest index for which $\alpha_j$
is not a simple root of $M$, taking $j=0$ if there is no such index.
If both $\alpha_{n-1}$ and $\alpha_n$ are simple roots of $M$,
the same block form holds with $m=n-j\ge2$.
If only $\alpha_{n-1}$ occurs, the last block is $G_{n-j}$ on
$v_{j+1},\ldots,v_n$ and $m=0$. If neither occurs, the last two
blocks are $G_{n-1-j}$ on $v_{j+1},\ldots,v_{n-1}$ and $G_1$ on
$v_n$, again with $m=0$.

If only $\alpha_n$ occurs, first conjugate by the permutation
matrix $\theta$ interchanging $v_n$ and $v_{-n}$. This preserves
$B_0$, the torus and the lattice, fixes $E_i$ for $i<n-1$ and
interchanges $E_{n-1}$ and $E_n$. It therefore preserves the
Borel, hyperspecial and Iwahori subgroups and the measures.
It induces a length-preserving automorphism of the Iwahori--Hecke
algebra fixing the sign projector. It carries $M$ to the case in
which only $\alpha_{n-1}$ occurs among the two terminal simple
roots.

As in
the proof of Corollary~\ref{cor:descend}, $M\cong G_{n_1}\times\cdots
\times G_{n_r}\times H_m$ compatibly with tori, Borel and Iwahori
subgroups, and $A_M^\infty$ is the product of the groups $A^\infty$ of the
general linear blocks. So $A_M^\infty M(E)\backslash M(\A)$ is the
product of the corresponding quotients of the blocks and of
$H_m(E)\backslash H_m(\A)$. By the separation argument for a product
Levi in Section~\ref{sec:lin}, which uses only the product structure,
every irreducible subrepresentation of $D_M$ is a tensor product
$\sigma_1\otimes\cdots\otimes\sigma_r\otimes\sigma$ of irreducible
discrete constituents of the factors, and $D_M$ is their Hilbert sum.
Each tensor summand restricts to $M(F)$ as a multiple of the
irreducible representation
$\bigotimes_i\sigma_{i,v}\otimes\sigma_v$, by Lemma~\ref{lem:factordisc}.

Apply the proof of Theorem~\ref{th:discrete} to these Hilbert sums,
as in Corollary~\ref{cor:pgln}. By the formula for minimal coset
representatives the terms without a sign vector for $M$ vanish
on $T\sg$. Thus it suffices
that every local factor $\bigotimes_i\sigma_{i,v}\otimes\sigma_v$ with a
sign vector for $M$ is weakly contained in $\lambda_{M(F)}$. Such a vector
gives a sign vector for each factor, since the sign projector of $M$ is
the tensor product of those of the factors. Each $\sigma_{i,v}$ is then
generic by Lemma~\ref{lem:sign}.

By the discrete blocks of \cite[pp.~605--607, 639--642, 647--649]{MW}
recalled in Section~\ref{sec:lin}, $\sigma_i$ is cuspidal, with Iwahori
fixed vectors at $v$, so $\sigma_{i,v}\prec\lambda_{G_{n_i}}$ by (a) for
$n_i\ge2$ and trivially for $n_i=1$. If $m\ge1$, then $\sigma_v$ is
generic by Lemma~\ref{lem:sign} applied to $H_m$, it has Iwahori fixed
vectors, and (b) gives $\sigma_v\prec\lambda_{H_m}$. The tensor product
is weakly contained in $\lambda_{M(F)}$ by \cite[Proposition F.3.2,
p.~433]{BHV} applied to pullbacks. The rest of the proof of
Theorem~\ref{th:discrete} gives Problem~\ref{prob}.
\end{proof}

Thus for the classical models the problem at $(E,v)$ is the Ramanujan bound
at $v$ for Iwahori cusps of degree at most $n$ together with the same
question for the generic Iwahori local factors of the discrete spectra
of the groups $H_m$, $m\le n$ ($m\ge2$ in type $D$), themselves.
Condition (b) includes the residual spectrum of $H_m$.
Theorem~\ref{th:fulltheorem} applies to the indicated generic
local factors without classifying their global packets.

For $m=1$ in type $B$, condition (b) is
equivalent to the condition of Corollary~\ref{cor:pgl2}, by the same
argument for $H_1$, whose standard Levi factors are the torus and $H_1$. For
$n\ge2$, condition (a) implies (b) for $m=1$. Indeed, condition (iii) in
degree two gives Problem~\ref{prob} for every split model of type $A_1$ at
$(E,v)$, by the final assertion of Theorem~\ref{th:cusp}, in particular for
$H_1$ in types $B$ and $C$, and the necessity part of the proof then gives
(b) for $m=1$. So for $n\ge2$ only $m\ge2$ matters in (b).

The exceptional type $\mathsf G_2$ has a model of the same kind, and both of its
maximal Levi factors are general linear. Take $X=\Z\alpha_1\oplus\Z\alpha_2$
with $\alpha_1$ short, $\alpha_2$ long,
$\ip{\alpha_1}{\alpha_1^\vee}=\ip{\alpha_2}{\alpha_2^\vee}=2$,
$\ip{\alpha_2}{\alpha_1^\vee}=-3$ and $\ip{\alpha_1}{\alpha_2^\vee}=-1$. The
root lattice equals the weight lattice. Let $V$ have basis
$v_1,\ldots,v_7$ of weights
\[
 2\alpha_1+\alpha_2,\ \alpha_1+\alpha_2,\ \alpha_1,\ 0,\ -\alpha_1,\
 -\alpha_1-\alpha_2,\ -2\alpha_1-\alpha_2 ,
\]
the short roots and zero, which span $X$.

Let $E_1$ send
$v_2\mapsto v_1$, $v_4\mapsto2v_3$, $v_5\mapsto v_4$, $v_7\mapsto v_6$, let
$E_2$ send $v_3\mapsto v_2$, $v_6\mapsto v_5$, both killing the other
basis vectors, let $B_0=\diag(1,1,1,2,1,1,1)$ and
$F_i=B_0^{-1}E_i^{\mathsf t}B_0$. Thus $F_1$ sends $v_1\mapsto v_2$,
$v_3\mapsto v_4$, $v_4\mapsto 2v_5$, $v_6\mapsto v_7$, and $F_2$ sends
$v_2\mapsto v_3$, $v_5\mapsto v_6$. A direct check gives
$[E_i,F_j]=\delta_{ij}H_i$ with $H_i$ the diagonal matrices of the
values $\ip{\lambda_a}{\alpha_i^\vee}$, namely $(1,-1,2,0,-2,1,-1)$ for
$i=1$ and $(0,1,-1,0,1,-1,0)$ for $i=2$. The squares $E_1^2$ and $F_1^2$
are $2$ times integral matrices, $E_1^3=F_1^3=0$, and $E_2^2=F_2^2=0$. So
these are split data in the sense of Section~\ref{sec:model}. The
matrices generate a Lie algebra of dimension $14$, and
$\operatorname{ad}(E_1)^4E_2=\operatorname{ad}(E_2)^2E_1=0$.

For $i=1,2$ let $M_i$ (not to be confused with the monoid $M$
of~\eqref{eq:I}) be the standard Levi factor with simple root
$\alpha_i$. Then $M_i$ has a general linear factor of degree two, with $T'$
trivial. For $M_1$ put $e_1=2\alpha_1+\alpha_2$ and
$e_2=\alpha_1+\alpha_2$, so $\alpha_1=e_1-e_2$. In these coordinates the
weights of $v_1,\ldots,v_7$ are $e_1$, $e_2$, $e_1-e_2$, $0$, $e_2-e_1$,
$-e_2$, $-e_1$, and $V$ is the sum of the standard representation on
$v_1,v_2$, of the symmetric square twisted by $\det^{-1}$ on $v_3,v_4,v_5$,
realized on the lattice spanned by $x^2,2xy,y^2$, and of the dual
standard representation on $v_6,v_7$.

For $M_2$ put $e_1=-\alpha_1$ and
$e_2=-\alpha_1-\alpha_2$, so $\alpha_2=e_1-e_2$, and the weights are
$-e_1-e_2$, $-e_2$, $-e_1$, $0$, $e_1$, $e_2$, $e_1+e_2$. Then $V$ is the sum
of $\det^{-1}$, the dual standard representation on $v_2,v_3$, the trivial
representation, the standard representation on $v_5,v_6$ and $\det$.
In each case $E_i$ and $F_i$ are the images of the standard nilpotent
matrices of $\mathfrak{gl}_2$ in these representations, after changing the
signs of some basis vectors of the dual standard summand, and the
weights match the diagonal torus. The resulting homomorphism
$\varphi_i:\GL_2\to\GL(V)$ of group schemes over $\Z$ has integral
polynomial coefficients.

It is a closed immersion, since the entries of
$g$ and $\det g^{-1}$ are polynomials in the matrix entries of
$\varphi_i(g)$, and $\varphi_i(g)\in\GL(V_\OO)$ forces $g\in\GL_2(\OO)$,
because $V$ contains the standard representation as a summand. Over a
field or a local ring, $\GL_2$ is generated by diagonal and elementary
matrices, so $\varphi_i$ maps onto the group generated by $T$ and
$x_i(c),y_i(c)$, which is $M_i$. These are the only rings at which $M_i$ is used (the
fields $E$, $F$, the rings $\OO_w$ and, through restricted products, the
adeles), and the isomorphism is used in this sense.

By~\eqref{eq:I}, $\varphi_i^{-1}(I)$ is
the standard Iwahori subgroup. The entry of $g$ below the diagonal is an
entry of $\varphi_i(g)$ on the standard summand, and the standard Iwahori
subgroup is generated by diagonal units, $x(\OO)$ and $y(\fp)$, whose images
lie in $I$.

\begin{cor}\label{cor:g2}
For this model of type $\mathsf G_2$, Problem~\ref{prob} holds at $(E,v)$ if and
only if
\begin{enumerate}[label=\textup{(\alph*)}]
\item condition \textup{(iii)} of Theorem~\ref{th:cusp} holds in degree
two, and
\item every irreducible unitary generic representation $\pi$ of $G(F)$
with Iwahori fixed vectors and $\pi\prec D_G=L^2_{\rm disc}(G(E)\backslash
G(\A))$ satisfies $\pi\prec\lambda_{G(F)}$.
\end{enumerate}
\end{cor}

\begin{proof}
The group is semisimple, so $A_G^\infty$ is trivial. \emph{Necessity.}
Condition (a) is Theorem~\ref{th:levi} for $M_1$. For (b), $D_G$ is a
subrepresentation of $\rho$, so $\pi\prec\rho$, and Problem~\ref{prob}
gives $\pi\prec\lambda$. \emph{Sufficiency.} The standard Levi factors
are $T$, $M_1$, $M_2$ and $G$. The condition of
Theorem~\ref{th:discrete} holds for the torus, by the remark following
that theorem, and for $G$ it is (b). By (a) and Theorem~\ref{th:cusp},
(iii)$\Rightarrow$(ii) for $n=2$, Problem~\ref{prob} holds for $\GL_2$ at $(E,v)$,
hence for $M_1$ and $M_2$ through $\varphi_1$ and $\varphi_2$, which
match the groups, tori, Borel and Iwahori subgroups, the quotients and
$A_{M_i}^\infty$ with those of $\GL_2$. The necessity part of
Theorem~\ref{th:discrete}, applied to the model $M_i$ and its Levi
factor $M_i$, gives the condition for $M_i$. Theorem~\ref{th:discrete}
now gives Problem~\ref{prob} for $G$.
\end{proof}

So for $\mathsf G_2$ the problem at $(E,v)$ is the Ramanujan bound at $v$ for
Iwahori cusps of $\GL_2$ together with the same question for the generic
Iwahori constituents of the discrete spectrum of $\mathsf G_2$ itself.

The same argument applies to every model. Say that a standard Levi factor
$M$ is \emph{of general linear type} if there is an isomorphism of split
group schemes over $\Z$, $M\cong G_{n_1}\times\cdots\times G_{n_r}\times T'$
with $T'$ a split torus, carrying $T$ to the product of the diagonal tori
and $T'$, and $B\cap M$ to the product of the upper triangular Borel
subgroups and $T'$. As for a single general linear factor, applied
blockwise, it then matches the Iwahori subgroups and the groups of
integral points. The torus and $G_n$ itself are of general linear type.

\begin{cor}\label{cor:glred}
Let $G$ be a model and let $\mathcal D$ be the set of degrees $d\ge2$ for
which some standard Levi factor has a general linear factor of degree
$d$. Problem~\ref{prob} holds for $G$ at $(E,v)$ if and only if
\begin{enumerate}[label=\textup{(\alph*)}]
\item for every $d\in\mathcal D$ and every unitary cuspidal $\Gamma$ of
$G_d$ with $\Gamma_v^{I_d}\ne0$, $\Gamma_v\prec\lambda_{G_d(F)}$, and
\item the condition of Theorem~\ref{th:discrete} holds for every standard
Levi factor $M$ that is not of general linear type.
\end{enumerate}
\end{cor}

\begin{proof}
\emph{Necessity.} Condition (a) follows from Theorem~\ref{th:levi}
and (b) from Theorem~\ref{th:discrete}.

\emph{Sufficiency.} In the proof of Theorem~\ref{th:discrete}
consider each fibre $(P,s)$ separately. When $M$ is not of
general linear type, (b) supplies the required hypothesis.
For $M$ of general linear type,
$M\cong\prod_iG_{n_i}\times T'$, we use Hilbert sums instead, as in
Corollary~\ref{cor:classdisc}. If $n_1\ge2$, replacing the
blocks $G_{n_i}$, $i\ne1$, by their diagonal tori gives a standard Levi
factor of $G$ contained in $M$ with a general linear factor of degree
$n_1$, so $n_1\in\mathcal D$. The same holds for every $n_i\ge2$. The
isomorphism identifies $A_M^\infty M(E)\backslash M(\A)$ with the product
of the corresponding quotients for the blocks and for $T'$.

As in the
proof of Corollary~\ref{cor:classdisc}, every irreducible subrepresentation
of $D_M$ is a tensor product of discrete constituents
$\sigma_1,\ldots,\sigma_r$ of the blocks and a unitary character $\chi$ of
the compact group $A_{T'}^\infty T'(E)\backslash T'(\A)$.
The space $D_M$ is their Hilbert sum. Each tensor summand
restricts to $M(F)$ as a multiple of the irreducible representation
$\bigotimes_i\sigma_{i,v}\otimes\chi_v$. The terms without a sign
vector for $M$ vanish on $T\sg$ by the shuffle description.
It suffices to show that each local factor with a sign vector
for $M$ is weakly contained in $\lambda_{M(F)}$.

The sign vector
gives one for each block, so each
$\sigma_{i,v}$ is generic by Lemma~\ref{lem:sign}, each $\sigma_i$ is
cuspidal with Iwahori fixed vectors at $v$ by \cite[pp.~605--607, 639--642,
647--649]{MW} as recalled in
Section~\ref{sec:lin}, and $\sigma_{i,v}\prec\lambda_{G_{n_i}}$ by (a), or
trivially if $n_i=1$. Also $\chi_v\prec\lambda_{T'(F)}$ since $T'(F)$ is
abelian. The tensor product is weakly contained in $\lambda_{M(F)}$ by
\cite[Proposition F.3.2, p.~433]{BHV} applied to pullbacks.
\end{proof}

Thus the general linear part of the discrete spectra in
Theorem~\ref{th:discrete} is always controlled by the Ramanujan bound at
$v$ in the degrees of $\mathcal D$, and only the Levi factors not of
general linear type (among them $G$, unless $G$ is itself of general
linear type) carry a further condition.
Corollaries~\ref{cor:classdisc} and~\ref{cor:g2} make the remaining Levi
factors explicit for the classical models and for $\mathsf G_2$.

The central quotient step in the proof of Corollary~\ref{cor:pgln}
extends this to some Levi factors that are not of general linear type.
Say that a standard Levi factor $M$ is \emph{of central general linear
type} if there are $\tilde M=G_{n_1}\times\cdots\times G_{n_r}\times T'$, with
$T'$ a split torus, and homomorphisms $\varphi:\tilde M(R)\to M(R)\subset\GL(V_R)$ for
fields and local rings $R$, natural in $R$ and given by an algebraic representation of
$\tilde M$ on $V$ over $\Z$, satisfying the following conditions.
The map $\varphi$ carries the product $\tilde T$ of the diagonal
tori and $T'$ to $T$.

On cocharacters the induced map
$\varphi_*:Y(\tilde T)\to Y(T)$ is surjective with kernel the
cocharacter lattice of a central subtorus $Z$ of $\tilde M$.
The dual map $\varphi^*$ induces a bijection
$\alpha\mapsto\varphi^*\alpha$ from the simple roots of $M$ onto
those of $\tilde M$. If $\varphi^*\alpha_i=e_k-e_{k+1}$ in a
block, then $\varphi(1+c\,e_{k,k+1})=x_i(c)=\exp(cE_i)$ and
$\varphi(1+c\,e_{k+1,k})=\exp(cF_i)$.
For $Z=1$ we recover general linear type.
Then $\tilde T\cong Z\times T$, since a surjection of lattices splits, so
$\varphi:\tilde T(R)\to T(R)$ is onto with kernel $Z(R)$ for every ring $R$.
Over a field or a local ring $R$ the torus and elementary matrices
generate $\tilde M(R)$ by elimination with unit pivots.

Thus the
representation has image $M(R)$, generated by $T(R)$ and the
$x_i(c),y_i(c)$ of its simple roots (Section~\ref{sec:model}).
Also $\varphi(I_{\tilde M})=I_M$, by the product description with
torus over $\OO$ and positive and negative parameters in $\OO$ and
$\fp$, respectively. Over a field the kernel is
$Z(R)$, by the Bruhat decompositions, since $\varphi$ induces the identity
on the Weyl groups and is injective on the unipotent radicals of the Borel
subgroups.

\begin{cor}\label{cor:glredc}
Let $G$ be a model and $\mathcal D$ as in Corollary~\ref{cor:glred}. The
equivalence of Corollary~\ref{cor:glred} still holds when \textup{(b)} is
required only for the standard Levi factors $M$ that are neither of
general linear type nor of central general linear type with every
$n_i\ge2$ in $\mathcal D$.
\end{cor}

\begin{proof}
Necessity is contained in Corollary~\ref{cor:glred}. For sufficiency, let
$M$ be of central general linear type with every $n_i\ge2$ in $\mathcal D$,
and apply the sufficiency argument of Corollary~\ref{cor:glred} to $M$ as in
the proof of Corollary~\ref{cor:pgln}. By the properties above, applied at
every completion and to the integral points at almost all places,
$M(R)=\tilde M(R)/Z(R)$ for $R=E$, $F$ and $\A$. The torus $A_M^\infty$ is the
image of $A_{\tilde M}^\infty$, so $A_M^\infty M(E)\backslash M(\A)$ is the quotient of
$A_{\tilde M}^\infty\tilde M(E)\backslash\tilde M(\A)$ by $Z(\A)$, which acts through the
compact group $Z(\A)/Z(E)A_Z^\infty$ and commutes with $\tilde M(\A)$. So $D_M$ is
the subspace of $D_{\tilde M}$ on which $Z(\A)$ acts trivially.

As in the proof
of Corollary~\ref{cor:glred}, $D_{\tilde M}$ is the Hilbert sum of the tensor
products $\sigma_1\otimes\cdots\otimes\sigma_r\otimes\chi$, on each of which
$Z(\A)$ acts by a character, and the restriction of $D_M$ to $M(F)$ is a
Hilbert sum of multiples of the local factors
$\pi=\bigotimes_i\sigma_{i,v}\otimes\chi_v$ of the terms on which this
character is trivial. As there, it suffices to treat such a $\pi$ with a sign
vector for $M$. Since $I_M$ is the image of $I_{\tilde M}$, the map of
extended affine Weyl groups is surjective (because $\varphi_*$ is) and
preserves lengths, which are computed from the same roots, so the double
cosets correspond as in the proof of Corollary~\ref{cor:pgln} and a sign
vector for $M$ is one for $\tilde M$.

As in the proof of
Corollary~\ref{cor:glred}, each $\sigma_i$ is then cuspidal with Iwahori
fixed vectors at $v$ and $\sigma_{i,v}\prec\lambda_{G_{n_i}}$ by (a), or
trivially if $n_i=1$, and $\pi\prec\lambda_{\tilde M(F)}$ by \cite[Proposition
F.3.2, p.~433]{BHV}. The central quotient step in the proof of
Corollary~\ref{cor:pgln} uses only that $I_M$ is the image of $I_{\tilde M}$,
the surjectivity of the map of extended affine Weyl groups, the equality
of lengths, and Lemma~\ref{lem:reg} for the blocks of $\tilde M$ together with
the unitarity of the operators $N_w$ for the factor $T'$, so it gives
$\pi\prec\lambda_{M(F)}$.
\end{proof}

\begin{lemma}\label{lem:intgraph}
For two split models $\tilde M,M$ with matched simple nodes, suppose
that a surjection of cocharacter lattices
$\varphi_*:Y(\tilde T)\to Y(T)$ takes the simple coroots to the
corresponding simple coroots and its dual $\varphi^*$ takes the
simple roots to the corresponding simple roots. There is a homomorphism
of their integral group schemes with this torus map carrying
$x_i(c),y_i(c)$ to the corresponding matrices with parameter $c$.
If $\varphi_*$ is bijective this is an isomorphism.
\end{lemma}

\begin{proof}
Use the schematic closures over $\Z$ in the given general linear
groups. Their ideals are the kernels of substitution in the ordered
big cell $U^+TU^-$, since this is true over $\Q$ and the Laurent
polynomial rings of parameters are torsion free. Thus each closure is
flat and the same description holds after flat base change to $\Z_p$.
The chart itself is open over $\Z$ by the triangular elimination
and polynomial reconstruction of Section~\ref{sec:model}. The proof
there over each $\Z_p$ also shows that every geometric fibre has
the stated Bruhat cover. In particular translates of the chart
by the integral Weyl lifts $n_w$ cover the scheme.

Indeed write a
geometric point in $B^-n_w B^-$ and factor the left negative
unipotent in the order putting first the roots sent positive by
$w^{-1}$. Moving the factors across $n_w$ gives an element of
$n_w U^+ T U^-$. This also applies to a standard Levi by retaining
the given weights, torus and just the indicated simple operators.

Form the direct sum of the source matrices with the target
matrices in which each weight $\lambda$ has been replaced by
$\varphi^*\lambda$. The first block supplies spanning. The root
condition gives the shifts, the coroot condition the diagonal
commutators, and the form and divided powers are blockwise.
This is therefore another split model. Projection onto either
block gives a morphism of the closures, since over $\Q$ it carries
all generators to the indicated generators or torus elements.
On each translated chart projection to the first block is an
isomorphism to the corresponding source chart. The torus lattice
is unchanged, and for each root one uses the same word in the
simple lifts to transport the same simple parameter.

These chart inverses glue. Over $\overline{\Q}$ the first projection
has trivial kernel on points. By Bruhat its Weyl part must be trivial,
then the torus and positive parameters are trivial by spanning and
unique coordinates in that block. Thus the inverses agree over the
generic fibre, which is reduced and schematically dense in each
overlap by flatness. They give an inverse to projection since the
translated charts also cover the direct sum model. Following this
inverse by the second projection gives the required homomorphism.
For bijective $\varphi_*$ the argument applies to both projections.
\end{proof}

In each ordered chain
$c=(c_1,\ldots,c_{d-1})$ choose $x_1$ and put
$x_{j+1}=x_j-\alpha_{c_j}$. Require that all these $x_j$, with
the indicated extra torus characters, form a basis of $X$, and
that $\alpha_{c_j}^\vee=x_j^*-x_{j+1}^*$ in the dual basis.
Call these the chain properties. They give an integral isomorphism
with the product of the $\GL_d$ and the extra torus by
Lemma~\ref{lem:intgraph}, preserving $T$, positive roots, integral
points and Iwahori subgroups.

Conversely an isomorphism respecting
$T$ and the Borel identifies positive roots by the tangent spaces
in the big cell over characteristic zero. It identifies the coroots
as well by the reflection formula on the character lattice, since it
identifies the normalizers and hence the simple reflections. Thus the
chain properties are necessary, allowing either orientation of each
chain.

We verify the basis condition by computing a determinant. Prescribe
the simple coroot pairings of each first $x_1$ to be $1$ at the
start of its chain and $0$ elsewhere on the chosen nodes, and
require the extra characters to vanish there. The Cartan integers
then give the desired pairings for every $x_j$ by the recursion.
For each chain replace $x_d$ by
\[
          s_c=\sum_{j=1}^d x_j
             =d x_1-\sum_{j<d}(d-j)\alpha_{c_j}.
\]
The remaining $d-1$ columns on the chain coordinates form a
triangular matrix with diagonal $1$. Thus in the fundamental weight
lattice it suffices to test the sums and extra characters on the
unused coordinates.

For $\mathsf E_r$, $6\le r\le8$, use the chain $1,3,4,\ldots,r$
and node $2$ attached at $4$, with the fundamental weights
$\varpi_i$ as the basis of $X$. The Cartan determinant is $9-r$,
by expansion at the last vertex, giving $d_r=2d_{r-1}-d_{r-2}$
with $d_4=5$, $d_5=4$ by the same expansion on the diagrams
$\mathsf A_4,\mathsf D_5$. Normalize roots to squared length two.
In types $\mathsf E_6,\mathsf E_7$ use the orbit of $\varpi_1$,
respectively $\varpi_7$. Their squared lengths are $4/3$ and
$3/2$ by the diagonal cofactors (deleting the node gives
$\mathsf D_5$ and $\mathsf E_6$ respectively).

Thus $\lambda_i=(\lambda,\alpha_i)\in\Z$ and $|\lambda_i|<2$
on the orbit. The differences span the root lattice,
as they include the starting simple root by reflection and then
every neighbouring root successively by reflection. The original
weight lies outside the even root lattice, of prime index in $X$,
so the weights span $X$.

On the orbit basis let $E_i v_\lambda=v_{\lambda+\alpha_i}$ if
$\lambda_i=-1$ and zero otherwise, $F_i=E_i^{\mathsf t}$ and
$B_0=1$. The nonzero move is reflection. Each string gives the
diagonal commutator and zero squares. For $i\ne j$, if
$\lambda-\alpha_j+\alpha_i$ lies in the orbit then its coordinates
at $i,j$ force $A_{ij}=0$, $\lambda_i=-1$, $\lambda_j=1$.
Both compositions have coefficient one. If the indicated weight
is absent, both compositions vanish on the corresponding basis
vector. This proves the model conditions. Operators of the same
sign at nonadjacent nodes also commute, since they act according
to independent coordinates.

In $\mathsf E_6$ take $c=(1,3,4,5)$,
$x_1=\varpi_1$ and $y=-3\varpi_2-2\varpi_6$. On the unused
coordinates $(2,6)$ the sum $s_c$ and $y$ are $(2,1)$ and
$(-3,-2)$, of determinant $-1$. This gives a factor
$\GL_5\times\mathbb G_m$, hence all degrees from two to five
by restriction to its standard Levi factors.

In all three diagrams the unique chain on $r-1$ nodes is the
one omitting $2$. In either orientation $x_1$ must be the starting
fundamental weight plus $m\varpi_2$. Starting at $1$ gives
$s_c=(rm+r-3)\varpi_2$, since node $4$ occurs third, while
starting at $r$ gives $s_c=(rm+3)\varpi_2$. Neither coefficient
can be $\pm1$. Thus a factor of degree $r$ is impossible, and
a larger degree is ruled out by the diagram.

\begin{cor}\label{cor:e6}
For this model of type $\mathsf E_6$, Problem~\ref{prob} at $(E,v)$ implies
condition \textup{(iii)} of Theorem~\ref{th:cusp} for $n=5$, the
Ramanujan bound at $v$ for Iwahori cusps of degree at most five.
Problem~\ref{prob} holds at $(E,v)$ if and only if this bound holds and
the condition of Theorem~\ref{th:discrete} holds for the standard Levi
factors not of general linear type.
\end{cor}

\begin{proof}
The first assertion is Theorem~\ref{th:levi} with the Levi factors just
described. The second is Corollary~\ref{cor:glred}, since the degrees
occurring in $\mathcal D$ are at most five. Indeed, a general linear factor of
degree $d$ needs a Levi factor whose simple roots form a chain of type
$\mathsf A_{d-1}$, so $d\le6$, and $d=6$ is
excluded above.
\end{proof}

Type $\mathsf F_4$ is obtained from the model of type $\mathsf E_6$ by
folding. On the same space $V$, with $B_0=1$, put $E^{\mathsf F}_1=E_2$,
$E^{\mathsf F}_2=E_4$, $E^{\mathsf F}_3=E_3+E_5$, $E^{\mathsf F}_4=E_1+E_6$ in the
numbering of type $\mathsf E_6$, and $F^{\mathsf F}_i$ the transposes. Give
$v_\lambda$ the weight with coordinates
$(\ip\lambda{\alpha_2^\vee},\ip\lambda{\alpha_4^\vee},
\ip\lambda{\alpha_3^\vee}+\ip\lambda{\alpha_5^\vee},
\ip\lambda{\alpha_1^\vee}+\ip\lambda{\alpha_6^\vee})$ in $X=\Z^4$, the
Chevalley normalization of type $\mathsf F_4$ with $\alpha_1,\alpha_2$ long.
In these coordinates the shifts are given, in order, by the vectors in
\[
 \begin{pmatrix}
   2&-1&0&0\\ -1&2&-2&0\\ 0&-1&2&-1\\ 0&0&-1&2
 \end{pmatrix}.
\]

The folded weights span since the coordinate map is surjective.
Expansion gives $[E^{\mathsf F}_i,F^{\mathsf F}_j]=\delta_{ij}H_i$
by the commutators before folding. The commuting pairs give
$(E^{\mathsf F}_3)^2/2=E_3E_5$ and $(E^{\mathsf F}_4)^2/2=E_1E_6$,
with cubes zero, and transposition treats the lowering operators.
Thus this is a Chevalley model even with repeated weights.

For the chain $(1,2)$ take
$x_1=\varpi_1-\varpi_3-4\varpi_4$ and $y=\varpi_4$.
In coordinates $(3,4)$ one has $s_c=(-1,-12)$, $y=(0,1)$.
For $(3,4)$ use $x_1=-4\varpi_1-\varpi_2+\varpi_3$ and
$y=\varpi_1$. In coordinates $(1,2)$ one has
$s_c=(-12,-1)$, $y=(1,0)$. Both pairs are unimodular, giving
$\GL_3\times\mathbb G_m$ in each case.

The three Levi factors of type $\mathsf A_1\times\mathsf A_1$, on
$\{\alpha_a,\alpha_b\}=\{\alpha_1,\alpha_3\}$, $\{\alpha_1,\alpha_4\}$ and
$\{\alpha_2,\alpha_4\}$, with $\alpha_a$ long and $\alpha_b$ short, are of general
linear type as well, with $T'$ trivial. Take $x_1,x_2=x_1-\alpha_a,z_1,
z_2=z_1-\alpha_b$ equal to
\begin{gather*}
 \varpi_1-\varpi_2,\ -\varpi_1,\ -\varpi_2+\varpi_3-\varpi_4,\ -\varpi_3;\qquad
 \varpi_1-\varpi_2,\ -\varpi_1,\ \varpi_4-\varpi_3,\ -\varpi_4;\\
 \varpi_2-\varpi_1-2\varpi_3,\ -\varpi_2,\ \varpi_4-\varpi_3,\ -\varpi_4
\end{gather*}
respectively. The pairings at $a,b$ are the required ones.
The two sums on the unused nodes in increasing order are
$(-1,0),(-1,-1)$ in the first case, $(-1,0),(0,-1)$
in the second, and $(-1,-2),(0,-1)$ in the third.
All three give bases and hence integral isomorphisms by
Lemma~\ref{lem:intgraph}.

Of the standard Levi subgroups of this model,
those on at most two simple roots, except for $\{\alpha_2,\alpha_3\}$,
are of general linear type. For the pairs $\alpha_1,\alpha_2$ and
$\alpha_3,\alpha_4$ this follows from the two constructions of
degree three. Restriction gives the case of one simple root.
The preceding paragraph covers type $\mathsf A_1\times\mathsf A_1$.
The others are not, namely $G$, those whose simple roots contain the pair
$\alpha_2,\alpha_3$ (of types $\mathsf B_2$, $\mathsf B_3$ on
$\alpha_1,\alpha_2,\alpha_3$ and $\mathsf C_3$ on $\alpha_2,\alpha_3,\alpha_4$), since
a product of general linear groups has a root system of type $\mathsf A$,
and those on $\alpha_1,\alpha_2,\alpha_4$ and on $\alpha_1,\alpha_3,\alpha_4$, since
$\GL_3\times\GL_2$ has a maximal torus of rank five and $T$ has rank four.

These last two are of central general linear type, with
$\tilde M=\GL_3\times\GL_2$ and $Z\cong\mathbb G_m$. For the Levi factor on
$\alpha_1,\alpha_2,\alpha_4$ let $\GL_3$ act through the chain $\alpha_1,\alpha_2$
and $\GL_2$ through $\alpha_4$, and define $\varphi^*:X\to X(\tilde T)=\Z^3\oplus\Z^2$
by
\begin{gather*}
 \varpi_1\mapsto(-2,-3,-3;-6,-6),\quad \varpi_2\mapsto(-5,-5,-6;-12,-12),\\
 \varpi_3\mapsto(-4,-4,-4;-9,-9),\quad \varpi_4\mapsto(-2,-2,-2;-4,-5).
\end{gather*}

For the Levi factor on $\alpha_1,\alpha_3,\alpha_4$
let $\GL_3$ act through the chain $\alpha_3,\alpha_4$ and $\GL_2$ through
$\alpha_1$, with
\begin{gather*}
 \varpi_1\mapsto(1,1,1;-1,-2),\qquad \varpi_2\mapsto(2,2,2;-3,-3),\\
 \varpi_3\mapsto(2,1,1;-2,-2),\qquad \varpi_4\mapsto(1,1,0;-1,-1).
\end{gather*}
In each array of four vectors, multiplication on the left by
the simple roots in the folded Cartan matrix for the ordered chain and
then the isolated node gives $e_1-e_2,e_2-e_3,f_1-f_2$ in the
two blocks. Taking the corresponding differences of columns gives
the three coordinate coroots. Deleting column $j$ and multiplying
its minor by $(-1)^{j-1}$ gives, as $j$ varies,
$(3,3,3,-2,-2)$ and $(-1,-1,-1,-1,-1)$ respectively.

These primitive vectors show surjectivity of the dual maps, since
the adjugates put every maximal minor times the target in the
image. They also span the respective kernels by cofactor expansion.
The resulting central tori are the block scalars
$t\mapsto(t^3,t^{-2})$ and $t\mapsto(t,t)$.
Lemma~\ref{lem:intgraph} supplies the required integral actions.

\begin{cor}\label{cor:f4}
For this model of type $\mathsf F_4$, Problem~\ref{prob} at $(E,v)$ implies
condition \textup{(iii)} of Theorem~\ref{th:cusp} for $n=3$, the Ramanujan
bound at $v$ for Iwahori cusps of degree at most three.
Problem~\ref{prob} holds at $(E,v)$ if and only if this bound holds and the condition of
Theorem~\ref{th:discrete} holds for the four standard Levi factors $G$
and those with simple roots $\{\alpha_2,\alpha_3\}$,
$\{\alpha_1,\alpha_2,\alpha_3\}$ and $\{\alpha_2,\alpha_3,\alpha_4\}$, of types
$\mathsf F_4$, $\mathsf B_2$, $\mathsf B_3$ and $\mathsf C_3$.
\end{cor}

\begin{proof}
By Theorem~\ref{th:levi} and Corollary~\ref{cor:glredc}, the degrees in
$\mathcal D$ being $2$ and $3$, with the Levi factors of general linear
and of central general linear type from the paragraphs above.
\end{proof}

In the model of type $\mathsf E_7$ constructed above using
$\varpi_7$ take the chain $(6,5,4,3,1)$,
$x_1=\varpi_6-4\varpi_2-\varpi_7$ and $y=\varpi_2$.
In coordinates $(2,7)$ the sum and $y$ are $(-21,-1)$
and $(1,0)$. This gives $\GL_6\times\mathbb G_m$ and by
restriction all degrees from two to six. The maximal chain
obstruction above rules out degree seven.

\begin{cor}\label{cor:e7}
For this model of type $\mathsf E_7$, Problem~\ref{prob} at $(E,v)$ implies
condition \textup{(iii)} of Theorem~\ref{th:cusp} for $n=6$, the Ramanujan
bound at $v$ for Iwahori cusps of degree at most six.
Problem~\ref{prob} holds at $(E,v)$ if and only if this bound holds and the condition of
Theorem~\ref{th:discrete} holds for the standard Levi factors not of
general linear type.
\end{cor}

\begin{proof}
As for Corollary~\ref{cor:e6}, by Theorem~\ref{th:levi} and
Corollary~\ref{cor:glred}, the degrees in $\mathcal D$ being $2,\ldots,6$
by the paragraph above.
\end{proof}

For $\mathsf E_8$ use the root lattice, which equals $X$ by the
determinant computation above. Let $\Phi$ be the roots and $\epsilon$
the bimultiplicative function on the root lattice with values $\pm1$ and
$\epsilon(\alpha_i,\alpha_j)=-1$ exactly when $i=j$, or $i<j$ and $\alpha_i,\alpha_j$
are joined. Let $V$ have basis $e_\alpha$ ($\alpha\in\Phi$) and
$h_1,\ldots,h_8$, and define a bilinear bracket by
$[e_\alpha,e_\beta]=\epsilon(\alpha,\beta)e_{\alpha+\beta}$ if $\alpha+\beta\in\Phi$, zero if
$\alpha+\beta\notin\Phi\cup\{0\}$, $[e_\alpha,e_{-\alpha}]=-h_\alpha$ with
$h_\alpha=\sum c_ih_i$ for $\alpha=\sum c_i\alpha_i$,
$[h_i,e_\beta]=\ip\beta{\alpha_i^\vee}e_\beta=-[e_\beta,h_i]$ and $[h_i,h_j]=0$. Put
$E_i=[e_{\alpha_i},\cdot\,]$ and $F_i=-[e_{-\alpha_i},\cdot\,]$, give $e_\alpha$ the
weight $\alpha$ and $h_i$ the weight $0$, and let $B_0$ be $1$ on the $e_\alpha$
and the Cartan matrix on the $h_i$, the two spaces orthogonal.

Write
\[
  c_i(\beta)=\epsilon(\alpha_i,\beta),\qquad \beta_i=(\beta,\alpha_i).
\]
Away from $\pm\alpha_i$, the raising and lowering moves occur for
$\beta_i=-1$ and $1$ respectively, by reflection and equality of
root lengths. Their coefficients are $c_i(\beta)$ and $-c_i(\beta)$.
Inverse moves have equal coefficients since $c_i(\alpha_i)=-1$.
The remaining moves are
\[
 E_i e_{-\alpha_i}=F_i e_{\alpha_i}=-h_i,\quad
 E_i h_j=-A_{ij}e_{\alpha_i},\quad F_i h_j=-A_{ij}e_{-\alpha_i}.
\]
These prove adjointness for $B_0$, $[E_i,F_i]=H_i$ and integrality
of the divided powers, since the only nonzero squares go through
$h_i$ with total coefficient $2$ and cubes vanish.

For $i\ne j$ both $E_iF_j,F_jE_i$ vanish on the $h_k$ and cannot
end in weight zero, since $\alpha_j-\alpha_i$ is never a root.
On $e_{\alpha_j}$ the path through $h_j$ gives $A_{ij}e_{\alpha_i}$,
and on $e_{-\alpha_i}$ the path through $h_i$ gives
$A_{ij}e_{-\alpha_j}$. In either case the other path exists exactly
for joined nodes, with coefficient
$c_i(\alpha_j)c_j(\alpha_i)=-1$ then.
For each remaining basis vector $e_\beta$, suppose
$\nu=\beta-\alpha_j+\alpha_i$ is a root. Then
$\nu_i<2$ and $\nu_j>-2$, since equality would give one of the
two cases just treated. Also $\beta_i\ge-1$ and $\beta_j\le1$.
Thus
\[
  \beta_i=-1,\qquad \beta_j=1,\qquad A_{ij}=0.
\]
Both paths have coefficient $-c_i(\beta)c_j(\beta)$ because the
cross signs are one. The
weights span by the root lattice equality.

Take
\[
  c=(3,4,5,6,7,8),\qquad x_1=\varpi_3-\varpi_1-3\varpi_2,\qquad y=\varpi_2.
\]
On coordinates $(1,2)$ the sum and $y$ are $(-1,-16)$ and
$(0,1)$. This gives $\GL_7\times\mathbb G_m$ and all degrees
from two to seven, with degree eight excluded as above.

\begin{cor}\label{cor:e8}
For this model of type $\mathsf E_8$, Problem~\ref{prob} at $(E,v)$ implies
condition \textup{(iii)} of Theorem~\ref{th:cusp} for $n=7$, the Ramanujan
bound at $v$ for Iwahori cusps of degree at most seven.
Problem~\ref{prob} holds at $(E,v)$ if and only if this bound holds and
the condition of Theorem~\ref{th:discrete} holds for the standard Levi
factors not of general linear type.
\end{cor}

\begin{proof}
As for Corollary~\ref{cor:e6}, the degrees in $\mathcal D$ being
$2,\ldots,7$ by the paragraph above.
\end{proof}

In fact a lattice condition characterizes the Levi factors of
central general linear type in every split model. For a standard
Levi factor $M$ let $S$ be its set of simple roots. If $M$ is of
central general linear type, then $\varphi$ carries the root subgroups of
each simple root of $\tilde M$ to those of the corresponding $\alpha_i$, so
$\varphi_*$ sends coroots to coroots and the Cartan matrices of $M$ and
$\tilde M$ agree. Hence every component of the Dynkin diagram of $M$ is of
type $\mathsf A$, and the blocks of $\tilde M$ correspond to these components.

\begin{lemma}\label{lem:satnec}
If $M$ is of central general linear type, then the $\alpha_i$ with $i\in S$
span a direct summand of $X$.
\end{lemma}

\begin{proof}
Since $\varphi_*$ is a surjection of free modules, the dual map
$\varphi^*:X\to X(\tilde T)$ is injective with image a direct summand. The
vectors $e_k-e_{k+1}$ of the blocks of $\tilde M$ span a direct summand
$D$ of $X(\tilde T)$, and $D=\varphi^*(\langle\alpha_i:i\in S\rangle)$ by the
bijection of simple roots. If $x\in X$ and $mx$ lies in the span of the
$\alpha_i$ for some $m\ge1$, then $m\varphi^*x\in D$, so $\varphi^*x\in D$,
and $x$ lies in that span because $\varphi^*$ is injective.
\end{proof}

\begin{prop}\label{prop:ecgl}
In any split model let $M$ be a standard Levi factor whose Dynkin diagram has
only components of
type $\mathsf A$, chains $c=(c_1,\ldots,c_l)$ of simple roots, such that the
$\alpha_i$, $i\in S$, span a direct summand of $X$. Then $M$ is of central
general linear type with $\tilde M=\prod_cG_{l+1}\times T'$, one block for
each chain, and $T'$ of rank $\operatorname{rank}X-|S|$.
\end{prop}

\begin{proof}
\emph{The cocharacters.} As the $\alpha_i$, $i\in S$, span a direct
summand of $X$, the map $Y(T)\to\Z^S$, $y\mapsto(\ip{\alpha_i}y)_{i\in S}$, is
onto. Its kernel $Y^S$ is a direct summand of rank $\operatorname{rank}X-|S|$.
For each chain $c$ choose $y_c\in Y(T)$ with $\ip{\alpha_i}{y_c}=\delta_{i,c_1}$
for $i\in S$, and let $T'$ have cocharacter lattice $Y^S$. Define
$\varphi_*$ by $\varphi_*e^{(c)}_1=y_c$,
$\varphi_*e^{(c)}_{k+1}=\varphi_*e^{(c)}_k-\alpha_{c_k}^\vee$ on the standard
cocharacters of the block of $c$, and the identity on $Y^S$.

The Cartan
integers of a chain give
$\ip{\alpha_{c_k}}{\varphi_*e^{(c')}_m}=\delta_{cc'}(\delta_{mk}-\delta_{m,k+1})$, and
$\alpha_{c_k}$ vanishes on $Y^S$. So
$\varphi^*\alpha_{c_k}=e^{(c)}_k-e^{(c)}_{k+1}$, a bijection of simple roots.
The image of $\varphi_*$ contains the $\alpha_i^\vee$ for $i\in S$ and the $y_c$, which
map onto $\Z^S$, and it contains $Y^S$, so $\varphi_*$ is onto. Its kernel is
then a direct summand, the cocharacter lattice of a subtorus $Z$, which is
central because every root of $\tilde M$ is $\varphi^*$ of a root of $M$ and
so vanishes on it.

By construction $\varphi_*$ carries
$e^{(c)}_k-e^{(c)}_{k+1}$ to the simple coroot
$\alpha_{c_k}^\vee$. Thus Lemma~\ref{lem:intgraph} produces
the required algebraic action over $\Z$.
\end{proof}

\begin{cor}\label{cor:erem}
For the models of types $\mathsf E_6$, $\mathsf E_7$ and $\mathsf E_8$ above,
Problem~\ref{prob} holds at $(E,v)$ if and only if condition \textup{(iii)}
of Theorem~\ref{th:cusp} holds for $n=5$, $6$, $7$ respectively, and the
condition of Theorem~\ref{th:discrete} holds for the following standard Levi
factors, with $S$ denoting the corresponding set of simple roots.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $\mathsf E_6$ take $S\supseteq\{2,3,4,5\}$ (types $\mathsf D_4$, $\mathsf D_5$
twice, $\mathsf E_6$), or $S\supseteq\{1,3,5,6\}$ (types $2\mathsf A_2$,
$2\mathsf A_2+\mathsf A_1$, $\mathsf A_5$ and $\mathsf E_6$), seven in all.
\item For $\mathsf E_7$ take $S\supseteq\{2,3,4,5\}$ (eight), or $S\supseteq\{2,5,7\}$
with $\{3,4\}\not\subseteq S$ (twelve, all of type $\mathsf A$), or
$S=\{1,3,4,5,6,7\}$ of type $\mathsf A_6$, twenty-one in all.
\item For $\mathsf E_8$ take $S\supseteq\{2,3,4,5\}$ (sixteen), or
$S=\{1,3,4,5,6,7,8\}$ of type $\mathsf A_7$, seventeen in all.
\end{enumerate}
\end{cor}

\begin{proof}
A component fails to be of type $\mathsf A$ exactly when it
contains node $4$ and its three neighbours. For the remaining
sets, the selected simple roots generate a direct summand if
and only if they are independent modulo every prime, by Smith
normal form.
The determinant $9-r$ leaves only primes $3,2$ for $r=6,7$
respectively, and none for $r=8$. At the exceptional prime the
full matrix has corank one, since its determinant has valuation one.
The relations on the corresponding simple roots are spanned respectively by
\[
 (1,0,-1,0,1,-1)\pmod 3,\qquad
 (0,1,0,0,1,0,1)\pmod 2,
\]
as multiplication shows.

Thus the obstruction occurs exactly
when the selected set contains the indicated support.
In $\mathsf E_6$ the two families have size four each and only
the full set in common. In $\mathsf E_7$ there are eight sets
with a branch and $4\cdot3$ more containing the support and
missing at least one of $3,4$. In $\mathsf E_8$ there are
sixteen with a branch. All other standard Levi factors are of
central general linear type by
Proposition~\ref{prop:ecgl}, with blocks of degree $l+1\le5$, $6$, $7$, except
the two chains $\{1,3,4,5,6,7\}$ in $\mathsf E_7$ and $\{1,3,\ldots,8\}$ in
$\mathsf E_8$, whose blocks have degree $7$, respectively $8$. Those degrees
are not in $\mathcal D$, which is $\{2,\ldots,5\}$, $\{2,\ldots,6\}$,
$\{2,\ldots,7\}$ by Corollaries~\ref{cor:e6}, \ref{cor:e7} and~\ref{cor:e8}.
So Corollary~\ref{cor:glredc} applies.
\end{proof}

By Lemma~\ref{lem:satnec} the type $\mathsf A$ factors containing
$\{1,3,5,6\}$ in $\mathsf E_6$ or $\{2,5,7\}$ in $\mathsf E_7$
do not admit such a central quotient presentation. By
Proposition~\ref{prop:ecgl}, the last chains of types
$\mathsf A_6,\mathsf A_7$ in \textup{(b)}, \textup{(c)} do admit
one. They require blocks of degree
$7$, respectively $8$, by the remark before Lemma~\ref{lem:satnec}.
These degrees lie outside $\mathcal D$.
The passage to derived groups in Subsection~\ref{subsec:derived}
will recover the corresponding Ramanujan implications.

\begin{remark}\label{rem:alltypes}
Corollaries~\ref{cor:pgl2}, \ref{cor:pgln}, \ref{cor:classdisc},
\ref{cor:g2}, \ref{cor:f4}, \ref{cor:e6}, \ref{cor:e7} and~\ref{cor:e8}
give for every irreducible type an explicit model in which
Problem~\ref{prob} at $(E,v)$ implies the Ramanujan bound at $v$
for cuspidal representations of $\GL_d$ with Iwahori invariants,
up to the largest degree of a general linear Levi factor. The
ranges are $d<n$ for adjoint $\mathsf A_{n-1}$, $d\le n$ for
$\mathsf B_n$, $\mathsf C_n$ and $\mathsf D_n$, and $d\le2,3,5,6,7$
for $\mathsf G_2,\mathsf F_4,\mathsf E_6,\mathsf E_7,\mathsf E_8$,
respectively.

In each case the problem is equivalent to this bound together with the
condition of Theorem~\ref{th:discrete} for the Levi factors not of general
linear type (Corollary~\ref{cor:glred}).

In type $\mathsf A$, Corollaries~\ref{cor:pgl2} and~\ref{cor:pgln}
replace that condition by the Ramanujan bound at $v$ for cuspidal
representations of degree $n$ with Iwahori invariants and trivial
central character. For the other classical
types and $\mathsf G_2$ the remaining condition is stated through discrete
spectra of the groups $H_m$, $m\le n$, of the same type, respectively of $\mathsf G_2$
itself. For $\mathsf F_4$ the four Levi factors that remain after
Corollary~\ref{cor:glredc} are listed in
Corollary~\ref{cor:f4}, and for $\mathsf E_6$, $\mathsf E_7$, $\mathsf E_8$
the seven, twenty-one and seventeen in Corollary~\ref{cor:erem}.

These equivalences were obtained independently of the argument for
Theorem~\ref{th:fulltheorem}. Applying that theorem gives all the
listed necessary conditions. For general linear type the components
must be chains of lengths $l_i$ with $\sum_i(l_i+1)\le\operatorname{rank}X$,
by comparison with the diagonal torus of $\prod_i\GL_{l_i+1}$.
The degree-six obstruction in $\mathsf E_6$ illustrates the
additional integral basis requirement. For central general linear
type the precise additional requirement on the chains is saturation,
by Lemma~\ref{lem:satnec} and Proposition~\ref{prop:ecgl}.
\end{remark}

\subsection{Removing the split center at a fixed place}
\label{subsec:derived}

\sectionopening{In this subsection, we compare the Hecke norms for a split
group and its derived subgroup. This reduces the number of discrete spectra
required in Theorem~\ref{th:discrete}.}

We work on the full adelic quotient at the original field and
place. The proof compares operator norms directly and requires
no correspondence between irreducible constituents.

\begin{theorem}\label{th:derived}
Let $M$ be a split model of Section~\ref{sec:model}, and
$H=[M,M]$ its actual derived subgroup. Give $H$ the model
obtained by restricting the weights. For all Laurent
polynomials $P$ in the cocharacters of $T_H=T\cap H$,
\begin{equation}\label{eq:derivednorm}
 \norm{\rho_M(\Theta^M(P)\sg^M)}
      =\norm{\rho_H(\Theta^H(P)\sg^H)} .
\end{equation}
Consequently Problem~\ref{prob} for $M$ at $(E,v)$ is
equivalent to the same problem for $H$ there.
\end{theorem}
\begin{proof}
Take $Y_H$ to be the saturation in $Y_T$ of the lattice
spanned by the simple coroots. A splitting of the quotient
lattice gives subtori $T_H$ and $s(S)$ with
$T=T_H\times s(S)$.

On restricting the weights to $T_H$
they still span the character lattice since the latter is
a quotient by a direct summand. All the simple matrix
identities remain true, and the roots retain their Cartan
pairings. Let $H$ for the moment denote the corresponding
matrix group. The Bruhat decomposition gives
$H\cap T=T_H$. This uses the same positive and negative
root groups as for $M$, since the Weyl representatives
are unchanged. The torus normalizes $H$, so
\[
                          M=H\rtimes s(S).
\]

Both multiplication and its inverse are morphisms by the
torus splitting in the open product chart and its translates.
Over the algebraic closure the root groups are commutators
by the rank-one torus actions and the coroot subtori
generate $T_H$, since they have full rank there. This
identifies $H$ with the derived subgroup. In particular
the saturation, which can change the isogeny type, must be
kept. Over the local and adelic fields the semidirect
product is literal on points, with
$I_M=I_H\rtimes s(S(\OO))$ and likewise for the integral
subgroups, by the root coordinates and reduction.
The projection to $S$ and the section therefore preserve
the restricted products.

Invert the adelic quotients and use right translation. The
quotient $M(E)\backslash M(\A)$ projects to
$B=S(E)\backslash S(\A)$ with fibre $H(E)\backslash H(\A)$.
Choose Borel lifts $a$ from $B$ by countably many local
sections and use coordinates $x s(a)$ with $x$ a derived
coset. These coordinates give product measure up to scalar.
Indeed changing the lift acts by a rational conjugation on
the fibre, preserving its invariant probability. Right
translation by $H(\A)$ is a fibrewise right translation,
and right translation by $s(S(\A))$ is a base translation
followed by changes of lift. These prove invariance of
the product measure.

On each fibre the action of $H(F)$ is twisted by
$\Ad(s(a_v))$. This automorphism is unitarily implemented
on the derived quotient. In fact $T_H(F)Z(M)^0(F)$ is
open in $T(F)$. The central cocharacters annihilate the
roots, hence complement $Y_H$ over $\Q$ by nonsingularity
of the Cartan matrix. Thus the product contains a fixed
power subgroup of $T(F)$, open by Newton lifting at one
on sufficiently small principal units. A point of $T(E)$
in the coset of $s(a_v)$ exists by density. Its rational
conjugation preserves the quotient probability. The
remaining inner conjugation is implemented by translation
and the central factor acts trivially.

For the norm calculation we can choose coordinates that
remove the extra unit group directly. Omit just $v$ and
put $C^v=S(E)\backslash S(\A^v)$. The diagonal $S(E)$
is closed discrete even here. For one split coordinate,
a compact set of idèles away from $v$ has modulus bounded
above and away from zero. By the product formula a rational
point in this set has $v$-coordinate in a compact annulus.
The full idèle diagonal meets the resulting compact set in
only finitely many points by additive discreteness. Apply
this to all split coordinates.

Choose Borel lifts $a(c)$ of $C^v$, with local entry one.
Use the following coordinates in the full quotient, with
$b$ inserted at $v$,
\[
 (x,b,c)\longmapsto [\,x s(a(c)b)\,],\qquad
       x\in H(E)\backslash H(\A),\quad b\in S(F),\quad c\in C^v .
\]
Indeed, a unique rational torus element changes the component away
from $v$ to $a(c)$. Only the left action of $H(E)$ remains.
Countability of the rational torus gives measurability.
These coordinates preserve the product measure. Under right
translation by the section of an idèle the correction
depends only on $c$, acts by rational conjugation on $x$,
and changes $b$ by a translation. Thus for $h\in H(F)$
and $t\in S(F)$ the formula on fibre-valued functions is
\begin{equation}\label{eq:localbundle}
  (\rho_M(hs(t))f)(b,c)
                  =\rho_H(\Ad(s(b))h)f(bt,c).
\end{equation}
This is the representation induced from $\rho_H$ with the
additional multiplicity space $L^2(C^v)$.

Put $U=S(\OO)$. Normalize the Haar measures so that $I_H$, $I_M$
and $U$ each have volume one. For $A$ in the Iwahori--Hecke
algebra of $H(F)$ put
\[
                  (j A)(h s(t))=A(h)\one_U(t).
\]
Conjugation by $s(U)$ preserves every derived double coset.
Indeed it preserves $I_H$, centralizes translations, and
changes a finite Weyl representative by a torus unit of
$T_H$. Hence $I_M\dot w I_M=(I_H\dot w I_H)s(U)$ for
$\dot w$ in the derived normalizer. Thus $j$ takes the
corresponding double-coset functions to one another, and
is a unital star algebra homomorphism by the semidirect
product law and unit invariance. In particular it preserves
the finite sign projector and all derived Bernstein
monomials, using the same lengths and taking differences
of dominant cocharacters.

The operator of $jA$ in~\eqref{eq:localbundle} first averages
in $b$ over $U$. On this fixed subspace it acts separately
on the cosets $b_n U$ with $b_n$ the tuples of powers of our
rational $\vpi$. On each one it is the action of $A$ twisted
by $\Ad(s(b_n))$, independently of the unit by invariance.
This is unitarily equivalent to $\rho_H(A)$ by rational
conjugation, since $s(b_n)$ is rational. In particular
$\norm{\rho_M(jA)}=\norm{\rho_H(A)}$ for every $A$ in the
Iwahori--Hecke algebra of $H(F)$. Taking $A=\Theta^H(P)\sg^H$
proves~\eqref{eq:derivednorm}. The separation of $b$
uses the full quotient. We do not assert the same
coordinate independence after dividing out a real split
center.

Suppose now that the problem holds for $M$. By
\eqref{eq:strength} and Lemma~\ref{lem:reg} we have polynomial
norm growth on dominant translations times sign. Apply
\eqref{eq:derivednorm} and then~\eqref{eq:peel} to obtain
the criterion for $H$.

Conversely, suppose that this polynomial bound holds for $H$.
As at the end of Section~\ref{sec:split},
each dominant $\mu$ of $M$ is
$\delta+\sum_i n_i\nu_i+z$ where the rays $\nu_i$ lie
in the coroot lattice, $n_i\ge0$, $z$ is central and
$\delta$ ranges over a finite set. The sum of the rays
with multiplicities has length at most $\ell(t_\mu)$,
by taking remainders of the simple pairings. Use
\eqref{eq:derivednorm} on this sum, then multiply on the
left by the unitary central action and the bounded list
of $\Theta_\delta$. Peeling and Theorem~\ref{th:criterion}
give the assertion for $M$. This also covers rank zero
by Corollary~\ref{cor:torus}.
\end{proof}

\begin{cor}\label{cor:subdiagrams}
For a Chevalley model at $(E,v)$ the problem is equivalent
to the following condition for each nonempty connected
induced subdiagram. In its simply connected group every
irreducible unitary generic representation with an Iwahori
vector weakly contained in the discrete spectrum is tempered.
One can replace all the type $\mathsf A$ conditions by
the single Iwahori cuspidal bound of
Theorem~\ref{th:cusp}\textup{(iii)} through degree one
more than the longest induced $\mathsf A$-chain, measured
in vertices.

For the exceptional diagrams the resulting
equivalences are as follows.
\[
\begin{array}{cll}
\toprule
 \text{Type}&\text{Degrees}&
        \text{Remaining simply connected discrete spectra}\\
\midrule
 \mathsf G_2&2&\mathsf G_2\\
 \mathsf F_4&2,3&\mathsf B_2=\mathsf C_2,\ \mathsf B_3,\
                       \mathsf C_3,\ \mathsf F_4\\
 \mathsf E_6&2,\ldots,6&\mathsf D_4,\ \mathsf D_5,\ \mathsf E_6\\
 \mathsf E_7&2,\ldots,7&\mathsf D_4,\ \mathsf D_5,\
             \mathsf D_6,\ \mathsf E_6,\ \mathsf E_7\\
 \mathsf E_8&2,\ldots,8&\mathsf D_4,\ \mathsf D_5,\
             \mathsf D_6,\ \mathsf D_7,\ \mathsf E_6,\
             \mathsf E_7,\ \mathsf E_8\\
\bottomrule
\end{array}
\]
\end{cor}
\begin{proof}
For the Levi on any subset of nodes the simple
coroots of these nodes span a direct summand, since all simple coroots
of the ambient group are a basis. Its derived subgroup
is therefore simply connected on that subdiagram by
Theorem~\ref{th:derived}. Independence of the matrix
realization and products follow as in
Section~\ref{sec:split}. In particular this comparison
identifies the discrete spectra for two realizations of
the same diagram, since the adelic unitary intertwiner
identifies their closed spans of irreducible
subrepresentations.

Necessity follows from Theorems~\ref{th:levifull}
and~\ref{th:derived} applied to the Levi on each connected
subset, then restriction to its derived group's discrete
spectrum. For sufficiency induct on rank. Use the forward
product implication of Corollary~\ref{cor:products} to
handle disconnected diagrams. For a connected diagram
each proper standard Levi has the required full-quotient
property by induction on the components of its derived
group, the same product argument and
Theorem~\ref{th:derived}. It therefore satisfies the discrete
condition by the central cutoff in
Theorem~\ref{th:discrete}. The whole group's discrete
condition is given. That theorem now implies the result.
The empty diagram needs only the torus assertion.
This proof compares full quotients before applying
the discrete criterion and requires no discrete branching
law for restriction to a derived group.

For a maximal length $\mathsf A$-chain of $d-1$ nodes
necessity gives the full problem for $\SL_d$, hence the
Iwahori cuspidal bound through degree $d$ by
Theorem~\ref{th:cusp}. Conversely that bound gives the
full problem and hence the discrete condition for all
shorter chains as well. In $\mathsf G_2$ and $\mathsf F_4$
the non-$\mathsf A$ connected subdiagrams must contain
the multiple edge, giving the first two cases. In
$\mathsf E_n$ deleting node $2$ gives the chain
$1,3,4,5,\ldots,n$. No chain can contain the whole diagram.
A connected nonchain has the branch node $4$ and three
arms of lengths $a,1,b$ where $1\le a\le2$ and
$1\le b\le n-4$. If $a=1$ it is $\mathsf D_{b+3}$.
For $a=2$ one gets $\mathsf D_5$ if $b=1$ and
$\mathsf E_{b+4}$ otherwise. This proves every entry.
\end{proof}

Here $\mathsf D_j$ denotes the simply connected group. The
argument does not justify replacing it by the orthogonal model
of Subsection~\ref{subsec:levi}. For the groups of type $\mathsf E$,
the degrees in the table exceed the maximal degrees of the general
linear factors by one. Indeed, the longer chain gives a special
linear derived subgroup even when the Levi subgroup has no direct
general linear factor of the corresponding degree.

\subsection{Integrability of coefficients and tensor powers}
\label{subsec:Lp}

\sectionopening{In this subsection, we use the decay of sign coefficients to
obtain the $L^p$ bounds and the sufficient condition for weak containment of
tensor powers in Corollary~\ref{cor:Lp}.}

We shall later apply
Theorem~\ref{th:exponent} to all the representations in
Problem~\ref{prob}. For a dominant $\lambda\in\Z^n$ put
\[
 \kappa(\lambda)=\sum_{i=1}^{n-1}\min(i,n-i)\,(\lambda_i-\lambda_{i+1}),
 \qquad
 \ell(t_\lambda)=\sum_{i=1}^{n-1}i(n-i)\,(\lambda_i-\lambda_{i+1}).
\]
Since $\min(i,n-i)/(i(n-i))=1/\max(i,n-i)$, we have
$\kappa(\lambda)\le\ell(t_\lambda)/\lceil n/2\rceil$.

\begin{prop}\label{prop:coeffbound}
Let $\pi$ be an irreducible unitary generic representation of
$G_n(F)$ with $H^I\ne0$, of the form~\eqref{eq:blocks} with
$\max_j|s_j|\le\theta$, and let $y\in V_-(\pi)$ be a unit vector.
Put $\phi(g)=\ip y{\pi(g)y}$. There is $C_\pi$ such that for every
dominant $\lambda$ and every $g\in Z(F)Kt_\lambda K$,
\begin{equation}\label{eq:coeffbound}
 |\phi(g)|\le C_\pi\,(1+\ell(t_\lambda))^{n!}\,
         q^{-\ell(t_\lambda)/2+\theta\kappa(\lambda)}
 \le C_\pi\,(1+\ell(t_\lambda))^{n!}\,
         q^{-(1/2-\theta/\lceil n/2\rceil)\ell(t_\lambda)} .
\end{equation}
\end{prop}

\begin{proof}
The center acts by a unitary character, so $|\phi|$ is invariant
under $Z(F)$ and we may assume $\lambda_n=0$. Then the coordinates of
$\lambda$ are bounded by $\ell(t_\lambda)$.

\emph{Step 1. Reduction to a translation.} Let $x\in\W$ and let
$s$ be a finite simple reflection. If $\ell(sx)>\ell(x)$ then
$T_{sx}=T_sT_x$ by~\eqref{eq:IM} and $T_s^*=T_s$, so
$\ip y{\pi(T_{sx})y}=\ip{\pi(T_s)y}{\pi(T_x)y}=-\ip y{\pi(T_x)y}$.
If $\ell(sx)<\ell(x)$, apply this to $sx$. The same holds for $xs$.
Hence $|\ip y{\pi(T_x)y}|$ is constant on each double coset $WxW$.
Every $I$-double coset in $Kt_\lambda K$ is indexed by
$x\in Wt_\lambda W$. Indeed $K=\bigsqcup_{a\in W} IaI$.
Multiply $T_{t_\lambda}$ on either side by finite simple
generators. At each step~\eqref{eq:IM} keeps the support
inside $Wt_\lambda W$.

The positive convolutions
$T_aT_{t_\lambda}T_b$ detect all points of the corresponding
products of open cosets, since a single decomposition gives an
open set of decompositions with positive measure. Taking the
union proves the claim without any length-additivity restriction.
Then
$\ell(x)\ge\ell(t_\lambda)-2\ell(w_0)$, since every element of $W$
is a product of at most $\ell(w_0)$ simple reflections. By~\eqref{eq:cell},
$\phi=q^{-\ell(x)}\ip y{\pi(T_x)y}$ on $IxI$. Therefore
\[
 \sup_{Kt_\lambda K}|\phi|\le q^{2\ell(w_0)}\,q^{-\ell(t_\lambda)}
 |\ip y{\pi(T_{t_\lambda})y}|
 =q^{2\ell(w_0)}\,q^{-\ell(t_\lambda)/2}|\ip y{\pi(\Theta_\lambda)y}| .
\]

\emph{Step 2. The translation bound.} The Bernstein map $\Theta$ is an
algebra embedding of $R=\C[\Z^n]$, and $R$ acts on the
finite-dimensional space $\pi^I$, of dimension at most $n!$ by
Lemma~\ref{lem:smooth}. Decompose $\pi^I=\bigoplus_\chi V^\chi$ into
generalized joint eigenspaces, with characters $\chi$ of $\Z^n$. On
$V^\chi$ the map $\mu\mapsto\chi(\mu)^{-1}\Theta(X^\mu)$ is a
homomorphism into the unipotent operators. It is therefore
$\exp(\sum_j\mu_jL_j)$ with commuting nilpotent $L_j$, and its entries are
polynomials in $\mu$ of degree less than $n!$. Consequently
\[
 \ip y{\pi(\Theta_\lambda)y}=\sum_\chi\chi(\lambda)p_\chi(\lambda),
 \qquad |p_\chi(\lambda)|\le C(1+\ell(t_\lambda))^{n!} .
\]

The triangularity in the proof of Proposition~\ref{prop:typerate}
triangularizes all of $\Theta(R)$ at once in the basis $E_w$, with $w$ the
minimal shuffles. Hence the $\chi$ are the characters
$\chi_w(\mu)=\prod_b\eta_b((w\mu)_b)$, where $(w\mu)_b$ is the part of
$w\mu$ in the $b$-th block. Here $\eta_b$ has logarithmic moduli
$t_b+e_{b,j}$ with $e_{b,j}=j-(r_b+1)/2$ increasing in $j$.
Since $w^{-1}$ carries the positive roots of the blocks to positive
roots, $(w\lambda)_b$ is a decreasing sequence for dominant $\lambda$.
Since $\sum_je_{b,j}=0$, Chebyshev's sum inequality gives
$\sum_j(w\lambda)_{b,j}e_{b,j}\le0$. Writing $\Lambda_b$ for the sum
of the entries of $(w\lambda)_b$,
\[
 \log_q|\chi_w(\lambda)|\le\sum_bt_b\Lambda_b .
\]

Write $\lambda=\sum_{i<n}c_i\one_{[1,i]}$ with
$c_i=\lambda_i-\lambda_{i+1}\ge0$ and let $k_b^{(i)}$ be the number
of positions of block $b$ in $w([1,i])$, so
$\sum_bk_b^{(i)}=i$. Then
$\sum_bt_b\Lambda_b=\sum_ic_i\sum_bk_b^{(i)}t_b$. As in the proof of
Theorem~\ref{th:exponent}, $|t_b|\le\theta$ and $\sum_br_bt_b=0$ give
$\sum_bk_b^{(i)}t_b\le\min(i,n-i)\theta$. Hence
$|\chi_w(\lambda)|\le q^{\theta\kappa(\lambda)}$. Combining the two
steps proves~\eqref{eq:coeffbound}.
\end{proof}

For tempered $\pi$ ($\theta=0$) the bound is
$q^{-\ell(t_\lambda)/2}$ up to a polynomial. For the Steinberg
representation the sign coefficient on $IxI$ is exactly
$\pm q^{-\ell(x)}$, as follows from the action of the simple
Hecke generators. For $n=2$ and a complementary series with
parameter $s$, the exponential factor at $\lambda=(m,0)$ is
$q^{-(1/2-s)m}$.

The constant in Proposition~\ref{prop:coeffbound} depends on the
Jordan decomposition of the translation operators for $\pi$.
We now prove a uniform version of~\eqref{eq:D} for both groups,
with the additional factor $q^{\theta\kappa(\lambda)}$.

\begin{theorem}[Sign coefficients with exponential defect]\label{th:defect}
Let $D\in\{G_n,S_n\}$ with the quotients fixed at the start of
Section~\ref{sec:lin},
let $K_D=D(\OO)$ and $\theta=\theta_n(E,v)$. There is a constant $C$
depending only on $n$ and $q$ such that for every dominant
$\lambda$ in the cocharacter lattice of $D$, every
$g\in K_Dt_\lambda K_D$ and every $f\in V_-(\rho^D_{E,v})$,
\begin{equation}\label{eq:defect}
 |\ip f{\rho^D_{E,v}(g)f}|\le C\,(1+\ell(t_\lambda))^{n\cdot n!}\,
      q^{-\ell(t_\lambda)/2+\theta\kappa(\lambda)}\norm f^2 .
\end{equation}
Here $\kappa$ and $\ell$ ignore the central part of $\lambda$. For
$\theta=0$ this is~\eqref{eq:D}.
\end{theorem}

\begin{proof}
Step~1 of the proof of Proposition~\ref{prop:coeffbound} used only
that $y$ is a sign vector, so it applies to $f$ and gives
\[
 \sup_{K_Dt_\lambda K_D}|\ip f{\rho(g)f}|\le q^{2\ell(w_0)}
 q^{-\ell(t_\lambda)/2}|\ip f{\rho(\Theta_\lambda)f}| .
\]
By~\eqref{eq:signpoly}, $\sg\Theta_\lambda\sg=\Theta(c_\lambda)\sg$
with $c_\lambda=\Lambda_u(X^\lambda)/P_W(u)\in R^W$. This polynomial
is given by the same formula in the Iwahori--Hecke algebras of $G_n$
and $S_n$ for sum-zero $\lambda$. By Theorem~\ref{th:list},
$|\ip f{\rho(\Theta_\lambda)f}|\le\norm{\rho(\Theta(c_\lambda)\sg)}\norm
f^2=\sup_z|c_\lambda(z)|\,\norm f^2$, where $z$ ranges over the
supports at $v$ in~\eqref{eq:list}. As in the proof of
Theorem~\ref{th:exponent}, $c_\lambda(z)=\ip{y_z}{\Pi_z(\Theta_\lambda)y_z}$.
It suffices to bound $\norm{\Pi_z(\Theta_\lambda)y_z}$ uniformly in $z$.

By the last paragraph of the proof of Lemma~\ref{lem:reg}, with the
multiples $\nu_i$ of Proposition~\ref{prop:typerate},
$\lambda=\delta+\sum_in_i\nu_i+z_c$ with $z_c$ central,
$0\le n_i\le\ell(t_\lambda)$ and $\delta$ in a finite set of dominant
elements depending only on $n$. All these elements are dominant, and
$\Theta$ is multiplicative, so
$\Theta_\lambda=\Theta_{z_c}\Theta_\delta\prod_i\Theta_{\nu_i}^{n_i}$.
Apply~\eqref{eq:remainder} successively to the commuting operators
$A_i=\Pi_z(\Theta_{\nu_i})$ on the invariant space $V=\Pi_z^I$, of
dimension at most $n!$.

By the proof of Theorem~\ref{th:exponent} the
spectral radius of $A_i$ on $V$ is at most
$q^{m_i\min(i,n-i)\theta}$. Moreover
$\norm{A_i}\le q^{\ell(t_{\nu_i})/2}$,
$\norm{\Pi_z(\Theta_\delta)}\le q^{\ell(t_\delta)/2}$ and
$\Pi_z(\Theta_{z_c})$ is unitary. Hence
\[
 \norm{\Pi_z(\Theta_\lambda)y_z}\ll_{n,q}
 (1+\ell(t_\lambda))^{(n-1)n!}\,
 q^{\theta\sum_in_im_i\min(i,n-i)} .
\]
Finally $\kappa$ is additive on dominant elements, vanishes on central
ones and satisfies $\kappa(\nu_i)=m_i\min(i,n-i)$ and
$\kappa(\delta)\ge0$, so the exponent is at most $\theta\kappa(\lambda)$.
\end{proof}

By the convex-hull argument in the proof of
Theorem~\ref{th:criterion}, every unit sign vector of a
representation $\pi\prec\rho^D_{E,v}$ has its diagonal coefficient
bounded by the right side of~\eqref{eq:defect} with $\norm f=1$. For
$D=G_n$ this gives the bound of Proposition~\ref{prop:coeffbound} with
the polynomial exponent $n\cdot n!$ in place of $n!$ and a constant
independent of $\pi$, for all $\pi$ in Problem~\ref{prob}. The proof
gives the exponent $(n-1)\,n!$.
For $D=S_n$ and $\pi$ in Problem~\ref{prob}, applying this to the twist
$\pi\circ\tau$ of Lemma~\ref{lem:sign} gives a second proof of the $S_n$
form of Corollary~\ref{cor:Lp}, shown after Theorem~\ref{th:SLblocks},
now with a constant in the coefficient bound independent of $\pi$.

\begin{cor}\label{cor:Lp}
Let $\pi$ satisfy the hypotheses of Problem~\ref{prob} for $G_n$ at
$v$, put $\theta=\theta_n(E,v)$ and
\[
 p_n(\theta)=\frac{2}{1-2\theta/\lceil n/2\rceil}.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item By Lemma~\ref{lem:sign} we may replace $\pi$ by $\pi\circ\tau$
and choose a unit vector $y\in V_-(\pi)$. This replacement preserves
both the hypotheses and the conclusion. For every $p>p_n(\theta)$
and all $u,u'$ in the dense subspace $\spanC\pi(G_n(F))y$,
the function $|\ip u{\pi(g)u'}|$ lies in
$L^p(G_n(F)/Z(F))$, and its restriction to $\SL_n(F)$ lies in
$L^p(\SL_n(F))$.
\item The $k$-fold tensor power of the restriction of $\pi$ to
$\SL_n(F)$ is weakly contained in the regular representation of
$\SL_n(F)$ for every integer $k\ge1/(1-2\theta/\lceil n/2\rceil)$.
\end{enumerate}
Unconditionally $p_2\le64/25$, $p_3\le28/9$ and $p_4\le44/13$,
and $k=2$ is allowed for every $n\ge2$.
\end{cor}

\begin{proof}
By Theorem~\ref{th:exponent}, $\pi$ has the form~\eqref{eq:blocks}
with $\max|s_j|\le\theta$, and $V_-(\pi)\ne0$. Put
$\theta'=\theta/\lceil n/2\rceil<1/2$. For~(i) take $u=\pi(g_1)y$,
$u'=\pi(g_2)y$. The coefficient is $\phi(g_1^{-1}gg_2)$, and $G_n(F)/Z(F)$
is unimodular, so it suffices to treat $\phi$. Finite sums then
follow from the triangle inequality in $L^p$. By the Cartan
decomposition, $G_n(F)$ is the disjoint union of the $Kt_\lambda K$
over dominant $\lambda$, and those with $\lambda_n=0$ give a
fundamental domain for $\vpi^\Z\subset Z(F)$. The remaining central
units lie in $K$.

The double coset $Kt_\lambda K$ is a union of at
most $|W|^2$ sets $IxI$ with $\ell(x)\le\ell(t_\lambda)+2\ell(w_0)$,
each of volume $q^{\ell(x)}$. There are at most $(1+L)^n$ dominant
$\lambda$ with $\lambda_n=0$ and $\ell(t_\lambda)=L$. Hence
by~\eqref{eq:coeffbound}
\[
 \int_{G_n(F)/Z(F)}|\phi|^p\ll_\pi\sum_{L\ge0}(1+L)^{n+pn!}\,
                     q^{L(1-p(1/2-\theta'))}<\infty
\]
for $p(1/2-\theta')>1$, that is $p>p_n(\theta)$. The subgroup
$\SL_n(F)Z(F)$ is closed of finite index in $G_n(F)$, since
$F^\times/(F^\times)^n$ is finite, and hence open. Its image in
$G_n(F)/Z(F)$ is isomorphic to $\SL_n(F)/\mu_n(F)$. Haar measures
correspond up to positive constants, so the restriction is in
$L^p(\SL_n(F))$.

For the general coefficient
$x\mapsto\phi(g_1^{-1}xg_2)$ on $\SL_n(F)$, write
$g_1^{-1}xg_2=(g_1^{-1}g_2)(g_2^{-1}xg_2)$. Conjugation by $g_2$
preserves Haar measure on $\SL_n(F)$, and the image of the open
coset $g_1^{-1}g_2\SL_n(F)Z(F)$ in $G_n(F)/Z(F)$ carries the translated
Haar measure. The restricted coefficient therefore belongs to
$L^p$, as does every finite sum of such coefficients. The same
subspace is dense upon restriction to $\SL_n(F)$.

For~(ii) let $H_0$ be the dense subspace in~(i), restricted to
$S=\SL_n(F)$, and let $h$ be a finite sum of product vectors
$\theta_{j,1}\otimes\cdots\otimes\theta_{j,k}$ with all
$\theta_{j,i}\in H_0$. Then
\[
 \ip h{\pi^{\otimes k}(x)h}=\sum_{j,l}\prod_{i=1}^k
                   \ip{\theta_{j,i}}{\pi(x)\theta_{l,i}} .
\]
For $\eps>0$ we have $k(2+\eps)>2k\ge p_n(\theta)$, so each factor lies in
$L^{k(2+\eps)}(S)$ by~(i). By H\"older's inequality each product,
and hence the diagonal coefficient of $h$, lies in $L^{2+\eps}(S)$
for every $\eps>0$. The cyclic argument is that of Cowling,
Haagerup and Howe \cite[Theorem 1 and the remark, p.~98]{CHH}.

We give the argument for $S$. Suppose $\norm h=1$. Choose a
compact open subgroup $J$ fixing each $\theta_{j,i}$ in the sum
and normalize Haar measure by $\vol(J)=1$.
Write $\phi_h$ for the diagonal coefficient. If $b_0$ is self-adjoint,
compactly supported and $J$-bi-invariant and its support
together with $J$ consists of $C$ right $J$-cosets, the
dyadic power calculation before Theorem~\ref{th:alllevel} gives
\[
 |\ip{h}{\pi^{\otimes k}(b_0)h}|^m
       \le\|\lambda_S(b_0)\|^m C^{m(1/2-1/a)}\|\phi_h\|_a
                        \qquad(a>2).
\]
Take roots and let $m$ tend to infinity through powers of
two, then let $a$ decrease to two.

As in Lemma~\ref{lem:one}
apply this also after adding $\|\lambda_S(b_0)\|\one_J$.
The diagonal coefficient of the resulting self-adjoint operator
is bounded above by the supremum over $J$-fixed unit vectors
in the regular representation. Real separation on the finitely
many double cosets meeting a given compact set gives the desired
convex approximation. This proves~\eqref{eq:weak} for $h$, and
rescaling handles arbitrary norms. Such $h$ are dense in the tensor
power. The uniform distance of two diagonals is at most
$(\norm h+\norm{h'})\norm{h-h'}$, so every vector has the property
and $(\pi|_S)^{\otimes k}\prec\lambda_S$. The same tensor argument
appears inside the proof of the corollary in \cite[pp.~108--109]{CHH}.

For the numerical values use Corollary~\ref{cor:uncond}. The values are
$\theta\le7/64$ with $\lceil n/2\rceil=1$, $\theta\le5/14$ and
$\theta\le9/22$ with
$\lceil n/2\rceil=2$. For $n\ge3$ every
$\theta<1/2$ gives $\theta'<1/4$, so $p_n<4$ and $k=2$ works. For
$n=2$ one needs $\theta\le1/4$, and $7/64<1/4$.
\end{proof}

For $G_n$, Problem~\ref{prob} asks for $\pi\prec\lambda$ before
restriction or passage to tensor powers. By Theorem~\ref{th:exponent}
this holds for all the representations in question if and only if
$\theta_n(E,v)=0$. For a single representation, the proof of
Corollary~\ref{cor:Lp} uses only Proposition~\ref{prop:coeffbound}
with $\theta=b(\pi)$ and requires no automorphic hypothesis.
Since $b(\pi)<1/2$ for every unitary generic $\pi$, for $n\ge3$
\emph{every} irreducible unitary generic $\pi$ of $G_n(F)$ with
Iwahori invariants has $(\pi|_{\SL_n(F)})^{\otimes2}$ weakly contained
in the regular representation of $\SL_n(F)$. Thus for $n\ge3$
the automorphic estimate in Corollary~\ref{cor:Lp} improves only
the integrability exponent $p_n$. For $n=2$ the same argument
gives $k=2$ provided $\theta\le1/4$.

For $S_n$, $n\ge2$, Corollary~\ref{cor:deepiff} identifies
Hypothesis~\ref{hyp:deep} with condition \textup{(iii)} of
Theorem~\ref{th:cusp} over all number fields and all finite places.
Section~\ref{sec:trace} proves ascent for general diagrams. We turn
to the exclusion of an eigenvalue on the prescribed vectors in the
sequence quotient of the product (Section~\ref{sec:deepclosed}).

\paperpart{Closed galleries and the degree calculation}\label{part:generic3}

\section{Graded traces and signed moments}\label{sec:graded}

\sectionopening{In this section, we use graded bimodules to compute the
signed moments of Section~\ref{sec:interval} and to bound the powers needed
in Section~\ref{sec:galleries}.}

For the arithmetic application of Theorem~\ref{th:reduced}, we need two facts.
The projection attached to $w$ has the endpoint multiplicities
in~\eqref{eq:profile}. Modulo the finite panel contributions and
the variable $\delta$, powers of the multiplier associated with
an initial segment vanish above the length of the longest element
of the finite Weyl group. We evaluate the traces only after
summing within each endpoint. The individual entries may have
poles when all finite weights vanish.

\subsection{The lattice and its normalized grading}\label{sub:generic13-1}

\sectionopening{In this subsection, we realize the Hecke products of
Section~\ref{sec:interval} by graded bimodules over the polynomial ring of
affine linear functions.}

Use the affine Weyl group $W_{\mathrm{aff}}$ of the possibly reducible
semisimple root system under consideration, with finite part $W$
and $L=|\Phi^+|$. In a product $L$ counts roots of the entire
product. Write $v$ for the indeterminate in place of $v_0$
in Section~\ref{sec:interval}. A word $U$ is an ordered list of
simple affine reflections, $r_U$ its number of letters,
$U^r$ the reversed word and $B_U$ the product of the $B_s=C_s$
in the specified order. Write $\mathcal I_U=\{0,1\}^{r_U}$,
$y_a$ for the product selected by $a\in\mathcal I_U$ and
$y_{a,<j}$ for the product selected at the positions $<j$.

Let $S$ be the polynomial algebra over $\C$ on the finite weight
space and one extra linear coordinate $\delta$, all of degree one.
There is just one $\delta$ even for a product. In the apartment
coordinate $z=-x$ of Section~\ref{sec:sign} the affine function
$\beta+k\delta$ is $\beta(z)+k$, and the base alcove is dominant.
The action of $t_\mu u$ on points is $z\mapsto uz-\mu$, so its
action on functions is
\[
     \beta+k\delta\longmapsto
                  u\beta+(k+\ip{u\beta}{\mu})\delta .
\]
This is faithful. Write $\alpha_s$ for the affine function of the
simple wall, positive on the base alcove. For an extra node
$\alpha_s=\delta-\theta$.

Define a graded $S$-module $H_U\subset S^{\mathcal I_U}$ by
$H_\varnothing=S$ and
\begin{equation}\label{eq:lat}
 H_{sU}^d=\{(A,s(A-\alpha_s B)): A\in H_U^d,\ B\in H_U^{d-1}\}.
\end{equation}
Here $s$ acts on entries. The left action
of $S$ is diagonal and the right action of $f$ multiplies entry
$a$ by $y_a(f)$. The two preserve the lattice since
$f-sf\in\alpha_s S$, and the two right multipliers agree after
transport by $s$. Let $\mathcal M^i(U,V)$ be the set of matrices $A$ over the fraction
field with $AH_U^d\subseteq H_V^{d+i}$ for all $d$ and $A_{ba}=0$ for $y_b\ne y_a$. The normalized degree is
$2i+r_U-r_V$, since after doubling polynomial degrees
$H_U^d$ has normalized degree $2d-r_U$.

For a left homogeneous basis $b_j$ of $H_U$, a left basis of
$H_{sU}$ is
\[
                 (b_j,s b_j),\qquad(0,\alpha_s s b_j).
\]
Use the first set to match the first component, then the second
to generate the kernel. The determinant in the coordinate basis
is therefore a nonzero constant times a product of real affine
roots, by induction. Over the fraction field a bimodule map has
the endpoint condition by commutation with right multiplication,
since distinct endpoints act differently on some linear function.
Conversely this condition forces right linearity. Thus
$\mathcal M^i$ gives exactly the homogeneous bimodule maps.
In any fixed degree these spaces are finite dimensional by the
left bases.

Finally
\[
  S\otimes_{S^s}H_U\longrightarrow H_{sU},\qquad
  f\otimes b\longmapsto(fb,f\,s b)
\]
is a bimodule isomorphism. Indeed $S=S^s\oplus\alpha_s S^s$
by splitting into even and odd polynomials in the reflecting
coordinate. The inverse on~\eqref{eq:lat} is
$1\otimes(A-\alpha_s B/2)+\alpha_s\otimes(B/2)$.

\begin{theorem}\label{th:word}
For a reduced word $D$ of $w$ there is a degree-zero idempotent
$x_w\in\mathcal M^0(D,D)$ which acts by one on the coordinate
selecting every letter, and
\begin{equation}\label{eq:corner}
 x_w\mathcal M^i(D,D)x_w=
 \begin{cases}0&i<0,\\ \C x_w&i=0.\end{cases}
\end{equation}
Fix one such summand for each $w$. The normalized lattice of any
word $U$ splits into shifts of these summands, with multiplicities
of shifts recorded by the coefficients of $B_U$ in the $C_y$ basis.
A shift by $j$ moves the old degree zero to degree $-j$ and
contributes $v^j$.
\end{theorem}
\begin{proof}
We first treat an irreducible component of rank $n$. The realization
on affine linear functions alone is problematic for the usual
reflection hypothesis. Every nonidentity translation differs from
the identity by an operator of rank one but has infinite order.

Over $\R$ use an invariant positive definite form on the finite
root space, extended to the affine functions with radical
$\R\delta$. Rescale each simple function separately so that its
gradient has squared length two. This has no effect on
\eqref{eq:lat}. The $n+1$ rescaled roots are independent, and
the pairings for distinct nodes are $-2\cos(\pi/m_{st})$ where
$m_{st}$ is the order of $st$.

Indeed in rank at least two the
two walls of the simplex meet in a face of codimension two.
The stabilizer of a point there embeds in the finite Weyl group.
In a normal plane the two bounding mirrors are consecutive among
those of their dihedral group, since an intervening mirror would
meet the open alcove. The inward normals make the supplementary
angle. For affine rank one the normals are opposite and
$m_{st}=\infty$.

Adjoin a vector $\Lambda'$ orthogonal to the finite space with
$(\Lambda',\Lambda')=0,\ (\Lambda',\delta)=1$. Use the enlarged
space as $\mathfrak h^*$, and the functionals of pairing with
the rescaled roots as the simple coroots. Both systems are
independent by nondegeneracy. Dimension $n+2$ is minimal since
the coroot evaluations must be onto $\R^{n+1}$, whereas on the
span of the roots their kernel contains $\delta$. Reflections
restrict to the given action on affine functions. Thus the
dual representation satisfies Soergel's reflection hypothesis
\cite[Definition 1.5, pp.~2--3 and Proposition 2.1, p.~5]{So}
and we have the exact realization of Elias and Williamson
\cite[Section 3.1, pp.~14--15]{EW}.

Over its polynomial algebra, put linear generators in degree two
and normalize each one-letter tensor by a shift of one. The
isomorphism preceding the theorem identifies these products with
the normalized word bimodules of \cite[Sections 3.4--3.5, pp.~17--20]{EW}.
We use Soergel's classification and categorification in
\cite[Section 3.5 and Theorem 3.5, pp.~18--19]{EW}, the character
theorem of Elias and Williamson \cite[Theorem 1.1, p.~5]{EW}
and Soergel's Hom formula as in \cite[Theorem 3.6 and the
following paragraph, p.~20]{EW}. Explicitly, the one-letter
object has class $B_s$, the distinguished summand of a reduced
word for $w$ has class $C_w$, and these summands up to shifts
give the decompositions with the claimed multiplicities.
Unshifted distinguished summands have no negative degree maps,
and their degree-zero endomorphisms are scalar.

These statements
apply over $\R$ and the splittings persist over $\C$. The fixed
degree Hom spaces complexify because in the homogeneous left
bases the conditions are real linear equations. The same is
true of the corners by the real projections.

Descent to $S$. Put
$\widetilde S=S[\Lambda']$. The left bases above for both rings
have the very same coordinate matrices over $S$, since the
smaller linear space is stable. The endpoint condition suffices
for commutation with the larger right action and is forced
already by the smaller one. Hence, in all degrees,
\begin{equation}\label{eq:larger}
     \mathcal M_{\widetilde S}(U,V)
                 =\widetilde S\otimes_S\mathcal M_S(U,V).
\end{equation}
Indeed expand a polynomial matrix in the left bases in powers of
$\Lambda'$. The coordinate changes use only rational functions
over $S$, so each forbidden entry vanishes precisely when it
vanishes coefficient by coefficient. Taking constant terms now
preserves composition and the split equations. There is no
equivariance claim about evaluating the polynomial representation
at $\Lambda'=0$.

The top summand acts by one on the unique coordinate of endpoint
$w$. In fact after passing to the fraction field the rank of its
$w$-part is $[N_w]C_w|_{v=1}=1$. To see the rank statement, localize the standard
support subquotients in the character construction of
\cite[Section 3.5, pp.~19--20]{EW}. Each shifted standard module
on a graph contributes one copy of the corresponding right
character, and these characters separate the endpoints.
The top entry survives constant terms. For the corner condition
lift any homogeneous middle map by~\eqref{eq:larger} and sandwich
with the original projection. The resulting endomorphism has
normalized degree $2i$, so vanishing or scalarity descends.
The inclusions and projections of the entire decomposition,
with their shifts, descend by the same split equations.

For two components set $A=\C[\delta]$,
$S=S_1\otimes_A S_2$, and let $U_i$ be the subword of component
$i$. After reordering the entries,
\[
          H_U=H_{U_1}\otimes_A H_{U_2},\qquad
          \mathcal M(U,V)=
          \mathcal M(U_1,V_1)\otimes_A\mathcal M(U_2,V_2).
\]
For the first identity the recursive bases are external products
since each component fixes the other's entries. For the second,
the identity for left-linear maps follows from the finite free
bases. Impose commutation with the right polynomial generators
of the first component by taking the kernel of the list of
commutators, then do the same for the second component. Tensoring
preserves the two kernels because the other left map space and
then the first kernel are torsion-free over $A$.

Indeed such
modules over this principal ideal domain are filtered unions of
finite free submodules and thus flat. This proves the identity.
Taking the tensor of the two projections gives the tensor of the
corners, since taking a corner is itself a split projection. There
are no negative degrees, and the degree-zero part is spanned by
the product projection, nonzero on the top entry. Finally shifts
add in the tensor product and $C$-elements multiply on different
components. Induction proves the assertion for all products.

If $p$ is any other idempotent with~\eqref{eq:corner} and top
entry one in the same reduced word, then $px_wp=p$ and $x_wpx_w=x_w$
by the top entries. Thus the two summands are isomorphic using
the restrictions of $p,x_w$. The chosen summands in different
reduced words are isomorphic by the split maps already constructed.
\end{proof}

\subsection{Twisted traces and the endpoint ranks}\label{sub:generic13-2}

\sectionopening{In this subsection, we express the trace on an indecomposable
summand of Theorem~\ref{th:word} in terms of traces on words of simple
reflections.}

Write $m=\ell(w)$. There is an expression with $n_U\in\Z$
\begin{equation}\label{eq:integer}
            C_w=\sum_U n_U B_U,\qquad r_U\le m,\quad
                                            r_U\equiv m\pmod 2 .
\end{equation}
Use the descent recursion $B_sC_{sw}=C_w+\sum_x\mu_xC_x$, with integers
$\mu_x$, established in the proof of Lemma~\ref{lem:interval}.
The parity follows since $v\mapsto-v,\ N_s\mapsto-N_s$ commutes
with bar and acts by $(-1)^{\ell(y)}$ on $C_y$ by uniqueness.
Thus a constant correction in the recursion has the required
parity.

Every such identity gives a normalized degree-zero
isomorphism of actual summands
\begin{equation}\label{eq:matching}
        \operatorname{im}x_w\oplus\bigoplus_U
                  H_U^{\oplus n_U^-}\ \simeq\
                  \bigoplus_U H_U^{\oplus n_U^+},
    \qquad n_U^\pm=\max(\pm n_U,0),
\end{equation}
where the indicated modules are normalized. Indeed the multiplicity
of each shift of each summand agrees by Theorem~\ref{th:word}.

Consequently:
\begin{enumerate}
\item Suppose linear maps $t_U$ on $\mathcal M^0(U,U)$ to a
common vector space obey
\[
        t_V(AB)=q^i t_U(BA)
        \quad(A:U\to V,\ B:V\to U
                         \text{ of degrees }i,-i)
\]
for a fixed $q\ne0$. Then
\begin{equation}\label{eq:twisted}
        t_D(x_w)=\sum_U n_U q^{(m-r_U)/2}t_U(1).
\end{equation}
Indeed assign to a summand with projection $p$ in $H_U$ the
value $q^{(m-r_U)/2}t_U(p)$. A normalized degree-zero map to
$H_V$ has ordinary degree $i=(r_V-r_U)/2$. The trace rule
therefore identifies the two assigned values for inverse maps
on summands, extended to the whole lattices by their projections.
For sums apply the argument to each pair of matrix entries of an
isomorphism and its inverse, and add. Use~\eqref{eq:matching}.

\item For any graded linear family $\mathcal J\subseteq\mathcal M$
stable under composition on both sides with homogeneous maps,
\begin{equation}\label{eq:doublecorn}
  \dim x_w\mathcal J^d(D,D)x_w
     =\sum_{U,V} n_U n_V
          \dim\mathcal J^{d+(r_V-r_U)/2}(U,V).
\end{equation}
Indeed take maps of normalized degree $2d$ between the summands,
sandwiched by their two projections. Their dimension is additive
in each argument and invariant under isomorphisms by the ideal
condition, so one can use~\eqref{eq:matching} in each argument.
\end{enumerate}

Take $t_U(A)=\sum_{a:y_a=y}A_{aa}$, in the fraction field, and $q=1$.
The endpoint condition gives cyclicity on each block. Hence
\begin{equation}\label{eq:mass}
        \operatorname{rank} (x_w)_y
         =\sum_U n_U\#\{a\in\mathcal I_U:y_a=y\}
         =[N_y]C_w\big|_{v=1}=m_w(y).
\end{equation}
Here $B_s$ becomes $1+s$ in the group algebra. In fact every
endpoint attained by a subexpression of $D$ has positive rank.
The degree-zero lattice is the line of constant vectors by
\eqref{eq:lat}, and the top entry shows that the projector fixes
the constant vector $1$. Thus it fixes the all-ones vector in
every nonempty block.

Consequently the signed moments in~\eqref{eq:profile} are
\[
       \sum_{a\in\mathcal I_D}
       (-1)^{\ell(y_a)}\big(H(y_a)/2\big)^k (x_w)_{aa}
\]
on the first side, with the corresponding formula for $w^{-1}$
on the other. Equality is first obtained in the fraction field.
The block sums are constant, so they can be evaluated even at
a point where individual projector entries could have poles.
This is a trace calculation on the polynomial lattice. Identifying
it with a degree after degeneration requires a separate argument.

\subsection{A perfect pairing and cycles supported at the identity}\label{sub:generic13-3}

\sectionopening{In this subsection, we identify bimodule homomorphisms with
classes supported at the identity. We use this identification in
Section~\ref{sec:galleries}.}

For $U=s_1\cdots s_r$ define
\[
  \gamma_j(a)=y_{a,<j}\alpha_{s_j},\qquad
  L_j(a)=a_j\gamma_j(a),\qquad
  W_a=\prod_{j=1}^r\gamma_j(a),\qquad e_a=(-1)^{\ell(y_a)}W_a .
\]
The lattice is an algebra for componentwise multiplication,
generated over $S$ by $L_1,\ldots,L_r$. In~\eqref{eq:lat} the
product of pairs with data $(A,B)$ and $(C,D')$ has data
$(AC,AD'+BC-\alpha_s B D')$. The lift $A\mapsto(A,sA)$
carries the generators of $U$ to their shifted counterparts
and a scalar $f$ to $f-((f-sf)/\alpha_s)L_1$. The remaining
term for general $B$ is $L_1(B,sB)$. This proves the claim
inductively.

The symmetric pairing
\[
                   (b,c)_U=\sum_a b_a c_a/e_a
\]
is perfect over $S$ of degree $-r$. For the two pairs above it
is
\[
    \alpha_s^{-1}\big((A,C)_U-
                    s((A-\alpha_s B,C-\alpha_s D')_U)\big)
\]
on $sU$. This is polynomial by induction since $f-sf$ is divisible
by $\alpha_s$. Conversely suppose this expression is polynomial
for all $C,D'$ in the lattice $H_U$, initially allowing $A,B$
over the fraction field. Taking $C=0$ gives
$A-\alpha_s B\in H_U$ by induction. Taking $D'=0$ gives first
$(A,C)_U\in S$, hence $A\in H_U$, and then $(B,C)_U\in S$
by subtracting the divided difference of $(A,C)_U$. Thus
$B\in H_U$. This proves self-duality, giving perfectness by
the finite free bases.

Reversal is $\check b_{a^r}=y_a^{-1}(b_a)$ on $U^r$. It
interchanges left and right scalars and sends each $L_j$ to the
negative of the corresponding reversed generator, so preserves
the lattices. The adjoint of $A:U\to V$ for the pairing has
entries $A^\dagger_{ab}=A_{ba}W_a/W_b$ since signs cancel at
equal endpoints. Conjugating it by reversal gives
$A^\vee_{a^r b^r}=y_a^{-1}(A^\dagger_{ab})$. This is a matrix
map since the field action is common within each endpoint block.
It reverses composition, and changes ordinary degree $i$ to
$i+r_U-r_V$, preserving normalized degree. Also
$W_{a^r}=(-1)^{\ell(y_a)}y_a^{-1}(W_a)$, because a sign occurs
at each selected letter. Thus duality squares to the identity.
In particular $x_w^\vee$ satisfies~\eqref{eq:corner} with top
entry one on the reversed word.

For $A'\subset W_{\mathrm{aff}}$ let
$Z_U(A',d)=\{b\in H_U^d:b_a=0\text{ if }y_a\notin A'\}$, writing
$y$ for $\{y\}$. There is an isomorphism
\begin{equation}\label{eq:cycle}
 \mathcal B:\mathcal M^i(U,V)\ \longrightarrow\
 Z_{V U^r}(1,r_U+i),\qquad
                 \mathcal B(A)_{b,a^r}=A_{ba}W_a .
\end{equation}
The support condition is precisely equality of endpoints.
Elements on a concatenation are spanned by products
$c_b y_b(\check u_{a^r})$ for $c\in H_V,u\in H_U$, by the
tensor construction. On equal endpoints $e_{b,a^r}=e_b W_a$.
Thus pairing the displayed array with this product gives
$(c,Au)_V$. Perfectness gives both directions, with inverse
division by $W_a$.

\subsection{Projection to a given endpoint}\label{subsec:project}

\sectionopening{In this subsection, we compute the degrees of a basis of the
projection at one endpoint. These degrees determine the chamber sum in
Subsection~\ref{subsec:chamber}.}

Write $P_U(y)$ for the image of $H_U$ under $b\mapsto(b_a)_{y_a=y}$,
with no support condition on a lift.

\begin{lemma}\label{lem:stalk}
$P_U(y)$ is graded free over $S$. If its basis degrees are
$d_a$ for the subexpressions of endpoint $y$, and
$\ell(sy)=\ell(y)+1$, both $P_{sU}(y)$ and $P_{sU}(sy)$ have
basis degrees given by the union with multiplicities of the
$d_a$ at $y$ and the $d_a+1$ at $sy$ for $U$. In particular
\begin{equation}\label{eq:tdim}
           [N_y]B_U=\sum_{a:y_a=y} v^{r_U-\ell(y)-2d_a}.
\end{equation}
\end{lemma}
\begin{proof}
First suppose $P_U(z)$ is free and $\beta$ is a positive real
affine root with $z^{-1}\beta<0$ and reflection $r$.

For $b\in H_U$ we claim
\begin{equation}\label{eq:dividewall}
        b|_{rz}=0\quad\Longrightarrow\quad b|_z\in\beta P_U(z).
\end{equation}
We must divide in the projected module. Localize at the prime
$(\beta)$. Any subexpression of endpoint $z$ has a first position
$j$ with $\gamma_j=\pm\beta$, even allowing positions at which
the letter is omitted. Indeed a gallery ending at the alcove
$z$ must cross the separating hyperplane, and real roots here
are reduced. Group the subexpressions according to the choices
strictly before the first such position $j$. The characteristic
function of all extensions of each such choice, irrespective
of endpoint, belongs to the localized lattice.
Indeed at step $k<j$ multiply by $L_k/\gamma_k$ or
$1-L_k/\gamma_k$, where $\gamma_k$ is determined by the
preceding choices and is a unit in the localization.
The groups are disjoint since $j$ is determined before the
choice at position $j$.

Let $a$ be the product of the fixed initial choices, with next letter $s$
and suffix $T$. Write
\[
  \gamma=a\alpha_s=\pm\beta,\qquad r=asa^{-1}.
\] Restriction to these initial choices takes $H_U$ onto
$aH_{sT}$ by~\eqref{eq:lat}, lifting along earlier letters by
$A\mapsto(A,s'A)$. The two components of the restriction have
the form $A,rA+\gamma rB$ with $A,B\in aH_T$.

On a suffix of
endpoint $u$ with $au=z$, the second component vanishes, so
the first equals $\gamma B$ there. For $au=rz$, the first
vanishes and the second equals $\gamma rB$. Thus $b|_z/\beta$
on this set is given by the restriction of
$(\gamma/\beta)(B,rB)$. Lift it, multiply by the characteristic
function just constructed and sum over the groups. This proves membership in the
localization of $P_U(z)$. In a free basis the only possible
denominator was $\beta$, so the coefficients are polynomial,
proving~\eqref{eq:dividewall}.

Now induct from the empty word. Projection of $P_{sU}(y)$ onto the
coordinates omitting the initial $s$ has image $P_U(y)$. Its kernel on the other
coordinates is precisely $\alpha_s s P_U(sy)$. Indeed in
\eqref{eq:lat} we have $A|_y=0$, so use~\eqref{eq:dividewall}
at $z=sy$ with $\beta=\alpha_s$ for the inclusion, and take
$A=0$ for the converse. Lift a homogeneous basis of the quotient
to split the sequence. The symmetry $(b_0,b_1)\mapsto(s b_1,s b_0)$
preserves~\eqref{eq:lat} and interchanges the two projections
semilinearly, giving the same degrees at $sy$. Finally the
recursion for the displayed powers of $v$ is precisely left
multiplication by $B_s$, proving~\eqref{eq:tdim}.
\end{proof}

By the pairing, the lattice supported at $y$ is the graded dual of
$P_U(y)$ with basis degrees $r_U-d_a$. Indeed the functional
extracting a coefficient in a homogeneous projected basis extends
by restriction to a functional on $H_U$. Its representing vector
is supported at $y$ by localization to the fraction field.
Conversely any such supported vector defines a functional on
the projected lattice. In particular a term $v^k$ in the sum
of~\eqref{eq:tdim} contributes
\begin{equation}\label{eq:countdim}
                  \dim S_{(2d-r_U-\ell(y)-k)/2}
\end{equation}
to $\dim Z_U(y,d)$, with nonexistent degrees interpreted as zero.

\subsection{Removing the finite panels}\label{sub:generic13-5}

\sectionopening{In this subsection, we impose the finite sign conditions of
Section~\ref{sec:sign} and bound the degrees of the resulting Hecke
coefficients.}

Let $\eta$ set all finite weight coordinates to zero and
$\delta$ to one. Define $J_U(A',d)$ to be the sum over finite
simple $s$ of the restrictions of $Z_{sU}(A',d)$ to the coordinates omitting
$s$ at the first position.
Let $\mathcal C=\{y:y^{-1}\alpha_s>0\text{ for all finite simple }s\}$,
so for $y\in\mathcal C$ the alcove of $y$ lies in the open dominant chamber.

\begin{lemma}\label{lem:null}
For $y\in\mathcal C$ one has
\[
       J_U(y,d)=\{b\in Z_U(y,d):\eta(b)=0\}.
\]
Put
\[
  a_U(y,d)=\dim Z_U(y,d)-\dim J_U(y,d),\qquad F_-=\sum_{u\in W}(-v)^{\ell(u)}N_u.
\] Then
\begin{equation}\label{eq:diff}
 a_U(y,d)-a_U(y,d-1)
    =[v^{2d-r_U-\ell(y)}]\,[N_y](F_- B_U).
\end{equation}
\end{lemma}
\begin{proof}
For a vector of endpoint $y$ on $sU$, the second component in
\eqref{eq:lat} vanishes on every subexpression of $U$ with endpoint $y$. Thus the
first component is divisible by $\alpha_s$ on those coordinates,
and zero elsewhere. This proves inclusion in the kernel. For the
empty word the kernel on a homogeneous polynomial consists of
the ideal of finite weights in that degree. The finite simple
roots generate this ideal, and their multiples occur as first
components with second components zero.

Append a letter $t$ on the right. For $Y=\{y,yt\}$,
$\lambda=y\alpha_t$, and $b\in Z_U(Y,d)$ put
\[
        (M_y b)_a=\one_{y_a=y}\lambda b_a,\qquad
        (Q_y b)_{a,j}=\one_{y_a=yt^j}\lambda b_a\quad(j=0,1).
\]
The first map into $Z_U(y,d+1)$ is half the sum of left
multiplication by $\lambda$ and right multiplication by $\alpha_t$.
Its kernel is $Z_U(yt,d)$. The second is an isomorphism
\begin{equation}\label{eq:rightiso}
                  Z_U(Y,d)\simeq Z_{Ut}(y,d+1).
\end{equation}
Indeed the right extension of the lattice has general entries
$(A_a,A_a-(y_a\alpha_t)B_a)$ with $A\in H_U^{d+1}$,
$B\in H_U^d$, by the basis $1,L_1$ on the appended factor.
Support at $y$ forces $B$ supported on $Y$ and $A=M_y B$,
exactly the stated formula.

If $\ell(yt)=\ell(y)-1$, then $M_y$ is onto. In fact
$[N_y]B_{Ut}=[N_{yt}]B_U+v^{-1}[N_y]B_U$, so~\eqref{eq:countdim}
gives
\[
         \dim Z_{Ut}(y,d+1)=\dim Z_U(yt,d)+\dim Z_U(y,d+1).
\]
Use~\eqref{eq:rightiso} and the kernel just computed.
Both maps commute with restriction to the coordinates omitting
a letter adjoined on the left. Thus $Q_y$ identifies the corresponding $J$
spaces, and $M_y$ is also onto on $J$ in this descent case.

If $y\in\mathcal C$, the wall at $t$ either lies on a finite
chamber wall, with $\lambda=\alpha_s$ for some finite simple $s$,
or has nonzero level and $yt\in\mathcal C$. Indeed an open facet
on a level-zero wall in the closed dominant chamber can only be
on a simple wall. A root with two positive simple coefficients
vanishes there only in codimension at least two. Otherwise a
generic point of the facet is in the open chamber and both adjacent
alcoves are in it.

In the boundary case $Z_{Ut}(y,d+1)\subseteq J_{Ut}(y,d+1)$.
For $b$ as above use its values for both choices at the last position,
getting $\tilde b\in H_{Ut}^d$ supported on $Y$. Then
$Q_y b=M_y\tilde b$ on the longer word and
\[
         (M_y\tilde b,\ s(M_y\tilde b-\alpha_s\tilde b))
                   \in Z_{sUt}(y,d+1),
\]
since $sy=yt$. Use~\eqref{eq:rightiso}.

In the interior case write $h,l$ for the higher and lower
elements of $Y$ in length. Assume the kernel identity on $U$
for both. Since $\eta(\lambda)\ne0$,
$\eta(Q_y b)=0\iff\eta(b)=0$. Hence $J_U(Y,d)$
evaluates to zero by the easy inclusion on the appended singleton.
Conversely if $\eta(b)=0$, apply induction to $M_h b$ and lift
it to $b'\in J_U(Y,d)$ by the surjectivity just proved. Then
$b-b'$ is supported at $l$ and evaluates to zero, so belongs
to $J_U(l,d)$. This proves the identity for the pair, whence
for the appended singleton. It also gives
$\ker(M_h|_{J_U(Y,d)})=J_U(l,d)$. Taking dimensions yields
\[
             a_{Ut}(y,d+1)=a_U(h,d+1)+a_U(l,d).
\]

For $F=F_-B_U$ one has $B_s F=0$ for finite simple $s$ by
pairing the terms of $F_-$ under $s$. Write $F_y=[N_y]F$.
In the boundary case $(F B_t)_y=F_{yt}+v F_y=(B_s F)_y=0$.
In the interior case the two coefficients at $l,h$ are
$F_h+vF_l$ and $F_l+v^{-1}F_h$. Extracting the indicated
powers in~\eqref{eq:diff} gives the same recursion as the
successive differences of the preceding dimension formula.
For the empty word $a_\varnothing(y,d)=\one_{y=1}\one_{d\ge0}$,
and $\mathcal C\cap W=\{1\}$.
This proves~\eqref{eq:diff}.
\end{proof}

\begin{lemma}\label{lem:degree}
If $B_s F=0$ for every finite simple $s$ and
$\deg_v F_y\le b$ for $y\in\mathcal C$, then
\[
                 \deg_v(F C_w)_y\le b+L
                  \qquad(w\in W_{\mathrm{aff}},\ y\in\mathcal C).
\]
Here $\deg_v$ is the highest Laurent exponent and $\deg_v0=-\infty$.
\end{lemma}
\begin{proof}
Denote finite linear parts by a subscript $f$. We first propagate
the more general bound
\[
           \deg_v F_y\le b+\ell(\omega y_f^{-1})
                         \qquad(y\in\mathcal C,\ \omega\in W
                         \text{ fixed}).
\]

For an affine simple $t$ suppose $\omega(\alpha_t)_f<0$. Right
multiplication by $\overline{N_t}=B_t-v^{-1}$ gives the same
bound with $\omega$ replaced by $\omega t_f$. Put
$\rho=\omega y_f^{-1}$ and $\beta=y_f(\alpha_t)_f$, so the
new length is $\ell(\rho r_\beta)$ for the reflection
$r_\beta$. At a boundary wall the new coefficient is
$-v^{-1}F_y$ and $\beta$ is simple, so the possible length
drop is at most one.

At an interior wall $F_{yt}$ satisfies the desired bound since
$(yt)_f=y_f t_f$. At a descent this is the entire answer.
At an ascent the other contribution is $(v-v^{-1})F_y$.
The positive root $y\alpha_t$ has positive level here and has a
wall in the closure of the dominant chamber, so $\beta<0$. Since
$\rho(-\beta)=-\omega(\alpha_t)_f>0$, we have
$\ell(\rho r_\beta)>\ell(\rho)$. Indeed the wall of $\rho(-\beta)$
separates the base chamber from the one for $\rho r_\beta$.
In a shortest gallery to the latter, delete the crossing and
reflect the suffix at this wall to get a shorter gallery to $\rho$.
This proves the bound for the additional term.

For a reduced expression $w=t_1\cdots t_k$, all roots
$t_1\cdots t_{j-1}\alpha_{t_j}$ are positive on the base alcove
and negative on the terminal alcove. A shortest gallery crosses
each separating wall just once, as can be seen using a generic
segment. Thus all their gradients are negative on a displacement
from the base to the terminal alcove. Choose that displacement
regular for the finite roots, and take $\omega$ moving it to the
dominant chamber.

The successive elements
$\omega (t_1)_f\cdots(t_{j-1})_f$ then satisfy exactly the sign
hypotheses just used. The original bound $b$ suffices to start,
and all finite lengths are at most $L$. This proves the assertion
with $\overline{N_w}$ in place of $C_w$. Now expand $C_w$ by
barring its triangular expansion. All lower coefficients after
barring have negative degrees, so the same bound holds.
\end{proof}

\subsection{The uniform power bound}\label{subsec:uniformpow}

\sectionopening{In this subsection, we use Lemmas~\ref{lem:null}
and~\ref{lem:degree} to bound powers of the diagonal operators independently
of the word length.}

Define $\mathcal J^d(U,V)$ to be the sum over finite simple $s$
of the images of the restrictions to the coordinates omitting the initial $s$ in the target of
$\mathcal M^d(U,sV)$. It is a graded ideal: this is immediate for
precomposition, and for postcomposition by $A$ use
$1_s\otimes A$ on the longer word. Its two diagonal blocks are
$A$ and $s(A)$. By~\eqref{eq:cycle} this ideal corresponds exactly to
$J_{V U^r}(1,r_U+d)$. Set
\[
     \mathcal N^d(U,V)=\mathcal J^d(U,V)+
                                  \delta\mathcal M^{d-1}(U,V).
\]
This is again an ideal. It is preserved by tensoring on the right
by the identity of any further word. Restriction at the first
position commutes with this operation, as does left multiplication by $\delta$.

\begin{theorem}\label{th:high}
For $d>L$ one has
\begin{equation}\label{eq:high}
                 x_w\mathcal M^d(D,D)x_w\subseteq\mathcal N^d(D,D).
\end{equation}
Suppose $l:W_{\mathrm{aff}}\to S_1$ satisfies $l(yz)=l(y)+y l(z)$ and
$l(s)=c_s\alpha_s$ at the simple reflections. On a word $U$
let $D_U$ multiply the $a$-entry by $l(y_a)$. For every word
and $d>L$, $D_U^d\in\mathcal N^d(U,U)$. On a concatenation $UV$,
the $n$-th power of the multiplier
\[
       (a,b)\longmapsto l(y_a)
\]
belongs to $\mathcal N^n(UV,UV)$ for $n>L$.

For the multiplier
$(a,b)\mapsto y_a l(y_b)$ the same holds for $n>2L$.
\end{theorem}
\begin{proof}
Let $b_d=\dim\big(x_w\mathcal M^d(D,D)x_w/x_w\mathcal J^d(D,D)x_w\big)$. By~\eqref{eq:doublecorn} applied
to both families and~\eqref{eq:cycle},
\[
 b_d=\sum_{U,V}n_U n_V\,a_{V U^r}
                        \big(1,d+(r_U+r_V)/2\big).
\]
Taking consecutive differences and using~\eqref{eq:diff} yields
\begin{equation}\label{eq:gradedgap}
             b_d-b_{d-1}=[v^{2d}]\,[N_1](F_- C_w C_{w^{-1}}).
\end{equation}
Indeed reversing~\eqref{eq:integer} represents $C_{w^{-1}}$
and every summand extracts the same power $2d$. On
$\mathcal C$, $F_-$ has degree bound zero. Apply
Lemma~\ref{lem:degree} twice, using persistence of the left
sign relation. The right side vanishes for $d>L$.

Multiplication by $\delta$ induces an injection of the first
quotient in degree $d-1$ into the one in degree $d$. In fact
if $B=x_w B x_w$ and $\delta B\in x_w\mathcal J^d x_w$, then
$\eta(\mathcal B(\delta B))=0$ by Lemma~\ref{lem:null}.
Since $\eta(\delta)=1$ we have $\eta(\mathcal B(B))=0$.
The converse part of that lemma puts $B$ in $\mathcal J^{d-1}$,
hence in its indicated corner. By~\eqref{eq:gradedgap} the
injection is onto for $d>L$. This proves~\eqref{eq:high}.

The multiplier for $D_U$ is $\sum_j c_{s_j}L_j$ by the cocycle
identity, so this is a degree-one endomorphism. Moreover
$D_V A=A D_U$ for every $A:U\to V$ by equality of endpoints.
Use Theorem~\ref{th:word} to write the identity of $H_U$ as
$\sum_j a_j x_{w_j} b_j$ with $a_j,b_j$ the inclusions and
projections through chosen words $D_j$ of the summands, extended
by their projectors. They have opposite ordinary degrees.
Thus $D_U^d$ is the sum of
$a_j x_{w_j}D_{D_j}^d x_{w_j} b_j$, in $\mathcal N$ for $d>L$.
Tensor on the right to obtain the assertion for the initial segment. The final
multiplier is $D_{UV}-D_U\otimes1_V$. The two terms commute,
and in every term of a power $n>2L$ at least one exponent
exceeds $L$.
\end{proof}

In particular suppose a linear operation on
$Z_{UV T}(1,d)$ vanishes on $\delta Z_{UV T}(1,d-1)$ and
$J_{UV T}(1,d)$, where $T$ is any further word. Then it vanishes on
the image of the $n$-th power of the transported middle multiplier
on vectors supported at $1$, for $n>2L$. Interpret such a vector
as a map from the empty word by~\eqref{eq:cycle}, postcompose
and use the ideal property. In a product with $a$ equal factors
this gives the algebraic threshold $h=2a l_0+1$. Establishing the
corresponding annihilation for the geometric operation on the
prescribed short sign vectors is a separate comparison.

\begin{example}[The power before taking a trace]\label{ex:idealedge}
For every $m\ge1$ there are data with $L=m$ for which the last
multiplier in Theorem~\ref{th:high} has $2m$-th power outside
$\mathcal N$. This also gives a test on cycles supported at
the identity.

Use $m$ copies of type $A_1$. First consider a single copy.
Let $s$ be the affine letter and $t$ the finite letter, with
roots $\alpha=\delta-\theta$ and $\theta$, respectively.
Use the cocycle $l(s)=\alpha$, $l(t)=0$. The involution
relations suffice in this infinite dihedral group, and the
assignments in the different copies respect commutation
since their roots are fixed by the other copies. Put
\[
  a_s=(\alpha,0,0,\alpha)=\mathcal B(1_s)\in Z_{ss}(1,1),
  \qquad
  p(F)=\alpha^{-1}(F_{00}-F_{11},F_{01}-F_{10}).
\]
We order the binary sequences lexicographically throughout.
The endpoint condition holds for $p:ss\to s$. It sends
$1,L_1,L_2,L_1 L_2$ to $(0,0),(-1,-1),(1,1),(\alpha,0)$.
The elements $1,L_1,L_2,L_1 L_2$ span over $S$ by~\eqref{eq:lat}, so
$p\in\mathcal M^{-1}(ss,s)$.

Start on $s$, append $a_s$ on the right, multiply by the
$k$-th power of the transported cocycle on the middle $s$,
and apply $p(p\otimes1_s)$. Write $K_k$ for the result.
Before the two contractions the entries on $011,111$ are
$\alpha^{k+1}x_0,(-\alpha)^{k+1}x_1$ at the argument $(x_0,x_1)$.
When $k=0$ there are also the entries $\alpha x_0,-\alpha x_1$
on $000,100$. Direct substitution gives
\[
       K_0=0,\qquad
       K_k(x_0,x_1)=
       \big(-\alpha^{k-1}x_0,(-1)^k\alpha^{k-1}x_1\big)
                            \quad(k\ge1).
\]

Now take $U$ to consist of the $m$ words $s_i t_i s_i$
in order, and $V=s_1\cdots s_m$. Let $M$ be the multiplier
$(a,b)\mapsto y_a l(y_b)$ on $UV$.
Append $V^r$ and precompose $M^{2m}\otimes1_{V^r}$ by
$1_U$ tensored on the right with the product of the
$a_{s_i}$ on $VV^r$. Postcompose by the contractions just
given in each component, leaving the initial $s_i t_i$
untouched. The component identities over $\C[\delta]$
proved above allow this regrouping. If $M^{2m}$ belongs to
$\mathcal N$, the result belongs to $\mathcal N^m(U,U)$.
The result is the sum, with multinomial coefficients, of
the products of $1_{s_i t_i}\otimes K_{k_i}$ for
$\sum k_i=2m$.

Consider the subexpressions $b$ of $U$ given in each component
by $110$ or $111$. Each of their endpoints occurs exactly once.
Take the alternating sum on this cube, subtracting the
$110$ value from the $111$ value in each coordinate, of
$\eta(A_{bb})$ for $A\in\mathcal M^m(U,U)$. This annihilates
$\mathcal J^m$ by~\eqref{eq:cycle} and Lemma~\ref{lem:null},
since $\eta(W_b)=6^m$. Indeed $s\theta=2\delta-\theta$ and
$st\alpha=3\delta-\theta$. It annihilates
$\delta\mathcal M^{m-1}$ as well. At these indices the diagonal
entries of a map of degree $m-1$ are its values on the
constant vector. Every monomial in the $L_j$ of degree at
most $m-1$ misses at least one component and is independent
of the choice varied in that component.

In the multinomial sum a zero index gives zero and an
index one gives a constant in that component. Thus only
$k_i=2$ for all $i$ contributes. In each component the two
values are $-3,3$ after applying $st$ and then $\eta$.
The alternating sum is
\[
                      \frac{(2m)!}{2^m}\,6^m\ne0 .
\]
This proves the claim. In terms of~\eqref{eq:cycle} already
the map from $U$ to $UVV^r$ before contraction lies outside
$\mathcal N$, since postcomposition preserves that ideal.
Its cycle on $UVV^r U^r$ gives the claimed test of the
transported power modulo $J+\delta Z$.
\end{example}

\subsection{The chamber sum}\label{subsec:chamber}

\sectionopening{In this subsection, we use the basis of Lemma~\ref{lem:stalk}
to express a graded trace as a Hecke operator on chambers.}

Let $\mathfrak m=\bigoplus_{d>0}S_d$. Take the trace on the graded vector space
$P_U(y)/\mathfrak mP_U(y)$ of an endomorphism $A$ followed by
multiplication by $Q^j$ in degree $j$. This makes
sense since maps preserve endpoint blocks, hence act on the
projected modules. Denote the result by $\chi_{U,y}(A)$. Choose
homogeneous lifts $p_a\in H_U^{d_a}$ of the projected basis
and $c_a\in Z_U(y,r_U-d_a)$ representing the coordinate
functionals as above. Then
\begin{equation}\label{eq:chtrace}
  \chi_{U,y}(A)=\sum_{a:y_a=y}Q^{d_a}\big((c_a,Ap_a)_U\big)(0),
 \qquad
  \sum_{a:y_a=y} p_a(i)c_a(j)=\one_{i=j}e_i\quad(y_i=y_j=y).
\end{equation}

The first equality follows by taking diagonal entries in the
projected basis. The evaluation is on polynomial pairings.
For the second expand a vector over the fraction field in that
basis and compare its coefficients. For homogeneous maps
$A:U\to V$, $B:V\to U$, with $A$ of degree $i$, we have
$\chi_{V,y}(AB)=Q^i\chi_{U,y}(BA)$ by moving the degree operator
across $A$ and taking rectangular traces.

Use chambers with Weyl distance $d(c,c')$ and $Q+1$ chambers
per panel. For fixed $c$ the distances on a panel of type $s$
are a shorter element $z$ once and $zs$ with multiplicity $Q$.
These are the panel rules used in Section~\ref{sec:sign}. Write
$\mathsf P_s=1+T_s=Q^{1/2}B_s$ for summation over the whole
panel, including the starting chamber, now with $v=Q^{-1/2}$.
The function $n_U(y)=\chi_{U,y}(1)$ satisfies for
$\ell(sy)=\ell(y)+1$
\[
 n_{sU}(y)=n_{sU}(sy)=n_U(y)+Qn_U(sy),\qquad
 n_\varnothing(y)=\one_{y=1},
\]
by Lemma~\ref{lem:stalk}. Thus as a function of $c'$,
$n_{sU}(d(c,c')^{-1})$ is $\mathsf P_s$ applied to
$n_U(d(c,c')^{-1})$. The kernels are finitely supported at
each $c$, and symmetry of the single panel gives
\[
    \sum_{c'} n_U(d(c,c')^{-1}) f(c')
                =Q^{r_U/2}(B_{U^r} f)(c)
\]
for any vector-valued $f$ on chambers.

Let $D$ be the chosen reduced word of length $m$ for $w$ and
$A$ an ordinary degree-zero endomorphism of this word. Write
$x_w A x_w=b x_w$, possible by~\eqref{eq:corner}. Then
\begin{equation}\label{eq:rotated}
 \sum_{c'}\chi_{D^r,d(c,c')^{-1}}(x_w^\vee A^\vee) f(c')
                     =b\,Q^{m/2}(C_w f)(c).
\end{equation}
Indeed cyclicity allows a second $x_w^\vee$ on the right, so
we get $b$ times the trace of $x_w^\vee$. Dualize the isomorphism
in~\eqref{eq:matching}, which keeps normalized degree zero, and
apply the argument of~\eqref{eq:twisted} to the reversed words.
Chamber summation reverses the words once more. The coefficient
$Q^{(m-r_U)/2}$ times $Q^{r_U/2}$ gives the common factor, and
\eqref{eq:integer} gives $C_w$.

\subsection{Vanishing on short translates of the sign space}
\label{subsec:formaltrace}

\sectionopening{In this subsection, we use the trace relation to replace
$n>2L$ in the last assertion of Theorem~\ref{th:high} by $n>L$ for the action
of the trace on the specified translates of the sign space.}

For the application of Theorem~\ref{th:high} we assume the following trace identities.
Fix $Q>1$, a word $T$, an integer $R\ge1$ and complex vector spaces
$F,M$. Assume given $\mathsf P_s\in\operatorname{End}F$ for all
affine simple $s$. In the chamber application these will be the
full panel sums above. Suppose we have linear maps
\[
    \tau_U:\mathcal M^d(U,UT)\to\Hom_\C(F,M)
                           \qquad(r_U\le R,\ d\in\Z)
\]
with the following two properties, suppressing the degree
index on the maps.
\begin{align}
    \tau_V((A\otimes1_T)\Phi)&=Q^i\tau_U(\Phi A),
                         \label{eq:loopcyc}\\
    \tau_{sU}(1_s\otimes\Psi)&=\tau_U(\Psi)\mathsf P_s.
                         \label{eq:loopstep}
\end{align}
Here $A:U\to V$ has ordinary degree $i$, $\Phi:V\to UT$ and
$\Psi:U\to UT$ are homogeneous of any degree, and the initial
words $U,V$ in~\eqref{eq:loopcyc} and $sU$ in~\eqref{eq:loopstep}
have length at most $R$.

\begin{theorem}\label{th:loop}
Write $T=D D'$ and let $a\in Z_T(1,d)$, regarded as a map
from the empty word. For $l$ as in Theorem~\ref{th:high}, put
\[
              a^{(n)}_{j,k}=l(y_j)^n a_{j,k},
      \qquad j\in\mathcal I_D,\quad k\in\mathcal I_{D'} .
\]
For every $f\in\bigcap_{s\ \mathrm{finite}}\ker\mathsf P_s$,
every $u<R$ and arbitrary affine simple $s_1,\ldots,s_u$,
\[
       \tau_\varnothing(a^{(n)})
                   (\mathsf P_{s_1}\cdots\mathsf P_{s_u} f)=0
                              \qquad(n>L).
\]
\end{theorem}
\begin{proof}
For a left scalar $\beta\in S_1$ one has
$\tau_U(\beta\Psi)=Q\tau_U(\beta\Psi)$
by~\eqref{eq:loopcyc} with $A=\beta\,1_U$, so $\tau_U(\beta\Psi)=0$.

Suppose $r_U<R$ and let $G:U\to sUT$ be of degree $d'$.
Write $G_0,G_1$ for its two blocks according to whether the initial
$s$ is omitted or selected. Put $\alpha=\alpha_s$. Let
$\pi:sU\to U$ project onto the first block and let $\rho$ on $sU$
have diagonal $\alpha,-\alpha$ on the two blocks. This is
multiplication by $\alpha-2L_1$. Consider
\[
       \Psi=\frac{1}{\alpha}
       \begin{pmatrix}G_0&-s(G_1)\\G_1&-s(G_0)\end{pmatrix}
                          :sU\longrightarrow sUT .
\]
The two off-diagonal blocks have the extra reflection on just
one side of the endpoints for the remaining letters, so the full endpoints match.
Set $\partial G(A)=(G_0 A-s(G_1 A))/\alpha\in H_{UT}$ for
$A\in H_U$, using~\eqref{eq:lat}.

The image under $\Psi$ of
$(A,s(A-\alpha C))$ is
\[
      \big(\partial G(A)-s(G_1 C),\
                  s(\partial G(A))-s(G_0 C)\big),
\]
since $s(\alpha)=-\alpha$. The first entry belongs to $H_{UT}$ because
$s(G_1 C)=G_0 C-\alpha\partial G(C)$. Subtracting the reflection
of the second entry from the first and dividing by $\alpha$ gives
$\partial G(C)$. Hence $\Psi$ preserves the lattices and has
degree $d'-1$.

Block multiplication gives
\[
       \alpha\Psi+\Psi\rho=2G\pi,\qquad
       (\rho\otimes1_T)\Psi+\Psi\rho=2(1_s\otimes G_0).
\]
The first identity gives $\tau_{sU}(\Psi\rho)=2\tau_U(G_0)$
by scalar vanishing and~\eqref{eq:loopcyc} for $\pi$. For the
second use~\eqref{eq:loopcyc} for $\rho$ and~\eqref{eq:loopstep}.
Together they give
\begin{equation}\label{eq:loopkill}
                  \tau_U(G_0)\mathsf P_s=(Q+1)\tau_U(G_0).
\end{equation}
In particular the trace of every element of $\mathcal N(U,UT)$
annihilates $f$ by the sign condition for finite $s$. The use of
$sU$ here explains the strict inequality $r_U<R$.

To improve the exponent of Theorem~\ref{th:high}, define the
following operators on $UT=UDD'$.
\[
     P=D_U\otimes1_T,\qquad
     M_1=D_{UD}\otimes1_{D'},\qquad
     F_a=1_U\otimes a:U\to UT .
\]
The first two maps are commuting diagonal multipliers.
The entry of $F_a$ at $(i,j,k),i'$ is
$\one_{i=i'}y_i(a_{j,k})$. Hence $P F_a=F_a D_U$,
and the cocycle rule gives
\begin{equation}\label{eq:prefixsave}
        1_U\otimes a^{(n)}=(M_1-P)^n F_a .
\end{equation}
For $A=M_1^bP^c F_a$, $b,c\ge0$, we have $P A=A D_U$.
Apply~\eqref{eq:loopcyc} with the degree-one endomorphism
$D_U$ to obtain
\[
      \tau_U(P A)=Q\,\tau_U(A D_U)=Q\,\tau_U(P A).
\]

Thus every term with a positive power of $P$ has zero trace.
For the remaining term $M_1^n F_a$ the assertion for initial segments in
Theorem~\ref{th:high} puts $M_1^n$ in
$\mathcal N(UT,UT)$ already for $n>L$. By the ideal
property its composite with $F_a$ belongs to
$\mathcal N(U,UT)$. Its trace therefore annihilates $f$ for
$r_U<R$. Take $U=s_u\cdots s_1$ and
apply~\eqref{eq:loopstep} successively to conclude.
\end{proof}

For $T=DD^r$ and $a=\mathcal B(x_w)$ the required length bound
$R$ is independent of the size of $T$ once the depth of the
vectors to be tested is specified. A linear combination of Hecke
words of length at most $j$ on the sign space needs only $R=j+1$,
since $T_s=\mathsf P_s-1$. For the geometric application
it suffices to have~\eqref{eq:loopstep}, vanishing on
$\mathcal N$ against $f$, and the cyclicity calculation
for the single multiplier $D_U$.

\section{Closed galleries and supported intersections}\label{sec:galleries}

\sectionopening{In this section, we realize the calculation of
Section~\ref{sec:graded} in the Chow groups of closed galleries and deduce a
vanishing result for arithmetic chamber sums.}

We work modulo rational equivalence on the specified supports.
Equality after pushforward alone need not suffice for the
subsequent intersection of two paths. Varying one panel allows
us to prove the required vanishing without assuming the full
cyclicity relation~\eqref{eq:loopcyc}. We treat the passage to
automorphic coefficients separately.

\subsection{The finite towers}\label{sub:generic14-1}

\sectionopening{In this subsection, we use the matrix realization of
Section~\ref{sec:model} to construct the projective line bundles associated
with the successive steps of a gallery (compare \cite{BS58}, \cite{Dem74}, \cite{Han73}).}

Work over $k=\overline{\mathbf F}_Q$, using the Chevalley
data of Section~\ref{sec:model} with full weight lattice $X$.
We may use a product. Use $t$ as the loop variable,
$I\subset G(k((t)))$ as in~\eqref{eq:I}, and $I^+$ its subgroup
with identity torus reduction. Order weights by \emph{decreasing}
regular height, keeping ties together. Thus the reductions of
$I$ are block upper triangular. Conversely this block flag criterion
suffices for group elements integral with integral inverse.

Indeed elimination with this order on the leading-minor chart
gives $U^- T U^+$ by the proof of Proposition~\ref{prop:matrix}
with triangular order reversed. Leading principal minors of a
block upper triangular reduction at block ends are units, and
block elimination recovers the lower, diagonal and upper factors.
To see the chart assertion with whole blocks directly, a moving
Weyl element cannot preserve each regular height, since that
would fix the regular cocharacter. At the first initial segment
whose image is not itself the corresponding leading block, the determinant is
zero, a condition unchanged by lower factors on
the left and upper factors on the right.

When all are preserved the
Weyl element is trivial. Recovery of root parameters still works
by height, and the diagonal blocks in the chart are torus blocks.
We obtain
\[
 I=U^-(tk[[t]])T(k[[t]])U^+(k[[t]]),\qquad I/I^+=T(k).
\]
All regularity checks for the construction below can be made on
reduced charts of finite type. Each matrix product there is
Laurent polynomial with bounded levels. The conditions for equality
of chambers $P I=P'I$ are closed, by vanishing of the finitely
many forbidden coefficients of $P^{-1}P'$. Extraction of the
reduction torus and of any fixed finite list of root coefficients
on such a locus is regular by elimination with invertible
constant minors.

For a simple wall $a=\alpha+l\delta$, let $\rho_a$ be the
rank-one homomorphism on $\SL_2(k)$ obtained by scaling its
upper and lower entries by $t^l,t^{-l}$ respectively before
using the $\alpha$ homomorphism of Section~\ref{sec:model}.
The latter is regular. The two charts where one or the other
entry of the first column is invertible give it by Gaussian
elimination and the elementary $\SL_2$ identities. Take a
rational point $p$ in the relative interior of the wall in
the closed base alcove.

A term of level $j$ and weight shift
$\beta$ has degree $j+\beta(p)$. Degrees add under matrix
multiplication. All terms of $\rho_a$ have degree zero.
The group elements $g$ such that all terms of $g-1$ have
degree $>0$ form a subgroup $N_a$ normalized by
$\rho_a$ and the constant torus. Indeed the geometric expansion
for the inverse converges since degree increments are discrete
and weight shifts are bounded.

In fact $N_a\subset I^+$. Every principal minor of such a
matrix is $1$ plus terms of positive integral level by cancellation
of shifts. In elimination each off-diagonal correction is a
sum of products of positive-degree terms with the required
shift, divided by principal units of degree zero plus higher
terms. Thus in the unipotent factors all off-diagonal terms
have strictly positive degree, and the torus reduces to one.

By successive extraction of the root parameters all terms of
a parameter of $x_\beta$ have $j+\beta(p)>0$. In that extraction
the products of previously found parameters have the same total
shift. For a positive finite root $\beta$ we have
$0\le\beta(p)\le1$, so $j\ge0$, and for a negative root $j\ge1$.
This proves the assertion without a smallness condition on the
weights of the initial representation.

In $I^+$ all terms in root parameters have nonnegative degree.
Only those of the affine root $a$ can contribute degree zero,
by the choice of the wall and reducedness. Thus for $u\in I^+$
we have
\[
 u=n\,\rho_a\begin{pmatrix}1&c_a(u)\\0&1\end{pmatrix},
                  \qquad n\in N_a.
\]
The degree-zero part gives the upper unipotent, and its entry
of shift $\alpha$ at level $l$ recovers $c_a$ by primitivity.
This also proves additivity. We have $\rho_a(m)\in I$ if and
only if $m$ is upper triangular. Otherwise a rank-one Bruhat
factorization would put the Weyl lift in $I$, impossible by
the flag criterion at a finite node and the occurrence of a negative
level at an extra node. In the triangular case membership in
$I^+$ further requires diagonal one, since the coroot is
primitive on $X$.

A step with lift $P$ starts at $PI$ and ends at $P\rho_a(m)I$.
The projective first column of $m$ parametrizes the choices,
including the case where the chamber is unchanged. For $u\in I^+$,
\[
 \rho_a(m)^{-1}u\rho_a(m')\in I^+
    \quad\Longleftrightarrow\quad
 \operatorname{col}_1 m=
     \begin{pmatrix}1&c_a(u)\\0&1\end{pmatrix}
                                    \operatorname{col}_1 m'.
\]
This follows by moving $N_a$ through the rank-one matrix. For
membership in $I$ use proportionality. More generally, to start
an edge at $P'I=PI$ write $(P')^{-1}P=u d$ with $u\in I^+$
and $d\in T(k)$. Twist the old $m$ by scaling its upper and lower
entries by $\alpha(d),\alpha(d)^{-1}$ and then multiply on the
left by the displayed upper unipotent.

The resulting step has
the original endpoint. These formulas are regular in the chart
parameters and allow reversal and splicing of paths through equal
chambers. In particular any two chambers in this panel can be
joined by such a step.

For $U=s_1\cdots s_r$ put $a_j=\alpha_{s_j}$ and
$P_j=\prod_{l\le j}\rho_{a_l}(m_l)$ in order, with $P_0=1$.
To construct the tower $X_U$ of chambers $F_j=P_j I$, first
retain lifts modulo $I^+$. For two equivalent choices through step $j-1$ the
next first columns $(A_j,B_j)^t,(A'_j,B'_j)^t$ must satisfy
\begin{equation}\label{eq:raw}
 B_j=B'_j,\qquad A_j=A'_j+c_{a_j}(P_{j-1}^{-1}P'_{j-1}) B'_j .
\end{equation}
Write $u_j$ for the coordinate characters of
$\mathbb D=(\mathbf G_m)^r$ and $\widehat T=T\times\mathbf G_m$
for the torus including rotation of $t$.

There is a joint
action of $\mathbb D\times\widehat T$ with matrix entries of
$m_j$ of weights
\begin{equation}\label{eq:degrees}
  \begin{pmatrix}u_j&-u_j-\sigma_j\\u_j+\sigma_j&-u_j\end{pmatrix},
 \qquad \sigma_j=\sum_{l<j}\ip{a_j^f}{(a_l^f)^\vee}u_l-a_j,
\end{equation}
where $f$ denotes finite part. Indeed the determinant stays one
and $(z,d,\rho)$ changes $P_j$ into
\[
    d P_j(\rho t)d^{-1}\prod_{l\le j}(a_l^f)^\vee(z_l)
\]
by the torus twists. Thus in~\eqref{eq:raw} the coefficient of
$B'_j$ transforms by $-\sigma_j$.

The first $j-1$ factors of
$\mathbb D$ act through earlier lifts, and the $j$-th acts by
scalar multiplication on the column. Over a local lift of the
previous stages the next choice is a nonzero column. Its two
standard charts have regular completions to $\SL_2$. Changes of
lift by~\eqref{eq:raw} and~\eqref{eq:degrees} are linear on
this column and satisfy the cocycle rule by the group calculation.
They therefore glue a rank-two bundle over the preceding
ordinary tower. Taking lines gives the next stage. Inductively
$X_U$ is a smooth projective tower of relative lines, the lifts
modulo $I^+$ form a locally trivial $\mathbb D$-torsor, and
the actions give $\widehat T$-linearizations.

Use the character line identifying $(z m,z_j c)$ with $(m,c)$
on this torsor. It is the dual tautological line at stage $j$,
pulled back to the final tower. Write $h_j$ for its first Chern
operator. Equivalently give a chamber the line of character
$\lambda\in X$ by changing the coordinate by $\lambda(\bar i)$
when its lift changes from $P$ to $Pi$, $\bar i$ the image in
$T(k)$. At edge $j$ choose $\lambda$ pairing to one with
$(a_j^f)^\vee$. The quotient of the ending and starting lines
is our character line, by the formula for the change in $P_j$.
It follows that reversing an edge changes $h_j$ to $-h_j$.
Fixed left translation preserves the edge lines, since the
transition factors for the lifts are unchanged.

The $2^r$ standard charts, indexed by binary sequences $b$, have sections
\begin{equation}\label{eq:pivots}
     m_j=
     \begin{pmatrix}0&1\\-1&0\end{pmatrix}^{b_j}
     \begin{pmatrix}1&0\\x_j&1\end{pmatrix}.
\end{equation}
The two columns $(1,x_j)^t$ and $(x_j,-1)^t$ occur as the
first columns on the two respective charts. At each step
normalize the pivot after fixing the previous lift, giving
regular coordinates by the change-of-lift formulas. Recalling
$\gamma_j(b),L_j(b)$ from Section~\ref{sec:graded}, put
\[
  \xi_j(b)=(2b_j-1)\gamma_j(b),\qquad
  t_b=\prod_j\xi_j(b)=(-1)^r e_b.
\]

The torus $\widehat T$ acts diagonally on this chart with
coordinate weights $\xi_j(b)$ and fibre weights $L_j(b)$ for
the indicated lines. Indeed we have on each index
\begin{equation}\label{eq:walltel}
     \gamma_j=a_j-\sum_{l<j}\ip{a_j^f}{(a_l^f)^\vee} L_l
\end{equation}
by telescoping the reflections. The compensating $\mathbb D$
weight in~\eqref{eq:degrees} to keep the pivot normalized is
zero for $b_j=0$ and $-\sigma_j=\gamma_j$ for $b_j=1$, by
induction in the preceding weights. It multiplies the fibre
with the same sign by our line convention. The other entry of
the column now has the stated coordinate weight, and the second
column stays in the prescribed form.

\subsection{Chow groups and the closed supports}\label{sub:generic14-2}

\sectionopening{In this subsection, we use an affine paving to realize the
classes supported at the identity in Section~\ref{sec:graded} as cycles on
closed galleries.}

We use Chow groups of schemes of finite type over $k$, graded
by dimension over $k$, with coefficients extended to $\C$.
We use the following facts and conventions from the literature.
References are to the chapter \emph{Chow Homology and Chern
Classes} of the Stacks Project \cite{CH}, with tags and chapter
pages.
\begin{itemize}
\item Localization at an open subset, flat pullback of constant
relative dimension and proper pushforward modulo rational
equivalence are Lemmas 19.3 and 20.2--3, tags 02RX, 02S1,
02S2, pp.~31, 33--34.
\item First Chern operations are additive for tensor products,
commute and descend to Chow groups. They compute regular
divisors of the expected dimension and are compatible with these
flat pullbacks and proper pushforwards. See Lemmas 25.2, 25.4,
26.2, 26.4 and 28.1--3, tags 02SP, 02SQ, 02SS, 02SU, 02TH,
02TI, 02TJ, pp.~45--48, 51--52.
\item We use the projective bundle pushforward and basis formulas
and invariance by pullback along a vector bundle, Lemmas 36.1--3,
tags 02TW, 02TX, 02TY, pp.~71--73. Projectivizing lines of a
bundle amounts to projectivizing quotients of its dual.
\item A line bundle section on $X$ cuts a class on $X$ to a
class of one lower dimension on its zero scheme. On an integral
cycle not contained there use the zero scheme on that cycle
with multiplicities. On a cycle contained there take its first
Chern class for the restricted line. The cut respects rational
equivalence and proper pushforward with pulled-back sections.
Pushing the cut back gives the first Chern operation. The cuts
commute with line classes and with other such cuts on their
common support. These are Definition 29.1 and Lemmas 29.4,
29.8, 30.2, 30.4--5, tags 02T8, 02T9, 02TA, 02TO, 0B72, 0B73,
pp.~52--54, 56--57.
\end{itemize}
The dimension hypotheses for the ordinary divisor formulas
below hold because the equations are coordinates on local
vector bundles or projective charts.

On a possibly singular
support we always use the last, supported operation. We can
reduce a closed support in the Chow group since its integral
subvarieties and their rational functions are unchanged.
This convention retains the multiplicities at each cut.

Let $\mathfrak C_U=\{F\in X_U:F_r=F_0\}$.
Use also the support $F_{r+1}=F_1$ in $X_{sU}$.
Both are closed by the coefficient conditions. Write $\deg$ for
degree of the zero-dimensional component.

\begin{prop}\label{prop:gallery}
For each $v\in Z_U(1,d)$ there is a unique class
$z(v)\in\mathrm{CH}_{r-d}(\mathfrak C_U)$ such that for every
polynomial $P$
\begin{equation}\label{eq:gdeg}
       \deg P(h)\cap z(v)=
        \left.\sum_b \frac{P(L(b))v_b}{t_b}\right|_0 .
\end{equation}
The sum on the right is polynomial before evaluation.
These degrees distinguish all classes on the support. The same
claims hold for the support $F_{r+1}=F_1$ in $X_{sU}$ with the
condition on the index being identity endpoint for the suffix
$U$. In particular $(v,sv)$ gives a class there. Multiplication
by $L_j$ on the lattice acts by $h_j$ on classes, and a
positive-degree scalar acts by zero.
\end{prop}

\begin{proof}
First, in $H_U$ the squarefree monomials in $L_j$ form an
$S$-basis. They span since $L_j(L_j-\gamma_j)=0$ and
\eqref{eq:walltel} reduces repeated factors, starting at the
last position. Their number is the rank of the free module.
The functional
\[
                   I_U(f)=\sum_b f_b/t_b
\]
equals $(-1)^r$ times the pairing with $1$ and therefore
takes polynomial values. It extracts the coefficient of the
full squarefree monomial, by degree for the shorter monomials
and evaluation at $b=(1,\ldots,1)$ for the full monomial.

At step $j$ of~\eqref{eq:pivots}, set $x_j=0$ when
$\xi_j(b)$ is a negative real affine root and let $x_j$ vary
otherwise. Given $b_1,\ldots,b_{j-1}$, exactly one choice of $b_j$
allows $x_j$ to vary. The other specifies a point in the fibre.
This gives an affine paving.

Order the indices by the first position at which they differ,
placing the point before the affine line. The initial unions
are closed by induction. Over each stratum at the preceding
stage, adjoin first the closed point section and then the whole
fibre, having already included the full inverse image of the
preceding closed union.
Let $J_b$ be the free positions and $D_b$ the closure of this
piece. In its chart $D_b$ is exactly the coordinate subspace
given by the forced zeros. It misses every higher chart. At the
first position where the indices differ, the other pivot excludes the prescribed point,
and the exclusion persists under closure since the chart is open.

For the endpoint, move each free root parameter to the left
through the Weyl factors up to and including its own. Its root
is $-y_{b,\le j}a_j=\xi_j(b)$, where $y_{b,\le j}$ is the
selected product through step $j$. This follows from Weyl conjugation and the powers of
$t$ in $\rho_a$. Hence the endpoint belongs to
$I\dot y_b I/I$ with $\dot y_b$ the product of the Weyl lifts.

We have $\dot y_b\in I\iff y_b=1$. Indeed $\dot y_b$
acts on weight blocks by a finite Weyl action and integral
powers of $t$. Integrality of the lift and its inverse forces
all these powers to be zero. Since the weights span, the
translation is trivial. Preservation of the height flag in
both directions fixes the regular cocharacter, so the finite
Weyl element is also trivial.
The converse follows from the torus kernel of the lifts.

Thus $\mathfrak C_U$ is exactly the union of the pieces for
$y_b=1$, and contains their closures. For the second support
use the forced choice $0$ and free choice $1$ at the first
step, and use just the suffix to decide the remaining free
positions. Cancel the first lift to apply the same endpoint
proof to the suffix. In both cases localization at the stages
of this filtration shows that the closures in the support
generate its Chow groups. Indeed affine space has just the
top-dimensional generator by vector bundle invariance.
For the rest of the proof let $r$ count all positions in
either construction, with $U$ denoting the whole word.
The chart weights $\xi_j$ always use all choices through step $j$.

We compute the vectors of these closures in the polynomial
lattice using finite-dimensional bundles. Take a basis
$x_1,\ldots,x_e$ of characters of $\widehat T$ and let
\[
   B_N=(\mathbf P^N)^e,\qquad
   S_N=\C[x_1,\ldots,x_e]/(x_1^{N+1},\ldots,x_e^{N+1}),
                 \qquad N>2r .
\]
For any invariant space use the associated family over $B_N$
formed with the product of the bundles of nonzero vectors of the hyperplane
lines, identifying $[p t',m]$ with $[p,t'm]$ for
$t'\in\widehat T$. A character $x_i$ gives the corresponding
hyperplane line. The Chow classes of the base are $S_N$
acting on its fundamental class by the projective bundle
formula and hyperplane intersections.

The family of the tower
is again a projective bundle at each successive stage. Hence
each codimension-$d$ class in it is uniquely of the form
\[
         \sum_J c_J h_J\cap[X_{U,N}],\qquad
      h_J=\prod_{j\in J}h_j,\qquad c_J\in(S_N)_{d-|J|}.
\]
On chart $b$ the family is a vector bundle over $B_N$, and
restriction is given by $h_j=L_j(b)$ since the line is
trivialized with this character. For $d\le r$ all coefficients
lift uniquely in their degrees to $S$. Use this construction
on the class of the family of $D_b$, invariant by the chart
calculation. It gives a vector $v^b=\sum_J c_J L_J$ in
$H_U^{r-|J_b|}$ with
\begin{equation}\label{eq:triang}
        v^b_b=\prod_{j\notin J_b}\xi_j(b),\qquad
                    v^b_c=0\quad(c>b).
\end{equation}
Indeed on its own chart the forced coordinates are successive
regular equations with their character weights, and on each
higher chart the family is empty.

The vector vanishes also at \emph{every} index outside the
required support when $D_b$ belongs to that support. On such
a chart $c$ the origin does not belong to $D_b$. Cut the
restricted class successively by the coordinate zero sections.
The result is zero since the common intersection is empty.
Pushing back after the cuts gives
\[
      \left(\prod_j\xi_j(c)\right)v^b_c=0
                                       \quad\text{in }S_N .
\]
Its degree is at most $2r$, so the identity holds in $S$,
where the product is nonzero. This proves the support claim.

Restrict now to the standard affine chart of $B_N$ with the
hyperplane lines trivialized. Positive base degrees vanish and the family
becomes a product, so by vector bundle invariance the ordinary
class of $D_b$ in $X_U$ has coefficients $c_J(0)$. In the
ordinary tower we have
\[
      h_j\left(h_j+\sum_{l<j}\ip{a_j^f}{(a_l^f)^\vee}h_l\right)
                                  \cap[X_U]=0 .
\]
The second factor is the class of the divisor $F_j=F_{j-1}$, cut out by
$B_j=0$ from~\eqref{eq:raw}--\eqref{eq:degrees}. On this locus
$A_j$ is nonzero and independent of the unipotent lift, so
trivializes the first line.

This proves the relation, which
is the specialization of $L_j(L_j-\gamma_j)=0$. Ordinary
degree extracts the coefficient of the full squarefree
monomial by successive projective bundle pushforward. We have
proved for arbitrary $P$
\begin{equation}\label{eq:piece}
          \deg P(h)\cap[D_b]= I_U(P(L)v^b)(0).
\end{equation}
In particular the choice of $N$ need not depend on $P$.

Finally set
\[
   p_b=\prod_{j\in J_b}
             \begin{cases}
                   L_j & (b_j=1),\\
                   L_j-\gamma_j &(b_j=0).
             \end{cases}
\]
This vanishes at every lower index by the first position where the indices differ
and has value $\prod_{j\in J_b}\xi_j(b)$ at $b$. For the
highest nonzero index $b$ of $v$ we thus have
\[
              I_U(p_b v)=v_b\Big/\prod_{j\notin J_b}\xi_j(b)
                              \in S_{d+|J_b|-r}.
\]
Subtract this polynomial times $v^b$. By~\eqref{eq:triang}
and the support calculation the remainder has smaller highest
index on the same support. Iteration writes $v=\sum_b f_b v^b$.
Then $z(v)=\sum_b f_b(0)[D_b]$ has dimension $r-d$ and
satisfies~\eqref{eq:gdeg} by~\eqref{eq:piece}. Terms with
negative dimension give zero.

Conversely specialize just the base coefficients of $p_b$ to
zero in its expression in the $L_j$ from~\eqref{eq:walltel},
and replace each $L_j$ by $h_j$. Its degree test on every
lower closure is zero and on $D_b$ is one by~\eqref{eq:piece}
and $S$-linearity of $I_U$. A nontrivial linear combination of
the closures is detected at its highest index. Since they
generate inside the support, this proves the asserted detection
and uniqueness. The final two compatibilities follow by
substitution in~\eqref{eq:gdeg}.
\end{proof}

\subsection{Correspondences with equal endpoints}\label{sub:generic14-3}

\sectionopening{In this subsection, we apply Proposition~\ref{prop:gallery}
to two galleries with the same endpoint and compute the restrictions to two
fibres.}

For words $U,V$ put
\[
     E_{U,V}=\{(u,b)\in X_U\times X_V:
                          \operatorname{end}u=\operatorname{end}b\}.
\]
Here the endpoint is the last chamber. Following $b$ forward
and $u$ backward identifies $E_{U,V}$ with
$\mathfrak C_{VU^r}$. Indeed on a chart the two lifts at the
joining point differ by a matrix of $I$. Invert the rank-one
matrix for the last edge of $u$ and apply the change of lift
proved above. Iterate through the reversed path.

This is regular
on each reduced chart, and the constructions agree on overlaps
since they give the same chambers on all closed points. Reading
the last part back from the base gives the regular inverse.
In this argument equality on closed points suffices for maps
from reduced schemes of finite type over $k$ to separated
schemes, by vanishing of the diagonal ideal. In the same way
the locus of common first chamber in $E_{sU,sV}$ identifies
with the support $F_{1+r_U+r_V}=F_1$ in $X_{sVU^r}$, retaining
the first step once.

For $A\in\mathcal M^i(U,V)$ define on $E_{U,V}$
\[
        Z_{U,V}(A)=(-1)^{r_U}z(\mathcal B(A))
                           \in\mathrm{CH}_{r_V-i}(E_{U,V}).
\]
By~\eqref{eq:cycle} this is defined, and
\begin{equation}\label{eq:pairtest}
  \deg P(h^U,h^V)\cap Z_{U,V}(A)
       =\left.\sum_{a,b}P(L(a),L(b))\,\frac{A_{ba}}{t_b}\right|_0.
\end{equation}
Indeed $t_{b,a^r}=(-1)^{r_U}t_b W_a$ on equal endpoints by
the reversal formula, and the signs from the reversed generators
and reversed lines cancel one another. All the closed gallery
tests are obtained this way. Thus the tests distinguish classes
on $E_{U,V}$ itself. Coefficients from $S$ may be used inside
the sum if specialized to zero in the base variables on the
left, by linearity and polynomiality before specialization.

The class $Z_{sU,sV}(1_s\otimes A)$ is pushed from a class
on the common-first-chamber locus. Use the second support
of Proposition~\ref{prop:gallery} with $(v,sv)$, where
$v=(-1)^{r_U}\mathcal B(A)$ on $VU^r$. For initial choice $j$
the denominator is $\xi_1(j)s^j(t_{b,a^r})$ and the numerator
is $s^j(v_{b,a^r})$. Both first lines in the pair tests
evaluate at the same initial choice. After cancellation this gives exactly
\eqref{eq:pairtest} with blocks $A,s(A)$ and the two other
blocks zero. Detection proves the assertion.

We use two fibre computations.
\begin{enumerate}
\item For $G:U\to sV$, intersect $Z_{U,sV}(G)$ with the
condition that the first target chamber equals the base chamber. Under the
identification of this fibre with $E_{U,V}$ the cut equals
$Z_{U,V}(G_0)$, where $G_0$ is the target block indexed by $b_1=0$.
Indeed all the tests on the fibre are supplied by the remaining
edge lines. Test after pushing back, so the cut acts by the
first target class $h_1$. Represent this factor by $L_1-\alpha_s$
in~\eqref{eq:pairtest}. Subtracting the base scalar has no
effect on the specialized polynomial sum. The terms with $b_1=1$
vanish. For $b_1=0$, $-\alpha_s$ cancels the first tangent
factor of $t_{(0,b)}=-\alpha_s t_b$. The result follows from
detection on the fibre.
\item Take the class on the common-first-chamber support just
constructed. Cut its first chamber at any point of that panel
$\mathbf P^1$. Choose a rank-one element $g$ carrying the
base chamber to the point. The resulting class is the translate
of $Z_{U,V}(A)$ by $g$ in the two tails. Indeed after translating
back, all the remaining edge line classes agree with the original ones by the fixed
translation rule. Pushing the cut back amounts to multiplying
by the first source line. Use $L_1-\alpha_s$ again. Only the
terms with initial index zero survive, cancelling the first tangent of
the target and leaving exactly~\eqref{eq:pairtest} for $A$.
\end{enumerate}
Both computations use the pushforward only to determine
degrees against tests that detect the class on the fibre.

\subsection{Frobenius matching and the extra panel}\label{subsec:matching}

\sectionopening{In this subsection, we compare the two paths under Frobenius
and deduce the vanishing of Theorem~\ref{th:loop} for the resulting cycle
operation.}

Use the $Q$-power morphism $\sigma$ of the towers in their
$\mathbf F_Q$-models, base changed to $k$. Fix a word $T$ and
write $E_U=E_{U,UT}$. Put
\[
    Y_U=\{(u,b)\in E_U:\operatorname{pre}_U b=\sigma u\},
\]
where $\operatorname{pre}_U$ retains just the initial segment
of type $U$. We have $Y_\varnothing=\mathfrak C_T$.
Match the chambers of type $U$ in order. After each preceding match,
the next two flags being compared lie in one projective line
bundle. Pull the relative diagonal section, locally the
determinant of the two columns, back to the current support.

The determinants change by units on overlaps by the linear
transition law, so this defines a section of a line bundle.
Its supported cut defines
\[
  \mathcal S_U:\mathrm{CH}_*(E_U)\to
                \mathrm{CH}_{*-r_U}(Y_U),\qquad
  C_U(A)=\mathcal S_U\big(Z_{U,UT}(A)\big)
\]
for $A:U\to UT$. Reductions at intermediate stages are allowed
by proper compatibility applied to the inclusions of reductions.

Let $P_s$ be the first panel and choose $g_c$ over $\mathbf F_Q$
carrying the initial chamber $o$ to $c\in P_s(\mathbf F_Q)$,
taking $g_o=1$. Prepend the step to $c$ on both paths and
translate the tails by $g_c$. This defines $j_c:Y_U\to Y_{sU}$
since $g_c$ commutes with $\sigma$. The choice is a constant
rank-one matrix inserted by $\rho_{\alpha_s}$.

\begin{lemma}\label{lem:panelcut}
For any simple affine $s$ and homogeneous $A:U\to UT$,
\begin{equation}\label{eq:panelcut}
           C_{sU}(1_s\otimes A)
             =\sum_{c\in P_s(\mathbf F_Q)}j_{c*} C_U(A).
\end{equation}
If $G:U\to sUT$ is homogeneous, the $Q+1$ individual classes
$j_{c*} C_U(G_0)$ are equal on $Y_{sU}$.
\end{lemma}
\begin{proof}
Use the common-first-chamber support for $1_s\otimes A$.
On it the first match is the fixed point equation on the
panel, $X^QY-XY^Q=0$. Its $Q+1$ roots are simple, by the
derivative of $x^Q-x$ in either chart. The cut is the sum of
the point cuts from the second fibre computation, since near
each fibre the section differs from the corresponding point
equation by a unit. This statement holds also for components
contained in one of the fibres by the definition of the cut
on such a component. The remaining matches on each fibre
translate those for $U$. Proper compatibility proves
\eqref{eq:panelcut}.

Write $a,b$ for the first source and target chambers on $E_{sU}$.
With $a$ fixed, its fibre is a translate of $E_{U,sUT}$.
Indeed the first target step to $b$ can also start at $a$,
which belongs to the same panel. This and the inverse are
regular by the change-of-lift construction.

Vary $a$ over an
open of $P_s$ containing every rational point and choose a
regular rank-one section taking the prescribed values $g_c$
there. To do this use the affine chart missing a nonrational
point, normalize its column by a linear form and complete to
determinant one. Adjust on the right by upper triangular
matrices. Interpolate the prescribed nonzero diagonal entries
by a polynomial and omit its additional zeros, then interpolate
the upper entries. The resulting section trivializes these
fibres over the open.

In this product take the class of the open times a representative
of $Z_{U,sUT}(G)$ and close its components with their coefficients
in $E_{sU}$. Denote the result by $D_G$. Its fibre cut at $a=c$
is the translate of $Z_{U,sUT}(G)$ with multiplicity one,
by the product description near $c$. Now apply all matches,
cut $a=c$ and push this last cut back to $Y_{sU}$. We get
\[
     c_1(\operatorname{pr}_a^*\mathcal O_{\mathbf P^1}(1))
                              \cap\mathcal S_{sU}(D_G),
\]
independent of $c$. Commute the point cut past the matches,
one at a time.

At each earlier stage its equation is already
defined there, so we are commuting two sections on the same
scheme. No extension of a later matching equation to the
original space is required. At $a=c$ rational the first match
is $b=c$, so the translated step fixes the chamber. By the first fibre
computation this cut gives the translate of $Z_{U,UT}(G_0)$.
The remaining matches give $j_{c*} C_U(G_0)$ upon pushforward.
This proves the equality on the matched support.
\end{proof}

\begin{theorem}\label{th:supported}
Let $F,M,\mathsf P_s,T,R$ be as in
Subsection~\ref{subsec:formaltrace}. Suppose for $r_U\le R$
there are linear maps
$\mathcal A_U:\mathrm{CH}_*(Y_U)\to\Hom_\C(F,M)$ satisfying,
for $r_U<R$ and $c'\in\operatorname{im}\mathcal S_U$,
\begin{equation}\label{eq:arithstep}
 \mathcal A_{sU}(j_{o*}c')=\mathcal A_U(c'),\qquad
 \mathcal A_{sU}\left(\sum_{c\in P_s(\mathbf F_Q)}j_{c*}c'\right)
                      =\mathcal A_U(c')\mathsf P_s .
\end{equation}

Write $T=DD'$, let $a\in Z_T(1,d)$, and for the cocycle
$l(s)=c_s\alpha_s$ of Theorem~\ref{th:high} write
$D=d_1\cdots d_{r_D}$ and put $H_D=\sum_{j\le r_D}c_{d_j}h_j$. Then
\begin{equation}\label{eq:chernzero}
   \mathcal A_\varnothing(H_D^n\cap z(a))
                         (\mathsf P_{s_1}\cdots\mathsf P_{s_u}f)=0
\end{equation}
for $n>L$, $u<R$, arbitrary affine letters in the product
and $f\in\bigcap_{s\ \mathrm{finite}}\ker\mathsf P_s$.
\end{theorem}
\begin{proof}
Take $\tau_U(A)=\mathcal A_U(C_U(A))$. Equations
\eqref{eq:panelcut} and~\eqref{eq:arithstep} give
\eqref{eq:loopstep}. For $G_0$ the individual classes in
Lemma~\ref{lem:panelcut} are equal. Evaluating the sum by both
parts of~\eqref{eq:arithstep} gives~\eqref{eq:loopkill}.
Moreover $\delta$ acts by zero on the ordinary classes by
Proposition~\ref{prop:gallery}. Thus $\tau_U$ vanishes on
$\mathcal N(U,UT)$ when applied to $f$ and $r_U<R$.

We verify the remaining trace identity on the matched support
itself. For $U=u_1\cdots u_{r_U}$ let
$\mathfrak h_U=\sum_j c_{u_j}h_j$ on $X_U$. On $E_U$, use superscripts
$\mathrm{in}$ and $\mathrm{out}$ for pullback by the first
path and by the initial segment of type $U$ of the second path, respectively.
Write $P=D_U\otimes1_T$ as in~\eqref{eq:prefixsave}.
For every homogeneous $A:U\to UT$ the pair tests give
\[
 \begin{aligned}
   Z_{U,UT}(P A)&=\mathfrak h_U^{\mathrm{out}}\cap Z_{U,UT}(A),\\
   Z_{U,UT}(A D_U)&=\mathfrak h_U^{\mathrm{in}}\cap Z_{U,UT}(A).
 \end{aligned}
\]
Indeed for each source or target subexpression the multiplier is exactly the
weighted sum of the corresponding $L_j$, by the cocycle
identity. In~\eqref{eq:pairtest} it thus multiplies the
test polynomial in the appropriate variables. Detection
takes place on $E_U$ before any matching.

Each supported cut in $\mathcal S_U$ commutes with the
Chern operation of a line restricted from $E_U$. On $Y_U$
the initial segment of the target is $\sigma$ of the source. Each edge
line is defined over $\mathbf F_Q$ by its column construction.
Hence its pullback by $\sigma$ is its $Q$th tensor power,
as is seen by raising the transition functions to the
$Q$th power. Thus $\mathfrak h_U^{\mathrm{out}}=Q \mathfrak h_U^{\mathrm{in}}$
on $Y_U$, giving
\begin{equation}\label{eq:prefixmatched}
           C_U(P A)=Q C_U(A D_U).
\end{equation}
This identity precedes the application of $\mathcal A_U$.
In particular if $P A=A D_U$, then $C_U(P A)=0$ since
our Chow groups have complex coefficients and $Q>1$.

We may now repeat the expansion~\eqref{eq:prefixsave}
and the last step of Theorem~\ref{th:loop}. At the empty
word the multiplier $l(y_j)$ on the initial segment of type $D$ acts by
$H_D$ by~\eqref{eq:gdeg}. This proves~\eqref{eq:chernzero}.
\end{proof}

\subsection{Sharpness of the trace exponent}\label{sub:generic14-5}

\sectionopening{In this subsection, we use the rank-one factors of
Example~\ref{ex:idealedge} to show why Theorem~\ref{th:supported} requires
$n>L$.}

\begin{example}\label{ex:traceedge}
For every $m\ge1$ the conclusions of Theorems~\ref{th:loop}
and~\ref{th:supported} can both fail at $n=L=m$. We use
the same $m$ rank-one factors, letters and cocycle as in
Example~\ref{ex:idealedge}. Take $Q$ a prime power and put
\[
   D=s_1\cdots s_m,\qquad D'=D^r,\qquad T=DD',\qquad R=1.
\]
Let
\[
  F=M=\C,\qquad f=1,\qquad u=0,\qquad \mathsf P_{s_i}=Q+1,\qquad \mathsf P_{t_i}=0.
\] Thus $f$
satisfies the sign condition. Write $e$ for the empty word.

\proofstep{Supported operations}
Take $\mathcal A_e$ and $\mathcal A_{s_i}$ to be degree
on zero-cycles, extended by zero on all other dimensions.
Since each $j_c$ preserves degree, this gives both equations
of~\eqref{eq:arithstep} for $s_i$.

For $t_i$ there is a disjoint union after reduction
\[
   (Y_{t_i})_{\rm red}
       =\coprod_{c\in P_{t_i}(\mathbf F_Q)}
                    j_c\big((\mathfrak C_T)_{\rm red}\big).
\]
Indeed the source chamber $a$ and $\sigma a$ in component
$i$ are in a single $t_i$-panel. They lie in a single
$s_i$-panel as well, since the remaining gallery in this factor consists
of two $s_i$ steps. Thus $a=\sigma a$. For a matrix check
move $a$ to the base by a constant $\SL_2$ matrix in that
factor. The other chamber has a constant representative
and a representative in the affine panel of the form
\[
          \begin{pmatrix} A&z^{-1}B\\ zC&D_0\end{pmatrix}
\]
with constant entries, determinant one and loop parameter
$z$.

This follows from the rank-one map for $\delta-\theta$.
The two representatives differ on the right by an integral
Iwahori matrix, forcing $B=0$. The displayed representative
then belongs to the Iwahori. Hence the first chamber ranges
over just the $Q+1$ rational values. On each fibre, deleting
the matching steps and translating the tails by $g_c^{-1}$
is a regular inverse to $j_c$. This proves the decomposition
on reductions, since the supports are of finite type over
$k$ and the finitely many closed fibres contain all closed
points. On these pieces take $\mathcal A_{t_i}$ to be the
degree operation with weights $1$ at $o$ and $-1/Q$ at the
other points. The weights sum to zero, giving the remaining
equations~\eqref{eq:arithstep}.

\proofstep{Cyclicity with one letter}
Set $\tau_U=\mathcal A_U C_U$. The panel cut and
\eqref{eq:arithstep} give~\eqref{eq:loopstep}. We check
the full identity~\eqref{eq:loopcyc} required at $R=1$.
For any simple affine letter $s$ put
\[
  \pi_s:s\to e,\quad (a,b)\mapsto a,\qquad
  \iota_s:e\to s,\quad a\mapsto(\alpha_s a,0).
\]
These maps have degrees zero and one. Together with scalar
identities they generate all the arrows in this range by
composition and linear combination.

Indeed $H_s$ consists
of polynomial pairs congruent modulo $\alpha_s$. An arrow
from $s$ to a distinct letter $t$ has only its $(0,0)$ entry
possibly nonzero by the endpoint condition. Evaluation on $(1,1)$
shows it is a polynomial multiple of $\iota_t\pi_s$.
An endomorphism of $s$ is diagonal, say with entries $a,b$.
The same evaluation gives $b\,1_s+((a-b)/\alpha_s)\iota_s\pi_s$
for that map. The cases involving $e$ follow by the same
condition on the identity endpoint. Scalars of positive degree annihilate the
class by~\eqref{eq:pairtest}, and constants commute.
Cyclicity for a composite follows by moving the two factors
successively, multiplying the corresponding powers of $Q$.

For $\Psi:e\to sT$ the class $Z_{s,sT}(\Psi\pi_s)$
is $Z_{e,sT}(\Psi)$ pushed forward along insertion of
a repeated initial chamber on the source path. Indeed the tests
in~\eqref{eq:pairtest} use only the source index zero, where the first line
restricts trivially, and the target denominator is unchanged.
On this support the matching equation sets the first target chamber equal to $o$.
Proper compatibility and the first fibre computation give
\[
             C_s(\Psi\pi_s)
                 =j_{o*}C_e((\pi_s\otimes1_T)\Psi).
\]
For $\Phi:s\to T$ the class
$Z_{s,sT}((\iota_s\otimes1_T)\Phi)$ is the pushforward
of $-Z_{s,T}(\Phi)$ under insertion of a repeated initial chamber in the target.

The extra numerator is $\alpha_s$, while the denominator
becomes $-\alpha_s t_b$. The match on this support imposes
$\sigma a=o$ on the source, hence gives $Q$ times the
intersection with $a=o$ on the reduced supports. Locally the equation is
raised to the $Q$-th power, multiplying lengths by $Q$
by the filtration by its powers. For a component contained
in $a=o$ this follows from additivity of the first Chern operation.

Intersecting $Z_{s,T}(\Phi)$ with $a=o$ gives a class on $E_{e,T}$ which
is $-Z_{e,T}(\Phi\iota_s)$. To see this, test on the fibre
by the remaining target lines and push back, inserting
$L_1-\alpha_s$ for the source point class in~\eqref{eq:pairtest}.
Only the source index zero remains, with factor $-\alpha_s$ and
unchanged target denominator. Detection on the fibre proves
the assertion. The signs cancel, giving
\[
        C_s((\iota_s\otimes1_T)\Phi)
                         = Q j_{o*} C_e(\Phi\iota_s).
\]
Applying $\mathcal A_s$ in these two calculations gives
the two required cyclic identities by~\eqref{eq:arithstep}.

\proofstep{Value at the threshold}
Write $\alpha_i$ for the root of $s_i$. The class
\[
           a=\prod_{i=1}^m(L_i+L_{2m+1-i}-\alpha_i)
\]
lies in $H_T^m$. For choices $v,w$ at the two occurrences of
$s_i$ the corresponding factor is
$(v+(-1)^v w-1)\alpha_i$. It equals $-\alpha_i$ for $v=w$
and zero otherwise. Hence $a\in Z_T(1,m)$.

Let $J$
index those pairs equal to $11$. Their tangent products
are $-\alpha_i^2$ and the other products are $\alpha_i^2$.
By~\eqref{eq:gdeg},
\[
 \begin{aligned}
      \mathcal A_e(H_D^m\cap z(a))f
       &=\tau_e(a^{(m)})f\\
       &=\left.
          \frac{\displaystyle\sum_{J\subseteq\{1,\ldots,m\}}
             (-1)^{m-|J|}\left(\sum_{i\in J}\alpha_i\right)^m}
               {\displaystyle\prod_{i=1}^m\alpha_i}
                                               \right|_0=m! .
 \end{aligned}
\]
Indeed terms missing an index cancel by toggling that
index. The terms using every index give the factorial
before specialization. This proves both assertions for
the abstract hypotheses, without a claim of sharpness
for any particular arithmetic quotient.
\end{example}

\subsection{Transport to an arithmetic chamber quotient}
\label{subsec:transport}

\sectionopening{In this subsection, we verify the two identities of
Theorem~\ref{th:supported} for chamber sums on a quotient in mixed
characteristic.}

For~\eqref{eq:arithstep} we first take a quotient defined by maps
to the ordinary gallery spaces. A comparison on closed points suffices for the chamber
calculation. To pass to a Chow group we construct morphisms on
the corresponding algebraic families.

Let
\[
       O_U=\{b\in X_{UT}:
       \operatorname{end}(\operatorname{pre}_U b)
                      =\sigma\operatorname{end}(b)\}.
\]
Write $O_U^\circ$ for the same closed support with $T$ replaced
by another order $T^\circ$.
Projection to the second path gives a proper map
$\pi_U:Y_U\to O_U$ and
\[
       d_U(z)=\pi_{U*}\mathcal S_U(z),\qquad
       \pi_{sU}j_c=\bar j_c\pi_U ,
\]
where $\bar j_c$ prepends the step to $c$ and translates the
remaining path. We use actual pushforward, including inseparable
degrees. An element $i$ of the base Iwahori over
$\mathbf F_Q((t))$ acts on the towers by simultaneous left
translation.

The action is algebraic by the changes of lift
above, using finitely many coefficients of the fixed loop
in each calculation. All edge lines are preserved. By
\eqref{eq:pairtest} the action on $\mathrm{CH}_*(E_U)$ is
the identity. Translation commutes with Frobenius and carries
each relative diagonal to itself with its defining ideal.
Proper compatibility at each cut gives
\begin{equation}\label{eq:slicefix}
                       i_*d_U(z)=d_U(z).
\end{equation}
Only the images of the matched classes are asserted to be fixed.

\proofstep{Changing characteristic at bounded radius}
Let $F_0$ be the mixed-characteristic local field with residue
field $\mathbf F_Q$, uniformizer $\vpi$, ring $\OO$ and
Iwahori $I_0$. Use an overring $\Delta$ with the same uniformizer,
residue field $k$, and an automorphism $\sigma$ over $\OO$ lifting
the $Q$-power on $k$. Such a discrete valuation ring is obtained
by taking a tower of unramified extensions \cite{SerLF} through finite fields
of degrees $j!$, adjoining at each stage a root of a
monic lift of the next irreducible residue polynomial.

The new
ring is finite free, complete, and its reduction a field. A
nonzero element has a largest common $\vpi$-power in the
coordinates, after removal of which it is a unit by completeness.
Lift the image of the new root under residue Frobenius as a root
of the polynomial with coefficients transformed by the preceding
automorphism. Successive correction modulo powers of $\vpi$
works uniquely since the derivative is a unit. The resulting
map has an inverse by the same argument for inverse Frobenius.
The union has the required valuation and residue field.

Take $N_0$ with $p\in\vpi^{N_0}\OO$, where $p$ is the residue
characteristic. There is a canonical isomorphism (compare \cite{Del84}, \cite{Kaz86})
\[
          k[t]/t^{N_0}\ \simeq\ \Delta/\vpi^{N_0},
                          \qquad t\longmapsto\vpi .
\]
In the ring on the right, of characteristic $p$, choose the
lift of a coefficient by lifting its unique $Q^a$-th root
arbitrarily and raising the lift to $Q^a\ge N_0$. Nilpotence
gives independence of the lift, and taking powers gives a ring
section. Any section must give this answer. Successive subtraction
of lifted residues gives the asserted expansion and uniqueness.
The construction commutes with $\sigma$ and restricts to the
corresponding comparison over $\mathbf F_Q$.

Write $m'=r_T$ and choose $e_*$ bounding the poles of every
rank-one matrix formula and inverse in the simple steps. This
is a bound before cancellations, available from the integral
divided powers and the two Gaussian charts with unit pivot.
Assume
\begin{equation}\label{eq:mixbound}
                      N_0>2e_*(R+2m').
\end{equation}
Since $p\in\vpi^{N_0}\OO$ forces $N_0\le e(F_0/\Q_p)$, this requires the
absolute ramification index of $F_0$ to be large compared with $R$ and
$m'$. It fails for instance for $F_0=\Q_p$. This is the deeply ramified
regime of Hypothesis~\ref{hyp:deep}, and every use of this transport
below is subject to it.

For paths of length at most $R+2m'$ lift the rank-one columns
compatibly with the coefficient section, completing to determinant
one through a unit entry, and use $\vpi$ in the affine formulas.
This assigns a mixed chamber over $\operatorname{Frac}\Delta$
to every chamber encountered. Equality of chambers is preserved
and reflected. Indeed for lifts of lengths $j,l$ test the
inverse product after clearing $e_*(j+l)$ powers. Reduction
modulo $\vpi^{N_0}$ agrees with the equal-characteristic answer,
hence so do all negative coefficients and the coefficient at
level zero before clearing. These decide integrality and the
reduction flag. This proves independence of choices and also
applies to spliced paths in this range. The construction
commutes with $\sigma$.

For $i_0\in I_0$ factor into root and torus parameters in
the open elimination chart. Lift the truncated parameters
to $\mathbf F_Q[[t]]$, preserving the required divisibilities
and unit conditions. This gives a rational loop $i$ matching
$i_0$ to the specified precision. Then for every chamber $x$
on such a gallery,
\begin{equation}\label{eq:mixi}
             \operatorname{mix}(ix)=i_0\operatorname{mix}(x).
\end{equation}
In fact compare the rewritten path with the one obtained by
multiplying its lifts by $i$. The extra factor and its inverse
introduce no poles, so the same test applies.

At each panel choose
the identity and the $Q$ matrices
$\left(\begin{smallmatrix}a&-1\\1&0\end{smallmatrix}\right)$,
$a\in\mathbf F_Q$. Use lifts of $a$ over $\OO$ agreeing with
the coefficient section to precision $N_0$, and denote the
resulting mixed group elements by $\widetilde g_c$.
They represent the whole panel by the first-column test
or the panel representatives in Section~\ref{sec:sign}.
Prepending the rational step in equal characteristic and
using $\widetilde g_c$ in mixed characteristic commute with
the comparison, by the same inverse product bound.

\proofstep{The quotient of cycle classes with coefficients}
Suppose a subgroup $\Gamma\subset G(F_0)$ acts on
$G(F_0)/I_0$ with finitely many orbits and finite stabilizers. Let
$\rho:\Gamma\to\GL(H_*)$ be any complex representation and
$F$ the space of functions $f$ on chambers with
$f(\gamma x)=\rho(\gamma)f(x)$. No dimension bound on $H_*$
is needed. Fix $T=BA$, $T^\circ=AB$, and put
$a=r_A,\ b=r_B$. For a closed point of $O_U$, let $x_0,\ldots,x_{m'}$
be its final gallery of type $T$ in mixed characteristic. For each $g\in G(F_0)$ form
the path
\begin{equation}\label{eq:rotpath}
    \mathcal P_{g,U}=
     \big( g x_{b+j}\ (0\le j\le a),\
                g\sigma^{-1}x_{j-a}\ (a<j\le m')\big).
\end{equation}
Indeed $x_0=\sigma x_{m'}$. The inverse here acts only on
chambers over the ring with residue field $k$.

Let $M$ be the sum over $g,U$ with $r_U\le R$ of
$\mathrm{CH}_*(O_U)\otimes H_*$ modulo the following linear
relations. Use brackets $[g,U,z,h]$ for the images. For two
morphisms $u:P\to O_U$, $u':P\to O_{U'}$ from the same
reduced projective scheme, impose
\begin{equation}\label{eq:pathrel}
          [g,U,u_*z,h]=
           [g',U',u'_*z,\rho(\gamma)h]
   \quad\text{if }\mathcal P_{g',U'}u'=
                      \gamma\mathcal P_{g,U}u
\end{equation}
on all closed points for a single $\gamma\in\Gamma$.

Take one representative $x$ of each chamber orbit and a lift
$g_x$. With $\Gamma_x$ its stabilizer put
\[
   \mathcal A_U(c')f=\sum_{[x]}
      \frac{[g_x,U,\pi_{U*}c', f(x)]}{|\Gamma_x|}.
\]
\begin{prop}\label{prop:arithstep}
These maps obey~\eqref{eq:arithstep}, with $\mathsf P_s$ the
whole-panel sums on $F$. In particular~\eqref{eq:chernzero}
holds in $M$.
\end{prop}
\begin{proof}
For $c'=\mathcal S_U(z)$ set
$D_x(h)=[g_x,U,d_U(z),h]$ for any chamber $x$ with an arbitrary
lift. If $g_{x'}^{-1}\gamma g_x=i_0\in I_0$, use
\eqref{eq:mixi} with the corresponding loop $i$.

It gives
$\mathcal P_{g_{x'},U} i=\gamma\mathcal P_{g_x,U}$
because the lift commutes with $\sigma$. Equations
\eqref{eq:pathrel} and~\eqref{eq:slicefix} now give
$D_{x'}(\rho(\gamma)h)=D_x(h)$. This includes independence
of the lift for $\gamma=1$. For a prepended step we have
$\mathcal P_{g,sU}\bar j_c=\mathcal P_{g\widetilde g_c,U}$.
Its contribution at $x$ is therefore
$D_{g_x\widetilde g_c I_0}(f(x))$. In particular the unchanged chamber gives
the first identity of~\eqref{eq:arithstep}.

For the second identity sum these expressions over the panel.
We get
\[
 \sum_{[x]}\frac1{|\Gamma_x|}\sum_{y\sim_s x}D_y(f(x))
   =\sum_{[y]}\frac1{|\Gamma_y|}
                          D_y\left(\sum_{x\sim_s y} f(x)\right).
\]
The relation is symmetric and includes $x=y$. The summand
is invariant under simultaneous $\Gamma$-translation.
Grouping at fixed $x$ by $\Gamma_x$-orbits gives each ordered
pair orbit with weight $1/|\Gamma_x\cap\Gamma_y|$ by
orbit-stabilizer. Grouping at $y$ gives the same weight,
proving the equality.
\end{proof}

\subsection{Rotating a chart and keeping the degree}\label{sub:generic14-7}

\sectionopening{In this subsection, we compare the two orders of the gallery
segments in Subsection~\ref{subsec:transport} and account for the inseparable
degrees in the pushforward.}

The following sufficient conditions for mapping $M$ to another
space use just one orientation of arithmetic charts.
Assume for $g\in G(F_0)$ and $r_V\le R+b$ proper morphisms
$\Phi^\circ_{g,V}:O^\circ_V\to X_0$ to a separated scheme of
finite type over $k$. On closed points with final gallery in mixed characteristic $y$
suppose they assign to the path $(g\sigma y_j)_{j=0}^{m'}$
a point depending only on its $\Gamma$-orbit. Suppose further
that the coefficient system on each image has a trivialization
with fibre $H_*$ and that its Chow group with these constant
coefficients maps linearly to a fixed space $M_0$.

We require
compatibility under inclusion and change of trivialization on
closed subvarieties. Thus on an integral subvariety in two
images, transporting a coefficient from one trivialization to
the other gives the same class in $M_0$. The identifications
of fibres along specializations are isomorphisms compatible
with chains of specializations. On closed paths related by
$\gamma\in\Gamma$, the vectors $h$ and $\rho(\gamma)h$ must
represent the same coefficient. Write $\operatorname{lab}$ for
the resulting map to $M_0$. For trivial $\rho$ one may take
the constant coefficient system.

There is a morphism $R_U:O_U\to O^\circ_{UB}$. Apply
$\sigma$ to the gallery of type $UBA$ and append the
original segment of type $B$. The resulting map is regular since
the initial chamber of the original segment of type $BA$ is the
Frobenius image of its final chamber. The new segment of type
$UB$ ends at $\sigma x_b$, and the final chamber is $x_b$.
In mixed characteristic the segment of type $AB$ is given by
\[
       y_j=\sigma x_{b+j}\ (0\le j\le a),\qquad
       y_j=x_{j-a}\ (a<j\le m').
\]
In particular $\Psi_{g,U}=\Phi^\circ_{g,UB}R_U$ gives the path
$\mathcal P_{g,U}$ evaluated after the \emph{second} power of
the $Q$-Frobenius on $O_U$.

On each such reduced $\mathbf F_Q$-defined scheme after base
change, $(\sigma^2)_*$ is invertible on Chow groups over $\C$.
Indeed $\sigma$ is finite by adjoining roots of affine
coordinates, and pushes an integral $l$-fold to $Q^l$ times
its conjugate by the $Q$-power on the coefficients of equations.
The subfield pulled back at its generic point is $K^Q$ in
its function field $K$ as $k$ is perfect. For a purely
transcendental subfield $E$ of transcendence degree $l$ with
$[K:E]$ finite we have
\[
       [K:K^Q]\,[K^Q:E^Q]=[K:E]\,Q^l,\qquad
       [K^Q:E^Q]=[K:E],
\]
using the monomials of separate exponents less than $Q$
for $E/E^Q$. Conjugation permutes integral cycles and
respects principal divisors. The inverse on dimension $l$
therefore uses both $Q^{-2l}$ and inverse conjugation twice.

Under the stated assumptions the rule
\begin{equation}\label{eq:chartdesc}
      [g,U,z,h]\longmapsto
       \operatorname{lab}\big((\Psi_{g,U})_*
                    ((\sigma^2)_*)^{-1}z,h\big)
\end{equation}
descends to $M\to M_0$. To check~\eqref{eq:pathrel}, form the
reduced fibre product over $P$ of the two pullbacks of
$\sigma^2$ by $u,u'$. Its projection $\alpha$ to $P$ is
finite surjective, and it has maps $\beta,\beta'$ with
$\sigma^2\beta=u\alpha$ and $\sigma^2\beta'=u'\alpha$.
Every cycle $z$ on $P$ has a lift $\widetilde z$ with
$\alpha_*\widetilde z=z$. For each integral component choose
one lying over it and divide by the positive generic degree.

Then $((\sigma^2)_*)^{-1}u_*z=\beta_*\widetilde z$, and
likewise on the other side. Now $\Psi_{g,U}\beta$ and
$\Psi_{g',U'}\beta'$ agree at closed points, hence are equal
on the reduced source. On each component their coefficients agree
in the common image by specializing from the generic point to
a closed point, using the injective fibre identifications.
Their pushforwards with coefficients agree. Thus the inverse in
\eqref{eq:rotpath} has never been applied as a morphism to
a nonperfect chart.

This also compares placements from a smaller chart. If
$p:P\to\mathfrak C_T$ is a map from a reduced projective
scheme, and a proper map $\varphi_g:P\to X_0$ with a coefficient trivialization
gives exactly~\eqref{eq:rotpath} for the chambers of $p$
at all closed points, then
\begin{equation}\label{eq:coretransport}
  \operatorname{lab}(\varphi_{g*}z,h)
           =\text{image of }[g,\varnothing,p_*z,h]
                          \text{ under~\eqref{eq:chartdesc}}.
\end{equation}
Use the preceding proof with just one pullback along $\sigma^2$.
The other map on the fibre product is now $\varphi_g\alpha$.
For $T^\circ=DD^r$ the two choices $B=\varnothing$ and
$B=D^r$ give respectively the original and rotated placement.

\subsection{Passage to coherent classes}\label{subsec:K}

\sectionopening{In this subsection, we transfer Theorem~\ref{th:supported} to
coherent sheaves by decomposing the Grothendieck group under Frobenius
pushforward.}

We give one realization of the maps $\operatorname{lab}$
and of the operation on the open part of~\eqref{eq:openpower}.
Take $N=\dim X_0$. The argument also applies on singular
schemes. For a closed support on which the coefficients have
been trivialized, use the complexified Grothendieck group of
coherent sheaves on $X_0$ supported there, tensored with $H_*$. Work
before passing to any quotient respecting inclusions of supports,
changes of trivialization on subvarieties and the specified line twists.
In particular a splitting of that quotient is unnecessary.

Filter by support dimension $\le j$, with pieces $F_{\le j}$.
For a coherent sheaf on such a support its leading class modulo
$F_{\le j-1}$ is the sum of the structure sheaf classes of
the $j$-dimensional irreducible components weighted by generic
length. This is the calculation of \cite[Lemma 23.2, tag 02S9,
pp.~39--40]{CH} before imposing possible further relations.
The argument stays in the support. One takes a composition
series at each generic point and extends each submodule by
taking the kernel of the map to the generic quotient. On a
Noetherian affine the kernel is finitely generated and this
construction commutes with localization.

Each simple quotient
agrees generically with the corresponding structure sheaf.
The common graph on a dense open extends by taking all local
sections of the direct sum lying in the graph on that open.
It is coherent by the same kernel argument, checking the open
on a finite affine cover. Kernels and cokernels of its two
projections are of smaller dimension.

Use the pushforward $\mathfrak F$ by the absolute $p$-power
Frobenius, leaving complex coefficients fixed. It is exact on
coherent sheaves since the map is finite. Locally an algebra of
finite type over $k$ is generated over its $p$-th powers by
the bounded monomials in any finite set of algebra generators,
using perfectness of $k$. This operator fixes underlying points.
On the graded piece of dimension $j$ it acts by $p^j$. Indeed
the generic rank on an integral component is $[K:K^p]=p^j$
by the field calculation above. Consequently
\[
 \prod_{j=0}^N(\mathfrak F-p^j)=0,\qquad
 P_j=\prod_{\substack{0\le i\le N\\ i\ne j}}
               \frac{\mathfrak F-p^i}{p^j-p^i}
\]
give respectively an annihilator and the spectral projections,
by successive filtration lowering and interpolation. Here
$\mathfrak F$ is a covariant operator. The pullback calculation
for smooth ambient spaces in Subsection~\ref{subsec:realize}
uses codimension in its scalar.

For a line $\mathcal L$ its twist $T_{\mathcal L}$ acts by the
identity on the graded pieces by generic lengths, so
$c(\mathcal L)=\log T_{\mathcal L}$ terminates. The relation
$T_{\mathcal L}\mathfrak F=\mathfrak F T_{\mathcal L}^p$ follows by
trivializing the line, since the transition functions
pull back to their $p$-th powers. Taking logarithms gives
$c(\mathcal L)\mathfrak F=p\mathfrak F c(\mathcal L)$.
Consequently $c$ takes index $j$ to index $j-1$, and
\begin{equation}\label{eq:coherentlog}
    P_{j-1}(T_{\mathcal L}-1)\xi=c(\mathcal L)P_j\xi
                           \quad(\xi\in F_{\le j},\ j\ge1)
\end{equation}
by expanding the exponential. Only indices $\le j$ occur in
$F_{\le j}$.

For an integral $j$-fold $V$ with a coefficient trivialization put
\[
      \operatorname{lab}([V],h)=P_j[\OO_V]\otimes h .
\]
For a rational section trivialize $\mathcal L|_V$ in the
function field so the section is represented by $1$. The
two fractional ideals $\mathcal L|_V$ and $\OO_V$ have coherent
intersection. Their quotients by this intersection have
dimension at most $j-1$, and the difference of lengths in
codimension one is the divisor order. Indeed at a local domain
$A$ there write the first ideal as $(g/f)A$ for nonzero
$f,g\in A$. Modulo the common subideal $gA$ the lengths are
those of $A/fA$ and $A/gA$, and their difference is the order
of $f/g$.

Thus by~\eqref{eq:coherentlog}
\[
    \operatorname{lab}(c_1(\mathcal L)\cap [V],h)
                       = c(\mathcal L)\operatorname{lab}([V],h).
\]
For $j=0$ both sides vanish. Taking $\mathcal L$ trivial annihilates
principal divisors, so the rule descends to Chow. It commutes
with inclusion and change of trivialization on smaller supports by
construction. This proves the required coefficient property
in this coherent setting.

Consequently:
\begin{enumerate}
\item All coherent classes on any one support are sums of the
images of cycles by the displayed rule, before introducing coefficients.
Indeed at the top dimension the difference from this expression
has smaller dimension, by the length computation and the fact
that $P_j$ acts by one on the $j$-th graded group. Induct.
\item For a finite map $\varphi:P\to X_0$, coherent
pushforward carries each such cycle image to that of the
properly pushed cycle. It is exact and commutes with absolute
Frobenius pushforward since the two composites coincide.
It preserves support dimension and the required eigenspaces.
For an integral $j$-fold the top generic length is multiplied
by the field degree, and projecting to $P_j$ annihilates the
lower-dimensional error. This proves the claim, locally in
any compatible trivialization. If the ambient dimensions differ, the
two projectors on the source and target agree on the common
indices by their action on eigenspaces.
\end{enumerate}

\begin{cor}\label{cor:open}
Fix the data of Sections~\ref{subsec:transport}--\ref{subsec:K}
on each side, using $T=DD^r$ on side zero and $T=D^r D$
on side one, each of length $2m$. Denote the leading word of
length $m$ on side $i$ by $D_i$. Suppose on that side we have
a reduced projective scheme $P$, a map $p:P\to\mathfrak C_T$
and the charts $\varphi_{g_x}$ of~\eqref{eq:coretransport},
assumed finite. For lines $\mathcal L_0,\mathcal L_1$ on $X_0$
assume on these charts
\[
 c_1(\varphi_{g_x}^*\mathcal L_i)=0,\qquad
 c_1(\varphi_{g_x}^*\mathcal L_{i'})=a_i p^* H_{D_i}
\]
with $a_i$ independent of $x$, using pullback of the lines.

Let $f_i$ be in the span of products of fewer than $R$ panel
sums on finite sign vectors. For any one coherent class $\xi$
on $P$ put
\[
    \zeta_i=\sum_{[x]}\frac1{|\Gamma_x|}
            \big(\varphi_{g_x*}\xi\otimes f_i(x)\big)
\]
using the specified coefficient trivializations. Then $c(\mathcal L_i)\zeta_i=0$
and $c(\mathcal L_{i'})^n\zeta_i=0$ for $n>L$.
\end{cor}
\begin{proof}
By the two consequences it suffices to work with
$\operatorname{lab}(\varphi_{g_x*}\zeta,f_i(x))$ for a
homogeneous Chow class $\zeta$ on $P$. Write $p_*\zeta=z(v)$
for some homogeneous $v$ supported at $1$. This is always
possible since the closures in Proposition~\ref{prop:gallery}
generate and $z(v^b)=[D_b]$. If the push is zero take $v=0$.

Use the Chern rule and the proper projection formula. The first
equality follows immediately. For the second use
\eqref{eq:coretransport} on $(p^*H_{D_i})^n\cap\zeta$, which
pushes under $p$ to $H_{D_i}^n\cap z(v)$. Thus the required
power gives $a_i^n$ times the image of~\eqref{eq:chernzero}.
Apply Proposition~\ref{prop:arithstep}.
\end{proof}

This argument needs the same $\xi$ at the different sites on
one side. It allows any lower filtration terms in that class,
and any finite sum of such constructions. One also obtains
the conclusion when the summands are specified directly by
the images of $[g_x,\varnothing,z(v),f_i(x)]$ for each
homogeneous $v$, provided the line comparisons are verified
after the Frobenius correction.

\proofstep{Line comparison on the ordinary charts}
On a chart $\Phi^\circ_{g,V}$ consider a block of projective
coordinates without common zeros. Suppose its exponents
$e_j$ on the final arithmetic gallery satisfy the following rule.
For two path lifts $(C_j)$ and $(C'_j)$ at closed points with
the same successive chambers, let $d_j$ be the reduction torus
of $\sigma(C_j^{-1}C'_j)$. If
$d_j=d_{j-1}(a_j^f)^\vee(u_j)$, with $a_j$ here the $j$-th
wall of this gallery, suppose each coordinate $F'$ of the second
lift and its counterpart $F$ of the first satisfy
\[
                      (F')^Q=\left(\prod_j u_j^{e_j}\right)F^Q.
\]

The line of the block then pulls back under $\Phi^\circ_{g,V}$
to a line with class $Q\sum_j e_j h_{r_V+j}$. Indeed the
column scalings on overlaps determine factors $z_j$ in the
torus ratios of successive equal-characteristic lifts by
\eqref{eq:degrees}. These ratios agree with the mixed ones
before applying Frobenius, by the level-zero comparison
under~\eqref{eq:mixbound}. The path used in $\Phi^\circ$
already has one Frobenius and $d_j$ has one more, so that
$u_j=z_j^{Q^2}$, indexing $z_j$ along this gallery.
By injectivity of the power on $k$,
$F'=(\prod_j z_j^{Q e_j})F$. Require that the coordinate
representatives in these chosen lifts are regular on the
respective charts. This equality on closed points is then
an equality on the reduced overlaps, proving the line assertion.

Use the preceding rule on $T^\circ=DD^r$, with the total
exponents for the two tensor products $\mathcal L_0,\mathcal L_1$
given by
\[
 e_j=-2c_*Q c_{s_j}\epsilon_J(j),\qquad
 \epsilon_J(j)=
  \begin{cases}1&j\le J,\\Q&j>J,\end{cases}
       \qquad J=2m,\ m,
\]
respectively, for an integer $c_*>0$ clearing denominators.
Here $s_j$ is indexed in the arithmetic word. For the weights
in~\eqref{eq:node} use $2c_s=a_s'$ so the exponents add with
the prescribed multiplicities. Write $H$ and $H'$ for the
sums of $c_s h_j$ in the first and second halves of the
\emph{oriented} word.

For the pulls by $\Psi_{g,\varnothing}$
the line classes are
\[
\begin{array}{c|cc}
     &\mathcal L_0&\mathcal L_1\\\hline
 0&-2c_*Q^3(H+H')&-2c_*Q^3(H+QH')\\
 1&-2c_*Q^2(QH'+H)&-2c_*Q^2(QH'+QH).
\end{array}
\]
Indeed the original splice uses Frobenius on both halves.
The rotated splice uses the Frobenius of the second half
followed by the first half unchanged. A Frobenius edge has
the $Q$-th power of the original line by the transition law.

On any $z(v)$ we may replace $H'$ by $-H$ by~\eqref{eq:gdeg},
since the full multiplier is $l(1)=0$. This holds also after
any number of caps by the same lines. On the corrected cycles
in~\eqref{eq:chartdesc} we use
\[
    H\cap ((\sigma^2)_*)^{-1}z
              = Q^{-2} ((\sigma^2)_*)^{-1}(H\cap z)
\]
and the same for $H'$, by the projection formula. Thus after
correction the near column gives zero and the other column
acts as $a_i H$ with
\[
                a_0=2c_* Q(Q-1),\qquad a_1=2c_*(Q-1).
\]

This proves the same conclusion as Corollary~\ref{cor:open}
directly under the coordinate rule, without imposing line
identities on a formal neighbourhood. By
Subsection~\ref{subsec:realize} we get~\eqref{eq:openpower}
whenever the open classes are the stated images and the
twists there are products of these two lines. Producing the
charts, coefficient trivializations and open identifications in a common model,
and the other comparisons of Hypothesis~\ref{hyp:glue},
is additional work.

\section{The opposite restriction and the order of the Hecke factors}
\label{sec:opposite}

\sectionopening{In this section, we determine the order and normalization of
the Hecke factors in the opposite restriction of Section~\ref{sec:divisors}.}

To compute the second restriction in~\eqref{eq:labels}, we
degenerate a cycle in a product of two finite towers. We must
distinguish the components meeting the arithmetic chart from
those contained in its complement.

\subsection{Two pavings and a chart}\label{sub:generic15-1}

\sectionopening{In this subsection, we use opposite affine pavings to
describe the open subset of the gallery tower of Section~\ref{sec:galleries}
on which the endpoint has a unique representative of the prescribed form.}

Keep the notation of Section~\ref{sec:galleries}. Use the
cocharacter $\lambda(s)$ of $\widehat T$ acting by conjugation
by $\nu(s^{-1})$ and rotation $t\mapsto s^{-M}t$. Here $\nu$
is integral regular dominant, $r_a=\mu_a(\nu)$ are the heights
of the weights of the matrix model and $M$ exceeds all absolute
root heights and all $|r_a-r_b|$. Its exponent on an entry
$t^n E_{ab}$ is $-Mn-r_a+r_b$. It has negative pairing with
positive affine roots. Besides the paving of
Proposition~\ref{prop:gallery}, called positive, use the
negative paving, freeing exactly the parameters for which
$\xi_j$ is a negative real affine root.

The same
forced-point construction and the same triangular tests apply
to either paving of $X_U$. With a binary origin $b$ the
two dimensions are complementary to $r_U$. Endpoints in
the two pieces are respectively of the form
$u^+\dot y_b I$ and $u^-\dot y_b I$ by moving root factors
as in that proof. Here $u^\pm$ are products of root elements
of the indicated sign.

Consider the endpoint chart in which a chamber has the form
$h I$ with $h-1$ consisting only of terms of strictly positive
$\lambda$-exponent. These $h$ form a group, by multiplication
and the inverse formula using minors and determinant one.
They are polynomials in $t^{-1}$, possibly with a nonidentity
unipotent constant term. Their intersection with $I$ is
trivial by the level and height criterion, so $h$ is unique.
In particular $\dot y I$ is in the chart only for $y=1$,
since it is fixed by $\lambda$ and then $h$ must be fixed.
We have $u^-$ in this group and $u^+\in I$. Thus the preimage
of the chart is the union of the negative pieces with endpoint
index $1$, while $\mathfrak C_U$ is the union of the positive
pieces with that index.

We check openness and regularity. Let
$L^b=\bigoplus_a t^{\one_{r_a<r_b}}k[[t]]e_a$ for each weight
index $b$. Their simultaneous stabilizer in the group is $I$.
Indeed apply preservation to $e_b$ for necessity. Conversely
the inequalities on entries preserve every $L^b$ by the
triangle inequality for the exponents, and determinant one
gives equality. The chamber of $g$ is determined by $gL^b$.

On a fixed tower all these lattices lie between
$t^N k[[t]]^n$ and $t^{-N} k[[t]]^n$ for one $N$, from the
step formulas and inverses, with $n$ the matrix size.
Modulo this common lower lattice the subspaces $gL^b$ are
vector bundles. They are spanned by finitely many columns and
shifts, of constant rank since $\det g=1$ fixes the covolume.
This last equality follows by diagonal reduction over
$k[[t]]$, and inverting nonzero minors gives the subbundles
on the reduced charts.

Project $gL^b$ onto $L^b$ modulo the lower lattice by
retaining terms $t^j e_a$ with $Mj+r_a\ge r_b$. This is a
map of vector bundles of equal rank. Its kernel is detected
by intersection of the untruncated lattice with the discarded
subspace. Indeed if the retained part lies in the lower
lattice, subtract that part, which also belongs to $gL^b$.
The discarded subspace is preserved in both directions by
each $u^-$, since all its nonidentity terms strictly decrease
the weight $Mj+r_a$. Thus for $gI=u^-\dot y I$ it suffices
to test $\dot y L^b$.

These lattices are sums of shifted
weight blocks, so absence of kernel means containment in
$L^b$, hence equality by the ranks. Invertibility for all $b$
is therefore exactly the chart condition. The inverse
projections at $e_b$ give $h e_b$ by retaining the discarded
part of the preimage and adding $e_b$. Indeed $h e_b$ has
precisely this form. In particular $h$ varies regularly.
All chamber equalities used below can be tested in the
resulting bounded Grassmannians. The same construction
applies after any fixed finite list of translations by
enlarging $N$.

For $v\in H_U$ denote by $\bar v(h)$ the squarefree expansion
with base coefficients specialized at zero and $L_j$ replaced
by the line classes $h_j$.
\begin{lemma}\label{lem:invsupp}
For every closed $\widehat T$-stable locus $Z\subset X_U$,
a class from $Z$ of codimension $d$ in $X_U$ has a representative
$v\in H_U^d$ vanishing at the binary origins outside $Z$,
in the sense that its ambient image is $\bar v(h)\cap[X_U]$
and all its polynomial degrees are given by~\eqref{eq:gdeg}.
\end{lemma}
\begin{proof}
Replace an integral subvariety by the limit of a one-parameter
translate.

Take the closure of the family over $\mathbf P^1$
in $Z\times\mathbf P^1$ and push the divisor of $s/(s-1)$.
The fibre at $1$ is the initial subvariety with multiplicity
one. The cycle at zero is invariant under the cocharacter
since the action on the family covers multiplication of the
parameter. Its components are individually invariant since
the torus is connected. Repeat for a basis of cocharacters.
Earlier invariances persist by commutation. For each invariant
component apply the finite bundle calculation of
Proposition~\ref{prop:gallery} to its associated family over
$B_N$, $N>2r_U$. The vanishing argument by all the coordinate
cuts on a chart with excluded origin applies unchanged. So
does restriction to the affine cell of the base, proving the
assertions.
\end{proof}

\subsection{Tests at a twisted tower}\label{sub:generic15-2}

\sectionopening{In this subsection, we describe the linear functionals on
middle-dimensional cycles which vanish on the boundary, using the pairing in
Section~\ref{sec:graded}.}

Fix a word $D$ of length $m$ and put $E=D^r$, $T=DE$,
$T'=ED$. The reference side $i$ uses $T$ and the opposite
side $j=1-i$ uses $T'$. Throughout, $q_0=1$
and $q_1=Q$, whichever side is the reference side. Write
$\sigma_i,\sigma_j$ for the associated powers on coefficients.
Define
\[
     B_i=X_D\times_{\sigma_i,X_D} X_T,\qquad
     f_i:B_i\to X_T ,
\]
using the projection to the first $m$ steps from $X_T$ and the second projection
for $f_i$. In this section $f_i$ is a morphism. Write $C_i$
for the reduced inverse image of $\mathfrak C_T$ and $B_i^\circ$ for
the inverse image of the open endpoint chart. Use the same
conventions with $D,E$ exchanged for $B_j$.

On binary charts the morphism $f_i$ raises the initial $m$
coordinates to their $q_i$-th powers and preserves the remaining
coordinates. Thus $B_i$ is smooth projective, and $f_i$ is
finite flat of degree $q_i^m$ by the monomial basis. It is
universally bijective, since a power of the characteristic
gives a bijection over every algebraically closed extension.
Pushforward on Chow with complex coefficients is an isomorphism,
also after base change to a closed support. Indeed flat pullback
then pushforward multiplies by the degree, by generic length
times residue degree. Since the integral supports correspond
bijectively the other composite has the same value on cycles.
Here the scheme inverse image is used for flat pullback, taking
the multiplicities before reducing a support.

\begin{lemma}\label{lem:probe}
If a linear functional $\Pi$ on $\mathrm{CH}_m(B_i)$ vanishes
on classes from the complement of $B_i^\circ$, there is an
ordinary degree-zero endomorphism $B$ on $D$ such that
\begin{equation}\label{eq:probe}
          \Pi(z)=\deg\bar\Psi(h)\cap f_{i*}z,\qquad
                       \Psi=\mathcal B(B^\dagger).
\end{equation}
\end{lemma}
\begin{proof}
Transport by $f_{i*}$. For either paving of $X_T$ the closures
of dimension $m$ form a basis, dual to polynomial tests up to
a triangular matrix with diagonal one by the proof of
Proposition~\ref{prop:gallery}. There are $\binom{2m}m$ such
closures since the free positions determine the binary sequence. The
intersection pairing between middle-dimensional polynomial
classes is perfect by that same triangular calculation and
the squarefree basis.

Let $b_0$ count indices of dimension $m$ with endpoint $1$,
the same for the two pavings by complementary dimensions.
There are $\binom{2m}m-b_0$ independent boundary classes from
the negative closures with other endpoints. On the other hand
the $b_0$ positive closures with endpoint $1$ give independent
tests vanishing on all boundary classes. Indeed use
Lemma~\ref{lem:invsupp} for the closed boundary. The two
representing vectors are disjoint on binary origins, so that
the degree calculation gives zero. These tests therefore span
the annihilator of the boundary. Their linear combination has
a vector $\Psi\in Z_T(1,m)$. Apply~\eqref{eq:cycle} and the
adjoint involution to get~\eqref{eq:probe}.
\end{proof}

In particular take any closed subvariety $Y\subset C_i$
and define
\begin{equation}\label{eq:eulertest}
   \Pi_Y(z)=\sum_{l\ge0}(-1)^l\,
            \chi\big(Y,\operatorname{Tor}^{B_i}_l
                            (\OO_Y,\mathfrak p_m(z))\big),
     \qquad \mathfrak p_m([V])=P_m[\OO_V]
\end{equation}
with $P_m$ as in Subsection~\ref{subsec:K}. The Tor expression
means its additive extension in the alternating sum. It is
finite since on the affine space charts the diagonal has a
Koszul resolution of length $2m$ by coordinate differences.

The resolution is flat over each coordinate ring and the
diagonal is free over each. Tensoring first with one module
therefore preserves exactness and gives a free resolution
over the other ring, possibly of infinite rank. Tensoring
with the other module computes Tor. The Tor sheaves are
coherent by local finite presentations and successive finite
syzygies over Noetherian rings.
Euler characteristic is finite and additive on this projective
support. Use \cite[Lemmas 2.2 and 16.3, tags 01XB and 02O4,
pp.~2--3 and 43]{COH} for affine vanishing and finite-dimensional
cohomology over the field. The finite affine cover has affine
intersections by separatedness, giving vanishing in high
degrees by induction with the two-open exact sequence.
A cycle from the boundary has $\mathfrak p_m$ supported there
and all its Tor sheaves against $Y$ vanish. Thus
Lemma~\ref{lem:probe} applies.

For $q_i=1$ let $Y$ consist of a $D$-gallery and its exact
reversal. For this test one can take
\begin{equation}\label{eq:retrace}
                         B=(-1)^m1_D .
\end{equation}
Indeed the diagonal in $E_{D,D}$ gives $Z_{D,D}(1_D)$ by
\eqref{eq:pairtest}, since the two sets of lines on the
diagonal coincide and $I_D$ computes ordinary degree.
Reversal thus gives the cycle vector $(-1)^m\mathcal B(1_D)$.
It remains to verify that~\eqref{eq:eulertest} computes this
ordinary intersection. The whole tower has
$P_{2m}[\OO_{X_T}]$ equal to $[\OO_{X_T}]$ modulo smaller
support.

Every $m$-cycle image $\mathfrak p_m(z)$ is the
ordinary degree-$m$ polynomial representing $z$, evaluated
in the corresponding logarithms of twists on
$P_{2m}[\OO_{X_T}]$, by the Chern rule of
Subsection~\ref{subsec:K}. The squarefree description gives such
a polynomial.
In the alternating restriction to $Y$ the result of applying
these logarithms is to apply the restricted logarithms to the
alternating restriction. The latter takes $P_{2m}[\OO_{X_T}]$
to $[\OO_Y]$ modulo smaller support. In fact the alternating
rank of restriction at the generic point of $Y$ is the rank
on the ambient tower. Over that local ring resolve a finite
module minimally by choosing minimal generators at each step.

The differentials vanish after reduction to the residue field,
so the Tor bound and Nakayama's lemma terminate the resolution.
Its alternating free rank can equally well be computed at the
ambient generic point. This proves the assertion. The $m$
logarithms annihilate the smaller-dimensional error. They give the
point class combination of the ordinary intersection by the
Chern rule on $Y$, whose Euler characteristic is its degree.
This proves~\eqref{eq:retrace}.

\subsection{A trace at one endpoint}\label{subsec:rotdeg}

\sectionopening{In this subsection, we express the contribution at one Weyl
group element as a graded trace of the type considered in
Subsection~\ref{subsec:chamber}.}

Fix a word $U$ and two $m$-dimensional classes
$\alpha,\beta$ on $X_{UT}$. In the grading calculation put
$\mu,\nu$ for their representing vectors \emph{divided by}
the tangent products, as in~\eqref{eq:gdeg}. Index an entry by
$(a,b^r,c)$ where $a$ is on $U$ and $b,c$ are on $E$.
Suppose for a specified affine Weyl element $y$ that
\begin{align}
    \mu_{a,b^r,c}\ne0&\ \Longrightarrow\
                  y_a y_b^{-1}=y,\quad y_a=1,\label{eq:muw}\\
    \nu_{a,b^r,c}\ne0&\ \Longrightarrow\
                  y_a y_b^{-1}=y,\quad y y_c\ne1.\label{eq:nuw}
\end{align}
Use $h_{\rm mid},h_{\rm end}$ for the lines on the two parts
$D,E$ of the final segment $T$.

Suppose $x$ is a degree-zero endomorphism
on $E$ and for every polynomial $P$ on the $ED$ list,
\begin{equation}\label{eq:sumtest}
  \deg P(Q h_{\rm end},h_{\rm mid})\cap(\alpha+\beta)
          =\deg P(h)\cap z(\mathcal B(x))\quad\text{on }X_{T'}.
\end{equation}
There is no factor $(-1)^m$ in the cycle on the right.

\begin{lemma}\label{lem:rotdeg}
For $B$ and $\Psi$ as in~\eqref{eq:probe},
\begin{equation}\label{eq:rotdeg}
  \deg\bar\Psi(h_{\rm mid},h_{\rm end})\cap\alpha
          =Q^{-m}\chi_{E,y^{-1}}(x B^\vee).
\end{equation}
\end{lemma}
\begin{proof}
Write $A=B^\vee$. By the reversal and cycle formulas,
\[
       A_{bc}=y_b(B^\dagger_{b^r,c^r}),\qquad
       \Psi_{b^r,c}=y_b^{-1}(A_{bc} e_c).
\]
Indeed $W_{c^r}=y_c^{-1}(e_c)$, and the nonzero entries have
$y_c=y_b$. For each index in~\eqref{eq:muw} or~\eqref{eq:nuw}
the negatives of the reversed middle lines have values
$y(L(b))$, and the end lines have values $y(L(c))$. This is
the reversal rule with the action of the initial product $y_a$ and
the relation $y_a y_b^{-1}=y$.

Take $v\in H_E^d$ and $\zeta\in H_E^e$. It follows that
\begin{equation}\label{eq:tensorrot}
  \left.\sum_{a,b,c} y^{-1}
    \big(\mu_{a,b^r,c}+\nu_{a,b^r,c}\big)v_b\zeta_c\right|_0
               =Q^{-e}\left.(\zeta,xv)_E\right|_0 .
\end{equation}
To see this first use monomials in the two lists of lines.
Apply $y^{-1}$ to the polynomial sum for their degrees on
$\alpha+\beta$. It preserves evaluation at the origin.
Use~\eqref{eq:sumtest}, dividing the first test on $ED$
by $Q^e$. At the index $(c,b^r)$ of $ED$ the contribution from
$\mathcal B(x)$ has weight
$x_{cb}W_b/(e_c W_b)=x_{cb}/e_c$ when nonzero, and the
negatives of its reversed $D$ lines give $L(b)$.
This is exactly the pairing on the right.
The calculation proves polynomiality on the left. Squarefree
expansions extend it to all $v,\zeta$ as claimed, since each
term with a coefficient of positive base degree multiplies
a polynomial sum and specializes to zero on both sides.

Use the projected basis and dual representatives $p_l,c_l$
of~\eqref{eq:chtrace} for $E$ at $y^{-1}$. Take
$v=A p_l$, $\zeta=c_l$ in~\eqref{eq:tensorrot}, then sum over
$l$. All the $\nu$ terms vanish since $c_l$ is supported at
$y^{-1}$. On the $\mu$ terms $y_b=y^{-1}$, so
\[
                \sum_l(Ap_l)_b c_l(c)=A_{bc} e_c
\]
by~\eqref{eq:chtrace} and equality of endpoints. Apply $y$
back to the resulting polynomial sum. Its evaluation is
unchanged and the summand is now $\mu_{a,b^r,c}\Psi_{b^r,c}$,
which evaluates the suffix test since $y_a=1$. The right side
of~\eqref{eq:tensorrot} gives
\[
       \sum_l Q^{d_l-m}\big((c_l,xA p_l)_E\big)(0)
                              = Q^{-m}\chi_{E,y^{-1}}(xA).
\]
This proves the lemma. The origin need never be substituted
into individual rational matrix entries.
\end{proof}

\subsection{The two pieces of a degenerating cycle}\label{sub:generic15-4}

\sectionopening{In this subsection, we separate the components of the
limiting divisor according to their final chambers and apply
Lemma~\ref{lem:rotdeg} to the components meeting the open chart.}

Choose a chamber $g I$ over $\mathbf F_Q((t))$ reached by
a fixed $D$-gallery $r$ over that field from the base. Write
$y$ for its position, so $gI=u^+\dot y I$ by the positive
paving. Take a closed point of $C_j$ for the opposite word.
It can be written as a pair
\[
          v\in X_E,\quad d\in X_E,\qquad
        \operatorname{end}d=\sigma_j\operatorname{end}v
\]
with image $(\sigma_j v,d^r)$ in $X_{T'}$ under $f_j$.
Here reversal of a path reads its actual chambers in the
opposite order. If $H=g\operatorname{end}v$, the four blocks
of the morphism
\begin{equation}\label{eq:four}
    S:C_j\longrightarrow X_{TT},\qquad
         S(v,d)=(r,\ g\sigma v,\ g\sigma_i d^r,\ gv)
\end{equation}
end at $gI,\sigma H,gI,H$ in order.

This uses the rationality
of $g$. On the reduced source regularity follows by splicing
through the equal chambers. Lines on the third block pull
back to $q_i$ times the final $D$ line classes of $f_j$.
The fourth block line classes multiplied by $Q$ pull back to
$q_i$ times the first $E$ line classes of $f_j$, since
$q_iq_j=Q$.

For an integral $m$-fold $Y\subset C_j$ take the
scheme-theoretic closure of the graph
\[
    (v,d,s)\longmapsto
             \big((v,d),\lambda(s)^{-q_i} S(v,d),s\big)
                \quad(s\ne0)
\]
in $Y\times X_{TT}\times\mathbf A^1$. Take the Cartier divisor
of $s$ at zero, with all its scheme multiplicities, separating
its components according as the final chamber at the generic
point does or does not belong to the endpoint chart.
Call the respective pushes to $X_{TT}$ $L_Y^+$ and $L_Y^-$.
Their sum is rationally equivalent to $S_*[Y]$ by
compactifying the parameter and pushing the divisor of
$s/(s-1)$. This holds also when the original image has
smaller dimension.

On the special divisor the third endpoint is $\dot y I$,
since $\lambda(s)^{-q_i}$ contracts $u^+$ and fixes the Weyl
chamber. On a component of the first kind the second endpoint
is $o$. Indeed write $h'$ for the regular representative of
the moved last chamber on the open chart. At $s\ne0$ the
second endpoint is represented there by
\[
                \lambda(s)^{q_i(Q-1)}(\sigma h').
\]
This follows by moving $\sigma$ past $\lambda(s)^{-q_i}$.
Each entry of $h'-1$ has strictly positive exponent, preserved
by taking the $Q$-power of coefficients, so the expression
extends to the identity at zero. The equality of chambers
extends on this open by the bounded lattice description.
Equality to $o$ is closed and persists on the whole component.
Components of the second kind are contained in the closed
complement at the last endpoint.

Let $z'=\sum n_Y[Y]$ be an $m$-cycle on $C_j$ with
$f_{j*}z'=z(\mathcal B(x))$. Such a class exists by flat
pullback divided by $q_j^m$. Put $U=T$ and take
\[
        \alpha=q_i^{-m}\sum_Y n_Y L_Y^+,\qquad
        \beta =q_i^{-m}\sum_Y n_Y L_Y^- .
\]
The three endpoint constraints are closed and torus-invariant,
so Lemma~\ref{lem:invsupp} supplies vectors satisfying
\eqref{eq:muw} and~\eqref{eq:nuw}. Indeed at a binary origin
the endpoint after the first three blocks is $y_a y_b^{-1}$
and after all four it is $y_a y_b^{-1}y_c$.
The class sum satisfies~\eqref{eq:sumtest} by~\eqref{eq:four}
and the projection formula. Only degree $m$ matters, and
$q_i^{-m}$ cancels the $m$ factors of $q_i$ in the line
comparison.

On the components of the first kind, the chamber
at the end of the first copy of $T$ is $o$. Forgetting this
copy defines a morphism to $X_T$ by splicing. Its edge lines
are those of the second copy. Lemma~\ref{lem:rotdeg} now gives
\begin{equation}\label{eq:opdegree}
    \deg\bar\Psi(h)\cap\sum_Y n_Y\operatorname{drop}_*L_Y^+
                =q_j^{-m}\chi_{E,y^{-1}}(x B^\vee)
\end{equation}
since $q_i^m Q^{-m}=q_j^{-m}$. The second kind of component
entered the total graph identity. Its omission on the left
of~\eqref{eq:opdegree} is justified by the projected basis
calculation.

\subsection{The scalar and the chamber sum}\label{sub:generic15-5}

\sectionopening{In this subsection, we sum the traces of
Lemma~\ref{lem:rotdeg} over the reachable chambers and determine the two
scalar factors in~\eqref{eq:labels}.}

Suppose now $D$ is reduced for $w$ and $x=x_w^\vee$.
Write $x_w B x_w=b(B)x_w$. Then
$x B^\vee x=b(B)x$, so the trace in~\eqref{eq:opdegree}
equals $b(B)\chi_{E,y^{-1}}(x)$ by degree-zero cyclicity.
For any chamber $u$ and coefficient function $f$ on arithmetic
chambers, sum the right sides over the chambers $v$ at
position $y=d(u,v)$, over all reachable $y$, weighting by
$f(v)$. Reachability means that a gallery of type $D$ from
$u$ ends at $v$. In this sum one uses one term per chamber,
independently of the path chosen to reach it.
A nonzero trace implies there is a subexpression of $E$ of
endpoint $y^{-1}$. Reversing gives a subexpression of $D$
of endpoint $y$.

This reaches a Weyl lift via crossings and
stays, hence every chamber of that position by translation
by the initial Iwahori. It also gives the required gallery
over $\mathbf F_Q((t))$ for the calculation of that term.
The finite sum is therefore the full sum in~\eqref{eq:rotated},
namely
\begin{equation}\label{eq:opch}
  q_j^{-m}\sum_v\chi_{E,d(u,v)^{-1}}(x B^\vee) f(v)
                =b(B)q_j^{-m}Q^{m/2}(C_w f)(u).
\end{equation}

Here $b(B)$ depends only on the functional $\Pi$. In fact if
the test is zero then $\bar\Psi$ gives the zero class by
perfectness, so $\Psi\in\mathfrak m H_T$. A qualification is
needed in using this vanishing, since an arbitrary expansion
in the base variables need not retain a support condition.
Instead apply~\eqref{eq:opdegree} at $y=w$ with the all-crossing
gallery. Its left side is zero by the vanishing of
$\bar\Psi$, and $\chi_{E,w^{-1}}(x)$ is nonzero. There is
just one top index and the projector is the identity there.
Thus $b(B)=0$. Linearity follows from the corner identity.

In particular on the space of functionals in
Lemma~\ref{lem:probe}, $b$ is evaluation at some class modulo
boundary classes, by finite-dimensional duality. Denote that
class by $p_i^{\rm cyc}$ on the twisted tower.
Equivalently apply $f_{i*}^{-1}$ to the pushforward under $\operatorname{drop}$ at
$y=w$ divided by $q_j^{-m}\chi_{E,w^{-1}}(x)$ to represent it. The test
\eqref{eq:retrace} takes value $(-1)^m$ on this class at
$q_i=1$.

Consequently, suppose that for each reachable chamber the two
arithmetic restrictions, in the chosen trivializations at the
reference sites, are the pushforwards under $\operatorname{drop}$.
If the tests detect the local specialization, their values are given by
\eqref{eq:opch}. More explicitly, for opposite functions
related by $C_w f_j=\sqrt t f_i$ the coefficient alongside
$p_i^{\rm cyc}$ is $b_i f_i$ with
\[
            b_i=q_j^{-m}Q^{m/2}\sqrt t,\qquad b_0 b_1=t .
\]
For the second orientation interchange $D,E$ and use the dual
projector, noting $C_{w^{-1}}=C_w^*$.

If the chambers are
taken modulo a free $\Gamma$-action and a representative $v$
is replaced by $\gamma v$, its coefficient is
$\rho(\gamma)f_j(v)$. This is exactly the required coefficient
in the trivialization at the reference site when the two paths
are identified by $\gamma$ and the change of coefficients in Subsection~\ref{subsec:transport}
holds. The comparison requires counting each reachable chamber
once, including any repetitions of its orbit. The chamber
calculation alone does not establish this correspondence of
special divisors, their coefficients or their multiplicities.

\section{The local classes and the first derivatives of the twists}\label{sec:localclasses}
\label{sec:localK}

\sectionopening{In this section, we use the graded calculation of
Section~\ref{sec:graded} to decompose an equivariant coherent class according
to the heights of the endpoints.}

The identification of $p_i$ in Definition~\ref{def:lift} with the
functional of Section~\ref{sec:opposite} is local to one word and one side. The construction
of a common arithmetic space on which the classes at all sites
arise by restriction is a separate problem.

Continue with the notation of Section~\ref{sec:opposite},
where $D$ is reduced for the reference element $w$. On
the opposite side exchange the two reduced words and use
$x_w^\vee$ for the projector. Let $l(s)=c_s\alpha_s$ be as
in Theorem~\ref{th:high}, with $c_s$ integral. Use
\[
      \psi(\gamma+k\delta)=\gamma(\nu)+Mk,\qquad
      r(y)=\psi(l(y)),\qquad H(y)=2r(y)
\]
with $M,\nu$ as in Section~\ref{sec:opposite}, so $\lambda$
pairs with a character by $-\psi$. The choices
in~\eqref{eq:symheight} fit this convention after replacing
$\nu$ by $D_*\nu$ and $M$ by $M_*$, or using the indicated
rescaling in the progression case. More generally any such
regular integral evaluation with $\psi$ positive on all
positive real roots works in the lattice calculation.
We assume $c_s>0$ for the moment application.

Act on $B_i$ by $\mathbf G_m$ using $\lambda(s)$ on its
$D$ coordinate and $\lambda(s)^{q_i}$ on its $T$ coordinate.
This preserves the fibre product since the coefficient power
on $X_D$ intertwines the two actions. Write $t$ for the
character $s\mapsto s$ in this section, $\tau=t^{-1}$,
$\Lambda=\C[t,t^{-1}]$ and $Z=\tau-1$. Use complexified
equivariant coherent Grothendieck groups, where a character
acts by tensoring with its one-dimensional representation.
Define
\[
   K_i=G_0^{\mathbf G_m}(B_i^\circ),\qquad
   M_j=f_i^*\mathcal O_j(1),\qquad
   \mathcal L=\bigotimes_{j\le m} M_j^{\,c_{s_j}} .
\]
Here $\mathcal O_j(1)$ is the edge line on the ordinary tower,
and $L_i$ denotes twisting by $\mathcal L$. At a binary origin
the weights of $M_j$ are $-q_i\psi(L_j)$. At an origin
$(a,b^r)$ in the open, so $y_a=y_b$, the fibre of $\mathcal L$
has character $\tau^{q_i r(y_a)}$, by telescoping $l$.

\begin{theorem}\label{th:localK}
The module $K_i$ is free of finite rank over $\Lambda$.
There are $X_i\in K_i$, $p_i\in K_i/ZK_i$ and a decomposition
over the finitely many values $u=r(y_a)$,
\begin{equation}\label{eq:actuallift}
     X_i=\sum_u X_{iu},\qquad
     L_i X_{iu}=\tau^{q_i u}X_{iu},\qquad
     \overline X_{iu}=\mu_i(\{u\})p_i
\end{equation}
with $\mu_i$ as in~\eqref{eq:profile}. The sum $X_i$ is the
restriction of a finite linear combination of character shifts
of structure sheaves of integral invariant subvarieties of the
core $C_i$. Its ordinary class in dimension $m$ will be given
in~\eqref{eq:topcore}. Euler characteristics of alternating Tor
restrictions to closed subvarieties of $C_i$ distinguish the
classes in $K_i/ZK_i$.

The projected functionals $\Pi_Y^*$,
which agree with these Euler pairings on the pure
class $p_i$ by~\eqref{eq:smpure}, take the value $b(B)$ on $p_i$ for the
corresponding functionals~\eqref{eq:probe}, using the smooth projection
specified below. In particular the retracing test on side zero has
value $(-1)^m$.
\end{theorem}

\subsection{Freeness and detection}\label{sub:generic16-1}

\sectionopening{In this subsection, we use the two pavings of
Section~\ref{sec:opposite} to obtain bases of the equivariant Grothendieck
groups and a nondegenerate system of Euler pairings.}

On $B_i$ pull back the two pavings of $X_T$, reducing the
pieces. In binary charts these are the same free or forced
coordinate choices, since raising an entry to $q_i$ preserves
its zero locus. Tangent weights on the first half of the
chart are the values of $-\psi$ on the $\xi_j$, and on the
second half they have the extra factor $q_i$. Thus no tangent
weight vanishes.

A positive piece has strictly negative
coordinate weights, a negative piece strictly positive ones.
The positive pieces of endpoint $1$ give the core, the
negative ones of endpoint $1$ the open. Order the origins
as in the positive paving, so the order for the negative
paving is reversed. In particular the opposite closure
at a fixed index only contains origins weakly above it.

The structure sheaves of the closures in either paving
generate the full equivariant group over $\Lambda$. The
negative closures in the open similarly generate $K_i$.
Indeed, a linearized coherent sheaf on a cell
is a finite graded module over the coordinate polynomial ring,
by taking coefficients of the Laurent coaction. All variables
have weights of the same strict sign. Reverse grading if
necessary so they have positive degrees.

Lift a homogeneous
basis modulo the ideal of variables to get generators by
induction from the lowest degree, and continue on the kernels.
This gives a graded free resolution, finite since the
differentials vanish on reduction to the origin. Indeed the
ranks are dimensions of Tor with the residue field, computed
also by the Koszul resolution on the variables, of length
the number of variables. The two computations agree by taking
homology in the two orders on the tensor product of the
resolutions.

For a closed stage with last open cell, extend the free
surjection on that cell from a sum of shifts of its closure
sheaf. Specifically take the graph on the cell and the
subsheaf in the direct sum with the given sheaf consisting
of sections lying in the graph on that cell. It is coherent
as in Subsection~\ref{subsec:K}, and equivariant since the graph
is invariant and the closure operation commutes with flat
pullback by the projection from the group product. For the
latter assertion the kernel describing the graph commutes
with flat tensor by the finite affine equalizer computation
on the open.

The action map differs from the projection by
an isomorphism. Projection of this graph closure to the
extended free sheaf has kernel and cokernel supported on
the preceding closed stage. Projection to the given sheaf
has cokernel supported there and kernel restricting to
the first syzygy. Sheaves supported on the preceding stage
reduce to sheaves on that stage by a filtration by powers
of its ideal. Induct on resolution length on the cell and
on the stages to get generation.

At each origin take the alternating derived fibre with
characters retained, by the Koszul resolution of that point
on the ambient chart. This is additive and equals the actual
fibre on bundles. For either paving the matrix of the
restrictions is triangular. At its own origin the closure
is cut by the forced coordinates. Its diagonal value is
the product of $1-t^a$ over their conormal weights $a$, by
the Koszul complex. All are nonzero.

This proves independence
over $\Lambda$ and injectivity of restriction to all the
origins, both on the full tower and on the open. Moreover
an equivariant class on the full tower vanishing at every
origin outside the core is a linear combination over $\Lambda$
of the positive closure sheaves in the core. In the positive
basis these sheaves vanish at the other origins, and the
remaining principal submatrix is triangular with nonzero
diagonal.

After forgetting the action the full positive and negative
closure bases pair by alternating Tor Euler numbers in a
triangular matrix with diagonal one. Indeed the positive
closure at $b$ contains only origins $\le b$ and the negative
closure at $a$ only origins $\ge a$. A nonempty closed
invariant intersection has an origin, since the orbit of a
point has a limit at zero by projectivity, and the only fixed
points are the origins by the chart weights.

At $a=b$ the
two closures in that chart are complementary coordinate
subspaces, so their intersection there is precisely a reduced
point with no higher Tor. Any remaining part would be a closed
invariant set disjoint from the only possible fixed point.
These Euler tests are justified by the finite Tor calculation
of~\eqref{eq:eulertest}.

On the open use the same matrix restricted to the origins of
endpoint $1$. The positive closures used as tests lie in the
core, which is projective in the open. The same Tor calculation
therefore applies. Forgetting the action annihilates $Z=\tau-1$ and
these tests detect the entire quotient $K_i/ZK_i$. In fact
the forgetful map induces an isomorphism onto the ordinary
coherent group. The cell generation proof works also for
ordinary sheaves. For a finite module on an affine cell,
homogenize a finite presentation by an extra variable of
degree one, giving each column a common degree and using
the appropriate free shifts.

The resulting graded module
has a finite graded free resolution by the preceding argument.
Invert the extra variable and take the degree-zero part,
identifying the original coordinates with their homogeneous
versions divided by the variable. This exact operation gives
a finite free resolution on the cell. The graph argument now
gives ordinary generation. It applies on the core too, including
the group of sheaves on the tower supported there. The
positive generators in the core are independent already after
push to the whole tower by the full triangular matrix. In
particular that push is injective on the supported group.

\subsection{Two Frobenius projections}\label{sub:generic16-2}

\sectionopening{In this subsection, we compare the Frobenius pullback on the
smooth tower with the pushforward of Subsection~\ref{subsec:K} and identify
the middle-dimensional classes.}

For the local calculation use $F^*$, absolute $p$-power
Frobenius pullback on the smooth tower $B_i$ of dimension
$2m$. It is exact by the affine space charts, on which the
coordinate rings are free of rank $p^{2m}$ over their
$p$-th powers by the monomial basis. On support dimension
$l$ modulo smaller dimensions it acts by $p^{2m-l}$.
Indeed the composition $F_*F^*$ has generic multiplier
$p^{2m}$ by freeness and the projection formula, while
$F_*$ acts by $p^l$ as in Subsection~\ref{subsec:K}.

Thus $F^*$ admits spectral projectors $P_l^*$ on the
complexified ordinary groups, including the group with
support in the core. Namely
\[
   P_l^*=\prod_{\substack{0\le i\le 2m\\ i\ne l}}
        \frac{F^*-p^{2m-i}}{p^{2m-l}-p^{2m-i}} .
\] We shall write
\[
               \mathfrak p_l^*([V])=P_l^*[\OO_V]
                       \qquad(\dim V=l).
\]
The same proof as in Subsection~\ref{subsec:K} gives a map
on Chow groups satisfying the Chern rule. Here
$F^* c(\mathcal L)=p c(\mathcal L) F^*$, so applying
$c(\mathcal L)$ again takes the index down by one. Both
projections have the same leading class on each dimension.
In particular $\Pi_Y^*$ defined by using $\mathfrak p_m^*$ in
\eqref{eq:eulertest} satisfies Lemma~\ref{lem:probe}, since
this projection also retains support. The value
\eqref{eq:retrace} is unchanged, as the proof used only the
Chern rule and the leading class. For general tests one must
distinguish the two projections.

The top class $\mathfrak p_{2m}^*([B_i])$ is exactly $[\OO_{B_i}]$
by $F^*\OO=\OO$. Hence for $v\in H_T^m$, with
$H_T$ the full word lattice, we have
\begin{equation}\label{eq:smpure}
 \mathfrak p_m^*\big(q_i^{-m} f_i^*(\bar v(h)\cap [X_T])\big)
       =q_i^{-m}\bar v(c(M))[\OO_{B_i}] .
\end{equation}
Here flat pullback is on cycles, and $\bar v(c(M))$ denotes
the polynomial in the logarithms of the edge twists $M_j$.
This follows from the flat projection and Chern rules.

\subsection{A Laurent polynomial realization}\label{sub:generic16-3}

\sectionopening{In this subsection, we construct a Laurent polynomial
representative whose restrictions at the fixed points recover the values of
the polynomial lattice of Section~\ref{sec:graded}.}

Choose one Laurent polynomial $h^\sharp(t)$ with $h^\sharp(1)=0$ and
$(h^\sharp)'(1)=1$ as follows. For the set $A_j$ of distinct fibre
weights of $M_j$ put
\[
    D_{j,a}=\prod_{b\in A_j,\ b\ne a}(t^a-t^b)
                 =(t-1)^{|A_j|-1}Q_{j,a}(t)\qquad(a\in A_j).
\]
All $Q_{j,a}(1)$ are nonzero. Let $u=\prod_{j,a}Q_{j,a}/Q_{j,a}(1)$, so $u(1)=1$.
Choose $n>2m$ with $n>|A_j|$ for all $j$. Put
\[
  h_n(Y)=\sum_{b=1}^n\frac{(-1)^{b-1}}b(Y-1)^b,\qquad
                     h^\sharp(t)=u(t)h_n(t).
\]
For each $j$ take
\[
 R_j(Y,t)=u(t)h_n(Y)+
     \sum_{a\in A_j}
       \frac{u(t)(a h_n(t)-h_n(t^a))}{D_{j,a}}\!
            \prod_{b\in A_j,\ b\ne a}(Y-t^b).
\]

By the power series logarithm at one, the parenthesis in the
numerator vanishes to order at least $n+1$, also for negative
$a$. The remaining denominator factors divide $u$. Thus
$R_j\in\Lambda[Y]$ and
\[
         R_j(t^a,t)=ah^\sharp(t)\quad(a\in A_j),\qquad
         R_j(Y,1)=h_n(Y).
\]

For a homogeneous $v=\sum_J v_J L_J\in H_T^d$, define
an equivariant class on $B_i$ by
\begin{equation}\label{eq:Kpol}
   \mathcal F_d(v)=q_i^{-m}
    \sum_J v_J(-q_i\psi)\,h^\sharp(t)^{d-|J|}
        \prod_{j\in J}R_j(T_{M_j},t)[\OO_{B_i}] .
\end{equation}
Evaluation of a coefficient in $S$ at a linear functional
is understood in the symmetric algebra. At each origin the
restriction is exactly
\[
          q_i^{-m} h^\sharp(t)^d v(-q_i\psi).
\]
Upon forgetting the action the class is
$q_i^{-m}\bar v(c(M))[\OO_{B_i}]$, since only $|J|=d$
survives and the logarithms terminate at degree $2m$.

These formulas also let us lift the values of any sum of
homogeneous terms of degrees $\le m$ evaluated at $-\psi$,
with the common multiplier $h^\sharp(t)^m$. Namely put
\[
          \mathcal U_m(v_d)=
      q_i^{m-d} h^\sharp(t)^{m-d} \mathcal F_d(v_d)
                              \qquad (v_d\in H_T^d)
\]
and add the results. Terms of degree less than $m$ give multiples
of $Z$, since $t-1=-tZ$. For degree $m$ this agrees with
\eqref{eq:Kpol}.

\subsection{Separation of equal heights and identification of the class}\label{sub:generic16-4}

\sectionopening{In this subsection, we apply the corner identity of
Theorem~\ref{th:word} to compute the contribution of all endpoints of a given
height.}

\begin{proof}[Completion of the proof of Theorem~\ref{th:localK}]
Put $x=x_w$ on $D$ and $v=\mathcal B(x)\in Z_T(1,m)$.
By~\eqref{eq:Kpol} the full equivariant class $\mathcal F_m(v)$
vanishes on all origins off the core. Hence it has a finite
expression in shifted sheaves of integral invariant subvarieties
of $C_i$, by the positive basis calculation. Let $X_i$ be its
restriction to the open. The full ordinary class, even with
support in the core, is
\begin{equation}\label{eq:topcore}
       \mathfrak p_m^*\big(q_i^{-m} f_i^* z(\mathcal B(x))\big).
\end{equation}
Indeed in the full tower this follows from~\eqref{eq:smpure}
and Proposition~\ref{prop:gallery}. Both expressions lift to
the supported group, where the equality follows by injectivity.
In particular the underlying middle cycle has pushforward
$z(\mathcal B(x))$ with no extra multiplicity.

We separate the heights on the open. All matrix identities
in the next computation may be evaluated at $-\psi$. In the
fraction-field expression the only possible denominators for
the lattice maps are products of real affine roots, by the
determinant of the left basis, and these roots are nonzero
at $-\psi$. Put
\[
   J=\{(a,b):y_a=y_b\},\quad s_a=(-1)^{\ell(y_a)},\quad
   t_{a,b^r}=s_a W_a W_b\quad ((a,b)\in J).
\]
For two homogeneous maps $A,B$ on $D$ the formula
for $\mathcal B$ gives the identity
\begin{equation}\label{eq:endtrace}
     \sum_{(a,b)\in J}
         \frac{\mathcal B(A)_{a,b^r}\mathcal B(B^\dagger)_{a,b^r}}
                     {t_{a,b^r}}
                        =\sum_a s_a(AB)_{aa} .
\end{equation}
Indeed the two factors in the numerator are $W_b A_{ab}$
and $W_a B_{ba}$. The equality also holds with a selection
of endpoint blocks in both sums.

Use~\eqref{eq:chtrace} on $T$ at endpoint $1$. Call its
homogeneous lifts $P_l\in H_T^{d_l}$ and the corresponding
dual vectors $C_l\in Z_T(1,2m-d_l)$. By~\eqref{eq:cycle}
write $C_l=\mathcal B(B_l^\dagger)$ with $B_l$ of degree
$m-d_l$. For $d_l=m$ put $b_l=b(B_l)$. Define
\[
           Y=\sum_{d_l=m}b_l P_l,\qquad
           p_i=\overline{\mathcal F_m(Y)|_{B_i^\circ}} .
\]
Now fix $u$ and restrict the entries of $v(-\psi)$ on $J$
to $r(y_a)=u$, putting zero at the other entries of $J$.
Expand this array in the $P_l(-\psi)$ on $J$, possible by
\eqref{eq:chtrace}.

Since $r_T=2m$, the pairing denominators
there are precisely $t_{a,b^r}$. By~\eqref{eq:endtrace}
the coefficients are
\[
        a_{ul}=\sum_{a:r(y_a)=u}
                      s_a (x B_l)_{aa}\Big|_{-\psi}.
\]
Insert another $x$ on the right by idempotence and cyclicity
on each selected block. By~\eqref{eq:corner} the result is
zero for $d_l>m$. For $d_l=m$ it is $b_l$ times the signed
sum of ranks, which is $b_l\mu_i(\{u\})$ by~\eqref{eq:mass}.

Take
\[
       X_{iu}=\left.\sum_{d_l\le m}a_{ul}\mathcal U_m(P_l)
                                           \right|_{B_i^\circ}.
\]
Its restrictions are exactly the desired selected entries
multiplied by $h^\sharp(t)^m$. Fixed origin detection on the
open proves the sum and eigenvalue identities
in~\eqref{eq:actuallift}. Reduction modulo $Z$ retains only
the terms $d_l=m$, proving the last identity. The full class
was supported in the core. The individual lifts separating
its heights are required here only on the open.

Finally take a test subvariety $Y_0$ of the core. Write $\Psi=\mathcal B(B^\dagger)$ for the
representative of $\Pi_{Y_0}^*$ from Lemma~\ref{lem:probe}.
By the dual basis just used there is an expansion
\[
          \Psi=\sum_{d_l\ge m} a_l C_l ,
                         \qquad a_l\in S_{d_l-m}.
\]
The degree-zero corner scalar of $B$ is
$\sum_{d_l=m} a_l b_l$, since taking adjoints is linear over
the left scalars and $xB_l x=0$ if $d_l>m$.
By~\eqref{eq:smpure} and the normalization in~\eqref{eq:probe}
the Euler value on $p_i$ is
\[
   \Pi_{Y_0}^*\big(q_i^{-m} f_i^*(\bar Y(h)\cap [X_T])\big)
       =\deg\bar\Psi(h)\,\bar Y(h)\cap[X_T]
       =\sum_{d_l=m}a_l b_l .
\]

The last equality is duality followed by specialization. Since
$Y_0$ lies in the core the test depends only on the class on the
open. This also identifies $p_i$ with the smooth lift of
$p_i^{\rm cyc}$ on the open. Indeed the same pairing with
$\bar Y$ evaluates $b(B)$ for \emph{every} boundary-annihilating
functional of Lemma~\ref{lem:probe}, and the lift of a boundary
cycle is still supported on the boundary. This proves the
theorem.
\end{proof}

In particular $Z$ acts injectively and~\eqref{eq:actuallift}
gives the diagonal presentation after Definition~\ref{def:lift},
including indices with zero signed mass. On the open one may
test congruence modulo $Z$ on just the positive closures in
the core. This verifies a local hypothesis of
Theorem~\ref{th:reduced}, with $h=L+1$ available for the
separate high-power argument. To apply it one must identify
these actual classes under the two boundary restrictions in
a single arithmetic model and prove the vanishing
\eqref{eq:hard} there.

\subsection{A fibre representing the primitive class}\label{sub:generic16-5}

\sectionopening{In this subsection, we compute the derived restriction of
$p_i$ to the retracing locus for use in Section~\ref{sec:cut}.}

Let $g_i:B_i\to X_D$ be the first projection and let $z$ be any
$k$-point of $X_D$. The retracing map $\iota_*:X_D\to B_i$
sends a gallery $v$ to the pair consisting of $v$ and the
gallery $\sigma_i v$ followed by its reversal. It is a section
of $g_i$ with image in $C_i$.

\begin{cor}\label{cor:fibre}
Under the forgetful identification of $K_i/ZK_i$ one has
\[
       p_i=(-1)^m[\OO_{g_i^{-1}(z)}]|_{B_i^\circ},\qquad
       L\iota_*^*p_i=(-1)^m[\OO_z]\quad\text{in }G_0(X_D)_\C .
\]
Here $L\iota_*^*$ denotes alternating restriction by Tor.
\end{cor}
\begin{proof}
Take $Y^\circ=(-1)^m\prod_{j=1}^m L_j\in H_T^m$ using only
the generators for the first $m$ steps. In the pairing with
$\Psi=\mathcal B(B^\dagger)$ of~\eqref{eq:probe} the only
possibly contributing index is $(a_*,a_*^r)$ for $a_*$
the all-crossing subexpression. Indeed the first $m$ letters
must all be selected, and the unique subexpression representing
$w$ is the full reduced word.

Since the top block has
dimension one and $x_w$ is one there, $B_{a_*a_*}=b(B)$.
Thus the pairing is
\[
     \frac{B_{a_*a_*}W_{a_*}(-1)^m W_{a_*}}
                 {(-1)^m W_{a_*}^2}=b(B).
\]
By~\eqref{eq:smpure} and detection this identifies $p_i$
with the smooth lift on the open of
$q_i^{-m}f_i^*(\bar Y^\circ(h)\cap[X_T])$.
On $X_D$ the product of the $m$ edge classes has degree
one by the successive projective bundle formulas. All
points are rationally equivalent, by moving along each
projective line fibre to the section repeating the preceding chamber and descending
to the preceding stage. Hence the product gives a point
class.

Under $f_i$ each line of the first $m$ steps pulls back to
the $q_i$-th power of the corresponding line on the first factor, by the transition functions
defined over the prime field. This cancels $q_i^{-m}$ and
gives $(-1)^m[g_i^{-1}(z)]$. The structure sheaf of this
fibre is already pure for Frobenius pullback. Indeed it is
the flat pullback by the iterated projective bundle $g_i$
of the point sheaf with eigenvalue $p^m$, and the two
pullbacks commute. Restricting along the section recovers
that point sheaf without higher Tor, by pulling back a
resolution first by $g_i$ and then by its section. This
proves both formulas.
\end{proof}

\section{Special divisors at the two sites}\label{sec:divisors}

\sectionopening{In this section, we compare the special fibre cycles with
those of Section~\ref{sec:opposite} and establish the two restriction
formulas under the stated local hypotheses.}

In comparing~\eqref{eq:labels} with~\eqref{eq:opdegree} we must
determine the multiplicity of each component meeting the given
open subset. Equality on geometric points alone does not
determine these multiplicities. We apply proper pushforward
twice to the same principal divisor.

\subsection{The filtered chart}\label{sub:generic17-1}

\sectionopening{In this subsection, we construct a flat family with special
fibre the open twisted tower of Section~\ref{sec:localK}.}

The field $k$ is still algebraically closed of characteristic
$p>0$. Write $s$ for a degeneration coordinate, keeping $t$
for the character of Section~\ref{sec:localK}. Use $\lambda_i$
for the action on $B_i$ in that section. Let the core $C_i$
carry its reduced structure. We use an auxiliary relatively ample
line $\mathcal H$ on the whole chart, possibly different from
the height twist $\mathcal L$.

\begin{hyp}[One chart]\label{hyp:chart}
In a separated finite type $k$-scheme $\mathscr X$ there is
a closed copy of $C_i$ and an open neighbourhood $U$ of it
projective over a finite type affine $k$-scheme. Finitely
many global functions on $U$ cut out $C_i$ set-theoretically.
For a relatively ample line $H_U$ on $U$ there is an
isomorphism of completions, including the lines,
\[
      (U,H_U)^\wedge_{C_i}\ \simeq\
                  (B_i^\circ,\mathcal H)^\wedge_{C_i},
\]
inducing the given identification on $C_i$. Here $\mathcal H$
is ample with a $\lambda_i$-linearization.
\end{hyp}

The completions can equivalently be specified by compatible
isomorphisms on all finite neighbourhoods. In particular no
action on $U$ is assumed. On $B_i^\circ$ write $z_l$ for the
coefficients of $h-1$ in the last chamber $h I$, so $z_l$ has
weight $w_l=q_i d_l>0$ on points. They cut out the reduced core
set-theoretically, and give a projective map to affine space.
Indeed, with a fixed bound on the poles, impose the equations
for such a negative representative, including the group
equations and determinant one, in that affine space.

The
inverses are bounded by the minors. Equality of its lattices
with those of the endpoint of $f_i$ is closed in the product
with $B_i$ by the bounded lattice descriptions. The resulting
reduced graph is isomorphic to $B_i^\circ$ by the regular
inverse projections of Section~\ref{sec:opposite}. The mutual
inverses can be tested on geometric points since these schemes
are reduced. This proves projectivity.

Put $D_a=H^0(U,H_U^a)$ and $D'_a=H^0(B_i^\circ,\mathcal H^a)$
for $a\ge0$. Use the weight convention for a section $G_b$
\[
             G_b(\lambda_i(u)v)=u^b\lambda_i(u)G_b(v)
\]
including transport on the line. We will prove that a section
$G\in D_a$ has a formal expansion $\sum_b G_b$ in homogeneous
sections in $D'_a$, bounded below in weight. Set
$F^bD_a=\{G\in D_a:G_{b'}=0\ (b'<b)\}$.

\begin{prop}\label{prop:oneRees}
Under Hypothesis~\ref{hyp:chart}, taking the leading coefficient
gives $\operatorname{gr}_F D_\bullet=D'_\bullet$ as bigraded
algebras. The algebra
\begin{equation}\label{eq:rees}
      R=\bigoplus_{a\ge0}\ \sum_{b\in\Z}s^{-b} F^bD_a
                     \ \subset\ D_\bullet[s,s^{-1}]
\end{equation}
is finitely generated over $k$. Its Proj in the degree $a$,
denoted by $\mathscr R$, is flat and quasi-projective over
$\A^1$. Its restriction to $s\ne0$ is $U\times\mathbf G_m$
and its fibre at zero is $B_i^\circ$. Acting by
$(x,s)\mapsto(x,u^{-1}s)$ over $s\ne0$ extends
to the action $\lambda_i(u)$ at zero.
\end{prop}
\begin{proof}
First adjoin the functions defining the core to the affine
base for $U$ by their graph. This is a closed immersion into
a base change and preserves projectivity and relative
ampleness. For either projective map $Y\to\Spec A$ take
$I$ on its base generated by the indicated coordinates,
$J=I\OO_Y$ and $M$ the fixed line power under consideration.
The $J$-adic topology defines the same completion as the
reduced core ideal by equality of radicals and noetherianity.
The cohomology modules
\[
          \bigoplus_{r\ge0}H^b(Y,J^r M),\qquad b=0,1
\]
are finite graded modules over
$\mathcal A=\bigoplus_{r\ge0} I^r$. Indeed
$\Spec_Y(\bigoplus J^r)$ embeds as a closed subscheme
of $Y\times_A\Spec\mathcal A$ by the surjections onto
$J^r$.

It is projective over the noetherian affine scheme
$\Spec\mathcal A$. Apply coherent finiteness to the pullback
of $M$, using \cite[Lemma 16.1(3), tag 0B5T, p.~42]{COH}.
The projection to $Y$ is affine. A finite affine cover with
affine intersections computes the asserted direct sum
degree by degree, by affine vanishing as in
\cite[Lemma 2.2, tag 01XB, pp.~2--3]{COH}.

Writing $D=H^0(Y,M)$ we get for some $c$ and $r\ge c$
\[
              I^rD\subset H^0(Y,J^rM)\subset I^{r-c}D
\]
by bounding the generator degrees. The direct sum of
$K_r=\ker[H^1(Y,J^rM)\to H^1(Y,M)]$ is a graded
submodule and so also finite. If $c'$ bounds its generator
degrees then $K_{r+c'}\to K_r$ is zero. Indeed each product
of a generator with a coefficient reaching degree $r+c'$
is a sum of products with a factor from $I^r$. After
inclusion into $J^rM$ the multiplication factors through
$M$, killing that generator on cohomology.
In the sequences
\[
 0\longrightarrow D/H^0(Y,J^rM)\longrightarrow
           H^0(Y,M/J^r M)\longrightarrow K_r\longrightarrow0
\]
a compatible tuple in the middle therefore comes uniquely
from a compatible tuple on the left. This identifies the
formal sections topologically with the $I$-adic completion of
$D$. We have both density and the asserted description of the
induced topology, even when some sections vanish formally.

Now $D'_a$ is finite over the polynomial ring of the
$z_l$ by the same finiteness theorem. Every section is a
finite weight sum, by expanding the transported section
over $\mathbf G_m$ in Laurent coefficients on a finite affine
cover and applying the group law. Choose homogeneous module
generators with weights between $d_-$ and $d_+$ and let
$w_-,w_+$ bound the coordinate weights from below and above,
with $w_->0$.

The weights of $I^rD'_a$ are $\ge d_-+r w_-$, and all weight
spaces of weight $>d_++(r-1)w_+$ lie in $I^rD'_a$ for $r\ge1$. Thus the
completion is the product of the finite-dimensional weight
spaces. If there are no coordinates, finiteness gives the
same result immediately. Transferring by the formal isomorphism
gives the expansion and shows that any prescribed finite
initial segment can be lifted to $D_a$. This proves the
statement on associated graded algebras, using the line
identification on all powers for multiplicativity.

Every point of $B_i^\circ$ has a limit in the core under
$\lambda_i(u)$ as $u\to0$, by positivity of the coordinate
weights and projectivity over their affine space. Since the
chart is reduced there are no nonzero functions of negative
weight, and a weight-zero function is determined by its
restriction to the core. Consequently $D_0=F^0D_0$, and
any function vanishing on the core belongs to $F^1D_0$.
Indeed the restriction of the expansion to the projective
core is the finite weight decomposition there.

Both section algebras are finitely generated over $k$ by
\cite[Lemma 16.1(1), tag 0B5T, p.~42]{COH}. Use generators
of $D'_\bullet$ homogeneous in both degrees. By nonnegativity
in line degree zero, some integer $c$ gives the lower bound
$ca$ for weights in line degree $a$. Thus $D_a=F^{ca}D_a$.
Take the following elements of $R$.
\begin{enumerate}
 \item Take $s$ and for every generator of $D'_\bullet$ of
 weight $b$ one leading lift multiplied by $s^{-b}$.
 \item Take homogeneous generators of $D_\bullet$ in degrees
 $a$, multiplied by $s^{-ca}$.
 \item Take $s^{-1}g$ for each of the finitely many defining
 functions $g$ used in the affine base of $U$.
\end{enumerate}
For $s^{-b}G$ in~\eqref{eq:rees}, $b\le ca$ is covered by
the second set and $s$. Otherwise fix $r\ge b-ca$ and
choose $B>b$ so that $F^BD_a\subset I^r D_a$ by the
topology comparison on $U$.

Using the first set subtract
lifts of the successive coefficients at weights $l=b,\ldots,B-1$,
multiplying the corresponding expressions in $R$ by $s^{l-b}$.
The remainder in $D_a$ is a sum of products of $r$ of the
defining functions with arbitrary degree-$a$ sections.
The last two sets generate these at weight $r+ca$, and
$s^{r+ca-b}$ gives the required terms. This finite construction
also covers the kernel of completion.

We have
\[
  R/sR=D'_\bullet,\qquad R[s^{-1}]=D_\bullet[s,s^{-1}].
\] For these section algebras
Proj recovers the original schemes. Indeed sections giving a
relative projective embedding by a very ample power have
affine nonvanishing loci and generate the irrelevant ideal
up to radical. To see the latter, tensor the kernel sequence
of the evaluation map by high powers of the line and use
\cite[Lemma 16.1(4), tag 0B5T, p.~42]{COH} for vanishing
of the first cohomology of the twisted kernel. On a
nonvanishing locus each function is a fraction of the same
degrees by clearing powers of the section on a finite affine
cover and then clearing the differences on the overlaps.
A section vanishing there is similarly killed by a power.

These identifications of degree-zero localizations glue.
Flatness holds on the homogeneous charts since their rings
are torsion-free over the principal ideal domain $k[s]$.
For projectivity over the degree-zero base one can take a
Veronese generated in degree one. Indeed take $d$ a common
multiple of the positive generator degrees. Removing pure
powers of degree $d$ from a monomial leaves bounded degree,
say at most $rd$.

For a monomial of degree $nrd$ this
remainder has degree divisible by $d$ and can be grouped
with some removed powers to give degree $rd$. This proves
generation for the $rd$-th Veronese, which has the same Proj
by the fraction description. The degree-zero base is affine
of finite type over $k[s]$, giving quasi-projectivity.
Finally pullback by $s\mapsto u^{-1}s$ acts on $s^{-b}G$
by $u^b$. On the associated graded these are precisely the
section weights defining $\lambda_i(u)$.
\end{proof}

\begin{lemma}[The same site]\label{lem:selfsite}
For a closed integral $\lambda_i$-stable $Y\subset C_i$ the
strict closure of $Y\times\mathbf G_m$ in $\mathscr R$ has
special fibre $Y$ with its given scheme structure and action.
\end{lemma}
\begin{proof}
The family is obtained by mapping $Y\times\A^1$ to $\mathscr R$
using $(y,s)\mapsto(\lambda_i(s)y,s)$ over $s\ne0$.
Indeed there is a homomorphism of graded $k[s]$-algebras
\[
    R\longrightarrow \bigoplus_{a\ge0}
             H^0(Y,\mathcal H^a|_Y)[s],\qquad
    s^{-b}G\longmapsto\sum_{l\ge b}s^{l-b}G_l|_Y .
\]

The sum is finite on $Y$ since restriction to the core has
only finitely many weights. Over $s\ne0$ this is the usual
restriction with an invertible change by the action on $Y$
and the line. Modulo $s$ it is restriction from $B_i^\circ$.
For all sufficiently large $a$ both restrictions are
surjective by the vanishing just used, applied to the two
ideal sheaves. In each such degree the target is finite over
$k[s]$ by projectivity of $Y$, so the cokernel is zero by
Nakayama's lemma at $s=0$ and vanishing off zero.
Passing to a high Veronese therefore gives a closed immersion.
Its image is the strict closure because $s$ acts injectively
on the product. The special map is the original inclusion.
\end{proof}

\subsection{An extension criterion}\label{sub:generic17-2}

\sectionopening{In this subsection, we characterize the arcs that extend to
the family of Proposition~\ref{prop:oneRees} in terms of the torus action on
the special fibre.}

Work over a complete discrete valuation ring $V$ containing
$k$, with maximal ideal $\mathfrak n$, valuation
$\operatorname{ord}$ and $0\ne s\in\mathfrak n$ of order
$e$. For an arc $x:\Spec V\to\mathscr X$ write $x_0$ for its
closed point. If $x_0\in C_i$ the formal identification gives
an arc $\hat x$ of $B_i^\circ$. Indeed on an affine open about
the closed point its compatible coordinates modulo all powers
of $\mathfrak n$ define coordinates over $V$ by completeness.

\begin{lemma}\label{lem:arcext}
Suppose the generic point of $x$ lands in $U$. The generic
pair $(x,s)$ extends to $\mathscr R$ if and only if
\begin{equation}\label{eq:arcext}
      x_0\in C_i\quad\text{and}\quad
      v=\lambda_i(s)^{-1}\hat x\quad
                    \text{extends to }B_i^\circ\text{ over }V .
\end{equation}
In this case the centre of the extended pair is $v_0$.
\end{lemma}
\begin{proof}
For necessity, functions on $U$ are regular on $\mathscr R$
in weight zero. The given extension therefore makes the affine
base coordinates integral. Projectivity over that base
extends the generic point into $U$, and separatedness of
$\mathscr X$ identifies this extension with $x$. Each
defining function $g$ of the core gives a regular function
$s^{-1}g$ of the family.

Thus $x_0\in C_i$. For a coordinate
$z_l$ approximate it to arbitrary order along the core by
functions in $F^{w_l}D_0$, using density with the specified
initial weight coefficients. All such functions evaluated on
$x$ are divisible by $s^{w_l}$. Approximation beyond order
$e w_l$ therefore gives $z_l(\hat x)\in s^{w_l}V$. These
divisibilities make the normalized coordinates integral,
and projectivity over the $z_l$ extends $v$.

Conversely, evaluate $s^{-b}G$ in a trivialization of $\mathcal H$
over $v$. Pass to this trivialization from the generic fibre over
$\hat x$ by the inverse action, using the formal identification
of the lines along the arc. The result is
\begin{equation}\label{eq:arceval}
                   \sum_{l\ge b}s^{l-b}G_l(v).
\end{equation}
Indeed this holds on finite sums. The original expansion
converges in the trivialization over $\hat x$, and the change of trivialization
in each line degree is multiplication by a fixed scalar in
the fraction field, preserving convergence. The displayed
sum is integral with reduction $G_b(v_0)$. These evaluations
are multiplicative. By ampleness some section in a positive
degree is nonzero at $v_0$, hence so is some homogeneous
summand. Lifting that summand gives a unit evaluation.
Localizing there yields a point of Proj over $V$, whose
special point is $v_0$ by the leading coefficient formula.
\end{proof}

\subsection{Precision on the overlap}\label{sub:generic17-3}

\sectionopening{In this subsection, we determine how much of the completed
chart is needed to apply Lemma~\ref{lem:arcext} to a gallery from the
opposite side.}

Use the opposite pair of Section~\ref{sec:opposite}, so the
reference word is $T=DE$, the opposite word $T'=ED$, and
$q_iq_j=Q>1$. Write $j_{\mathscr X}:C_j\to\mathscr X$ for
a closed embedding. Take $g$ as in~\eqref{eq:four} and put
$H=g\operatorname{end}v$ for $(v,d)\in C_j$.

Choose finitely many $\lambda$-equivariant maps from $X_T$
to projective spaces separating geometric points, and let
$c_0$ bound the spreads of weights of the corresponding
homogeneous vector coordinates. For example take all the
Pl\"ucker maps for the lattices at every step, as in
Section~\ref{sec:opposite}. For a common pole bound $b$
such that the lattices are determined by their images in
$t_{\rm loop}^{-b}k[[t_{\rm loop}]]^n/
 t_{\rm loop}^{b}k[[t_{\rm loop}]]^n$, the weights on this
space are $-Ma-r_l$ for the basis vectors $t_{\rm loop}^a e_l$.
The right diagonal action preserves each standard lattice.

Every exterior power has weight spread $\le4nb(Mb+\max_l|r_l|)$,
since each weight is a sum of $\le2nb$ weights. Here $b$ may be taken to be one plus $2m$ times
a bound on the poles of a panel step and its inverse.
Only the ordinary tower enters. Fix
\[
                     P\ge2,\qquad P>c_0 .
\]
This precision is independent of the eventual dilation
$N$ in Section~\ref{sec:interval}.

\begin{hyp}[Overlap to order $P$]\label{hyp:precision}
For each arc $(v,d)$ in $C_j$ over a ring $V$ as above put
$x=j_{\mathscr X}(v,d)$. Require $x_0\in C_i$ if and only
if $H_0=o$. In this case write $h$ for the negative
representative of $H$, with reduction $1$, and put
\[
        b_h=\big((\sigma_j h)^{-1}g d^r,\
                             (\sigma h)^{-1}g v\big)
                         \ \in B_i^\circ(V),
\]
giving the first gallery before applying $\sigma_i$ and the remaining steps.
Here $\sigma$ raises
coefficients to their $Q$-th powers. If $k_h$ is the least
order of a coefficient of $h-1$, require
\begin{equation}\label{eq:precision}
                 \hat x\equiv b_h
                             \pmod{\mathfrak n^{P k_h}} .
\end{equation}
Use equality when $h=1$.
\end{hyp}

Indeed $g$ is rational over $\mathbf F_Q$, the first path
starts at $o$, and its endpoint after $\sigma_i$ starts the
tail. The last chamber has negative representative
$J=(\sigma h)^{-1}h$. The hypothesis is a finite-order
condition on the actual morphisms near the intersection.
For example it follows from a congruence modulo the
$P$-th power of the ideal of the coefficients of $h-1$.
A check of the reduced intersection would give only the
order-zero incidence information.

\begin{lemma}\label{lem:arcdrop}
Under Hypotheses~\ref{hyp:chart} and~\ref{hyp:precision}
the limit of the translated gallery $\lambda(s)^{-q_i}S(v,d)$
has final chamber in the endpoint chart if and only if
\eqref{eq:arcext} holds. In this case forgetting the first
two blocks of the limit gives the $f_i$-image of the
centre in $\mathscr R$.
\end{lemma}
\begin{proof}
The condition on the last chamber is equivalent to
\begin{equation}\label{eq:lasttest}
      H_0=o,\qquad
      \lambda(s)^{-q_i} h\ \text{is an integral negative
      representative}.
\end{equation}
Indeed if the limit lies in the chart, its regular
representative along the arc contracts to $1$ on moving
forward by $\lambda(s)^{q_i}$. Separatedness of the bounded
lattice model and uniqueness of representatives give the
two assertions. The converse follows by reducing the integral
representative. Here and below a cocharacter applied to a
matrix acts by the indicated conjugation and rotation.

Put $a=q_i e$. Suppose either~\eqref{eq:arcext} or
\eqref{eq:lasttest} holds. We have $H_0=o$ in both cases.
When $h\ne1$, the minimum order of coefficients of $J-1$ is
$k_h$, since
\[
         J-1=(\sigma h)^{-1}
                      \big((h-1)-\sigma(h-1)\big)
\]
and $Q>1$, $k_h>0$. We claim $k_h\ge a$. This follows at
once from~\eqref{eq:lasttest} by the positive weights. Under
\eqref{eq:arcext} the endpoint coefficients of $\hat x$ have
orders at least $a$ for the same reason. They agree with
those of $J-1$ modulo $\mathfrak n^{Pk_h}$ by
\eqref{eq:precision}. Since $Pk_h>k_h$, this proves the
claim also in this case.

Take the two ordinary galleries $f_i(\hat x),f_i(b_h)$ and
move by $\lambda(s)^{-q_i}$. Their projective limits agree.
For $h=1$ this is immediate. Otherwise take compatible
homogeneous vector coordinates for each separating projective
map before moving, with a common unit coordinate set to one.
These vectors agree modulo $\mathfrak n^{Pk_h}$. To move
them, multiply the coordinate of weight $l$ by
$s^{q_i(l_{\max}-l)}$ using the largest weight of the
representation. The moved vectors are still congruent and
each has a coordinate of order at most $a c_0<Pk_h$.
Removing their common uniformizer power gives identical
projective reductions. The maps separate geometric points,
so the reductions agree also over the residue field.

Under~\eqref{eq:lasttest}, moving $\sigma h$ gives an integral
matrix reducing to $1$. Indeed each nonidentity coefficient
of weight $l>0$ now has order at least $a(Q-1)l$. Hence
the moved $J$ is integral. The limit of the moved $f_i(b_h)$
has endpoint in the chart, therefore so does that of
$f_i(\hat x)$. Since $B_i$ is projective and $B_i^\circ$ is
the inverse image of the chart, this proves~\eqref{eq:arcext}.

Conversely under~\eqref{eq:arcext} the same agreement of
limits and regularity of representatives show that the
moved $J$ is integral. Write $u=h-1$, $z=J-1$. The weight
$l>0$ part of $h=(\sigma h)J$ reads
\[
              u_l-\sigma u_l
                  =z_l+\sum_{\substack{b+c=l\\b,c>0}}
                                     (\sigma u_b) z_c .
\]
Indeed the weights add on matrix products. Each coefficient
of $z_l$ has order at least $al$, hence by induction so
does each coefficient on the right. Since $u$ reduces to
zero the difference of any coefficient and its $Q$-th
power has the order of the coefficient itself. This proves
\eqref{eq:lasttest}.

Finally $f_i(b_h)$ is exactly the last two blocks
of~\eqref{eq:four} translated by $(\sigma h)^{-1}$. After
moving, the translator reduces to $1$, as proved above.
The suffix reduces to a gallery from $o$, and the agreement
of limits together with Lemma~\ref{lem:arcext} proves the
assertion about forgetting the first two blocks.
\end{proof}

\subsection{Comparison of cycles}\label{sub:generic17-4}

\sectionopening{In this subsection, we compare the multiplicities in the two
special fibres by applying proper pushforward to the divisor of the parameter
in the family of Section~\ref{sec:opposite} and its counterpart here.}

Let $Y\subset C_j$ be integral of dimension $m$. In the
family~\eqref{eq:rees} form the strict closure $\mathscr C_Y$
of $(j_{\mathscr X}(Y)\cap U)\times\mathbf G_m$. Write
$\Delta_Y$ for its special fibre cycle in $B_i^\circ$, and
$\widetilde\Delta_Y$ for the closure of this cycle in $B_i$,
keeping all generic lengths.

\begin{prop}\label{prop:dropcycle}
Under Hypotheses~\ref{hyp:chart} and~\ref{hyp:precision},
as cycles on $X_T$ one has
\begin{equation}\label{eq:dropcycle}
                f_{i*}\widetilde\Delta_Y
                              =\operatorname{drop}_* L_Y^+ .
\end{equation}
\end{prop}
\begin{proof}
Use the graph $\mathcal G_Y$ in
Section~\ref{sec:opposite} defining $L_Y^\pm$ before
pushforward. All nonempty total closures here are integral
of dimension $m+1$. Every component of the divisor of $s$ has
dimension $m$, since its generic prime has height one by the
principal ideal theorem and we are over a field. See
\cite[Lemmas 60.11, 116.1 and 116.3, tags 00KV, 00P0, 00P1,
pp.~143, 276]{CA} applied on finite type affine domains.

At any such generic point we can take a discrete valuation
ring dominating its local ring and complete it. Indeed the
local ring is a noetherian local domain of positive dimension,
so use \cite[Lemma 119.13, tag 00PH, p.~287]{CA} with
trivial extension of the fraction field. Completion preserves
the generic and closed images since the ring injects into its
completion and the residue field is unchanged. If
$j_{\mathscr X}(Y)$ misses $U$, no component on
$\mathcal G_Y$ can have final chamber generically in the chart, since the arc
would then have centre over $C_i$ by Lemma~\ref{lem:arcdrop}.
Both sides are zero.

Otherwise take a projective compactification of $\mathscr R$
over $\A^1$, available by Proposition~\ref{prop:oneRees}, and
close $\mathscr C_Y$ in it. Over the dense open of $Y$
mapping to $U$, with $s\ne0$, we have a common graph in the
fibre product over $\A^1$ of this compactified closure and
$\mathcal G_Y$. The reduced closure of this graph has two proper
birational projections. Indeed both targets are projective
over $\A^1$ and $j_{\mathscr X}$ embeds $Y$. Denote this
common graph closure by $\mathscr H$.

At the generic point of each component of the divisor of $s$
on $\mathscr H$ take a complete valuation ring as above.
It supplies the arc in $Y$ and the extension of its
pair over the fraction field to the compactification. By
Lemmas~\ref{lem:arcext} and~\ref{lem:arcdrop} and separatedness,
the first projection has centre in $\mathscr R$ if and only
if the second has last chamber in the endpoint chart.
When these conditions hold, the two maps into $X_T$ agree
at that generic point. Equality can be checked after the
residue extension of the valuation ring, and then holds
where both maps are defined on the reduced component by
separatedness.

Now push the principal divisor of $s$ on $\mathscr H$ to
each target. Both results are the actual principal divisor
of $s$ by \cite[Lemma 18.1, tag 02RT, pp.~27--28]{CH}.
The maps are dominant proper between integral schemes of the
same dimension over $k$, and the norm on the function field
is the identity by birationality. We may retain precisely
the components satisfying these equivalent open conditions.

Components
contracted below dimension $m$ contribute zero also after a
further map. For a surviving component the two maps to
$X_T$ have identical generic images and induced field maps,
so the degrees on pushforward are equal by the tower law.
Each generic image has endpoint in the chart. Taking closures
of these images therefore gives~\eqref{eq:dropcycle} with
the full multiplicities.
\end{proof}

\subsection{Passing through the middle projector}\label{sub:generic17-5}

\sectionopening{In this subsection, we use Proposition~\ref{prop:dropcycle}
and Frobenius pullback to specialize the coherent class
in~\eqref{eq:topcore}.}

Here we work without characters; we show that the
calculation on cycles suffices for
\eqref{eq:topcore}. For a coherent extension $\mathcal N$
to $\mathscr R$ set
\[
       \operatorname{sp}(\mathcal N)
             =[\mathcal N/s\mathcal N]-[\mathcal N[s]]
                             \in G_0(B_i^\circ)_{\C}.
\]
This is additive by the kernel and cokernel exact sequence
and vanishes on sheaves supported on the special fibre by
filtering by powers of $s$. Two extensions of the same
sheaf over $s\ne0$ have equal specialization. Indeed take
the closure of the graph of their isomorphism in the direct
sum. Both projections have kernel and cokernel supported at
zero. A subobject over $s\ne0$ extends inside an extension
of the middle term by the same closure construction. Locally it
is the kernel of the map to the localized quotient, and hence
is coherent. The quotient gives the extension of the last
term, so specialization respects exact sequences.

Every coherent sheaf over $s\ne0$ has
such an extension. Embed $\mathscr R$ as an open in a
projective $k$-scheme, using quasi-projectivity. On that
scheme the direct image from $\mathscr R|_{s\ne0}$ is quasi-coherent,
as seen on affine opens by taking an equalizer on finitely
many principal opens and commuting it with localization.
Cover $\mathscr R|_{s\ne0}$ by finitely many affine opens $D_+(g)$
of the projective scheme contained in this open subset.

A finite
list of generators on each extends to sections of a twist
of the direct image after multiplication by powers of $g$.
As in Proposition~\ref{prop:oneRees}, first clear on a finite
affine cover and then clear the differences on the overlaps.
The image of the resulting finite sum of line bundles,
restricted to $\mathscr R$, is a coherent extension. This
proves that $\operatorname{sp}$ depends only on the ordinary
class over $s\ne0$.

Let $F$ denote absolute $p$-power Frobenius. At every point
of $\mathscr R$ over zero it is flat. Indeed in the local
ring $A$ the module $F_*A$ is finite since the ground
field is perfect and the family of finite type. Modulo $s$
it gives $F_*(A/s^p A)$, filtered by powers of $s$ in the
ring with successive quotients $F_*(A/sA)$ since $s$ is a
non-zero-divisor. These are free over $A/sA$ by the
monomial calculation on $B_i^\circ$. Splitting successive
surjections onto free modules gives freeness modulo $s$.
Lift a basis to a surjection from a finite free $A$-module
by Nakayama. Its kernel is zero modulo $s$, since $s$ acts
injectively on $F_*A$ by $s^p$, and a second application of
Nakayama proves freeness.

For every $l\ge0$ it follows that
\begin{equation}\label{eq:spF}
       \operatorname{sp}\big((F^l)^*\OO_{\mathscr C_Y}\big)
                       = (F^l)^*[\OO_{(\mathscr C_Y)_0}] .
\end{equation}
Indeed multiplication by $s$ on the strict closure is
injective. Pullback preserves this injectivity at the
special fibre for multiplication by $s^{p^l}$ and hence
by $s$. Ordinary restriction then gives the formula by
commutation of absolute Frobenius with the fibre inclusion.
There is no normal multiplicity in~\eqref{eq:spF}.

Suppose Hypothesis~\ref{hyp:chart} holds also around the
opposite embedded core. There is then an exact transport
of coherent sheaves supported in $C_j$ from $B_j$ to
$\mathscr X$. Each sheaf is killed by a power of the ideal
of the core, so it and every finite diagram are already on
finite neighbourhoods. This transport commutes with
Frobenius pullback. To see this, locally let $I$ be the
core ideal with $d$ generators and let $I^a$ annihilate
the sheaf.

The ideal generated by $p$-th powers of elements
of $I^a$ annihilates the pullback. It contains
$I^{pa+d(p-1)}$ by counting exponents of the generators.
Thus the tensor construction can be calculated on a
sufficiently large finite neighbourhood, and the finite
neighbourhood isomorphisms commute with the power maps.
Iteration gives the assertion for $F^l$. Restricting the
result to $U$ and pulling back over $s\ne0$ continues
to commute with Frobenius.

Use
\[
     z_j=q_j^{-m}f_j^* z(\mathcal B(x_w^\vee))
                           =\sum_Y n_Y[Y]
\]
on the opposite core, with cycle representatives on the
right. By~\eqref{eq:topcore} the class of its full lift
after forgetting the shifts is $\mathfrak p_m^*(z_j)$
with support. Transport to the open $s\ne0$ as above. Applying
\eqref{eq:spF} to the polynomial $P_m^*$ of
Section~\ref{sec:localK} gives
\begin{equation}\label{eq:spmiddle}
 \operatorname{sp}\big(\mathfrak p_m^*(z_j)
                            \text{ transported}\big)
            =\mathfrak p_m^*\big(\textstyle\sum_Y n_Y\Delta_Y\big)
                             \quad\text{on } B_i^\circ .
\end{equation}

Indeed in each term the special structure sheaf differs
from the sum with the generic lengths by a class of support
dimension less than $m$. The projector annihilates these lower
terms. The argument works with the polynomial in pullbacks
on the two smooth towers of dimension $2m$ and its evaluation
on individual extensions. It requires no global spectral
decomposition on $\mathscr X$.

\subsection{Restriction in the coefficient trivialization at the reference site}\label{sub:generic17-6}

\sectionopening{In this subsection, we combine the specialization
formula~\eqref{eq:spmiddle} with the chamber sum of
Section~\ref{sec:opposite} to compute both restrictions with coefficients.}

Assume that sites on one side have pairwise disjoint
cores, each with a chart as in Hypothesis~\ref{hyp:chart}.
A site $c$ has a representative chamber $u$. The opposite
copies meeting this core, expressed in its coefficient trivialization, are indexed by
the chambers reachable from $u$ by $D$, one copy per chamber,
using Hypothesis~\ref{hyp:precision} for each. It suffices
to index by all reachable chambers, allowing a zero
contribution if a corresponding incidence is empty.

We
assume a constant coefficient in the trivialization at $c$ for each
such copy, transported by the chamber law of
Subsection~\ref{subsec:transport}. One sufficient version has
at most one reachable translate of any given opposite
representative, and a unique translating group element.
For several disjoint sheets the condition is the same on
each sheet.

Even without a map $\mathscr R\to\mathscr X$,
a closed integral support on a projective core disjoint
from the reference one cannot contribute to the strict
specialization. Otherwise dominate the local ring of a
generic special component of its strict closure by a
discrete valuation ring as in Proposition~\ref{prop:dropcycle}.
The generic point extends on its projective support.
Lemma~\ref{lem:arcext} then places the centre on both cores.

\begin{theorem}[Two restriction formulas]\label{th:reeres}
Assume Hypotheses~\ref{hyp:chart} and~\ref{hyp:precision} as in the
preceding paragraph. In these charts take the full classes of
Theorem~\ref{th:localK}, one copy at each site $c$ of
side $i$ with coefficient $f_c$. Extend the terms
$t^\nu[\OO_Y]$ by strict closures with shift $t^{\nu+1}$
at their own site. Use cokernel minus kernel of
multiplication by $s$ into the twist by $\tau$ for $R_c$.

Suppose the classes $A_i$ realize these extensions in
each reference site's coefficient trivialization, with the prescribed
copies over $s\ne0$ at the opposite sites. If
\[
      C_w f_1=\sqrt{t_*}f_0,\qquad
      C_w^* f_0=\sqrt{t_*}f_1,\qquad t_*>0 ,
\]
then the identities~\eqref{eq:labels} hold at spectral
value $t_*$ with
\[
             b_i=q_j^{-m}Q^{m/2}\sqrt{t_*},\qquad j=1-i .
\]
\end{theorem}
\begin{proof}
Here $f_i$ in the two eigenvector relations denotes the
function of chambers on side $i$. The parameter $s$ transforms
on points by $u^{-1}$, making multiplication equivariant
into the indicated twist. At the same site the kernel vanishes
by strict closure and the cokernel has the desired class by
Lemma~\ref{lem:selfsite} since $\tau t^{\nu+1}=t^\nu$.
This gives the full equality $R_c A_i=X_i\otimes f_c$.

At the opposite site forgetting the shifts computes
restriction modulo $Z$ by Theorem~\ref{th:localK}, and the
ungraded restriction is precisely $\operatorname{sp}$.
Take any of the separating Euler functionals with representative
$\Psi=\mathcal B(B^\dagger)$ from~\eqref{eq:probe}, using
$\Pi^*$ there. Since the test is supported on the core
we can close the cycles on the right of~\eqref{eq:spmiddle}
in $B_i$ without changing the test. By
\eqref{eq:dropcycle} and~\eqref{eq:opdegree}, for a chamber
of relative position $y$ the value before multiplication by its coefficient is
\[
     \deg\bar\Psi(h)\cap\sum_Y n_Y f_{i*}\widetilde\Delta_Y
               = b(B) q_j^{-m}\chi_{E,y^{-1}}(x_w^\vee).
\]

Here $f_{i*}$ denotes pushforward on the tower. Summing with
transported coefficients and applying~\eqref{eq:opch} gives
$b(B)b_i f_c$. In the reversed orientation use the dual
projector and $C_{w^{-1}}=C_w^*$. Since $b(B)$ is the
value of the functional on $p_i$, the separating property on the open gives
$\overline{R_c A_j}=p_i\otimes b_i f_c$. One may work
coefficient by coefficient in the finite span of the vectors occurring
in a given sum. Finally $q_iq_j=Q$ gives $b_0 b_1=t_*$.
\end{proof}

Thus the ungraded comparison needs only the classes over $s\ne0$.
The full restriction at a class's own site requires the
particular shifts and homogeneous special fibres. We have
kept distinct the existence of a simultaneous extension, the
two formal chart hypotheses, and the local calculation of its
restrictions. The degree condition~\eqref{eq:hard} is a
further requirement.

\section{Simultaneous restrictions with coefficients}\label{sec:sim}

\sectionopening{In this section, we put the local families of
Section~\ref{sec:divisors} in a single deformation and compare their
restrictions with the prescribed chamber sums.}

In the presentation for Hypothesis~\ref{hyp:glue}, we retain
all characters of the grading torus.
At a fixed point a character shift need not come from an ordinary
line bundle on a quotient.

\subsection{The graded group with coefficients}\label{sub:generic18-1}

\sectionopening{In this subsection, we give a presentation of the
Grothendieck group with coefficients in the representation of
Subsection~\ref{subsec:transport} and describe descent along the grading
torus.}

Let $R$ be a finitely generated $k$-algebra graded by a
free abelian group $D$ of finite rank. Use the torus with
character group $D$ and the convention that a function of
degree $g$ satisfies $f(u x)=g(u)f(x)$. For an invariant
open $U\subset\Spec R$ call a homogeneous prime relevant if
it belongs to $U$. Let $\mathcal Z$ be a closed invariant
subset in $U$, called the covered locus. Use $x\le y$ for
inclusion of primes, so $y$ is a specialization of $x$. On comparable
homogeneous primes in $\mathcal Z$ choose transition elements
$m(x,y)\in\Gamma$ with
\[
          m(x,x)=1,\qquad m(x,y)m(y,z)=m(x,z).
\]

We use $\rho:\Gamma\to\GL(H_*)$ as in
Subsection~\ref{subsec:transport}. Form a complex vector space
$\mathsf T(R,U,\mathcal Z,m)$ with generators
\[
          [x,V,v],\qquad x\in\mathcal Z,\quad
          xV=0,\quad v\in H_* ,
\]
where $x$ is homogeneous prime and $V$ a finite graded
$R$-module. Use linearity in $v$, vanishing if $V$ has empty
support on $U$, exact-sequence additivity at fixed $x,v$ and
\begin{equation}\label{eq:symmove}
          [x,V,\rho(m(x,y))v]=[y,V,v]
                            \qquad (x\le y,\ yV=0).
\end{equation}
Shifts $\operatorname{tw}(g)$ take $V$ to $V(g)$ with
$V(g)_a=V_{a+g}$. Thus multiplication by a form of degree
$g$ maps $V$ to $V(g)$ in degree zero. Fibre characters
are shifted by $g$. We will also use the same presentation
on a scheme, with coherent sheaves on the reduced closures
of the indicated points and no grading when none is present.

Here are four facts about the presentation.
\begin{enumerate}
\item A finite graded module admits a filtration by shifts
of quotients by homogeneous primes. Choose a nonzero
homogeneous element whose annihilator is maximal among such
annihilators. If a product of homogeneous elements annihilates it,
and the second factor does not, maximality forces the first
to annihilate it. Thus its annihilator is prime on homogeneous
elements. It is prime by taking highest components for
a translation-invariant total order of $D$.

Repeat on the
quotient, terminating by noetherianity. In a symbol at $x$
each relevant factor has prime $y\ge x$. We may represent it at $y$ with
coefficient $\rho(m(x,y)^{-1})v$.
Nonempty support in an invariant open is detected this way,
since a surviving factor has its generic point in the open.
The same highest-component argument shows that the largest
homogeneous ideal contained in any prime is prime.

\item On a closed covered support with a common trivialization,
a compatible family of coefficients $v_y$ on the relevant primes
satisfies $v_x=\rho(m(x,y))v_y$ for comparable pairs.
It induces an additive map on supported coherent classes
by taking a filtration as above with these coefficients. Here one
may use any filtration whose relevant factors are killed by
their indicated primes. To check independence, first note
that two eligible primes killing the same factor give the
same symbol, by a further prime filtration and
\eqref{eq:symmove}. For filtrations $V_a,W_b$ use the two
refinements by intersections.

The corresponding common
subquotients are
\[
       \frac{V_a\cap W_b}{(V_{a-1}\cap W_b)+(V_a\cap W_{b-1})}.
\]
Both original annihilators annihilate the corresponding subquotient.
An irrelevant factor has only irrelevant subquotients. Likewise a filtration obtained from the
subobject and quotient proves additivity. This reasoning
also permits powers of the reduced ideal in a support
condition. Filter by those powers to reduce to sheaves on
the reduced locus. We use no injectivity into the group
without supports.

\item The module presentation agrees with the equivariant
coherent presentation on $U$. On each affine chart the
Laurent coefficients of the torus coaction give the grading.
For a coherent equivariant sheaf on $U$ take its graded
module of global sections, computed by the finite equalizer
on a cover by homogeneous principal opens. Localizing at one
of those forms gives all sections on that chart by exactness
of localization. Choose a finite homogeneous submodule by
lifting numerators of the finitely many chart generators.
Two choices have the same class by passing to their sum.
A module presenting the sheaf maps to this equalizer with
irrelevant kernel, and its image is another such choice.

For an exact sequence intersect a choice for the middle
term with sections of the subobject, and take its quotient
for the last term. This proves agreement on relations.
The same proof over every $R/x$ respects the transition elements, since
the modules over $R/y$ for $x\le y$ already work over $R/x$.

\item One may descend along a grading direction when its homogeneous
pieces are invertible modules which multiply isomorphically.
Indeed locally write $1=\sum_j v_j w_j$ with the two
degrees $g,-g$. The inverse to multiplication from the
degree-$g$ ring piece tensored with the degree-zero module
piece to the degree-$g$ module piece sends
$m\mapsto\sum_j v_j\otimes w_jm$. The inverse is canonical
and equivariant for remaining directions, so these formulas
glue. Trivializing the line modules gives Laurent variables
locally. Homogeneous primes correspond, with their
inclusions, to primes on the base by extension. Thus the
same descent holds for the presentation with coefficients if the
covered locus and transition elements are pulled back. The last scaling
direction on a special fibre is retained.
\end{enumerate}

\subsection{A simultaneous deformation}\label{sub:generic18-2}

\sectionopening{In this subsection, we use a separate parameter at each site
to realize the restriction maps of Section~\ref{sec:divisors} in a single
graded ring.}

Let $\mathcal I$ be the finite set of sites, $i(c)$ the side
of $c$, and $G'$ a free abelian lattice of finite rank. Use
$D=G'\oplus\Z^{\mathcal I}$ in the presentation. In this
section $D$ denotes the grading lattice when used as a
group. Denote the two oriented first words by $D_i$.
Take a projective integral $k$-scheme $\mathscr X$ with
lines $\mathcal L_g$ for $g\in G'$ with multiplicative
identifications, and two degrees $\ell_0,\ell_1$ in $G'$.
Use $\mathcal L_i=\mathcal L_{\ell_i}$ as the arithmetic
lines. The associated torus torsor is the relative spectrum of
$\bigoplus_g\mathcal L_g$, with its $G'$-grading.

\begin{hyp}[Simultaneous charts]\label{hyp:simult}
Let $R$ be a finite type graded domain and $U$ a relevant
invariant open of its spectrum. Suppose the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are nonzero homogeneous $s_c$ of degrees
$(0,-\mathbf e_c)$ with disjoint divisors
$\mathcal D_c=V(s_c)$ on $U$. On $U^\circ$ where all
$s_c$ are invertible, we have the torus torsor of
$\mathscr X$ times the parameter tori. Degrees $(g,0)$
give the lines $\mathcal L_g$ after descent. The auxiliary
directions are trivialized by the $s_c$.
\item Each site has a core $C_c\simeq C_i$ and
Hypothesis~\ref{hyp:chart} on a neighbourhood $U_c$.
An invariant open around $\mathcal D_c$, after removing
the other parameter directions and descending along the $G'$-grading,
is the family of Proposition~\ref{prop:oneRees} with
parameter $s_c$, with the identification for $s_c\ne0$ over
$U_c$ as in (a). On the divisor the shift $(g,\nu)$ gives
the linearized line $\mathcal B_{c,g}$ times $t^{\nu_c}$
on $B_i^\circ$, $i=i(c)$, with
\begin{equation}\label{eq:simlines}
        \mathcal B_{c,\ell_i}\simeq\OO,\qquad
        \mathcal B_{c,\ell_{1-i}}\simeq\mathcal L^{a_i}
                          \quad\text{equivariantly}.
\end{equation}
The line $\mathcal L$ here is the local height line of
Section~\ref{sec:localK}, and $a_i$ are positive integers.
\item The cores lie in a closed covered locus $X_{\rm cov}$
of $\mathscr X$ with transition elements $m_X$. They are disjoint on
each side. For each $c$ there is $\gamma_c(x)\in\Gamma$
on points of $X_{\rm cov}$ whose closures meet $C_c$, with
\begin{equation}\label{eq:framecomp}
          m_X(x,y)\gamma_c(y)=\gamma_c(x)
                \quad (x\le y,\ y\in C_c,\ x\in X_{\rm cov}).
\end{equation}
Here $x\le y$ means $y\in\overline{\{x\}}$.
\end{enumerate}
\end{hyp}

The linearizations in~\eqref{eq:simlines} are material.
Forgetting a scalar character there can change both
linear factors in the divided power identities.
Condition~\eqref{eq:framecomp} holds also when $y$
specializes to a point $z$ of $C_c$, by applying it through
$z$ and using the composition law for transition elements.

Take $\mathcal Z$ in $U$ to consist of the divisors and
the preimage of $X_{\rm cov}$ on $U^\circ$. Its complement
is open. An open homogeneous prime over $x$ specializing
to $\mathcal D_c$ necessarily has
$\overline{\{x\}}\cap C_c\ne\varnothing$. Indeed work in
the neighbourhood in (b) and descend along the $G'$-grading.
There the closure of the product of $\mathbf G_m$ with
$\overline{\{x\}}\cap U_c$ meets the special fibre. Its
intersection lies on the divisor of $s_c$ in this closure.
As in Proposition~\ref{prop:dropcycle} take a complete
valuation ring at the generic point of a component. The
projective variety $\overline{\{x\}}$ supplies the
unscaled arc. Lemma~\ref{lem:arcext} puts its centre on
$C_c$.

On pairs of open points use $m_X$, within a divisor use
the identity, and from an open point over $x$ to a divisor
$\mathcal D_c$ use $\gamma_c(x)$. These are all cases and
define transition elements $m$ by~\eqref{eq:framecomp}. For a point $y$
that specializes to $\mathcal D_c$ let $r_c(y)$ on $H_*$
be the identity on the divisor and
$\rho(\gamma_c(x)^{-1})$ over an open $x$. Thus
\begin{equation}\label{eq:transfer}
       r_c(y)\rho(m(y,y'))=r_c(y')
\end{equation}
if $y\le y'$ and $y'$ specializes to that divisor.

Put $\mathcal M=\mathsf T(R,U,\mathcal Z,m)$ and let $o$
be restriction to the corresponding group on $U^\circ$.
On both use
\[
        \tau=\operatorname{tw}(0,-\mathbf1),\qquad
                       \mathbf1(c)=1\quad(c\in\mathcal I).
\]
On the common open $\tau=1$. The operation
$\iota_c:K_i\otimes H_*\to\mathcal M$ is extension from
the divisor with constant coefficient in its own trivialization,
using the presentation and descent along the grading torus above. Put
\begin{equation}\label{eq:bcmap}
 R_c[y,V,v]=
 \big([\operatorname{coker}\mu_c]-[\ker\mu_c]\big)
                                    \otimes r_c(y)v,
 \qquad \mu_c:V\xrightarrow{s_c}V(0,-\mathbf e_c).
\end{equation}
Use descent on the divisor for both terms, and zero when
$y$ has no specialization to it.

Use the integers of Lemma~\ref{lem:small} and put
$P'=NA$, $E_i=Ne_i$, $W_i=Nw_i$. For the remaining geometric
construction use degrees
\begin{equation}\label{eq:simdegree}
 \begin{aligned}
 H_i&=(P'\ell_i,\nu_i),&
 \nu_i(c)&=
 \begin{cases}
     0 & i(c)=i,\\
     -W_j-E_j & j=i(c)\ne i ,
 \end{cases}\\
 E&=(\ell_0+\ell_1,(E_{i(c)})_c),&
 M_i&=H_i+E,\qquad T_i=\operatorname{tw}(-M_i).
 \end{aligned}
\end{equation}
These names of degrees are local to this construction.

\begin{prop}\label{prop:simres}
Hypothesis~\ref{hyp:simult} implies all the assertions of
Hypothesis~\ref{hyp:glue}(i) for these operators and maps.
\end{prop}
\begin{proof}
Both terms of~\eqref{eq:bcmap} are killed by $s_c$. The
kernel and cokernel sequence gives additivity, and
\eqref{eq:transfer} gives compatibility with the transition elements. A
module over $R/(s_c)$ representing a class on the divisor
can be represented with constant coefficient by the filtration
argument and the equivariant comparison. Shifts commute
with all these operations. On the divisor $\mathcal D_c$
the other parameter degrees are units, so the action of
$\tau$ is the character $t^{-1}$ of the local calculation.
This proves $\Lambda$-linearity. Multiplication by $s_c$
is zero on modules killed by it and an isomorphism on any
other divisor after restricting to $U$. Consequently
\[
             R_c\iota_c=Z,\qquad
             R_c\iota_d=0\quad(c\ne d).
\]

The open restriction adds only relations killing symbols
supported in the deleted union. Indeed use the same finite
modules on both sides. Every exact relation and transition relation on
surviving primes is already present, and every symbol at
a removed prime has support there. For a symbol newly
killed, take a homogeneous prime filtration. Each relevant
factor now lies in a single divisor, and by the transition to
that prime its class belongs to the corresponding image
of $\iota_c$. The converse inclusion is immediate. This
proves the kernel assertion including stability under shifts.
By Theorem~\ref{th:localK}, $Z$ acts injectively on $K_i$.

Finally at a side-$i$ divisor the auxiliary coordinates of
$M_i,M_{1-i}$ are $E_i,-W_i$ respectively. Their first
parts restrict to the powers $a_i,(P'+1)a_i$ of $\mathcal L$
by~\eqref{eq:simlines}. Since $T_i$ is the negative shift
and $\tau=t^{-1}$ there, we get
\[
       R_c T_i=\tau^{E_i}L_i^{-a_i}R_c,\qquad
       R_c T_{1-i}=\tau^{-W_i}L_i^{-(P'+1)a_i}R_c .
\]
These are precisely the required formulas.
\end{proof}

\subsection{The common classes}\label{sub:generic18-3}

\sectionopening{In this subsection, we assemble the classes of
Theorem~\ref{th:localK} and use Theorem~\ref{th:reeres} to compute their
restrictions at every site.}

We further assume the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The action on arithmetic chambers is free with
finitely many orbits. On each side use a site per orbit.
Representatives are $u_c$, and $f_c=f_i(u_c)$ are taken
from the equivariant functions of Theorem~\ref{th:reeres}.
\item For a reference site $c$, an opposite site $d$ has
at most one translate $\gamma u_d$ reachable by $D_i$.
If none exists its core misses $C_c$. For each reachable
one the two cores have the incidence and overlap of
Hypothesis~\ref{hyp:precision}, and on points $x$ of $C_d$
whose closures meet $C_c$ the transition satisfies
\[
                  \gamma_c(x)^{-1}\gamma_d(x)=\gamma.
\]
This fixes the direction of the change of trivialization.
\item Use the charts, comparisons and word depth of
Corollary~\ref{cor:open} with $P=C_i$, $p=f_i|_{C_i}$
as a tower map and $\varphi_{g_x}$ the embeddings of the
copies $C_c$. Require the maps with coefficients in that corollary
to be given by the corresponding trivializations on $X_{\rm cov}$
with transition elements $m_X$. In particular the trivialization on $C_c$
sends $v$ to $\rho(\gamma_c(x))v$ at $x\in C_c$.
Each $f_i$ lies in the specified span of products of fewer than
$R$ panel sums applied to sign vectors. Take $h>L$.
\end{enumerate}
In (c) the line comparisons on $P$ also follow from
\eqref{eq:simlines} when the identifications on the special
fibre are induced by the completed lines of
Hypothesis~\ref{hyp:chart} for those line degrees.
The ordinary first Chern classes on the core are then $0$
and $a_i f_i^*H_{D_i}$ as required. This last assertion
uses the identification of the lines on the core and does
not follow from the weights at a single point.

\begin{prop}\label{prop:simclasses}
Under these assumptions and Hypothesis~\ref{hyp:simult},
the data of Hypothesis~\ref{hyp:glue}(ii) exist on
$\mathcal M$.
\end{prop}
\begin{proof}
By Theorem~\ref{th:localK} take a full representative
$\sum_{Y,\nu}d_{Y,\nu}^i t^\nu[\OO_Y]$ on $B_i$ with
$Y$ integral invariant in $C_i$. For its copy $Y_c\subset C_c$
let $x_{cY}$ be the prime of the closure in $\Spec R$ of
the inverse image of $Y_c$ in the torus torsor times the parameter tori.
This is an integral invariant closure by local Laurent
trivializations.

Denote by $\eta_{Y_c}$ the generic point.
Define
\begin{equation}\label{eq:simclass}
 A_i=\sum_{\substack{c:\ i(c)=i\\Y,\nu}}d_{Y,\nu}^i\,
       \operatorname{tw}\big(0,(\nu+1)\mathbf e_c\big)
       [x_{cY},R/x_{cY},\rho(\gamma_c(\eta_{Y_c})) f_c] .
\end{equation}
On the common open the auxiliary shifts disappear. What
remains is the sum of the embedded copies of the same
ordinary class $\xi=\sum d_{Y,\nu}^i[\OO_Y]$ on $C_i$,
in their respective coefficient trivializations. Indeed the symbol relation
\eqref{eq:symmove} and~\eqref{eq:framecomp} are precisely
the compatibility required for pushforward on the reduced supports.

The comparison of coefficients for the Chow operations in
Subsection~\ref{subsec:K} is preserved by the presentation,
by the supported filtration argument above.
By Corollary~\ref{cor:open} the logarithm of the first
line on that side annihilates $o(A_i)$, as does the $h$-th power
of the logarithm of the other line. On $U^\circ$
the shift $T_{1-i}$ acts by the inverse of the product
of the first line and the $(P'+1)$-st power of the other.
The two logarithms commute and terminate by dimension
lowering on finite supports. Expanding the exponential
therefore gives~\eqref{eq:openpower}.

At $\mathcal D_c$ each closure in~\eqref{eq:simclass} is
the strict closure used in Section~\ref{sec:divisors}
in the indicated chart. Indeed taking the closure commutes
with restriction to an open set and with the local Laurent
extension, by flatness or by taking the kernel of restriction
to $s_c\ne0$. At the divisor of $c$, formula~\eqref{eq:bcmap}
cancels the change of coefficients at $c$ itself. For an opposite
site $d$ it gives the coefficient $\rho(\gamma)f_d=f_{1-i}(\gamma u_d)$
whenever the contribution is nonzero, by (b). The preceding
specialization criterion excludes all disjoint copies.
We are thus in the precise situation of
Theorem~\ref{th:reeres}. This proves~\eqref{eq:labels}
with the specified product of the two scalars.
\end{proof}

\section{A projective cut and its degree}\label{sec:cut}

\sectionopening{In this section, we restrict the classes of
Section~\ref{sec:sim} to a projective graph over the retracing locus.}

For the degree map in Hypothesis~\ref{hyp:glue} we show that the correction
terms have degree zero and
evaluate the two main terms. The vanishing in~\eqref{eq:hard}
for the specified fixed classes remains a separate assertion.

\subsection{The open of the polynomial extension}\label{sub:generic19-1}

\sectionopening{In this subsection, we extend the grading of
Section~\ref{sec:sim} by one character and use the two blocks of variables to
prove~\eqref{eq:poscut}.}

Use the situation of Section~\ref{sec:sim} and set
\begin{equation}\label{eq:var}
   \widehat D=D\oplus\Z\omega,\qquad
   S=R[v_{i,l}\mid i=0,1,\ 1\le l\le h],
                      \qquad \deg v_{i,l}=\omega-M_i .
\end{equation}
Say a block is nonzero at a point if some variable of that
block does not vanish there. Write
$\operatorname{pr}:\Spec S\to\Spec R$ for the projection.

\begin{hyp}\label{hyp:auxopen}
There are forms $a_i'\in R_{H_i}$, nonvanishing on each divisor
of side $i$ and over every side-$i$ core on $U^\circ$, and
vanishing on all divisors of side $1-i$. There is an invariant
open $W\subset\Spec S$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Its projection lies in $U$, and some block is nonzero
at every point.
\item Over a divisor of side $i$, block $i$ is nonzero.
Over the closure in $U$ of the preimage on $U^\circ$ of
a side-$i$ core, block $1-i$ is nonzero.
\item Over the preimage of $X_{\rm cov}$ on $U^\circ$,
every point with both blocks nonzero is included, as is
every point with only block $i$ nonzero if its base point
misses the side-$i$ cores.
\end{enumerate}
\end{hyp}

Given the forms, imposing (a) and (b) over $U$ gives an
open having (c), since the excluded sets are closed
in $\operatorname{pr}^{-1}U$. This observation concerns the
cut only. A fixed-class argument may require a particular
choice of $W$ with further positivity properties.

On $W$ use the covered locus $\operatorname{pr}^{-1}\mathcal Z$
and the transition elements on contractions of homogeneous primes. Let
$\mathcal V$ be the resulting group with coefficients. Put
\[
       \pi[x,V,v]=[xS,S\otimes_R V,v],\qquad
       \Omega=\operatorname{tw}(\omega)
\]
and still use $T_i=\operatorname{tw}(-M_i)$ on $\mathcal V$.
Here the image is zero if the prime $xS$ is irrelevant,
since no specialization of it then lies in $W$. The prime
is well defined because $S$ is a polynomial algebra over
$R$. Projection into $U$ gives the null condition,
flatness gives exactness and the use of contractions
respects~\eqref{eq:symmove}. This proves that $\pi$ is
defined on classes and intertwines both twists.

For $\mathcal M_i$ of Hypothesis~\ref{hyp:glue}(ii) every
displayed generator after $\pi$ has the $1-i$ block nonzero
on its entire relevant support. For $A_i$ use the closure
condition in (b) and~\eqref{eq:simclass}. For the corrections
use the divisor condition in (b), including points away
from its core. Take the Koszul complex wedging with the
$h$ variables of this block. On a module $V'$ the terms
are sums of
\[
                V'\big(l(\omega-M_{1-i})\big),
                             \qquad 0\le l\le h,
\]
with multiplicities $\binom hl$.

All homology is irrelevant,
by the contracting homotopy at a nonzero coordinate. The
terms and subquotients are killed by the same prime, hence
the alternating sum is zero in the group with coefficients. This proves
\begin{equation}\label{eq:poscut}
              (\Omega T_{1-i}-1)^h\pi(\mathcal M_i)=0 .
\end{equation}

\subsection{The testing graph}\label{sub:generic19-2}

\sectionopening{In this subsection, we use the retracing locus of
Corollary~\ref{cor:fibre} to define a projective graph and an Euler
characteristic on it.}

Choose any side-zero site $c_*$. For the application of
Hypothesis~\ref{hyp:glue}(iv) to an occurrence we take
$f_{c_*}\ne0$. We impose no such condition on the universal
coefficient. Write $P_*\subset C_{c_*}$
for the embedded retracing gallery of
Corollary~\ref{cor:fibre}. Then $P_*\cong X_{D_0}$ is
smooth projective of dimension $m$. We take $\mathscr X$
smooth on a neighbourhood of $P_*$. On $W$ use the equations
\begin{equation}\label{eq:graphcut}
             a_0'v_{0,l}=a_1'v_{1,l},\qquad 1\le l\le h .
\end{equation}
Their common degree is $\omega-E$. No solution projects
to a divisor, since there the matching block is nonzero,
the matching form is nonzero and the other form vanishes.
Hence the further condition that the base point in
$\mathscr X$ lie in $P_*$ defines a closed subscheme of $W$.

Over $P_*$ the form $a_0'$ is a unit after trivializing
the lines. Thus the first block can be eliminated by
$v_{0,l}=(a_1'/a_0')v_{1,l}$. All nonzero second blocks are
allowed. When $a_1'$ vanishes the base point misses all
side-one cores and (c) applies. The second block must be
nonzero by (a). The elimination is valid in the rings of
the charts, so this describes the scheme structure. Taking the
quotient by the parameter tori, the torus for $G'$ and the
common scalar action gives the graph
\[
                  V_*=P_*\times\mathbf P^{h-1}
                      \xrightarrow{\ p_*\ } P_* .
\]
Indeed base transitions multiply all second-block coordinates
by the same line scalar. The ratios do not change and the
charts $v_{1,l}\ne0$ give the last Laurent trivializations.
The degree $\omega-M_1$ gives the ordinary $\OO(1)$ on the
second factor by these very ratios. Each $M_i$ comes from
the base, and $\tau$ is trivial.

Near this graph, descent along the grading torus identifies the
quotient of $W$ with an open subset of a projective space bundle
over a smooth neighbourhood of $P_*$ in $\mathscr X$. Indeed
after local trivialization on the base this is an open subset of the product with
$\mathbf P^{2h-1}$ by (a). Denote the graph inclusion there
by $j_*$. For a symbol $[z,V,v]$ on $W$ whose support meets
the graph, let $\mathcal F_V$ be the descended sheaf near
it.

The homogeneous prime $z$ lies over $U^\circ$, since it has a
specialization there. Its base point $x\in X_{\rm cov}$
has closure meeting $P_*$. Define
\begin{align}
    \mathscr D[z,V,v]&=
       [L j_*^*\mathcal F_V]\otimes\rho(\gamma_{c_*}(x)^{-1})v,
                  \label{eq:detclass}\\
    \delta&=\big(\chi(V_*,-)\otimes1\big)\mathscr D .\notag
\end{align}
Here $L j_*^*$ denotes the alternating Tor class on $V_*$.
Use zero for disjoint support. The expression is finite.
Indeed regular local rings of dimension $d$ have global
dimension $\le d$ by
\cite[Proposition 110.1, tag 00O7, p.~265]{CA}. All local
rings in the ordinary ambient neighbourhood are regular
of bounded dimension. The Tor sheaves are coherent by
finite syzygies and the graph is projective, as needed for
the Euler operation of~\eqref{eq:eulertest}.

Under~\eqref{eq:symmove}, if the support meets the graph,
both primes specialize to a common point of the graph. The
identification of their coefficients in~\eqref{eq:detclass} follows
from~\eqref{eq:framecomp} through this point. Irrelevant
modules give zero. Exact additivity follows from the long
exact Tor sequence. Thus the maps are well defined on
$\mathcal V$. There is an analogous map $D_*$ on the open
arithmetic group taking alternating restriction to $P_*$
and expressing the coefficients in the same trivialization. The two are
related by
\begin{equation}\label{eq:graphid}
                \mathscr D\pi(B)=p_*^*D_*(o(B))
                                      \quad (B\in\mathcal M).
\end{equation}

Indeed the polynomial extension near $V_*$ is flat pullback
from the base. Resolve a sheaf locally on the smooth base
and pull back its resolution. Restricting this complex to
the graph gives the same complex as restricting it first
to $P_*$ and pulling back under $p_*$, which is flat.
The identifications on Tor are natural and glue. A class
supported on a divisor gives zero on both sides.

\subsection{Restriction to the full retracing locus}\label{sub:generic19-3}

\sectionopening{In this subsection, we compare restriction to the retracing
locus with specialization at the chosen site and deduce
Theorem~\ref{th:det}.}

The following equality of coherent classes gives the required
support condition without imposing a separate bound on each
subvariety in~\eqref{eq:simclass}.

\begin{lemma}\label{lem:probeclass}
For each $B\in\mathcal M$, in $G_0(P_*)_{\C}\otimes H_*$
one has
\[
          D_*(o(B))=
              (L\iota_*^*\otimes1)\overline{R_{c_*}B}
\]
using the forgetful identification at the reference site.
\end{lemma}
\begin{proof}
By the prime filtration in Section~\ref{sec:sim}, it
suffices to check a shifted prime quotient with its coefficient.
If supported on a divisor both sides vanish, by
$R_{c_*}\iota_c=\mathbf1_{c=c_*}Z$. Otherwise use the
chart at $c_*$. After descent along the $G'$-grading and forgetting the
remaining scaling, the prime quotient yields the structure
sheaf of the strict closure of the corresponding product over
$s\ne0$, tensored by the line associated with its shift. Indeed
over $s\ne0$ the homogeneous prime is determined by the closed
integral support on the base. A prime meeting this open is
the contraction of its restriction. An empty intersection gives zero.

Write $\mathcal N$ for the resulting sheaf on this family.
Both $s$ and $s-1$ act injectively on it, by integrality
and density of the product over $s\ne0$. By
Lemma~\ref{lem:selfsite} the retracing locus extends as a
closed product $P_*\times\A^1$, with inclusions at $0,1$
respectively the retracing section and the given arithmetic
embedding. The action preserves the locus, as reversal
commutes with the scaling. We can therefore take alternating
Tor restriction of $\mathcal N$ to this product.

To check finiteness away from zero use smoothness near the
retracing locus on the base. At zero take a minimal free resolution
at a local ring $A$ of the family. Finitely generated
successive syzygies exist by noetherianity. Reducing modulo
$s$ still gives a resolution since $s$ is regular on $A$
and on $\mathcal N$, as seen by the two-term resolution
of $A/(s)$. It remains minimal.
But $A/(s)$ is a local ring on the smooth special tower,
so its global dimension is $\le2m$. Tensoring
the minimal resolution with the residue field shows that
all free modules above this bound vanish. We thus have
bounded coherent Tor sheaves on the product.

For $a=0,1$ take the alternating restriction from the
product to $s=a$ by cokernel minus kernel of $s-a$.
Applied to the preceding Tor class this gives the
alternating restriction of the ordinary fibre of
$\mathcal N$ to the corresponding copy of $P_*$. Indeed reducing a
local free resolution of $\mathcal N$ modulo $s-a$ still
resolves the fibre. Restricting the original resolution to
the product gives a complex on which multiplication by
$s-a$ is termwise injective. The long exact sequence on
homology gives exactly the claimed cokernels and kernels.
These sequences are intrinsic on Tor and hence glue.

The two fibre operations on $G_0(P_*\times\A^1)_\C$ agree.
In fact $P_*=X_{D_0}$ has the closed filtration by affine
cells used in Section~\ref{sec:localK}. Taking the product
with $\A^1$ again gives such a filtration. The ordinary
cell-generation argument there shows that the group is
generated by sheaves of the products of the closures with
$\A^1$. Their two fibres are identical with no kernel.
At $s=1$ this calculation gives $D_*$ and at $s=0$ it
gives the right side of the lemma, by~\eqref{eq:bcmap}.
Whenever the support meets $P_*$ in either fibre, its closure
on the base meets $C_{c_*}$. In that case both maps on coefficients
are $\rho(\gamma_{c_*}(x)^{-1})$ by~\eqref{eq:transfer}.
This proves the equality with coefficients.
\end{proof}

\begin{theorem}\label{th:det}
Under the hypotheses of Proposition~\ref{prop:simclasses},
Hypothesis~\ref{hyp:auxopen} and smoothness near $P_*$,
the construction gives the identities in parts
\textup{(i)}--\textup{(iv)} of Hypothesis~\ref{hyp:glue}
preceding~\eqref{eq:hard}, with $v_*=(-1)^m f_{c_*}$.
The nonzero condition on $v_*$ holds exactly when
$f_{c_*}\ne0$.
In addition the whole image of
$\mathcal V_0+\mathcal V_1$ under $\mathscr D$ is represented
by linear combinations of point classes with coefficients in $H_*$ on $V_*$.
\end{theorem}
\begin{proof}
Parts (i)--(iii) were proved in
Propositions~\ref{prop:simres}, \ref{prop:simclasses}
and~\eqref{eq:poscut}.

Let $z\in P_*$. By
Lemma~\ref{lem:probeclass},~\eqref{eq:labels},
\eqref{eq:actuallift} and Corollary~\ref{cor:fibre},
\[
      D_*(o(A_0))=[\OO_z]\otimes\mu_{00}v_*,
          \qquad D_*(o(A_1))=[\OO_z]\otimes b_0v_* .
\]
Indeed $\overline X_0=\mu_{00}p_0$ by summing over all
heights. The correction terms vanish on the graph by
\eqref{eq:graphid}. For $a\in\Lambda$, using that every
base twist fixes a point class, we have
\[
    \mathscr D P(T_{1-i})\pi(a A_i)
      = a(1)([\OO(1)]-1)^{h-1}p_*^*D_*(o(A_i)),
\]
where $\OO(1)$ comes from the projective factor.
Indeed only the summand of $P$ with exponent zero on
$T_{1-i}-1$ survives.

The outside factor is trivial there,
and $\Omega$ contributes the stated hyperplane twist
times a base twist. By the hyperplane calculation of
Subsection~\ref{subsec:realize} the right side is the point
class on the fibre with the indicated coefficient,
including for $h=1$. Taking Euler characteristic gives
exactly the three formulas of (iv). The point support
assertion follows on all of $\mathcal V_0+\mathcal V_1$
by linearity.
\end{proof}

\subsection{Choosing an open by a character}\label{sub:generic19-4}

\sectionopening{In this subsection, we give conditions on cones of degrees
which yield the open subset required in Hypothesis~\ref{hyp:auxopen}.}

We record sufficient conditions for a more restricted choice
of $W$. They are stated to include the primes of the affine
ring outside $U$ when relevant. At a homogeneous prime $y$
of either ring write $C(y)$ for the rational cone of degrees
of forms outside $y$. An integral degree belongs to it
exactly when a positive multiple occurs outside $y$, by
clearing denominators and multiplying. Each cone is
generated by the degrees of the homogeneous algebra
generators outside $y$, by expanding a homogeneous element
in monomials and using primality. Hence there are only
finitely many cones. Take interiors with respect to the
indicated rational spaces, equivalently after passing to
the corresponding real spans.

Let $F\subset D_\Q$ be the span of $\ell_0,\ell_1$ and
all the parameter directions. Choose a lift
$g^\flat=(g,l(g))$ for $g\in G'$ by a homomorphism $l$
and let $\eta=(\eta^X)^\flat$ for an ample degree
$\eta^X$ on $\mathscr X$.

\begin{prop}\label{prop:char}
Suppose the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If a homogeneous prime of $R$ has outside it a form
of degree $b_0H_0+b_1H_1$, $b_i\in\N$, $b_0+b_1>0$,
and another form with first degree
$j\eta^X+\sum b_i'\ell_i$, $j>0$, $b_i'\in\N$,
it belongs to $U$. Counts in $\N$ can be zero.
\item On a side-$i$ divisor, $H_{1-i}\notin C(y)$.
There are forms $a_i'\in R_{H_i}$ satisfying the two
nonvanishing conditions of Hypothesis~\ref{hyp:auxopen}.
\item At each $y$ over $\mathscr X$ in $U^\circ$, both
$H_i$ and $\eta$ belong to $C(y)$ and for every $g\in G'$
some $g^\flat+n\eta$ belongs to $C(y)$, $n\in\N$.
\item At such a $y$ over a side-$i$ core, no $M_i+uH_i$
with $u\in\N$ belongs to $C(y)$. Over $X_{\rm cov}$,
$M_0+M_1$ lies in the interior of $C(y)\cap F$ in $F$.
The same holds for $M_i$ whenever the covered point
misses the side-$i$ cores.
\end{enumerate}
Then Hypothesis~\ref{hyp:auxopen} holds with
\begin{equation}\label{eq:semist}
       W=\bigcup_{j>0,\ f\in S_{j\theta}}D(f)
\end{equation}
for an integral $\theta$ lying in the interior of $C(z)$
at every relevant homogeneous prime $z$ of $S$.

If $R_0=k$ the Proj of its ray algebra is projective over
$k$.
\end{prop}
\begin{proof}
Put $\alpha=\omega-E$. Describe the finitely many cones
for $S$ by finite lists of rational linear inequalities
$u\ge0$. Such lists follow by eliminating the nonnegative
coefficients of a linear combination of the generators,
successively comparing every lower bound with every upper
bound on an eliminated variable. For fixed rational $a,b$
and all sufficiently large $K$ every such $u$ with
$u(a)\ne0$ has the same sign on $Ka+b$ as on $a$.
Consequently membership of $Ka+b$ in any cone on the
list implies membership of $a$.

Use this first with $a=\alpha$, $b=\omega$ and then with
$a=K\alpha+\omega$, $b=\eta$, choosing large positive
integers $K,J$ in order. Set $\theta'=J(K\alpha+\omega)+\eta$.
Make a small rational perturbation preserving all strict
signs on the list and the positive last coordinate, avoiding
the kernels of all nonzero defining functionals. Clear
denominators to obtain $\theta$. Any cone containing
$\theta$ contains it in its interior and contains $\theta'$.
Any cone containing $\theta'$ in its interior contains
$\theta$. We may check nonvanishing of homogeneous
expressions on homogeneous primes, by taking the largest
homogeneous ideal in any given prime.

Let $z$ be a homogeneous point of~\eqref{eq:semist} and
$y=z\cap R$. Both $\alpha$ and $K\alpha+\omega$ belong to
$C(z)$ by the sign choices. Take a nonzero multiple of
$\alpha$ realized by a monomial outside $z$ in the variables
of~\eqref{eq:var} with homogeneous coefficient in $R$.
Such a term exists by expansion of a nonvanishing form.
If $b_i$ counts variables from block $i$, its coefficient
has degree $\sum b_iH_i$, and $b_0+b_1>0$.
For a monomial of degree $j\theta'$ with $j>0$ the total
count is $jJ(K+1)$, so the coefficient has degree
\[
                   j\eta+jJ E+\sum_i b_i' H_i
\]
for its counts $b_i'$. Its first degree is
$j\eta^X+\sum_i(jJ+P'b_i')\ell_i$. This proves $y\in U$
by (i), and gives (a).

If only block $i$ is nonzero, the monomials for
$\alpha,K\alpha+\omega$ use that block alone. Their
coefficients give
\[
                         H_i,\ KH_i+M_i\in C(y).
\]
The first membership is impossible on a side-$(1-i)$
divisor by (ii), which also gives the required vanishing
of the forms. The second is impossible over a side-$i$
core by (iv) and remains impossible under specialization,
since nonvanishing at a specialization implies nonvanishing
at the original point. This proves (b).

For (c), at any indicated $z$ over $y$ put
$F'=F+\Q\omega$. We have $\alpha\in C(z)$ by adding
$H_i$ to $\omega-M_i$ at a nonzero block. Also $\omega$
belongs to the interior in $F'$ of $C(z)\cap F'$.
For one block add $\omega-M_i$ to a neighbourhood of
$M_i$ in $F$ from (iv). For two blocks add $2\omega-M_0-M_1$
to such a neighbourhood of $M_0+M_1$.

Positive rescaling
supplies the last direction. Thus $K\alpha+\omega$ is
likewise interior in $F'$.
A defining functional of $C(z)$ vanishing on $\theta'$
must vanish separately on $\eta$ and $K\alpha+\omega$,
since both are in the cone. It vanishes on $F'$ by that
relative interior property. Using (iii) on $g$ and $-g$
shows it also vanishes on all $g^\flat$. Hence it is zero.
Thus $\theta'$ lies in the full interior, which proves
$z\in W$.

Finally $\bigoplus_{j\ge0}S_{j\theta}$ is finitely generated.
In a homogeneous polynomial presentation the nonnegative
exponent vectors together with $j$ satisfy integral
homogeneous linear equations. Their monoid is generated by
its nonzero coordinatewise minimal elements, by subtraction.
These are finite in number since any infinite sequence of
nonnegative integer tuples has an infinite coordinatewise
nondecreasing subsequence, by successive extraction in
each coordinate. Taking the homogeneous images proves
finite generation. By the last grading coordinate $S_0=R_0$.
As in Proposition~\ref{prop:oneRees} a Veronese gives
the projectivity assertion when $R_0=k$.
\end{proof}

These conditions do not assert
that twisting by $\omega$ has the fixed-class vanishing
property. The latter involves the particular covering and
representation, even on the span required in
Proposition~\ref{prop:exclusion}.

\section{Building the graded ring from formal charts}\label{sec:ring}

\sectionopening{In this section, we construct the simultaneous deformation of
Section~\ref{sec:sim} from the completed charts.}

For the graded ring of Section~\ref{sec:sim}, we prove
Proposition~\ref{prop:char} and obtain a globally generated positive multiple of
$\omega$ on the covered open. We choose the arithmetic precision
independently of the large integer $N$ in~\eqref{eq:critical}.

\subsection{Initial data and bounds}\label{sub:generic20-1}

\sectionopening{In this subsection, we specify the numerical bounds on the
filtrations needed in Theorem~\ref{th:simring} and distinguish them from the
precision required in Section~\ref{sec:divisors}.}

Keep $\mathscr X$, $X_{\rm cov}$, the cores, the coefficient trivializations and
the arithmetic lines of Section~\ref{sec:sim}, without a
choice of $R$ or $U$. Use disjointness on each side and
\eqref{eq:framecomp}. Assume $\mathscr X$ projective
integral, the two $\mathcal L_i$ generated by global
sections and $\eta^X\in G'$ a very ample degree. We write
$\mathcal J_i=(z_l)\OO_{B_i^\circ}$ for the ideal of the
endpoint coordinates of Section~\ref{sec:divisors}.
Each has positive weight at least $q_i$. Use the following
two hypotheses.

\begin{hyp}\label{hyp:raw}
\begin{enumerate}[label=\textup{(\alph*)}]
\item At each site $c$ on side $i$ the completion of
$\mathscr X$ along $C_c$ is identified with that of
$B_i^\circ$ along its core. Under the identification,
all $\mathcal L_g$ agree multiplicatively with completions
of linearized lines $\mathcal B_{c,g}$ satisfying
\eqref{eq:simlines}.
\item For $s>0$ as in~\eqref{eq:scale}, every point of
$\mathscr X$ whose closure meets $X_{\rm cov}$ and which
lies outside the side-$i$ cores admits a section of
$\mathcal L_i^b$, $b>0$, nonvanishing there, vanishing
modulo $\mathcal J_i^{\lceil sb\rceil}$ on the completed
charts of \emph{all} the side-$i$ cores. This is required
for each side, including at nonclosed points.
\end{enumerate}
\end{hyp}

Take $S_i$ in Lemma~\ref{lem:small} large enough to bound
the absolute heights $|r(y_a)|$ for the initial segments, including
those of mass zero. These bounds may be fixed before $Q$.
Use the notation of~\eqref{eq:simdegree} and put
$R_i=a_i S_i q_i$, a bound on the absolute fibre weights of
$\mathcal B_{c,\ell_{1-i}}$ at the fixed points.
With the integers from Lemma~\ref{lem:small}, for all
sufficiently large $N$ we have
\begin{equation}\label{eq:slopes}
      R_i<E_i,\qquad 50E_i\le P' s q_i,\qquad
                W_i\ge50(P'R_i+E_i).
\end{equation}
Indeed the final inequality follows by multiplying the
bound on $w_i$ by $N$ and using the bound on $e_i$.
An arbitrarily large multiple of a fixed positive integer
will be available for $N$. Here $s$ denotes the slope and
$s_c$ the individual degeneration parameters.

\begin{theorem}\label{th:simring}
Under the initial data and Hypothesis~\ref{hyp:raw}, for
every sufficiently large multiple $N$ of a fixed integer
there is a finite type graded domain $R$, with $R_0=k$,
satisfying Hypothesis~\ref{hyp:simult} and all conditions
of Proposition~\ref{prop:char}. The ring may be chosen so
that on the resulting covered open in $W$ a common positive
multiple of $\omega$ is generated by forms of $S$. For every
sufficiently large $j$, $S_{j\omega}$ contains two forms
algebraically independent over $R$, provided there are sites
on both sides.
\end{theorem}

\subsection{Isolating each core by one section}\label{sub:generic20-2}

\sectionopening{In this subsection, we construct sections separating the
cores on one side and use them to prescribe the jets in
Lemma~\ref{lem:simjet}.}

Fix a side $i$. The points in (b) of Hypothesis~\ref{hyp:raw}
are covered by a finite list of the specified nonvanishing
opens since every subspace of a noetherian space is
quasi-compact. Raise the corresponding sections $F_\alpha$
to a common degree $b\ell_i$, so their orders are at least
$n_0=\lceil sb\rceil$. For an empty list take $b=1$.
Let $J$ be the ideal generated by their local expressions in trivializations
of the line bundle.
Each core on this side is open and closed in $V(J)$. Indeed
the generic point of an irreducible component of $V(J)$ meeting
that core has closure meeting $X_{\rm cov}$, hence lies in the
union of side-$i$ cores by the nonvanishing criterion; conclude by
irreducibility and disjointness.

Include these sections in a generating system of
$\mathcal L_i^b$, with corresponding map
$\mathscr X\to\mathbf P^r$. The coordinate equations
corresponding to $F_\alpha$ generate an ideal $I$ there
with $I\OO_{\mathscr X}=J$.

\begin{lemma}\label{lem:simjet}
For fixed $g\in G'$ one can match compatible formal sections
of
\[
      \mathcal L_g\mathcal L_i^u\mathcal L_{1-i}^v
\]
on all cores of side $i$ by a single global section modulo
$\mathcal J_i^a$, for $a\ge1$, $u,v\ge0$ and
\[
                           u\ge a/s+C_g .
\]
One can at the same time arrange vanishing modulo $J$ on
the remaining components of its zero set.

Here $C_g$ depends only on the scheme, the side and the
generating systems, not on $u,v,a$.
\end{lemma}
\begin{proof}
Put
\[
  u=b q+e,\qquad 0\le e<b,\qquad n=\lceil a/n_0\rceil.
\]
Use the morphism $f:\mathscr X\to\mathbf P^r\times\mathbf P^{r'}$
defined by the above coordinates and a generating system of
$\mathcal L_{1-i}$. Use the same letter $I$ for the extended
ideal and put
$\mathcal F_e=f_*(\mathcal L_g\mathcal L_i^e)$.
It is coherent, since $f$ is projective by its
graph and the projectivity of $\mathscr X$. On affine opens
use the finiteness and affine equalizer argument of
Proposition~\ref{prop:oneRees}.

Prescribe the formal sections on the components in question
and zero on the remaining components. The open and closed
decomposition and cofinality of powers for ideals with
the same radical make this a section on the completion
along $J$. On each affine open of the product, the completion
argument of Proposition~\ref{prop:oneRees} gives a member of
the $I$-adic completion of the ordinary direct image.
That argument works for any fixed line, with the projective
map giving the needed cohomology finiteness.

The identification
commutes with restriction since it is induced by the maps
at every finite order. Twists pulled back from the product
factor out of the direct image by local trivialization.
Reducing the resulting compatible section gives a section of
\[
                    (\mathcal F_e/I^n\mathcal F_e)(q,v).
\]
Under evaluation on $\mathscr X$ this recovers the
prescription modulo $J^n$, hence modulo $\mathcal J_i^a$
at the cores by $n n_0\ge a$. We have not asserted surjectivity from the
completed direct image onto all sections of an individual
thickening.

It suffices to prove that
\begin{equation}\label{eq:simH1}
          H^1(I^n\mathcal F_e(q,v))=0
                        \quad(q\ge n+C,\ v\ge C)
\end{equation}
on the product. Consider the graded sheaf of algebras
$\mathcal A=\operatorname{Sym}(\OO(-1,0)^{\oplus l})$
with $l$ the number of chosen linear equations, acting
on $\bigoplus_{n\ge0} I^n\mathcal F_e$ by multiplication
by those equations; this module is generated by its
coherent degree-zero part.

Cover each of finitely many generating degree pieces by
finite sums of diagonal twists, which exist
by \cite[Lemma 16.1(2), tag 0B5T, p.~42]{COH} for the
ample diagonal line on the product. Extend the maps
$\mathcal A$-linearly with the corresponding grading
shifts. The kernel is locally finite over $\mathcal A$
by noetherianity on affine charts. It is generated by
finitely many coherent degree pieces, since we can use
the union of the degrees of generators on a finite affine
cover and take the entire components in those degrees.
Each component is coherent as a kernel in that degree.
Iterate for more steps than the size of the standard
affine cover.

The terms in degree $n$ are finite sums
of lines
\[
                         \OO(-n+c_1,c_2)
\]
for pairs from a fixed finite list, by the graded pieces of
the symmetric algebra. They have vanishing higher cohomology
after twisting by $(q,v)$ as in~\eqref{eq:simH1}, enlarging
$C$ for the list. Indeed this holds for all nonnegative
twists on the factors by \cite[Lemma 8.1, tag 01XT,
p.~16]{COH}. On a product apply it successively over the
standard affine charts of the other factors, obtaining
a free sum in degree zero and no higher terms. Equivalently
use the successive affine \v Cech complexes. The finite
cover by affine opens with affine intersections bounds the
cohomology of all coherent kernels. The long exact
sequences in the indicated finite resolution segment
therefore prove~\eqref{eq:simH1}.

For the finitely many $v<C$ use just the first projective
space, absorbing $\mathcal L_{1-i}^v$ in the sheaf pushed
forward. The same one-factor proof works with $q\ge n+C'$
for a common $C'$ for the finitely many $e,v$.
Since $bn\le a/s+b$, the asserted lower bound on $u$ with
$C_g$ sufficiently large implies these bounds on $q$.
The exact sequence of the quotient by $I^n\mathcal F_e$
now lifts the prescribed section to the ordinary direct
image with the twists, and hence to $\mathscr X$.
\end{proof}

In particular for each side choose a large common
$b_i'>0$ divisible by $b$. Use the lemma with $a=1$,
$g=0$, $v=0$, $u=b_i'$, prescribing the constant $1$
in the near-line trivialization at just one core $C_c$
and zero elsewhere. The resulting section $\sigma_c$ of
$\mathcal L_i^{b_i'}$ restricts to those constants on the
reduced cores and vanishes on the remaining zero set.
Thus
\[
                U_c=\{\sigma_c\ne0\},\qquad
              F_\alpha^{b_i'/b}/\sigma_c\quad\text{on } U_c
\]
give a neighbourhood and functions cutting out $C_c$
set-theoretically there. Indeed use a generating system
of $\mathcal L_i^{b_i'}$ including $\sigma_c$ and these
numerators. The preimage of the indicated projective
coordinate chart is projective over an affine space and
the functions come from the base. This is the neighbourhood
needed in Hypothesis~\ref{hyp:chart}.

\subsection{The homogeneous sections on a chart}\label{sub:generic20-3}

\sectionopening{In this subsection, we compare the filtrations of local
sections with the weight decomposition on the special fibre of
Proposition~\ref{prop:oneRees}.}

Fix $c$ on side $i$ and write $B=B_i^\circ$,
\[
        M_c(g)=H^0(U_c,\mathcal L_g),\qquad
        D_c(g)=H^0(B,\mathcal B_{c,g}).
\]
The line on $B$ corresponding to $\mathcal L_{\eta^X}$ on
$U_c$ is ample. Indeed on the reduced zero fibre of
the coordinate map to affine space it is ample by the
comparison with $\mathscr X$. The same holds on the
scheme fibre. Filter a coherent sheaf by powers of the
nilradical and apply the vanishing criterion
\cite[Lemma 17.1, tag 0B5U, p.~44]{COH} to this projective
fibre. Now \cite[Lemma 50.3, tag 0D2S, p.~150]{MM}
applies to our projective map.

It gives relative ampleness
on a neighbourhood of the origin. Translates of this open
cover the affine base, by positivity of the scaling weights.
The line is linearized. Since the map is quasi-compact,
relative ampleness follows on the whole base by
\cite[Lemma 38.4(1)--(3), tag 01VJ, p.~84]{Mor}.
The base is affine, so the line is ample by
\cite[Lemma 38.5, tag 01VK, p.~85]{Mor}. This proves
the remaining ample-line condition of Hypothesis~\ref{hyp:chart}.

For every fixed $g$ the completion proof in
Proposition~\ref{prop:oneRees} gives
\begin{equation}\label{eq:mg}
     \widehat {M_c(g)}\simeq\prod_b D_c(g)_b,\qquad
            \operatorname{gr}^b_{F_c} M_c(g)=D_c(g)_b ,
\end{equation}
using the ideal of the displayed base functions for $U_c$
and the section weights on $B$. Here $F_c^b$ is the preimage of
$\prod_{b'\ge b}D_c(g)_{b'}$, and these identifications are
multiplicative.

There is an additive lower bound $l_c(g)$ for the weights
in $D_c(g)$. Consider the scaling orbit of the generic
point of the integral $B$. It extends at zero over its
function field by projectivity over the positive coordinates.
The limit is fixed, hence a binary origin; let $l_c(g)$ be
minus the fibre weight of the line there.

On this affine
line over the function field a linearized invertible sheaf
has a homogeneous generator. Indeed the line is trivial over a
polynomial ring in one variable over a field. An invertible
function on its product with a Laurent parameter is a
constant times a power of the parameter, and the action law
makes the constant one. A nonzero homogeneous section of
weight $b$ therefore has order $b-l_c(g)\ge0$ on this orbit.

In particular
\begin{equation}\label{eq:addlow}
         l_c(\ell_i)=0,\qquad |l_c(\ell_{1-i})|\le R_i .
\end{equation}
The same orbit calculation at infinity from a point of the
projective core at which a homogeneous section is nonzero
gives an upper bound by minus the fibre weight at the
fixed limit there. Thus a homogeneous section of degree $u\ell_i+v\ell_{1-i}$,
$v\ge0$, nonzero on the core has weight $\le v R_i$.

If a formal section of degree $g$ vanishes modulo
$\mathcal J_i^a$, the same holds for each of its weight
coefficients. Indeed the restriction is a finite weight
sum by continuity of~\eqref{eq:mg}, and the ideal is
invariant. Each $z_l$ has order at least $q_i$ at zero on
the generic orbit. Hence the section has filtration at least
\begin{equation}\label{eq:orderlow}
                         l_c(g)+a q_i .
\end{equation}
Vanishing of a function on just the reduced core gives
filtration at least $1$ by Proposition~\ref{prop:oneRees}.
Hence $\sigma_c$ has weight-zero coefficient $1$ in the
near trivialization, while each $\sigma_d$ for $d\ne c$
on this side has zero weight-zero coefficient.

At every point of $B$ there is a homogeneous section of
$\mathcal B_{c,\ell_{1-i}}$ nonzero there with weight $n$,
$|n|\le R_i$. Indeed take the limit at zero of its scaling
orbit, which is a fixed point in the core. Choose a global
section of $\mathcal L_{1-i}$ nonvanishing at the corresponding
point of $\mathscr X$. Among its formal coefficients the
one of weight minus the fibre weight is nonzero there, since
only that weight can have nonzero evaluation at the fixed
point. This coefficient in~\eqref{eq:mg} is an ordinary
homogeneous section on $B$. It is also nonzero at the
original point, since its zero set is closed and invariant.
Thus the two distinguished lines on $B$ are globally
generated, with a finite list of bounded-weight sections
sufficing by quasi-compactness.

\subsection{Finite generation and all line degrees}\label{sub:generic20-4}

\sectionopening{In this subsection, we prove finite generation for the
multigraded modules of sections used in the construction of
Theorem~\ref{th:simring}.}

If $Y$ is
projective over a noetherian affine base, $D_1,\ldots,D_r$
are semiample invertible sheaves and $\mathcal F$ coherent,
then
\begin{equation}\label{eq:multimod}
          \bigoplus_{\mathbf n\in\N^r}
           H^0(Y,\mathcal F\otimes\textstyle\prod_j D_j^{n_j})
\end{equation}
is finite over the polynomial algebra over the base acting
by finite generating systems of fixed positive powers of
the $D_j$.
Separate the finitely many residue classes of
the exponents modulo those powers and absorb the remainders
into $\mathcal F$. Push to the product of projective spaces
by the generating systems.

The direct image is coherent as
above. Resolve it for more stages than the size of a
standard affine cover by sums of negative diagonal twists
as in the proof of~\eqref{eq:simH1}, now without a grading
on the sheaf. For all indices sufficiently large in every
coordinate, the vanishing on nonnegative twists used there
makes sections of the first term surject onto those of
the sheaf. These sections are generated from one lower
corner by ordinary multiplication of monomials. Outside
this region some index is bounded. Fix that exponent at
each of its finitely many possible small values and induct
on the other factors in~\eqref{eq:multimod}. With zero
factors this is proper coherent finiteness.

Apply this to
\[
                 \mathcal P=\N\eta^X+\N\ell_0+\N\ell_1
                              \subset G'
\]
on $\mathscr X$, $U_c$ and $B$. If two multi-indices
give the same degree, summing their section spaces into
one copy is a quotient, preserving finiteness. At a prime
of a complete such section algebra a nonzero value of a
section in degree $j\eta^X+\sum b_i\ell_i$ with $j>0$
and $b_i\ge0$ implies a nonzero value in a pure positive
multiple of $\eta^X$. Indeed express a high power of that
section before identifying degrees, using the finite
module generators. The first coordinate exceeds all
their first coordinates. Every summand then contains a
positive ample-ray generator, and one summand survives at
the prime. The same proof applies with a retained scaling,
using homogeneous components of the finite generators.

For each $c$ take the algebra and modules
\begin{equation}\label{eq:shiftree}
 \mathcal R_c=\bigoplus_{\substack{b\in\mathcal P\\l\in\Z}}
             s_c^{-l} F_c^l M_c(b),\qquad
 \mathcal E_c(g)=\bigoplus_{\substack{b\in\mathcal P\\l\in\Z}}
             s_c^{-l} F_c^l M_c(b+g).
\end{equation}
Modulo $s_c$ they give the corresponding
ordinary section algebra and modules of $B$ with their
weights by~\eqref{eq:mg}. Inverting $s_c$ gives those of
$U_c$ with Laurent coefficients. The algebra is finitely
generated and each module finite: the two ordinary
calculations are~\eqref{eq:multimod}. Lift homogeneous
generators modulo $s_c$ at their given weights, and ordinary
arithmetic generators at their additive lower weights
$l_c$. Use also $s_c$ and the defining base functions
of $U_c$ at weight $1$. These lists generate by the finite
subtraction in Proposition~\ref{prop:oneRees}. Explicitly
for a section at weight $l$ of actual degree $b'$ first
choose $a\ge\max(0,l-l_c(b'))$.

Subtract the leading lifts,
with powers of $s_c$ for the later weights, until the
remainder belongs to the $a$-th power of the base ideal
times $M_c(b')$, by the fixed-degree topology. It is then
generated at weight $a+l_c(b')$ by the defining functions
and ordinary generators. Multiplication by $s_c$ lowers to
the desired weight. This works first for the algebra and
then for each module, also just on the ample ray.

The Proj on that ray is exactly
Proposition~\ref{prop:oneRees} with ample line
$\mathcal L_{\eta^X}$. For any $g$, the ray module
shifted by $g$ sheafifies to a line there. Indeed at
zero and off zero it gives the corresponding line by
the same fraction computation as for functions, now
clearing denominators for sections. At a point over zero,
lift a generator modulo $s_c$ and apply Nakayama to give a
surjection from the local ring. Its kernel is zero modulo
$s_c$ by injectivity of $s_c$ on the localized module.
Nakayama again gives zero kernel. The multiplication maps
for two shifts are isomorphisms, since they are so at
zero and over $s_c\ne0$. All these identifications
respect scaling by the leading coefficient construction.

\subsection{Passing to one finite domain}\label{sub:generic20-5}

\sectionopening{In this subsection, we impose the local filtration conditions
simultaneously and construct the affine charts of
Hypothesis~\ref{hyp:simult}.}

Begin in
\[
       \bigoplus_{g\in G'}H^0(\mathscr X,\mathcal L_g)
                                 [s_c^{\pm1}:c\in\mathcal I].
\]
This is a domain by choosing multiplicative trivializations at the
generic point. Allow precisely the homogeneous expressions
\begin{equation}\label{eq:allow}
      f\prod_c s_c^{-n_c}\quad\text{of degree }(g,\mathbf n),
           \qquad f|_{U_c}\in F_c^{n_c}M_c(g)\quad
                                              \text{for every }c .
\end{equation}
They span a subalgebra by multiplicativity. The lower lift
of $f$ uses $\mathbf n=l(g)=(l_c(g))_c$; it is
multiplicative by additivity of $l$. We construct a finite type
subalgebra $R$ with the following lists. We permit further
finite enlargements by allowed homogeneous expressions.

\begin{enumerate}
\item Include the parameters and lower lifts of the full
$\mathcal P$-algebra of $\mathscr X$ and of its shifted
modules for shifts by either sign of each basis vector
of $G'$. These use finitely many generators by
\eqref{eq:multimod}. A prescribed finite list of other
arithmetic sections can also be included at lower weights.
\item At $c$ include generators supplying~\eqref{eq:shiftree}
and the modules for the same signed basis shifts after
inverting the lower lift of $\sigma_c$ and the other
parameters. Indeed a section over $U_c$ can be extended to
$\mathscr X$ after multiplying by a sufficiently high
power of $\sigma_c$, by clearing on a finite affine cover
and its overlaps. At $c$ multiplication retains the required
filtration since $\sigma_c$ has leading coefficient $1$
at weight zero. At the other sites choose lower weights.
These finite lists give the asserted generators on
localization. Conversely the inverse of $\sigma_c$ is
of filtration zero there, by its unit initial value.
Consequently every allowed expression after localization
respects the local filtration with its indicated
$c$-weight. The other parameter directions split off by
Laurent monomials.
\item For each $F_\alpha$ on side $i$ include its lift
at all same-side weights $n_0 q_i$ and at lower weights
elsewhere, allowed by~\eqref{eq:orderlow} and
\eqref{eq:addlow}. For each pair $c\ne d$ on that side
include a lift of $\sigma_c$ raising its weight at $d$
from zero to $1$ and leaving other lower weights unchanged.
\end{enumerate}
The degree-zero ring is $k$ since regular functions on
the integral projective scheme form a finite-dimensional
domain over the algebraically closed field.

Define $U$ by requiring that some homogeneous form with
first degree $j\eta^X+\sum b_i\ell_i$, $j>0$, $b_i\ge0$,
be nonzero, and that either all parameters be nonzero
or just one $s_c$ vanish and the lower lift of $\sigma_c$
be nonzero. These conditions give an invariant open.
On the Laurent open the complete $\mathcal P$-algebra
is present, with all parameter powers, and the first
condition is equivalent to nonvanishing of a pure positive
ample-ray section by~\eqref{eq:multimod} and its consequence.
The ray charts thus give $\mathscr X$. Near the divisor
$s_c=0$, inverting the prescribed lift and all other
parameters gives exactly~\eqref{eq:shiftree} in the indicated
degrees after removing the other parameter directions,
by the second list.

On reducing modulo $s_c$ we have
the complete $\mathcal P$-algebra on $B$ with its weight
grading. Again the nonvanishing criterion is equivalent to a
pure positive ample-ray criterion, now lifting the required
nonzero weight component. Over $s_c\ne0$ the analogous
argument is the one on $U_c$. These opens therefore
recover the full single-site family.

This identification retains the entire torus torsor associated with $G'$.
On any affine ray chart, localize by a nonzero homogeneous
ray section. The part of first degree zero gives the
ordinary chart ring. The signed basis shifts give exactly
the corresponding line modules on that chart by the first
two lists and the ray computation. Every other localized
homogeneous element represents a section of its line
module by~\eqref{eq:allow}. Conversely any such line module
is the product of the signed basis modules, since on the
affine chart sections compute tensor products of the
invertible sheaves.

The identifications are injective by the
generic trivializations, or directly by localization in
the section rings. They identify the graded algebras of the torsors, with
the exact linearizations of~\eqref{eq:simlines}. This
proves Hypothesis~\ref{hyp:simult}. The proof also shows
that finite enlargements by allowed expressions preserve
these identifications of torsors on the opens defined by the
same rule.

\subsection{Cones of degrees at homogeneous primes}\label{sub:generic20-6}

\sectionopening{In this subsection, we control the cones of degrees in
Proposition~\ref{prop:char}, including those at primes outside the original
open subset.}

We verify Proposition~\ref{prop:char}. Include one more
finite list before choosing the character. For each side
take finite positive-degree homogeneous generators $a$
of $\bigoplus_{n\ge0}H^0(\mathscr X,\mathcal L_i^n)$ over
$k$, available from~\eqref{eq:multimod}. At $c$ on that
side each such generator of degree $n\ell_i$ has finitely
many values $\beta$ on $C_c$ in the near-line
trivialization. Indeed the core is reduced projective
with finitely many irreducible components. The section
\begin{equation}\label{eq:corepower}
                  \prod_{\beta}
                  (a^{b_i'}-\beta^{b_i'}\sigma_c^{n})
\end{equation}
vanishes there, so has filtration $\ge1$ at $c$. Include its lift at weight $1$ there and at lower
weights elsewhere. Its lower lift is now divisible by
$s_c$, also when the expression is identically zero.

Suppose a homogeneous prime $y$ of $R$ contains $s_c$,
where $i=i(c)$, and admits a nonvanishing form of degree
$b_0H_0+b_1H_1$ as in (i) of Proposition~\ref{prop:char}.
At a side-$j$ site the lower weight of its underlying
section is at least $-P'b_{1-j}R_j$. The prescribed weight
is $-b_{1-j}(W_j+E_j)$.
Thus the form is its lower lift
times nonnegative powers of parameters by~\eqref{eq:slopes},
with a strictly positive power of $s_c$ if $b_{1-i}>0$.
It follows that $b_{1-i}=0$, proving also
$H_{1-i}\notin C(y)$. No parameter of the other side
can vanish, by the same argument.

A lower lift of a positive power section on side $i$
is nonzero at $y$, hence so is the lower lift of one
generator $a$ above. By~\eqref{eq:corepower} the lower
lift of $\sigma_c$ must be nonzero. Otherwise the product
would put a power of the lower lift of $a$ in the prime.
Since the lower lift of $\sigma_c$ is divisible by
$s_d$ for any other site $d$ on the same side by the
third list, no other parameter vanishes. This gives
precisely (i) once the nonvanishing of a form with the
mixed ample degree there is included.

Take $N$ a sufficiently large multiple of both $b_i'$.
Use for $a_i'$ the section
\[
               \Big(\sum_{c:\ i(c)=i}\sigma_c\Big)^{P'/b_i'}
\]
lifted at $H_i$. Indeed it is obtained from its lower lift
by nonnegative parameter powers by~\eqref{eq:slopes}.
Its initial value is $1$ at each corresponding divisor,
meaning the constant function on the entire chart in the
trivialization of the near line. It is also nonzero over
every matching core on the Laurent open. This proves (ii).
If a side is empty the nonvanishing conditions for that
side are void.

Over $x\in\mathscr X$ on $U^\circ$ we can take any
section of $\mathcal L_i^{P'}$ nonzero at $x$ and use the
same lower-weight calculation for $H_i$. An ample-ray
section with lower weights gives $\eta$ in the cone.
For a signed basis shift, high ample twists are generated
by sections, as also follows by twisting the surjection
of \cite[Lemma 16.1(2), p.~42]{COH} until the source
is generated. Their lower lifts are in the ring. Products
give every $g^\flat$ with a large multiple of $\eta$ added.
This proves (iii).

Over a side-$i$ core, a form of degree $j(M_i+uH_i)$,
$j>0$, $u\ge0$, would have line degree
\[
              j(P'+1+uP')\ell_i + j\ell_{1-i}
\]
and weight $jE_i>jR_i$ at the site. By the upper weight
bound on the core each term of the formal expansion vanishes
there, so such a form vanishes on the core.

It remains to check the two relative interiors in (iv).
We prove the stronger assertion that for every fixed
integral shift
\[
            \gamma=(u\ell_i+v\ell_{1-i},\mathbf n)
\]
the indicated large multiples plus $\gamma$ are realized
outside the prime, without a further denominator. The
lower lifts of sections of $\mathcal L_i^a\mathcal L_{1-i}^b$,
$a,b\ge0$, suffice to reach any auxiliary weights bounded
above on the two sides respectively by $-bR_i,-aR_{1-i}$,
by multiplying by parameters. We may take these sections
nonzero at the given point by global generation.
For $j(M_i+M_{1-i})+\gamma$ the first exponents are
$j(P'+2)+u$ and $j(P'+2)+v$. At sites of side $k$
the auxiliary coordinates are $j(E_k-W_k)+n_c$.
The preceding bounds hold eventually since
$W_k>E_k+(P'+2)R_k$ by~\eqref{eq:slopes}.

Over $X_{\rm cov}$ outside the side-$i$ cores choose an
$F_\alpha$ of that side nonvanishing at the given point.
For $jM_i+\gamma$ use $l=\lfloor jP'/b\rfloor$ copies
of its lift in the third list and use the elementary
lower lifts for the remaining exponents
$j(P'+1)+u-lb,\ j+v$, which are eventually nonnegative.
It suffices that
\[
 \begin{aligned}
        j E_i+n_c &\le l n_0 q_i-(j+v)R_i
                                   &&(i(c)=i),\\
        -jW_{1-i}+n_d &\le -(j(P'+1)+u)R_{1-i}
                                   &&(i(d)=1-i).
 \end{aligned}
\]
The first follows since $l n_0 q_i\ge jP's q_i-n_0q_i$
and $P's q_i\ge50E_i$, $E_i>R_i$. The second follows
since $W_{1-i}>(P'+1)R_{1-i}$. Lower to the exact weights
using the parameter units. The bounds on $j$ for a fixed
shift work simultaneously at all these points by the
finite lists. Taking shifts by both signs of generators
of $F$ and rescaling proves the relative interiors and
completes (iv).

\subsection{Generation on the covered open}\label{sub:generic20-7}

\sectionopening{In this subsection, we construct homogeneous forms of a
common degree which generate a positive multiple of the twist $\omega$ of
Section~\ref{sec:cut}.}

We make the last finite enlargement before using
Proposition~\ref{prop:char}. We need actual multiples of
$\omega$ on the divisors, including points where only one
block is nonzero. Fix a site $c$ of side $i$ and take
$uM_i+vM_{1-i}$ with $0\le v\le u$, $u>0$. Its first
exponents and auxiliary weights on the two sides in order
are
\begin{equation}\label{eq:genord}
 \begin{aligned}
        a&=(P'+1)u+v, & b&=u+(P'+1)v,\\
        l&=uE_i-vW_i, & n&=vE_{1-i}-uW_{1-i}.
 \end{aligned}
\end{equation}
Let $\sigma$ be any section of $\mathcal L^{a_i b}$ of
section weight $l$ on $B$. We can make a positive power
of it the coefficient at $c$ of an allowed form of the
corresponding multiple of this degree. Indeed by
\eqref{eq:slopes}
\[
            l+bR_i\le 2uE_i<a s q_i,\qquad
                   n+aR_{1-i}\le0 .
\]
For the first use $W_i>(P'+1)R_i$ and $E_i>R_i$. For the
second use $v\le u$ and
$W_{1-i}\ge E_{1-i}+(P'+2)R_{1-i}$.

For large $j$ prescribe $\sigma^j$ on the completion at $c$
and zero on all other same-side completions. Use
Lemma~\ref{lem:simjet} with first exponents $ja,jb$ and
precision
\[
                       A_j=\lfloor2juE_i/q_i\rfloor+1 .
\]
Indeed $ja\ge A_j/s+C_0$ eventually by the strict inequality.
By~\eqref{eq:orderlow} the error has weight at least
$-jb R_i+A_j q_i>jl$. On the other side $-jaR_{1-i}\ge jn$. Thus~\eqref{eq:allow} holds
and the leading coefficient at the specified weight is
$\sigma^j$.

At each site take in $B$ the union of the nonvanishing
opens of sections as above, first just for $v=0$, then for
all $0\le v\le u$. For each of the two unions choose a
finite subcover by noetherianity. Include the corresponding
finite lists of allowed forms just constructed. The second
union covers $B$. Indeed at any point choose a nonvanishing
section of $\mathcal L^{a_i}$ with weight $n_*$ satisfying
$|n_*|\le R_i$, as proved after~\eqref{eq:orderlow}. Take
\[
              u=W_i+(P'+1)n_*,\qquad v=E_i-n_* .
\]
Then $0<v<u$ by~\eqref{eq:slopes} and
\[
           b=W_i+(P'+1)E_i,\qquad l=b n_* .
\]
The $b$-th power of this section is the one required.
We make no such covering claim for the first union.

Now choose the character as in Proposition~\ref{prop:char}.
At a covered homogeneous point of $W$ above the Laurent open,
$\omega$ belongs to the cone by the relative interior
argument of that proof. Over a divisor of side $i$, block
$i$ is nonzero. If both blocks are nonzero, use the second
union and multiply the corresponding form by the powers
of nonvanishing variables prescribed by the counts
$u,v$, including the multiplier used to lift. This gives
a nonvanishing form in a positive multiple of $\omega$.
If only block $i$ is nonzero, the monomial argument for
$K\alpha+\omega$ in Proposition~\ref{prop:char} gives a
form nonvanishing below in degree $j(KH_i+M_i)$ for some
$j>0$. Since $H_i$ has trivial line and zero
auxiliary weight on this divisor, the corresponding point of
$B$ belongs to the first union. We have included a form
of degree a positive multiple of $M_i$ nonvanishing there.
Multiplying by a power of a nonvanishing variable gives
the required multiple of $\omega$ also in this case.
The homogeneous prime test and a finite subcover followed
by a common multiple of the degrees give one generated
positive multiple on the entire covered open.

In fact over the covered Laurent open, for any fixed
integral shift $\gamma$ in the span over $\Z$ of the two
first degrees and all parameter directions, there are
sections of degree
\[
                         (j-1)\omega+\gamma
\]
nonvanishing at each such point of $W$ for every
sufficiently large $j$, uniformly there.
For one nonzero
block $i$ use $j-1$ copies of its nonvanishing variable
and an actual coefficient in degree $(j-1)M_i+\gamma$,
available by the shifted-degree proof of (iv) since the
base misses that side's cores. With both blocks nonzero
take $\lfloor(j-1)/2\rfloor$ copies from each and one more
from the first if needed. Use the same proof for $M_0+M_1$
with fixed shift $\gamma$ or $\gamma+M_0$.

Choose such a monomial term $m'$ with $\gamma=E$ over
the graph and take
\[
                  m'a_0'v_{0,1},\qquad m'a_1'v_{1,1}.
\]
Both have degree $j\omega$, and with sites on both sides
their coefficients are nonzero in the domain. The two variable
exponent vectors are distinct with the same positive
coordinate sum, hence linearly independent over $\Q$.
All products with different exponent pairs have different
variable monomials. This proves algebraic independence
over $R$ and finishes the proof of
Theorem~\ref{th:simring}.\hfill$\square$

A pencil of independent sections does not by itself
produce a member smooth along the test graph. Moreover
the arithmetic application needs charts with their
completed lines, sections of the stated vanishing orders
and the transport comparisons of Sections~\ref{sec:galleries}
and~\ref{sec:divisors}. Theorem~\ref{th:realized} supplies
these data separately from the coefficient argument.

\subsection{A member smooth along the graph}\label{sub:generic20-8}

\sectionopening{In this subsection, we use the tangent directions of
galleries to construct a hypersurface containing the graph of
Section~\ref{sec:cut} and smooth along it.}

In the situation of Theorem~\ref{th:simring}, suppose
$\mathscr X$ is smooth near the retracing locus $P_*$ on side zero
used in Section~\ref{sec:cut}. Let $\mathfrak z\subset S$ be
the homogeneous prime of the closure of the inverse image in the torus torsor
of the graph $V_*$. This is integral by its product
description in~\eqref{eq:graphcut} and Laurent trivializations.

\begin{prop}\label{prop:smoothcut}
For every sufficiently large integer $j$ there is a form
$F\in S_{j\omega}\cap\mathfrak z$ giving a hypersurface
smooth along $V_*$ in the ordinary neighbourhood used
in~\eqref{eq:detclass}. In particular for each maximal
relevant homogeneous prime $\mathfrak m\supset\mathfrak z$
and each $b\in S\setminus\mathfrak m$,
\[
                            bF\notin\mathfrak m\mathfrak z .
\]
\end{prop}
\begin{proof}
Write $Y=P_*=X_{D_0}$ and let $\eta_Y$ record the middle
chamber of a retracing gallery by the bounded lattices of
Section~\ref{sec:opposite}. We prove two facts on the dependence on the point of $Y$:
on the rank of the last chamber differential, and on
coefficients of sections on the fibres of $\eta_Y$.

Fix a middle chamber $q=i_0\dot v I$, $i_0\in I$, among
those reached. Only finitely many $v$ occur by the positive
paving. Put $d(q)=\ell(v)$. All such chambers with given $v$
lie in a projective set $Q_v$ with $\dim Q_v\le\ell(v)$,
namely the endpoint image of a reduced tower for $v$.
Indeed translate an all-crossing gallery by $i_0$ and use
a common lattice bound for the finitely many words.

Take the $\ell(v)$ negative real affine roots $\beta$
with $v^{-1}\beta>0$. They count the separating
walls, which are crossed once by a generic segment from
the base alcove to its $v$-translate and must be crossed
by any gallery. Each curve
\[
                       H_\beta(u)=i_0x_\beta(u)i_0^{-1}
\]
fixes $q$ by conjugation to a positive root subgroup.
Given a retracing gallery over $q$, fix its first $m$ steps
and translate the suffix by $H_\beta(u)$. This is a curve
in the ordinary full tower through our point since the
side-zero twist is trivial. Its endpoint is $H_\beta(u)I$.
Regularity near zero follows by successively using the
panel maps of Section~\ref{sec:galleries}.

At each step
a right change in $I$ of the previous lift acts on the
projective column through the reduction torus and simple
root entry. Choose the nonzero pivot at zero and then
continue on its chart. Only finitely many coefficients
are needed even if $i_0$ has an infinite positive tail.

Near zero write $h_\beta(u)$ for the negative representative
of this endpoint. The vectors of derivatives of the
endpoint coordinates $z_1,\ldots,z_r$ along these curves
are independent of the chosen initial gallery reaching $q$. They
are linearly independent over $k$. Indeed let $\mathfrak p_I$
be the space of matrices preserving all the standard
lattices by inclusion, invariant by conjugation by $I$.
Differentiating the forbidden entries in
$H_\beta(u)^{-1}h_\beta(u)\in I$ gives
\[
             h_\beta'(0)-i_0 x_\beta'(0)i_0^{-1}
                                    \in\mathfrak p_I .
\]

For $\beta=\alpha+n\delta$ the derivative before conjugation
is $x_\beta'(0)=t_{\rm loop}^n E_\alpha$, nonzero by primitivity in
Section~\ref{sec:model}. For $n<0$ its entries at that
level are forbidden by integrality. For $n=0$ the negative
root shift is strictly below the allowed flag. Distinct
roots give distinct levels or distinct shifts, hence
independence modulo $\mathfrak p_I$. In particular there is a subspace $U_q\subset k^r$
of codimension $\ge d(q)$ such that
\begin{equation}\label{eq:conormal}
           \sum_l b_l\,dz_l=0\quad\Longrightarrow\quad
                                      (b_l)_l\in U_q
\end{equation}
at \emph{every} point of $Y$ over $q$, testing differentials
on the full tower. Use the annihilator of the vectors just
constructed.

For the second assertion take the line from the first $m$ steps,
$\mathcal L=\bigotimes_{l\le m}\OO_l(1)^{c_{s_l}}$ on $Y$.
Any system of sections of a power of this line without
common zero has finite projective image on each fibre
over $q$. Translate this fibre to the one over $\dot v I$
by $i_0^{-1}$. This preserves the ordinary edge lines, since
left translation of chamber lifts leaves their
right transitions unchanged. The successive torus ratios
therefore give the same edge lines by~\eqref{eq:degrees},
up to a constant change of the initial trivialization. The
translation and its inverse are regular by the same
panel calculation.

The latter fibre is invariant by scaling. The fibre weight
of $\mathcal L$ at each of its fixed points is the same,
namely $-r(v)$ by telescoping. Extend the orbit of any
point to $\mathbf P^1$ by projectivity. The pulled-back
line has degree zero: choose homogeneous generators
on the two affine lines as in~\eqref{eq:addlow}. The
transition on the overlap is a constant times a monomial
whose exponent up to sign is the difference of the two
weights, hence constant. Each section of any
power gives a constant on this orbit in a global trivialization.
The corresponding projective image lies among the images
of the finitely many fixed points. This proves the second
fact, without requiring the system of sections itself to
be equivariant.

Now apply Lemma~\ref{lem:simjet} with precision two on
side zero, using $g=0$, $v=0$ and a common sufficiently
large exponent $b$. Lift the endpoint functions $z_l$
in the near trivialization at $c_*$, with zero on the
other same-side completions. Their lower lifts $\pi_l$
in $R$ have the same degree $\gamma=(b\ell_0)^\flat$.
They vanish over $Y$ on the Laurent open. Their
differentials on $\mathscr X$ there correspond to those
of $z_l$ up to a common invertible factor. Indeed the
square of $\mathcal J_0$ lies in the square of the maximal
ideal at each point, and derivatives of the transition functions
are multiplied by the vanishing sections.

By the uniform shifted nonvanishing in the proof of
Theorem~\ref{th:simring} choose finite-dimensional systems
\[
                 A\subset S_{j\omega-\gamma},\qquad
                 B\subset S_{(j-1)\omega+E}
\]
separately without common zeros on the graph, for $j$
sufficiently large. The two restricted lines there are
\[
       \mathcal L^{ja_0(P'+1)}\boxtimes\OO(j),\qquad
       \mathcal L^{((j-1)(P'+1)+1)a_0}\boxtimes\OO(j-1)
\]
by~\eqref{eq:simlines},~\eqref{eq:simdegree} and the
graph description. Thus for fixed middle chamber $q$
and fixed projective coordinate $u\in\mathbf P^{h-1}$ the
pair of evaluation functionals of these systems has just
finitely many values up to scalars by the second fact.

Let $e_b=a_0'v_{0,b}-a_1'v_{1,b}$. Use the coefficient
space $D'=A^r\oplus B^h$ of dimension $n$ to form
\[
               F=\sum_l A_l\pi_l+\sum_b B_b e_b
                       \in\mathfrak z\cap S_{j\omega}.
\]
At $(x,u)\in V_*$ the differential vanishes precisely if
\[
          B_b(x,u)=0\quad(1\le b\le h),\qquad
                   \sum_l A_l(x,u)d\pi_l(x)=0 .
\]
Indeed use a nonzero second-block coordinate as projective
pivot. The $h$ first-block ratios are free and their
derivatives give $a_0'$ times the respective $B_b$.
The differentials of coefficients have zero multipliers,
and the base differential pulls back injectively by the
local product projection.

This bad locus in $V_*\times D'$ is closed because the
differential on the zero scheme is intrinsic with values
in the cotangent bundle tensored by the line. Its image
under $(x,u,d)\mapsto(\eta_Y(x),u,d)$ is closed by
properness. Over fixed closed $(q,u)$ each possible pair
of nonzero evaluations gives a surjection
$D'\to k^r\oplus k^h$ by independent choices in the
coefficient spaces. The exceptional vectors for that pair belong
to the inverse image of $U_q\oplus0$ by~\eqref{eq:conormal}.
This is unchanged by rescaling the evaluations. Their
finite union thus has dimension $\le n-d(q)-h$.

Stratify the middle image by the least dimension $d$ of
any of the finitely many $Q_v$ containing the point.
Each stratum is locally closed of dimension
$\le d\le d(q)$. Over its product with $\mathbf P^{h-1}$
the dimension of the bad image is therefore at most
\[
                    (d+h-1)+(n-d-h)=n-1 .
\]
Closed fibre bounds suffice here. On dense
affine opens of an irreducible component and its image
closure use the inclusion of finite type domains
$A_0\subset B_0$. Their dimension difference is the
relative transcendence degree $t$ by
\cite[Lemma 116.1, tag 00P0, p.~276]{CA}.

After passage
to the base fraction field, a finitely generated domain
is finite over a polynomial ring in $t$ variables.
Indeed in any polynomial dependence of the generators
replace each generator except the last by its difference
with a high power of the last.
Taking the powers to have
exponents successive powers of an integer larger than all
exponents in the relation, with weight one for the last
variable, makes the highest substituted power unique.
The leading coefficient is a nonzero scalar, giving
integrality over the shortened list. Iterate. Clearing
denominators gives the finite inclusion from a polynomial
ring over a localization of $A_0$ after shrinking its
spectrum.

Every closed fibre there has dimension $\ge t$ by lifting a chain of primes in the polynomial fibre.
For the first prime localize at it and take a maximal
ideal of the integral extension. Its contraction is maximal
since a subring over which a field is integral is a field.
Repeat after quotienting by each prime already lifted.
This proves the required dimension inequality.

Thus the projection to $D'$ has closure of dimension
$<n$, and we choose coefficients outside
it. At each graph point the resulting section cuts a
smooth hypersurface since its differential does not vanish
in the smooth ambient neighbourhood. Equivalently the
local equation belongs to a regular system of parameters.
Finally each maximal relevant homogeneous prime over
$\mathfrak z$ corresponds by Laurent descent to a closed
point of the graph with its torus orbit. Given $b$ outside that prime
there is a closed point on the orbit at which
$b\ne0$. At that point $d(bF)=b\,dF\ne0$, whereas every
element of $\mathfrak m\mathfrak z$ has zero differential.
This proves the claimed affine condition.
\end{proof}

\subsection{A geometric criterion for the deep estimate}\label{sub:generic20-9}

\sectionopening{In this subsection, we combine Theorems~\ref{th:simring}
and~\ref{th:det} to give sufficient geometric conditions for the estimate of
Hypothesis~\ref{hyp:single}.}

Write $G_0$ for a Chevalley group with connected diagram
of rank at least two, coroot lattice as cocharacter lattice,
and $L_0=|\Phi^+(G_0)|$. Use the fourfold
product in Hypothesis~\ref{hyp:single}. Write $y$ for the
displayed product element, $m=\ell(y)$, fix its reduced word,
and take
\[
                 R>J+m,\qquad h=4L_0+1 .
\]
Here $R$ is the word bound of
Subsection~\ref{subsec:transport}. Thus $h$ exceeds the
number of positive roots of the product, independently of
the word length. Write $H_*$ for the sequence space of the
product action $\sigma$ used for testing occurrences in
Section~\ref{sec:interval}.

\begin{cor}\label{cor:geometric}
Use the order of primes, full words, $Q$ and ramification
of Hypothesis~\ref{hyp:single}. Suppose for each prime and
word we can fix the integral heights of
Section~\ref{sec:localK} independently of the field, using
the same heights on repeated factors. Fix also $R$, the
precision $P$, the bounds $S_i$ on the heights of all endpoints of
initial segments, and the constant $K$ before varying the field.

Suppose the following data exist at every place in that range.
\begin{enumerate}
\item There is a finite free chamber quotient as in
Section~\ref{sec:sim}, with $\rho=\sigma|_\Gamma$,
and the initial data and Hypothesis~\ref{hyp:raw}, with
smoothness near the retracing loci on side zero. Require
\eqref{eq:scale} with $K$ uniform over these fields.
\item There are the comparisons of coefficient trivializations and paths of
Section~\ref{sec:sim} for the indicated word bound, including
the overlap in Hypothesis~\ref{hyp:precision}. This includes
the incidence and the convention for changing coefficients at each reachable chamber,
the closed path and pushforward comparisons, and multiplicative
compatibility of the completed line identifications. Fix these
data, the slopes $A,e_i,w_i$ of Lemma~\ref{lem:small} and one
site of side zero before choosing the dilation.
\item For arbitrarily large permitted $N$ of
Theorem~\ref{th:simring} use the forms, open $W$ and
graph and degree map with coefficients constructed above. Require that a class
$\phi$ fixed by $\Omega$ whose restriction $\mathscr D\phi$
to the graph is a linear combination of point classes with coefficients
in $H_*$ has degree $\delta\phi=0$. It suffices
to require this for the particular sum
$\phi=\phi_0+\phi_1$ in the proof of
Proposition~\ref{prop:exclusion}, for every proposed
occurrence at this $N$.
\end{enumerate}
Then Hypothesis~\ref{hyp:single} holds with $M=4L_0+1$
and Hypothesis~\ref{hyp:deep} follows.
\end{cor}
\begin{proof}
By Lemma~\ref{lem:profiles} both signed distributions have total
mass zero and first nonzero moments of the same sign.
Use Lemma~\ref{lem:small} and choose a common permitted
$N$ sufficiently large for that lemma, the local
calculation of Lemma~\ref{lem:divide} and
Theorem~\ref{th:simring}. In particular this choice is made
before testing $t=r_0r_1$. The uniform upper bound on $t$
uses only the fixed signed distributions, the bounds $S_i$, $h$ and
$K$.

If $t$ occurs, take a nonzero $\xi_0\in U_J$ with
$C_yC_y^*\xi_0=t\xi_0$ and
$\xi_1=t^{-1/2}C_y^*\xi_0$. Then $\norm{\xi_1}=\norm{\xi_0}$ and
$\xi_1\in U_{J+m}$ by triangularity and the expression of
$N_s$ in $B_s$. Put
\[
                 f_i(gI)=\sigma(g)\xi_i .
\]
These functions are well defined by pointwise $I$-invariance,
are equivariant and nowhere zero, and have the required
short word expressions. Indeed each $B_s$ on a vector
gives $Q^{-1/2}$ times the whole-panel sum on its function,
by summing over the $Q+1$ right cosets of the panel.
This sends the initial sign vectors to functions annihilated by
every finite panel sum. Their translates need only lie in the
specified span, since an affine panel operator need not preserve
the finite sign space. The two operator equations
in Theorem~\ref{th:reeres} now hold with the respective
orientations, simply by applying $\sigma(g)$ for every $g$.
No evaluation of an $L^2$ function at a chamber occurs.

Theorem~\ref{th:localK} supplies Definition~\ref{def:lift}.
Theorems~\ref{th:simring} and~\ref{th:det} give all the
remaining identities of Hypothesis~\ref{hyp:glue}. The
class constructed by the difference of powers is fixed
and has point restriction by Theorem~\ref{th:det}. The
last assumption of the corollary thus contradicts its
computed nonzero degree, exactly as in
Proposition~\ref{prop:exclusion}. This proves the omission,
and Proposition~\ref{prop:singleomit} proves the last
assertion.
\end{proof}

Fix the data of (1)--(2), the slopes and a sufficiently large
permitted $N$. The point restriction is automatic on
$\mathcal V_0+\mathcal V_1$ by Theorem~\ref{th:det}. For every
occurrence at the designated $t_N$ the corresponding sum
$\phi_0+\phi_1$ has nonzero degree. Consequently the restricted
version of (3) at this $N$ amounts to the absence of that
particular occurrence, with the converse vacuous. The requirement
for arbitrarily large $N$ therefore asks for omission along an
unbounded subsequence of prescribed tests. These omissions imply
Hypothesis~\ref{hyp:single}. We have no converse from the omission
of an unspecified value in the interval.

No assertion here makes the point restriction automatic on all
fixed classes. The broader version of (3) would give an independent
way to exclude the specified values. Smoothness along the graph
and positivity alone cannot yield it for arbitrary coefficients, by
Proposition~\ref{prop:failure}.

\paperpart{Cyclic ascent of the sign spectrum}\label{part:generic4}

\section{Arithmetic matching for cyclic sign ascent}\label{sec:loops}

\sectionopening{In this section, we compare the ordinary and twisted
conjugacy classes that contribute to the trace identity of
Section~\ref{sec:trace}. We keep track of the point of the adelic quotient
fixed by each loop.}

We use a regular translation at one place and an auxiliary test at a second
place. To descend the fixed points we apply the Hasse principle for simply
connected groups. Theorem~\ref{th:reduction} uses this argument for the
general split model only through its application to simply connected groups.

Take any simply connected split semisimple $G$ of positive rank
as in Section~\ref{sec:model}, including products. This section
also applies to every standard derived Levi. Fix a matrix realization
as there, with set of distinct weights $\Lambda$. For a subset
$B$ of $\Lambda-\Lambda$ write $m_B$ for the order of the torsion
subgroup of $X/\Z B$, including order one. Require
\begin{equation}\label{eq:loopprime}
 l>\max\big(\{2,|W|\}\cup\{m_B:B\subset\Lambda-\Lambda\}\big).
\end{equation}
The maximum may also be taken over the finitely many standard
derived Levis; it is independent of the fields.

Take $E'/E$, $v,w$
as in Hypothesis~\ref{hyp:asc}, with generator $\sigma$, and put
$d=f(w/v)$, $q=q_v$. In particular $v\nmid l$. Set
\[
 \mathcal G=G(\A_E),\quad \mathcal G'=G(\A_{E'}),\qquad
 Y=X_E,\quad Y'=X_{E'},\qquad j:\mathcal G\to\mathcal G'
\]
with $j$ extension of scalars, also on the quotients.
At infinity we have $l$ copies with cyclic permutation since the
degree is odd.

\subsection{Levels and the orbit assertion}\label{sub:generic21-1}

\sectionopening{In this subsection, we specify the two local tests and state
Theorem~\ref{th:loops}, including the equality of stabilizers needed for
quotient integration.}

At a finite place write $J$ for the inverse image in the
hyperspecial group of $U^+(k)$, that is
\[
            J=U^+(\OO)\,T(1+\fp)\,U^-(\fp).
\]
Fix a positive integer $M$ divisible by $l$ and the residue characteristic of
every place ramified in $E'/E$. Choose a completely split auxiliary place $u\ne v$ away from $M$.
For existence take an integral primitive element with monic
polynomial $f$ over $\OO_E$ and let $g$ be the product of the
conjugate polynomials over all embeddings of $E$, so $g\in\Z[t]$.

If $B$ is divisible by all the excluded rational primes, including
those under the discriminant of $f$, then
$g(g(0)Bj)/g(0)$ is integral, congruent to one modulo $B$, and
of absolute value $>1$ for large positive integers $j$.
A prime divisor gives a new place where $f$ has a simple residue
root, hence a local root by successive lifting \cite{SerLF}. Galois conjugacy
gives complete splitting.

Use finite levels $K,K'$ as follows.
\begin{itemize}
\item At $v,u$ and above them use $J$ over the corresponding field.
\item Elsewhere use the kernel modulo $M$, meaning the full
hyperspecial group when $M$ is a unit. Use the same $M$ upstairs.
\end{itemize}
Write $\mathcal D,\mathcal D'$ for paired finite double cosets
of these levels, equal to the levels off $v,u$ and specified at
the two places by the following rules.
\begin{enumerate}
\item At $w$ take $J'zJ'$ where $z=\mu(\vpi_w)a$,
$a\in T(\OO_w)$ and $\mu$ is strictly dominant. At $v$
take $JN(z)J$, using the torus norm.
\item At one fixed place over $u$ take any $JbJ$, with the same
test at $u$ and the level itself at every other place over $u$.
\end{enumerate}
Here and below $J'$ denotes $J$ over an upper completion. For
noncommuting entries write $N_\sigma(a)=a\sigma(a)\cdots
\sigma^{l-1}(a)$ (compare the norm map of \cite{La80}, \cite{Kot82}, \cite{AC89}).

The groups act on the two kinds of pairs by
\[
 \begin{array}{ll}
 hx=x,\quad x\in Y, &
 (h,x)\longmapsto(ghg^{-1},gx),\\
 a\sigma(y)=y,\quad y\in Y', &
 (a,y)\longmapsto(ba\sigma(b)^{-1},by).
 \end{array}
\]
Call an orbit (under unrestricted conjugators) relevant if some
pair has its finite entry in the indicated double coset.

\begin{theorem}\label{th:loops}
The relevant ordinary and twisted orbits are in bijection.
For each ordinary representative $(h,x)$ with $h_f\in\mathcal D$
one may use a corresponding representative $(\delta,sj(x))$
with
\[
 N_\sigma(\delta)=j(h),\qquad
 s\in Z_{\mathcal G'}(j(h)),\qquad
 \{s^m j(x):m\in\Z\}\text{ relatively compact}.
\]
At infinity take $\delta=(1,\ldots,1,h_\infty)$ in cyclic order
$(\sigma b)_i=b_{i+1\bmod l}$. The twisted stabilizer equals
the image of the ordinary stabilizer.

For every $b\in\mathcal G'$
we have
\begin{equation}\label{eq:loopcompare}
 (b\delta\sigma(b)^{-1})_f\in\mathcal D'
 \quad\Longleftrightarrow\quad
 \exists g\in\mathcal G:\quad b_f\in K'j(g_f),\quad
                  (ghg^{-1})_f\in\mathcal D .
\end{equation}
\end{theorem}
The condition on $s$ in Theorem~\ref{th:loops} concerns the centralizer of
$j(h)$. Strict dominance separates the root values from $1$, but two distinct
weights of the given representation can have the same value on the
translation. In Section~\ref{sec:heights} we shall use the fact that the
centralizer fixes every parabolic flag fixed by $j(h)$.
\subsection{The two distinguished places}\label{sub:generic21-2}

\sectionopening{In this subsection, we prove~\eqref{eq:loopcompare} at the
place of the strictly dominant translation and at the auxiliary split place.}

First work at $v$. Every element of $J'zJ'$ is twisted conjugate
by $J'$ into $zT(1+\fp_w)$. Indeed remove the first factor by
twisted conjugation to obtain $zc$, $c=u_+t u_-\in J'$.
Suppose both unipotents have parameters of depth at least $i$,
starting with $i=0$. Conjugate in the twisted sense by
$(zu_+z^{-1})^{-1}$ of depth at least $i+1$. The part following
$z$ is now $tu_-$ times a correction of depth at least $i+1$.
Refactor it as $\tilde u_+\tilde t\tilde u_-$. Reduction of the
unique product coordinates modulo $\fp_w^{i+1}$ shows that the
new positive part has depth at least $i+1$ and the negative part
at least $i$, still positive in depth.

Next use the conjugator
$\sigma^{-1}(\tilde u_-)$. The part following $z$ becomes
\[
     (z^{-1}\sigma^{-1}(\tilde u_-)z)\,\tilde u_+\tilde t .
\]
Both unipotents now have depth $\ge i+1$, by the two
contractions from strict dominance. Refactoring and
iterating gives the assertion since the corrections converge in
product. The same proof works downstairs with the identity
automorphism and $N(z)$.

Norms of principal units are principal, and every principal unit
downstairs has an $l$-th root there by lifting from one since
$v\nmid l$. Also if $c\in E'_w{}^\times$ and
$c/\sigma(c)\in1+\fp_w$, then
\[
 c\in E_v^\times(1+\fp_w),
 \qquad \frac{\sum_{i=0}^{l-1}\sigma^i(c)}{lc}\in1+\fp_w .
\]
Apply both observations coordinatewise. The norm of any upper
entry is conjugate to an element of the lower test. Conversely
we can conjugate a given $h_v$ by $J$ to $N(\delta_v)$ for
$\delta_v\in zT(1+\fp_w)$. In these coordinates suppose
$b\delta_v\sigma(b)^{-1}$ belongs to the upper test.
After replacing $b$ by $kb$ for $k\in J'$ it belongs to
$zT(1+\fp_w)$.

Take norms. Cancellation in the ordered
product gives
\[
 N_\sigma(d\,a\,\sigma(d)^{-1})=d\,N_\sigma(a)\,d^{-1}.
\]
Thus $kb$ conjugates the two torus \emph{norms} in the
ordinary sense. Their valuations downstairs are both
$f(w/v)\mu$, since the valuation of each conjugate is
unchanged upstairs and the restriction of the normalized
valuation multiplies by the ramification index.
As these valuations are strictly dominant, such a conjugator
belongs to the torus. Indeed in the unique
Bruhat coordinates $u\dot r t u'$ with $u$ supported on the
positive roots taken negative by $r^{-1}$, comparing the torus
factors shows that $r$ takes one torus element to the other.
Comparing root coordinates kills the unipotent factors since
all root values differ from one. The valuation forces $r=1$.
Here uniqueness follows by factoring $U^+$ into the two root
subsets and using $U^-\cap B=1$.

It follows that $kb/\sigma(kb)$ is principal, so
$b\in J'T(E_v)$. Exactly $JT(E_v)$ are the ordinary conjugators
back into the lower test by the same calculation. Every element
of $J'T(E_v)$ works upstairs. Undoing the initial $J$-conjugation
on $\delta_v$ proves both directions of the local comparison.

At $u$ put the selected copy last. The product of the $l$ entries
in cyclic order beginning with the first belongs to the lower
test. The components of the twisted norm are its cyclic rotations,
hence conjugate to it. Conversely use $\delta_u=(1,\ldots,1,h_u)$.
The first $l-1$ conditions on a conjugator read
$b_i b_{i+1}^{-1}\in J$ and the last reads
$b_{l-1}h_u b_0^{-1}\in JbJ$ with $b$ the chosen test element.
These are precisely the local conditions in~\eqref{eq:loopcompare}.
The same rotation argument applies without restrictions at infinity.

\subsection{The torus of a loop}\label{sub:generic21-3}

\sectionopening{In this subsection, we identify the centralizer of a loop
with an adelic torus. Its splitting degree is prime to the extension degree
by~\eqref{eq:loopprime}.}

Let $\gamma\in\mathcal G'$ fix $y=g_yG(E')$, and suppose that
$\gamma=c\sigma(\gamma)c^{-1}$ and its component at $w$ is
conjugate to $t\in T$ of strictly dominant valuation.
This applies to $\gamma=j(h)$ and to $\gamma=N_\sigma(a)$,
taking $c=1,a$ respectively. Write
$\beta=g_y^{-1}\gamma g_y\in G(E')$.
The $\lambda(t)$, $\lambda\in\Lambda$, are eigenvalues of
$\beta$, hence algebraic, and determine $t$ by Laurent monomials.
Use a fixed embedding of $\bar E$ into an algebraic closure of
the completion, extending the inclusion of $E'$.

The conjugacy of $t,\beta$ holds over $\bar E$, since the
algebraic equations for a conjugator have a solution in an
overfield. The same holds for $\sigma(\beta),\beta$ by the
relation involving $c$. Hence each conjugate of $t$ over $E$
is in $Wt$ by Bruhat comparison, and $\operatorname{Stab}_W(t)=1$. The inverse Weyl element attached to a Galois
automorphism gives a homomorphism since $W$ is constant. Thus
$K_0=E(t)$ is normal with degree $a_0$ dividing $|W|$.
Put $\Omega=E'K_0$. By~\eqref{eq:loopprime},
\[
 \operatorname{Gal}(\Omega/E)=\langle\theta\rangle\times\Delta,
 \qquad \theta|_{E'}=\sigma,\quad\theta|_{K_0}=1,\qquad
 \Delta=\operatorname{Gal}(\Omega/E').
\]

Conjugation by any $g$ carrying $t$ to $\beta$ identifies $T$
with $Z_G(\beta)$ over $\Omega$. Indeed $Z_G(t)=T$ by the
Bruhat argument and hence the identification is independent
of $g$ and descends. Composing with conjugation by $g_y$
gives an isomorphism $\psi$ at all adelic points over $\Omega$.
It respects restricted products because the rational isomorphism
and inverse are integral almost everywhere. Put
\[
 C=Z_{\mathcal G'}(\gamma),\qquad C_y=\{b\in C:by=y\}.
\]
By descent and the definition of the rational coset,
\[
 C=\psi(T(\A_\Omega))^\Delta,\qquad C_y=\psi(T(\Omega))^\Delta ;
\]
in particular both are abelian.

The automorphism $\tau=\Ad(c)\sigma$ acts after splitting as
$\theta$ on coordinates. Indeed $\Ad(c)\theta$ carries a
diagonalization sending $t$ to $\gamma$ to another such
diagonalization, which induces the same map on the torus.
In particular $C_y$ is stable under $\tau$ even if $\sigma(y)\ne y$.
Indeed $C_y=\psi(T(\Omega))^\Delta$, and $\tau\psi=\psi\theta$ on
$T(\Omega)$ with $\theta$ preserving $T(\Omega)$ and commuting with
$\Delta$.
This action commutes with $\Delta$ since $c$ is defined over
$\A_{E'}$. The latter group can act on the coordinates by
additional Weyl permutations. For this reason use
\[
                 D(b)=\prod_{\xi\in\Delta}\xi(b)
\]
\emph{after} applying $\psi$. Then $D:\psi(T(\A_\Omega))\to C$, $D(\psi(T(\Omega)))\subset C_y$,
and $D(b)=b^{a_0}$ for $\Delta$-invariant $b$.

\subsection{A simultaneous integral norm}\label{sub:generic21-4}

\sectionopening{In this subsection, we construct a preimage under the norm
that remains in the prescribed level in every integral conjugate, as required
in~\eqref{eq:loopcompare}.}

Fix a place away from $v,u$ and infinity. Write $K'$ for the product of the
chosen levels above it and $C$ for the corresponding local centralizer.
Suppose
$z_0=\gamma^{\pm1}\in K'$. We claim there is an
$r\in C$ with
\begin{equation}\label{eq:simnorm}
 N_\tau r=z_0,\qquad
         b z_0 b^{-1}\in K'\quad\Longrightarrow\quad
         b r b^{-1}\in K'
\end{equation}
for \emph{every} local conjugator $b$. At a split place put
$z_0$ at a single component and the identity elsewhere.
The cyclic product has the required value because $\tau$
permutes the components and fixes $z_0$. In the nonsplit
case the residue characteristic $p$ differs from $l$. If
$K'$ is a positive congruence subgroup, use powers of $z_0$
with exponents approaching $1/l$ in $\Z_p$.
The limit exists since this is a pro-$p$ group, by the
successive additive matrix quotients. It is $\tau$-invariant
and has the required property by closedness.

It remains to consider a hyperspecial level and unramified
extension. Work first over $\Omega$ at all the places over
the one in question. At a place $P$ of $K_0$ write
$t_0=t^{\pm1}$ with the chosen sign. Every character value of $t_0$ is a unit, since all
weights are units by integrality of $z_0,z_0^{-1}$ and they
span $X$.

Write $t_0=r_0z_1$ with $r_0$ the coordinatewise
prime-to-$p$ root of unity lifting the residue and $z_1$
principal. These lifts exist uniquely by simple-root lifting.
Choose one place $P'$ of $\Omega$ over $P$. The local extension
is unramified, since base change of an unramified extension
is unramified in each factor. Indeed one may adjoin lifts of
a generator of the finite residue multiplicative group as roots
of unity of order prime to $p$. The local degree is $m\in\{1,l\}$.

We seek a torus element at $P'$ of norm $t_0$ for this local
extension. For $z_1$ take its $m$-th root by powers with
exponents approaching $1/m$. For $r_0$ set
\[
 B=\{\lambda-\lambda':\lambda,\lambda'\in\Lambda,\quad
                        \lambda(r_0)=\lambda'(r_0)\}.
\]
Its residue defines a homomorphism from $X/\Z B$ to the
multiplicative residue group at $P$. It lifts under the finite
field norm to a homomorphism from the \emph{same quotient} at
$P'$. On a free basis use surjectivity of the norm, immediate
from cyclicity and its exponent $(|k_{P'}|-1)/(|k_P|-1)$.
On the torsion subgroup take the power inverse to $m$ modulo
$m_B$ in the base field, possible by~\eqref{eq:loopprime}.
The root of unity lift of this preimage gives $r_1$ of local
norm $r_0$. Use the product of our two preimages at $P'$ and
the identity on the remaining places over $P$. Its full
$\theta$-norm is $t_0$ on each copy.

The preserving property survives \emph{every}
integral conjugate, including at primes where the original
diagonalization has denominators. In any such conjugate
$\psi(r_0)$ is the limit of the powers of $z_0$ with exponents
$|k_P|^j$ as $j\to\infty$. Thus both it and $\psi(z_1)$ and
their inverses are integral there. The same applies to the
principal root by taking powers. At $P'$ the matrix for $r_1$
is a polynomial in that for $r_0$. On an eigenvalue
$\lambda(r_0)$ prescribe the value $\lambda(r_1)$. The
prescription is unambiguous by $B$ and the distinct eigenvalues
of $r_0$ have unit differences. Lagrange interpolation therefore
has integral coefficients, and likewise for the inverse.
This proves the assertion over $\Omega$ by the matrix test in
Section~\ref{sec:model}.

Call the resulting element in the split centralizer $r_2$.
The implication for integral conjugates survives $D$, since
the conjugator $b$ is over the upper field and all places
above the given place were included. Moreover
$N_\tau D(r_2)=z_0^{a_0}$, whereas $N_\tau z_0=z_0^l$.
Combining these preimages by B\'ezout and descending
integrality proves~\eqref{eq:simnorm}.

\subsection{Cocycles in the level}\label{sub:generic21-5}

\sectionopening{In this subsection, we trivialize the cyclic cocycles in the
remaining finite levels and deduce the finite support comparison of
Theorem~\ref{th:loops}.}

At the same places we have
\begin{equation}\label{eq:loopcoc}
 c_0\in K',\quad N_\sigma c_0=1
       \quad\Longrightarrow\quad
 c_0=k\sigma(k)^{-1}\quad(k\in K').
\end{equation}
At a split place solve successively around the cycle. At a
nonsplit place with full level, the extension is unramified.
Reduce to its residue extension. The special fibre is smooth
and connected by Section~\ref{sec:model}, so Lang's theorem
\cite[Theorem 5.12.19(a), p.~156]{Po} gives the assertion
over the residue fields. More explicitly, inflate the cyclic
cocycle to the absolute Galois group. A trivializer over the
algebraic closure is fixed by the kernel of the projection
to the finite Galois group, hence is already over the upper
residue field. Lift it integrally and remove its coboundary.

At positive depth kill the cocycle one filtration step at a time. Each successive quotient is additive of characteristic
$p$ by reduction of the matrix product. For the additive
cocycle $X_i$ attached to $\sigma^i$ put
$H=l^{-1}\sum_{i=0}^{l-1}X_i$ in that quotient. Then
$H-\sigma H=X_1$. Lift $H$ to the current level as $k_i$
and replace $c_0$ by $k_i^{-1}c_0\sigma(k_i)$.
The depth increases and the convergent product gives
\eqref{eq:loopcoc}. This argument allows nontrivial
inertia action on the successive quotients.

Return to the ordinary loop with $h_f\in\mathcal D$.
At these places take $\delta=r$ of~\eqref{eq:simnorm}
for $z_0=j(h)$ and $\tau=\sigma$. If
$b\delta\sigma(b)^{-1}\in K'$, its norm puts
$bj(h)b^{-1}$ in $K'$. Then $b\delta b^{-1}\in K'$,
so $b\sigma(b)^{-1}\in K'$ and~\eqref{eq:loopcoc}
gives $b=kj(g)$. Intersecting $K'$ with the base group
gives $K$, since divisibility by $M$ descends by valuations.
This proves the forward implication of~\eqref{eq:loopcompare}.
Conversely $kj(g)$ works whenever $ghg^{-1}\in K$ by
\eqref{eq:simnorm}. The $g$'s are integral almost everywhere
and therefore assemble. Together with the two distinguished
calculations this proves~\eqref{eq:loopcompare}.

Conversely suppose $a\sigma(y)=y$ with $a_f\in\mathcal D'$.
Use~\eqref{eq:simnorm} for $\gamma=N_\sigma(a)$,
$z_0=\gamma^{-1}$ and $\tau=\Ad(a)\sigma$.
We obtain $ra\in K'$ with $N_\sigma(ra)=N_\tau(r)\gamma=1$.
Write $ra=k\sigma(k)^{-1}$ by~\eqref{eq:loopcoc}.
As $ra$ conjugates $\sigma(\gamma)$ to $\gamma$, the element
$k^{-1}\gamma k$ is invariant, hence belongs to the embedded
lower level. This proves with the two distinguished calculations
and rotations at infinity that $\gamma$ is conjugate to a
$j(h)$ with $h_f\in\mathcal D$. We still have to descend the
basepoint and compare multiplicities.

\subsection{Descent with basepoints}\label{sub:generic21-6}

\sectionopening{In this subsection, we descend the fixed points of twisted
loops and identify the stabilizers in Theorem~\ref{th:loops}. We also choose
the centralizing element used in Section~\ref{sec:heights}.}

First
\begin{equation}\label{eq:fixedadelic}
                   (Y')^\sigma=j(Y).
\end{equation}
Indeed if $y=g_yG(E')$ is fixed then $g_y^{-1}\xi(g_y)$
is an $E'$-rational cocycle for the Galois group of $E'/E$.
Its inflation to $H^1(E,G)$ is locally trivial because the
components of $g_y$ trivialize it on the decomposition groups.
Every real place splits in the odd-degree cyclic extension.

We verify the central-cover hypothesis in
\cite[Definition 5.6.17, p.~134]{Po}. Over $\C$ take a central
cover $\widetilde G\to G$ with connected source.
This source is semisimple. Indeed the surjection is
finite over a dense open. Its fibres are finite, so the function
field extension is finite. Remove the closure of the image
of the complement of a dense affine chart upstairs, which
has smaller dimension, and pass to a principal open downstairs.
The preimage is then affine, and clearing the denominators
in monic equations for its generators gives the assertion
on shrinking once more. Translates cover the target, hence
the morphism is finite and its source affine.

The connected
solvable radical has trivial image in $G$ and is therefore
trivial by finiteness of the kernel.
The differential of the cover is an isomorphism in characteristic zero.
Lift each root vector through the differential. In a faithful
matrix representation the lift is nilpotent. In fact it shifts
the generalized eigenspaces of the lifted coroot tangent by
two, by the bracket identity, and there are only finitely
many eigenvalues. Thus its exponential is polynomial and
gives a regular lift of the additive root group, since
the left invariant vector field is tangent to $\widetilde G$
with integral curve at $1$ the matrix exponential.
The image solves the same equation as the given root group.

The rank-one formula for $h_i(t)$ in
Section~\ref{sec:model} gives a regular lift on $\mathbb G_m$
of each simple coroot, by taking the indicated product of
lifted root elements. Since these coroots form a basis, their
ordered product gives a regular section over the torus.
Adjoining ordered root factors on both sides produces a
section over the open product chart. The inverse image of
that chart is therefore the product of the chart with the
finite reduced kernel. As a nonempty open of an irreducible
group it is irreducible, so the kernel is trivial and the
isogeny is an isomorphism. This also verifies the condition
for all the standard derived Levis used here.

The Kneser--Harder--Chernousov theorem
\cite[Theorem 5.12.31, p.~159]{Po} now gives injectivity
of localization, even just at real places. A trivializer
is defined over $E'$ by the
inflation argument above. Removing it on the right leaves a
fixed adelic representative. Local descent and integrality
give the result. Also $j$ is injective on quotients since its
adelic image meets $G(E')$ exactly in $G(E)$.

Now suppose $\gamma=j(h)$, $h_f\in\mathcal D$, and $\gamma$
fixes some $y$. Use $c=1$ to define the torus coordinates, so
$\tau=\sigma$. We need:
\begin{enumerate}
\item In $C$ and in $C_y$, every norm-one element is
$s/\sigma(s)$ for $s$ in the respective group.
\item If $\gamma$ is a norm in $C$ then it is a norm in $C_y$.
\item In the first assertion for $C$ we can require
$\{s^m y:m\in\Z\}$ relatively compact.
\end{enumerate}
For the first, solve in split coordinates for $\Omega/K_0$.
For a scalar norm-one element $b$ put
$c_i=\prod_{j<i}\theta^j(b)$ starting with $c_0=1$ and
$z=\sum_{i=0}^{l-1}c_i\theta^i(u)$.

For some $u$, $z\ne0$, since distinct field automorphisms are linearly
independent. Indeed subtracting an automorphism value times a
shortest relation from that relation evaluated on products
shortens it. We have $b\theta(z)=z$. For idèles solve at
each nonsplit place the same way, and at split places by
recursion. Almost everywhere $b$ is a unit and the extension
unramified. Divide the local solution by a base uniformizer
power to make it a unit there. Applying $D$ gives the equation
for the $a_0$-th power of the original element. In the original
group the product of its $l$ partial norms $c_i$ already gives
a trivializer of its $l$-th power. Combine by B\'ezout.

For the second, the target in split coordinates is
$t\in T(K_0)$. The adelic preimage exhibits every coordinate
as a local norm at every place, including infinity. A product
of norms at split places is a single norm as well. Apply
Hasse's norm theorem for the cyclic extension of number fields
$\Omega/K_0$, \cite[Chapter VIII, Theorem 3.1, p.~234]{Mi}.
Applying $D$ to the rational preimage gives one in $C_y$ of
$\gamma^{a_0}$. Since $\gamma$ itself has norm $\gamma^l$
and fixes $y$, B\'ezout proves the assertion.

For the third, let $z$ be the split idèle coordinates of $s$.
Choose $\theta$-fixed idèles $b$ so that each coordinate
of $zb^{a_0}$ has absolute idèle norm one, using a common
positive scalar over the infinite places in each coordinate.
Replace $s$ by $sD(\psi(b))$. Its coboundary is unchanged
and its $a_0$-th power is $D(\psi(zb^{a_0}))$.
Norm-one idèles modulo rational elements have compact
representatives. Indeed take an additive
box integral at finite places and large enough at infinity
that its volume exceeds the additive quotient covolume.
That quotient is compact by the Chinese remainder theorem on
the finite principal parts and an integer parallelepiped
at infinity.

Multiplying the box by any norm-one idèle
preserves volume. Two points of the result differ by a nonzero
rational number of the field, by integrating the number of
representatives over the quotient. Dividing by the idèle gives
a representative of its inverse class, integral at finite
places and bounded at infinity.
 The product formula bounds
the archimedean sizes away from zero and the norm of the
finite ideal above. Only finitely many ideals occur, giving
compactness. Applying this to every power of $zb^{a_0}$,
the rational corrections map by $D\circ\psi$ into $C_y$.
Thus the required orbit is relatively compact for powers
divisible by $a_0$ and then for all powers.

\begin{proof}[Completion of the proof of Theorem~\ref{th:loops}]
Choose the ordinary representative $(h,x)$ and $\delta$ as
above. Since $\gamma=N_\sigma(\delta)$ is invariant, $\delta\in C$. Take $\epsilon\in C_{j(x)}$ of norm $\gamma$, and
$s\in C$ with the compactness property and
$s\epsilon\sigma(s)^{-1}=\delta$.
The pair $(\epsilon,j(x))$ is a twisted loop, so the prescribed
representative is one also.

Every relevant twisted orbit has a representative $(a,y)$
with $N_\sigma(a)=j(h)$ and $h_f\in\mathcal D$ by the preceding
local arguments. Here $a\in C$. Choose $\epsilon\in C_y$
of that norm and $u\in C$ carrying $a$ to $\epsilon$ by twisted
conjugation. Then $\epsilon$ fixes $uy$ by commutativity.
The twisted equation gives $\sigma(uy)=uy$, so
\eqref{eq:fixedadelic} supplies an ordinary pair.
Carry it to its chosen representative. The resulting twisted
entry fixes that basepoint and has the prescribed norm,
so can be carried to the chosen $\epsilon$ by a coboundary in
the subgroup fixing that basepoint.

For injectivity undo the changes by $s$. If $b$ carries
$(\epsilon_1,j(x_1))$ to $(\epsilon_2,j(x_2))$, the norms
are conjugate by $b$. Thus $b^{-1}\sigma(b)$ centralizes
$\gamma_1$ and fixes $j(x_1)$. It has norm one, so equals $u/\sigma(u)$ there. Then $bu$ is invariant and descends
to a conjugator of the ordinary pairs. Finally any twisted
stabilizer at $(\delta,sj(x))$ centralizes $\gamma$ and hence
commutes with $\delta,s$. The equations reduce to invariance
under $\sigma$ and fixing $j(x)$, as required.
\end{proof}

\subsection{The normalization of the shifts}\label{sub:generic21-7}

\sectionopening{In this subsection, we normalize the local averages so that
the two tests in Theorem~\ref{th:loops} have the same coefficients after
expansion into double cosets.}

Put $h_G(\mu)=\ip{\rho_G}{\mu}$ with $\rho_G=\tfrac12\sum_{\alpha>0}\alpha$. At a local place of residue size $q_0$ use
$J(S)=J\,T(S)$, where $S$ is an open subgroup of the units
containing the principal units and $T(S)$ means the product
in simple-coroot coordinates. Let $\pi_*$ be a scalar of
valuation $d_*>0$, $P$ averaging over $J(S)$, and set
\begin{equation}\label{eq:shiftU}
 U_\mu=q_0^{d_* h_G(\mu)}P\pi(\mu(\pi_*))P
                   \qquad(\mu\text{ strictly dominant}).
\end{equation}
Here $\pi$ is any unitary action. These operators form a
semigroup: in the intervening average write $j=u_+t u_-$
and move $u_+$ past the first translation to the left,
$u_-$ past the second to the right. Both stay in the subgroup
and the torus factor is absorbed.
 On $I$-invariants this is
$\Theta_{d_*\mu}$, since the full unit torus fixes the translate
and the shift can use any scalar of the same valuation there.

The upper parameters at $w$ are $(\vpi_w,\OO_w^\times)$.
Use the lower parameters
\[
                 (\pi_*,S)=(N\vpi_w,N\OO_w^\times).
\]
The lower valuation is $d$ and the normalizing scalars agree.
The operator at $w$ is the average over $a\in T(\OO_w)$ of
$q_w^{h_G(\mu)}$ times the probability on $J'zJ'$.
The corresponding average at $v$ gives exactly the lower
operator, since norm sends Haar probability to Haar probability
on its image, containing the principal units. These are finite
averages modulo principal units, and the numbers of right cosets
in each pair agree: at $w$ the index is
$q_w^{2h_G(\mu)}$ by positive-root contraction, and at $v$
it is $q^{2d h_G(\mu)}$. In detail the intersection of $J$
with its translate by torus conjugation contains the full
negative and torus factors. On each positive root the
parameter is restricted by the corresponding valuation, and
the product of the indices follows by ordering in root
height. At $u$ the index on the selected copy is unchanged.
Thus arbitrary paired linear combinations of these normalized
shifts, with any finite auxiliary convolution on one copy
and the remaining level projections, have paired double-coset
expansions with identical coefficients and indices.

\section{Sign and the induced spectrum}\label{sec:induced}

\sectionopening{In this section, we reduce Hypothesis~\ref{hyp:asc} to the
discrete case treated in Section~\ref{sec:separate} by induction on the
semisimple rank.}

For the extension and levels of Section~\ref{sec:loops}, a strict
failure of sign ascent gives a simultaneous eigenvector for the
shifts over $E$ in one induced representation. Its eigenvalues
satisfy an ordering condition. For an occurrence in a proper
parabolic induction we pass to the derived group of the Levi
subgroup, preserving the ordering and the prescribed central
values. Over $E'$ we recover sign support at full Iwahori level
even on a Weyl wall.

\subsection{Parabolics and the ambient Hilbert spaces}\label{sub:generic22-1}

\sectionopening{In this subsection, we express the norm of an adelic
convolution operator in terms of normalized parabolic induction. The
compactness assertion of Lemma~\ref{lem:family} will also be used in
Section~\ref{sec:separate}.}

Work over a number field $k$, either $E$ or $E'$. Use the
simply connected group $G$ and its standard Levis.
Write $P=MN$ for a standard parabolic, $D=[M,M]$,
$T_b=M/D$ and $L_D\subset Y_T$ for the lattice of retained
simple coroots. In the simply connected case the simple
coroots form a basis. For this convention and the standard
parabolics see Conrad \cite[Definition 1.3.11, p.~29 and
Proposition 1.4.7, pp.~35--36]{Con}. The latter applies
over an algebraic closure with a Borel and maximal torus.
The subsets of simple nodes give the standard parabolics
over $k$ since the group and all the indicated roots are
split. Here $M$ has the full torus and the roots in the span
of the retained nodes. The group $N$ is the ordered product
of the other positive root groups.

The retained generators on the same matrix space give a split
model for $M$, and restricting the weights to $L_D$ gives a
Chevalley model for the subgroup generated by the retained
root groups. The weights still span the required lattice
since $L_D$ is a direct summand. The latter subgroup is
normal in $M$, is perfect over the algebraic closure by the
rank-one commutators, and has abelian quotient since only
torus generators remain. Its intersection with the full torus
is exactly the subtorus on $L_D$ by the Bruhat coordinates.
Thus it is $D$, again simply connected. The omitted simple
coroots give a section $s:T_b\to M$, with
\[
                         M=D\rtimes s(T_b).
\]

The decomposition and its inverse are regular. On the big cell
this follows by splitting the torus, and its translates cover
the group. The same factorization holds for integral points
by the generators, since units normalize every integral root
group. For $N$ order the weights by a cocharacter zero on
the retained roots and strictly positive on the other simple
roots. The diagonal blocks of $MN$ recover $M$, and the
remaining factor lies in $N$. Thus $P\cap K=M(\OO)N(\OO)$
at finite places. All the decompositions pass to the adèles.

Let $H$ denote $G$ or a standard Levi. Use right translations
on $H(k)\backslash H(\A_k)$ by inversion, with invariant
measure. For a standard parabolic $P=MN$ of $H$ put
\[
 \mathfrak a_M=\Hom(X^*(M),\R),\qquad
 \ip{\nu}{H_M(m)}=\log|\nu(m)|_{\A_k},\qquad
 M^1=\ker H_M.
\]
Here $X^*(M)$ is the group of algebraic characters, just the
characters of $T_b$. Its pairing with the cocharacters of the
connected center is nonsingular over $\Q$. Indeed the common
kernel of the retained roots is complementary over $\Q$ to
$L_D$, by invertibility of the retained Cartan matrix. Thus
$H_M$ has a positive real central section $s_\infty$ using
the diagonal infinite components.

As in
Subsection~\ref{subsec:levi}, put
\[
 D_M=L^2_{\rm disc}(M(k)\backslash M^1),\qquad
 \pi_{P,\lambda}=\Ind_{P(\A_k)}^{H(\A_k)}
        (D_M\otimes e^{i\ip{\lambda}{H_M}}),
       \qquad \lambda\in\mathfrak a_M^* .
\]
Extend $D_M$ trivially along $s_\infty$. The covariance is
\[
 F(nmg)=\delta_P(m)^{1/2}
       e^{i\ip{\lambda}{H_M(m)}}R_{D_M}(m)F(g)
\]
with right translation. Here $\delta_P$ is the absolute
determinant on $\operatorname{Lie}(N)$. The compact Hilbert
model $\mathcal H_P$ is independent of $\lambda$. It is the
closed covariant subspace in $L^2(K_{\max},D_M)$ for
$H(\A_k)=P(\A_k)K_{\max}$, using probability on the compact
group, hyperspecial at the finite places. We call
$(P,\lambda)$ a fibre.

Langlands' spectral theorem realizes the full quotient on
compatible measurable families in these fibres. See Arthur
\cite[p.~11, Section 4, p.~24, Section 7, pp.~32--33, Theorem 7.2
and the intertwining statement after (7.5), p.~35,
Section 16, p.~89]{Ar}. The result applies to a connected
reductive group over $k$ by restriction of scalars, with
the full real parameters for the full quotient. In the split
case the rational standard parabolics under restriction of
scalars correspond to the same choice of nodes at all
embeddings. Rational characters are products of the
conjugates of the $k$-characters.

The squared norm is a
sum of integrals of squared fibre norms with constant
positive weights. Associated parameters are related by
unitary intertwining operators satisfying the composition
law (7.4) there. See also Delorme
\cite[(6.1)--(6.2), Theorem 6.1 and Lemma 6.2, pp.~16--17,
Theorem 7.8, p.~27]{De}, including Lapid's isometry.
The action of a compactly supported finite measure is
fibrewise by the Hilbert intertwining assertion. To see
measurability, on a fixed vector one has strong continuity
in the group variable and the phase estimate below is locally
uniform in this variable.

This gives joint continuity. For
measurable fields of vectors approximate by simple fields.
In a matrix coefficient between two such fields $F_1,F_2$,
the integrand is bounded by
$\|F_1(\lambda)\|\,\|F_2(\lambda)\|$,
integrable against the parameter measure times the total
variation measure by Cauchy--Schwarz. Thus Fubini applies
also to measures supported at one local factor.

\begin{lemma}\label{lem:family}
For a compactly supported finite measure $B$ the operators
$\pi_{P,\lambda}(B)$ depend continuously in norm on $\lambda$
and
\begin{equation}\label{eq:fibnorm}
              \norm{R_H(B)}=\sup_{P,\lambda}
                                  \norm{\pi_{P,\lambda}(B)} .
\end{equation}
For a continuous compactly supported density the operators
are compact and tend in norm to zero at parameter infinity.
\end{lemma}
\begin{proof}
In a right translation by $g$ only the unitary phase of the
parabolic component of $k_0g$, $k_0\in K_{\max}$, varies
with $\lambda$. Its logarithmic coordinates are bounded
uniformly for $g$ in a fixed compact set, by intersecting
$K_{\max}\supp(B)K_{\max}$ with the parabolic. Thus the
difference is bounded in norm by the uniform phase error
times the measure's total variation.

For a density $a$, set $k_0g=nmk_1$, $m=m_1s_\infty(t)$.
Integration in $g$ is proportional to integration against
$\delta_P(m)^{-1}dn\,dm_1\,dt\,dk_1$. Indeed this is left
parabolic Haar times compact Haar, giving the ambient
measure by transitivity of left parabolic and right compact
translations with compact stabilizer. The resulting kernel
in $k_0,k_1$ is proportional to
\[
 \int_{\mathfrak a_M} e^{i\ip{\lambda}{t}}
          R_{D_M}(a_{k_0,k_1,t})\,dt,\qquad
 a_{k_0,k_1,t}(m_1)=\delta_P(m)^{-1/2}
                 \int_{N(\A_k)} a(k_0^{-1}nmk_1)\,dn .
\]
The variables $n,m_1,t$ stay in common compact sets and
the test is continuous into $L^1(M^1)$.

By the discrete
compactness used in Lemma~\ref{lem:factordisc} the integrand
without the phase is therefore continuous, compactly
supported and compact valued. On the two compact groups and
a compact box containing the $t$-support in its interior,
approximate it uniformly by finite sums of products of three
scalar functions, one in each variable, times finite-rank
operators. Use product partitions of unity and approximate
the operators at the sample points. The transformed operator
error is at most a fixed constant times the uniform error,
independently of $\lambda$. The approximants are finite
rank also after compression to $\mathcal H_P$, and decay by
scalar Fourier decay, first on boxes and then by $L^1$
approximation. This proves both assertions for densities.

For~\eqref{eq:fibnorm} the upper bound follows by integration.
For the reverse fix a regular parameter and a unit vector
$y$ with $\norm{\pi_{P,\lambda}(B)y}>c>0$.
The same holds on a small ball disjoint from its distinct
relative Weyl translates for the same parabolic. Such
parameters are dense since the relative maps are distinct
linear maps. Multiply $y$ by a nonzero scalar bump there
and extend to the associates by the unitary intertwining
operators, summing over preimages. There is at most one
nonzero summand at each parameter by disjointness and
composition, and the result is compatible with the
original component unchanged on the ball.

For the positive
operator given by $B^**B$ its $j$-th power on $y$ has
norm at least $c^{2j}$ throughout the ball, by the spectral
theorem or successive squaring for $j$ a power of two.
Keeping the original component alone gives the lower bound
$C c^{2j}$ for the full operator power, with $C>0$ independent
of $j$. Take $2j$-th roots. Norm continuity gives the result
also at singular parameters. In dimension zero the discrete
summand itself gives the lower bound.
\end{proof}

\subsection{Finding an ordered character}\label{sub:generic22-2}

\sectionopening{In this subsection, we choose an antidominant representative
of a central character on the finite sign space and relate its translation
eigenvalues to~\eqref{eq:cycnorm}.}

Call a character $x$ of $Y_T$ antidominant if
$|x(\alpha_i^\vee)|\le1$ for every simple coroot.
At a fixed place the norm of a central polynomial on sign
is the supremum of the moduli of its values on genuine
simultaneous central sign eigenvectors in the fibres, with
supremum zero for the empty set. Indeed work in any one
fibre of~\eqref{eq:fibnorm}. Convolve at the place by the
$I$-average, and away from it by $f_j^**f_j$ for a
continuous compactly supported probability approximate
identity. These positive compact operators commute with the
Iwahori algebra and approach the identity strongly on the
$I$-fixed vectors. Their nonzero eigenspaces are finite
dimensional and reduce the algebra.

The center on sign
is closed under adjoints by~\eqref{eq:signpoly}, hence
admits simultaneous diagonalization there. Given a strict
lower bound for the norm, approximate a unit vector realizing the strict inequality by
applying one of the compact operators. Some nonzero
eigenspace and then some central eigenvector still pass
the strict test.

Let $y$ be such a central eigenvector of finite sign, and
$\mathfrak b=\{f\in R:\Theta(f)y=0\}$. Then $R/\mathfrak b$
is finite dimensional by the monic orbit polynomials of the
basis monomials and their inverses. For $f\in\mathfrak b$,
applying~\eqref{eq:bern} to $y$ with $T_i y=-y$ and
clearing the denominator gives
\[
              (1-q^{-1}X^{-\alpha_i^\vee})s_i f\in\mathfrak b .
\]
Here $T_i=T_{s_i}$ and $q$ denotes the residue cardinality.
Indeed the numerator on the right after using $f=0$ in
the quotient is $-(q-X^{-\alpha_i^\vee})s_i f$. Thus
any zero $x$ of this ideal with $|x(\alpha_i^\vee)|>1$
can be reflected to another zero. Minimize $|x(\kappa)|$
over the nonempty finite set of zeros for a strictly dominant
$\kappa$. The result is antidominant since such a reflection
would strictly decrease it.

Each zero gives a joint eigenvector for the translations
in the cyclic space $R/\mathfrak b$. In fact evaluation
kills all the other joint generalized eigenspaces, so the
indicated one is present. Successive kernels of commuting
nilpotents in it give a common eigenvector. The invariant
values are unchanged throughout this argument. The new
eigenvector need no longer have sign.

\begin{definition}\label{def:occ}
Say $\eta:Y_T\to\C^\times$ occurs downstairs if in some
fibre there is a nonzero vector on which all the strict shifts
of~\eqref{eq:shiftU} with the lower parameters act by
$\eta(\mu)$. Use the upper parameters to define occurrence
upstairs. These are exact equations.
\end{definition}

The above gives the following sufficient assertion for
Hypothesis~\ref{hyp:asc}. Here $E'/E$, $v$, $w$ are as in
Section~\ref{sec:loops}, and occurrence downstairs uses the lower
parameters of~\eqref{eq:shiftU}.
\begin{equation}\label{eq:assertocc}
 \eta\text{ antidominant and occurring downstairs}
       \quad\Longrightarrow\quad \eta\in\Sigma(G,E',w).
\end{equation}

\begin{lemma}\label{lem:occnorm}
Let $G$, $E'/E$, $v$, $w$ be as in Section~\ref{sec:loops}, put
$d=f(w/v)$, and suppose that~\eqref{eq:assertocc} holds for $G$ and
this extension. For $p\in R^W$ let $[d]p$ be the image of $p$ under
the ring endomorphism $X^\mu\mapsto X^{d\mu}$ of $R$. Then
\begin{equation}\label{eq:cycnorm}
 \norm{\rho_{E,v}(\Theta([d]p)\sg)}
       \le \norm{\rho_{E',w}(\Theta(p)\sg)}\qquad(p\in R^W),
\end{equation}
and $\chi\in\Sigma(G,E,v)$ implies $\chi^d\in\Sigma(G,E',w)$.
\end{lemma}
\begin{proof}
The endomorphism $[d]$ commutes with $W$, so $[d]p\in R^W$ and
$\Theta([d]p)$ is central. Let $\mathcal N$ be the left side
of~\eqref{eq:cycnorm}. If $\mathcal N=0$ there is nothing to prove,
so let $0\le c<\mathcal N$. By the description of the norm at the
start of this subsection there are a fibre of~\eqref{eq:fibnorm} and
a nonzero simultaneous central sign eigenvector $y$ in it with
$\Theta([d]p)y=\lambda y$ and $|\lambda|>c$. Let
$\mathfrak b=\{f\in R:\Theta(f)y=0\}$ as above. Then
$[d]p-\lambda\in\mathfrak b$, hence
\[
             ([d]p)(x)=\lambda\qquad\text{for every zero $x$ of $\mathfrak b$.}
\]
Since $y\ne0$ we have $1\notin\mathfrak b$, and $R/\mathfrak b$ is
nonzero and finite dimensional, so the zeros form a nonempty finite
set. Let $x$ be the antidominant zero obtained above by minimizing
$|x(\kappa)|$, and let $u\ne0$ be the vector of the cyclic space
$\Theta(R)y$ constructed above with $\Theta_\nu u=x(\nu)u$ for all
$\nu\in Y_T$.

The vector $y$ is $I$-fixed and $\Theta(R)$ preserves the $I$-fixed
space, so $u$ is $I$-fixed. The lower parameters are
$(\pi_*,S)=(N\vpi_w,N\OO_w^\times)$ with $d_*=d$, and
$J(S)\subset I$. By the normalization in
Subsection~\ref{sub:generic21-7}, on $I$-invariants $U_\mu=\Theta_{d\mu}$.
Indeed $I=J(S)T(\OO_v)$ with $J(S)$ normal in $I$, and $T(\OO_v)$
commutes with $t=\mu(\pi_*)\in\mu(\vpi^d)T(\OO_v)$, so
$P\pi(t)P=P_I\pi(\mu(\vpi^d))P_I$ on $I$-fixed vectors. Since
$T_{t_{d\mu}}=[It_{d\mu}I:I]\,P_I\pi(t_{d\mu})P_I$ there, with
$[It_{d\mu}I:I]=q^{\ell(t_{d\mu})}$ and $\ell(t_{d\mu})=2dh_G(\mu)$,
the relation $\Theta_{d\mu}=q^{-\ell(t_{d\mu})/2}T_{t_{d\mu}}$ of
Subsection~\ref{sub:generic3-1} gives $U_\mu=\Theta_{d\mu}$. Hence
\[
        U_\mu u=x(d\mu)u=x^d(\mu)\,u\qquad(\mu\text{ strictly dominant}).
\]
Thus $\eta=x^d$ occurs downstairs in the sense of
Definition~\ref{def:occ}, in the same fibre. It is antidominant,
since $|x^d(\alpha_i^\vee)|=|x(\alpha_i^\vee)|^d\le1$ for every
simple coroot. By~\eqref{eq:assertocc}, $x^d\in\Sigma(G,E',w)$,
and~\eqref{eq:support} over $E'$ with $b=p$ gives
\[
 c<|\lambda|=|([d]p)(x)|=|p(x^d)|\le\norm{\rho_{E',w}(\Theta(p)\sg)} .
\]
As $c<\mathcal N$ was arbitrary, this proves~\eqref{eq:cycnorm}.

Let $\chi\in\Sigma(G,E,v)$ and $p\in R^W$. Since
$\chi^d(\mu)=\chi(d\mu)$ we have $p(\chi^d)=([d]p)(\chi)$.
By~\eqref{eq:support} over $E$ with $b=[d]p\in R^W$
and by~\eqref{eq:cycnorm},
\[
 |p(\chi^d)|\le\norm{\rho_{E,v}(\Theta([d]p)\sg)}
             \le\norm{\rho_{E',w}(\Theta(p)\sg)} .
\]
Hence $\chi^d\in\Sigma(G,E',w)$.
\end{proof}
This gives the ascent of each sign point, without selecting an
individual automorphic representation to transfer.

\subsection{Recovering sign from occurrence at full level}\label{sub:generic22-3}

\sectionopening{In this subsection, we recover the sign inequalities
of~\eqref{eq:support} from an antidominant translation eigenvector, including
characters on the walls of the chamber.}

\begin{lemma}\label{lem:antifull}
An antidominant $\eta$ occurring upstairs belongs to
$\Sigma(G,E',w)$.
\end{lemma}
\begin{proof}
One nonzero eigenvalue puts the vector in the $I_w$-fixed
space. There the operators are Bernstein translations.
Taking differences of strict cocharacters gives the entire
translation character $\eta$. In the following calculation
put $q=q_w$ and assume $m=|W|>1$, the trivial case being
immediate.

Use the enlarged group $G\rtimes T_{\rm ad}$ constructed in the proof of
Theorem~\ref{th:arthursph}. Its Laurent algebra $R'$ has
lattice $Y_T\oplus\Z^r$ and its Hecke algebra $\HH'$ is
graded by the second component, with degree zero $\HH$.
The action on $\HH'\sg=R'\sg$ is faithful. Indeed by
\eqref{eq:bern} the operators $T_s$ in the fraction field
are sums of a scalar and a nonzero multiple of the
reflection. In a reduced word the leading Weyl coefficient
is nonzero and all other elements have strictly shorter
length. The distinct Weyl automorphisms are linearly
independent over the fraction field on $R'$ by the
shortest-relation argument of Section~\ref{sec:loops}.
Descending on length proves faithfulness. In this action
$\sg$ is $C_q/P_W(q)$ by~\eqref{eq:sym}, whose proof
works unchanged with the added torus.

For $v\in W$ let $\lambda_v$ be the sum of $(0,e_i)$ over
the left descents of $v$, where $e_i$ are the coordinate
vectors of $\Z^r$. Put
\[
 D_0=\prod_{\beta\in\Psi^+}(1-X^{-\beta}),\qquad
 C_{w,v}=X^{wv^{-1}\lambda_v}.
\]
We claim
\begin{equation}\label{eq:weyldet}
        \det C=X^{\sum_v\lambda_v}D_0^{m/2},\qquad
        D_0 C^{-1}\in\operatorname{Mat}_m(R').
\end{equation}
For each positive coroot $\beta$ subtract the coordinate vectors paired by
the reflection $s_\beta$ on the left. This gives the
factor $(1-X^{-\beta})^{m/2}$, and on omitting one first index the
same argument gives at least $m/2-1$ factors in each
cofactor. Different directions give coprime binomials by
factoring in the primitive lattice coordinate on each line.

Take a real additive height injective on the enlarged
lattice and positive on all positive coroots. The maximum
in column $v$ is the height of $\lambda_v$, attained
precisely when $wv^{-1}$ is in the parabolic generated by
the simple reflections outside the left descent set.
Indeed telescoping the action of a reduced word on a
dominant cocharacter subtracts a sum of positive coroots
with coefficients its simple pairings at the letters.
Thus at the maximum $\ell(w)=\ell(wv^{-1})+\ell(v)$,
since $v^{-1}$ sends the positive roots of this parabolic
to positive roots. Only the diagonal permutation contributes
to the maximal height.

The smallest exponent by height
in that column is $w_0\lambda_v$, and
\[
        \sum_v(\lambda_v-w_0\lambda_v)
                    =\tfrac m2\sum_{\beta\in\Psi^+}\beta .
\]
In fact each node is a left descent exactly $m/2$ times,
and the sum of the $(0,e_i)$ has all simple pairings one.
Its difference from $\tfrac12\sum_{\beta\in\Psi^+}\beta$
is Weyl fixed. Thus the width of the determinant is at
most that of $D_0^{m/2}$. Width adds on products, so the
quotient is a monomial, determined by its highest term.
This proves~\eqref{eq:weyldet}.

Take $a_v$ from the identity column of $D_0 C^{-1}$.
Then $\sum_v a_v X^{wv^{-1}\lambda_v}=D_0\one_{w=1}$.
Applying the symmetrization formula to an arbitrary
element of $R'$ and using faithfulness gives
\[
  \Theta(\Delta_q)=P_W(q)\sum_v
     \Theta(a_v)\sg\Theta(X^{v^{-1}\lambda_v}),\qquad
  \Delta_q=\prod_{\beta\in\Psi^+}(1-qX^{-\beta}).
\]
Project to degree zero. Each retained product has the form
$B T_\omega\sg T_{\omega^{-1}}C_1$ with $B,C_1\in\HH$ and
$\omega$ of length zero, by the grading argument in
Theorem~\ref{th:arthursph}. Conjugation by $T_\omega$ on
$\HH$ preserves operator norms on the full automorphic
quotient.

Indeed choose an element of $E'$ of valuation one
at $w$ and use it for the torus translations together with
rational pinned Weyl representatives. Their conjugation
preserves the rational group and hence the invariant
probability. Any discrepancy by integral torus units at
$w$ preserves the Iwahori and each double coset. Thus the
conjugation is implemented unitarily. The test has identity
operators away from $w$, even though the implementing
rational automorphism can act at those places too.

For $p\in R^W$, $\Theta(p)$ is central even in $\HH'$.
Inserting its $j$-th power next to $\sg$ in the formula
above gives, by~\eqref{eq:fibnorm} applied to the given
eigenvector and then the degree-zero estimate,
\[
 |\Delta_q(\eta)|\,|p(\eta)|^j
 \le \norm{\rho_{E',w}(\Theta(\Delta_q p^j))}
 \le C_2 \norm{\rho_{E',w}(\Theta(p)\sg)}^j .
\]
Here $C_2$ is independent of $j\ge1$ by $\sg^2=\sg$.
Every $|\eta(-\beta)|\ge1$ by antidominance. Thus the
first factor is nonzero even on a wall, and taking roots
proves the assertion.
\end{proof}

\subsection{Triangularity with a smaller unit group}\label{subsec:triunit}

\sectionopening{In this subsection, we compute the diagonal terms
of~\eqref{eq:shiftU} on the parabolic Bruhat cells when the averaging
subgroup contains only the prescribed torus units.}

Work at a finite place of residue size $q$. Take the local
factor in a fibre for a parabolic $P=MN$ of $G$.
As in Theorem~\ref{th:discrete}, the inducing space carries
the other compact variables. If $K^0$ is their compact
product and $C=P(\A^0)\cap K^0$, write $\A^0$ for the
adèles away from the place. The inducing space is the
subspace of $L^2(K^0,D_M)$ with covariance under $C$
through its Levi projection. Both the modular and imaginary
factors are trivial on $C$. The local Levi acts on the
values, including the specified unitary twist at the place.
A nonzero vector satisfying local linear operator equations
gives one in $D_M$ by taking a nonzero partial inner product
against a scalar function on $K^0$.

Conversely for $y\ne0$
in $D_M$ the continuous section
\[
       F(k_0)=\int_C b(c^{-1}k_0)R_{D_M}(c)y\,dc
\]
has the same local equations, since all local operators
commute with this action. Here $b$ is a continuous
nonnegative bump positive at the identity and supported
so near it that the integrand in
$\operatorname{Re}\ip{y}{F(1)}$ is positive where $b>0$.
This gives a nonzero vector in the required space. These
observations avoid point evaluation on a null global slice.

Write $J_S=J(S)$ and $J_{M,S}$ for its Levi counterpart with
the same torus units. In the local induced picture a
$J_S$-fixed section is determined by the values $F(r)$,
where $r$ runs through minimal representatives of
$W_M\backslash W$ and denotes also a pinned lift.
Indeed the cells follow from Iwasawa and residue Bruhat
decomposition for $I$, and $T(\OO)$ missing on the right
can be absorbed in $P$ on the left after conjugation by $r$.
In the compact model take the representative
\[
       F(r)=\vol(J_S)^{-1}\int_{rJ_S}F(k)\,dk ,
\]
using probability Haar on $K$ for both $dk$ and
$\vol(J_S)$ here.

The integral takes values in the
Hilbert space for the other variables.
The coset averages define a locally constant representative
in the local variable. For each element of the compact
parabolic subgroup, covariance holds almost everywhere
and hence everywhere in this variable. This gives the
parabolic extension and bounded evaluation at $r$.
Each $F(r)$
is $J_{M,S}$-fixed, since $r^{-1}$ takes positive Levi
roots to positive roots, and the uniform subgroup of the
torus is preserved by every integral lattice automorphism.

\begin{lemma}\label{lem:trishift}
Suppose a nonzero section satisfies the exact shift
equations~\eqref{eq:shiftU} for all strictly dominant
$\mu$ with character $\eta$. For some such $r$ there is a
nonzero $J_{M,S}$-fixed vector of the twisted discrete
inducing space satisfying the Levi shift equations for
\emph{all} $M$-dominant $\nu$, with character
$\eta_M=\eta\circ r^{-1}$, the same $\pi_*,S$, and the
Levi normalization. In particular $|\eta_M|=1$ on
$X_*(Z(M)^0)$.
\end{lemma}
\begin{proof}
Let $\lambda_P=2\rho_G-2\rho_M$ be the sum of the roots of $N$.
It pairs to zero with each
retained simple coroot and positively with every omitted
one. This follows since $\rho_G$ and $\rho_M$ pair to
one with their respective simple coroots, and positive Levi
roots pair nonpositively with omitted simple coroots.
Thus $\lambda_r=r^{-1}\lambda_P$ distinguish the cells
by the reduced-word stabilizer argument above. Order them
by the positive root cone.

Put $t_\mu=\mu(\pi_*)$. In evaluating the shift at $r$
it suffices to average $F(rjt_\mu)$ over $j\in U^+(\OO)$.
Indeed the torus units and negative factors conjugate
through $t_\mu$ into $J_S$, so the orbit of the right
coset under $J_S$ is already transitive under $U^+(\OO)$.
Write $j=u n$ in the ordered root coordinates carried
respectively positive and negative by $r$.
These two factors have product Haar measure, since
multiplication is triangular in root height with unit
diagonal. The second set of roots maps into the opposite
radical by minimality. We have
\[
 r j t_\mu=(rur^{-1})t_{r\mu}\, r n_0,\qquad
                   n_0=t_\mu^{-1} n t_\mu.
\]
If $n_0$ is integral it belongs to $J_S$. Otherwise the
cell of $r n_0$ has strictly higher weight than $\lambda_r$.

For the integral calculation use a simple coroot basis
and one primitive root vector per root. This lattice is
\[
 \operatorname{Lie}(G)(F)\cap
       \operatorname{End}_{\OO}(V_{\OO})
      =\bigoplus_i\OO H_i\oplus\bigoplus_{\beta\in\Phi}\OO E_\beta .
\]
Indeed the diagonal coefficients recover the coroot
coordinates integrally because the weights span $X$.
The root vectors have disjoint nonzero degree supports
and are primitive by Section~\ref{sec:model}. The same
argument works for a standard derived Levi since restriction
to a subset of the simple coroots is surjective on character
lattices. Conjugation by an integral matrix with integral
inverse in the group preserves this intersection, and its
reduction acts by the reduced matrix. The resulting preservation
of integral vectors and primitivity holds in every exterior power.

To prove the strict inequality, let $v_P$ be the wedge of a
basis of the integral root spaces of $\operatorname{Lie} N$
inside the corresponding exterior power of $\operatorname{Lie}G$.
It spans a $P$-stable line of weight $\lambda_P$. Pinned
Weyl representatives permute root spaces integrally, so
$r^{-1}v_P$ is a primitive weight vector of weight $\lambda_r$.
In $n_0^{-1}r^{-1}v_P$ all weights are at least $\lambda_r$.
Normalize by a scalar to an integral primitive vector and
reduce.

If $r n_0\in P r' J_S$, the lowest weight of
the reduction is precisely $\lambda_{r'}$, since the last
factor reduces into the positive Borel, scaling the
extremal coefficient by a unit. Throughout this comparison
we reduce the integral direct sum of weight spaces, also in
the exterior power. Distinct weights in the lattice remain
distinct even if their restrictions to the finite torus
of residue points coincide. Each positive root subgroup
preserves the increasing-weight filtration and acts as
the identity on its graded pieces by the integral
triangular formulas. Hence $\lambda_{r'}\ge\lambda_r$.

Equality implies $r'=r$. In that case the element
$r n_0 r^{-1}$ of $N^-$ belongs to
\[
   P\, r J_S r^{-1}\subset
        P N^-(\OO) K_1=P N^-(\OO).
\]
For the inclusion factor the positive part of $J_S$
as above. For the equality move the normal principal kernel
$K_1$ past $N^-(\OO)$ and factor $K_1$ as in
Section~\ref{sec:model}, putting the negative Levi factors
before the opposite radical. Since $P\cap N^-=1$, this
would make $n_0$ integral, a contradiction.

Take $r$ maximal in this order among nonzero values of
$F$. For all strict $\mu$ only the diagonal contributes.
Its probability is
\[
 q^{-d_*\sum_{\alpha>0,\ r\alpha<0}\ip{\alpha}{\mu}}
                 =q^{-d_*(h_G(\mu)-h_G(r\mu))}.
\]
Indeed in each such root the condition on $n$ is that its
parameter be divisible by $\pi_*^{\ip{\alpha}{\mu}}$.
The positive factors carried positive project onto the
whole integral positive Levi group with Haar probability,
since all its positive roots occur. The modulus factor is
\[
 \delta_P(t_{r\mu})^{1/2}
            =q^{-d_*(h_G(r\mu)-h_M(r\mu))}.
\]
Thus after the scalar in~\eqref{eq:shiftU} the diagonal
operator on $F(r)$ is $U^M_{r\mu}$ with
$h_M(\nu)=\ip{\rho_M}{\nu}$. Here $r\mu$ is $M$-dominant.

For any $M$-dominant $\nu$ take $\mu$ so deep that
$\mu+r^{-1}\nu$ is strictly dominant. Apply the semigroup
law for the Levi, valid also for weak dominance by the
same contractions, and cancel the nonzero eigenvalue
$\eta(\mu)$. This gives the claimed extension of the
equations. Take a partial inner product as above. On a
central cocharacter the shift is an ordinary unitary
translation on the level-fixed space, proving the last
assertion.
\end{proof}

\subsection{Extending the prescribed sign point from the derived group}\label{sub:generic22-5}

\sectionopening{In this subsection, we use the derived group comparison of
Theorem~\ref{th:derived} to extend the sign inequalities to a Levi subgroup
and then to the ambient group.}

For $M$ use $\Sigma(M,k,v)$ defined by~\eqref{eq:support}
on its full quotient, with its own Weyl group. Write
$\mathcal N_M(p)$ for the corresponding norm, suppressing
the field and place. We require two comparisons.

\begin{lemma}\label{lem:liftM}
For any standard Levi in $G$ as above,
\[
 \mathcal N_M(p)=\mathcal N_D(p)
        \quad(p\in\C[L_D]^{W_M}),\qquad
 \mathcal N_M(f)\le\mathcal N_G(f)
        \quad(f\in R^W).
\]
Moreover every character of $Y_T$ unitary on $X_*(Z(M)^0)$
whose restriction to $L_D$ belongs to $\Sigma(D,k,v)$
belongs to $\Sigma(G,k,v)$.
\end{lemma}
\begin{proof}
The first equality is~\eqref{eq:derivednorm}. We also
use the bundle in the proof of Theorem~\ref{th:derived}
on $M(k)\backslash M^1$, with base the norm-one idèle
classes in $T_b(k)\backslash T_b(\A_k)$.

Indeed all
characters of $M$ factor through $T_b$. Repeat the
product-measure proof there with Haar measure on the
norm-one subgroup of the base and its induced quotient
measure. This gives the same fibre. The local action of $D$ on
each fibre is again unitarily equivalent to its usual
action, by the rational conjugation and translation
argument there. This observation concerns the ambient
norm-kernel quotient and needs no disintegration of
its discrete subspace.

For the second comparison, in normalized local induction
from $M$ evaluation at one identifies the two finite sign
spaces up to a fixed scalar in norm. Indeed the minimal
representatives $r$ have all inversions of $r^{-1}$ in
the radical, so the representatives of $IrI/I$ are in
$N(\OO)r$. Thus $F(r)=(-q^{-1})^{\ell(r)}F(1)$ on sign.
For $a\in W_M$ the cosets at one give precisely the Levi
operators. Projecting a section on $PI$ with value $y$ of
Levi sign at one to sign gives the value
$P_{W_M}(q^{-1})y/P_W(q^{-1})$ there by~\eqref{eq:proj}.
This gives surjectivity.

With Haar probability on $K$
the cell of $r$ has mass $q^{\ell(r)}P_{W_M}(q)/P_W(q)$,
since it is the union of the cells of $a r$ for $a\in W_M$
and lengths add. On sign the norm is therefore
\[
 \|F\|^2=\frac{P_{W_M}(q)}{P_W(q)}
              \frac{P_W(q^{-1})}{P_{W_M}(q^{-1})}\|F(1)\|^2
          =q^{-\dim N}\|F(1)\|^2 .
\]
The last equality uses reversal by the two longest elements.
On the entire fixed spaces, evaluation at one intertwines
$\Theta_\mu^G$ with $\Theta_\mu^M$. For a dominant $\mu$
use the diagonal calculation at $r=1$ of
Lemma~\ref{lem:trishift}, with full torus units, so
all positive coordinates stay on that cell. Then use
invertibility to take differences \emph{before}
restricting to sign.

Apply this description to every fibre of $M$ in
\eqref{eq:fibnorm}. If its inducing Levi is $M_1$, take
the fibre of $G$ with the same $M_1$ and the same real
parameter by adjoining $N$ to the parabolic radical.
In both fibres the sign eigenvalues of $f$ are those from
the common inducing space, with the other compact variables
handled by the two maps at the start of
Subsection~\ref{subsec:triunit}. A nonzero
simultaneous central sign vector for $M$ gives a nonzero
sign vector in the twisted $D_{M_1}$ with the same equations
for $f\in R^W$ by evaluation and partial inner product.
The bump construction and the sign isomorphism give a
sign vector for $G$ with those equations. The norm test
on genuine eigenvectors proves the inequality.

Finally take the character $\xi$ in the last assertion.
By the first equality its values on $\C[L_D]^{W_M}$ meet
the $M$-sign inequalities. Extend these values to a point
$y\in\Sigma(M,k,v)$. For the extension, the second
part of Lemma~\ref{lem:norm} first gives simultaneous
approximate eigenvectors on the $M$-sign space for this
subalgebra.

In the sequence space of its proof the
resulting nonzero joint eigenspace reduces the commuting
star algebra of the full $M$-center. Apply the successive
real and imaginary extremum construction of that lemma
on this eigenspace to obtain a character of $R^{W_M}$
extending the given functional and satisfying the norm
bounds. As in the lemma this character is an evaluation.
After a Weyl move $y$ agrees with $\xi$ on $L_D$, since
invariant Laurent polynomials separate finite orbits by
interpolation and averaging.

On central cocharacters $y$ has modulus one by the tests
on unitary translations and their inverses. Thus $|\xi/y|=1$ on $Y_T$, since the two lattices together
have finite index. It factors through $Y_T/L_D$ and
can be realized by a global norm twist through $T_b$.
Choose the real exponents $t_j$ so that $q^{-it_j}$
has the desired value on each omitted coordinate.
Multiplication by this character on the full quotient
preserves the sign space and changes the translation
values by those factors, using its inverse if needed.
Thus $\xi$ belongs to $\Sigma(M,k,v)$ and the second norm
inequality gives the conclusion.
\end{proof}

\begin{prop}\label{prop:properocc}
Suppose~\eqref{eq:assertocc} holds for all proper standard
derived Levis of $G$. If $\eta$ is antidominant and occurs
downstairs in some proper parabolic fibre then it belongs
to $\Sigma(G,E',w)$.
\end{prop}
\begin{proof}
Lemma~\ref{lem:trishift} gives the character $\eta_M$.
Its restriction to $L_D$ is antidominant since $r^{-1}$
takes positive Levi coroots to positive coroots, and
$|\eta_M|=1$ on $X_*(Z(M)^0)$. On a derived cocharacter
the Levi shifts on $J_{M,S}$-fixed vectors agree with the
derived shifts.

Indeed the extra torus units commute with
the translation and normalize the derived level, and the
imaginary parameter is trivial on the derived group.
Pass to the bundle for $M(E)\backslash M^1$ used in
Lemma~\ref{lem:liftM}. There is a nonzero fibre slice
satisfying all the derived equations, since they are
countably many and hold as Hilbert space equalities.

Use the unitary identification there to remove the twist
by the base point. This gives exact equations in the full
derived quotient, and then in at least one of its spectral
fibres by taking a nonzero component on a common set of
full measure. Thus the induction hypothesis applies to
$\eta_M|_{L_D}$, with the same norm parameters. For the
trivial derived group the sign statement is immediate.
Apply Lemma~\ref{lem:liftM} upstairs and use the Weyl
invariance of the tests to replace $\eta_M$ by $\eta$.
\end{proof}

By Lemma~\ref{lem:antifull}, to finish the induction it
remains to exclude an antidominant character occurring
only in the discrete fibre downstairs with no occurrence
upstairs. This is done in Lemma~\ref{lem:discup}.

\section{Separating a discrete occurrence}\label{sec:separate}

\sectionopening{In this section, we construct the two sequences of operators
in Proposition~\ref{prop:seplimit} under the assumption that a discrete
system of translation eigenvalues has no corresponding occurrence over the
extension.}

Assume that $\eta$ occurs in the discrete spectrum downstairs
and in no proper parabolic fibre there. Assume also, for a
contradiction, that it occurs in no fibre upstairs.

\subsection{Smoothing at infinity}\label{sub:generic23-1}

\sectionopening{In this subsection, we choose a smooth convolution operator
which fixes a nonzero vector in the prescribed discrete eigenspace of
Section~\ref{sec:induced}.}

Write $R_\infty=G(E_\infty)$ and identify the upper group at
infinity with $R_\infty^l$ in the order of Theorem~\ref{th:loops}.
Until the auxiliary place is chosen, use the level of that
theorem at $v$ and the level modulo $M$ at every other
finite place downstairs. We may make $M$ sufficiently
divisible to keep the projection of a given joint
$\eta$-eigenvector nonzero, by strong continuity. Indeed
at $v$ the vector belongs to the smaller-unit level of
\eqref{eq:shiftU}, so it is fixed by $J$. Away from $v$
the levels are cofinal and commute with the equations.
Here $M$ is the level integer.

Choose a symmetric real nonnegative smooth density $f$
on $R_\infty$ of compact support and mass one, close enough
to the identity in support to act nontrivially on the
joint eigenspace with this level in the discrete summand.
It preserves that closed space and acts on it by a compact
self-adjoint contraction by Lemma~\ref{lem:family}, since
the finite projection can be included. Choose an eigenvalue $a\ne0$. For a sufficiently large integer $j$ put
\[
 p_a(t)=\left(1-\frac{(t-a)^2}4\right)^j
                   \left(1-(1-t/a)^2\right),\qquad
 \psi=p_a(f)^**p_a(f).
\]
Here the polynomial is evaluated by convolution and has
zero constant term.

We have $|p_a|\le1$ on $[-1,1]$:
near $a$ this holds on each factor and outside that
neighborhood the first factor tends uniformly to zero.
Since $p_a(a)=1$, $\psi$ fixes a nonzero vector in the
space in question. It is a smooth compactly supported
kernel giving a positive contraction in every unitary
representation.

Now choose the split place $u$ of Section~\ref{sec:loops}.
First refine the level there to the full Iwahori. The
joint $\eta$-space with this level and $\psi$ acting as one
is nonzero and finite dimensional in the discrete spectrum
by compactness at the refined level. The Bernstein
translations at $u$ preserve this space and are invertible
there. Choose a joint eigenvector and write $\gamma$ for
its lattice character at $u$. Finally refine to $J$ at $u$.
Take the resulting finite level $K$ and its partner $K'$
as in Theorem~\ref{th:loops}. Write
\[
 A=P_K\,\pi_\infty(\psi),\qquad
 A'=P_{K'}\,\pi'_\infty(\psi^{\otimes l})
\]
in the respective actions, and similarly in each fibre.
The upper convolution is also a positive contraction,
since the factors commute.

\subsection{Finiteness at eigenvalue one}\label{sub:generic23-2}

\sectionopening{In this subsection, we impose translation equations at the
auxiliary split place of Section~\ref{sec:loops} to restrict the continuous
induction parameters to a finite set.}

Take a finite list $\mathcal B$ of strictly dominant
cocharacters with $\Z\mathcal B=Y_T$, e.g.\ $\lambda_0$ deep
and the $\lambda_0+\alpha_i^\vee$.
Write $V_\mu$ for~\eqref{eq:shiftU} at $u$ with level
$J$, ordinary uniformizer and step one. Let $P_+$ be the
average over $J$ there. Put
\begin{align}
 T&=P_+-b\sum_{\mu\in\mathcal B}
       (V_\mu-\gamma(\mu)P_+)^*(V_\mu-\gamma(\mu)P_+),
       & D&=TA,\label{eq:auxT}\\
 b&>0,\qquad b\sum_{\mu\in\mathcal B}
                 (q_u^{h_G(\mu)}+|\gamma(\mu)|)^2<1 .\notag
\end{align}
Use $T'$ on just the selected copy over $u$ and put
$D'=T'A'$.

There is still a level projection
on every copy. These are products of commuting positive
contractions, since $A$ has exactly the single projection
$P_+$ at $u$ and similarly upstairs. Thus $0\le D\le A$
and $0\le D'\le A'$. Our chosen eigenvector is fixed by
$D$ because $V_\mu$ agrees with the full translation on
Iwahori-fixed vectors. The shifts at the primary place
commute with $D$ and the same holds upstairs. Indeed at
that place $J\subset J(S)$, so
$P_JP_{J(S)}=P_{J(S)}P_J=P_{J(S)}$.

\begin{lemma}\label{lem:finitelymany}
On each side only finitely many fibres have nonzero
one-eigenspace for $D$, respectively $D'$. The sum of
these spaces is finite dimensional.
\end{lemma}
\begin{proof}
We treat $D$. Work with one standard
parabolic $P=MN$ and vary $\lambda$. A nonzero fixed
vector of $D$ is fixed by $A$ and by $T$, by positivity
and the two upper bounds. Thus $\lambda$ stays in a
compact set by Lemma~\ref{lem:family}. Write the discrete
inducing space as an orthogonal sum of irreducible
representations $V_\alpha$, keeping multiplicities.
Their projections $E_\alpha$ act pointwise in the compact
model, preserve the covariance and commute with the
action at all parameters.

We have
\[
 \sup_\lambda\norm{\left(1-\sum_{\alpha\in B}E_\alpha\right)
                   \pi_{P,\lambda}(A)}
                    \longrightarrow0
\]
as the finite subsets $B$ increase. For one compact operator
this follows from strong convergence by a finite net on
the image of the unit ball. A second finite net works
uniformly since the family of compact operators is norm
continuous and vanishes at infinity. Choose $B$ with
supremum $<1/2$. Every fixed vector belongs to
the sum for this $B$, since its projection to the complement
would also be fixed.

Project to any nonzero component $V_\alpha$. By
\eqref{eq:auxT} all the equations $V_\mu y=\gamma(\mu)y$
hold on this component for $\mu\in\mathcal B$. They
hold for every strict $\mu$ by the semigroup law.
Indeed write it as the difference of two nonempty sums
from $\mathcal B$, adding the same generator to both
sums if necessary. Apply the equation for the second
sum and cancel its nonzero eigenvalue. No inverse
of the small-level shift is required.

Apply Lemma~\ref{lem:trishift} at $u$ on this summand.
For some $r$ every central cocharacter $\zeta$ of $M$
satisfies
\[
 \omega_{\alpha,\zeta}
  \exp\!\big(i\ip{\lambda}{H_M(\zeta(\vpi_u))}\big)
                    =\gamma(r^{-1}\zeta).
\]
The scalar $\omega_{\alpha,\zeta}$ is the action of this
central element on the untwisted $V_\alpha$, of modulus
one by Schur's lemma. For a basis of central cocharacters
the coefficient vectors are $-\log q_u$ times the columns
of the nonsingular character pairing matrix. Hence the
solution set in the parameter space is empty or a translate
of a full lattice, with finitely many points in our compact
set, also in dimension zero. The possible
$P,\alpha,r$ form a finite list. Each one-eigenspace is
finite dimensional by compactness of $A$ in the fibre.
The proof upstairs uses the same equations on the selected
split copy, which still see every real norm parameter.
\end{proof}

\subsection{An exact polynomial on the finite sum}\label{sub:generic23-3}

\sectionopening{In this subsection, we separate the joint generalized
eigenspaces of Lemma~\ref{lem:finitelymany} by polynomial interpolation and
obtain exponential convergence on both quotients.}

Write $U$ and $U'$ for the primary shifts of
Section~\ref{sec:loops} at $v$ and $w$. They commute in
each family.

\begin{prop}\label{prop:seplimit}
Under the assumptions at the beginning of this section
there is a polynomial $P$ in the shifts indexed by
$\mathcal B$ with zero constant term and an integer $k\ge1$
such that, writing
\[
 C_N=(P(U)D^k)^N,\qquad C'_N=(P(U')(D')^k)^N,
\]
we have on the respective full quotients
\begin{equation}\label{eq:seperr}
    \norm{C_N-\mathcal E}\le 2^{-N},\qquad
    \norm{C'_N}\le 2^{-N}\qquad (N\ge1)
\end{equation}
for a nonzero finite-rank idempotent $\mathcal E$ satisfying
$A\mathcal E=\mathcal E A=\mathcal E$.
\end{prop}
\begin{proof}
The one-eigenspaces of Lemma~\ref{lem:finitelymany}
reduce the corresponding primary shifts because the
self-adjoint operator defining them commutes with the
shifts.

On their finite-dimensional sum for both sides
consider the joint generalized eigenspaces. The tuple
$t=(\eta(\mu))_{\mu\in\mathcal B}$ occurs downstairs on
the discrete summand by construction. It occurs
nowhere else: on an ordinary joint eigenvector
the nonzero tuple extends to the whole strict cone by
the cancellation above. A joint generalized eigenspace
contains such an ordinary vector by successive kernels.

Choose a linear form $L$ separating all the distinct
tuples and zero, by avoiding finitely many proper
hyperplanes. Write $z_*=L(t)\ne0$ and take
$S=\{0\}\cup\{L(t'):t'\ne t\}$ over the competing tuples,
so $z_*\notin S$. With $h$ the
dimension of the entire sum set
\[
 B(z)=\prod_{s\in S}\left(\frac{z-s}{z_*-s}\right)^h,
 \qquad P=1-\big(1-B(L)\big)^h .
\]
Then $P(0)=0$, and $P$ gives exactly the identity on the
target generalized space and zero on all other joint
generalized spaces, by the order of vanishing of $P-1$
and $P$ respectively. This handles all Jordan blocks,
including competitors with zero coordinates.

In the discrete fibre downstairs let $\mathcal E$ equal
this (not necessarily orthogonal) projection on the
one-eigenspace and zero on its orthogonal complement, and
extend it by zero to the remaining spectrum. Both its range and the range of its
adjoint are fixed by $A$. On this fibre
$P(U)D^j\to\mathcal E$ in norm by compactness and
positivity of $D$. Each product with $\mathcal E$ in
either order equals $\mathcal E$.

On every proper fibre downstairs and every fibre upstairs
the norms of $P(U)D^j$, using primes upstairs, decrease
to zero. Indeed in each individual fibre $D$ is compact
and positive, and $P(U)$ kills its one-eigenspace. For
$j\ge1$ these norms are continuous by Lemma~\ref{lem:family}
and bounded by $C\norm{\pi_{P_0,\lambda}(A)}$ on a fibre
$(P_0,\lambda)$ by the uniform bound for the fixed
polynomial. Thus the bound tends to zero at parameter
infinity. On a compact set the increasing open sets where
the norms are $<1/2$ cover, so one $j$ suffices.
Choose $k$ large enough also for the discrete error to be
$<1/2$. The products of the error with the
idempotent vanish. Raising to the $N$-th power and
integrating the fibre estimates gives~\eqref{eq:seperr}.
\end{proof}

Every monomial in $P$ has a strictly dominant primary
translation after combining shifts. Its finite test, with
the auxiliary factor and the other projections, therefore
lies in the class of paired tests in Section~\ref{sec:loops}.
No bound on the sum of the absolute coefficients is implied
by~\eqref{eq:seperr}.

\section{A common cutoff for paired orbits}\label{sec:heights}

\sectionopening{In this section, we compare the height truncations of the two
orbits in Theorem~\ref{th:loops} before integrating over the archimedean
variables.}

We return to quotients by right multiplication by rational points and the
action $\rho(g)f(x)=f(g^{-1}x)$.

\subsection{Heights and rational flags}\label{sub:generic24-1}

\sectionopening{In this subsection, we estimate the difference between the
heights of competing rational flags and bound the number of compact
translates needed in Section~\ref{sec:trace}.}

Use the Cartan matrix $C_{ij}=\ip{\alpha_i}{\alpha_j^\vee}$,
and put $\mathbf a=C^{-1}\one$ with $\one$ the column of
ones. Then $\mathbf a_i\ge1/2$, the $\mathbf a_i$ being the
simple-coroot coordinates of half the sum of the positive
coroots, and $C^{-1}\ge0$ entrywise. Indeed if $Cv\ge0$ but $\min_i v_i/\mathbf a_i=s<0$,
at a minimizing index $i$ the off-diagonal signs give
$(Cv)_i\le s$, a contradiction.

Write $P_i$ for the maximal standard parabolic omitting $i$,
and $N_i$ for its radical. Use $v_i=v_{P_i}$ as in the
proof of Lemma~\ref{lem:trishift}. Its weight is
$b_i\omega_i$ with $b_i>0$ and $\omega_i$ the fundamental
weight, by the pairing calculation there. The stabilizer
of the line is $P_i$ since in a Bruhat cell the Weyl-translated
weight of $v_i$ survives, and only higher weights can be
added. Thus a stabilizing Weyl element lies in
$\langle s_j:j\ne i\rangle$.

Over $k=E$ or $E'$ take maximum coordinate sizes in the
exterior basis, using product-formula absolute values
(squared at complex places), and denote their product by
$\norm{\cdot}_{\A_k}$. At finite places the maximum norm
in the integral exterior basis is preserved by the maximal
compact by the intersection calculation in the proof of
Lemma~\ref{lem:trishift}. At infinity use matching bases at all copies.
Define
\[
 h_i(g)=-b_i^{-1}\log\norm{g v_i}_{\A_k},\qquad
 H_{k,i}(x)=\sup_{\gamma\in G(k)} h_i(g\gamma),
                       \qquad x=gG(k).
\]
By the product formula the supremum is over rational
$P_i$-flags.

At the identity every term is nonpositive by using
one nonzero rational coordinate. Left multiplication by a
compact set changes every $h_i$ uniformly by a bounded
amount, using matrix bounds in both directions and finite
integrality almost everywhere. Thus $H_k$ is finite,
bounded on compact sets and measurable by countability
and local quotient charts. Both $h_i$ and $H_{k,i}$ are
invariant by the product of the finite integral groups.
We use the maximum norm on real height vectors.

\begin{lemma}\label{lem:flagsep}
There is $A_0>0$ with $CH_k(x)\ge-A_0\one$. If
$(CH_k(x))_i>A_0$, a unique rational $P_i$-flag maximizes
the height and every other flag falls short by at least
$(CH_k(x))_i-A_0$. For some fixed compact $Z$ and all
$R\ge1$, the set $\norm{H_k(x)}\le R$ is covered by
$O(R^{\operatorname{rank}G})$ sets of the form $Zx_j$.
\end{lemma}
\begin{proof}
Choose a representative $g$ for which $\sum_i h_i(g)$
is within one of the supremum of that sum over all
representatives of $x$. By Iwasawa, applied to the
inverse, write
\[
 g=k_0 a n,\quad k_0\in K_{\max},\quad
 a\in T(\A_k),\quad n\in U^+(\A_k).
\]
Set
\[
 t_i=-\log|\omega_i(a)|_{\A_k},\qquad
 s_i=(Ct)_i=-\log|\alpha_i(a)|_{\A_k}.
\]
We have $h_i(g)=t_i+O(1)$ uniformly in $x$.

First, $s_i\ge-O(1)$. In the $i$-th simple
$\SL_2$ the image of $v_i$ is a homogeneous polynomial
vector $V_i(r,s)$ of degree $b_i$ in the first column.
Indeed the upper unipotent fixes $v_i$ and the diagonal
scales by that power. Taking second columns $(0,r^{-1})$
or $(-s^{-1},0)$ gives agreeing functions on the overlap.
The intersection of the two localized polynomial rings
is the polynomial ring. This simple group fixes $v_j$ for
$j\ne i$, since it is contained in $P_j$ and has no
nontrivial character.

Factor $n=n_0 x_i(z)$, where $n_0$ belongs to the
radical of the parabolic whose Levi has simple set
$\{i\}$. The radical is normalized by this $\SL_2$ and
fixes $v_i$, hence fixes every $V_i(r,s)$. We get
\[
       a n V_i(r,s)=\omega_i(a)^{b_i}
                     V_i(r+zs,\alpha_i(a)^{-1}s).
\]
For the torus factor this follows on the first-coordinate
chart by conjugating the negative simple root group, and
then by polynomial identity.

Transform $k^2$ in $\A_k^2$ by the linear map
$(r,s)\mapsto(r+zs,\alpha_i(a)^{-1}s)$.
Its image is a lattice of covolume proportional to
$|\alpha_i(a)|_{\A_k}^{-1}$. Use a box integral at finite
places with a common ordinary radius $R_0$ at every real
and complex embedding, squaring the complex sizes only in
the product. Take
$R_0^{2[k:\Q]}$ a sufficiently large constant times the
covolume. Two points in the box differ by a nonzero
lattice vector by the additive quotient argument of
Section~\ref{sec:loops}.
The product of the maximum local sizes of that difference
is $\ll_k|\alpha_i(a)|_{\A_k}^{-1/2}$. Complete the nonzero
rational preimage to a determinant-one matrix $m_i$. By
homogeneity and the product bound for the coefficients of
the fixed polynomial,
\[
 h_i(gm_i)\ \ge\ t_i+
       \tfrac12\log|\alpha_i(a)|_{\A_k}-O(1).
\]
The other coordinates are unchanged, so near-maximality
gives $s_i\ge-O(1)$.

Now let $\gamma\in G(k)$ lie in the Bruhat cell of $w$.
The component of weight $w(b_i\omega_i)$ in $n\gamma v_i$
is nonzero, rational and independent of $n$. Using one
nonzero coordinate, whose absolute values have product
one, gives
\begin{equation}\label{eq:flagweyl}
 h_i(g\gamma)\le t_i-\sum_j c_j s_j+O(1),\qquad
           \omega_i-w\omega_i=\sum_j c_j\alpha_j .
\end{equation}
Here $c_j\in\Z_{\ge0}$ by the reduced-word
expansion, and $c_i\ge1$ if $w\omega_i\ne\omega_i$:
otherwise the nonzero difference would be orthogonal
to $\omega_i$ for a Weyl-invariant inner product, contrary
to equality of the lengths of the orbit points.
It follows that $H_k=t+O(1)$ and $CH_k=s+O(1)$, since
$W$ is finite. When $(CH_k)_i$ is sufficiently large,
every flag different from the one of $g$ has height
at most $t_i-s_i+O(1)$ by~\eqref{eq:flagweyl}.
Enlarging $A_0$ proves both the uniform lower bound and
the asserted gap.

For the covering assertion put $a(t)$ equal to one at
finite places and give it fundamental coordinates
$\exp(-t_i/[k:\Q])$ at every infinite place. The fundamental
weights are a basis.
By compactness of norm-one idèle classes proved in
Section~\ref{sec:loops}, multiply $g$ on the right by a
rational torus element to put $a=a_0a(t)$ with $a_0$
in a fixed compact set, changing $n$ by conjugation.

Now put $n$ in a fixed compact set by rational right
translations, correcting each coordinate modulo $k$
in root-height order. The additive quotient is compact
and multiplication changes the as yet untreated higher
coordinates only. Since the $s_i$ are bounded below,
$a(t)n a(t)^{-1}$ stays in a compact set by the positive
root coordinates. Thus $x=z a(t)G(k)$ with $z$ in a fixed
compact set. Unit boxes in the $t$ coordinates and
$H_k=t+O(1)$ give the required cover, absorbing bounded
changes in $t$ into $Z$.
\end{proof}

Write $H'=H_{E'}$, $H=H'\circ j$. The latter has the
same covering assertion downstairs. Indeed $H(x)\ge lH_E(x)$
coordinatewise by testing the lower rational flags. The
local absolute values multiply with exponents equal to the
local degrees, which sum to $l$ above each place. Also $H_E\ge-A_0\mathbf a$ by
the lemma. These covers also bound integrals over height
regions since the regions are contained in compact sets.

\subsection{Comparing the two basepoints}\label{sub:generic24-2}

\sectionopening{In this subsection, we show that the centralizing element of
Theorem~\ref{th:loops} preserves the height of every sufficiently separated
maximizing flag.}

Take an ordinary pair $(h,x)$ and its partner from
Theorem~\ref{th:loops}. Put
\[
 x_0=j(x),\qquad x_1=sx_0,\qquad h_0=j(h).
\]
Allow a simultaneous move by $j(g)$, conjugating $s,h_0$
as well and using $gx$ in place of $x$. Thus $h_0$ fixes
both points, $s$ centralizes $h_0$ and the orbit of $x_0$
under all powers of $s$ is relatively compact. Call a
move $B$-bounded if it changes every $h_i$ upstairs, on
every representative, by at most $B$.

Suppose $h_0$ is $B$-bounded, and set $X_b=H'(x_b)$ for
$b=0,1$. Then
\begin{equation}\label{eq:gapcompare}
       (CX_b)_i>A_0+2B\quad\Longrightarrow\quad
                          X_{b,i}\le X_{1-b,i}.
\end{equation}
Indeed take a maximizing representative $g_b$ at such a
coordinate. By Lemma~\ref{lem:flagsep} the representative
$h_0g_b$ gives the same flag, so
$g_b^{-1}h_0g_b\in P_i(E')$. Its centralizer is contained
in $P_i$. To prove this over the algebraic closure,
conjugate the element to the regular torus element of
Section~\ref{sec:loops}.

Every flag fixed by this torus
element is fixed by the entire torus. In fact in its
Bruhat cell write a flag uniquely as $u\dot wP_i$, with
$u$ in the product of the positive roots carried by
$w^{-1}$ into the opposite radical. This follows by
factoring the remaining positive roots into the stabilizer.
Conjugating $u$ by the torus element must preserve it.
Each parameter is zero because every root value differs
from one. The full centralizer is the torus by the
strict valuation at the distinguished place. The
algebraic assertion thus holds over all completions.

Consequently $g_b^{-1}s g_b\in P_i(\A_{E'})$.
The character on the line gives a constant $d_i$ such
that for all left moves $z$ and integers $m$,
\[
             h_i(zs^m g_b)=h_i(zg_b)+m d_i.
\]
At $z=1$ the left side is bounded above by $H'_i(s^m x_b)$,
bounded uniformly by relative compactness. Taking both
signs of $m$ gives $d_i=0$. The choices $m=1$ or $-1$
give~\eqref{eq:gapcompare}.

Put $z_0=1$, $\tilde z=(z_0,\ldots,z_{l-1})$ at infinity,
$z_a\in R_\infty$. Assume $\tilde z$ and all $j(z_a)$
are $B$-bounded, writing $j$ for diagonal extension.
Set
\[
       Y_1=H'(\tilde z x_1),\qquad
       Y_0=\frac1l\sum_{a=0}^{l-1} H(z_a x).
\]
When the gap condition in~\eqref{eq:gapcompare} holds on
both sides we have
\begin{equation}\label{eq:movedgap}
                             Y_{1,i}=Y_{0,i}.
\end{equation}
Indeed $X_{1,i}=X_{0,i}$, and $g_0,s g_0$ are maximizing
representatives, remaining so under all the indicated
moves since competitors are separated by more than $2B$.
Also $\sigma(g_0)=g_0p$ with $p\in P_i(E')$ by uniqueness
of the flag for the fixed point $x_0$ and invariance of
the heights under $\sigma$.

Thus the projective lines of
$g_0v_i$ agree over the copies at each infinite place.
The change of the logarithmic size under $z_a$ in one
copy depends only on the projective line, and hence
equals $1/l$ of the change for the diagonal $j(z_a)$.
Summing these equalities and using $d_i=0$ gives
\eqref{eq:movedgap}.

\begin{lemma}\label{lem:cutoff}
There exists a smooth compactly supported function
$\tau$ on the real height space, identically one near
zero, such that under the boundedness assumptions above
\[
                     \tau(Y_1/T)=\tau(Y_0/T)
                           \qquad(T>A_0+2B).
\]
\end{lemma}
\begin{proof}
Take $M_0>\max(2,6\max_i\mathbf a_i)$ and a smooth
$0\le\phi\le1$ equal to one on $[-M_0,M_0]$ and supported
in $(-M_0-1,M_0+1)$. Put
$\tau(y)=\prod_i\phi(y_i/\mathbf a_i)$.
We have
\[
  X_b\ge-T\mathbf a,\qquad \norm{Y_b-X_b}\le T/2.
\]
If either product is nonzero, its $X_b$ satisfies
$X_b\le(M_0+2)T\mathbf a$, since $\mathbf a_i\ge1/2$, and
so does $X_{1-b}$. Otherwise
at a maximum of $X_{1-b,i}/\mathbf a_i$ of value
$r>(M_0+2)T$ the off-diagonal signs give
$(CX_{1-b})_i\ge r$. Then~\eqref{eq:gapcompare} forces
$X_{b,i}\ge X_{1-b,i}$, a contradiction.

If now $X_{b,i}\ge(M_0-1)T\mathbf a_i$, the upper
bounds on the other coordinates give
\[
        (CX_b)_i\ge(M_0+2-6\mathbf a_i)T>T .
\]
The opposite coordinate is at least as large, so both gaps
hold and~\eqref{eq:movedgap} gives equality of the factors
of $\tau$. At all remaining indices both factors are one
by the bounds above. This proves the equality also if one
product vanishes; if both vanish it is trivial.
\end{proof}

\section{The twisted trace and sign ascent}\label{sec:trace}

\sectionopening{In this section, we use the matched orbits of
Section~\ref{sec:loops} and the common cutoff of Section~\ref{sec:heights} to
prove cyclic ascent of the sign spectrum.}

We compare the truncated integrals for the tests of
Section~\ref{sec:separate} at each fixed power; this avoids
estimating the sum of the absolute values of the coefficients of the
polynomial.

\subsection{Kernels and periodization}\label{sub:generic25-1}

\sectionopening{In this subsection, we give continuous representatives of the
smoothed kernels of Section~\ref{sec:separate} so that their values on the
twisted diagonal are well defined.}

Fix Haar measure on $\mathcal G,\mathcal G'$ inducing the
quotient probabilities on $Y,Y'$ with counting measure on
the rational subgroups. For a Haar $dr$ on $R_\infty$ use
product Haar at infinity upstairs. Write $v_K,v_{K'}$ for
the two level volumes in the resulting finite Haar measures.
The smoothing densities are
\[
 a(g)=\frac{\one_K(g_f)}{v_K}\psi(g_\infty),\qquad
 a'(g')=\frac{\one_{K'}(g'_f)}{v_{K'}}
                    \prod_{i=0}^{l-1}\psi(g'_{\infty,i}).
\]
For $x=g_xG(E)$ and $y=g_yG(E)$ define
\[
          p_x(y)=\overline{\sum_{\lambda\in G(E)}
                         a(g_x\lambda g_y^{-1})}.
\]
The sum is independent of the lifts. On compact sets of
the two variables we can use compact lift sets by local
charts, so the sum is locally finite by discreteness.
For $x$ in a compact set all $y$ in the support lie in a
common compact set since $y\in\supp(a)^{-1}x$.
Thus $x\mapsto p_x$ is continuous into $L^2(Y)$ and
$Af(x)=\ip{p_x}{f}$ gives a continuous representative.
At each fixed $x$ this agrees with integrating the group
density against any measurable representative of $f$.
Indeed we may unfold with absolute values since the periodized kernel of
$|a|$ at fixed $x$ is bounded and compactly supported in $y$.

The kernel of $A C_N A$ is everywhere
$\ip{p_x}{C_N p_y}$. For a compactly supported continuous
test function $f$, self-adjointness gives
$Af=\int p_y f(y)\,dy$ as a Hilbert space integral,
which proves the kernel formula. The product also has
a continuous compactly supported group density and hence
a continuous periodized kernel. Applied to every such $f$
the two kernels give continuous functions agreeing in
$L^2$, so they agree at every $x$ by full support.
Testing in $y$ and using continuity proves equality for
every pair. All statements apply to primed kernels. In particular we can evaluate on the twisted diagonal
even if it has product measure zero.

\subsection{The exact comparison}\label{sub:generic25-2}

\sectionopening{In this subsection, we unfold the two truncated integrals
over the corresponding stabilizers of Theorem~\ref{th:loops} and compare
their Haar measures.}

Put $m=l-1$, $z_0=1$, $z=(z_1,\ldots,z_m)\in R_\infty^m$,
$\tilde z=(1,z_1,\ldots,z_m)$ and
$\Psi_N=\psi^{*(kN+2)}$, a convolution power.

\begin{prop}\label{prop:trace}
For a sufficiently large constant $c$ independent of $N$,
\begin{equation}\label{eq:exacttrace}
\begin{aligned}
 &\int_{Y'} \tau\!\left(\frac{H'(x')}{cN}\right)
                 \ip{p'_{x'}}{C'_N p'_{\sigma x'}}\,dx'\\
 &\quad=\int_Y\int_{R_\infty^m}
       \tau\!\left(\frac{\sum_{i=0}^m H(z_i x)}{cNl}\right)
       \left(\prod_{i=1}^m\Psi_N(z_{i-1}z_i^{-1})\right)
                 \ip{p_{z_m x}}{C_N p_x}\,dz\,dx .
\end{aligned}
\end{equation}
\end{prop}
\begin{proof}
Expand the finite parts, namely $P(U)^NT^{kN}$
with the finite projections and the corresponding primed
expression, as at the end of Section~\ref{sec:loops}.

The primary shifts combine by the semigroup
law, and the auxiliary convolutions, including adjoints,
are identical on one split copy. The primary unit averages
can be paired term by term by the norm map, retaining the
indexing by upper unit classes even when their images repeat. All the lower
double cosets used are contained in $Z^N$ for some fixed
compact $Z$ in the group over the finite adèles. This follows
by expanding one factor first and taking the $N$-fold
products of its finitely many compact supports, including
the levels. No cancellations of coefficients are needed.

For one such paired term let $d_0$ be the common number
of right cosets. The densities after smoothing at both
ends are
\[
 \frac{\one_{\mathcal D}(g_f)}{d_0 v_K}\Psi_N(g_\infty),
 \qquad
 \frac{\one_{\mathcal D'}(g'_f)}{d_0 v_{K'}}
                   \Psi_N^{\otimes l}(g'_\infty).
\]
The additional finite projections are absorbed. Smoothing on the left and on
the right accounts for the two additional convolutions at infinity. At
$(x',\sigma x')$ the group arguments of
the periodized kernel are exactly
$g_{x'}\lambda'\sigma(g_{x'})^{-1}$ with $\lambda'\in G(E')$.
These are the entries of the twisted loops through $x'$.
At $(z_m x,x)$ the arguments are
$z_m g_x\lambda g_x^{-1}$ (with $z_m$ on the left) for the
ordinary loops through $x$.

For fixed $N$ the sums and integrals converge absolutely.
The chain of factors from $\Psi_N$ confines the $z_i$
and their inverses to products of $O(N)$ elements from a
fixed compact set since $m$ is fixed. Consequently
$H(z_i x)-H(x)=O(N)$ uniformly in $x$.
Each $H_i(z_jx)$ is bounded below by $-A_0\mathbf a_i$.
When the ordinary cutoff is nonzero, its support gives
\[
   -A_0\mathbf a_i\le H_i(x)\le
       \big(clN(M_0+1)+(l-1)A_0\big)\mathbf a_i.
\]
Thus $\norm{H(x)}\le C_1N$ on the support. Upstairs the
cutoff imposes a similar height bound. The compact covers of
Section~\ref{sec:heights} and the local finiteness of the
kernel sums give the assertion.

For fixed $N$ only finitely many orbits contribute: the
height bounds confine the basepoints to compact sets. Finitely
many relatively compact quotient charts give compact sets
$U,U'$ of lifts. Let $D,D'$ contain the supports of the two
group densities and let $Z_N$ contain the possible $z_m$.
The finite double coset decompositions and the convolution
bounds allow us to take all three sets compact. Moving the
basepoint to the identity coset puts the rational entries in
\[
        U^{-1}Z_N^{-1}DU,\qquad (U')^{-1}D'\sigma(U'),
\]
respectively. Each compact set meets the corresponding discrete
rational subgroup in a finite set.

Group the pairs into orbits and use Theorem~\ref{th:loops}
to choose representatives $(h,x)$ and $(\delta,x')$ with
$x'=s j(x)$. If $\Lambda$ is the stabilizer of the ordinary
pair, the ordinary contribution unfolds to integration over
$\mathcal G/\Lambda$, and the upper one over
$\mathcal G'/j(\Lambda)$. Indeed for a fixed basepoint
the entries in the class are indexed by
$\operatorname{Stab}(x)/\Lambda$. Summing over this
discrete fibre and integrating over the base gives the
stated measure by quotient integration. The base stabilizer
is conjugate to the rational subgroup, with the same
normalization by unimodularity. The same holds for the twisted action. No finite covolume is
required of the pair stabilizer.

For a nonnegative function $\Phi$ on the latter quotient
supported where $g'_f\in K'j(\mathcal G_f)$ one has
\begin{equation}\label{eq:levelratio}
 \frac1{v_{K'}}\int_{\mathcal G'/j(\Lambda)}\Phi(g')\,d\dot g'
 =\frac1{v_K}\int_{R_\infty^m}\int_{\mathcal G/\Lambda}
   \int_{K'}\Phi(k'\tilde z\,j(g))\,dk'_{\rm prob}\,d\dot g\,dz .
\end{equation}
First on the full groups compare the cosets
$K\backslash\mathcal G_f$ and
$K'\backslash K'j(\mathcal G_f)$. They correspond
bijectively by $j^{-1}(K')=K$, each of mass one
after division by its level volume. The $K'$-average
absorbs $j(K)$.

At infinity the change of variables
$(r,z)\mapsto(r,z_1r,\ldots,z_mr)$ preserves product Haar
by right invariance. To obtain~\eqref{eq:levelratio},
lift $\Phi$ with an indicator of a measurable fundamental
domain for $j(\Lambda)$, obtained from countable local
charts. Unfold the $g$-variable on the right over
$\Lambda$. The sum of the indicators is one since
$k'\tilde z\,j(g\lambda)=k'\tilde z\,j(g)j(\lambda)$.
This proves the formula, hence also for integrable functions.

By~\eqref{eq:loopcompare} the twisted orbital integrand
has the required support. At $g'=k'\tilde z\,j(g)$
its finite condition is exactly
$(ghg^{-1})_f\in\mathcal D$. Indeed any other choice of
the lower conjugator in~\eqref{eq:loopcompare} differs
on the left at finite places by $K$. The finite test and
the height ignore $k'$ since $\sigma K'=K'$ and the
finite level is integral. The infinite coordinates of
$g'\delta\sigma(g')^{-1}$ are
\[
   (z_0z_1^{-1},\ldots,z_{m-1}z_m^{-1},
                              z_m(ghg^{-1})_\infty).
\]
Thus the chain in~\eqref{eq:exacttrace} occurs exactly
with the required order.

Whenever the other factors are nonzero, $j(ghg^{-1})$
is $B$-bounded with $B=C_2N$, independently of all the
orbits and summands. Its finite part satisfies this by
the bound $Z^N$. The last infinite factor and the preceding
chain bound the infinite part by products of $O(N)$
elements of fixed compact sets. The same bound, increasing
$C_2$ if necessary, holds for $\tilde z$ and $j(z_i)$.
Apply Lemma~\ref{lem:cutoff} at the simultaneously moved
basepoints, with $T=cN>A_0+2C_2N$. It gives
\[
 \tau\!\left(\frac{H'(\tilde z\,j(g)x')}{cN}\right)
       =\tau\!\left(\frac{\sum_{i=0}^m H(z_i gx)}{cNl}\right).
\]
Together with~\eqref{eq:levelratio} and the common factor
$d_0^{-1}$ this identifies the two orbital contributions.
Summing first over classes and then with the common
coefficients proves~\eqref{eq:exacttrace}. No commutation
of the upper auxiliary test with $\sigma$ was used.
\end{proof}

\subsection{The limit without a uniform variation estimate}\label{sub:generic25-3}

\sectionopening{In this subsection, we apply the operator norm estimates of
Proposition~\ref{prop:seplimit} to~\eqref{eq:exacttrace} after Fourier
inversion of the cutoff.}

\begin{lemma}\label{lem:discup}
Let $G$ be a simply connected split semisimple group of positive rank
as in Section~\ref{sec:loops}, and let $E'/E$, $v$, $w$ be as in
Hypothesis~\ref{hyp:asc} with $l$ satisfying~\eqref{eq:loopprime}.
Let $\eta:Y_T\to\C^\times$ occur downstairs in the sense of
Definition~\ref{def:occ} in the fibre with $P=G$, that is in
$L^2_{\rm disc}(G(E)\backslash G(\A_E))$ (here $\mathfrak a_G=0$),
and in no fibre $(P,\lambda)$ downstairs with $P\ne G$. Then $\eta$
occurs upstairs.
\end{lemma}
\begin{proof}
Suppose that $\eta$ occurs in no fibre upstairs. Then all the
assumptions at the beginning of Section~\ref{sec:separate} hold.
Choose $\psi$, the split place $u$, $\gamma$, the levels $K,K'$ of
Theorem~\ref{th:loops} and $A,A'$ as in
Subsection~\ref{sub:generic23-1}, and $T,T',D,D'$
by~\eqref{eq:auxT}. Proposition~\ref{prop:seplimit} gives a polynomial $P$, $k$,
$C_N$, $C'_N$ and a nonzero finite-rank idempotent $\mathcal E$
with~\eqref{eq:seperr} and $A\mathcal E=\mathcal E A=\mathcal E$.
Lemma~\ref{lem:flagsep} gives $A_0$ and, for a fixed compact $Z$,
the covering of $\{\norm{H_k}\le R\}$ by $O(R^{\operatorname{rank}G})$
sets $Zx_j$, for $k=E,E'$. Lemma~\ref{lem:cutoff} gives $\tau$,
with $\tau(0)=1$. With the kernels $p_x,p'_{x'}$ of
Subsection~\ref{sub:generic25-1}, Proposition~\ref{prop:trace} gives
$c$, independent of $N$, such that~\eqref{eq:exacttrace} holds for
every $N\ge1$. We show that as $N\to\infty$ the left side
of~\eqref{eq:exacttrace} tends to zero and the right side tends to
$\operatorname{rank}\mathcal E>0$, a contradiction.

For each compact $Z\subset\mathcal G$ we have
\begin{equation}\label{eq:rowmom}
                   \sup_{x\in Y}\int_{Zx}\norm{p_y}^2\,dy<\infty.
\end{equation}
We may assume $1\in Z$. Take a compact neighborhood $L$
of $\supp(a)\cup\{1\}$ and set
\[
    V=Z^{-1}LL^{-1}Z,\qquad
    b_x=\#(\operatorname{Stab}(x)\cap V).
\]
For $y\in Zx$ and each fixed $t\in Y$, the sum defining $p_y(t)$
has at most $b_x$ nonzero
terms since the quotient of a contributing argument
by a fixed one lies in $\operatorname{Stab}(y)\cap LL^{-1}$.
Thus $\norm{p_y}_\infty\le b_x\norm a_\infty$, while
$\norm{p_y}_1\le\norm a_1$ by unfolding.

Each point of
$Zx$ has at least $b_x$ lifts to $ZV$ under $g\mapsto gx$.
Consequently $\vol(Zx)\le\vol(ZV)/b_x$, cancelling this
multiplicity and proving~\eqref{eq:rowmom}.
The same proof applies upstairs. On the two height ranges
of radius $O(N)$ the integrals of $\norm{p_y}^2$ and $\norm{p'_{y'}}^2$ are
therefore polynomially bounded by Lemma~\ref{lem:flagsep}.
The same holds on the $\sigma$-image upstairs by invariance
of probability and compactness of $\sigma(Z)$.
The left side of~\eqref{eq:exacttrace} now tends to zero
by Cauchy--Schwarz and~\eqref{eq:seperr}.

On the right insert $\one_{W_N}(x)$ with
$W_N=\{x:\norm{H(x)}\le C_1N\}$ as in the support argument of the proof of
Proposition~\ref{prop:trace}
\emph{before} expanding the cutoff by Fourier inversion.
Use the normalization
$\tau(y)=\int\widehat\tau(\xi)e^{i\ip{\xi}{y}}\,d\xi$.
Here $\widehat\tau\in L^1$ by repeated integration by
parts. At every fixed $N$ the inserted restriction and the
compact chain supports justify Fubini. At fixed frequency set
\[
 e_N(x)=\exp\!\left(\frac{i\ip{\xi}{H(x)}}{cNl}\right),\quad
 M_N f=e_N f,\quad B_N=A^{kN+1}M_N A,\quad L_N=B_N^m.
\]
Here $M_N,B_N,L_N$ are contractions.

At this frequency
the integral on the quotient is exactly
\begin{equation}\label{eq:frequency}
             \int_{W_N} e_N(x)\ip{p_x}{L_N C_N p_x}\,dx .
\end{equation}
Indeed for $u\in L^2(Y)$ use the continuous representative
of $Au$. For every $x$ and $r\in R_\infty$,
\[
 \int_{R_\infty}\Psi_N(r z^{-1}) e_N(zx)(Au)(zx)\,dz
      =(A^{kN+2}M_N A u)(rx)=\ip{p_{rx}}{B_N u}.
\]
The function $e_N Au$ has a specified locally bounded
Borel representative invariant pointwise under $K$. Indeed
$K$ is contained in the finite integral group, hence $j(K)$
is integral as well, and $H=H'\circ j$ is $K$-invariant.
The density of $A$ is left $K$-invariant, so the finite Haar average in convolution by
$A^{kN+2}$ fixes this representative of $e_N Au$ pointwise.
The change of variable $z=g_\infty^{-1}r$ preserves Haar.
The periodization argument at the start of the section
gives the first equality pointwise, and the second follows
by equality of continuous representatives. Starting with
$u=C_N p_x$, integrate successively in $z_m,\ldots,z_1$
to obtain~\eqref{eq:frequency}. No arbitrary $L^2$
representative has been restricted to a single
archimedean orbit.

Replacing $C_N$ by $\mathcal E$ in~\eqref{eq:frequency}
introduces an error of at most $2^{-N}\int_{W_N}\norm{p_x}^2\,dx=o(1)$
uniformly in the frequency. Choose an orthonormal basis
$u_i$ of the range of $\mathcal E$ and set
$v_i=\mathcal E^*u_i$. Then
$\mathcal E=\sum_i u_i\ip{v_i}{\,\cdot\,}$.
Both lists are fixed by $A$. Since
$\ip{v_i}{p_x}=\overline{v_i(x)}$ for the continuous representatives given by $A$,
the expression after replacement is
\[
           \sum_i \ip{v_i}{\one_{W_N} M_N A L_N u_i}.
\]
For fixed $\xi$, $M_N$ and $\one_{W_N}M_N$ tend strongly
to the identity by bounded convergence.

Since $A$ fixes
$u_i$, $\norm{B_N u_i-u_i}\le\norm{M_Nu_i-u_i}$.
Telescoping with $m$ fixed gives $L_Nu_i\to u_i$.
The last display tends to
\[
      \sum_i\ip{v_i}{u_i}=\operatorname{rank}\mathcal E>0
\]
and is bounded by $\sum_i\norm{u_i}\norm{v_i}$ uniformly
in $\xi,N$. Dominated convergence against $\widehat\tau$
gives the same positive limit for the right side of
\eqref{eq:exacttrace}, since $\tau(0)=1$. This contradicts
the zero limit for the left side. The argument only uses
absolute integrability of the convolution chain at each
fixed $N$, whose total variation may grow with $N$.
\end{proof}

\begin{theorem}[Cyclic ascent of sign support]\label{th:cyclicall}
Hypothesis~\ref{hyp:asc} holds for every Chevalley model,
including rank one and products. In fact~\eqref{eq:cycnorm}
holds for every invariant Laurent polynomial in the indicated
extensions. The threshold can be taken from
\eqref{eq:loopprime} for the group and its standard derived
Levis.
\end{theorem}
\begin{proof}
Let $\Delta$ be the set of simple nodes of $G$. For $S\subset\Delta$
let $D_S$ be the standard derived Levi of
Subsection~\ref{sub:generic22-1}, the subgroup generated by the root
groups of the roots in the span of $S$. It is a simply connected
split semisimple group with simple coroot basis $L_S$ of its
cocharacter lattice and a Chevalley model obtained by restricting the
weights, and $\operatorname{rank}D_S=|S|$, $D_\Delta=G$,
$D_\emptyset=1$. For $S'\subset S$ the standard derived Levi of $D_S$
on the nodes $S'$ is $D_{S'}$, since both are generated by the root
groups of the roots in the span of $S'$. Thus the proper standard
derived Levis of $D_S$ are the $D_{S'}$ with $S'\subsetneq S$.

Let $N_0$ be the maximum over $S\ne\emptyset$ of the right side
of~\eqref{eq:loopprime} for $D_S$. It depends only on $G$ and its
matrix realization, not on the fields. Fix $E'/E$, $v$, $w$ as in
Hypothesis~\ref{hyp:asc} with $l>N_0$, and put $d=f(w/v)$. For every
$S\ne\emptyset$ the group $D_S$ with this extension then satisfies the
assumptions of Section~\ref{sec:loops}, including~\eqref{eq:loopprime}.

For $S\subset\Delta$ let $(\mathrm A_S)$ be the
assertion~\eqref{eq:assertocc} for $D_S$ and this extension, with
$Y_T$ replaced by $L_S$, antidominance taken for the simple coroots in
$S$, and occurrence taken on the quotients of $D_S$ over $E$ and
$E'$. We prove $(\mathrm A_S)$ by induction on $|S|$.

If $S=\emptyset$ then $L_S=0$, the only character is $\eta=1$, the
quotient is a point, its $L^2$ space is one dimensional and equal to
its sign space, and $R^W=\C$ acts by scalars. Hence
$\Sigma(D_\emptyset,E',w)=\{1\}$ and $(\mathrm A_\emptyset)$ holds.

Let $|S|\ge1$ and assume $(\mathrm A_{S'})$ for all
$S'\subsetneq S$. Let $\eta:L_S\to\C^\times$ be antidominant and
occur downstairs for $D_S$. By Definition~\ref{def:occ} it occurs in
some fibre $(P,\lambda)$ of $D_S$ over $E$.

If this holds for some $P\ne D_S$, then the hypothesis of
Proposition~\ref{prop:properocc} for $D_S$ is $(\mathrm A_{S'})$ for
all $S'\subsetneq S$, by the first paragraph. That proposition gives
$\eta\in\Sigma(D_S,E',w)$.

Otherwise every fibre in which $\eta$ occurs has $P=D_S$. As
$D_S$ is semisimple, $\mathfrak a_{D_S}=0$ and this fibre is
$L^2_{\rm disc}(D_S(E)\backslash D_S(\A_E))$. So $\eta$ occurs
downstairs in the discrete fibre and in no proper parabolic fibre.
Since $D_S$ has positive rank and $l$ satisfies~\eqref{eq:loopprime}
for $D_S$, Lemma~\ref{lem:discup} for $D_S$ shows that $\eta$ occurs
upstairs. Its proof uses Theorem~\ref{th:loops} for the paired levels
and orbits, Proposition~\ref{prop:seplimit} for $C_N,C'_N$ and
$\mathcal E$, Lemma~\ref{lem:flagsep} for $A_0$ and the polynomial
covering, Lemma~\ref{lem:cutoff} for $\tau$, and
Proposition~\ref{prop:trace} for~\eqref{eq:exacttrace}, all for $D_S$.
As $\eta$ is antidominant, Lemma~\ref{lem:antifull} for $D_S$ gives
$\eta\in\Sigma(D_S,E',w)$.

This proves $(\mathrm A_S)$.

The case $S=\Delta$ is~\eqref{eq:assertocc} for $G$ and the fixed
extension. Lemma~\ref{lem:occnorm} gives~\eqref{eq:cycnorm} for every
$p\in R^W$ and $\chi^d\in\Sigma(G,E',w)$ for every
$\chi\in\Sigma(G,E,v)$. Since $N_0$ depends only on $G$ and its matrix realization, this is
Hypothesis~\ref{hyp:asc}, uniformly in the bottom field. No condition
on the rank or on irreducibility was used, so rank one and products
are included.
\end{proof}

The discrete spectrum enters only through
Langlands' Hilbert space decomposition and discrete
compactness; the proof uses neither a
temperedness assertion for that spectrum nor a description
of residual packets.

\begin{cor}\label{cor:onlydeep}
For any fixed Chevalley model of positive rank and prime $p$
the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Problem~\ref{prob} holds at every place above $p$ over
every number field.
\item Hypothesis~\ref{hyp:deep} holds for this prime, with
an exponent independent of the word and dimension.
\item The tests in Lemma~\ref{lem:dim} with this prime hold
for a common exponent and the stated threshold order.
\end{enumerate}
One can require just the sparse scalar blocks of
\eqref{eq:block} along the progressions
of Lemma~\ref{lem:tower} in place of \textup{(iii)}.

In particular for the full assertion of Problem~\ref{prob}
in both matrix realizations it suffices to prove
Hypothesis~\ref{hyp:deep} on connected diagrams of rank
at least two. The identity of Proposition~\ref{prop:rate}
holds unconditionally for every Chevalley diagram of
positive rank.
\end{cor}
\begin{proof}
For \textup{(i)} to \textup{(ii)} use the proof of
Corollary~\ref{cor:deepiff}. Its exponent can be chosen independently of $p$. The second assertion implies
the third by restriction, and the latter implies the sparse
blocks by Lemmas~\ref{lem:dim} and~\ref{lem:tower}, using
Theorem~\ref{th:cyclicall}.

The cancellation proof of Theorem~\ref{th:slow} uses
only this prime and gives \textup{(i)}. For this assertion
about an individual diagram, perform the proof also on
any isolated components in the diagram itself. The only
root-system requirements in the proof are the orbit
polynomials, strict lattice generators and dominant rays.
All three apply verbatim in rank one and for products.
The rank enlargement in Theorem~\ref{th:reduction} is used
when the deep tests are \emph{only} known in the absence
of isolated nodes. That theorem and its concluding product
observation now give the sufficiency assertion. Finally
apply Theorem~\ref{th:cyclicall} in Proposition~\ref{prop:rate}.
\end{proof}

For connected diagrams this also removes the ascent
qualification in Theorem~\ref{th:sharp} and
Corollary~\ref{cor:twoexp}, including rank one when the tests
are imposed there. Once the four-factor spectral test
has some exponent, $4|\Phi^+|$ works. This optimal value
will be a consequence of Theorem~\ref{th:fulltheorem}.

\paperpart{Arithmetic charts on the galleries}\label{part:generic5}

\section{A common arithmetic subgroup for the two matrix actions}
\label{sec:arithmetic}

\sectionopening{In this section, we construct compatible cocompact lattices
for the action on chambers and the action on lattices after restriction of
scalars. The separation properties in Theorem~\ref{th:latticepair} will allow
us to compare bounded galleries.}

In Corollary~\ref{cor:geometric} the chambers and their coefficients must
carry compatible actions of the same group. Following \textit{constantterm} \cite{CT},
we use a definite form over an auxiliary number field. Thus the group acting
on the chambers need not be contained in the rational subgroup defining the
adelic quotient.

Take a split simply connected semisimple Chevalley model $G$
of Section~\ref{sec:model}, of positive rank on $n$ coordinates,
allowing products, in particular
$G=G_0^4$. Here $F=E_v$ is the mixed characteristic field,
$Q=p^f$ the residue cardinality, $e=v_F(p)$ the absolute
ramification index, with $v_F(\vpi)=1$. Write $F_*$ for the
unramified subfield of degree $f$ over $\Q_p$ and
$\OO_*$ for its integers (constructed inside $F$ below). Fix any $F_*$-linear coordinates on $F^n$
and let
\[
   N=ne,\qquad \Lambda=\OO_*^N,\qquad
   \iota:G(F)\longrightarrow \SL_N(F_*)
\]
be the resulting action on $F_*^N$, with $\det\iota=1$
by unipotent generation. Reading the diagonal multiplication
blocks gives
\begin{equation}\label{eq:restrtrace}
       \operatorname{tr}\iota(g)
        =\operatorname{Tr}_{F/F_*}(\operatorname{tr} g).
\end{equation}

\begin{theorem}\label{th:latticepair}
Given integers $b,D\ge0$ and a compact subset
$Z\subset\SL_N(F_*)$, there is a discrete cocompact group
$\Gamma'\subset\SL_N(F_*)$ for which
$\Gamma=\iota^{-1}(\Gamma')$ is discrete and cocompact in
$G(F)$. Both are finitely generated, and the original
$n$ by $n$ matrices of $\Gamma$ have entries algebraic
over $\Q$.

We can arrange the following properties
simultaneously.
\begin{enumerate}
\item If $\gamma\in\Gamma$ and
$\vpi^b\operatorname{tr}(\gamma^{\pm1})\in\OO$ for both
signs, then $\gamma=1$.
\item If $u\in\Gamma'$ and
$p^D\operatorname{tr}(u^{\pm1})\in\OO_*$ for both signs,
then $u=1$. Also $p^DL\subset uL$ for any full
$\OO_*$-lattice $L$ implies $u=1$.
\item If $u\in\Gamma'$ and $g,h\in G(F)$, then
\begin{equation}\label{eq:near}
       \iota(h)^{-1}u\iota(g)\in Z
         \quad\Longrightarrow\quad u\in\iota(\Gamma).
\end{equation}
The same conclusion holds if
$p^D\iota(h)\Lambda\subset u\iota(g)\Lambda$.
\end{enumerate}
\end{theorem}

\subsection{An order with the required completions}\label{sub:generic26-1}

\sectionopening{In this subsection, we choose global orders realizing the two
local fields of Theorem~\ref{th:latticepair} and give the finiteness bound
used in the lattice construction.}

Choose a generator of $\mathbf F_Q/\mathbf F_p$, e.g.\ a
generator of $\mathbf F_Q^\times$, which exists because the exponent of a finite
subgroup of a field's multiplicative group is attained
by multiplying elements of maximal prime power orders,
and the exponent bounds the group order by root counting.
Lift the minimal polynomial to a monic polynomial over
$\Z$ having only simple real roots. Indeed start with
$\prod_{j=1}^f(X-jM)$ and change the lower coefficients by
bounded integers to achieve the prescribed residues.

After substituting $X=Mx$ and dividing by $M^f$, the
signs on either side of each simple root of
$\prod_j(x-j)$ persist for large $M$. In $\OO$ lift the
chosen simple residue root to a root $\alpha$, correcting
by the derivative to double the valuation of the error.
Then
\[
 F_*=\Q_p(\alpha),\quad \OO_*=\Z_p[\alpha],\qquad
 L_*=\Q(\alpha),\quad R_*=\Z[\alpha].
\]
Indeed any primitive combination over $\Z_p$ of
$1,\alpha,\ldots,\alpha^{f-1}$ is a unit by reduction.
This proves independence and the stated integer basis
by clearing powers of $p$. Also $[L_*:\Q]=f$ and $L_*$ is totally real.

Likewise $1,\vpi,\ldots,\vpi^{e-1}$ is an integral basis
over $\OO_*$. Nonzero terms of a linear combination have
distinct valuations modulo $e$. Residue
expansion through degree $e-1$ gives spanning modulo $p$,
and iteration gives spanning by completeness. In particular
the minimal polynomial $P_0$ of $\vpi$ over $F_*$ is monic
integral of degree $e$. Write $a=v_F(P_0'(\vpi))$.
Choose a monic $P\in R_*[X]$ of degree $e$ approximating
$P_0$ so that
\[
     v_F(P'(\vpi))=a,\qquad v_F(P(\vpi))>2a+1 .
\]
These are finite congruences modulo a power of $p$,
since $R_*$ is dense in $\OO_*$. Again arrange simple
real roots at every real embedding. In the construction
above with $e$ in place of $f$, take the bounded corrections
from one fixed finite set of residue representatives of
$R_*$ modulo this power.

Starting at $\vpi$, the correction $z\mapsto z-P(z)/P'(z)$
preserves the derivative valuation and at least doubles
$v_F(P(z))-2a$ by Taylor expansion (Hensel's lemma; compare \cite{SerLF}). The limit $\xi$ is a
root with $\xi\equiv\vpi\bmod\vpi^2$, again giving an
integral power basis. Thus $L=L_*(\xi)$ is totally real
of degree $e$ over $L_*$, and the completion of $R_*[\xi]$
at $p$ is $\OO$.

For odd $p$ choose $\beta^2=1-p$, and for $p=2$ use
$\beta^2-\beta+2=0$. Both quadratics are imaginary with
two distinct roots modulo $p$. In
$B=L_*(\beta)$, $R=R_*[\beta]$, let a bar denote complex
conjugation fixing $L_*$. The two lifts of the residue
roots have unit difference. Evaluation gives the two
projections, indicated by subscripts $+,-$, in
\[
   B\otimes_\Q\Q_p=F_*\times F_*,\qquad
   R\otimes_\Z\Z_p=\OO_*\times\OO_* .
\]
Each is injective on $B$, and they are exchanged by
conjugation. Using a $\Z$-basis gives, for $j\ge0$,
\begin{equation}\label{eq:orderbound}
 R[1/p]\cap p^{-j}(\OO_*\times\OO_*)=p^{-j}R .
\end{equation}
At the $f$ complex places $R$ is a full lattice, since
the power bases give invertible embedding matrices by the
distinct roots. Thus bounds at the two $p$-adic projections
and at the complex places restrict $R[1/p]$ to a finite set.

\subsection{A polynomial detecting the smaller group}\label{sub:generic26-2}

\sectionopening{In this subsection, we characterize the image of the smaller
group by polynomial equations adapted to the trace form
in~\eqref{eq:restrtrace}.}

First use the power basis of $\xi$ on each of the $n$
coordinates. Put $J=\iota(G(F))$. Over $L_*$ take the Gram
matrix $H$ of the form
\[
       (v,w)\longmapsto
              \operatorname{Tr}_{L/L_*}(v^{\mathsf t}B_0w)
\]
in those coordinates. Its entries lie in $R_*$ by the
multiplication table, and it is positive definite at
every real embedding by total reality and positivity
of $B_0$ in Section~\ref{sec:model}. The involution
\[
              g^\vee=H^{-1}(g^{-1})^{\mathsf t}H
\]
of $\SL_N(F_*)$ preserves $J$. Indeed the adjoint identity
for $E_i,F_i$ over $F$ gives the same identity after
taking field traces. Inverse adjoint thus exchanges the
two simple root generators with a minus sign on their
parameters.

The subgroup $J$ is cut out in $\SL_N(F_*)$ by finitely
many polynomials $P_j$ over $L_*$. Impose commutation with
multiplication by $\xi$, expressing $F$-linearity. Recover
the entries over $F$ from the first column of each block
and expand the rational equations for $G$ from
Section~\ref{sec:model} in the power basis. The determinant
of the $F$-matrix can be required to be one. This also
shows that $J$ is closed and $\iota$ a homeomorphism
onto $J$.

We need a polynomial vector $\mathcal P$ with entries over
$R_*$ satisfying
\begin{align}
 \mathcal P(jX)&=\mathcal P(X)
           &&(j\in J,\ X\text{ any matrix over }F_*),\notag\\
 \mathcal P(gX)&=\mathcal P(X)
      \quad\Longrightarrow\quad g\in J
           &&(g\in\SL_N(F_*),\ X\text{ invertible}).
                  \label{eq:separating}
\end{align}
Write $T_gP(X)=P(gX)$. In the space of polynomials of
degree $\le\max_j\deg P_j$ take the $L_*$-span $V$
of the translates of these equations by products of
simple root matrices with parameters in $L$, using
$\iota$.

Every member of $V$ vanishes at the identity. Over $F_*$ the
span is stable under $T_j$ for every $j\in J$. Indeed
for each simple root generator the conditions of
membership on a basis of $V$ are polynomial in the
$e$ coordinates of the parameter, and hold on $L_*^e$.
The determinant of the action on $V$ is also polynomial
and its product with the polynomial at the opposite
parameter is one, so it is constant one by evaluation
at zero.

Choose a basis $P'_1,\ldots,P'_s$ of $V$. Take as
$\mathcal P(X)$ the coordinates of
$\bigwedge_{i=1}^s T_X P'_i$ in the exterior power of
the ambient polynomial space, multiplied by an integer
clearing all denominators. The first equality follows
from $T_{jX}=T_X T_j$. In the second, remove $T_X$ by
invertibility. The nonzero wedge determines its subspace
by wedging with a further vector, so $T_g V=V$ after
scalar extension. Evaluating $T_g P_j$ at one gives
$P_j(g)=0$. This proves~\eqref{eq:separating}, including
the case $V=0$ with no nontrivial equations.

\subsection{Two compact quotients}\label{sub:generic26-3}

\sectionopening{In this subsection, we prove compactness of the two quotients
in Theorem~\ref{th:latticepair} before imposing the final congruence
conditions.}

Consider the matrices
\[
   \mathcal U=\{U\in\SL_N(R[1/p]):
                    \bar U^{\mathsf t}H U=H\},\qquad
   \Delta=\{U_+:U\in\mathcal U\}.
\]
Here $U_-=(U_+)^\vee$. At every complex place the matrices
are in a fixed compact unitary group, so compact bounds on
$U_+$ leave only finitely many possibilities by
\eqref{eq:orderbound}; hence $\Delta$ is closed and discrete.

For cocompactness, for $g\in\SL_N(F_*)$ take
\[
 M_g=\{v\in R[1/p]^N:v_+\in g\Lambda,\ v_-\in g^\vee\Lambda\},
 \qquad \norm v^2=\operatorname{Tr}_{L_*/\Q}(\bar v^{\mathsf t}Hv).
\]
The norm extends to a Euclidean norm over the infinite
places. The module $M_g$ lies between $p^aR^N$ and $p^{-a}R^N$
for some $a$. The quotient of these two bounding lattices
is unchanged by completion at $p$, so $M_g$ has exactly
the prescribed pair of completions there. Its covolume equals that of $R^N$: the index over $p^aR^N$
can be computed on the two projections by elementary
divisors, where the two determinants have valuation zero.
For $v,w\in M_g$, the pairing $\bar v^{\mathsf t}Hw$ is
integral in both projections by
$(g^\vee)^{\mathsf t}Hg=H=g^{\mathsf t}Hg^\vee$.
It belongs to $R$ by~\eqref{eq:orderbound}, and the
self-pairing belongs to $R\cap L_*=R_*$. Thus $\norm v^2\in\Z_{>0}$ for $v\ne0$.

These lattices have uniformly bounded ordered $\Z$-bases.
In dimension $d$, assume covolume $\le V_0$
and shortest length $\ge r_0>0$. A ball of volume
$>V_0$ has two points differing by a nonzero
lattice vector by cutting into translates of a fundamental
parallelepiped. This bounds the length of a shortest
vector $v$, which is primitive and so extends to
a basis by integer elimination.

Projecting off $v$ gives
a lattice of covolume $\le V_0/r_0$. Each nonzero
projected vector lifts with component along $v$ at most
$\norm v/2$ in length. By minimality its projection has
length at least $\sqrt3\,r_0/2$. Induct on dimension and
lift the resulting bounded basis with the same component
bound, adjoining $v$. The assertion in dimension one is
immediate.

For such a basis consider all pairings and all determinants
of ordered $N$-tuples $A$ of basis columns. If $g\in J$
consider also all $\mathcal P(A)$. Each of these quantities ranges over
a finite set: at infinity this follows from the bounds
once $p$-adic integrality is known. We have $A_+=gX_+$
and $A_-=g^\vee X_-$ with $X_\pm$ integral. Thus both
determinants are integral, and for $g\in J$ the values of
$\mathcal P$ are integral by~\eqref{eq:separating}, even on
singular tuples.

Suppose two bases for $g,h$ give the same pairings and
determinants. Choose an invertible tuple $A$ over $B$,
possible since $M_g$ spans, and the corresponding $A'$.
Then $U=A'A^{-1}$ has determinant one and preserves the
Hermitian form. Pairing against this tuple shows that $U$
carries each basis vector to its counterpart. Inverting $p$
in $UM_g=M_h$ gives $U\in\mathcal U$. Hence
$U_+g\Lambda=h\Lambda$. If $g,h\in J$ and the values of
$\mathcal P$ also agree then $\mathcal P(U_+ A_+)=\mathcal P(A_+)$,
so $U_+\in J$ by the second part of~\eqref{eq:separating}.
This proves finiteness of
\[
 \Delta\backslash\SL_N(F_*)/\SL_N(\OO_*),\qquad
  (\Delta\cap J)\backslash J/(J\cap\SL_N(\OO_*)).
\]
Both right subgroups are compact, whence cocompactness.
For $\iota^{-1}(\Delta\cap J)$ the entries over $F$ are
algebraic over $\Q$, since the block columns used to
recover them have entries in the image of $B$ and $\xi$
is algebraic.

\subsection{Separation at a finite level}\label{sub:generic26-4}

\sectionopening{In this subsection, we choose a common congruence level that
excludes the unwanted elements in~\eqref{eq:near} and gives both trace bounds
of Theorem~\ref{th:latticepair}.}

\begin{proof}[Completion of the proof of Theorem~\ref{th:latticepair}]
For a positive integer $M$ prime to $p$ impose
$U\equiv1\bmod MR[1/p]$ on the global matrices and denote
the resulting group of first projections by $\Delta(M)$.
It has finite index in $\Delta$. Given finitely many nonzero elements
of $R[1/p]$ we can keep all nonzero modulo $M$ by taking
a sufficiently high power of a prime different from $p$,
using coordinates in the integral basis.

Consider the compact set
\[
 W_0=\operatorname{Tr}_{F/F_*}(\vpi^{-b}\OO)
          \ \cup\ p^{-D}\OO_*
          \ \cup\ p^{-(N-1)D}\OO_* .
\]
If both traces of $U_+^{\pm1}$ belong to $W_0$, both local
projections of $\operatorname{tr}U$ are bounded since
$\operatorname{tr}U_-=\operatorname{tr}(U_+^{-1})$.
Only finitely many global traces are then possible by the
complex bounds and~\eqref{eq:orderbound}. Choose $M$
distinguishing all values other than $N$ from $N$.
A matrix in the congruence subgroup passing the two
tests must have trace $N$. At a complex place it is
conjugate to a unitary $A$ with
$\operatorname{tr}((A-1)^*(A-1))=2N-2\Re\operatorname{tr}A=0$.
Hence $U=1$, and~\eqref{eq:restrtrace} proves the
first assertion. For $p^DL\subset uL$ the entries of
$u^{-1}$ in a basis of $L$ have poles at most $D$ and the
adjugate formula bounds those of $u$ by $(N-1)D$.
This proves the second assertion.

Enlarge $Z$ by the compact set
\[
 \{z\in\SL_N(F_*):p^Dz^{-1}\in\operatorname{Mat}_N(\OO_*)\}.
\]
This includes precisely the additional test needed for the
last inclusion, by applying $(u\iota(g))^{-1}$. Choose
$C$ compact with $J=(\Delta\cap J)C$ \emph{before} imposing
the congruence. If $j_1^{-1}u j_2\in Z$ with $u\in\Delta$
and $j_i=\delta_i c_i$ in this decomposition, then
\[
          z=\delta_1^{-1}u\delta_2\in\Delta\cap C Z C^{-1}.
\]
The intersection is finite. For each of its elements
outside $J$ choose a nonzero component of
$\mathcal P(z)-\mathcal P(1)$, the first projection
of an element of $R[1/p]$. Enlarge $M$ by a multiple prime
to $p$ keeping each chosen global component nonzero modulo
$M$. Now for $u\in\Delta(M)$ the global matrices of $z$
and $\delta_1^{-1}\delta_2$ agree modulo $M$. The latter
has polynomial vector $\mathcal P(1)$ even globally by
injectivity of the first projection. Thus $z\in J$ and
so $u\in J$. This proves~\eqref{eq:near} with
$\Gamma'=\Delta(M)$ and $\Gamma=\iota^{-1}(\Gamma')$.
For arbitrary coordinates conjugate the two compact tests
back to the power basis before making the construction and
conjugate $\Gamma'$ forward afterwards. The all-lattices
and trace tests are invariant under conjugation, and the
original subgroup of $G(F)$ is unchanged.

The groups are cocompact by finite index, and the local groups
are compactly generated. Use the integral simple root
groups and the simple coroots evaluated at $\vpi^{\pm1}$
for $G(F)$, since conjugation gives all even valuation
shifts of each simple parameter. For $\SL_N$ use the same
argument on adjacent elementary matrices and elementary
elimination. If $H_1=\Delta_1 C_1$ for a discrete subgroup
and a compact set containing one, and $S$ is a symmetric compact generating
set of $H_1$, write the successive partial products of a word representing an
element of $\Delta_1$ as $\delta_i c_i$, taking the initial and final
$c_i=1$. Consecutive quotients
$\delta_{i-1}^{-1}\delta_i$ belong to the finite set
$\Delta_1\cap C_1 S C_1^{-1}$. This proves finite generation.
\end{proof}

There are finitely many $\Gamma'$-orbits of lattices
at a fixed level, defined as minus the valuation of
the basis determinant. Indeed $\SL_N(F_*)$ is transitive
there by a unit adjustment of one basis vector, and the
stabilizer is open. Homotheties change the level by a
multiple of $N$, and unit homotheties fix lattices, so
the projective orbit set is finite too, using $N$
consecutive levels. Its stabilizers are trivial by
Theorem~\ref{th:latticepair}(2). If after extending
scalars to any unramified complete discrete valuation
ring a lattice lies between $pL$ and $L$ for a rational
lattice $L$, its stabilizer in $\Gamma'$ is again trivial
provided $D\ge1$. For then $pL\subset uL$ after extension
and hence before extension by reading the rational entries.

\subsection{Bounded galleries and their transition elements}\label{sub:generic26-5}

\sectionopening{In this subsection, we use Theorem~\ref{th:latticepair} to
compare lifts of gallery endpoints and to determine the transition elements
on intersections of the parameter spaces.}

For a matrix $x$ over a valued extension of $F$ put
\[
     d(x)=\max\big(\{0\}\cup
           \{-v_F(x_{ij}),-v_F((x^{-1})_{ij}):i,j\}\big),
\]
with $v_F$ extended with the original
normalization. Then
\[
  d(xy)\le d(x)+d(y),\qquad d(x)=d(x^{-1}).
\] In particular
\begin{equation}\label{eq:tracepole}
    \gamma\in\Gamma,\quad d(x^{-1}\gamma x)\le b
                          \quad\Longrightarrow\quad\gamma=1
\end{equation}
by invariance of both traces. There are finitely many
$\Gamma$-orbits of rational chambers by compactness and
openness of $I$, and this action is free even on chambers
over the extended field.

If $2a\le b$, there is at most
one $\gamma\in\Gamma$ with $d(g^{-1}\gamma h)\le a$
for any fixed $g,h$. Indeed compare two candidates using
\eqref{eq:tracepole} at $g$. With the step bound $e_*$
of~\eqref{eq:mixbound}, taking $a=e_*m$ proves uniqueness
of the reachable translate under a word of length $m$,
allowing stays (not uniqueness of a path to it).

Write $\breve\OO$ for the unramified extension ring of
Subsection~\ref{subsec:transport}, or its completion, with
residue field $k=\overline{\mathbf F}_Q$. Its Frobenius
$\sigma$ fixes $F$ in the fraction field $\breve F$ and
induces $Q$-power on the residue field. Write $\breve I$
for the extended Iwahori.

\begin{lemma}\label{lem:walkbound}
Fix a strictly dominant cocharacter $\nu$. If
$g\in G(\breve F)$ and $g^{-1}\sigma(g)$ has entries
of pole at most $c\ge0$, an integer, then there is an
$x\in G(F)$ with
\[
 d(x^{-1}g)\le c\max_{a,b}\ip{\lambda_a-\lambda_b}{\nu}.
\]
The chamber $g\breve I$ is reachable from $x\breve I$ by
at most $\mathfrak s(c)=2\ell(t_{c\nu})+2|\Phi^+|$
simple steps. If two rational chambers are joined over
$\breve F$ by a gallery of a specified type with stays
permitted, they are joined by one of that type over $F$.
\end{lemma}
\begin{proof}
First, $\sigma(z)-z\in\breve\OO$ implies
$z\in F+\breve\OO$.

At a negative leading valuation $i$
the residue of $\vpi^{-i}z$ belongs to $\mathbf F_Q$.
Subtract $\vpi^i$ times a lift in $\OO$ and repeat until
the valuation is nonnegative. Similarly, for
$u\in U^+(\breve F)$,
\[
 u^{-1}\sigma(u)\in U^+(\breve\OO)
     \quad\Longrightarrow\quad
                   u\in U^+(F)U^+(\breve\OO).
\]
Use the $\nu$-height filtration. Its successive
quotients are additive in the corresponding root coordinates
by the collection formulas in Section~\ref{sec:model}.
If $z=v^{-1}uh^{-1}$ has reached height $j$ with $v$
rational and $h$ integral in the unipotent group then
$z^{-1}\sigma(z)=h(u^{-1}\sigma(u))\sigma(h)^{-1}$ is
integral. Apply the scalar argument in height $j$, extending
$v$ on the right and $h$ on the left. This raises the
height and proves the assertion in finitely many steps.

By the triangular decomposition in Section~\ref{sec:model}
write $g=\lambda(\vpi) u k_0$ with $u\in U^+(\breve F)$
and $k_0$ integral. Then $u^{-1}\sigma(u)$ has entries
of pole at most $c$. Put $P=\nu(\vpi^c)$. Conjugation
by $P$ makes that matrix integral, since every nondiagonal
term increases $\nu$-height by at least one. Thus
$PuP^{-1}=vh$ with $v$ rational and $h$ integral by the
preceding argument. For $x=\lambda(\vpi)P^{-1}vP$,
\[
                        x^{-1}g=P^{-1}hP k_0 .
\]
This gives the bound on $d(x^{-1}g)$.
Each integral factor contributes at most $|\Phi^+|$
steps by finite Bruhat reduction, and the translations
each contribute $\ell(t_{c\nu})$. Here the cocharacters
belong to the coroot lattice, so the translations are
words in affine simple reflections.

For the last claim recall that over either valuation
ring the panel calculation \cite{IM65} gives
\[
 I\dot w I\dot s I\subset I\dot w\dot s I\ \cup\ I\dot w I
\]
with the corresponding Iwahori. Indeed move the simple
affine root parameter to the left of $\dot w$ when its
transformed root is positive. For a negative image and
a nonzero residue parameter use
\[
 \begin{pmatrix}1&z\\0&1\end{pmatrix}
 =
 \begin{pmatrix}1&0\\z^{-1}&1\end{pmatrix}
 \begin{pmatrix}0&z\\-z^{-1}&0\end{pmatrix}
 \begin{pmatrix}1&0\\z^{-1}&1\end{pmatrix}
\]
in the corresponding rank-one group, including the
uniformizer power in $z$. The two opposite factors move
into the left and right Iwahoris respectively and the
remaining Weyl product represents $w$. The zero parameter
gives the first cell. Thus a gallery with stays ends in a
cell of a subexpression. Conversely all chambers of
that cell are reached by left translation of the indicated
subexpression gallery by the initial Iwahori.

Cells do not become identified after extending
the residue field. Order the distinct weight blocks by a
strictly dominant cocharacter separating them, with highest
first, and take $L_j$ to have its first $j$ blocks integral
and the others in $\vpi\OO$. Include $j=0$. These lattices
are Iwahori stable, as are their extensions. Record for a
matrix $U$ the residue dimensions of the images
\[
       U L_j\cap\vpi^r L_i\longrightarrow
                         \vpi^r L_i/\vpi^r L_{i-1}
\]
for every $i,j,r$. They are constant on double cosets.

For $t_\mu w$ the target block of weight $\lambda$
is filled precisely for
\[
 r\ge \ip{\lambda}{\mu}
        +\one_{\{\text{index of }w^{-1}\lambda>j\}},
\]
and otherwise the image is zero. This follows from the
integral isomorphisms on blocks of the chosen Weyl lifts.
The thresholds for maximal $j$ give $\mu$ by spanning,
and varying $j$ gives $w$. A rational double coset
expression remains one over $\breve F$, so the rational
position is the same subexpression position. This proves
the rational gallery assertion.
\end{proof}

In particular a mixed path of length $m'$ with first
chamber the Frobenius of the last has both endpoints
within $\mathfrak s(e_*m')$ steps of a common rational
chamber. Indeed if the last is $g\breve I$ the path
bounds $d(g^{-1}\sigma(g))$ by $e_*m'$, and one can
apply $\sigma$ to a path from the rational origin.
This bound depends only on the word and the chosen
model, not on the field.

\begin{prop}[Comparison of local trivializations]\label{prop:frames}
Consider a finite family of closed reduced images $Z_a$
in a separated finite type scheme over $k$. Suppose each
has a proper parametrization with an ordered list of
mixed chambers at each closed parameter point. Assume
that the points in two parametrizations have the same
image exactly when the lists differ by a common left
translation by $\Gamma$, including for two points of the
same parametrization. Suppose the chosen lift of each chamber in the list for
$Z_a$ lies within $L$ simple steps of
$g_a\breve I$, $g_a\in G(F)$. Take $b\ge8 e_* L$ in
Theorem~\ref{th:latticepair}.

On $X_{\rm cov}=\bigcup Z_a$ one can then use the specialization maps $m_X$
and local trivializations of~\eqref{eq:framecomp} for any
designated cores $C_c=Z_c$. The transition on each
intersection is constant, even if the intersection is
disconnected. Suppose the lists are those for the word
$D D^r$ in Section~\ref{sec:sim}, with $\ell(D)\le L$.
Suppose the chamber on a side-zero core equals its rational
origin at both ends and that on a side-one core equals
its rational origin at the middle. Then for one core
per chamber orbit per side the same-side cores are
disjoint.

On an intersection of two cores on opposite sides, the coefficient from $d$,
expressed in the trivialization for $c$, is precisely that of the
unique reachable translate of its chamber.
\end{prop}
\begin{proof}
For $Z_a\cap Z_d\ne\varnothing$ take a common closed point
and lifts to closed parameter points, possible over the
algebraically closed base. Write $\delta_{ad}$ for the
element taking the list of $d$ to that of $a$. Comparing
one chamber on the two lists gives
\[
                  d(g_a^{-1}\delta_{ad}g_d)\le2e_*L .
\]
The middle discrepancy lies in $\breve I$ and contributes
no poles. By~\eqref{eq:tracepole} one element works on
the entire overlap, including all choices of lifts.
We have $\delta_{aa}=1$, $\delta_{da}=\delta_{ad}^{-1}$
and the product around any closed walk of at most four
overlaps is $1$, since conjugating by the initial $g_a$
gives pole at most $8e_*L$; this requires
no common point of all the pieces.

Choose a piece $a_x$ through each scheme point $x$ and
put $s_a(x)=\delta_{a,a_x}$ on $Z_a$. Then
$s_a(x)=\delta_{ad}s_d(x)$ on overlaps. For $x\le y$
in the specialization order put
\[
                   m_X(x,y)=s_a(x)^{-1}s_a(y)
                        \qquad(x\in Z_a).
\]
This is independent of $a$ because $Z_a$ is closed and
the transitions are constant. The chain law follows by
multiplication. If $x\le y,w$, even
$m_X(x,y)^{-1}m_X(x,w)$ is independent of the common
generalization, using the transition on the overlap at
$y$ and $w$. There are also open trivializations:
delete all $Z_d$ missing a given point $x$. At any $y$ in
the remaining open use $\delta_{a_x,d}s_d(y)$ for any
$d$ through $y$. Such $d$ contains $x$. The triple laws
show independence, and this expression transports along
specialization by multiplication on the right by $m_X$.

For $\overline{\{x\}}\cap C_c\ne\varnothing$ define
\[
             \gamma_c(x)=(\delta_{ca}s_a(x))^{-1},
                             \qquad x\in Z_a .
\]
This is independent of $a$ by a common specialization on
$C_c$. It gives~\eqref{eq:framecomp} and
\[
     \gamma_c(x)^{-1}\gamma_d(x)=\delta_{ca}\delta_{ad}
\]
where both trivializations are defined. The product on the right
is independent of the intermediary whenever it exists
by the closed walk bound. In particular it equals
$\delta_{cd}$ when $x\in C_d$ and its closure meets $C_c$.

Same-side intersection forces equality of the rational
origins up to $\Gamma$ by their positions in the lists.
On opposite sides the first or the last half of the common
list gives a gallery from $u_c=g_c I$ to $\delta_{cd}u_d$
of type $D$ or $D^r$ respectively. It can be taken rational
by Lemma~\ref{lem:walkbound}. Uniqueness of the translating
element holds by~\eqref{eq:tracepole}. Thus the coefficient
from $d$ read at $c$ is
\[
 \rho(\gamma_c(x)^{-1})\rho(\gamma_d(x)) f_{1-i}(u_d)
      =\rho(\delta_{cd}) f_{1-i}(u_d)
      =f_{1-i}(\delta_{cd}u_d).
\]
This applies to the generic terms of the classes with coefficients
by~\eqref{eq:symmove}. It counts each chamber once,
independently of how many galleries lead to it.
\end{proof}

For the closed walks take $L$ at least the largest path
length used, including all initial segments. For fixed $R$ and $m'$ one
may take $L\ge R+2m'+\mathfrak s(e_*m')$. When applying the
mixed comparison require the ramification index $e>2e_*L$
so that $2e_*L<N_0\le e$ can be chosen. An arbitrary
rational origin $g=\delta g_a i_0$, $i_0\in I$,
requires no new image. Use the rational loop $i$ of
\eqref{eq:mixi} to precompose the given parametrization
of Subsection~\ref{subsec:transport} by the automorphism
induced by $i$ on the ordinary tower. Its inverse comes
from $i^{-1}$.

The new path list is obtained by multiplying
on the left by $\delta$, and the new trivialization is $\delta s_a$.
A different choice of partner gives the same map on
the reduced source by equality on closed points and
separatedness. This is how the hypotheses
on the lists in Proposition~\ref{prop:frames} supply the
coefficient transformation rule in~\eqref{eq:pathrel}. The construction
of proper parametrizations with the stated point equivalence
is a separate issue.

\section{The arithmetic action on chamber coefficients}
\label{sec:colours}\label{sub:generic27-1}

\sectionopening{In this section, we study the action of the group constructed
in Section~\ref{sec:arithmetic} on the adelic probability space. In
particular, we bound the number of sets met by each translate in a suitable
finite Borel partition of a set of large measure.}

Let $G$ be the Chevalley group of Section~\ref{sec:arithmetic}, possibly the
fourfold product, and keep the same $\Gamma$. Put
\[
       \mathcal G=G(\A_E),\qquad \Lambda=G(E),\qquad
       \Omega=\mathcal G/\Lambda .
\]
Here $\Omega$ is the probability space of the
quotient with measure $\mu$ (unrelated to the
operator $\Omega$ of Section~\ref{sec:sim}). Use right rational cosets and
left multiplication. The existence and normalization
of $\mu$ are as in Section~\ref{sec:tower}. Write
$T_\gamma=(1,\ldots,\gamma_v,\ldots,1)\in\mathcal G$. The coefficient space of a chamber carries the
restriction $\rho$ to $\Gamma$ of the sequence action on this quotient.

\begin{prop}\label{prop:colour}
Call Borel subsets of $\Omega$ colours. Then:
\begin{enumerate}
\item If $a\in\C[\Gamma]$ acts on finite-valued Borel
functions by
\[
                  f\longmapsto\sum_\gamma a_\gamma
                                 f(T_\gamma^{-1}\,\cdot\,)
\]
with $L^2$ bound $C$, then $\norm{\rho(a)}\le C$.
\item If an $L^2$ function is invariant almost everywhere
under each measure-preserving Borel automorphism commuting
with $\Gamma$, it is almost everywhere constant.
\item Given a finite $A\subset\Gamma$ and $\eps>0$ there
is an integer $D$ such that for \emph{every} finite list
of colours there are disjoint Borel sets $B_1,\ldots,B_m$
covering mass greater than $1-\eps$, each contained in
or disjoint from each colour on the list. For each
$\gamma\in A$ and $i$, the set $T_\gamma B_i$ meets at
most $D$ of the $B_j$.
\end{enumerate}
\end{prop}
\begin{proof}
Truncation and quantization show density of the finite-valued
Borel functions.

The sum has $L^2$ norm at most $\sum_\gamma|a_\gamma|$,
so the bound $C$ holds on all $L^2$ by approximation. Apply it to each representative
of a bounded sequence and take the ultralimit. Finite sums
commute with passage to the sequence class. This proves (1).

For (2) use the translations by the away group
$N_v=\ker(\mathcal G\to G(F))$, which are among the
specified symmetries. Choose a Borel representative,
compose with $z\mapsto z/(1+|z|)$ to make it bounded and
lift to a function $b(x,u)$ on $G(F)\times N_v$. The
counting lift of $\mu$ is Haar by the quotient argument
in Section~\ref{sec:model}, so for every $t\in N_v$
\[
                     b(x,tu)=b(x,u)
                  \quad\text{for almost every }(x,u).
\]
All spaces are $\sigma$-finite. Integrate the set of
failures also over $t$, then substitute $u'=tu$ at fixed
$u$: for almost every $(x,u,u')$ both
values agree. Averaging in $u'$ over a set of finite positive
measure yields $b(x,u)=b_1(x)$ almost everywhere.

Rational right invariance of the lift gives
$b_1(x\lambda_v)=b_1(x)$ almost everywhere for each
$\lambda\in\Lambda$. These $\lambda_v$ are dense by
approximating the finitely many parameters in a product
of simple root groups. For any compact open $C$ of $G(F)$
and $y\in G(F)$ we have
\[
               \int_C b_1(xy)\,dx=\int_C b_1(x)\,dx .
\]
Indeed for $\lambda_v$ sufficiently close to $y$ we have
$C\lambda_v=Cy$, since $C$ is compact open. Use right
invariance of Haar. A countable base of such sets gives
almost everywhere right invariance for every fixed $y$.
Integrating in $y$ as before gives constancy, and the bounded
transform is injective. No ergodicity of $\Gamma$ is used.

\proofstep{Rational coordinates for (3)}
Choose a Borel section $s:\Omega\to\mathcal G$ by taking
the first of a countable cover by local quotient charts.
The map
\[
      a(\gamma,\omega)=s(T_\gamma\omega)^{-1}T_\gamma s(\omega)
                     \in\Lambda
\]
has Borel fibres. Put $b(\gamma,\omega)=(a(\gamma,\omega),\gamma)$
in the countable group $\Lambda\times\Gamma$. Then
\[
          b(\gamma\delta,\omega)
                   =b(\gamma,T_\delta\omega)b(\delta,\omega).
\]
The second component must be retained: the entries
of the local matrices can belong to a number field
different from $E$.

In the adèle ring form the $E$-algebra $S$ generated by
the entries of the $T_\gamma$ for a finite symmetric set
of generators of $\Gamma$. By Theorem~\ref{th:latticepair}
an entry has algebraic value $x$ at $v$ and constant
value $d\in\{0,1\}$ elsewhere. If $P$ is a monic rational
polynomial killing $x$, the monic polynomial $(X-d)P(X)$
kills this adèle. Thus $\dim_\Q S<\infty$ by successive reduction of powers
($S$ need not be a field). Choose a rational basis $B_i$ of
$\operatorname{Mat}_n(S)$ and set
\[
 u_i(\omega)=\operatorname{tr}(B_i s(\omega)^{-1}),\qquad
 T_\gamma^{-1}B_i a=\sum_j P(a,\gamma)_{ij} B_j .
\]

The functions $u_i$ separate points since matrix units
are rational combinations of the $B_i$. The matrices
$P(a,\gamma)$ give a rational representation: applying $B\mapsto T_{\gamma'}^{-1}B a'$ after
$B\mapsto T_\gamma^{-1}B a$ gives the map for
$(aa',\gamma\gamma')$, and the basis images are written
as covectors. Cyclicity of trace gives the actual coordinate
action
\begin{equation}\label{eq:meascoord}
            u(T_\gamma\omega)=P(b(\gamma,\omega))u(\omega).
\end{equation}
Split the infinite coordinates into real ones. At each
rational prime $\ell$ choose $\Q_\ell$-bases at the finitely
many places above $\ell$. The resulting real and
$\ell$-adic coordinate vectors transform by repetitions
of the same rational matrices, and together they still
separate points.

\proofstep{A bound uniform in the list of colours}
Choose a finite $U_0\subset\Lambda\times\Gamma$ containing
one such that $b(\gamma,\omega)\in U_0$ for all
$\gamma\in A$ outside a Borel set of mass less than
$\eps/2$. This uses countability and the finite union
bound. Let $P_\infty$ denote the real matrix in the
expanded coordinates. For any grid of half-open real
cubes of side $h>0$ each image under $U_0$ of one cube
meets at most
\[
    D_\infty=\prod_i\left(2+\left\lceil
           \max_{u\in U_0}\sum_j|P_\infty(u)_{ij}|
                                \right\rceil\right)
\]
cubes, by the lengths of its coordinate projections.

For the $\ell$-adic vector of dimension $d_\ell$ use
cosets of $\ell^j\Z_\ell^{d_\ell}$. If $m_\ell\ge0$
bounds the denominators in valuation for the finite list
of matrices, one coset maps inside a coset at level
$j-m_\ell$ and therefore meets at most
$\ell^{d_\ell m_\ell}$ original cosets. We can take
$m_\ell=0$ except at finitely many primes. Thus
\[
                 D=|U_0|D_\infty\prod_\ell \ell^{d_\ell m_\ell}
\]
is finite and independent of all resolutions.

For the requested list of colours take a compact subset
of mass greater than $1-\eps/2$ on which the membership
map and all the countably many coordinate maps are
continuous. Indeed $\Omega$ is locally compact second
countable with a finite regular Borel measure. First
restrict to a compact set with small loss, then for the
preimage of every member of countable target bases and
also its complement take closed inner approximations
with summably small losses. Intersect the compact set
with each union of the corresponding two closed sets.
Each such preimage is now relatively clopen.

Pairs on this compact set with different memberships
form a compact set, and distinct points differ in at least
one coordinate. A finite
subcover therefore gives finitely many coordinates and
a positive lower bound on the largest difference for
all pairs of different memberships. If there are no such
pairs use the trivial partition. Otherwise take sufficiently
fine grids on these coordinates, including all components
of each chosen local vector. Only finitely many cells meet
the compact image. Intersect their preimages there with
the good cocycle set. They have the required refinement
and mass, and~\eqref{eq:meascoord} gives the stated overlap
bound, even for intersections of measure zero.
\end{proof}

Part (1) is an estimate for a discrete group algebra
whose premise involves the quotient action
on step functions. Replacing that bound by a bound in
the regular representation would require an additional
argument. Parts (2) and (3) identify the symmetries and
finite partitions available for obtaining an estimate
with those actual coefficients.

\proofstep{Actions through another local group}
We extend Proposition~\ref{prop:colour}
to translations obtained by composing the inclusion of the arithmetic
subgroup with a homomorphism of local groups.

For the application in Section~\ref{sec:deepclosed}, keep the group $G$, the
field, and the subgroup $\Gamma$ of Theorem~\ref{th:latticepair}. Let $H$ be
a Chevalley
model, possibly with several factors, and take a group
homomorphism
\[
                   j:G(F)\longrightarrow H(F).
\]
One example is the inclusion of two groups given on the
same based matrix lattice. Define
\[
    \Omega_H=H(\A_E)/H(E),\qquad
    T^j_\gamma=(1,\ldots,j(\gamma)_v,\ldots,1)\in H(\A_E).
\]
Use its invariant probability and the action by these
translations; only individual translations occur, so no
continuity of $j$ is needed.

\begin{lemma}\label{lem:changequotient}
Proposition~\ref{prop:colour} holds on $\Omega_H$ for these
translations, including the rational coordinate construction
\eqref{eq:meascoord} and the compact separation of colours.
\end{lemma}
\begin{proof}
The first assertion of the proposition uses density and
finite sums. For the second the away group for $H$ commutes
with each displayed translation. The same Fubini argument
applies, using density of $H(E)$ in $H(F)$ by approximation
of root parameters in this group. For the third we show
that the required rational coordinates still exist.

Let $m$ be the matrix order of $H$. The case of order zero
is immediate, with the one-point space and a single constant
coordinate. Otherwise we claim
\begin{equation}\label{eq:matrixspan}
    \dim_\Q\operatorname{span}_{\Q}
             \{T^j_\gamma:\gamma\in\Gamma\}<\infty .
\end{equation}
For a matrix inclusion this is the earlier entry argument;
for a general $j$ we prove it for whole matrices.

Take a finite extension $D/E$ in $F$ containing all the
entries of a finite symmetric set of generators of $\Gamma$,
by Theorem~\ref{th:latticepair}. We have $\Gamma\subset G(D)$. Indeed multiply $\gamma$ on the left by
an element of $G(E)$ sufficiently close to $\gamma^{-1}$ to
put the product in the open triangular cell of
Section~\ref{sec:model}.

Elimination there, recovery of
root coordinates, and recovery of the torus from the
spanning weights all take place over $D$. This proves the
claim since the torus is generated by simple coroots.
The Bruhat description over $D$ writes every such element
as a product of boundedly many positive or negative simple
root elements over $D$. Here one uses the finite lists of
positive roots, fixed Weyl words conjugating simple root
groups, and the rank-one formulas for simple coroots.

For such a root put $U(t)=j(x_\alpha(t))$.
Conjugation by the image of $\alpha^\vee(b)$ shows
$U(t)$ conjugate to $U(t)^{b^2}$ for every $b\in\Z_{>0}$. Each eigenvalue thus has finite orbit under repeated
fourth powers, hence is a root of unity. Taking $b$ divisible
by all the orders shows that $U(t)$ is unipotent. Hence
\[
      A(t)=\log U(t)
         =\sum_{i=1}^{m-1}\frac{(-1)^{i+1}}{i}(U(t)-1)^i
\]
is additive. Indeed the two commuting differences from one
for a pair of parameters generate a nilpotent ideal in the
commutative algebra they generate, so the formal logarithm
identity applies. Thus $A(t)$ is $\Q$-linear.

On $D$ it is
linear in $[D:\Q]$ rational coordinates. The matrix
$U(t)=\exp A(t)$ is polynomial in these coordinates of degree
at most $m-1$. Its coefficient matrices span a finite
rational space containing all the values for $t\in D$.
Products of bounded length from the finite list of root
groups retain this finite span property. Inserting at $v$
adds at most one further rational dimension for the constant
matrix away from $v$. This proves~\eqref{eq:matrixspan}.

Let $V$ be the space in~\eqref{eq:matrixspan}. In place of
the earlier matrix algebra use the rational vector space
\[
       \operatorname{span}_{\Q}
           \{B C:B\in V,\ C\in\operatorname{Mat}_m(E)\}.
\]
It is finite dimensional over $\Q$ and contains all matrix units.
It is preserved by $B'\mapsto(T^j_\gamma)^{-1}B'a$ for
$a\in H(E)$, since $V$ is closed under multiplication.
Thus a rational basis gives the separating trace coordinates
and the rational matrices in~\eqref{eq:meascoord}, using a
section of $\Omega_H$ and cocycle values in $H(E)\times\Gamma$.
The rest of the grid argument, including restriction to a
compact set of arbitrarily large mass and to finitely many
local coordinates, only needs these properties.
\end{proof}

\section{Mixed coefficients and compatible lifts of loops}
\label{sec:wittlift}

\sectionopening{In this section, we lift the Frobenius equation for the
galleries of Section~\ref{sec:sim} to mixed characteristic, keeping the same
terminal lift for the two orders of the gallery.}

Comparison of chambers over fields does not suffice. We need families near a
closed path, including information at orders higher than the residue
characteristic. Following \textit{constantterm} \cite{CT}, we use a Newton correction
for polynomials in $z^{-1}$ of bounded degree. We choose the initial matrix
on the image of the Frobenius equation and lift the change of basepoint
separately.

Use $G,F,\OO,\OO_*,Q,e$ as in
Section~\ref{sec:arithmetic}. In particular $\OO$ has the
power basis of $\vpi$ over $\OO_*$. The relation for
$\vpi^e$ is Eisenstein: its nonzero lower terms have
distinct valuations modulo $e$, so the
minimum is $e$, attained at the constant term. Write
$k=\overline{\mathbf F}_Q$ and let $A$ be a $k$-algebra.

\subsection{Digits over arbitrary test rings}\label{sub:generic28-1}

\sectionopening{In this subsection, we establish the Witt vector identities
needed in Lemma~\ref{lem:mixednewton}, including their validity over
nonreduced coefficient rings.}

Write $W(A)$ for the ring with underlying set of sequences
$(X_0,X_1,\ldots)$ and universal polynomials for addition
and multiplication making the ghosts
\[
                 w_m(X)=\sum_{i=0}^m p^i X_i^{p^{m-i}}
\]
additive and multiplicative over arbitrary rings, as in Witt \cite{Wit37}. To
construct the polynomials work over $\Z$ with indeterminates
and write $\psi$ for the substitution of $p$-th powers of
the indeterminates. A sequence $s_m$ of polynomials is
the ghost sequence of an integral polynomial vector exactly
when
\[
                    s_m-\psi(s_{m-1})\in p^m\Z[\mathbf X]
                                  \qquad(m\ge1).
\]

Indeed solve successively for $X_m$ in the ghost relation.
All terms of the preceding indices have the required
congruence since $u^p\equiv\psi(u)\pmod p$ and a congruence
modulo $p^a$, $a\ge1$, implies congruence of the $p$-th powers modulo $p^{a+1}$.
These congruences are stable under $+,-,\times$. The ring identities hold first over the
universal polynomial rings by injectivity of ghosts there,
then by specialization. Each digit depends only on the
digits of the arguments up to that index. Write $W_s(A)$ for the first
$s$ digits, $[x]=(x,0,\ldots)$ and $V(X)=(0,X_0,X_1,\ldots)$.

In characteristic $p$ the identities needed are
\begin{equation}\label{eq:wittops}
 pX=(0,X_0^p,X_1^p,\ldots),\qquad
 V(X)V(Y)=p V(XY),\qquad [x][y]=[xy].
\end{equation}
The last two follow from ghosts over $\Z$.
For the first compare ghosts of the two sides before
specialization. Their difference at index $m$ is
$p^{m+1}X_m$. By the same congruence estimate as above
and induction the digit differences are divisible by $p$.
The coefficient of a new last digit $Y_m$ in the product
digit of index $m>0$ is $X_0^{p^m}$ after reduction,
by linearity in $Y_m$ before solving for that digit.
Thus $X$ is a unit if and only if $X_0$ is. The kernel of
$W_{s+1}(A)\to W_s(A)$ for $s\ge1$ is square zero, with
ordinary addition on the last digit.

Over a perfect field the kernel of truncation to $s$ digits
is $p^s W$ and the full ring is a complete discrete valuation
ring with uniformizer $p$ (see \cite{SerLF}), by~\eqref{eq:wittops}. In
particular $W(\mathbf F_Q)=\OO_*$ with the given residue
identification. Lift the simple root of the defining
polynomial of $\alpha$ of Section~\ref{sec:arithmetic} in
the Witt ring and use the same basis argument by reduction
and completeness. For a general $A$ put
\[
 \Delta_A=\OO\otimes_{\OO_*} W(A),\qquad
 \Delta_{A,s}=\OO\otimes_{\OO_*} W_s(A),\qquad
 \mathscr K_A=\Delta_A[1/\vpi].
\]
Use $\Sigma$ for digitwise $Q$-power fixing $\OO$.

The ring homomorphism
\begin{equation}\label{eq:digit0}
 \theta:\Delta_A\longrightarrow A[z]/z^e,\qquad
      \sum_{i<e}\vpi^i x_i\longmapsto
                              \sum_{i<e}z^i x_{i,0}
\end{equation}
identifies $\Delta_{A,1}$ with
$A[z]/z^e$ by the Eisenstein relation. It intertwines
$\Sigma$ with coefficient $Q$-power $\sigma$. For a
general test ring, digit truncation differs from
quotient by powers of $p$. For reduced $A$, multiplication
by $p$, hence by $\vpi$, is injective by~\eqref{eq:wittops}.
For $A=k$ we recover the completed ring $\breve\OO$.
Indeed the unramified tower embeds by the unique lifts of
its chosen simple residue roots, and its image is dense by
successive residue expansion.

A series with terms in powers $\vpi^{m_i}\Delta_A$,
$m_i\to\infty$, converges in $\Delta_A$. Indeed
$\vpi^e\in p\Delta_A^\times$, and $p^j$-multiples have
their first $j$ digits zero. The digit limit exists by
the finite polynomial laws. Factoring any fixed power
out of a sufficiently late tail proves convergence also
for the $\vpi$-adic topology. In particular $\Delta_A$ is
$\vpi$-adically separated, and $x\in\Delta_A^\times$ if and only if
$[z^0]\theta(x)\in A^\times$: invert
first in $A[z]/z^e$ and then lift the inverse by the
geometric series, since
\begin{equation}\label{eq:squareerr}
         \mathfrak b^2\subset \vpi^e\mathfrak b,\qquad
         \mathfrak b=\ker\theta .
\end{equation}

For this inclusion use the middle identity of
\eqref{eq:wittops} on the coefficients in the power basis.
It holds also with $\mathfrak b$ replaced by
$\mathfrak b\cap\ker(\Delta_A\to\Delta_{A'})$ for any
quotient $A'$. Indeed if $V(X)$ maps to zero then so
does $X$, with no assumption of reducedness on $A'$.
Both ideals are closed for the topology just used, by
digitwise continuity.

\subsection{An integral polynomial correction}\label{sub:generic28-2}

\sectionopening{In this subsection, we use the integral equations of the
group in Section~\ref{sec:model} to construct a polynomial correction for an
approximate solution.}

Use the closure of $G_\Q$ in the affine space of matrices
over $\Z$. Write its ideal as $\mathcal I=(F_1,\ldots,F_r)$
in $\mathcal A=\Z[Y_{11},\ldots,Y_{nn}]$, including
$\det-1$ among the generators. Here and below $G(A')$ denotes the solutions of these
equations in a test ring $A'$.
The coordinate ring is torsion free over $\Z$ and the
closure is a subgroup scheme, by the argument in
Section~\ref{sec:model}. Over $\Z_p$ it is the closure
used there. Indeed the base-changed quotient is still
torsion free over $\Z_p$ by flatness, and the ideal
in the generic fibre is the base change of the rational
one by the product chart. Thus this model has smooth fibres.

There exist integral polynomials giving a matrix
$\mathcal N(Y)$ with
\begin{equation}\label{eq:polycorr}
 \mathcal N(Y)=Y+\sum_i B_i(Y)F_i(Y),\qquad
 F_i(\mathcal N(Y))=\sum_{j,l} C_{ijl}(Y)F_j(Y)F_l(Y).
\end{equation}
Modulo $\mathcal I^2$ the equations
to solve for a correction $X\in(\mathcal I/\mathcal I^2)^{n^2}$
are linear,
\[
                    d F_i(Y) X=-F_i(Y).
\]
Locally the ideal has generators with an invertible
Jacobian minor by the product charts and the lifted equations
of Section~\ref{sec:model}. Solving for those generators
suffices, since differentiation of combinations on the
group uses only their differentials.

This argument works
over the algebraic closure in characteristic zero and over
the unramified extension rings of $\Z_p$ at the geometric
special points. In the latter case one may already use
the original list of generators, selecting the sublist
whose reductions have independent differentials, since
these generate the reduced fibre ideal locally in the
smooth chart and the flat lifting argument applies.

For the passage back to the polynomial ring,
the obstruction is one element of the finite cokernel
module of this linear system over $\mathcal A/\mathcal I$.
Its class is zero after tensoring with $\Q$ by the
geometric calculation and faithful extension of fields.
If nonzero, it therefore generates as an abelian group
a nonzero finite cyclic group. Tensoring with $\Z_p$
for some prime dividing its order preserves a nonzero
class by flatness. Its support would then include a closed
point of the special fibre, since the element is killed by
a power of $p$, and one can enlarge its proper annihilator
to a maximal ideal.

The residue extension is finite by
the field Nullstellensatz. But the local calculation over
a finite unramified extension with that residue field gives
a solution there, contradicting faithful flatness at the
lifted point. For this last descent one may equally select
the Jacobian minor of the original equations nonzero at the
given residue point and apply Nakayama there. Hence a single
global solution exists. Lifting its entries to $\mathcal I$
gives~\eqref{eq:polycorr}.

In particular a matrix solution over any quotient by a
square-zero ideal lifts: apply $\mathcal N$ to an arbitrary
matrix lift. Successive applications give
surjections
\begin{equation}\label{eq:grplift}
 G(\Delta_A)\longrightarrow G(\Delta_{A,s})
 \longrightarrow G(A[z]/z^e)\longrightarrow G(A[z]/z^a)
                         \qquad(1\le a\le e),
\end{equation}
where $s\ge1$. Indeed the one-step digit kernels remain
square zero after tensoring with the free $\OO_*$-module
$\OO$, and one-step extensions in $z$ have the same
property. The inverse limits commute with the finite
matrix equations.

Each one-step projection of finite levels
has a regular section as schemes, by lifting the universal
point. Its group kernel is an affine space: each
point reducing to one belongs to the open product chart,
where the unipotent coordinates and the differences from
one of the torus coordinates are free in the corresponding
square-zero kernel. The chart description is functorial
by the integral extraction formulas.

The kernel on scalars
is one digit for successive powers of $z$, or $e$ last
digits for a Witt step. Multiplying the kernel by the
section gives a product as schemes, without any assertion
that the section is a group homomorphism. Thus the finite
levels and the inverse images of the Borel at the first
residue level are smooth and geometrically integral.

\subsection{A bound on the poles of a corrected lift}\label{sub:generic28-3}

\sectionopening{In this subsection, we estimate both a corrected matrix and
its inverse in preparation for the lifting identity of
Theorem~\ref{th:looplift}.}

Suppose $A$ reduced. Say a mixed matrix $Y$ and an ordinary
matrix $P$ agree entrywise at bound $b$ if $\vpi^bY$ and
$z^bP$ are integral and
\[
                  \theta(\vpi^bY)=z^bP\bmod z^e .
\]
Two-sided agreement imposes this also on $Y^{-1},P^{-1}$.
Bounds can be increased, add in products, and are preserved
under corresponding Frobenius operations. Let $D\ge1$
bound the degrees of the polynomials $F_i,B_i,C_{ijl}$.
For $b\ge1$ put
\[
   h_b=bD,\qquad U_b=2b(D+1),\qquad
   L(b)=\max\{nU_b,\ 3h_b+DU_b+1\}.
\]

\begin{lemma}\label{lem:mixednewton}
Suppose
\[
  e\ge L(b),\qquad P\in G(A((z))).
\] For every
starting matrix $Y\in\operatorname{Mat}_n(\mathscr K_A)$
agreeing entrywise with $P$ at bound $b$, iteration
of~\eqref{eq:polycorr} gives an element of
$G(\mathscr K_A)$ in two-sided agreement with $P$ at
bound $L(b)$. If $P$ becomes one over a quotient $A'$
and the digits of $\vpi^b(Y-1)$ vanish there, the digits
of the corresponding difference for the resulting element at bound
$L(b)$ also vanish there.

Such vanishing is always tested
on the integral numerators formed before passing to $A'$.
\end{lemma}
\begin{proof}
Use $\mathfrak b$ in~\eqref{eq:squareerr}, intersected
with the kernel for $A'$ when the additional conclusion
is requested. First
$F_i(Y)\in\vpi^{-h_b}\mathfrak b$ by clearing each monomial
to exponent $h_b$ and using $F_i(P)=0$. For the additional
test use $F_i(1)=0$ after clearing denominators in the
same way. The first correction belongs to
$\vpi^{-2h_b}\mathfrak b$ and the new errors belong to
$\vpi^{e-3h_b}\mathfrak b$ by~\eqref{eq:polycorr} and
\eqref{eq:squareerr}.

At pole bound $U_b$ and error
in $\vpi^a\mathfrak b$, $a\ge DU_b+1$, the correction
is in $\vpi^{a-DU_b}\mathfrak b$ and the new errors
are in $\vpi^{2a+e-DU_b}\mathfrak b$. Hence the pole bound is maintained and the iteration
converges.
All equations vanish on the limit, whose difference from
$Y$ multiplied by $\vpi^{U_b}$ belongs to the closed
ideal $\mathfrak b$. Now both determinants are one, so
applying the adjugate gives inverse agreement at $nU_b$.
The same iteration applies to each permitted quotient.
\end{proof}

\subsection{An exact identity on the completion}\label{sub:generic28-4}

\sectionopening{In this subsection, we choose the initial matrices in the
correction of Lemma~\ref{lem:mixednewton} so as to obtain an exact identity
after completion.}

\begin{theorem}\label{th:looplift}
Fix
\[
  c\ge1,\qquad C=nc,\qquad E_0=L(c),\qquad E_1=L(2E_0).
\]
Assume $e\ge E_1$. Let $A$ be a reduced $k$-algebra
complete and separated for an ideal $\mathfrak a$.
For group-valued polynomials $h$ in $z^{-1}$ of degree
at most $c$ specializing to one modulo $\mathfrak a$
there are choices of mixed group lifts $H(h)$ and,
for such polynomials $P$ of degree at most $C$, lifts
$\beta(P)$, satisfying
\begin{equation}\label{eq:langlift}
       \beta\big((\sigma h)^{-1}h\big)
                        =(\Sigma H(h))^{-1}H(h).
\end{equation}

The lifts are natural for continuous $k$-algebra maps
sending the given ideal into the next one. They satisfy two-sided agreement at
$E_0,E_1$ respectively and the digit vanishing of
Lemma~\ref{lem:mixednewton} for every quotient where their
argument becomes one. Moreover $H(1)=1$ and $\beta(1)=1$.
\end{theorem}
\begin{proof}
For $P=\sum_{a=0}^b z^{-a}P_{-a}$ use the initial matrix
\[
                 Y_0(P)=\sum_{a=0}^b\vpi^{-a}[P_{-a}]
\]
with entrywise Teichm\"uller lifts. It agrees entrywise at
$b$ and specializes as required. For $h$ of degree at most
$c$ take $H(h)$ to be its correction by
Lemma~\ref{lem:mixednewton}. Since $\det h=1$, the ordinary
product $(\sigma h)^{-1}h$ has degree at most $C$ by the
adjugate formula. We modify the starting matrix used
for polynomials of degree at most $C$.

Let $Y_a$ be independent matrices of variables, $0\le a\le c$.
In the power series ring in their entries form
$h=1+\sum_a z^{-a}Y_a$ and quotient by the radical of the
ideal of coefficients of all $F_i(h)$, obtaining a reduced
complete local ring $B$. This ring represents the indicated
bounded $h$ on reduced complete test algebras, by substitution
of entries from $\mathfrak a$. Use another, unrestricted
power series ring $B'$ on the entries of $X_b$,
$0\le b\le C$, with $P=1+\sum_b z^{-b}X_b$.
The map
\begin{equation}\label{eq:psurj}
                B'\longrightarrow B,\qquad
                        P\longmapsto(\sigma h)^{-1}h
\end{equation}
is surjective.

Indeed before imposing any equations take
$\operatorname{adj}(\sigma h)h$. Its coefficients after
subtracting $1$, at indices $0,\ldots,c$, are
$Y_0,\ldots,Y_c$ to first order in the variables because
$Q\ge2$. This gives an invertible change of power series
variables. Recover the old ones to first order and subtract
the homogeneous error at each next degree, using the
identity linear part and completeness. Passing to the
quotient gives~\eqref{eq:psurj}.

Write $P(h)=(\sigma h)^{-1}h$ and put
\[
 Z=\vpi^{2E_0}\big((\Sigma H(h))^{-1}H(h)-Y_0(P(h))\big)
                      \in\operatorname{Mat}_n(\ker\theta_B).
\]
Indeed the two matrices agree with $P(h)$ at $2E_0\ge C$.
All digits of $Z$ vanish at the origin. Lift them separately
through~\eqref{eq:psurj} to digits over $B'$, setting the
zeroth digit of each power basis coordinate to zero.
This gives $Z'\in\operatorname{Mat}_n(\ker\theta_{B'})$.
Every lifted digit has constant coefficient zero since
the map preserves augmentation. Only the unrestricted sets of digit sequences are used;
no additive section of the quotient map is needed.

For any permitted $P$ evaluate those series on its
coefficients and start the iteration at
\[
                    Y(P)=Y_0(P)+\vpi^{-2E_0}Z'(P).
\]
It agrees entrywise at $2E_0$. Each series with zero
constant term belongs to the ideal of the finitely many
variables, so its evaluation vanishes modulo any quotient
where $P=1$, even with a nonclosed quotient ideal.
Use Lemma~\ref{lem:mixednewton} at $2E_0$ to obtain
$\beta(P)$. Under~\eqref{eq:psurj} the starting matrix is
already the group element $(\Sigma H(h))^{-1}H(h)$.
Then every correction vanishes. This proves the asserted
identity on $B$ and hence by substitution over every
allowed test algebra. All operations are natural with
the series fixed once and for all.
\end{proof}

The identity concerns a choice of lifts on the completion
at one. It applies to the terminal
representative $(\sigma h)^{-1}h$ in
Hypothesis~\ref{hyp:precision} once $c$ bounds the
negative representatives in the opposite path.
To infer that hypothesis we still have to compare
the entire ordered paths and the actual chart maps.
The theorem alone gives no equality for an unrelated
choice of lifts or in transverse directions.

\begin{prop}\label{prop:twolifts}
Even for $\SL_n$ in the standard representation, $n\ge2$,
one cannot use a single natural normalized lift in both
roles in~\eqref{eq:langlift} with agreement at a common
bound $b\ge1$ and $2b-1<e$.
\end{prop}
\begin{proof}
In $k[[x]]$ put $E=E_{12}$, $h(x)=1+xz^{-1}E$,
$y=x-x^Q$. Then $(\sigma h(x))^{-1}h(x)=h(y)$.
The second digit of $[x^Q]+[y]$ is
\[
           c(x)=\frac{x^{pQ}+(x-x^Q)^p-x^p}{p}\pmod p
\]
by computing the numerator integrally first. Its lowest
term is $-x^{p+Q-1}$, also for $p=2$. In particular
the Teichm\"uller start, already a group element, cannot
serve as both lifts.

More generally let $S(x)$ be $\vpi^b$ times the proposed
common lift of $h(x)$. Then
\[
 S(x)=\vpi^b 1+\vpi^{b-1}[x]E+R(x),\qquad
 R\in\ker\theta,\quad R(0)=0,\qquad
 \Sigma S(x)\, S(y)=\vpi^b S(x)
\]
by naturality for substitution $x\mapsto y$.
Work in $\Delta_{A,2}$ for $A=k[[x]]$. Write
$R=\sum_{i<e}\vpi^i V(r_i(x))$ with $r_i$ matrices
of series vanishing at zero. This ideal of errors has
square zero and is killed by $p$, hence by $\vpi^e$,
and $[u]V(v)=V(u^pv)$ at this level by Witt multiplication.
In entry $(1,2)$ compare the terms in
$\vpi^{2b-1}V(\cdot)$. For $f=r_{b-1,12}$ one gets
\[
 f(x)-f(x)^Q-f(y)=c(x)+x^{pQ}r_{b,22}(y)+r_{b,11}(x)^Q y^p.
\]

Indeed the only carry is that in $[x^Q]+[y]$, and any
term from an error multiplied by $\vpi^e$ vanishes.
The last two terms have order $\ge p+Q$.
The linear term of $f$ contributes only in degree $Q$.
For degrees $2\le j<p$ a nonzero coefficient $a_j$
contributes first $j a_j x^{j+Q-1}$, so successive
comparison through degree $p+Q-2$ forces all these
coefficients to vanish. Degree $p$ contributes no earlier
than $pQ$, and higher degrees no earlier than $p+Q$.
There is no term to match the lowest term of $c(x)$.
\end{proof}

\section{Flags and equations for pairs of Witt matrices}
\label{sec:flaglength}

\sectionopening{In this section, we construct equations for the reductions of
the two Witt matrices which are compatible with changes of basis. The
resulting vanishing criterion in Theorem~\ref{th:flageq} will be used in
Section~\ref{sec:marked}.}

The flag recursion, the finite set of indices for the weights and the
vanishing criterion for the matrices in~\eqref{eq:returns} are due to
\textit{constantterm} \cite{CT}. We use projective incidence varieties to obtain a
joint bound for the two determinants, allowing any residual dimension in the
interval specified in~\eqref{eq:flagbudget}.

\subsection{The two matrices and their changes of basis}\label{sub:generic29-1}

\sectionopening{In this subsection, we describe the two Frobenius maps on
Witt coordinates and specify the change of basis and the determinant
character in Theorem~\ref{th:flageq}.}

Assume $Q=p^f$ with $f\ge4$. In this section the two
indices $l=0,1$ refer to the two modules of a display.
They are independent of the order of a gallery. Write
$\bar l=1-l$, $q_0=p^2$, $q_1=p^{f-2}$, so $q_0q_1=Q$.
Use two copies of $W(A)$ with the embeddings of
$\OO_*=W(\mathbf F_Q)$ into them differing by
$q_0$-power on digits, the first being the usual one.
The map $\phi_l$ from copy $l$ to copy $\bar l$
raises digits to $q_l$, and $\phi_{\bar l}\phi_l=\Sigma$.
Write $[u]$ as a superscript for entrywise $u$-th
powers over $A$ when $u$ is a power of $p$.

Let $V_*=k^N=C_0\oplus C_1$ be a decomposition by sets
of coordinates with $\dim C_0=j$. Write $D_l=C_{\bar l}$
and let $P_l$ project onto $C_l$. Use the same coordinate
decompositions and projections over any of our rings. Put
\[
                D=pP_0+P_1,\qquad D'=P_0+pP_1.
\]
A pair of Witt matrices consists of an invertible matrix $V$ over
copy zero and an invertible matrix $U_{\rm raw}$ over
copy one. Write $U=\phi_1(U_{\rm raw})$ and
$x_0=\overline V$, $x_1=\overline{U_{\rm raw}}$,
a bar on a Witt matrix denoting its first digit.
A gauge $h$ consists of invertible matrices $h_l$ over
their respective copies with $\bar h_l$ preserving $C_l$.

The action on these pairs is
\begin{equation}\label{eq:wgauge}
\begin{split}
 \Phi_0&=D\phi_0(h_0)D^{-1},\qquad
 \Phi_1=D^{-1}\phi_1(h_1)D,\\
 h(V,U_{\rm raw})&=(h_0 V\Phi_1^{-1},h_1U_{\rm raw}\Phi_0^{-1}).
\end{split}
\end{equation}
Here in the crossing block subject to division we always use
\[
       p^{-1}\phi_l(0,z_1,z_2,\ldots)
                      =(z_1^{q_l/p},z_2^{q_l/p},\ldots).
\]
This is an integral polynomial prescription even when
multiplication by $p$ is not injective, and gives homomorphisms
$h_l\mapsto\Phi_l$: check the multiplication identity
over the polynomial ring in all allowed digits with the
first determinants inverted. There multiplication by $p$ on
the Witt ring is injective by the digit formula of
Section~\ref{sec:wittlift}, so matrix multiplication after
inverting $p$ suffices. The identity specializes to every $A$.
The inverse gauge exists since the two diagonal determinants
of each $\bar h_l$ are units.

Let $a_l,b_l$ be the determinants of $\bar h_l$ on $C_l$
and on the quotient by $C_l$, respectively, and put $d_l'=a_lb_l$.
We shall use the character and the unit
\begin{equation}\label{eq:kappah}
  \kappa(h)=(a_0/b_1)^N(d_1'/d_0')^j,\qquad
  \omega(x)=(\det x_1)^{q_1-1}(\det x_0)^{-(q_0-1)} .
\end{equation}

Fix integers $j,m,r$ satisfying
\begin{equation}\label{eq:flagbudget}
  1\le j\le m,\qquad
  \max(2,j(m-j))\le r\le N-j,\qquad d=2j(N-j),\quad c=d-r .
\end{equation}
Here $r$ is the intended residual dimension; for $N$
large it can be chosen depending only on $m$. Define the \emph{returns} of
$x=(x_0,x_1)$ by
\begin{equation}\label{eq:returns}
     T=(x_1^{-1})^{[q_1]}P_1x_0^{-1},\qquad
     R_a=P_0 T^{[Q^a]} T^{[Q^{a-1}]}\cdots T P_0
                  \quad(a\ge0),
\end{equation}
with a single $T$ for $a=0$. A geometric pair satisfies the lattice condition
with bound $m$ (or is \emph{near} with bound $m$) if there are integral Witt
matrices $G,G',H,P,P'$ over its algebraically closed field
in copy zero such that
\begin{equation}\label{eq:nearwindows}
 \begin{gathered}
     p\Sigma(G)=G V D' U D,\qquad G=G'D,\qquad GH=P,\quad PP'=p1,\\
     \Sigma(P)=P,\qquad v_p(\det P)\le m.
 \end{gathered}
\end{equation}
By the digit formula the Witt ring here is a
discrete valuation ring with uniformizer $p$: the field being
perfect, the digits of index $<i$ of an element vanish
if and only if it is divisible by $p^i$.

\begin{theorem}\label{th:flageq}
There are regular functions $F_0,\ldots,F_d$ on
$X=\GL_{N,k}^2$ and positive integral weights $k_0,\ldots,k_d$
with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
 \item They have no common geometric zero. For every $A$, every pair of Witt matrices and every gauge, write $y$ for the two reductions after the change of basis. Then
 \[
 F_i(y)-\kappa(h)^{k_i} F_i(x)\ \in\
                     (F_0(x),\ldots,F_{i-1}(x)).
 \]
 \item The first $c$ equations $F_i(x)=0$ hold for every
 geometric pair satisfying~\eqref{eq:nearwindows} with bound $m$. More generally they hold on every reduced base on which the pair satisfies~\eqref{eq:nearwindows} at every geometric point.
 \item On the locus defined by those $c$ equations every
 $R_a$ vanishes on fields. Over arbitrary test rings on this
 locus one fixed $p$-power kills every entry of every $R_a$.
\end{enumerate}
\end{theorem}
We call the locus in (3) the \emph{short locus}.

\subsection{A transfer inequality for flags}\label{sub:generic29-2}

\sectionopening{In this subsection, we bound the length of the two flags by
dimensions of spaces of endomorphisms. We shall apply
Lemma~\ref{lem:flagtransfer} to both the determinant and the incidence
conditions.}

First work over an algebraically closed extension of $k$.
Subspaces are taken after this extension, and $W^{[u]}$
means the subspace spanned by the powers of a basis.
Call two endomorphisms $X_l,Y_l$ linked if $X_l$ preserves
$C_l$, $Y_l$ preserves $D_l$ and their diagonal blocks
in the coordinate decomposition satisfy
$(Y_l)_{ii}=(X_l)_{ii}^{[q_l]}$. The remaining crossing
blocks are arbitrary. This includes the pair
$(\bar h_l,\overline{\Phi_l})$. A pair of invertible links
acts by $x_{\bar l}\mapsto X_{\bar l}x_{\bar l}Y_l^{-1}$.

Starting with $0,V_*$ on each side, form flags
$\mathcal F_l$ by inserting for each space $W$ on side $l$
the two spaces on side $\bar l$
\[
 d_l(W)=x_{\bar l}(\operatorname{pr}_{D_l}W)^{[q_l]},
 \qquad u_l(W)=x_{\bar l}(D_l+(W\cap C_l))^{[q_l]} .
\]
Both operations preserve inclusions, and
$d_l(W)\subset u_l(W')$ for all $W,W'$. Since $0,V_*$ occur again
and every previous image recurs, this produces increasing
families of nested subspaces. They stabilize after finitely many
rounds. Invertible links carry the resulting flags to their
translates by $X_l$. This follows from the action of the
diagonal blocks on the intersection and quotient and the
fact that the upper image uses all of $D_l$.

Let $\mathfrak s_l$ be the algebra preserving $\mathcal F_l$
and $\mathfrak p_l$ the algebra preserving $C_l$. Put
\[
 \Delta(A,B)=\dim A-\dim(A\cap B),\qquad
 \ell(x)=\sum_l\Delta(\mathfrak s_l,\mathfrak p_l).
\]
Thus $0\le\ell(x)\le d$. In a basis adapted to the flag
and $C_l$, the contribution to $\ell$ counts the entries
allowed by the flag in columns in $C_l$ with first index outside
$C_l$. Such a basis is obtained by choosing a basis of
$C_l$ adapted to its intersections with the flag and
adjoining a basis of the quotient adapted to the images,
lifting each vector at its first step of membership.

\begin{lemma}\label{lem:flagtransfer}
Let $E_l\subset\mathfrak p_l$ and $A_l\subset\operatorname{End}(V_*)$
be subspaces. Suppose for each link that $X_l\in E_l$
implies $x_{\bar l}Y_lx_{\bar l}^{-1}\in A_{\bar l}$.
Then $\ell(x)\le\sum_l\Delta(A_l,E_l)$.
\end{lemma}
\begin{proof}
For $Z\in\mathfrak s_{\bar l}$ the conjugate
$x_{\bar l}^{-1}Zx_{\bar l}$ preserves $D_l$, since
$x_{\bar l}D_l$ occurs in the flag. Its two diagonal
blocks preserve the $q_l$-powers of the projected and
intersected flags on side $l$. Undoing the powers and using
the adapted basis lifts these two blocks to an element of
$\mathfrak s_l\cap\mathfrak p_l$ linked to the conjugate. Conversely map $X_l$ in this
intersection to $x_{\bar l}Y_lx_{\bar l}^{-1}$ using the
linked $Y_l$ with zero crossing block. Modulo $A_{\bar l}$
this semilinear map covers the image of $\mathfrak s_{\bar l}$,
since changing the free block gives a difference linked
to zero. It kills the intersection with $E_l$. Thus
\[
 \Delta(\mathfrak s_{\bar l},A_{\bar l})\le
             \Delta(\mathfrak s_l\cap\mathfrak p_l,E_l).
\]
Adding $\Delta(\mathfrak s_l,\mathfrak p_l)$ to both sides,
the right side becomes
$\Delta(\mathfrak s_l,E_l)\le\Delta(\mathfrak s_l,A_l)+\Delta(A_l,E_l)$
(triple intersection). Sum over the two sides and cancel.
\end{proof}
\subsection{Joint determinant bound and vanishing of returns}\label{sub:generic29-3}

\sectionopening{In this subsection, we deduce a bound for the flag length
from~\eqref{eq:nearwindows} and prove the vanishing of the matrices
in~\eqref{eq:returns} for flags of sufficiently small length.}

\begin{lemma}\label{lem:flagnear}
A geometric pair satisfying~\eqref{eq:nearwindows} has $\ell(x)\le j(m-j)$.
Whenever $\ell(x)\le N-j$, all the returns in
\eqref{eq:returns} are zero.
\end{lemma}
\begin{proof}
Given~\eqref{eq:nearwindows} put
\[
        G_*=\Sigma(G')U^{-1},\qquad H_*=UD\Sigma(H).
\]
These are integral, and
\[
 G_*UD=\Sigma(G),\qquad GV=G_*D,\qquad
 G_*H_*=P,\qquad DV^{-1}H=H_*.
\]
For the second identity use $DD'=p1$ and cancel $UD$ in
the fraction field. For the third use $\Sigma(P)=P$, and
for the fourth multiply on the left by $G_*$. We have
$HP'G=p1$, hence also
\[
                  H(P'G')=D',\qquad (V^{-1}HP')G_*=D'.
\]

Let $G_0,H_0$ be the reductions of $G,H$, and $G_1,H_1$
those of $G_*,H_*$ followed by inverse $q_1$-power. Then
\[
\begin{aligned}
 G_1x_1P_1&=G_0^{[q_0]}, & H_1&=x_1P_1H_0^{[q_0]},\\
 G_0x_0&=G_1^{[q_1]}P_1, & P_1x_0^{-1}H_0&=H_1^{[q_1]},\\
 H_0 Z_0&=P_0,& Z_1G_1&=P_0
\end{aligned}
\]
for some $Z_0,Z_1$.
Apply Lemma~\ref{lem:flagtransfer} with
$A_l=\{X:G_l X H_l=0\}$ and $E_l=A_l\cap\mathfrak p_l$.
For a link we have $Y_0P_1=P_1 X_0^{[q_0]}$ on side zero
and $P_1Y_1=X_1^{[q_1]}P_1$ on side one, whence
\[
 G_{\bar l} x_{\bar l}Y_lx_{\bar l}^{-1}H_{\bar l}
              =(G_l X_l H_l)^{[q_l]}.
\]

For $X\in A_0$, the columns of $X$ indexed by $C_0$ lie in
$\ker G_0$ by $H_0Z_0=P_0$, and this kernel contains $C_0$
by $G=G'D$. Only their classes modulo $C_0$ count, so
$\Delta(A_0,E_0)\le j(\operatorname{corank}G_0-j)$.
For $X\in A_1$ we have $P_0 X H_1=0$. The left kernel of
$H_1$ contains the $j$ coordinate covectors on $C_0$ by the
equation for $H_1^{[q_1]}$. Counting the entries of these
products $e_i^*X$, $i\in C_0$, in columns indexed by $C_1$ gives
$\Delta(A_1,E_1)\le j(\operatorname{corank}H_1-j)$.
For integral $M$, $\operatorname{corank}\overline M\le v_p(\det M)$:
lift a kernel basis and complete it to a basis, so the corresponding
columns are divisible by $p$. Now
\[
 v_p(\det G)+v_p(\det H_*)=v_p(\det P)+j\le m+j .
\]
Hence $\ell(x)\le j(m-j)$.

For the second assertion iterate $u_1d_0$ on zero on side
zero. The iteration increases to a fixed member $W$ of
$\mathcal F_0$. Set
\[
  Y=d_0(W),\qquad \alpha=\dim(W\cap C_0),\qquad \beta=\dim(Y\cap C_1).
\]
Then $\dim Y=\dim W-\alpha$ and $\dim W=j+\beta$.
Count just those entries from columns in $C_l$ outside
the indicated flag member to coordinates outside $C_l$ in that
member. All are allowed by the flag. Thus
\[
\begin{split}
 \ell(x)&\ge(\dim W-\alpha)(j-\alpha)
                   +(\dim Y-\beta)(N-j-\beta)\\
         &=(j-\alpha)(N-\alpha).
\end{split}
\]
If $\alpha<j$ this is $\ge N-j+1$; hence $\alpha=j$, i.e.\ $C_0\subset W$.
By $W=u_1(Y)$,
$P_1x_0^{-1}W=(Y\cap C_1)^{[q_1]}$.
It follows that $TW\subset(\operatorname{pr}_{C_1}W)^{[Q]}
=W^{[Q]}\cap C_1$. Apply the Frobenius twists of this
inclusion successively, starting on $C_0$, to get $R_a=0$
for every $a$.
\end{proof}

\subsection{Projective incidences and a strict length inequality}\label{sub:generic29-4}

\sectionopening{In this subsection, we parametrize the flags by projective
incidence varieties and use Lemma~\ref{lem:flagtransfer} to detect when the
length decreases.}

We describe all the flags by the same finite list of words.
Start with $(0,0)$, and at each step use either both lower
operations or both upper operations, crossing the two sides.
Every flag member other than possibly $V_*$ occurs, since
$d_l(V_*)=u_l(0)$ and $u_l(V_*)=V_*$. Identify two words
if they act identically for every assignment of two self-maps
of $\{0,\ldots,N\}^2$ to their two letters. There are finitely
many classes, forming a set $\mathcal S$ with well-defined
successors $s0,s1$ and initial class $*$. At each point $x$
a pair of dimensions determines the two spaces in the flags,
so both operations on the occurring dimensions extend
to self-maps as above.

The spaces $W_{ls}$ produced by a
word are therefore well defined on its class. Their
\emph{type} is the finite array
\[
   a_{ls}=\dim(W_{ls}\cap C_l),\qquad
   b_{ls}=\dim\operatorname{pr}_{D_l}W_{ls},\qquad
   d_{ls}=a_{ls}+b_{ls}.
\]
It determines $\ell$ by the adapted basis count.
For each type occurring over an algebraically closed
extension, use flag variables $W_{ls},A_{ls},B_{ls}$ in
$V_*,C_l,D_l$ of dimensions $d_{ls},a_{ls},b_{ls}$.
Require all three families to be nested in order of
$d_{ls}$ on each side, with equality for repetitions.
Impose
\begin{equation}\label{eq:flaginc}
 \begin{gathered}
 A_{ls}\subset W_{ls}\subset C_l+B_{ls},\qquad W_{l*}=0,\\
 W_{\bar l,s0}=x_{\bar l} B_{ls}^{[q_l]},\qquad
 W_{\bar l,s1}=x_{\bar l}(D_l+A_{ls})^{[q_l]}.
 \end{gathered}
\end{equation}
These incidences are closed in the product of $X$ with
projective flag spaces: in the exterior power
description of a Grassmannian, normalize any nonzero
minor to one. The minors obtained by changing one first index recover a basis
for which the selected square submatrix is the identity. Requiring the other minors
to be the determinants of this basis gives closed equations
on these covering charts and exhibits the tautological
subbundles. Containment is imposed by minors of concatenated
bases. Powers and multiplication by an invertible matrix
take a local basis to a local basis of the resulting subspace.

Call the incidence \emph{strict} if every projection
$W_{ls}/A_{ls}\to B_{ls}$ is an isomorphism. At such a
point $A_{ls},B_{ls}$ are the actual intersections and
projections. The recursion recovers all the actual flags
uniquely, including their type.

\begin{lemma}\label{lem:flagdrop}
At an incidence of prescribed length $b$ the actual length
is at most $b$, with equality exactly at strict incidences.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:flagtransfer} take $A_l'$ the algebra
preserving all proposed $W_{ls}$ and $E_l'$ the algebra
preserving $C_l$, all $A_{ls}$ and all $C_l+B_{ls}$.
For a link with $X_l\in E_l'$ the other end preserves
both prescribed images before multiplication by $x_{\bar l}$,
by the two diagonal block identities; as every proposed
$W_{\bar l,t}$ is a successor or zero, the lemma applies.

Fix one side and index the distinct steps by $i$ in
increasing order of dimension, appending $(V_*,C_l,D_l)$
if necessary. Denote the proposed outer dimensions by
$b_i=\dim B_i$. Choose a basis of $C_l$ simultaneously
adapted to $A_i$ and $\widetilde A_i=W_i\cap C_l$ and a
basis of $D_l$ simultaneously adapted to $B_i$ and
$\widetilde B_i=\operatorname{pr}_{D_l}W_i$. For two flags
such bases are obtained by taking in each intersection a
complement to the sum of the two preceding intersections.
Induction on the sum of the indices proves direct decomposition
of each intersection, since the two preceding spaces meet in
the intersection with both indices lowered. Lifting each outer
basis vector into $W_i$ when it first belongs to $\widetilde B_i$
gives an adapted basis of $V_*$.

For a basis index $v$ let $p_v$ be its first prescribed step
in $A_i$ or $B_i$, and $t_v$ its first actual step in $W_i$.
Thus $t_v\le p_v$ for inner indices and $t_v\ge p_v$ for
outer ones, and the two multisets of indices coincide by
the equality of the total dimensions at each step.
In an inner column $v$ with $i=t_v$, the entries allowed
by $A_l'$ but forbidden by $E_l'$ are the outer indices up
to $i$ and the inner indices $u$ with $t_u\le i$ and
$p_u>p_v$. The deficit of actual outer indices from $b_i$
is the number of inner indices with $t_u\le i<p_u$.

These include all the forbidden inner indices and also $v$
if $t_v<p_v$. So the total is $\le b_i$, and $<b_i$
if $t_v<p_v$. In an outer column only outer indices with
$t_u\le t_v$ and $p_u>p_v$ are forbidden. There are $\le b_{t_v}-b_{p_v}$ such indices, since $p_u\le t_u$.
Hence
\[
 \Delta(A_l',E_l')\le
 \sum_v b_{t_v}-\sum_{v\ {\rm outer}}b_{p_v}
              =\sum_{v\ {\rm inner}} b_{p_v}.
\]
The last sum is exactly the prescribed length contribution.
A nonstrict projection means that at some step the actual
intersection has dimension greater than the prescribed one,
so some inner $t_v<p_v$. This gives the strict inequality.
\end{proof}
\subsection{Scalar equations and their weights}\label{sub:generic29-5}

\sectionopening{In this subsection, we choose positive integral
multiplicities for the flag determinants and complete the construction of the
equations in Theorem~\ref{th:flageq}.}

There exist positive integers $w_{ls}$ satisfying
\begin{equation}\label{eq:flagbalance}
\begin{split}
 q_{\bar l}w_{\bar l,t}
 &=\sum_{s\in\mathcal S}w_{ls}
       (\one_{s0=t}+\one_{s1=t}+(q_l-2)\one_{t=*}),\\
 q_0\sum_s w_{0s}&=q_1\sum_s w_{1s}=:W_* .
\end{split}
\end{equation}
Indeed on $(l,s)$ take the two directed successor edges
and $q_l-2$ edges resetting to the initial class, all going
to the other side. This graph is strongly connected since
$q_l>2$ and one may reset once or twice to arrange parity
before following any word. Outdegree minus adjacency kills
the all-ones vector, so the transposed matrix has a nonzero
rational kernel vector. Absolute values give inequalities in
the first line that become equalities after summation, hence
are equalities. Strong connectivity forces every
entry positive. Clear denominators and sum to get the second
line.

On each incidence take the determinant of the projection
$W_{ls}/A_{ls}\to B_{ls}$, a section
\[
 z_{ls}\in(\det W_{ls})^{-1}\otimes
                         \det A_{ls}\otimes\det B_{ls}.
\]
Use $\det 0=k$ and order the upper determinant by
$D_l,A_{ls}$. The two equalities of~\eqref{eq:flaginc}
identify the successor determinants with
$(\det B_{ls})^{q_l}$ and
$(\det D_l\otimes\det A_{ls})^{q_l}$. These are regular
identifications, since a change of basis contributes the
$q_l$-power of its determinant after taking entrywise powers
and multiplying by $x_{\bar l}$.

Hence
\[
                 H=\prod_{l,s} z_{ls}^{\,q_l w_{ls}}
            \quad\text{lies in}\quad
                 \bigotimes_l(\det D_l)^{-W_*}.
\]
Indeed the noninitial $W$-lines cancel by~\eqref{eq:flagbalance},
and the initial lines are trivial. Using the coordinate volumes
gives a regular scalar nonzero exactly at strict incidences.
For an invertible link the $A$-spaces move by the inner blocks
and the $B$-spaces by the quotient blocks. In the upper
determinant the free block of $Y_l$ adds only vectors in
$D_l$. Thus the remaining action on $H$ is multiplication
by $\chi^{-W_*}$, where $\chi=b_0 b_1$ and the determinants
in~\eqref{eq:kappah} are evaluated on the $X_l$.

By Lemma~\ref{lem:flagdrop} the union of the images of
incidences of prescribed lengths at most $b$ is
$X_b=\{\ell\le b\}$, which is closed in $X$. On all
the incidences of length $b$ use $H$, and on those of
smaller length use zero. The resulting value is unique
over each geometric point of $X_b$: it is zero on
the boundary by strict drop, and at length $b$ there is
only the strict incidence. Projecting the graphs to
$X_b\times\mathbf P^1$ thus gives a closed graph disjoint
from infinity. Here each graph before projection is
closed by regularity and the closed diagonal of the
projective line.

For the projections in both assertions,
work with one projective factor at a time over an affine
open. A fibre of homogeneous equations is empty over an
algebraic closure exactly when some power of each variable
is in the fibre ideal, by localizing at that variable and
testing at a maximal ideal. Equivalently in some degree the
multiples of the equations span the entire space. This is
an open condition by maximal minors.

We record why a power of the value descends even if $X_b$
is singular or reducible. Endow the base and graph with
their reduced structures and assume $X_b$ nonempty.
The ring of the graph is $C=A[z]$ for $A=k[X_b]$ with
$z$ the value. The map $A\to C$ is injective by surjectivity
on points and reducedness.

In homogeneous equations for
the graph the leading coefficients at infinity generate
the unit ideal. Equalizing degrees by multiplication by
the homogeneous coordinate nonzero at infinity and taking
a linear combination gives a monic relation for $z$.
Thus $C$ is finite over $A$. By uniqueness at geometric
points $z\otimes1-1\otimes z$ is nilpotent in $C\otimes_A C$,
since a nonnilpotent element survives in the algebraic
closure of the residue field of some prime, by localizing
at it. For some $p$-power $u$ the two images of $z^u$,
hence of every $v^u$ for $v\in C$, are equal there in
the tensor product.

Put $J=\{v\in C:v^{p^a}\in A\text{ for some }a\ge0\}$,
an $A$-submodule containing $1$.
If $M=C/J\ne0$ choose a prime $\mathfrak p$ minimal in
its support. For each $t\in\mathfrak p$ there are
$s\notin\mathfrak p$ and $h\ge1$ with $st^h M=0$,
by localizing the annihilator of the finite module.
Taking a $p$-power at least $h$ gives $(st)v\in J$
for all $v\in C$, since membership of a $p$-power in
$J$ implies membership of its base. Hence
$\mathfrak p M_{\mathfrak p}=0$. In the nonzero fibre
algebra $C\otimes_A\kappa(\mathfrak p)$ the two images of
$v^u$ agree in the tensor square. Applying to one factor a residue-field
linear functional with $1\mapsto1$ shows that $v^u$ is scalar in this fibre and has
zero image in $M_{\mathfrak p}$. Thus $s'v^u\in J$
for some $s'\notin\mathfrak p$. Multiplication by
$(s')^{u-1}$ gives $s'v\in J$, contradicting nonzero
localization as $v$ was arbitrary. This proves $J=C$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:flageq}]
For $b=d-i$ lift a descended power $z^{p^{e_i}}$ on $X_b$
to a regular function $H_i$ on $X$, possible by affineness.
Use the zero function if $X_b=\varnothing$. Put $w_i=W_*p^{e_i}$.
By successive exclusion of the top possible length we have
on geometric points
\[
 \begin{aligned}
 H_i(x)=0\ (0\le i<a)&\ \Longleftrightarrow\
                     \ell(x)\le d-a\qquad(0\le a\le d+1),\\
 H_i(y)&=\chi^{-w_i}H_i(x)\qquad(\ell(x)\le d-i)
 \end{aligned}
\]
for the invertible links.

Since the determinant ratios
are $\det y_l/\det x_l=d_l'(d_{\bar l}')^{-q_{\bar l}}$,
the unit
\[
 R=((\det x_1)^{q_1}\det x_0)^{-(N-j)}
      ((\det x_0)^{q_0}\det x_1)^{-j}
\]
satisfies $R(y)/R(x)=((d_0')^{N-j}(d_1')^j)^{Q-1}
=(\kappa\chi^N)^{Q-1}$. Set
\[
 L_i=H_i^{N(Q-1)}R^{w_i},\qquad F_i=L_i^{p^{t_i}},
 \qquad k_i=(Q-1)w_i p^{t_i}.
\]
Choose $t_i\ge0$ successively. In the affine ring of the
universal pair of invertible matrices and two invertible links,
quotient by the already chosen $F_a(x)$, $a<i$. There
$L_i(y)-\kappa^{(Q-1)w_i}L_i(x)$ is nilpotent by testing
on fields. Take $p^{t_i}$ at least its nilpotency order.
This proves the stated character identity in the universal
quotient and so over every test ring.

On fields the short locus is exactly $\ell\le r$, and the
full list has no common zero. The bound~\eqref{eq:flagbudget}
and Lemma~\ref{lem:flagnear} give the near assertion and the
vanishing of every return there, in fact on the whole short
locus. The assertion for reduced bases follows by testing
at all geometric points. Finally in $k[X]/(F_0,\ldots,F_{c-1})$
every entry of every return belongs to the nilradical.
This ideal is finitely generated, and a power
exceeding the sum of the nilpotency orders of a finite
generating set vanishes; this gives the uniform power for all
returns and all test rings.
\end{proof}

\section{Arithmetic orbits of marked lattice pairs}
\label{sec:marked}

\sectionopening{In this section, we describe the geometric points of the
quotient in Section~\ref{sec:formaldisplay} by means of two lattices and
their marked bases.}

We retain the notation of Section~\ref{sec:flaglength} and choose the
arithmetic group $\Gamma'\subset\SL_N(F_*)$ of Theorem~\ref{th:latticepair}
with depth at least four.
In particular
\begin{equation}\label{eq:4deep}
          p^4 B\subset\delta B,\quad \delta\in\Gamma'
                 \quad\Longrightarrow\quad\delta=1
\end{equation}
for any full $\OO_*$-lattice $B$ in $F_*^N$. We call such
a lattice rational and write $\widetilde B$ for its scalar
extension to $W(k)$. Put $\Lambda_k=W(k)^N$. The level
of a lattice over either ring is minus the valuation of
the determinant of a basis. At any fixed level the rational
lattices form one $\SL_N(F_*)$-orbit with open stabilizer,
by choosing the determinant unit of a basis at will. By cocompactness there
are finitely many $\Gamma'$-orbits on them.

Following \textit{constantterm} \cite{CT}, we construct projective coordinates
separating the geometric orbits. We keep track of the powers of Frobenius
needed to make these coordinates regular. The infinitesimal structure will be
determined in Section~\ref{sec:formaldisplay}.

\subsection{Displays and a rational interval}\label{sub:generic30-1}

\sectionopening{In this subsection, we recover the gauge orbit of a display
from a pair of lattices using the vanishing of the returns in
Theorem~\ref{th:flageq}.}

A geometric display consists of a short pair of Witt matrices as in
Section~\ref{sec:flaglength} and
$g\in\GL_N(W(k)[1/p])$ with
\begin{equation}\label{eq:gdisplay}
           v_p(\det g)=0,\qquad
           \Sigma(g)=g V D^{-1} U D .
\end{equation}
The same definition applies over algebraically closed
extensions of $k$. A gauge acts on the pair of matrices as in
\eqref{eq:wgauge} and on $g$ by $g\mapsto gh_0^{-1}$;
the two extra middle factors cancel by
$\phi_1(\Phi_0)=D\Sigma(h_0)D^{-1}$. The group $\Gamma'$
acts by left translation on $g$ alone.

For a finite type $k$-algebra $S$, a display consists of
a pair of Witt matrices as above over $S$ and matrices $g_s$ at the closed points
$s:S\to k$ giving geometric displays there. In addition
there must exist $b\ge0$ and a single integral Witt matrix
over $S$ specializing to $p^b g_s$ for every $s$.

Pullback uses the values at the composed points. The two
actions above extend to such tests, using gauges over $S$.
A \emph{form of degree $n$} assigns a scalar in $S$ to
every such display naturally under pullback, is invariant
under $\Gamma'$ and transforms under gauges by $\kappa^n$.
We also use local forms where the geometric points are
restricted to an open set of orbits.

\begin{lemma}\label{lem:pairinterval}
Write
\[
 X=gVD^{-1},\qquad Y=XU=\Sigma(g)D^{-1},\qquad
 L=g\Lambda_k,\qquad H=X\Lambda_k=Y\Lambda_k.
\]
The two lattices have levels $0,j$ and for some rational $B$
satisfy
\begin{equation}\label{eq:pairinterval}
  p\widetilde B\subset L\cap\Sigma L,\qquad
  L+\Sigma L\subset H\subset\widetilde B.
\end{equation}
Their marked bases are characterized by
$XD\Lambda_k=L$, $YD\Lambda_k=\Sigma L$.
They recover the geometric display, and changing the marked
bases gives precisely the gauge orbit. Thus the shortness
condition on reconstruction depends only on the pair.
\end{lemma}
\begin{proof}
For $i\ge0$ put $Z_i=(\Sigma^i g)^{-1}gD'$. Then
\[
 Z_0=D',\qquad
 Z_{i+1}=D^{-1}\Sigma^i(U^{-1}DV^{-1}) Z_i.
\]

Let $T_i=T^{[Q^i]}$ in~\eqref{eq:returns}. Inductively $Z_i$
is integral with reduced columns in
\[
              C_0+\sum_{h=0}^{i-1}T_{i-1}\cdots T_h C_0 .
\]
Indeed $P_0T_i$ kills this space by Theorem~\ref{th:flageq}(3)
and its twists, permitting the division in $D^{-1}$. The new
entries at the unmarked first indices are those of $T_i\overline{Z_i}$.
Thus $A_0=\bigcap_{i\ge0}\Sigma^i L$ contains $gD'\Lambda_k$.
This full lattice satisfies $A_0\subset\Sigma A_0$, with
equality by levels, and descends to $\OO_*$: scale it into $\Lambda_k$ and take the unique upper triangular
basis with diagonal powers of $p$ and entries above the
diagonal in position $(i,j)$ reduced to digits below the $i$-th
diagonal exponent. Use the last coordinate projection and
induction on its kernel, reducing the last lift from the
bottom up. Uniqueness makes the digits fixed by $\Sigma$,
so they lie in $\mathbf F_Q$. Now
$pH=\Sigma(gD'\Lambda_k)\subset A_0$, and
$\widetilde B=p^{-1}A_0$ works.

Conversely, given a pair in the indicated interval with
the stated levels, both $L$ and $\Sigma L$ contain $pH$
with codimension $j$ in $H$. Choose bases $X,Y$ of $H$
as specified by lifting bases of the corresponding subspaces
of $H/pH$ and putting complementary vectors in the marked
positions. Recover
\[
     g=\Sigma^{-1}(YD),\qquad V=g^{-1}XD,\qquad
     U=X^{-1}Y,\qquad U_{\rm raw}=\phi_1^{-1}(U).
\]
These satisfy~\eqref{eq:gdisplay}. Changes $X\mapsto Xu$,
$Y\mapsto Yv$ preserve the marking exactly when both
reductions preserve $C_1$. From the gauge formulas,
\begin{equation}\label{eq:markedaction}
          u=\phi_1(h_1)^{-1},\qquad
          v=D\Sigma(h_0)^{-1}D^{-1}.
\end{equation}
They give all such changes uniquely, since $D^{-1}vD$
is integral invertible with reduction preserving $C_0$,
and both twists are bijective over the field. Shortness
is preserved by Theorem~\ref{th:flageq}(1).
\end{proof}
\subsection{The projective pieces}\label{sub:generic30-2}

\sectionopening{In this subsection, we realize the pairs
in~\eqref{eq:pairinterval} as points of closed subvarieties of products of
Grassmannians.}

For a short pair $z=(L,H)$ let $J(z)$ be the set of rational lattices $B$
satisfying~\eqref{eq:pairinterval}. For fixed $B$ put
\[
         A=L/p\widetilde B,\qquad E=H/p\widetilde B
                     \quad\text{in }\widetilde B/p\widetilde B .
\]
Then $A,A^{[Q]}\subset E$, $\dim A=N-\operatorname{level}(B)$,
$\dim E=N-\operatorname{level}(B)+j$; thus $j\le\operatorname{level}(B)\le N$. Write $X_B$ for the reduced
short locus in this product of Grassmannians.

We say a function on geometric points is \emph{regular up to
roots} if locally some $p$-power of it is regular. Over a reduced
affine ring this amounts, for a finite list of functions on a
quasi-compact open, to taking a common power and using the
uniqueness of its roots on fields. In particular on the entire
affine scheme the original functions belong to its perfection,
obtained by adjoining all $p$-power roots; for a fixed list a
finite subextension suffices.

The variety $X_B$ is closed, hence projective: on minor
charts of the incidence $A,A^{[Q]}\subset E$, choose bases of
these subspaces and complements. For $X$ lift a basis of $E$
adapted to $A$ by first digits, placing the $j$ complementary
vectors of $E$ first in the marked positions. Append lifts of
a complement of $E$ multiplied by $p$ in the remaining positions.
The unmarked columns generate $L$ together with $pH$, as is
seen by reduction first modulo $p\widetilde B$ and then
modulo $pH$. Obtain $Y$ in the same way using $A^{[Q]}$.
The recovery in Lemma~\ref{lem:pairinterval} is regular up
to roots.

After clearing denominators, to invert a basis
matrix of fixed determinant valuation one uses its adjugate,
division by a fixed power of $p$, and inversion of a unit.
Division on divisible vectors deletes initial zero digits
and takes a fixed $p$-power root of each remaining digit.
The inverse twists also require roots of bounded order. Hence vanishing
of the first $c$ functions is closed.

The pieces $X_{B_i}$ have closed intersections, with regular identifications
in these coordinates: put $B_-=p\sum_i B_i$ and $B_+=\bigcap_i B_i$.
When $B_-\subset B_+$ the quotient $B_+/B_-$
is killed by $p$, and the passage to these coordinates uses
inclusion and quotient by fixed subspaces in each Grassmannian.
Otherwise the intersection is empty. On the intersections
the changes of marked bases are regular up to roots by the
same matrix calculation.

Only finitely many pieces meet a fixed piece, since for $B\in J(z)$
we have $J(z)\subset\mathcal N(B)$, where
\[
                \mathcal N(B)=
             \{C:pB\subset C\subset p^{-1}B\}
\]
is finite as $\mathbf F_Q$ is. In a family over a test
algebra of finite type, only finitely many rational lattices occur in the
sets $J(z)$: the common denominator for the $g_s$, their fixed
determinant valuation and the adjugate bound put $L,H$
between two fixed powers of $p$ times $\Lambda_k$.
By~\eqref{eq:pairinterval}, $H\subset\widetilde B\subset p^{-1}L$ for every $B\in J(z)$.

For fixed $B$ the condition $B\in J(z)$ is closed: test the initial Witt
digits in the lattice inclusions, using adjugates for those
involving inverses. On each closed incidence the subspaces
$A,E$ of the family are regular up to roots on the reduction
of the test. One takes the reductions of the generators
in a rational basis and uses minors of the stated constant
ranks.

\subsection{Forms on the marked pairs}\label{sub:generic30-3}

\sectionopening{In this subsection, we compute the change of Pl\"ucker
coordinates under~\eqref{eq:markedaction} and compare it with the character
in~\eqref{eq:kappah}.}

For a matrix $u$ preserving $C_1$ on reduction let $c(u)$
be its determinant on the quotient after reduction. Put
\[
        a=N(Q-1),\qquad b=q_0a,\qquad \tau=Q(Q-1).
\]
On the geometric marked pairs consider functions transforming
under the right changes $(u,v)$ of marked bases by
$c(u)^b c(v)^{-a}$, or a positive integral power of this
weight. This is the relevant weight because
\[
 c(u)=b_1^{-q_1},\quad c(v)=a_0^{-Q},\qquad
 \omega(hw)/\omega(w)=(d_1'/d_0')^{Q-1}
\]
by~\eqref{eq:markedaction} and the determinant ratios in
Section~\ref{sec:flaglength}, where $w=(V,U_{\rm raw})$;
so multiplication by $\omega^{jQ}$ converts the
first law into the gauge law $\kappa^\tau$.

On $X_B$ choose a basis $v_A$ of $A$. Append it to the
reduced marked columns of $X$ in $E$ to obtain a basis
$w_X$, and use $v_A^{[Q]}$ with $Y$ to obtain $w_Y$.
If $\bigwedge w_X=\lambda\bigwedge w_Y$, take the list
\begin{equation}\label{eq:markedpl}
          \lambda^a\prod_{s=1}^{Qa-b} P_s(v_A)
                      \prod_{t=1}^{b-a} P'_t(w_X)
\end{equation}
where the factors range independently over Pl\"ucker
coordinates, using $1$ for the determinant of order zero.
A change of auxiliary basis of determinant $z$ contributes
$z^{a(1-Q)+Qa-b+b-a}=1$. The change in $\lambda$ under a
change of marking is $c(u)/c(v)$, since unmarked vectors
reduce into $A,A^{[Q]}$ respectively.
Thus the list has the asserted weight. Projectively this is the product
of two Veronese systems followed by the Segre embedding,
as $a<b<Qa$. It embeds $X_B$ since all the minor ratios on
any relevant chart are recovered by replacing a single
factor. The image is closed by projectivity. Denote the
corresponding very ample line by $\mathcal M_B$.

\begin{enumerate}
\item On a reduced closed subvariety of $X_B$, any function
regular up to roots in local markings, with positive weight
multiple $t$, has a $p$-power represented by a homogeneous
polynomial in~\eqref{eq:markedpl} of the corresponding degree:
divide by the $t$-th power of a nonvanishing coordinate.
The ratios are independent of the marking. After a common
$p$-power they are regular on finitely many covering charts,
so they glue to a section of $\mathcal M_B^{tp^h}$ on the
subvariety by reducedness. After increasing $h$ it extends to
the projective space of the embedding. Use
\cite[Lemma 16.1(4), tag 0B5T, p.~42]{COH} for $H^1$ of
the coherent homogeneous ideal sheaf there twisted by
$\mathcal O(tp^h)$, over the field $k$, and
\cite[Lemma 8.1, tag 01XT, p.~16]{COH} to express the resulting
section by a polynomial.
\item Regularity up to roots can be checked on finite closed
covers of reduced schemes of finite type. On an affine with
two members defined by $I,I'$, lift the two regular powers
with a common exponent to the ring. Their difference is in
$\sqrt{I+I'}$. A further $p$-power puts it in $I+I'$, and
subtracting the part in $I$ from the first lift gives a
common lift. Induct on the number of pieces and use
reducedness to glue on affine overlaps. This also applies
to sections in local trivializations.
\end{enumerate}
\subsection{Separating the arithmetic orbits}\label{sub:generic30-4}

\sectionopening{In this subsection, we use the separation property of
Theorem~\ref{th:latticepair} to extend the coordinates in~\eqref{eq:markedpl}
to invariant forms.}

\begin{prop}\label{prop:markedorbits}
There is a reduced projective variety $X^0$ with geometric
points the arithmetic orbits of short lattice pairs. Each
piece $X_B$ maps injectively onto a closed subset by
coordinates regular up to roots, with inverse regular up to
roots. There is a basis of affine opens about each point
on which, for a fixed lift $z_0$ of the point, each orbit admits a unique
representative $z$ with $J(z)\subset J(z_0)$. On such an open
the representative varies regularly up to roots on each of
the pieces through the lift.
\end{prop}
\begin{proof}
Suppose $C\in J(z)$ and $C'\in J(\delta z)$ with $C,C'\in\mathcal N(B)$. Then
$B,C',\delta C,\delta B$
are successive neighbours, so $p^3B\subset\delta B$ and
$\delta=1$ by~\eqref{eq:4deep}. This also proves freeness
on each piece and on the set of rational lattices.

Let $B\in\mathcal J\subset\mathcal N(B)$ and start with
a form of positive weight on $X_B$ regular up to roots that vanishes on all
intersections $X_B\cap X_C$ for $C\notin\mathcal J$. Extend it by zero on
these $X_C$. Add the remaining pieces indexed by $\mathcal J$
one at a time. On a new piece the prescribed values on
the union of its intersections with earlier pieces are
consistent and regular up to roots, since only finitely
many meet it and the changes of marking have this regularity.
Use the preceding extension argument on that piece, taking
the same power of all earlier values. The resulting function
is zero unless $J(z)\subset\mathcal J$. Sum over arithmetic
translates of this function. On each piece only finitely
many translates can contribute, since the action is free on lattices and at
most $|\mathcal J|$ elements send a given lattice into $\mathcal J$.
At any point at most one term is nonzero by the neighbour
argument. On $X_B$ only the identity term can contribute.

Choose one $B$ from each orbit of nonempty pieces, a finite
list by the level bounds. For $\mathcal J=\mathcal N(B)$
apply this construction to all of~\eqref{eq:markedpl}.
For each $\mathcal J$ as above also apply it to a list
of homogeneous equations on $X_B$ (existing by closedness) cutting out the union
of its intersections with outside pieces.
Make all its degrees equal to a sufficiently large $p$-power
by multiplying each equation by all monomials of the remaining
degree, which does not change the common zero set. Finally
equalize all assigned degrees by taking $p$-powers. We get
one finite list of $\Gamma'$-invariant coordinates with the
same power of the weight, having no common zero.

At $z_0\in X_B$ select a nonzero coordinate from the
second list with $\mathcal J=J(z_0)$, first translating
$B$ to its chosen orbit representative if necessary.
Nonvanishing at $z$ implies $J(\delta z)\subset J(z_0)$
for some translate, unique by the
neighbour argument. In particular two equal projective
vectors give representatives on a common piece. On any
piece the first list for its orbit representative recovers
\eqref{eq:markedpl} up to powers, so the points coincide.
After one more common $p$-power if needed, the projective
coordinates are regular on each of the finitely many
representative pieces, by taking ratios in local markings.

Each image is closed and the inverse on its reduction is
regular up to roots by the one-factor replacements.
The reduced union of the images is the required $X^0$.
The nonvanishing open just constructed and smaller projective
basic opens give the final assertions: any representative
on a piece indexed by a member of $J(z_0)$ must equal
the selected one by the same three-step neighbour argument.
\end{proof}

\subsection{Simultaneous bases and a finite root extension}\label{sub:generic30-5}

\sectionopening{In this subsection, we choose bases simultaneously on the
pieces of Proposition~\ref{prop:markedorbits} after adjoining finitely many
roots.}

\begin{lemma}\label{lem:markedsheet}
After shrinking such a basic open $U$ about its centre
there exists a reduced affine algebra $B_U$ finite over
$\OO(U)$ inside its perfection, carrying a display of the
selected representatives. For any display on a finite type
test with values in $U$, its map on reduced points to
$\Spec B_U$ is regular up to roots. The coordinates of this
map may be lifted to the original test after a finite free
extension with a basis containing $1$, with relations
satisfied modulo the nilradical.
\end{lemma}
\begin{proof}
Let $z_0$ be the chosen representative at the centre of $U$.
The pieces indexed by $J(z_0)$ form a finite closed cover of $U$, each
containing the centre.
On each choose local bases of $L,H$ as in the minor charts,
regular up to roots. Choose one ambient
$B_*=p^{-b}\Lambda_k$ and $h\ge1$ such that
$p^hB_*\subset L\subset H\subset B_*$ throughout the open.
In the ambient coordinates the first $h+1$ digits suffice
for a basis, since changing later digits changes columns
by elements of $p$ times the lattice.

Induct on the closed cover to choose these digits
simultaneously. On the intersection with the next piece
complete the earlier digits by zeros and compute the
integral invertible change from the new local basis to
that basis. The first $h+1$ digits of the change are regular
up to roots there by the fixed valuation calculation. Extend
them to the new affine piece by lifting their regular powers
from the reduced intersection and taking the roots. Complete
the change by zeros and shrink through the centre to ensure
invertibility. After this change the ambient digits agree
on the intersection and glue up to roots by the finite
closed cover argument. All shrinkings can be taken to be
smaller projective basic opens through the centre. Do this
for both bases.

Adjoin the finitely many digits to $\OO(U)$ in its perfection.
Finitely many further root adjunctions recover all digits of
both Witt matrices: for the ratio of two rational bases clear a common
denominator and form the adjugate of the first matrix
times the second. If the ratio is integral on all geometric
points and the first determinant has valuation $v$, the first
$v$ digits of the product and determinant vanish by reducedness.
Division by $p^v$ requires $p^v$-th roots of all subsequent digits,
supplied by adjoining roots of finitely many algebra generators
since $k$ is perfect. Inversion of the remaining determinant
unit needs no further roots.

For the inclusions of $L,\Sigma L$
in $H$, select $N-j$ independent columns of the two inclusion
matrices on reduction at the centre, completing each by
coordinate columns. Shrink so these choices work throughout.
This gives the marked bases and hence the display by
Lemma~\ref{lem:pairinterval}, with the two fixed inverse
twists absorbed in the same way. All denominators are bounded.
The resulting reduced ring is $B_U$, finite by the monic
root relations and with the same geometric points as $U$.

For any test as stated, the projective coordinates on the
reduction are regular up to roots, by the closed incidence
cover for that test and the same gluing argument. The same
holds for the coordinates of $B_U$ by its construction.
For finitely many generators lift their regular powers from
the reduction and adjoin roots of the lifts by monic equations.
This gives a finite free algebra on the monomials of bounded
exponents, including $1$. On geometric points the roots are
unique, so the relations hold modulo the nilradical.
\end{proof}

\section{The formal quotient of displays}
\label{sec:formaldisplay}

\sectionopening{In this section, we construct the local rings of the quotient
and identify its line of top differential forms, starting from the
representatives of Section~\ref{sec:marked}.}

The two off-diagonal blocks, the finite root extensions and the invariant
coordinates follow the construction of \textit{constantterm} \cite{CT}. We give the
descent argument over test algebras and show that the ideal generated by the
first $c$ equations defines the topology of the formal scheme.

\begin{theorem}\label{th:formaldisp}
On the space of Section~\ref{sec:marked} there is a
Noetherian formal scheme $\mathfrak X$ with ideal of
definition $J$ and an invertible sheaf $\mathcal L$.
\begin{enumerate}
\item Its functions and sections of $\mathcal L^n$ are
the scalar invariants and forms of degree $n$, respectively,
on displays over the indicated opens. An ideal of scalar
invariants may be imposed by requiring all its values to
be zero. Locally this gives the corresponding quotient of
the ring of invariants.
\item At every closed point the completed local ring is
$k[[t_1,\ldots,t_d]]$. The line $\mathcal L$ is identified
there with the line of top continuous differentials by
taking determinants of variations.
\item The schemes $Z_s$ defined by $J^s$ for $s\ge1$ are
of finite type over $k$. For a local generator $u$ of the degree-one line, the
ideal $J$ has generators $T_i$, $0\le i<c$, whose values
agree with $F_i/u^{k_i}$ modulo predecessors. In particular
its evaluation on each test is the ideal of the first $c$
functions of Theorem~\ref{th:flageq}.
\end{enumerate}
\end{theorem}

Here a test is a finite type $k$-algebra. By
\cite[Theorem 34.1, tag 00FV, p.~68]{CA} its closed
points have field $k$, and testing on them detects the
nilradical. For completion of Noetherian rings at finitely
generated ideals we use
\cite[Lemmas 97.1(2)--(3), 97.3--5, tags
00MA, 00MC, 031C, 05GH, pp.~226--227]{CA}.

The completion
is Noetherian, has the same quotients by powers, and is
exact on finite modules where it agrees with tensor product.
Thus finite modules over a complete Noetherian ring are
complete and separated, and their submodules are closed.
We use faithful flatness at the maximal ideal of a local
ring. These assertions are applied to Noetherian rings,
Noetherianity being sometimes first deduced by a finite free extension. Tests on
arbitrary complete rings will instead be made level by level.

\subsection{Gauge coordinates on test algebras}\label{sub:generic31-1}

\sectionopening{In this subsection, we describe deformations of the
representatives in Lemma~\ref{lem:markedsheet} by explicit changes of basis.}

Fix a basic open $U$ with its chosen representatives and
reduced algebra $B=B_U$ from Lemma~\ref{lem:markedsheet}.
Write
\[
 B=k[y_1,\ldots,y_h]/J_B,\qquad P=k[y_1,\ldots,y_h,t_1,\ldots,t_d],
 \qquad I=(J_B,t),\qquad A=\widehat P_I .
\]
A nearby point on a test $S$ means a map $a:P\to S$
carrying $I$ into nilpotents, equivalently a continuous
map $A\to S$ for the discrete topology on $S$.
Lift all digits of the two Witt matrices on $B$ to
polynomials in $y$. They give invertible matrices at any
nearby point, since their first determinants are units
modulo a nilpotent ideal. Use the given $g_s$ at closed
points, lifting the digits for a common denominator as
well.

The $d$ variables $t$ are divided into two blocks,
one for each $l$, with first indices in $C_{\bar l}$ and second indices in
$C_l$. Write $w[t]$ for left multiplication of the
respective Witt matrices by $1+X_l(t)$, with just
those entries of $X_l$ given by the indicated first
digits and all higher digits zero. The display of $a$
uses these shifted matrices.

\begin{lemma}\label{lem:shift}
Suppose two pairs of Witt matrices over $S$ agree modulo a nilpotent
ideal $\mathfrak a$. Then the second is $h(w[t])$ for
the first $w$, a unique gauge $h$ equal to one modulo
$\mathfrak a$, and a unique $t\in\mathfrak a^{\times d}$.
\end{lemma}
\begin{proof}
For $\mathfrak a^2=0$ the kernel of reduction of Witt
vectors has square zero, since every product digit contains
a factor from each input. The twisted factors $\Phi_l(h_l)$
are one because even in a divided block $q_l/p\ge p$.
Multiply each second matrix on the right by the inverse
of the corresponding first. The forbidden block of the
reduction to first digits determines $t$, and removal
of the shift leaves exactly a gauge. Induct modulo
successive powers of $\mathfrak a$. Lift the last gauge
preserving the forbidden zeros and lift the shift arbitrarily.
Remove the lifted gauge. At the next step the difference
from the reference shifted by the lifted parameters is
square zero. The forbidden residue block of
$(1+X_l(t'))(1+X_l(t))^{-1}$ is the difference of the
parameters in that block. Thus the same computation
determines the next shift uniquely, and any remaining
higher digits are absorbed in the new gauge.
\end{proof}

Call two nearby points equivalent if their displays are
related by a gauge. At each closed point they give the
same chosen representative, hence the same $y$-coordinates
and the same matrices $g_s$. The first gauge component is
then one there, and the second is one by the equation
on the second Witt matrix. By Lemma~\ref{lem:shift}
for each $h$-tuple $v$ of nilpotents there is a unique
equivalent point $a\star v$ with first coordinates
$a(y)+v$: apply the lemma with the reference at
these new coordinates and with the ideal of nilpotents
of $S$. The operation is natural and satisfies
\[
                   (a\star v)\star v'=a\star(v+v').
\]
The gauge is unique and equivalence with equal first
coordinates forces equality.

Every display over $U$ is locally represented by a nearby
point up to gauge and $\Gamma'$, after finite free extensions
with a basis containing $1$. First lift the $B$-coordinates
as in Lemma~\ref{lem:markedsheet}. For the two families of
geometric pairs choose a translate matching them at a point.
Remove the finitely many closed incidence loci absent at this point, so that
the sets $J(z)$ for each family lie in the corresponding sets at the
chosen point. The neighbour argument in Proposition~\ref{prop:markedorbits}
then forces that same translate at every point of the
smaller open: after applying the chosen translate,
the two families are equivalent at every point, with sets $J(z)$
contained in $\mathcal N(B)$ for a common lattice $B$ at the centre, so the only
possible translation is the identity.

Compute the first gauge component on the reduction by the
ratio of the $g$'s, after a further finite root extension
by the fixed determinant calculation of
Lemma~\ref{lem:markedsheet}; the second matrix equation
then gives the other component. The identities hold on
the reduction by testing on closed points. Lift both gauges
over the test with the required residue zeros, then use
Lemma~\ref{lem:shift}. Here each adjunction by monic
$p$-power equations realizes the indicated root extension
on the reduction. Principal shrinkings there can be made
downstairs, by taking a power of the defining function.

Consequently the degree-zero forms on $U$ are exactly
\[
        \mathcal R=\{f\in A:f(a\star v)=f(a)
                                 \text{ on all nearby tests}\}.
\]
In one direction evaluate on $P/I^s$ for all $s$ and
use naturality. Conversely evaluate an invariant after
the local presentations. Two choices on a common test
are equivalent by the uniqueness of the translation at
closed points and the description of equivalence above.
This also holds for the tensor square of a finite free
extension over the test. In a free basis containing $1$,
the equality $b\otimes1=1\otimes b$ kills all coefficients
except that at $1$, so the answer descends, and ordinary
gluing on principal opens finishes the construction.
The same argument works with the prescribed gauge factor
for any weight, since the correcting gauge is unique.

\subsection{A bound independent of the nilpotency of the test}\label{sub:generic31-2}

\sectionopening{In this subsection, we bound the power of Frobenius needed to
identify equivalent maps from the reduced algebra of
Lemma~\ref{lem:markedsheet}.}

\begin{lemma}\label{lem:diagbound}
There is a $p$-power $q_*$ for which equivalent maps
$a,b:B\to S$ on any test satisfy
\begin{equation}\label{eq:powdiag}
           (a(v)-b(v))^{q_*}=0\qquad(v\in B).
\end{equation}
Here they are regarded as nearby points with $I$ zero.
\end{lemma}
\begin{proof}
Let $G$ be the Witt matrix on $B$ with $G_s=p^n g_s$
for a common $n$. Set
\[
    M=VD'UD,\qquad M'=D'U^{-1}DV^{-1}.
\]
Then $MM'=p^2 1$, $M(hw)\Sigma(h_0)=h_0 M(w)$ for a
gauge (first in the universal domain after
inverting $p$, then by specialization), and $p\Sigma G=GM$ by reducedness. For the gauge
from $a$ to $b$ put $Z'=G_a-G_b h_0$. The digits of $Z'$
vanish on the reduction and
\[
          p\Sigma Z'=Z'M_a,\qquad
          p^2 Z'=p(\Sigma Z') M'_a.
\]

Let $s\ge0$ be least such that digitwise
$p^s$-powers kill $Z'$; it exists since the nilradical of
$S$ is nilpotent. If $s\ge3$, apply digitwise $p^{s-3}$-power
to the second identity. The right side vanishes since
$f\ge4$, and~\eqref{eq:wittops} then forces all digit
$p^{s-1}$-powers zero. Hence $s\le2$, uniformly in the test.
This uses the equation on $B$ before pullback, not on
an arbitrary lift of the $g_s$ on a nonreduced test.

In $B\otimes_k B$ use the two universal maps $a,b$ and put
$C=\operatorname{adj}(G_b)G_a$. Let $J_*$ be generated by
the $p^2$-powers of all its digits of index $<nN$ and of its
digit of index $nN$ in the block indexed by $C_1\times C_0$.
Only the block positions come from the reduction
condition on a gauge; no gauge on $B\otimes_k B$ is chosen.
After pullback along a pair of equivalent tests the gauge
$h_0$ preserves $C_0$ on reduction, and $C$ and
$(\det G_b)h_0$ agree after raising the digits to $p^2$-powers.
Thus all generators vanish on the pair, since $\det G_b$
starts at digit $nN$ with a unit
there and the filtration by vanishing initial digits is
multiplicative. For the latter check the universal digit
polynomials over a perfect field containing the fraction
field of the polynomial ring in the allowed variables and use
the valuation there. Conversely at any geometric zero of
$J_*$ the matrix $G_b^{-1}G_a$ is integral invertible with
reduction preserving $C_0$, so the first lattices agree;
so do the second ones, since the change of the bases
$\Sigma(g)D^{-1}$ is $D\Sigma(G_b^{-1}G_a)D^{-1}$,
integral invertible. The chosen representatives identify a
single geometric point of $B$ by Proposition~\ref{prop:markedorbits}
and Lemma~\ref{lem:markedsheet}. Therefore all diagonal
differences belong to $\sqrt{J_*}$. A common $p$-power
puts them in $J_*$ by Noetherianity, as required.
\end{proof}

\subsection{Construction of invariant coordinates}\label{sub:generic31-3}

\sectionopening{In this subsection, we lift powers of the reduced coordinates
to invariants using the uniform bound of Lemma~\ref{lem:diagbound}.}

Displace the universal point of $B$ by the formal variables
$v=(v_1,\ldots,v_h)$. Applying $\star$ over the successive
truncations gives a homomorphism
\[
 \theta:A\longrightarrow C=B[[v]],\qquad
 \theta(y_i)=\bar y_i+v_i,\quad \bar y_i=y_i\bmod J_B.
\]
For $K=\theta(I)C$ we have
\begin{equation}\label{eq:starfinite}
                     (v)^m\subset K\subset(v)
\end{equation}
for some $m$. Indeed modulo $K+(v)^i$ both the base
and the displaced points factor through $B$, so
$v_j^{q_*}=0$ there by~\eqref{eq:powdiag}. The ideal $K$
is closed by completeness. Thus finitely many monomials
in the $v_j$ span $C/K$ over the image of $P$, since
$\bar y_j=\theta(y_j)-v_j$. They generate $C$ as an
$A$-module: correct the coefficients modulo
$K^{i+1}$ at each step by elements of $I^i A$, using
$K^i=\theta(I^i)C$, and pass to the limit.

On $C\otimes_A C$ the two base $B$-points are equivalent
modulo every $I^i$, since the two displaced points agree
and the displacements are nilpotent there. These quotients
are tests since $C$ is finite over $A$ and $A/I^i A=P/I^i$.
Equation~\eqref{eq:powdiag} applies, and gives the same
equality of powers for the displacement coordinates by
subtraction. Series truncate on each quotient by
\eqref{eq:starfinite}, so separation gives
\[
          v'^{\,q_*}\otimes 1=1\otimes v'^{\,q_*}
                          \qquad(v'\in C).
\]
Apply the power descent argument of
Section~\ref{sec:flaglength} to $\theta(A)\subset C$.
The module argument there uses only finiteness
and this equality in the tensor product, both unchanged
upon replacing $A$ by its image. Hence there are a common
$p$-power $q$ and $g_i\in A$ with $\theta(g_i)=\bar y_i^q$.

For $a$ over $S$ write
$J_a=a(I)S$. For an $h$-tuple $b$ differing coordinatewise
from $a(y)^{[q]}$ by nilpotents use the free algebra
\[
                 S_b=S[Y_1,\ldots,Y_h]/(Y_i^q-b_i)_i .
\]
The tuple $Y-a(y)$ consists of nilpotents. Define $T_a(b)_i$
as the coefficient of $1$ in the monomial basis of exponents
less than $q$ of
\[
                       g_i\big(a\star(Y-a(y))\big).
\]
Before substitution the series $g_i(a\star v)-a(y_i)^q$
has coefficients in $J_a$ by the defining equation for
$\theta(g_i)$, so $T_a(b)\equiv a(y)^{[q]}\pmod {J_a}$.

If $b\equiv b'\pmod H$ for an ideal $H$ of $S$, then
\[
                  T_a(b)\equiv T_a(b')\pmod {J_a H}:
\]
take a common finite truncation for the two nilpotent
substitutions. Reduction to the monomial basis uses polynomials
in $b$ applied to the same coefficients. As $J_a$ is nilpotent, iteration gives a
unique fixed point, natural in the test. Equivalent points have the same operator, because
the displacement to first coordinates $Y$ gives identical
points and the domain of $b$ depends only on the reduction.
Consequently the components of the fixed point give
\begin{equation}\label{eq:rhoinv}
             \rho_i\in\mathcal R,\qquad
             \rho_i\bmod IA=\bar y_i^q .
\end{equation}
\subsection{A finite free algebra and the completed charts}\label{sub:generic31-4}

\sectionopening{In this subsection, we use the functions in~\eqref{eq:rhoinv}
to compute the completed local rings of Theorem~\ref{th:formaldisp}.}

Write $\mathfrak n=\mathcal R\cap IA$. There is a surjection
\begin{equation}\label{eq:freeaux}
      \Phi:A\longrightarrow
      E=\mathcal R[Y_1,\ldots,Y_h]/(Y_i^q-\rho_i)_i,
        \qquad y_i\longmapsto Y_i,\qquad \Phi|_{\mathcal R}=\mathrm{id}.
\end{equation}
For each nearby test displace to first coordinates $Y$ in
the free extension using the values of the $\rho_i$.
This is possible by~\eqref{eq:rhoinv}. For any element of
$A$ the coefficients of its value after displacement, in
the monomial basis, are natural invariants, hence
belong to $\mathcal R$. Evaluation over all $P/I^s$ proves
that they give a homomorphism with the stated images and
thus a surjection.

We have
\[
                  \sqrt{\Phi(I)E}=\sqrt{\mathfrak n E}:
\]
indeed $\mathfrak n E\subset\Phi(I)E$. For $g\in I$,
$\Phi(g)^q$ belongs to $\mathcal R$ and is zero at every
point of $B$ by setting $Y=y$ there. Hence it belongs
to $\mathfrak n$ by reducedness.

As a quotient of $A$, $E$ is Noetherian and complete for
$\Phi(I)E$, hence also for $\mathfrak n E$. Since $E$ is
finite free over $\mathcal R$ in a basis containing $1$,
contraction of extended ideals shows that $\mathcal R$ is
Noetherian. The projection to the coefficient at $1$ gives
completeness and separation for $\mathfrak n$. Moreover
$\mathcal R/\mathfrak n^s$ is of finite type:
$E/\mathfrak n^s E$ is a quotient of some $P/I^m$ and
finite free over this subring. Take the $k$-subalgebra
generated by the multiplication table coefficients and
those of a finite list of algebra generators of the larger
ring in the free basis. The span of the basis over this
subalgebra contains the entire larger ring, so comparing
coefficients at $1$ proves the assertion.

Every map $\mathcal R\to S$ carrying $\mathfrak n$
into nilpotents is realized after the extension by $E$
by composing with $\Phi$, since a power of $I$ then maps
to zero. Any two nearby points agreeing on $\mathcal R$ are
equivalent: over this common extension they both
displace to the same point by the definition of $\Phi$.
Their original first coordinates differ by nilpotents
by~\eqref{eq:rhoinv}. Moving one to the first coordinates
of the other already gives equality over $S$, by the
injectivity of the free extension.

In fact one has a relative presentation of the whole ring
\begin{equation}\label{eq:relativefree}
 A\simeq\widehat{\mathcal R[Y]}_{\;(\mathfrak n,\,Y_i^q-\rho_i)_i}
   \simeq \mathcal R[[v_1,\ldots,v_h]][Y]/(Y_i^q-\rho_i-v_i)_i,
 \qquad y_i\leftrightarrow Y_i .
\end{equation}
For the second identification use the free monomial basis
over $\mathcal R[v]$ before completing in $(\mathfrak n,v)$.
Write $D_*$ for the last ring. There is a continuous map
$D_*\to A$ sending $Y_i\mapsto y_i$ by~\eqref{eq:rhoinv}.
Conversely set $D_m=D_*/(\mathfrak n,v)^m$, a test by
the finite type assertion. On $D_m\otimes_{\mathcal R} E$
use the nearby map via $\Phi$ with first coordinates $Y'$
from $E$ and move them to $Y$, possible since
$(Y_i-Y_i')^q=v_i$ is nilpotent. On the tensor square over
$D_m$ the two original maps agree on $\mathcal R$, hence
are equivalent, so the two displaced maps coincide.
The free basis argument descends the homomorphism from
$A$ to $D_m$, where it still kills a power of $I$. Passing
to the limit gives a continuous map $A\to D_*$ preserving
$\mathcal R$ and sending $y_i$ to $Y_i$. Its composition
on $D_*$ is the identity by density of $\mathcal R[Y]$.
On each $P/I^s$ the other composition and the original
map are nearby points with the same values on $\mathcal R$
and the same first coordinates, hence equal,
proving~\eqref{eq:relativefree}.

Since $\mathcal R$ is complete for $\mathfrak n$, every
maximal ideal contains $\mathfrak n$ by the geometric series.
Moreover $\mathcal R/\mathfrak n\subset B$ contains $B^q$
by~\eqref{eq:rhoinv} and perfection of $k$. Its spectrum and
that of $\OO(U)$ are both homeomorphic to $\Spec B$ under
the respective power inclusions: a prime has the unique
lift consisting of elements whose corresponding power lies
in the prime, and basic opens correspond by the same test.
At a maximal ideal $\mathfrak m$ of $\mathcal R$ write
$\lambda$ for the corresponding tuple of $y$-coordinates.
Completing~\eqref{eq:relativefree} at that point gives
$k[[y-\lambda,t]]$ on the left and
$\widehat{\mathcal R_{\mathfrak m}}[[Y-\lambda]]$ on the right,
since the two initial completions of polynomial rings leave
the quotients by all powers of these maximal ideals unchanged.
Setting $y=Y=\lambda$ gives
\begin{equation}\label{eq:formalcoords}
            \widehat{\mathcal R_{\mathfrak m}}
                    \simeq k[[t_1,\ldots,t_d]]
\end{equation}
by evaluation on the shifted display with constant $y$.

\subsection{Gluing and the line of forms}\label{sub:generic31-5}

\sectionopening{In this subsection, we identify the transition functions of
the line of forms by computing the Jacobian in the coordinates
of~\eqref{eq:formalcoords}.}

Let $H$ be any ideal of $\mathcal R$. On tests where it
evaluates to zero the scalar invariants are $\mathcal R/H$:
realize $\mathcal R/(H+\mathfrak n^s)$ for each $s$
by the free extension above. On the tensor square the two
realizations are equivalent and the value descends by the
basis calculation. Any nearby test with the same conditions
and with $\mathfrak n^s$ zero can be compared by the same
extension, so the descended value is universal. The values
are compatible as $s$ varies, and completeness of the finite
module gives the assertion.

The same proof with $b\in\mathcal R$
required to be a unit uses
$(\mathcal R/(H+\mathfrak n^s))_b$ at the finite levels.
This proves ordinary localization there. In all these
equalizers the tensor product is taken with its full ring
structure (in $k[a]/a^p$ the two images of $a$
in the tensor square over $k$ agree on its reduction, but
not in the tensor square itself).

The scalar invariants form a sheaf on $X^0$, since on each
test the inverse images of the opens are open by
Section~\ref{sec:marked}, and values glue on principal opens
of the test. The ideal of functions vanishing on all reduced
tests is intrinsic, and equals $\mathfrak n$ on this
chart, by the universal $B$-point and evaluation at closed
points. On a basic open it is its extension to the completed
localization, since its localized quotient is reduced.
Thus also the powers agree on overlaps. The basic open
calculation glues the affine schemes of $\mathcal R/\mathfrak n^s$
on a finite cover, for all $s$, by the intrinsic description
of their sections. This gives a Noetherian formal scheme.

For scalar invariants $f_1,\ldots,f_d$ take the determinant
of their variations under $w\mapsto w[\epsilon v]$ with
$\epsilon^2=0$ in a fixed ordering of the two blocks.
The variations are linear by evaluating first on universal
square-zero variables. A gauge carries the residue variation
on side $l$ to its product on the left by the quotient
block and on the right by the inverse subspace block:
conjugate the infinitesimal shift by $h_l$ and
remove the remaining terms by the square-zero computation
of Lemma~\ref{lem:shift}. The determinant of the resulting
parameter change on the two blocks together is
\[
       b_0^j a_0^{-(N-j)} b_1^{N-j}a_1^{-j}=\kappa^{-1}.
\]

Hence the variation determinant of the functions changes
by $\kappa$; it is invariant under $\Gamma'$, which leaves
the two Witt matrices unchanged. Choose functions in $\mathcal R$
mapping to the $t_i$ modulo the square of the maximal ideal
in~\eqref{eq:formalcoords}. Their determinant is a unit near
the centre, since it is nonzero there and its nonvanishing
is open on $B$ by evaluation on the universal display.
Call this local generator of the degree-one line $u$. Division by $u^n$ identifies
degree-$n$ forms with scalar invariants locally, and the
ratios of local generators give the transition functions for the
line $\mathcal L$.

In~\eqref{eq:formalcoords} these variations are ordinary
partial derivatives: applying the infinitesimal
shift to $w_*[t]$ and using $w_*[t+\epsilon v]$ differ only
by a left factor with residue one reducing to one modulo
$\epsilon$. The block products vanish, and the higher Witt
carries are absorbed by that gauge, whose twisted factors
are one. This works modulo every power of the parameter
ideal and gives the assertion on series. The local generator associated with
$f_1,\ldots,f_d$ thus corresponds to
$df_1\wedge\cdots\wedge df_d$ in the completed ring.
The chain rule gives compatibility for all such generators.

By Theorem~\ref{th:flageq}(1) we can choose $T_i\in\mathcal R$
successively for $0\le i<c$: on the quotient by the
ideal of predecessors the ratio $F_i/u^{k_i}$ is invariant,
hence descends by the ideal calculation. Lift it to $T_i$.
Inductively the evaluation ideal of these functions on any
test is that of the corresponding $F_i$, by applying the
description to the quotient of that test by the preceding
values. Thus each initial ideal is intrinsic: a scalar vanishing on all tests killing that ideal lies in it
by the ideal calculation. For another local generator
$u'=a u$ the transition satisfies $T_i'=a^{-k_i} T_i$
modulo predecessors. Put $J=(T_0,\ldots,T_{c-1})$.
We have $J\subset\mathfrak n$ by shortness on points.

\subsection{The radical of the ideal of shortness}\label{sub:generic31-6}

\sectionopening{In this subsection, we show that the first equations of
Theorem~\ref{th:flageq} define the required adic topology.}

\begin{proof}[Completion of the proof of Theorem~\ref{th:formaldisp}]
We must show $\sqrt J=\mathfrak n$ (equality of
closed point sets does not suffice in an adic ring).
At a closed point as in~\eqref{eq:formalcoords} take any
prime $\mathfrak p$ containing the extended $J$ and let
\[
         S=k[[t_1,\ldots,t_d]]/\mathfrak p,\qquad
         \Omega=\overline{\operatorname{Frac}(S)} .
\]
Denote the maximal ideal of $S$ by $\mathfrak m_S$.
Let $(w_*,g_*)$ be the special display of the chosen
representative. For the shifted pair $w=w_*[t]$ the first $c$
functions vanish over $S$ by the description of their ideal
over every quotient by a power of $\mathfrak m_S$.
Thus all returns~\eqref{eq:returns} vanish over $S$ by
passing to $\Omega$.

Choose $n\ge0$ with $p^n g_*$ integral. Over $W(S)$ start
with $X_0=p^{n+1}g_*$ and iterate
\begin{equation}\label{eq:raditerate}
             X_{i+1}=\Sigma(X_i)D^{-1}U^{-1}DV^{-1}.
\end{equation}
Every division is allowed: write $T_j=T^{[Q^j]}$ as
in~\eqref{eq:returns}. We have $\overline X_0=0$, and
inductively each $\overline X_i$ is a sum of terms
$Z_j P_0 T_j\cdots T_0$. Hence $\overline X_i P_0=0$,
permitting the twisted division in the marked columns.
In $\Sigma(X_i)D^{-1}$ the remaining columns on reduction
are the $Q$-powers of the old ones, the marked ones an
arbitrary $ZP_0$. Right multiplication by $T_0$ gives
the induction.

All iterates specialize to $X_0$ by
\eqref{eq:gdisplay}. If two arguments agree in all digits
modulo $\mathfrak m_S^a$, their images agree in all
digits modulo $\mathfrak m_S^{aQ/p}$, by the formula
deleting the first digit of a marked column and raising
the rest to $Q/p$. As $Q/p>1$, completeness gives
a digitwise limit $X_\infty$ with special value $X_0$ and
\[
                  p\Sigma X_\infty=X_\infty VD'UD.
\]

For $\Delta=\det X_\infty$ we may cancel in $W(\Omega)$
to get $\Sigma\Delta=(\det V\det U)\Delta$. Its special
valuation is $b=(n+1)N$. For a digit $i<b$ with all earlier
digits zero the equation reads
\[
            x^Q=(\det\bar V\det\bar U)^{p^i}x
\]
after extracting $p^i$-th roots over the perfect field.
Since $x\in\mathfrak m_S$, the factor after subtraction
and removal of $x$ is a unit, so $x=0$. Digit $b$ is a
unit by its special value. Consequently
$g=p^{-(n+1)}X_\infty$ over $W(\Omega)[1/p]$ has determinant
of valuation zero and satisfies~\eqref{eq:gdisplay}.

This generic display is on the chart of the chosen
representatives. By Lemma~\ref{lem:pairinterval} the generic pair admits a rational
lattice $B$ satisfying~\eqref{eq:pairinterval}. Every such $B$ also satisfies
these inclusions for the special pair: the inclusions are given by
vanishing of finitely many initial digits, and after
clearing bounded denominators all digits of bases and
inverses belong to a fixed
$S^{1/p^h}\subset\Omega$ for some $h$, by
the determinant calculation and the adjugate and division
argument of Lemma~\ref{lem:markedsheet}.
These local rings have residue field $k$. For each such $B$ the ranks defining
the subspaces $A,E$ stay the same at specialization by
the two levels. Minor charts chosen at the special point
therefore have unit denominators. The projective coordinates,
being regular up to roots on that piece, specialize in the
union of these root rings. Thus nonvanishing at the special
point persists and the generic pair belongs to $U$. Its set of rational
lattices is contained in that of the centre of $U$, since this holds for the
special pair. Uniqueness in
Proposition~\ref{prop:markedorbits} identifies it with the
chosen representative.

The resulting map $B\to\Omega$ factors through some
$S^{1/p^h}$, increasing $h$ if necessary, since the finitely
many generators have powers given by chart functions with
unit denominators. Its display and our display are
gauge-equivalent over a further such ring: the first
gauge is the appropriate ratio of the two $g$'s. Over $\Omega$
it is integral invertible with the required residue block.

After fixed powers of $p$ are cleared, adjugates and division
by the fixed determinant valuation put all its digits in
one root stage, since the remaining determinant digit is a
unit at the special point. The second Witt matrix gives
the other component of the gauge. All identities descend
by injection into $W(\Omega)$. The special gauge is the
identity because both special displays are the one chosen
at that point.

Each quotient of the final root ring by a maximal ideal
power is a test, since raising to the indicated power
identifies that ring with $S$ up to the constant-field
twist. On these tests the shifted display, whose rational trivialization is
required only at the closed point, is therefore equivalent
to one pulled back from $B$. Every element of $\mathfrak n$
vanishes on the latter. By separation and injection of
$S$ into the root ring every such element has zero image
in $S$. Thus every prime as above contains the extended
$\mathfrak n$. Contraction by faithful flatness of local
completion, followed by testing at all maximal ideals, gives
$\mathfrak n\subset\sqrt J$. The reverse inclusion holds
because $\mathcal R/\mathfrak n$ embeds in $B$.

Hence powers of $J$ and $\mathfrak n$ are cofinal, and the rings $\mathcal R/J^s$ are of finite type over $k$
and have the stated localizations. They define the schemes
$Z_s$ on the common space and give the same formal scheme
as before. On each test every display locally lies at some
such level since the first $c$ functions vanish on the
reduction. Hence the identifications of functions and of forms
hold on the formal scheme.
\end{proof}

\section{A finite map on the short locus}
\label{sec:finitecut}

\sectionopening{In this section, we construct a finite morphism to projective
space and determine the successive quotients needed for interpolation in
Section~\ref{sec:jets}.}

Write $Z=Z_1$ as in Theorem~\ref{th:formaldisp}, put $Y=Z_{\rm red}$, and
denote restrictions of $\mathcal L$ by subscripts. Each of the last $r+1$
functions in Theorem~\ref{th:flageq} gives a section on a successive closed
subscheme. Together they bound the dimension of the support and imply
regularity of the first $c$ equations.

\begin{theorem}\label{th:finitecut}
There are an integer $b_*>0$ and a finite morphism
\[
              \pi:Z\longrightarrow\mathbf P^r_k,\qquad
              \mathcal L_Z^{b_*}\simeq\pi^*\mathcal O(1)
\]
such that each $\pi_*\mathcal L_Z^u$, $u\in\Z$, is finite
locally free. For $a\ge0$ the sheaf $J^a/J^{a+1}$ on $Z$
has a filtration with factors
\begin{equation}\label{eq:factorcon}
       \mathcal L_Z^{-\sum_{i<c} k_i\alpha_i}
       \qquad (\alpha\in\N^c,\ |\alpha|=a),
\end{equation}
once for each multi-index. The preimages of standard affine
opens of $\mathbf P^r$ and their finite intersections are
affine also on each thickening $Z_s$.
\end{theorem}

\subsection{The reduced space and the preliminary coordinates}\label{sub:generic32-1}

\sectionopening{In this subsection, we compare the reduced formal quotient
with the projective variety of Proposition~\ref{prop:markedorbits} by taking
powers of sections.}

Use the invariant projective coordinates $s_i$ of
Proposition~\ref{prop:markedorbits},
including the final common power taken to make the maps on
pieces regular. Write $D_*$ for their common weight multiple
in~\eqref{eq:markedpl} and $w_0=Q(Q-1)D_*$. By the character
calculation there $\omega^{jQD_*}s_i$ has character
$\kappa^{w_0}$ on geometric markings. Divide it by
$u^{w_0}$ for a local generator $u$ as in Theorem~\ref{th:formaldisp}.
On the reduced chart $B$ carrying the display this function
is regular up to roots.

The ring $A_Y=\mathcal R/\mathfrak n$
of the corresponding chart of $Y$ contains $B^q$ by
\eqref{eq:rhoinv}. We may take one common $p$-power $P$
on finitely many such charts so that the powered coefficients
belong to $A_Y$; transitions agree since $Y$ is reduced.
Thus for $W=w_0P$ the expressions
\[
             S_i=(\omega^{jQD_*}s_i)^P
                       \in H^0(Y,\mathcal L_Y^W)
\]
are sections with no common zero, defining
\begin{equation}\label{eq:psireduced}
       \psi:Y\longrightarrow (X^0)^{[P]},\qquad
       \psi^*\mathcal O(1)=\mathcal L_Y^W ,
\end{equation}
where the superscript raises the coefficients of the
projective equations to power $P$; the equations
hold at geometric points and the local rings used here
are reduced. The inverse image of a basic chart $U^{[P]}$
of the cover of the target is the corresponding affine
chart $\Spec A_Y$ by the description on points. This
suffices since a nonempty locally closed difference in
a finite type scheme over $k$ has a closed point.

The image of the map of its coordinate rings inside $B$
is $\OO(U)^P$, by the projective ratios and perfection of
$k$. Thus
\[
                      \OO(U)^P\subset A_Y\subset B .
\]
The ring $B$ is finite over $\OO(U)^P$, since it is finite
over $\OO(U)$ and the latter is generated over its powers
by bounded monomials in finite algebra generators. Therefore
the intermediate ring is also finite by Noetherianity.
By \cite[Lemma 45.3, tag 01WI, pp.~106--107]{Mor} the
map~\eqref{eq:psireduced} is finite. In particular $Y$ is
proper over $k$ by \cite[Lemmas 45.11, 44.5 and 42.4,
tags 01WN, 01WC, 01W3, pp.~108, 102, 95]{Mor}, applied
to the finite map, projective target and composite.

For sufficiently large $h$ the sheaf
$(\psi_*\mathcal O_Y)(h)$ is generated by finitely many
global sections: view the finite module as a
coherent sheaf on the containing projective space and
twist a fixed surjection from a sum of line bundles
given by \cite[Lemma 16.1(2), tag 0B5T, p.~42]{COH}.
The sections are sections of $\mathcal L_Y^{Wh}$ by
trivialization on the base affine cover. Add all degree
$h$ monomials in the $S_i$. On $S_i\ne0$ the ratios to
$S_i^h$ now include all base ratios $S_j/S_i$ and
module generators for the finite algebra over that affine,
hence generate it; this gives a closed immersion on those
opens. The full image is closed by properness since the
target is separated over $k$
\cite[Lemma 42.7(2), tag 01W6, p.~95]{Mor}. Hence
$\mathcal L_Y^{Wh}$ is very ample for $h\gg0$.

\begin{cor}\label{cor:powersformal}
There is a positive integer $C$ independent of $n>0$ such
that for every $f\in H^0(Y,\mathcal L_Y^n)$, the section
$f^{WC}$ is a homogeneous polynomial of degree $nC$ in
the $S_i$. For each fixed $Z_s$ a further common $p$-power
gives the corresponding assertion for the lifted powers
of the $S_i$ on $Z_s$.
\end{cor}
\begin{proof}
There is a common $p$-power $P'$ with
$A_Y^{P'}\subset\OO(U)^P$ in every chart because
$A_Y\subset B$ and a fixed power of $B$ is in $\OO(U)$.
The assertion holds also after localizing at any function
of the base.

Hence the functions $(f^W/S_i^n)^{P'}$ descend
on the open cover of the target of~\eqref{eq:psireduced},
using uniqueness from the injections of the base rings.
Their transitions give a section of $\mathcal O(nP')$.
Taking a further common $p$-power $P''$ allows extension
to the ambient projective space by the vanishing for its
fixed ideal sheaf in every sufficiently large degree
\cite[Lemmas 16.1(4) and 8.1, pp.~42, 16]{COH}. This
gives $C=P'P''$.

For fixed $s$ the nilradical on $Z_s$ is killed by some
common $p$-power $P_s$ by the finite affine cover. A section
on $Y$ can be lifted to $Z_s$ in local trivializations and then raised to
this power. The powers agree in the trivializations
because their differences before raising were nilpotent.
This operation respects products and polynomial relations
with coefficients raised to $P_s$. Apply it to the first
assertion, using the reduction of a section on $Z_s$;
the power may depend on $s$.
\end{proof}
\subsection{Using the remaining sections}\label{sub:generic32-2}

\sectionopening{In this subsection, we use the last equations of
Theorem~\ref{th:flageq} to bound the dimension and prove regularity of the
first equations.}

\begin{proof}[Proof of Theorem~\ref{th:finitecut}]
Put $Y_c=Y$. For $i=c,\ldots,d$ we have a section
\[
                  e_i\in H^0(Y_i,\mathcal L^{k_i}|_{Y_i})
\]
given in a local trivialization by $F_i/u^{k_i}$, and define
$Y_{i+1}$ as its zero scheme in $Y_i$. To construct $e_i$, start with
the ideal $\mathfrak n$ on each chart and adjoin successively
the earlier equations. When that ideal evaluates to zero,
all the earlier $F_l$ vanish. The transformation rule in
Theorem~\ref{th:flageq} now gives an exact invariant scalar
after division by $u^{k_i}$, so the description of
invariants modulo an ideal in Theorem~\ref{th:formaldisp}
gives the desired section. This works also for nonreduced
intermediate schemes and gives $Y_{d+1}=\varnothing$ by
absence of common geometric zeros.

Choose a sufficiently large common multiple $b$ of $W$
and the $k_i$ for $i\ge c$. Then $\mathcal L_Y^b$ is
very ample, and
\[
                 H^1(Y,\mathcal I_{Y_i/Y}\mathcal L_Y^b)=0
                       \qquad(c\le i\le d).
\]
For the latter choose $b$ divisible also by a fixed very
ample degree and apply \cite[Lemma 16.1(4), p.~42]{COH}
to its powers on the proper $Y$ with the finitely many
coherent ideals. Thus $e_i^{b/k_i}$ extends to a section
$s_i'$ of $\mathcal L_Y^b$ on $Y$. At any point take the
first $i$ with $e_i$ nonzero; hence the $r+1$ extensions have
no common zero.

Enlarge the coordinates of a closed immersion for
$\mathcal L_Y^b$ by these $s'_i$. The result remains a
closed immersion, by the graph of the added ratios on
the old standard opens and properness, so every
nonvanishing open of an $s_i'$ is affine. The map given
by these $r+1$ sections alone to $\mathbf P^r$ is affine
on the standard cover and proper since its target is
separated. It is finite by \cite[Lemmas 42.7(2) and
45.11, pp.~95, 108]{Mor}.

Use the last lifting operation of
Corollary~\ref{cor:powersformal} on $Z=Z_1$ with exponent
$P_1$. The resulting sections of $\mathcal L_Z^{b_*}$,
$b_*=bP_1$, still have no common zero and give $\pi$
with the stated pullback. On $Y$ this map is finite
because the additional coordinatewise power is finite
by bounded monomials on affine charts. The inverse images
of the standard opens and their finite intersections are
affine on $Z$ and each $Z_s$, by
\cite[Lemma 2.3, tag 06AD, p.~4]{MM} for thickenings of
affine schemes. The coordinate rings on $Z$ are finite
over the base by filtering by powers of the nilradical.
Each successive quotient is finite over the finite reduced
algebra. Hence $\pi$ is finite.

\proofstep{Regular sequences}
At a closed point $x$ of $Z$ use coordinates centred at
$\pi(x)$ in a standard affine of $\mathbf P^r$, and lift
their pullbacks to $z_1,\ldots,z_r$ of the completed chart
\eqref{eq:formalcoords}. Then
\[
                  T_0,\ldots,T_{c-1},z_1,\ldots,z_r
\]
generate an ideal of finite colength in $k[[t_1,\ldots,t_d]]$
because the fibre of $\pi$ is finite. We show that this list of $d$
elements is a regular sequence in any order.

For a list $b_i$ consider the exterior cochain complex on
a free module of rank the length of the list, with
differential exterior multiplication by $\sum_i b_i e_i$.
Contraction by each dual basis vector makes multiplication
by $b_i$ zero in cohomology. If the ideal contains a
regular sequence of length $a$ on a module, the complex
with coefficients in that module has zero cohomology below
$a$: for multiplication by the first regular
element the long exact sequence gives surjections from
the preceding cohomology degrees of the quotient module,
and induction applies to the remaining elements there.
In this case the ideal contains large powers of all $t_i$,
a regular sequence by expansion in monomials. Hence by exterior
duality the Koszul chain complex is acyclic in
positive degrees.

Separate off the last element. The full chain complex is
the cone of its multiplication on the shorter one, so
it acts surjectively on the positive homology of the
shorter complex; as it lies in the maximal ideal, these finite modules vanish by Nakayama's
lemma.
Here and below the elementary local lemma follows by
writing a generating column as a matrix with entries in
the maximal ideal times itself, and observing that one
minus the matrix is invertible. The cone sequence also
says that the last element acts injectively on the shorter
quotient in degree zero. Induction gives regularity in any order. These injectivity
statements descend in the corresponding local rings by
faithful flatness of completion.

\proofstep{The graded pieces}
The initial forms of $T_i$ give an isomorphism
\[
            (\mathcal R/J)[X_0,\ldots,X_{c-1}]
                      \longrightarrow\operatorname{gr}_J\mathcal R .
\]
It suffices to check independence in each degree at all
maximal ideals since the modules are finite. For a permutably
regular sequence with ideal $H=H'+(x)$ and last element $x$,
induct on its length, starting with the empty list. The
induction hypothesis gives injectivity of $x$ on every
graded piece for $H'$, hence modulo each positive power of
$H'$. Thus
\[
           (H^{a+1}:x)=H^a,\qquad
           H^{a+1}=(H')^{a+1}+xH^a .
\]
Reduce a homogeneous relation of degree $a$ modulo $x$.
Induction in the quotient by $x$ puts the coefficients of
terms free of $x$ in $H$. Subtract these terms, then divide
by $x$ using the colon equality. Induction on degree, starting
with the definition in degree zero, proves independence.

The triangular changes of generators in
Theorem~\ref{th:formaldisp} now give~\eqref{eq:factorcon}:
order monomials by increasing lexicographic order of
the exponents beginning with the highest index. Replacing a
later variable by an earlier one lowers a monomial and the
diagonal transition factor is the stated negative power of
the transition function of the line bundle.

\proofstep{Local freeness}
At a closed point of $\mathbf P^r$ let $P$ be its local
ring and $M$ the finite module of
$E_u=\pi_*\mathcal L_Z^u$ there. The $r$ coordinates centred
at this point act successively injectively on $M$, as
tested at all maximal ideals of the finite algebra over
$P$, lying over the closed point by integrality. There
use a local trivialization of the line and the regularity
of the $z_i$ after quotient by the $T_i$.
Hence the Koszul homology of $M$ in positive degrees is zero
by the cone description. Lift a basis of $M/(z)M$ to get
a surjection $P^a\to M$ by Nakayama, with finite kernel
$K'$. The homology sequence gives an injection
$K'/(z)K'\to k^a$ with zero image, so $K'=0$ (also when $M=0$). Freeness holds in neighbourhoods
by finite presentation. They cover, since any nonempty
closed complement would contain a closed point.
\end{proof}

\section{Interpolation in the full formal neighbourhood}
\label{sec:jets}

\sectionopening{In this section, we prove that forms on the formal quotient
of Section~\ref{sec:formaldisplay} prescribe arbitrary jets with degree
bounded linearly in the sum of their orders.}

\begin{theorem}\label{th:formaljets}
For the fixed system of displays above there exists a
positive integer $A$ with the following property. Given
a nonempty finite set of distinct closed points $x$ and
integers $D_x\ge1$, one has a surjection
\[
 H^0(\mathfrak X,\mathcal L^n)\longrightarrow
 \bigoplus_x \mathcal L_x^n/\mathfrak m_x^{D_x}\mathcal L_x^n
              \qquad\text{for } n\ge A\sum_xD_x .
\]
The local modules on the right are taken over the
completed local rings of $\mathfrak X$. For every fixed
integer $n$ the space on the left is finite dimensional.
\end{theorem}

The use of the full formal line and the
two different sizes of jet tests in this proof follows
\textit{constantterm} \cite{CT}. No bound on $A$ independent of the
arithmetic system is asserted.

\subsection{The two cohomology bounds}\label{sub:generic33-1}

\sectionopening{In this subsection, we establish cohomology bounds for
positive and negative twists by applying Theorem~\ref{th:finitecut}.}

For $E_u=\pi_*\mathcal L_Z^u$ as in Theorem~\ref{th:finitecut},
\[
 E_{u+b_*h}=E_u(h),\qquad
 H^i(Z,\mathcal L_Z^u)=H^i(\mathbf P^r,E_u).
\]
The first identity follows by local trivializations of
$\mathcal O(h)$, and the second by the identical \v Cech
complexes for the standard affine cover and its inverse
image. All intersections are affine and the sheaves are
quasi-coherent, so use
\cite[Lemma 2.6, tag 01XD, p.~3]{COH}.
For $0\le u<b_*$ the $E_u$ are vector bundles on projective
space over $k$. The groups in any twist are finite
dimensional and $H^1(E_u(h))=0$ for all large $h$ by
\cite[Lemma 16.1(3)--(4), tag 0B5T, p.~42]{COH}.

In sufficiently negative twists both $H^0$ and $H^1$
vanish: dualize a surjection onto $E_u^\vee$
from a finite sum of line bundles
\cite[Lemma 16.1(2), p.~42]{COH}. This embeds $E_u$
in a sum of line bundles with vector bundle quotient by
local splitting. Embed that quotient too in a finite sum
of line bundles. Thus $H^0$ of both bundles vanishes
in sufficiently negative twists. Since $r\ge2$,
$H^1(\mathbf P^r,\mathcal O(h))=0$ for every
$h\in\Z$ by \cite[Lemma 8.1, tag 01XT, p.~16]{COH}.
The cohomology sequence proves the assertion. Taking
bounds over the finitely many $u$, we have
\begin{equation}\label{eq:vanishtails}
 \begin{aligned}
 H^1(Z,\mathcal L_Z^v)&=0\qquad (|v|>C_0),\\
 H^0(Z,\mathcal L_Z^v)&=0\qquad (v<-C_0)
 \end{aligned}
\end{equation}
for one $C_0$.

For fixed $n$ the exact sequences for the thickenings are
\begin{equation}\label{eq:thicken}
 0\longrightarrow (J^a/J^{a+1})\mathcal L^n
   \longrightarrow \mathcal L^n|_{Z_{a+1}}
   \longrightarrow \mathcal L^n|_{Z_a}
   \longrightarrow0 \qquad (a\ge1).
\end{equation}
All $k_i$ are positive, so by~\eqref{eq:factorcon}
and~\eqref{eq:vanishtails} even $H^0$ of the kernels
vanishes along with $H^1$ for $a$ sufficiently large.
Thus restriction of sections is eventually an isomorphism. The spaces of sections on each level are
finite dimensional by the filtration and induction in
\eqref{eq:thicken}. Their inverse limit is the space of
formal sections since the inverse limit of sheaves is
computed on opens, proving its finite dimensionality.

\subsection{Counting the possible missing jets}\label{sub:generic33-2}

\sectionopening{In this subsection, we bound the codimension of the image of
jet evaluation using the filtration in~\eqref{eq:factorcon}.}

Let $D_\Sigma=\sum_x D_x$. At each point choose any
series coordinates $z_{x,1},\ldots,z_{x,d}$ centred there
and a local generator of the line. Use the space
\[
       B_D=\bigoplus_x k[[z_{x,1},\ldots,z_{x,d}]]/
                  (z_{x,1}^{D_x},\ldots,z_{x,d}^{D_x}).
\]
Write $V_n(D)$ for the image of degree-$n$
formal sections in this space using the chosen trivializations.

\begin{lemma}\label{lem:jetdeficit}
There are positive integers $A_1,C$ independent of the
points, coordinates, trivializations and orders such that
\[
       \operatorname{codim}_{B_D} V_n(D)\le C(n+1)^{c-1}
                     \qquad(n\ge A_1 D_\Sigma).
\]
\end{lemma}
\begin{proof}
Start on $\mathbf P^r$ with the finitely many bundles
$E_u$, $0\le u<b_*$. Interpolation of $E_u(h)$ at
distinct points $y$ modulo $\mathfrak m_y^{M_y}$ holds
when $h\ge h_0+\sum_y M_y$ for fixed $h_0$. Use fixed
surjections from finite sums of line bundles and lift
the prescribed jets to their sources by right exactness.

For a line choose a common affine hyperplane complement
containing the points, possible over the infinite field
$k$. To prescribe a jet at $y$ multiply affine linear
factors vanishing at the other $y'$ and nonzero at $y$,
using exponent $M_{y'}$ for each. Divide the desired jet
by this unit at $y$, represent the resulting jet by a
polynomial of degree $<M_y$ and multiply back. The sum
over $y$ has degree $<\sum_y M_y$ and can be homogenized
in every larger degree. This gives the bound, with fixed
shifts from the line bundles.

Take $M_y=\max_{x\mapsto y}dD_x$ for the images of the
given points. Modulo that base ideal power the finite
algebra upstairs splits as a product of its Artinian
local factors: the distinct maximal ideals are
comaximal and the radical is nilpotent, so use the
Chinese remainder theorem on sufficiently high powers.
The same splitting holds for the module of sections,
and the base ideal power maps into $\mathfrak m_x^{dD_x}$.
Hence the prescribed jets of orders $dD_x$ on
$Z$ are independently interpolated by $\mathcal L_Z^v$
when $v\ge A_0 D_\Sigma$ for a fixed $A_0$, since
$\sum_y M_y\le dD_\Sigma$. This includes collisions
in the base.

Set $a_0=d\max_x D_x$. Choose $A_1$ so large that for
$n\ge A_1D_\Sigma$ and $|\alpha|<a_0$ the integers
$v=n-\sum_{i<c}k_i\alpha_i$ are in this range and above
$C_0$ (using $a_0\le dD_\Sigma$). By the filtration
\eqref{eq:factorcon} interpolation at these orders and
$H^1$-vanishing both hold for
$(J^a/J^{a+1})\mathcal L^n$ for $a<a_0$. At each step
lift the quotient section globally by $H^1$-vanishing
of the preceding piece, then correct the jets by that
piece; tensoring with the local jet quotients
is right exact, so the residual jets lift from that
piece. Apply the same argument in~\eqref{eq:thicken}
starting with $Z_1$. Thus on $Z_{a_0}$ all desired
values in $B_D$ are attained, since at each point
\[
             J^{a_0}\subset\mathfrak m_x^{dD_x}
                       \subset (z_{x,i}^{D_x})_{1\le i\le d}
\]
by total degree.

Passing to all later levels loses codimension at most
\begin{equation}\label{eq:jetloss}
              \sum_{\alpha\in\N^c}
                 h^1(Z,\mathcal L_Z^{\,n-k\cdot\alpha}) ,
\end{equation}
since~\eqref{eq:thicken} bounds each cokernel by $H^1$
of its kernel, whose dimension is at most the sum for
the factors, and codimension bounds add under composition.
There is eventual stabilization, and by~\eqref{eq:vanishtails} only
$|n-k\cdot\alpha|\le C_0$ contributes.
There are $O((n+1)^{c-1})$ possibilities for the first
$c-1$ indices, and then only boundedly many for the last,
since the weights are positive. The nonzero summands are
bounded, the twists lying in a finite interval.
\end{proof}

\subsection{The Cartier operator on the formal line}\label{sub:generic33-3}

\sectionopening{In this subsection, we construct the Cartier operator in the
local coordinates of~\eqref{eq:formalcoords} and compute its action on
truncated power series.}

For a smooth morphism
in characteristic $p$ the formula is Cartier's inverse isomorphism,
in the ordinary de Rham case of
\cite[(7.0)--(7.1), Theorem (7.2), especially (7.2.3),
pp.~199--200]{Ka}. Katz gives the construction following
Deligne. We prove the formula directly for the complete
rings here, without requiring $Z$ to be smooth.

For a ring $R$ in characteristic $p$ write $F_*R$ for
the module with scalars acting by $b\cdot x=b^p x$.
On a formal chart $F_*\mathcal R$ is finite: in the
notation of Section~\ref{sec:formaldisplay}, $F_*P$ for
the polynomial ring is finite by monomials of exponents
less than $p$ and perfection of $k$. This passes to $A$
by completion, as the scalar topology uses the ideal
$(s^p:s\in I)$, whose powers are cofinal with those of $I$.
The surjection~\eqref{eq:freeaux} therefore gives finiteness
of $F_*E$ as $E$-module, hence over $\mathcal R$. The
projection to the coefficient of $1$ in the free basis
gives $F_*\mathcal R$ as a summand.

On a chart where the variation determinant of $f_1,\ldots,f_d$
generates the line, the $f^\alpha$, $0\le\alpha_i<p$, form an
$\mathcal R$-basis of $F_*\mathcal R$. It suffices to check
at all maximal-ideal completions by finiteness, faithful
flatness and the same cofinality for the scalar topology.
There $f_i-f_i(x)$ are formal parameters by the invertible
linear part in~\eqref{eq:formalcoords}. To invert the
coordinate map solve first linearly and then subtract
the remaining homogeneous error one degree at a time.
Separating monomials of a series by exponents modulo $p$
gives the basis in these parameters. Adding constants is
an invertible triangular basis change. Frobenius is
injective by the same completions. Thus
\[
 \mathcal R=\mathcal R^p[X_1,\ldots,X_d]/(X_i^p-f_i^p)_i
                           \qquad (X_i\mapsto f_i).
\]

Hence $\Omega^1_{\mathcal R/k}$ is free on the
$df_i$: every derivation kills $\mathcal R^p$, which contains
$k$, and the displayed relations impose no restrictions
on the differentials. The variation determinant is an
alternating multiderivation and identifies the top exterior
power with $\mathcal L$ on the chart. These identifications
are compatible with restriction and completion by their
definition on tests. The same calculation applies on the
power series rings, where the ordinary derivatives on
series agree with the basis computation.

The rule $b\mapsto [b^{p-1}db]$ is a derivation into
first de Rham cohomology for the scalar action through
Frobenius. The form is closed, and the product rule follows
by differentiation. The defect of additivity is the
differential of the integral polynomial
$((X+Y)^p-X^p-Y^p)/p$ evaluated at the two arguments,
reducing after differentiation. Exterior multiplication
therefore gives an intrinsic map to top de Rham cohomology
\[
        v\,df_1\wedge\cdots\wedge df_d
        \longmapsto
        [v^p(f_1\cdots f_d)^{p-1}\,df_1\wedge\cdots\wedge df_d].
\]
This map is bijective: in the preceding monomial basis a term
with some exponent less than $p-1$ is exact by integration
in that variable. Differentiating a form of degree $d-1$
never produces a term with all exponents $p-1$, since the
coefficients from $\mathcal R^p$ differentiate to zero.
Composing passage to the cohomology class with the inverse
of this bijection gives the Cartier operator $C$ on top
forms, with $C(b^p v)=bC(v)$. The intrinsic construction
makes it compatible with parameters, restrictions and
completions here.

For $q=p^s$, $s\ge1$, apply $C^s$ in the first factor of
$\mathcal L\otimes\mathcal L^{q(n-1)}$, extracting the
$q$-th line power in the second factor. This gives the
additive map
\begin{equation}\label{eq:cartier}
 \begin{aligned}
 C_q:\ H^0(\mathfrak X,\mathcal L^{\,1+q(n-1)})
       &\longrightarrow H^0(\mathfrak X,\mathcal L^n),\\
 \sum_\beta a_\beta z^\beta &\longmapsto
       \sum_\alpha a_{q\alpha+(q-1)\one}^{1/q} z^\alpha .
 \end{aligned}
\end{equation}
Here the local formula is in formal coordinates with the
top differential as generator, $\one=(1,\ldots,1)$; it is
compatible with changes of generator by the power rule and
induces an additive map $B_{qD}\to B_D$.

\subsection{The pairing}\label{sub:generic33-4}

\sectionopening{In this subsection, we prove Theorem~\ref{th:formaljets} by
applying Lemma~\ref{lem:jetdeficit} at two different orders of
interpolation.}

\begin{proof}[Completion of the proof of Theorem~\ref{th:formaljets}]
Take
\[
  a=A_1,\qquad n\ge 1+a+A_1D_\Sigma,
\]
and suppose there is
a nonzero linear functional $\ell$ on $B_D$ annihilating
$V_n(D)$. Trivialize the line by the indicated top differentials. On
$B_{qD}\times B_{qD}$ take the pairing
\begin{equation}\label{eq:jetpair}
                  (f,g)\longmapsto(\ell(C_q(fg)))^q .
\end{equation}
Multiplication can be computed in the truncated rings, and
the final power makes the expression $k$-bilinear.
By~\eqref{eq:cartier} it vanishes on
$V_{n_1}(qD)\times V_{n_2}(qD)$ for
\[
              n_1=aq,\qquad n_2=1+q(n-1-a).
\]

Choose $x$ where $\ell$ has nonzero component and $\alpha$
of largest total degree there with $\ell(z^\alpha)\ne0$,
testing at that point only. The left radical of
\eqref{eq:jetpair} projects to zero in the single box of
side $q$ at $x$: if $f$ has a nonzero coefficient
at $\beta$ with $0\le\beta_i<q$, take
\[
                 g=z^{\,q\alpha+(q-1)\one-\beta}
\]
at $x$ and zero elsewhere. Its exponents are nonnegative
and $<qD_x$. The only other terms of $f$ that can contribute
have index $\beta+q\delta$ with $\delta\ge0$ coordinatewise.
For $\delta\ne0$ the term is truncated or has image of
larger total degree, killed by $\ell$; so the chosen
term survives.

Apply Lemma~\ref{lem:jetdeficit} first to the single point
with side $q$ in degree $n_1$. The image of $V_{n_1}(qD)$
in the dual of the full second space via the pairing has
dimension at least $q^d-C(n_1+1)^{c-1}$ by the radical
calculation, and annihilates $V_{n_2}(qD)$. The same lemma
on the entire set of points applies to $n_2\ge A_1qD_\Sigma$,
giving
\[
              q^d-C(n_1+1)^{c-1}\le C(n_2+1)^{c-1}.
\]
The arithmetic system, $n$ and the given jets are fixed,
while the power $q$ in the trace can grow without bound.
This contradicts $d=c+r>c-1$. Thus the box evaluation is
surjective. Each box ideal is contained in
$\mathfrak m_x^{D_x}$, so we can pass to the requested
quotient. Taking $A=1+2A_1$ suffices since $D_\Sigma\ge1$.
\end{proof}

This also permits interpolation on arbitrary finite local
quotients of total length $D_\Sigma$ in the same range,
since each local Artinian quotient of length $D_x$ is killed
by $\mathfrak m_x^{D_x}$ by strict descent and Nakayama.

\subsection{The finite lists of sections}\label{sub:generic33-5}

\sectionopening{In this subsection, we deduce separation of points and
tangent vectors from Theorem~\ref{th:formaljets} and choose a common degree
for the two markings.}

\begin{cor}\label{cor:displaylists}
For any $\nu\ge2A$ choose a basis of the forms of degree
$\nu$. The list has no base point, separates the geometric
arithmetic orbits of marked pairs up to gauge, and its
ratios span all cotangent directions of the formal scheme.
In particular if its projective value on a display over
$k[\epsilon]/(\epsilon^2)$ equals the constant one from the
reduction, then the reduction to first digits of
$V V_{\rm const}^{-1}$ preserves $C_0$.
\end{cor}
\begin{proof}
Take $D_x=D_y=1$ for distinct points to separate them.
For a single point take $D_x=2$: we can prescribe one unit
and sections with zero value and arbitrary linear parts.
Their ratios by the unit give all cotangent directions.
The same holds for ratios of basis elements by a basis
element nonzero at the point by linearity and the quotient
rule. On $Y$ the equal-projective-value locus away from
the diagonal of $Y\times Y$ would, if nonempty, contain
a closed $k$-point since $Y$ is separated and of finite type.

The same applies to failure of full rank of variations by
the minors on trivializing opens restricted to $Y$. Hence the
assertions on points and variations hold after algebraically
closed extension. The point comparison uses the identifications
of Sections~\ref{sec:marked} and~\ref{sec:formaldisplay}.
In particular for two equal projective values one has
one $\delta\in\Gamma'$ and a gauge with
$w_y=h w_x$, $g_y h_0=\delta g_x$.

In the dual number test use Lemma~\ref{lem:shift} with
the constant pair of Witt matrices as reference. A nonzero shift would
give a nonzero tangent vector by~\eqref{eq:formalcoords}
and the invertible change of variation coordinates for
another representative, so the shift is zero. The
remaining gauge reduces to one modulo $\epsilon$ and both
its twisted factors are one. Hence $VV_{\rm const}^{-1}$
is the first component of this gauge, proving the last
assertion.
\end{proof}

One may take a common positive degree
$\nu=(Q-1)a'$ with $2p^2\mid a'$ for any finite list
of these systems, choosing it above all the thresholds
before taking the bases. In particular this works for
two different marking sizes satisfying~\eqref{eq:flagbudget}
and for the $N$ conjugates $Z_*^i\Gamma' Z_*^{-i}$,
$0\le i<N$, where $Z_*=\diag(p,1,\ldots,1)$, since
\eqref{eq:4deep} and fixed-level orbit finiteness pass to
these conjugates by applying $Z_*^{-i}$ to the rational
lattice, changing its level by a fixed integer. Pad lists
by zeros if necessary and use the zero list for an empty
system. Multiplying the values by
$\omega^{-j\nu/(Q-1)}$ changes the character to
\begin{equation}\label{eq:correctedchar}
                      (a_0/b_1)^{N\nu}
\end{equation}
by~\eqref{eq:kappah} and the determinant computation in
Section~\ref{sec:marked}. This common unit changes no
projective value or ratio.

For nonempty support we can see quantitatively why the
point tests alone would have lost information. At one
closed point the theorem gives a lower bound
$\binom{d+\lfloor n/A\rfloor-1}{d}$ for the dimension
of the formal section space for $n\ge A$. On $Z$ the
dimension is $O((n+1)^r)$ by embedding the finitely many
$E_u$ into sums of lines and using the projective space
computation. As $d>r$, even restriction to $Z$ has
nonzero kernel for sufficiently large $n$.

\section{Evaluation on complete rings and changes of lattice bases}
\label{sec:evaldisplay}

\sectionopening{In this section, we extend evaluation of the forms of
Section~\ref{sec:jets} to complete rings and compute its transformation under
changes of basis.}

Although Corollary~\ref{cor:displaylists} concerns tests of finite type, a
family of loops can involve infinitely many coefficients even when the
corresponding lattices lie between two fixed lattices. We follow
\textit{constantterm} \cite{CT} in reducing to finitely many digits and using two
marked inclusions.

\subsection{A finite type presentation after a gauge}\label{sub:generic34-1}

\sectionopening{In this subsection, we show that after a change of basis the
rational data defining a display in Section~\ref{sec:marked} descend to a
finitely generated algebra.}

Let $S$ be any $k$-algebra and $W=W(S)$ in the first copy.
We use a pair $w=(V,U_{\rm raw})$ over $S$ and rational data
\begin{equation}\label{eq:rationalwindow}
 \begin{gathered}
  g\in\GL_N(W[1/p]),\qquad
  \det g\text{ in the image of }W^\times,\qquad
  \Sigma(g)=gVD^{-1}UD,\\
  F_i(w)=0\text{ on }S_{\rm red}\qquad(0\le i<c).
 \end{gathered}
\end{equation}
Equality after localization may lose $p$-torsion. A gauge
acts by~\eqref{eq:wgauge} with $g\mapsto gh_0^{-1}$, and
$\Gamma'$ acts by left multiplication on $g$.

\begin{prop}\label{prop:evrational}
Every form on finite type displays has a natural value on
\eqref{eq:rationalwindow}, agreeing with its ordinary value
on the induced finite type tests, invariant under $\Gamma'$
and with its given gauge character.
\end{prop}
\begin{proof}
First we find an integral invertible matrix $Y$ for which
$gY$ is rationally defined over a finitely generated
$k$-subalgebra of $S$. For a Witt vector $z$ the vector
obtained by raising every digit to $p^a$ differs from its
truncation after the first $a$ digits by $p^a$ times the
vector obtained by deleting the first $a$ digits of the original vector: addition on disjoint
digit supports takes their union, by the ghost identities
over the universal domain and specialization; then apply
\eqref{eq:wittops}. This division is valid also over
imperfect and nonreduced rings.

Choose $\alpha\ge0$ such that both $p^\alpha g$ and
$p^\alpha g^{-1}$ have integral representatives. Choose
$s\ge1$ with $(f-2)s\ge2\alpha+1$. Write
\[
 U_i=\Sigma^{i-1}(U^{-1}),\quad V_i=\Sigma^{i-1}(V^{-1}),
 \qquad A_i=D^{-1}U_i D V_i .
\]
Iteration of~\eqref{eq:rationalwindow} gives the ordered
product
\begin{equation}\label{eq:truncate}
                    g=\Sigma^s(g)A_s\cdots A_1 .
\end{equation}
Both $pA_i$ and $pA_i^{-1}$ admit integral representatives.
Make the following replacements from left to right, including
within a factor. Errors are multiplicative on the right,
computed after localization.

We say they have precision
$a$ if they are in the image of $1+p^a\operatorname{Mat}_N(W)$.
Conjugation through an unchanged $A_i$ decreases the precision by at most two
powers of $p$.
\begin{enumerate}
\item Replace $\Sigma^s(g)$ by $p^{-\alpha}$ times the
truncation of $\Sigma^s(p^\alpha g)$ to $fs$ digits, using
the chosen representative. The additive error is represented
in $p^{fs-\alpha}\operatorname{Mat}_N(W)$. Its multiplicative
error has precision $fs-2\alpha$, leaving at least one
through all $s$ factors.
\item Replace $U_i$ by its truncation $U_i'$ to
$f(i-1)+f-2$ digits, the exponent of Frobenius acting
on $U_{\rm raw}^{-1}$. Within the factor the error is
\[
       1+ V_i^{-1}D^{-1}U_i^{-1}(U_i'-U_i) D V_i .
\]
This expression loses one power of $p$. Transport
through the remaining $i-1$ factors leaves precision
$(f-2)(i-1)+f-3\ge1$.
\item For $i\ge2$ truncate $V_i$ to $f(i-1)$ digits.
The error $V_i^{-1}V_i'$ leaves precision $(f-2)(i-1)$.
Finally replace $V_1$ by $1$, which just multiplies on
the right by an integral invertible matrix.
\end{enumerate}

Every error of precision at least one is represented by
an invertible integral matrix by the unit criterion. The
product of the chosen integral right factors gives $Y$,
since all digits needed to form the modified right hand
side of~\eqref{eq:truncate} come from the finitely many
retained ones.

For an integral vector or matrix say it has bound $b\ge0$
if the $p^b$-powers of all its digits lie in one finitely
generated $k$-subalgebra. This persists at larger
bounds and is preserved by sums, products and inversion of
units, adjoining the inverse of the powered first determinant
when necessary. An integral element has a finite bound
exactly when its rational image is defined over a finitely
generated subalgebra: in one direction multiply it by
$p^b$ and use~\eqref{eq:wittops}. For the converse clear
the denominator and any further power required for equality
in the localization. A subalgebra inclusion is injective on
the Witt rings by digits and on their localizations by
clearing powers. If a rational matrix descends in this way
and its determinant is represented by a Witt unit then its
inverse descends too, by the bound argument on that unit and
the adjugate formula.

For an integral invertible $A$ use $[A]_0$ for its entrywise
first-digit lift with other digits zero. It is invertible
of bound zero, and $P(A)=[A]_0 A^{-1}$ reduces to one.
Take the gauges
\[
          h_0=P(Y),\qquad
          h_1=P\big(U_{\rm raw}\Phi_0(h_0)^{-1}\big).
\]
Now $g$ becomes $gY[Y]_0^{-1}$, rationally defined over
a finitely generated subalgebra, and the second leg has
bound zero. Relabel the data. The equation
$V=g^{-1}\Sigma(g)D^{-1}U^{-1}D$ gives a finite bound
on the first leg. If both legs have bound $b\ge1$ use
$h_0=P(V)$ and $h_1=P(U_{\rm raw})$. The twisted matrices
$\Phi_l$ have bound $b-1$, since even in a divided block
$q_l/p\ge p$, and left multiplication has removed all but
the first digits; so the new pair has bound $b-1$
and the rational matrix still descends. By induction both legs
have bound zero.

Take one finitely generated subalgebra for these legs and
their inverses and for the rational matrices $g,g^{-1}$.
The rational equality holds there by injectivity. For a
Witt unit $u$ representing the determinant include also
the digits of $p^b u$ for an admissible bound and the
inverse of digit $b$. Its digits of index $<b$ vanish and
digit $b$ is a unit, so the determinant of $g$ specializes
to valuation zero at each geometric point of this algebra.
The first $c$ functions are nilpotent there by injectivity.
A common denominator of the entries of $g$ gives a single
integral matrix for all the closed points, as required for
a test.

Suppose two such presentations are related over $S$ by
\begin{equation}\label{eq:preschange}
             w_y=h w_x,\qquad g_y h_0=\delta g_x
\end{equation}
with a fixed $\delta\in\Gamma'$. The rational formula
for $h_0$ gives a finite bound. The identities
\[
 h_1=U_{{\rm raw},y}\Phi_0(h_0)U_{{\rm raw},x}^{-1},
 \qquad h_0=V_y\Phi_1(h_1)V_x^{-1}
\]
first yield a finite common bound and then decrease each
positive common bound by one. Hence the gauge
descends to a common finitely generated subalgebra, with
all comparison identities. For base change by a map
with a kernel, first use the image of each presentation
algebra.

Evaluate on any resulting test and undo the gauge by
the given character. The comparison just proved shows
independence of the presentation, including invariance
under translation and the gauge law. The image algebra
observation gives naturality under arbitrary maps.
When $S$ itself is a test, the original data give the
induced display on it, so the two evaluations coincide.
\end{proof}

\subsection{Two marked inclusions over a complete base}\label{sub:generic34-2}

\sectionopening{In this subsection, we associate a display to two lattice
inclusions and normalize its determinant for the application of
Corollary~\ref{cor:displaylists}.}

Let $S$ be complete and separated for an ideal $I$, with
no Noetherian assumption. Use integral invertible Witt
matrices $A,A',B,B'$ in copy zero and put
\begin{equation}\label{eq:inclusions}
                      L=A D A',\qquad M=B D B' .
\end{equation}
Here $L,M$ are matrices, used
as based maps of free modules. Fix $\gamma\in\GL_N(F_*)$.

Suppose that there are integral Witt matrices $F,H$, two
ground matrices $P,P'\in\operatorname{Mat}_N(\OO_*)$ with
$PP'=p1$ and $v_p(\det P)\le m$, an integer $i\ge0$ and
a Witt unit $u$ such that
\begin{equation}\label{eq:framedpair}
       \Sigma(FL)=FM,\qquad FLH=P,\qquad \det F=p^i u
                 \qquad\text{over }W(S/I).
\end{equation}
Only these reductions are required. At
each finite level $S/I^l$ they hold after inverting $p$,
since an error with all digits in $I/I^l$ is killed by
multiplication by $p^b$ as soon as $p^b\ge l$, by
\eqref{eq:wittops}. Form
\begin{equation}\label{eq:pairdata}
\begin{aligned}
 U_{\rm raw}&=\phi_0(A^{-1}B),&
 V&=B'\Sigma(A')^{-1},\\
 G&=FBD,& H_*&=B'\Sigma(H),\qquad v=p^i\det\gamma .
\end{aligned}
\end{equation}
The pair of Witt matrices is defined integrally over $S$, and rationally on each level
\[
              GVD'UD=p\Sigma(G),\qquad GH_*=P .
\]
For the first equality use
$FM=\Sigma(FA)D\Sigma(A')$ and $DD'=p1$.
For the second use $FM\Sigma(H)=\Sigma(FLH)=P$.
On each geometric point these are integral identities
since localization is injective over a field. With
$G=G'D$, $G'=FB$, they give~\eqref{eq:nearwindows}.
Hence the first $c$ functions vanish on the
reduction of each level by Theorem~\ref{th:flageq}.

Normalize the determinant by
\begin{equation}\label{eq:normlevel}
       -v_p(v)-j=aN+i_0,\quad 0\le i_0<N,\qquad
       d(v)=p^a Z_*^{i_0},\quad g=d(v)\gamma G,
\end{equation}
where $Z_*$ is as at the end of Section~\ref{sec:jets}.
Here $a$ may be negative. Now
$\det d(v)\,v\,p^j$ is a ground unit, so $\det g$
is represented by a Witt unit at each level after
localization. The ground matrices are $\Sigma$-fixed
and~\eqref{eq:rationalwindow} holds there. Use the list
for $d(v)\Gamma'd(v)^{-1}=Z_*^{i_0}\Gamma' Z_*^{-i_0}$
with the common degree $\nu$ of Section~\ref{sec:jets}.

Proposition~\ref{prop:evrational} gives compatible values on
$S/I^l$, hence values in $S$, natural for maps sending
the specified ideal into that of the target. Denote the
vector after multiplication by $\omega^{-j\nu/(Q-1)}$
by $\mathbf b$. Its entries generate the unit ideal. Indeed
$I$ lies in the Jacobson radical by completeness. At each
closed-fibre geometric point a nonzero value exists by
Corollary~\ref{cor:displaylists} and the presentation over
a finite type algebra.

\subsection{Comparison on the two squares}\label{sub:generic34-3}

\sectionopening{In this subsection, we express the character
in~\eqref{eq:correctedchar} by two minors and determine when the projective
coordinates have zero first variation.}

\begin{theorem}\label{th:marksquares}
Use two sets of data $x,y$ as above. Suppose there exist
integral invertible Witt matrices $R,T$ satisfying
\begin{equation}\label{eq:bothsquares}
               R L_x=L_y T,\qquad R M_x=M_y\Sigma(T).
\end{equation}
Suppose also that for some $b\ge0$, $\delta\in\Gamma'$
and $C\in\operatorname{Mat}_N(\OO_*)$ we have
\begin{equation}\label{eq:frameagree}
       \gamma_y C=p^b\delta\gamma_x,\qquad
       C F_x-p^b F_y R
               \text{ has every digit in }\sqrt I .
\end{equation}
Let $m_A,m_B$ be the marked principal minors on first
digits of $C_A=A_y^{-1}R A_x$ and $C_B=B_y^{-1}R B_x$,
respectively.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item Over a nonzero base $v_p(v_x)=v_p(v_y)$, the
two minors are units, and the lists satisfy
\begin{equation}\label{eq:minorpowers}
         m_B^{N\nu}\,\mathbf b(x)
             =m_A^{q_0 N\nu}\,\mathbf b(y).
\end{equation}
\item Conversely over an algebraically closed field with
$I=0$, equality of the two volume valuations and proportional
lists imply~\eqref{eq:bothsquares}--\eqref{eq:frameagree}
for some such data.
\item Over $S=k[\epsilon]/\epsilon^2$ with nilpotent $I$,
$\mathbf b$ is proportional to its constant part if and only if
the first variation of $\bar M$ kills the kernel of
$\bar M_{\rm const}$. Here a bar denotes first digits.
\end{enumerate}
\end{theorem}
\begin{proof}
For (1) work first over $W(S/I^l)[1/p]$. In this ring
$F_x,L_x,H_x$ are invertible since their product
$P_x$ is invertible after inverting $p$. Set
$E=C F_x-p^b F_yR$.

The two squares and~\eqref{eq:framedpair}
give
\[
          \Sigma(E L_x)=E M_x,\qquad
          L_x H_x=M_x\Sigma(H_x),
\]
the second by applying $\Sigma$ to $P_x$ and cancelling
$F_x$. Thus $\Sigma(E L_x H_x)=E L_x H_x$ rationally.
Multiply by a common $p$-power to make this last equality
integral. Every digit of the resulting matrix is nilpotent
(reduce modulo the nilradical) and fixed by $Q$-power, so all vanish;
no common nilpotency order for the initial digits in~\eqref{eq:frameagree}
is needed. Cancelling gives
\begin{equation}\label{eq:gammaF}
                  \gamma_y F_y R=\delta\gamma_x F_x
\end{equation}
after localization. On a geometric point of the closed fibre
this gives equality of the volume valuations by determinants,
hence $d(v_x)=d(v_y)$. Such a point exists over an
algebraically closed extension since $I$ is proper by
separation when $S\ne0$.

Return to the integral matrices over $W(S)$ and put
\[
 E_A=A_y'T(A_x')^{-1},\qquad
 E_B=B_y'\Sigma(T)(B_x')^{-1}.
\]
Then $C_A D=D E_A$ and $C_B D=D E_B$. Whenever
$C'D=DE'$ for invertible matrices, $\bar C'$ preserves
$C_1$, $\bar E'$ preserves $C_0$, and
\begin{equation}\label{eq:shiftblocks}
        \Phi_0(E')=\phi_0(C'),\qquad
        \Phi_1(\phi_0(C'))=\Sigma(E').
\end{equation}
In block notation $C'_{01}=p E'_{01}$,
$E'_{10}=p C'_{10}$, and the unmarked diagonal blocks
are equal. The marked diagonal blocks agree after
multiplication by $p$, so the digits of their difference
have zero $p$-power by~\eqref{eq:wittops}, and the first
twist kills this difference. In the divided blocks the
formula after~\eqref{eq:wgauge} applied to $p$ times
a vector gives its $q_l$-power on digits. This proves
both identities without cancelling $p$.

Then $h_0=E_B$, $h_1=\phi_0(C_A)$ give a gauge
from $w_x$ to $w_y$, since
\[
 E_B V_x\Sigma(E_A)^{-1}=V_y,\qquad
 \phi_0(C_A)U_{{\rm raw},x}\phi_0(C_B)^{-1}=U_{{\rm raw},y}.
\]
Also $B_y D h_0=R B_x D$, so~\eqref{eq:gammaF} gives
\eqref{eq:preschange} rationally on each finite level with
the common conjugate of $\delta$. The two marked minors
are units by block triangularity. For this gauge,
$a_0^{q_0}=m_B^{q_0}$ and $b_1=m_A^{q_0}$. Apply
\eqref{eq:correctedchar} and use $q_0\mid\nu$ to get
\eqref{eq:minorpowers} on every level and then in $S$.

For (2) the normalizing matrix is the same on both sides.
The projective coordinates in Corollary~\ref{cor:displaylists}
apply also to the given rational data over the extension
field: after the change in Proposition~\ref{prop:evrational}
they are the base changes of the coordinates on a reduced
finite type presentation inside the field. The projective
map to $Y$ on that presentation is the one given by its
lattice pairs, using the closed incidence cover of
Section~\ref{sec:marked}. This description persists at the
generic point, since the inclusions are digit conditions
and the projective ratios agree after common powers on each
reduced incidence. Undoing the gauge leaves the projective
values unchanged, so proportionality gives a gauge as
in~\eqref{eq:preschange} with the common conjugate of
some $\delta\in\Gamma'$.

Over the perfect field solve $\phi_0(C_A)=h_1$ for
$R$ and $E_B=h_0$ for $T$ using bijectivity of the
twists. The two gauge equations give
$\Phi_0(h_0)=\phi_0(C_B)$ and $\Phi_1(h_1)=\Sigma(E_A)$.
Inverting the twists after passing to the fraction field
gives the integral identities $C_B D=D E_B$ and $C_A D=D E_A$,
hence the two squares. Cancel $B_xD$ from the
identity for the rational trivializations to get~\eqref{eq:gammaF}, then clear
ground denominators in $\gamma_y^{-1}\delta\gamma_x$ to
obtain $C$ and $b$. This gives~\eqref{eq:frameagree}
since the Witt ring here embeds in its fraction field.

For (3) the rational evaluations are those on the finite
type test itself. If the lists are proportional,
Corollary~\ref{cor:displaylists} implies that
$\overline{VV_{\rm const}^{-1}}$ preserves $C_0$.
The twist kills the variation of $A'$, so this is precisely
preservation by $\overline{B'(B'_{\rm const})^{-1}}$.
For $z\in\ker\bar M_{\rm const}$ we have
$\bar B'_{\rm const}z\in C_0$, hence $\bar B'z\in C_0$ and
$\bar M z=0$ over the dual numbers. This proves one direction.

Conversely $\bar B$ is invertible and
$\ker\bar M_{\rm const}=(\bar B'_{\rm const})^{-1}C_0$.
Thus the kernel condition gives preservation of $C_0$
by $\overline{B'(B'_{\rm const})^{-1}}$, hence by the
first digit of $h_0=VV_{\rm const}^{-1}$. Take the
gauge $(h_0,1)$ of~\eqref{eq:wgauge}. Both twisted
factors are one, since $h_0$ reduces to one and even
the divided block uses an exponent $q_0/p\ge2$.
As $\phi_0(A^{-1}B)$ is constant, the gauge
takes the constant pair of matrices to the given pair.
The rational trivialization agrees after this change since
$p$ kills the kernel of reduction to $W(k)$
by~\eqref{eq:wittops}. The character and the extra
normalization of the list are units, so $\mathbf b$ is projectively constant.
\end{proof}

\section{The two lattice maps at each gallery cut}
\label{sec:gallpair}\label{part:generic6}

\sectionopening{In this section, we apply Theorem~\ref{th:marksquares} to the
lattices attached to the successive chambers of a gallery.}

We return to the Chevalley group of Section~\ref{sec:arithmetic}. For a
product word we use identical data on repeated factors. The construction of
the two maps in~\eqref{eq:inclusions} for this first marking follows
\textit{constantterm} \cite{CT}. The direction of each comparison matters because
the two sides of a cut involve different powers of Frobenius.

\subsection{Choices before varying the field}\label{sub:generic35-1}

\sectionopening{In this subsection, we choose the pole bounds and marking
sizes that ensure~\eqref{eq:flagbudget} for both applications of
Theorem~\ref{th:marksquares}.}

Fix a nonempty affine word $s_1,\ldots,s_l$. List the weights
$\mu_a$ of $G\subset\SL_n$ with multiplicity. For each column $\eta$
use the data of~\eqref{eq:node}--\eqref{eq:symheight},
\[
       h_a,\qquad \Delta_\eta(a),\qquad m_\eta>0 ;
\]
the choices may be
made invariant under permutations of equal factors by
taking sufficiently large common multiples and equal
multiplicities at each height. For an affine simple root
write $\alpha+k_s\delta$ with $\alpha$ the finite root
and $k_s=0$ or $1$. Let $m_s:\SL_2\to G$ be the
corresponding finite root homomorphism. Use $\rho_s$
for the affine homomorphism obtained by scaling the
upper and lower parameters by $\vpi^{k_s}$ and
$\vpi^{-k_s}$ respectively. For ordinary loops replace
$\vpi$ by $z$.

For each wall choose a rational functional $s_*$ with
$s_*(\alpha)=k_s$ and $-1\le s_*(\beta)\le0$ for every
positive root $\beta$. For a finite simple wall set the
value on that simple root to zero and the other simple
values sufficiently small and negative. For a negative
highest root use negative height divided by the height of
the highest root in that component, and small negative
simple values in the others. Write
\begin{equation}\label{eq:walltuple}
 \begin{aligned}
 d_{\eta a}&=\Delta_\eta(a),\qquad
 w_{\eta a}(s)=\lceil s_*(\mu_a-\mu_\eta)\rceil,\\
 \lambda_{\eta,s}&=\sum_a(w_{\eta a}(s)-d_{\eta a})\mu_a,\qquad
 h_{\eta,s}=\lambda_{\eta,s}(\alpha^\vee).
 \end{aligned}
\end{equation}
In particular
\begin{equation}\label{eq:halfwalls}
      2h_{\eta,s}=d_\eta(s),\qquad
      c_s=\sum_\eta m_\eta h_{\eta,s}=a_s'/2>0 .
\end{equation}
Indeed reflecting a weight $\mu_a$ changes its ceiling by
$-k_s\mu_a(\alpha^\vee)$, by integer translation. Since
the multiset of weights is preserved and the pairing
changes sign, twice the sum of the ceilings times those
pairings is $k_s B(\alpha^\vee,\alpha^\vee)$ for the form
$B$ in~\eqref{eq:node}. Subtract the depths in that
equation to obtain~\eqref{eq:halfwalls}.

Take $d\ge1$ bounding both poles of each affine step and
the negatives of all wall ceilings; such a bound is
independent of the field, since the finite rank-one matrices
are polynomial in the four entries, as are their inverses,
and the affine substitution introduces at most one pole
per variable. Reversing a pair of weights gives
$-d\le w_{\eta a}(s)\le d+1$.

Choose a radius $\rho\ge100(l+1)$, increasing it to
include any prescribed proximity bounds from
Section~\ref{sec:arithmetic} and to have
$d\rho\ge L(2L(10dl))$ in Section~\ref{sec:wittlift}.
Define
\begin{equation}\label{eq:marksize}
 \begin{gathered}
 P_*=dl+2,\qquad B_*=2(d+1)l+P_*,\qquad K_*=n B_*,\\
 S_*=5d\rho,\qquad W_*=4B_*+2S_*,\qquad m_*=nW_* .
 \end{gathered}
\end{equation}
All this precedes the choice of the field. Take $f\ge4$
and require of its ramification index $e$ that
\begin{equation}\label{eq:emark}
 e\ge100d\rho,\qquad e\ge W_*+K_*+1,\qquad
 ne\ge j+\max(2,j(m_*-j))\quad(j=K_*,K_*+1).
\end{equation}

Thus both markings are admissible in~\eqref{eq:flagbudget}
with $N=ne$, $m=m_*$ and $r=\max(2,j(m_*-j))$.
The $d$ of that equation is the display dimension and
is independent of the use of $d$ here for a pole bound.
Throughout the markings take the basis
$1,\vpi,\ldots,\vpi^{e-1}$ for restriction of scalars.
This uses the arbitrary-coordinate clause of
Theorem~\ref{th:latticepair}. In constructing the groups
one transports the compact tests to the auxiliary basis in
powers of $\xi$ and conjugates the larger lattice group back.
The smaller group still has algebraic entries in the original
$n$ coordinates. Thus this construction works for any
local uniformizer, including the rational choice made in
Section~\ref{sec:problem}.
For each marking size $j$ mark the $j$ vectors in layers
$W_*,\ldots,W_*+j-1$ of one fixed basis coordinate.
They lie within the basis by~\eqref{eq:emark}.
Choose the two groups by Theorem~\ref{th:latticepair}
with bounds $100d\rho$ and at least four, taking the
compact set in~\eqref{eq:near} to contain
\[
       \{X\in\SL_N(F_*): pX\in\operatorname{Mat}_N(\OO_*)\}.
\]
This set is closed in the compact set $p^{-1}\operatorname{Mat}_N(\OO_*)$. The bounds and the compact set
can be enlarged simultaneously if needed.

\subsection{Lattices for the Iwahori and the walls}\label{sub:generic35-2}

\sectionopening{In this subsection, we characterize the Iwahori subgroup by
its action on lattices and compute the change of torus coordinates at a wall
for Proposition~\ref{prop:gallerycomp}.}

For a tuple $\mathbf a$ of integers put
$\Delta_{\mathbf a}=\diag(\vpi^{a_b})$,
$g[\mathbf a]=\Delta_{\mathbf a}^{-1}g\Delta_{\mathbf a}$.
For fixed $\eta$ abbreviate the tuples of~\eqref{eq:walltuple}
to $\mathbf d$ and $\mathbf w(s)$. Work with
$\Delta_A,\mathscr K_A,\Sigma,\theta$ of
Section~\ref{sec:wittlift}, for a reduced $k$-algebra $A$.
Write $\operatorname{res}=[z^0]\theta$.
The Iwahori $I(\Delta_A)$ is defined by membership in
$G(\Delta_A)$ and reduction into the positive Borel
modulo $\vpi$; this last condition is checked on
$\Delta_A/\vpi\Delta_A$, which may be nonreduced and
need not be $A$. The torus part denoted by $\operatorname{tor}$
is the image over $A$ using $\operatorname{res}$.

\begin{lemma}\label{lem:walltests}
For $g\in G(\mathscr K_A)$ one has
\[
            g\in I(\Delta_A)\quad\Longleftrightarrow\quad
     g[\mathbf d]\in\GL_n(\Delta_A)\ \text{for every }\eta .
\]
Such $g$ also has $g[\mathbf w(s)]\in\GL_n(\Delta_A)$.
For either tuple $\mathbf a$, the matrix
$\operatorname{res}(g[\mathbf a])$ is triangular in the
order of the pairs $(a_b,h_b)$, with diagonal
$\mu_b(\operatorname{tor} g)$. The assertions hold also
for ordinary loops with $\vpi$ replaced by $z$ over any
coefficient algebra.
\end{lemma}
\begin{proof}
The entry condition is divisibility to order
$d_{\eta a}-d_{\eta b}$ at entry $ab$. Taking $\eta=b$
forces integrality and divisibility by $\vpi$ for entries
strictly lowering height. Conversely these conditions imply all
the entry conditions and the determinant is one. Group
equations descend by regularity of $\vpi$, or of $z$ for
ordinary loops.

Over a field the height filtration stabilizer inside $G$
is the positive Borel: remove the two Borel factors
of the finite Bruhat decomposition, which preserve the
filtration together with their inverses. The Weyl permutation
must weakly increase heights on each orbit of weights, hence preserves
them; as the weights span and the height
cocharacter is regular, the Weyl element is one.
For a general residue ring this argument on fields puts
the matrix in the open product cell $U^- T U^+$ over the
ring.

After removal of the torus and positive unipotent
factors, the difference of the negative factor from one
has entries only at strictly lower heights and preserves
the filtration, hence is zero. This proves the criterion
including nilpotents in the residue ring. It also recovers
the entry condition outside the monoid of positive simple roots,
since the positive Borel has support only in that monoid.

For an Iwahori element the product cell applies integrally,
since $\vpi$ belongs to the Jacobson radical by completeness,
and the negative root parameters are divisible by $\vpi$.
A term of weight shift $v\beta$ for $\beta>0$, $v>0$ has
wall difference at most $\lceil v s_*(\beta)\rceil\le0$.
A shift $-v\beta$ has difference at most $v$, compensated
by $\vpi^v$ from the parameter. This applies to every
root factor and inverse, proving the assertion on walls.
For either tuple a first index with smaller first coordinate in
$(a_b,h_b)$ acquires a positive power of $\vpi$ upon
conjugation. At equal first coordinates only positive
shifts can survive away from the torus diagonal. This
proves triangularity and identifies the diagonal,
also with $z$ in place of $\vpi$.
\end{proof}

The next calculation gives the comparison also on the
residue ring before mapping it to $A$. Write $D=\Delta_A$
and $t=\vpi$ over reduced $A$, or $D=A[[z]]$ and $t=z$
over any $A$. Write $D_0=D/t$. Choose a rational point
$p_s$ in the relative interior of the wall of the base
alcove, so that $\alpha(p_s)=-k_s$ and
$0\le\beta(p_s)\le1$ for every positive finite root.
Choose $r\ge1$ with $r p_s$ a cocharacter. In
$D^\sharp=D[w]/(w^r-t)$ use conjugation by
$(r p_s)(w)$ after inverting $w$. If the conjugate is
integral call its reduction modulo $w$ its wall reduction,
a group element over $D_0$.

\begin{lemma}\label{lem:wallquotient}
An element of $G(D[1/t])$ belongs to the Iwahori if and
only if its wall conjugate is integral and its wall
reduction belongs to $U_\alpha T$. The torus part in
this reduction is its usual reduction torus.
For $K$ in the Iwahori write the wall reduction as
$m_s(U)z_0$ with $U$ upper unipotent. Let $X,Y$ be
the reductions modulo $t$ of $\xi,\zeta\in\SL_2(D)$.

Then $\rho_s(\xi)^{-1} K\rho_s(\zeta)$ lies in the
Iwahori if and only if
\[
               H=X^{-1}U\,{}^{z_0}Y
                        \quad\text{is upper triangular},
\]
where the superscript scales the upper and lower entries
by $\alpha(z_0)$ and $\alpha(z_0)^{-1}$. In this case,
with $v=H_{11}$, its reduction torus $z_1$ satisfies
\begin{equation}\label{eq:wallratio}
            z_1=z_0\alpha^\vee(v),\qquad
            Y_{21}=\alpha(z_0)v X_{21}.
\end{equation}
\end{lemma}
\begin{proof}
Conjugation scales a root parameter by $w^{r\beta(p_s)}$.
For the Iwahori the negative parameters are divisible by
$t$. All conjugated factors are integral and the only
root which can survive reduction is $\alpha$, since
$p_s$ belongs to no other wall of the alcove. For a
rank-one step conjugation removes the scalings
(check on elementary matrices, then locally
by elimination at a unit pivot).

Suppose first that the reduction is one. The conjugate
belongs to the open product cell over $D^\sharp$ since
$w$ lies in the Jacobson radical. The original element
belongs to that cell over $D[1/t]$, since the cell is
torus stable and membership descends by the free extension
after localization: the ideal cutting out the
complement becomes the unit ideal, hence was already
the unit ideal. For a root coordinate $x_\beta$ in the
product, uniqueness and reduction give
\[
          w^{r\beta(p_s)}x_\beta\in wD^\sharp,\qquad
          x_\beta\in t^{\lceil(1-r\beta(p_s))/r\rceil}D ,
\]
the latter by the free power basis after clearing
denominators. The exponent is nonnegative on positive
roots and at least one on negative roots. The torus
coordinates descend with residue one by the same basis
criterion. This proves the kernel assertion. For a general
reduction in $U_\alpha T$, lift the torus by unit lifts
and the shear by an upper rank-one step, which belongs
to the Iwahori even at an affine node. Division reduces
to the kernel case.

The reduction of the comparison is $m_s(H)z_0$, and
$m_s(H)\in U_\alpha T$ forces $H$ upper
triangular: take a positive system with $\alpha$
simple. Over fields this follows by the two rank-one
Bruhat cells, since the Weyl lift is outside that Borel;
testing maximal ideals thus makes the upper-left pivot
a unit over $D_0$. Factor with this pivot into lower,
diagonal and upper factors. Uniqueness in the product
cell and the root immersion force the lower parameter
to vanish over the ring. The reverse implication is
immediate. Now determine the torus component and compare the lower
first entries in $XH=U\,{}^{z_0}Y$ to get
\eqref{eq:wallratio}. The unit $v$ is determined by the
torus ratio since the coroot is primitive for a simply
connected group.
\end{proof}

\subsection{Columns for the two reduced cokernels}\label{sub:generic35-3}

\sectionopening{In this subsection, we factor the two matrices as
in~\eqref{eq:inclusions} and identify their marked minors with determinants
on the reduced cokernels.}

Write $\widehat U$ for restriction of scalars of a matrix
over $\Delta_A$ in the power basis, and
$T_b=\widehat{\vpi^b 1_n}$ for $b\ge0$. We use the same
operation after inverting $\vpi$ and $p$ respectively.
It agrees with $\iota$ on ground group matrices and
commutes with $\Sigma$; the reduction of $\widehat U$
acts by multiplication by $\theta(U)$ on $(A[z]/z^e)^n$.
Moreover
\begin{equation}\label{eq:restrdet}
            \det\widehat U=\operatorname{Nm}(\det U),
\end{equation}
where the norm is the determinant of multiplication;
check this as a polynomial identity in the power-basis
coefficients over $\OO_*$. Over a splitting field of
the separable Eisenstein polynomial the scalar algebra
is a product of fields and the operator is block diagonal.
The identity descends by injectivity on the polynomial
ring and specializes to every coefficient algebra.

For the following constructions, allow arbitrary coefficient algebras. Let $L$ be an integral matrix over
$W(A)$ with $\det L=p^j v$ for a unit $v$. By a generating system
of length $j$ we mean an ordered list of $j$ columns $X_L$ in
$A^N$ whose images generate $\operatorname{coker}\bar L$.
For a diagonal shift
$\widehat{\Delta_{\mathbf a}}$ with $0\le a_b\le e$ take
the layers $0,\ldots,a_b-1$ in coordinate $b$, in a fixed
order. The spanning property follows by reduction modulo
$z^e$ and the determinant by~\eqref{eq:restrdet}, since
the norm of $\vpi$ is a unit times $p$. Use the empty
list for an invertible matrix. On products use
\begin{equation}\label{eq:prodcolumns}
                   X_{LM}=[\,X_L,\ \bar L X_M\,].
\end{equation}
Indeed write any vector modulo $\operatorname{im}\bar L$
and then the remaining preimage modulo
$\operatorname{im}\bar M$; the lengths add.

\begin{lemma}\label{lem:framedsplit}
Suppose $L$ has such a system of columns with $j=K_*$ or $j=K_*+1$
and $L Z=T_{W_*}$ for an integral matrix $Z$.
Let $E$ be the matrix of the $j$ marked coordinate columns.
There is a factorization $L=A_1D A_2$ with $A_1,A_2$
integral invertible and
\begin{equation}\label{eq:normalizecolumns}
                    E^{\mathsf t}\bar A_1^{-1} X_L=1_j .
\end{equation}
In particular the chosen columns are a basis of the
cokernel of $\bar L$.
\end{lemma}
\begin{proof}
Since $W_*\le e$ the matrix $T_{W_*}$ divides $p1$,
so there is an integral $C'$ with $LC'=p1$. The marked
columns belong to $\operatorname{im}\bar L$ by their
layer indices. Write
\[
       P'=1-EE^{\mathsf t},\qquad
       X'=X_L+E(1-E^{\mathsf t}X_L).
\]
Then $E^{\mathsf t}X'=1$ and $X'$ has the same classes
as $X_L$. Choose $C,Y$ with $X'C+\bar L Y=1$.
Take any integral lifts $\widetilde X',\widetilde Y$
and form
\[
    A_1=\widetilde X'E^{\mathsf t}+L\widetilde YP',
    \qquad H=C'\widetilde X'E^{\mathsf t}+\widetilde YP' .
\]
We have $A_1D=LH$. On first digits $A_1$ sends $E$
to $X'$ and each complementary vector $z$ to $z-X'Cz$.
This is invertible using $X'A^j\oplus P'A^N$ in the
target, so $A_1$ is invertible.

Taking determinants
and comparing digit $j$ gives
\[
        (\overline{\det A_1})^{p^j}
                         =(\bar v\,\overline{\det H})^{p^j}
\]
by~\eqref{eq:wittops}. Hence $H$ too is invertible, even
if $p^j$ cannot be cancelled. Put $A_2=H^{-1}$.
The map $E^{\mathsf t}\bar A_1^{-1}$ identifies the
cokernel with $A^j$ and takes $X'$ to the unit matrix,
proving~\eqref{eq:normalizecolumns}.
\end{proof}
For a square $R L_x=L_y T$ of the type in
Theorem~\ref{th:marksquares} write
\[
          \bar R X_{L_x}=X_{L_y}C+\bar L_y Y .
\]
By~\eqref{eq:normalizecolumns} the matrix $C$ is the marked
diagonal block of $\bar A_{1,y}^{-1}\bar R\bar A_{1,x}$.

Thus $m_A=m_L:=\det C$ is the determinant
of this action on the cokernels with their chosen generators, and likewise
$m_B=m_M$. Hence, for fixed columns, the
choice of lifts or splittings in Lemma~\ref{lem:framedsplit}
has no effect on the section values, by taking
$R=T=1$ in~\eqref{eq:minorpowers}. This proves naturality
also for choices of splittings made after base change.

In a composite of squares on consecutive factors the
determinant on the columns~\eqref{eq:prodcolumns} is the
product of the determinants for those factors: write the error $Y$ of the first comparison in the next
target columns plus the image of the next matrix. The
former contributes only to the lower left block in the
combined system of columns, the latter to the image of the product.
The next columns contribute the lower diagonal block by
the next square. This proves the rule whenever the indicated
comparisons of the chosen columns have been made on the factors and the
final columns give a basis.

\subsection{A family and its two inclusions}\label{sub:generic35-4}

\sectionopening{In this subsection, we verify the integral relations
in~\eqref{eq:framedpair} for the two matrices at each chamber.}

Let $A$ again be reduced, complete and separated for a
radical ideal $J$ (here the ideal
of definition of the family). Use
\begin{equation}\label{eq:mixedfamily}
 \begin{gathered}
 h\in I(\Delta_A),\qquad \xi_j\in\SL_2(\Delta_A),\qquad
 g_j=\rho_{s_j}(\xi_j),\qquad R_i=h g_1\cdots g_i,\quad R_0=h,\\
 a\in G(\mathscr K_A),\qquad \Sigma(a)R_l=a\bmod J .
 \end{gathered}
\end{equation}
The last equality is over $\mathscr K_{A/J}$.
Require the poles of $\gamma^{-1}a$ and its inverse to be
at most $4d\rho$ for some $\gamma\in G(F)$. Geometric
paths use $A=k,J=0$, or an algebraically closed extension.
Their chambers are represented by
$c_i=\Sigma(a)R_i=aR_l^{-1}R_i$. Use the position
\[
                         p_i=\Sigma(R_i^{-1}R_l)R_i .
\]

For each cut $0\le i\le l$ and column $\eta$ put
\begin{equation}\label{eq:cutpair}
 \begin{aligned}
 O_i&=\gamma^{-1}a R_l^{-1}R_i\Delta_{\mathbf d},&
 Z_i&=p_i^{-1}[\mathbf d],\qquad \mathcal M_i=\vpi^{B_*} Z_i,\\
 F_i^{\rm off}&=\widehat{\vpi^{S_*} O_i},&
 L&=T_{B_*},\qquad M=\widehat{\mathcal M_i}.
 \end{aligned}
\end{equation}
The upper index on $F_i^{\rm off}$ distinguishes this
matrix from the functions of Theorem~\ref{th:flageq}.
We use this matrix for $F$ and $\iota(\gamma)$ for
the ground matrix in~\eqref{eq:framedpair}.
Here $R_l^{-1}R_i=(g_{i+1}\cdots g_l)^{-1}$, so $O_i$
and its inverse have poles at most $4d\rho+2dl+1\le S_*$.

Both poles of $Z_i$ are $\le dl+2$ since each step occurs once. Thus $F_i^{\rm off}$
divides $T_{2S_*}$ and $M$ divides $T_{2B_*}$ on the
left, with complementary integral factors commuting with
the scalar shifts. The determinants before restriction of
scalars are $\vpi^{n S_*+\sum_a d_{\eta a}}$ for the
first matrix and $\vpi^{nB_*}$ for both other matrices.
By~\eqref{eq:restrdet} the index of $F$ is
\begin{equation}\label{eq:offsetindex}
                     n S_*+\sum_a d_{\eta a},
\end{equation}
independent of the cut, the family and the choice of
$\gamma$ for fixed $\eta$. Both lengths for $L,M$ are $K_*$.

Modulo $J$, $aR_l^{-1}=\Sigma(a)$ gives
$\Sigma(O_i)=O_i Z_i$. Multiply by $\vpi^{S_*+B_*}$
and restrict scalars to get $\Sigma(FL)=FM$ over
$W(A/J)$ by reducedness. Also $FL$ divides $T_{2S_*+B_*}$
and thus $P=T_{W_*}$, with
$P'=\widehat{(p/\vpi^{W_*})1_n}$ satisfying $PP'=p1$.
Since $v_p(\det P)=nW_*=m_*$, all the
requirements of~\eqref{eq:framedpair} hold.

\subsection{Integral factorizations and generators of the cokernels}\label{sub:generic35-5}

\sectionopening{In this subsection, we construct ordered generators for both
cokernels and apply Lemma~\ref{lem:framedsplit} to obtain bases.}

For each wall take the diagonal shifts with exponents
\[
 e_a^+(s)=d+1+w_{\eta a}(s)-d_{\eta a},\qquad
 e_a^-(s)=d+1+d_{\eta a}-w_{\eta a}(s).
\]
Here $e_a^\pm(s)\ge0$ and $e_a^+(s)+e_a^-(s)=2(d+1)$.
Before restriction of scalars write
\begin{equation}\label{eq:shiftword}
\begin{aligned}
 J_s(\xi)&=\Delta_{\mathbf e^+(s)}m_s(\xi^{-1})
                           \Delta_{\mathbf e^-(s)},\\
 \mathcal M_i&=J_{s_i}(\xi_i)\cdots J_{s_1}(\xi_1)
         \big(\vpi^{P_*} h^{-1}[\mathbf d]\big)
         J_{s_l}(\Sigma\xi_l)\cdots J_{s_{i+1}}(\Sigma\xi_{i+1}).
\end{aligned}
\end{equation}
Indeed for a weight shift $v\alpha$ the difference of
wall ceilings is exactly $v k_s$ by integer translation,
so $\rho_s(\xi)[\mathbf w(s)]=m_s(\xi)$, as
checked on elementary unipotents, which generate locally
by elimination at a unit pivot over the local rings.
Hence
\[
          J_s(\xi)=\vpi^{2(d+1)}\rho_s(\xi)^{-1}[\mathbf d].
\]
Taking the inverse of the first $i$ steps, followed by $h^{-1}$ and then the
inverse of the Frobenius twist of the remaining steps,
gives~\eqref{eq:shiftword}. The exponents sum to $B_*$.

For $L$ use the coordinate layers below $B_*$. For $M$
use~\eqref{eq:prodcolumns} on~\eqref{eq:shiftword}.
At each step use the columns of the two diagonal shifts; the intermediate
invertible factor contributes none. For $\vpi^{P_*}h^{-1}[\mathbf d]$
only the scalar shift contributes columns. These
columns have total length $K_*$ by the sums of the shifts.
Both matrices divide $T_{W_*}$, so the splittings of
Lemma~\ref{lem:framedsplit} apply. Denote by
$\mathbf b_{i,\eta}$ the resulting corrected list, with
common degree $\nu$ and determinant exponent
$\delta_0=N\nu$. Each list generates the unit ideal.

These lists are independent of $\gamma$ and natural for
maps of the complete pairs. More strongly, consider specialization to a possibly nonreduced algebra
$S$ with a radical nilpotent ideal $\mathfrak a$. Suppose
the ideals of definition of two families map into
$\mathfrak a$, their matrices $h,\xi_j$ agree entrywise
in $\Delta_S$ and the two matrices $a$ agree over $\mathscr K_{S/\mathfrak
a}$. Only this last comparison is made after inverting the uniformizer. Then
the
pulled-back lists agree. Indeed use the actual integral
matrices and chosen columns from the original rings. The entries
of the middle product are
\[
             \vpi^{P_*+d_{\eta b}-d_{\eta a}}(h^{-1})_{ab}
\]
with nonnegative powers, and its chosen columns are those of
the scalar shift. Thus both the product and all the
columns specialize equally without having to divide by
$\vpi$ in $S$. With $R=T=1$ the squares are equalities.
Use $\delta=1$ in~\eqref{eq:frameagree}, clearing the
denominators of $\iota(\gamma_y^{-1}\gamma_x)$ by a power
of $p$. The two matrices $a$ agree in the required sense, since
their rational identities modulo $\mathfrak a$ are
integral identities after clearing, by reducedness of
$S/\mathfrak a$. Both cokernel determinants are one, so use
Theorem~\ref{th:marksquares} on $(S,\mathfrak a)$, which
is complete because $\mathfrak a$ is nilpotent. The same
argument with the target ideal for maps of reduced complete
pairs proves naturality and independence of origin.

\subsection{The determinants for a change of path}\label{sub:generic35-6}

\sectionopening{In this subsection, we compute the factors
in~\eqref{eq:minorpowers} separately for each step of a gallery.}

For $K\in I(\Delta_A)$ and tuples $\mathbf a,\mathbf a'$
of the types in Lemma~\ref{lem:walltests} use
$e'_b=c+a_b'-a_b$ with $0\le e'_b\le e$. We have
\[
             K[\mathbf a]\Delta_{\mathbf e'}
                    =\Delta_{\mathbf e'}K[\mathbf a'] .
\]
The action on the corresponding reduced shift columns
has determinant
\begin{equation}\label{eq:wallminor}
       \prod_b\mu_b(z_0)^{e'_b}
            =\left(\sum_b(a_b'-a_b)\mu_b\right)(z_0),
              \qquad z_0=\operatorname{tor} K .
\end{equation}
Indeed order by layers, since multiplication in the
truncated polynomial ring does not lower the $z$-exponent.
At layer $u$ retain the indices with $u<e'_b$ in the
residue matrix. Lemma~\ref{lem:walltests} gives the diagonal
characters, and the uniform exponent $c$ cancels because
the determinant of the original representation is one.
In particular the determinant for $T_{B_*}$ is one and
those for the two shifts of a step give respectively
$\lambda_{\eta,s}(z_0)$ and its inverse.

Let $P_U$ be multiplication by $\theta(U)$ on the first
$B_*$ layers, that is on $(A[z]/z^{B_*})^n$, for a
matrix $U$ over $\Delta_A$. Set $T_x=P_{\mathcal M_x}$
for the right inclusion at a fixed cut and column of a
family $x$. For later use consider the general comparison
with
\begin{equation}\label{eq:shiftcomp}
 R=T=\widehat U,\qquad
 U\mathcal M_x=\mathcal M_y\Sigma(U),\qquad
 U\in\GL_n(\Delta_A),\qquad \det P_U=1,
\end{equation}
and the required agreement~\eqref{eq:frameagree}.
The first square holds by commutation with the scalar
shift, with determinant one on its cokernel. Let
$v=m_M$ for the determinant on the second cokernel with its chosen generators.

Then Theorem~\ref{th:marksquares} and direct reduction
of the second square give, respectively,
\begin{equation}\label{eq:basiccomp}
            \mathbf b(y)=v^{\delta_0}\mathbf b(x),
            \qquad T_y P_U^{[Q]}=P_U T_x .
\end{equation}
Here the second identity of~\eqref{eq:basiccomp} uses
the action of the right matrix on the first $B_*$ layers,
whereas $v$ is the determinant in the ordered basis of the full cokernel.

\begin{prop}\label{prop:gallerycomp}
Suppose two families $x,y$ over $(A,J)$ are related by
$\kappa\in G(\mathscr K_A)$ and $\delta\in\Gamma$ with
\begin{equation}\label{eq:galleryiso}
 \begin{gathered}
 \Sigma(\kappa)R_l^y=R_l^x\kappa,\qquad
 a_y=\delta a_x\kappa\bmod J,\qquad
 k_i=(R_i^x)^{-1}\Sigma(\kappa)R_i^y,\\
 K_i=\Sigma(k_i)\in I(\Delta_A),\qquad z_i=\operatorname{tor} K_i,
 \qquad z_j=z_{j-1}\alpha_{s_j}^\vee(u_j),\qquad u_j\in A^\times .
 \end{gathered}
\end{equation}
Here $\alpha_{s_j}^\vee$ is
the coroot of the finite root of that wall. Set
$q_{ij}=1$ if $j\le i$ and $q_{ij}=Q$ otherwise. Then
\begin{equation}\label{eq:basicweight}
     \mathbf b_{i,\eta}(y)^{[Q]}
        =\prod_{j=1}^l u_j^{-\delta_0 h_{\eta,s_j} q_{ij}}\,
                                    \mathbf b_{i,\eta}(x)^{[Q]} .
\end{equation}

If $\operatorname{res}((\xi_j)_{21})=0$ in a family, the
adjacent lists at $j-1,j$ have zero cross differences,
i.e.\ all $2\times2$ minors of the two lists vanish.
\end{prop}
\begin{proof}
We have $k_l=\kappa$ and
\[
 K_j\Sigma((g_j^y)^{-1})=\Sigma((g_j^x)^{-1})K_{j-1},
 \qquad K_0\Sigma(h_y^{-1})=\Sigma(h_x^{-1})\Sigma(K_l).
\]
For the second equality use $k_0=h_x^{-1}\Sigma(\kappa)h_y$.
The coroot condition in~\eqref{eq:galleryiso}
already follows from the first equality by
Lemma~\ref{lem:wallquotient} and reduction to $A$.
Only $K_i$ is required to lie
in the Iwahori. For example over $A=k[X]$ the coefficient
$V([X])$ has zero initial digit but is not divisible by
$\vpi$, since in $W(A)/pW(A)$ its class is nonzero
by~\eqref{eq:wittops}, while its twist is divisible by $p$;
so in $\SL_2$ the lower unipotent with that parameter
satisfies the Iwahori criterion after twisting only.

Compare the $Q$-twist of $y$ as source with the $Q$-twist
of $x$ as target in~\eqref{eq:shiftcomp}. Use
$U=K_i[\mathbf d]$. For the inverse factors with $j\le i$
in~\eqref{eq:shiftword}, pass from $K_j[\mathbf d]$
through the first shift to $K_j[\mathbf w(s_j)]$.
The first of the displayed identities gives the square
on the unscaled inverse rank-one matrices, passing to
$K_{j-1}[\mathbf w(s_j)]$. Pass through the second shift
to $K_{j-1}[\mathbf d]$. The middle product uses the
second identity. For the inverse factors with $j>i$ use $\Sigma(K_j)$
instead of $K_j$, ending at $\Sigma(K_i)[\mathbf d]$.
This proves the integral square. On the reduced quotient
\[
 \delta^{-1} a_y(R_l^y)^{-1}R_i^y
                    =a_x(R_l^x)^{-1}R_i^x k_i .
\]
Apply $\Sigma$, multiply on the right by $\Delta_{\mathbf d}$
and multiply by $\vpi^{S_*}$. After restriction of scalars
and clearing the ground denominators this is
\eqref{eq:frameagree} in the chosen direction, with
$\iota(\delta^{-1})\in\Gamma'$. This uses the
Iwahori condition on $K_i$, not on $k_i$.

By~\eqref{eq:wallminor}, $\det P_U=1$ and the determinant of
the middle shift is one. For $j\le i$ the two shifts at step $j$ contribute the ratio
$\lambda_{\eta,s_j}(z_j)/\lambda_{\eta,s_j}(z_{j-1})
=u_j^{h_{\eta,s_j}}$. For $j>i$ the ratio is its $Q$-th power. Multiplying
the determinants on the successive cokernels gives
\begin{equation}\label{eq:vminor}
                    v=\prod_j u_j^{h_{\eta,s_j} q_{ij}} .
\end{equation}

To interpret the twist as a map of $k$-algebras, give
the target $A$ the scalar embedding obtained by raising
the original one to $Q$, so that $x\mapsto x^Q$ on the
coefficient algebra is a map to this target. The ground
$\mathbf F_Q$-embedding is unchanged, and the displayed
matrices and their chosen columns pull back to the indicated twists.
By naturality this gives the $Q$-powers of the old
section values, so~\eqref{eq:basiccomp} from the
twist of $y$ to that of $x$ proves
\eqref{eq:basicweight}, including the negative sign.

If $\operatorname{res}((\xi_j)_{21})=0$, the lower entry
is a multiple of $\vpi$ plus a constant power-basis
coefficient with zero first digit. After $\Sigma$ the
latter is divisible by $p$, by deleting that digit and
raising the rest to $Q/p$. Hence $K=\Sigma(g_j)$
belongs to $I(\Delta_A)$. For a finite node this follows
from upper triangular reduction. For an affine node the
upper entry acquires a factor $\vpi$ and the lower one
is divided by $\vpi$. The scaled matrix reduces to lower
triangular for the negative highest root, giving the
positive Borel. Directly from $R_j=R_{j-1}g_j$ we get
\[
       K[\mathbf d]\Sigma(\mathcal M_j)
              =\Sigma(\mathcal M_{j-1})\Sigma(K[\mathbf d]).
\]

The twisted offsets are related by right multiplication
by $K[\mathbf d]$ using the same origin, so
\eqref{eq:shiftcomp} compares the twisted later cut
to the twisted earlier one. The determinant $v$ is a
unit common to all coordinates of this degree, so the
cross differences have zero $Q$-powers, hence vanish by reducedness.
\end{proof}

\subsection{A common translation and the tangent directions}\label{sub:generic35-7}

\sectionopening{In this subsection, we use Theorems~\ref{th:latticepair}
and~\ref{th:marksquares} to recover a common arithmetic translation and
detect infinitesimal changes of the path.}

At cut $i$ let $\mathbf b_i$ be the product list made
from $m_\eta$ copies of $\mathbf b_{i,\eta}$ for each
$\eta$ (all products, with separate choices
in the different copies). These lists generate the unit
ideal. Over a field, proportionality implies proportionality
in each factor. Choose a nonzero product and vary one
coordinate while dividing by the original product. Over
dual numbers the same argument applies with a product
which is a unit; no multiplicity is inverted in the residue field.

\begin{theorem}\label{th:galleryseparate}
Consider geometric paths as in~\eqref{eq:mixedfamily}.
Two such paths have proportional lists $\mathbf b_i$
at every cut if and only if for one $\delta\in\Gamma$
\begin{equation}\label{eq:allcuts}
                   \delta c_i^x I=c_i^y I
                          \quad(0\le i\le l),
\end{equation}
where $I=I(\Delta_k)$ over the geometric field.
Moreover deform a path over $A=k[[Y_1,\ldots,Y_l]]$,
$J=(Y_1,\ldots,Y_l)$, by replacing
\[
             \xi_j\longmapsto \xi_j n_-([Y_j]),\qquad
            n_-(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix},
\]
keeping $h,a$ fixed, where $[t]$ denotes the Witt
lift with first digit $t$ and all others zero. Then the joint projective differential of the lists on this
family is injective at the origin.
\end{theorem}
\begin{proof}
Use common origins $\gamma_x,\gamma_y$ for all cuts and
all columns of their respective paths. Fix $i,\eta$.
By~\eqref{eq:offsetindex} the determinant indices agree,
so Theorem~\ref{th:marksquares}(2)
and~\eqref{eq:gammaF} give an integral invertible $R$ and
$u\in\Gamma'$ such that
\begin{equation}\label{eq:offcomp}
        \iota(\gamma_y) F_y^{\rm off} R
                   =u\,\iota(\gamma_x) F_x^{\rm off}.
\end{equation}
Multiply on the right by the integral complement of
$F_x^{\rm off}$ to $p1$, which exists since $2S_*\le e$.
Then $p\iota(\gamma_y)^{-1}u\iota(\gamma_x)$
is integral over the ground valuation ring, since it is
integral over the Witt ring of the geometric field and
the valuation restricts to the given one. By~\eqref{eq:near},
$u=\iota(\delta_{i,\eta})$ for some
$\delta_{i,\eta}\in\Gamma$.

Cancelling in~\eqref{eq:offcomp} over the fraction field,
we see that $R$ is restriction of scalars of
\[
                V=\big((c_i^y)^{-1}\delta_{i,\eta} c_i^x
                                                       \big)[\mathbf d].
\]
Applying $R$ to layer zero of each coordinate gives
all the entries of $V$ as integral power expansions,
and $\det V=1$. Now
\[
           \gamma_y^{-1}\delta_{i,\eta}\gamma_x
                      = O_i^y V (O_i^x)^{-1}
\]
has both poles at most $2S_*$. For any two resulting
elements of $\Gamma$ the $\gamma_x$-conjugate of their
quotient thus has both poles at most $4S_*\le100d\rho$.
By invariance of trace and Theorem~\ref{th:latticepair}(1)
the quotient is one. Apply Lemma~\ref{lem:walltests} at
each cut to this common choice $\delta$ to obtain
\eqref{eq:allcuts}.

Conversely, put $\kappa=a_x^{-1}\delta^{-1}a_y$. The two
endpoint identities give
$\Sigma(\kappa)R_l^y=R_l^x\kappa$. Now
$k_i=(c_i^x)^{-1}\delta^{-1}c_i^y$ belongs to $I$.
Apply Lemma~\ref{lem:wallquotient} to
$k_j=(g_j^x)^{-1}k_{j-1}g_j^y$. Equation~\eqref{eq:wallratio}
gives the consecutive coroot ratios, hence also their
$Q$-powers for the $K_j$, and
Proposition~\ref{prop:gallerycomp} gives proportionality,
using injectivity of $Q$-power on the field.

For the differential write $Y_j=\epsilon v_j$ over
$S=k[\epsilon]/\epsilon^2$. A zero differential means
proportionality with the constant vector on every cut
(divide by a unit coordinate), so Theorem~\ref{th:marksquares}(3) applies for each
$i,\eta$ over $S$ with ideal $(\epsilon)$.

Suppose that after this substitution
\[
     \mathcal M=\Delta_{\mathbf a}L_1 H,\qquad
     0\le a_b\le e,\qquad L_{1,0}=1,
       \qquad \mathcal M_0 Y=\vpi^e 1 ,
\]
where subscript zero means constant term, $L_1$ is
integral and $H,Y$ are integral constant matrices.
Then
\begin{equation}\label{eq:tangentry}
       \operatorname{res}((L_1)_{ab})=0\qquad(a_a<a_b).
\end{equation}
Indeed cancellation in the constant valuation ring gives
$HY=\diag(\vpi^{e-a_b})$. The columns of
$\overline{\widehat Y}$ are in the kernel of
$\overline{\widehat{\mathcal M_0}}$, so the variation
criterion gives $\theta(\mathcal M Y)=0$ by~\eqref{eq:digit0}.
The $ab$ entry is
$z^{a_a+e-a_b}\theta((L_1)_{ab})$ modulo $z^e$.
Reading the coefficient of degree $a_a+e-a_b<e$ proves
\eqref{eq:tangentry}, without cancellation
on the dual numbers.

Take the first $j$ for which $v_j\ne0$ and the cut
$i=j$. In~\eqref{eq:shiftword} the earlier steps are
constant and all later steps are twisted, hence also
constant over $S$. The leftmost inverse step gives
\[
         \mathbf a=\mathbf e^+(s_j),\qquad
         L_1=x_{-\alpha}(-[\epsilon v_j]).
\]
All other factors form an integral constant matrix $H$.
The complement $Y$ exists by divisibility of the scalar
shift of exponent $2B_*\le e$ by $\mathcal M_0$, and
the exponents of the first shift are at most $2(d+1)\le e$.

The tangent of the root map $x_{-\alpha}$ is nonzero in
the residue field by primitivity for simple roots and
integral Weyl conjugation in Section~\ref{sec:model}.
Torus equivariance puts the nonzero linear entries at pairs
$a,b$ with $\mu_a-\mu_b=-\alpha$. Fix one such entry
and take $\eta=b$. By~\eqref{eq:walltuple},
\[
              a_a-a_b=-k_{s_j}-\one_{h_a<h_b}<0 .
\]
For a finite simple root the indicator is one, and for
the negative highest root $k_{s_j}=1$. Thus the nonzero
multiple of $\epsilon v_j$ in this entry contradicts
\eqref{eq:tangentry}. Hence all $v_j=0$, whether
or not chambers repeat.
\end{proof}

\section{Sections measuring the position at a cut}\label{sec:row}

\sectionopening{In this section, we construct sections whose vanishing
detects the rational chambers of Section~\ref{sec:gallpair} and estimate
their orders of vanishing.}

We follow the modification and resultant argument of \textit{constantterm} \cite{CT}.
The degree of the reduced resultant in each block of coefficients will give a
bound, independent of the field, for the ratio of the weight to the order of
vanishing.

\subsection{One more column}\label{sub:generic36-1}

\sectionopening{In this subsection, we enlarge each marking
of~\eqref{eq:cutpair} by one column while retaining the same rational bound
in~\eqref{eq:framedpair}.}

At one cut and one column index $\eta$ write $x$ for
the data of~\eqref{eq:cutpair} with the indicated cokernel bases.
For either marking use the common degree of
Corollary~\ref{cor:displaylists}. Write $\delta_1=N\nu$
for the determinant exponent with $K_*+1$ marked columns,
retaining $\delta_0$ for that with $K_*$ columns. The argument
also works with separate admissible degrees for the two
markings. The construction of integral matrices and cokernel bases
applies after base change to any complete pair as in
Section~\ref{sec:evaldisplay}, carrying the ideal of
definition into the new one.

Fix a position $o$ among the $N$ power-basis coordinates,
and let $D_o$ have diagonal $p$ there and one elsewhere.
Take a covector $w$ on the first $B_*$ layers, of length
$K_*$, having a unit entry. Extend it by zeros on the
remaining layers and take it as $e_o^*\bar g$
for an invertible Witt matrix $g$: replace one standard covector
of the identity at a unit pivot, permute the covectors and lift
the entries. Keep $F^{\rm off}$ and the rational origin fixed, and put
\begin{equation}\label{eq:morecolumn}
    E_o(g)=\Sigma(g^{-1})D_o,\qquad
    L'=L E_o(g),\qquad M'=M\Sigma(E_o(g)).
\end{equation}
Give $E_o(g)$ the single column of
$\overline{\Sigma(g^{-1})}$ at $o$ as its chosen column. Use its
twist for the other factor and~\eqref{eq:prodcolumns}
for the products.

In $e_o^*gT_{B_*}$ all initial digits vanish since
multiplication by $z^{B_*}$ has image in the omitted
layers. By~\eqref{eq:wittops} the corresponding coordinate functional applied to
$\Sigma(g)T_{B_*}$ is divisible by $p$. Thus
$D_o Z=\Sigma(g)T_{B_*}$ for integral $Z$, and
$E_o(g)Z=T_{B_*}$. Its twist likewise divides $T_{B_*}$.
Hence
\[
        L'\mid T_{2B_*},\qquad M'\mid T_{3B_*},\qquad
        F^{\rm off}L'\mid T_{2S_*+2B_*}.
\]
Here $C\mid D$ means $CZ'=D$ with an integral matrix $Z'$.
For the second assertion multiply first by the complement
of the twisted extra factor, obtaining $MT_{B_*}$. Then
multiply by the complement of $M$ to $T_{2B_*}$, which
commutes with $T_{B_*}$ since it is a mixed matrix under
restriction of scalars. The other assertions follow
similarly, without commuting the extra factor with
the shift. Both new lengths are $K_*+1$. The comparison
$\Sigma(F^{\rm off}L')=F^{\rm off}M'$ modulo the ideal
of definition is inherited from the original one.
Thus $P=T_{W_*}$ still works, and the factorizations follow from
Lemma~\ref{lem:framedsplit}. Write $p_\lambda(x,w;g)$
for the resulting corrected coordinates with the new
marking.

\subsection{Change of the auxiliary covector}\label{sub:generic36-2}

\sectionopening{In this subsection, we express the new coordinates as
homogeneous polynomials in a covector and compute the effect of the
comparison in~\eqref{eq:shiftcomp}.}

Suppose~\eqref{eq:shiftcomp} holds, with the offset
agreement there, and suppose $U=\Sigma(U_1)$ for an
integral invertible mixed matrix $U_1$. Assume the two
chosen covectors satisfy
\[
                  w'P_{U_1}=c w,\qquad c\in A^\times .
\]
In $H=g'\widehat{U_1}g^{-1}$ the covector $e_o^*\bar H$
is $c\,e_o^*$, since projection
to the first $B_*$ layers intertwines the full multiplication
operator with $P_{U_1}$. We obtain integral identities
\begin{equation}\label{eq:rowcomp}
     \Sigma(H)D_o=D_o T',\qquad
     \widehat U E_o(g)=E_o(g')T'.
\end{equation}

To form $T'$ divide the off-diagonal entries with first index $o$
of $\Sigma(H)$ by $p$ using the shifted digits,
multiply those in column $o$ by $p$, and keep the diagonal
entry. Thus $\bar T'$ is block triangular with $c^Q$ on
the given axis and an invertible complementary block.
The determinant on the added column in the first
comparison is the $o,o$ entry $c^Q$ of
$\overline{\Sigma(H)}$, since the remaining coordinates
go into the image of the target inclusion. Its twist in
the second comparison contributes $c^{Q^2}$.

Compose the squares using the column rule of
Section~\ref{sec:gallpair}. The determinants for
$L',M'$ are $c^Q$ and $v c^{Q^2}$ respectively, where
$v$ is as in~\eqref{eq:basiccomp}. Thus~\eqref{eq:minorpowers}
gives
\begin{equation}\label{eq:rowdegree}
      p_\lambda(y,w';g')=v^{\delta_1}c^{d_r}p_\lambda(x,w;g),
                    \qquad d_r=Q(Q-p^2)\delta_1>0 .
\end{equation}
Taking the identity comparison with $c=1$ gives
independence of the completion $g$. All these operations
also work after specialization with nilpotent ideal of
definition: the equalities of the old integral squares
and the chosen columns are specialized as such, and the
new division in~\eqref{eq:rowcomp} uses existence of the
indicated quotient, with no cancellation of $p$.

\begin{lemma}\label{lem:rowpoly}
For each $\lambda$ there is a natural homogeneous
polynomial $P_\lambda(x)(w)$ of degree $d_r$ in the
$K_*$ coordinates of $w$ which gives~\eqref{eq:rowdegree}
where a unit pivot exists. In particular, under the
same comparison, as a polynomial identity,
\[
           P_\lambda(y)(w)=v^{\delta_1}P_\lambda(x)(wP_{U_1}).
\]
\end{lemma}
\begin{proof}
Work first modulo any positive power of the ideal of
definition, writing $S$ for the quotient. Adjoin the
covector of indeterminates and invert $w_a$ for one coordinate
at a time. These algebras are complete for the extended
nilpotent ideal. Naturality of the section evaluation
and independence of the completion give common elements
on the overlaps. Inside the Laurent polynomial algebra,
\[
             \bigcap_{a=1}^{K_*} S[w,w_a^{-1}]=S[w],
\]
as $K_*\ge2$ and Laurent monomials are a basis over
any ring. Scaling with an invertible indeterminate in
\eqref{eq:rowdegree} leaves only terms of degree $d_r$.
The polynomials are compatible over the successive
quotients; as there are finitely many monomials of
this degree, we obtain a polynomial over the complete
base with these reductions. This construction is natural,
and evaluation at a covector with a unit entry gives the
claimed values by separation. The comparison follows
at every level on the universal open $w_a\ne0$ by covering
also by the unit loci of entries of $wP_{U_1}$, which
generate the same ideal as the entries of $w$. Since
localization at $w_a$ is injective on the polynomial
ring, this gives the full polynomial identity.
\end{proof}

Write $x^{(j)}$ for the $j$-fold twist, using the
$Q^j$-power of the scalar embedding as in the proof of
Proposition~\ref{prop:gallerycomp}. Put
\begin{equation}\label{eq:twistedrows}
 \begin{aligned}
       G_\lambda(x)(w)&=P_\lambda(x^{(1)})(w),\\
       F_\lambda(x)(w)&=P_\lambda(x^{(2)})(w T_x).
 \end{aligned}
\end{equation}
These are polynomials in the original coordinates of $w$:
only the data and scalar structure are twisted, and
$w$ still has degree one.
For any~\eqref{eq:shiftcomp}, without requiring an
antecedent for $U$, the matrices on its two successive
twists are $\Sigma(U)$ and $\Sigma^2(U)$, and their
determinants on the right cokernels are $v^Q$ and $v^{Q^2}$.

By Lemma~\ref{lem:rowpoly},
\begin{equation}\label{eq:tworowtrans}
 \begin{aligned}
       G_\lambda(y)(w)&=v^{Q\delta_1}G_\lambda(x)(wP_U),\\
       F_\lambda(y)(w)&=v^{Q^2\delta_1}F_\lambda(x)(wP_U).
 \end{aligned}
\end{equation}
For the second formula use
$T_y P_{\Sigma(U)}=T_y P_U^{[Q]}=P_U T_x$
from~\eqref{eq:basiccomp}. In particular if the original
comparison of paths was between twisted data, the two
twists used here are additional.

\subsection{A reduced resultant in arbitrary characteristic}\label{sub:generic36-3}

\sectionopening{In this subsection, we prove the degree and invariance
properties of the resultant used to eliminate the covector
in~\eqref{eq:twistedrows}.}

\begin{lemma}\label{lem:rowresult}
Let $b\ge2$ and $d_r>0$. For $b$ homogeneous forms in
$b$ variables of degree $d_r$ over $k$, a single
irreducible polynomial $\mathcal R$ in their coefficients
vanishes exactly when they have a common projective zero,
over any algebraically closed extension.
Its degree in the coefficients of each form is
\begin{equation}\label{eq:resh}
                         h_{\rm res}=d_r^{\,b-1}.
\end{equation}
It is invariant under simultaneous determinant-one
linear substitution of variables over every $k$-algebra.

If $F$ is a nonzero form and $(G_\lambda)$ a finite
list of forms with no common projective zero, all of
this degree over an algebraically closed extension, then
\begin{equation}\label{eq:resgrid}
      \mathcal R\left(F,\sum_\lambda c_{2\lambda}G_\lambda,
                     \ldots,\sum_\lambda c_{b\lambda}G_\lambda\right)
                                \ne0
\end{equation}
for some $c$ with entries in any prescribed subset of
$k$ of cardinality $h_{\rm res}+1$.
\end{lemma}
\begin{proof}
Let $m$ be the number of monomials of degree $d_r$.
Use independent coefficients on affine space of dimension
$bm$. In its product with $\mathbf P^{b-1}$ impose the
vanishing of the $b$ forms at $[X_1:\cdots:X_b]$.

The incidence scheme is integral of dimension $bm-1$:
on $X_j=1$ one solves for the coefficient of
$X_j^{d_r}$ in each form, leaving an affine space in the
remaining coefficients and the point coordinates, and these
charts have dense common intersections.

Take $E\subset k$ with $|E|=d_r$ and
specialize the last $b-1$ forms to
\[
                 \prod_{a\in E}(X_i-aX_b),
                        \qquad 1\le i\le b-1 .
\]
Their zero scheme is the reduced grid $E^{b-1}$ on
$X_b=1$, by pairwise comaximality of the distinct linear
factors in each variable, with no points on $X_b=0$.
Fix a grid point $u$. Choose the first form to vanish
at $u$ alone on this grid, by taking a linear form
through $u$ missing the other finitely many points and
multiplying by $X_b^{d_r-1}$. The fibre of the incidence
over the resulting coefficient tuple is a single reduced
point.

The projection of the incidence is finite in a
neighbourhood of that tuple: put
$L=(b-1)(d_r-1)+1$. At $X_b=0$ the last $b-1$ forms
specialize to pure powers, whose multiples span all
forms of degree $L$ in $b-1$ variables. Invert a
full-rank minor for this spanning property. Over the
resulting open the incidence still misses $X_b=0$.
On the chart $X_b=1$ the relations express every monomial
of degree $L$ as a combination of lower degrees, and
induction shows that its algebra is finite as a module
over the base. At our tuple the unit generates that
algebra on the fibre. Nakayama's lemma applied to the
finite cokernel of the structural map at the tuple
\cite[Lemma 20.1(2), tag 00DV, p.~40]{CA} gives surjectivity
after further shrinking. Hence the projection is a closed
immersion near this tuple.

In particular the field generated by the coefficient
functions on the incidence has transcendence degree
$bm-1$, and their prime ideal of relations is generated by
one irreducible polynomial $\mathcal R$: choose
$bm-1$ of them algebraically independent and take the
primitive minimal polynomial relation of the remaining
coefficient. Every relation is divisible by this one by
clearing denominators and Gauss's lemma. On any open
where the projection is a closed immersion this is the
defining ideal, since a relation on a nonempty open
of the integral incidence holds everywhere. The relation
vanishes on each incidence chart as a polynomial,
hence at every common zero over any extension.
Conversely if the forms have no common projective zero over an
algebraically closed extension, their ideal contains
powers of each variable by the Nullstellensatz, so in
some degree their multiples span all forms.
A maximal minor nonzero at this tuple is a polynomial in
the coefficients vanishing on the incidence, since
evaluation at a common projective zero annihilates
all those multiples. The minor is divisible by
$\mathcal R$, so $\mathcal R$ is nonzero at this tuple.

Scaling any one form preserves the relation ideal, hence
scales its generator; as $k$ is infinite
the generator is homogeneous in the coefficients of that form. Permutations of the forms
show the degrees coincide. With the last $b-1$ forms
fixed at the grid, the specialized polynomial is nonzero
since $X_b^{d_r}$ misses the grid. Its zero set is the
union of the distinct evaluation hyperplanes at the
grid points, each of multiplicity one: at the
tuple chosen for $u$ the closed immersion above remains
a closed immersion upon fixing those last forms. The
incidence on the reduced grid is the disjoint union of
the evaluation hyperplanes with their reduced structures,
so near that tuple its equation has order one. Apply
this at every $u$. Unique factorization gives exactly
$d_r^{b-1}$ linear factors, proving~\eqref{eq:resh}
even when the characteristic divides $d_r$.

Simultaneous elementary shear in the variables also
preserves the relation ideal. Its scalar on $\mathcal R$
is polynomial in the shear parameter, by inspecting
one nonzero coefficient; the opposite parameter gives
a polynomial inverse, so this scalar is $1$. These are polynomial identities since $k$
is infinite, hence hold over every $k$-algebra. Over a
local ring use elimination at unit pivots to write every
determinant-one matrix as a product of elementary shears:
a diagonal pair of reciprocal units is the product
of two signed interchange matrices with upper-right
entries $u,-1$, and each such matrix with entry $a$ is
the product of upper, lower and upper shears with entries
$a,-a^{-1},a$. Localizing at all maximal ideals gives
the assertion on any base.

Finally take the array $c$ of~\eqref{eq:resgrid} to be
algebraically independent over the given coefficient
field. At a hypothetical common projective zero in an
algebraic closure of the rational function field, the
normalized point coordinates have transcendence degree
at most $b-2$ over the given field, by $F=0$ on a chart.
Some $G_\lambda$ is nonzero there, so the last $b-1$
equations solve for one separate array entry each,
using only those coordinates and the remaining entries.
This contradicts independence. Thus the polynomial in $c$
is nonzero, of degree $\le h_{\rm res}$ in each
entry. Repeated one-variable interpolation proves the
finite grid assertion.
\end{proof}

\subsection{A homogeneous list with a distinguished sublist}\label{sub:generic36-4}

\sectionopening{In this subsection, we combine the resultant of
Lemma~\ref{lem:rowresult} with the separating coordinates of
Theorem~\ref{th:galleryseparate}.}

Take $b=K_*$ and form $R_{\lambda,c}(x)$ by~\eqref{eq:resgrid}
with first form $F_\lambda(x)$ and remaining forms linear
combinations of the full list $G_\mu(x)$
of~\eqref{eq:twistedrows}. Use all arrays of the finite
grid. Constants of the resultant and of this grid are
interpreted by the original scalar embedding, transported
along any base change (hence twisted when starting with a twist of $x$). By~\eqref{eq:tworowtrans}
and $\det P_U=1$,
\begin{equation}\label{eq:resdegree}
          R_{\lambda,c}(y)=v^{D_2}R_{\lambda,c}(x),
      \qquad D_2=Q\delta_1(Q+K_*-1)h_{\rm res}.
\end{equation}

Let $\mathfrak t_x$ be generated by the entries of $T_x$.
Every coefficient of $F_\lambda(x)$ belongs to
$\mathfrak t_x^{d_r}$, so homogeneity in the first form gives
\begin{equation}\label{eq:resorder}
          R_{\lambda,c}(x)\in\mathfrak t_x^{d_r h_{\rm res}} .
\end{equation}

For every prime $\mathfrak p$ of the complete base,
\begin{equation}\label{eq:resprime}
     \big(\forall\lambda,c,\ R_{\lambda,c}(x)\in\mathfrak p\big)
               \quad\Longleftrightarrow\quad
                     \mathfrak t_x\subset\mathfrak p .
\end{equation}
To prove the converse to~\eqref{eq:resorder}, take any
maximal ideal containing $\mathfrak p$. It contains the
ideal of definition by completeness. Pass to an algebraic
closure of its residue field. For each of the two twists
the list of polynomials $P_\lambda$ has no common
projective zero there: any nonzero covector has a unit
pivot and yields by~\eqref{eq:morecolumn} a marked pair
whose corrected list has no common zero, by
Corollary~\ref{cor:displaylists} and the construction in
Section~\ref{sec:evaldisplay}, also with the twisted
scalar embedding. For either list there is now a
degree in which the multiples of these polynomials span
all forms, as in the proof of Lemma~\ref{lem:rowresult}.
The corresponding maximal minor is outside the chosen maximal ideal,
so it is outside $\mathfrak p$. Both lists therefore have
no common projective zero over the algebraic closure of
$\operatorname{Frac}(A/\mathfrak p)$. This argument needs
no evaluation of a formal section at a point off the
closed fibre.

If $T_x\not\equiv0\pmod{\mathfrak p}$, choose a coordinate covector $w$
with $wT_x\not\equiv0\pmod{\mathfrak p}$; then some
$F_\lambda$ is nonzero at $w$. Apply~\eqref{eq:resgrid}
to this polynomial and the $G_\mu$ to get a resultant
outside $\mathfrak p$. This proves~\eqref{eq:resprime}.

At each $\eta$ take the union of two lists,
\begin{equation}\label{eq:twolists}
   \big(b_s^{\,2D_2-1}b_t\big)_{s,t},
               \qquad \big(R_{\lambda,c}^{\,2\delta_0}\big)_{\lambda,c},
\end{equation}
where $b_s$ ranges over the entries of $\mathbf b_{i,\eta}$.
Both lists have determinant exponent $2c_*$, with
\begin{equation}\label{eq:costrow}
     c_*=\delta_0 D_2,\qquad
     N_*=2\delta_0 d_r h_{\rm res},\qquad
     \frac{c_*}{N_*}=\frac{Q+K_*-1}{2(Q-p^2)}\le K_* ,
\end{equation}
since $Q\ge p^4\ge2p^2$ and $Q+K_*-1\le K_*Q$.
Take all products as in Theorem~\ref{th:galleryseparate},
using $m_\eta$ independent copies at each $\eta$. Denote
the result by $\mathbf f_i$ and its sublist of products
using at least one entry from the second list by
$\mathbf f_i^{\,0}$. The indices are the same at every
cut by~\eqref{eq:offsetindex}.

\begin{theorem}\label{th:cutsections}
The lists $\mathbf f_i$ are natural, generate the unit
ideal, have the specialization property of the basic
lists, and satisfy the point and differential criteria
of Theorem~\ref{th:galleryseparate}. With the notation
of~\eqref{eq:galleryiso} one has
\begin{equation}\label{eq:cutweight}
         \mathbf f_i(y)^{[Q]}
            =\prod_{j=1}^l u_j^{-c_* a'_{s_j} q_{ij}}\,
                                                \mathbf f_i(x)^{[Q]}.
\end{equation}
For a repeated chamber as in Proposition~\ref{prop:gallerycomp}
all cross differences between the adjacent lists vanish.

Let $\mathfrak t_i$ be the sum of the ideals $\mathfrak t_x$
over the columns at cut $i$, and $\mathfrak h_i$ the ideal
generated by $\mathbf f_i^{\,0}$. Then
\begin{equation}\label{eq:hodgeorder}
             \mathfrak h_i\subset\mathfrak t_i^{N_*},
           \qquad \sqrt{\mathfrak h_i}=\sqrt{\mathfrak t_i}.
\end{equation}
\end{theorem}
\begin{proof}
The basic pure powers in~\eqref{eq:twolists} generate
the unit ideal, since no maximal ideal contains them
all, and this persists under independent products.
Moreover dividing a coordinate in the first list by
$b_s^{2D_2}$ recovers $b_t/b_s$ whenever $b_s$ is a unit.
Thus proportionality, also over dual numbers, implies
the corresponding proportionality in the basic lists at
each column, which gives separation and the differential
assertion.

All operations are natural. For the specialization
assertion compare the specialized integral matrices and
chosen columns as after~\eqref{eq:shiftword}. They agree for
the two families, also on the twists, with the offset
agreement~\eqref{eq:frameagree}. Use the same completion
of each covector with a unit entry in both constructions. Equation
\eqref{eq:rowcomp} then applies with identity comparison,
so the modified lists agree. This works also on the
universal opens $w_a\ne0$ over a nilpotent test, proving
equality of the polynomials. The matrices $T_x$ also
agree by the integral formula for the right inclusion,
so the resultants agree.

By~\eqref{eq:basiccomp} and~\eqref{eq:resdegree} each
coordinate of~\eqref{eq:twolists} transforms by $v^{2c_*}$.
Apply this to the comparison from the twist of $y$ to
the twist of $x$. Multiplying~\eqref{eq:vminor} over
the columns with their multiplicities and using
$2\sum_\eta m_\eta h_{\eta,s}=a_s'$ gives
\eqref{eq:cutweight}, and in particular the
converse for the point criterion. For a repetition use the
comparison of the twisted adjacent cuts at the end of
the proof of Proposition~\ref{prop:gallerycomp}: the multiplier is common and invertible, and reducedness
removes the final $Q$-power.

Every distinguished product contains a factor of order
at least $N_*$ in the corresponding $\mathfrak t_x$
by~\eqref{eq:resorder}. Conversely if some $\mathfrak t_x$
escapes a prime, choose a resultant outside it at that
index by~\eqref{eq:resprime}, and basic pure powers outside
it at all the remaining copies; the resulting distinguished
product escapes that prime. This proves~\eqref{eq:hodgeorder}.
\end{proof}

\subsection{The ordinary position ideal}\label{sub:generic36-5}

\sectionopening{In this subsection, we recover the ideal of the ordinary
Iwahori condition from the sections of Theorem~\ref{th:cutsections}.}

For an ordinary position $g\in G(A((z)))$ let $\mathfrak a(g)$
be the ideal of the condition $g\in I$ on coefficient quotients.
Concretely take, for every $\eta,a,b$, the coefficients of
$(g^{-1})_{ab}$ of degrees $<d_{\eta a}-d_{\eta b}$
(finitely many, by the pole bound). By Lemma~\ref{lem:walltests} this tests Iwahori
membership even over a nonreduced quotient.

\begin{prop}\label{prop:ordposition}
Suppose $p_i$ and $g$ have two-sided agreement at a
bound $c$ with $c+B_*\le e$. Then
\begin{equation}\label{eq:entryideal}
             \mathfrak t_i=\mathfrak a(g),\qquad
             \mathfrak h_i\subset\mathfrak a(g)^{N_*},
             \qquad\sqrt{\mathfrak h_i}=\sqrt{\mathfrak a(g)}.
\end{equation}
At a geometric path, without choice of $g$, the distinguished
coordinates all vanish at cut $i$ exactly when $c_i I$ is
a rational chamber.
\end{prop}
\begin{proof}
Write $a_{ab}=B_*+d_{\eta b}-d_{\eta a}$. In the original
reduced base the integral identity
\[
       \vpi^c(\mathcal M_i)_{ab}
                  =\vpi^{a_{ab}}(\vpi^c p_i^{-1})_{ab}
\]
holds. Comparing coefficients of degree $c+j$ after
applying $\theta$,
\[
        [z^j]\theta((\mathcal M_i)_{ab})
                  =[z^{j-a_{ab}}](g^{-1})_{ab}
                                      \qquad(j<B_*).
\]

For negative $j$ the left side is interpreted as zero.
If $c+j<0$ both sides vanish by the pole bound; including
these negative indices, no forbidden Laurent
coefficient is missed. The coefficients on the left for
$0\le j<B_*$ generate the ideal of entries of $T_x$:
multiplication by the truncated matrix uses precisely
these coefficients and application to the unit layer in
each coordinate recovers them. Taking all columns proves
the ideal equality before any quotient, without cancellation
in a mixed ring with nilpotents. Now apply~\eqref{eq:hodgeorder}.

Over the geometric field $\ker\theta=\vpi^e\Delta_k$,
so $T_x=0$ is equivalent to divisibility of
$\mathcal M_i$ by $\vpi^{B_*}$, that is, integrality of
$p_i^{-1}[\mathbf d]$. Over all columns this says
$p_i\in I$. At an exact path $p_i=\Sigma(c_i)^{-1}c_i$
by~\eqref{eq:mixedfamily}, so the chamber is fixed by
$\Sigma$. A rational chamber is fixed, and conversely
choose a reduced expression of the position of a fixed
chamber from the base. The minimal gallery of that type
is unique by taking the unique shorter chamber in the
last panel and iterating. Since Frobenius fixes the base
and preserves types, each chamber on that gallery is
fixed.

Given a rational lift of the previous chamber,
the next corresponds to a fixed projective first column
by Lemma~\ref{lem:wallquotient}. Its ratio on a standard
chart is in $\mathbf F_Q$. Lift the column with one
entry equal to one over $\OO$, append a second column
of determinant one, and use the affine rank-one step;
induction gives a rational lift.
\end{proof}

\section{Changing the lower variables of a gallery}\label{sec:localgerms}

\sectionopening{In this section, we compare two deformations of the same
sequence of chambers by means of the coordinates of
Theorem~\ref{th:galleryseparate}.}

We retain the mixed and ordinary parameters over $k=\overline{\mathbf F}_Q$.
Following the contraction argument of \textit{constantterm} \cite{CT}, we show that the
formal coordinates obtained from Theorem~\ref{th:cutsections} by lower
unipotent deformations are independent of the lifts. The comparison holds for
the full power series even when the initial path is defined over a smaller
field.

\subsection{Division after a twist}\label{sub:generic37-1}

\sectionopening{In this subsection, we determine how Frobenius affects
integrality and congruence in the mixed coefficient rings of
Section~\ref{sec:wittlift}.}

For $A$ reduced use the notion of two-sided agreement
of Section~\ref{sec:wittlift}. Congruence of integral
mixed matrices modulo an ideal $\mathfrak a$ of $A$
means equality after reducing all digits to $A/\mathfrak a$.

\begin{lemma}\label{lem:shiftedI}
Let $M$ be a mixed group element agreeing at bound
$b<e$ with an ordinary loop $P$. Then
\begin{equation}\label{eq:shiftedI}
       P\in I\quad\Longleftrightarrow\quad
       \Sigma M\in I,\qquad
       \operatorname{tor}(\Sigma M)=\operatorname{tor}(P)^Q
                       \quad\text{in this case}.
\end{equation}
Also $M\in I$ implies $P\in I$.
If $\vpi^b Z$ is integral with all digits in
$\mathfrak a^u$, $0\le b\le e$, and $\Sigma Z$ is
integral, then all digits of $\Sigma Z$ are in
$\mathfrak a^{uQ/p}$.
\end{lemma}
\begin{proof}
Suppose $P\in I$. The coefficients of $\vpi^b M$
below index $b$ in the power basis have first digit
zero, and after $\Sigma$ each becomes
\[
        (0,x_1^Q,x_2^Q,\ldots)=p(x_1^{Q/p},x_2^{Q/p},\ldots).
\]
Thus after division by $\vpi^b$ these terms are multiples
of $\vpi$. For the coefficient at index $b$ only the
first digit matters modulo $\vpi$ by the same argument, and
\[
                     A\longrightarrow\Delta_A/\vpi,\qquad
                              x\longmapsto[x^Q]
\]
is a ring map (for additivity, apply $\Sigma$ to the
defect of addition of the two first-digit lifts and use
its zero initial digit). Hence the reduction of $\Sigma M$
is obtained from that of $P$ by this map and belongs to
the Borel. Integrality of the inverse follows in the
same way, and the group equations descend by regularity
of $\vpi$. This also gives the torus identity.
Conversely $M\in I$ forces the
vanishing of the forbidden first digits, by multiplying
by $\vpi^b$ and applying $\theta$. Since $b<e$ these
include the reduction condition, so $P\in I$. Apply this
also to $\Sigma M$ and $\sigma P$, then use injectivity
of $Q$-power on $A$.

For the last assertion $pZ$ has all digits in
$\mathfrak a^u$ since $b\le e$. Comparing the positive
digits of $p\Sigma Z=\Sigma(pZ)$ expresses the $p$-power
of each digit of $\Sigma Z$ as the $Q$-power of a digit
in $\mathfrak a^u$. Injectivity of Frobenius gives the
asserted ideal membership.
\end{proof}

Choose ordinary partners of the integral Iwahori elements
by factoring their $\theta$-images in the open product
cell over $A[z]/z^e$ and taking polynomial representatives
of the root parameters and torus coordinates. Torus
units have unit constant coefficient and negative
parameters zero constant coefficient, giving
agreement at bound zero. Likewise lift an integral
rank-one matrix by lifting its $\theta$-entries to
polynomials and multiplying the second column by the
inverse of the determinant, with the same truncation.
After the affine substitution the agreement bound is $d$,
by the polynomial choice of $d$ in
Section~\ref{sec:gallpair}. For a deformation on the
right by $n_-([Y_j])$ use the originally chosen ordinary
partner multiplied by $n_-(Y_j)$ before affine substitution.
All these operations preserve coefficient congruences,
including inversion of a unit.

In the situation of~\eqref{eq:galleryiso}, take ordinary
partners of $h_x,h_y$, of the rank-one steps, and of
$K_l=\Sigma\kappa$. Superscript $\circ$ denotes the
ordinary partners and products. The ordinary discrepancies
\[
                 k_i^\circ=(R_i^{x,\circ})^{-1}
                                K_l^\circ R_i^{y,\circ}
\]
agree with $k_i$ at bound $2dl<e$. By
Lemma~\ref{lem:shiftedI} each belongs to the ordinary
Iwahori with torus $t_i$ satisfying $t_i^Q=z_i$.
Write
\[
             t_j=t_{j-1}\alpha_{s_j}^\vee(v_j)
                          \quad (v_j\in A^\times)
\]
by Lemma~\ref{lem:wallquotient}. Then $u_j=v_j^Q$ by
primitivity. Thus~\eqref{eq:cutweight} gives
\begin{equation}\label{eq:germweight}
        \mathbf f_i(y)=\prod_{j=1}^l v_j^{b_{ij}}\mathbf f_i(x),
       \qquad b_{ij}=-c_* a'_{s_j}q_{ij},
\end{equation}
by reducedness. None of these multipliers needs an
inverse Frobenius on the base, and the $t_i,v_j$
are independent of the partners since their $Q$-powers
are prescribed. The $Q$-power is cancelled over this reduced
base before specializing (this fails on a
nonreduced test, even on the dual numbers).

\subsection{The implicit comparison}\label{sub:generic37-2}

\sectionopening{In this subsection, we solve the comparison equations
in~\eqref{eq:galleryiso} over a reduced complete local ring.}

For a geometric path $y$ write $y(W)$ for the lower
deformation of Theorem~\ref{th:galleryseparate} with
variables $W_j$, also when evaluated at elements of the maximal ideal of a
complete local ring.
\begin{prop}\label{prop:localgerm}
Let $S$ be a reduced complete Noetherian local $k$-algebra
with residue $k$ and maximal ideal $\mathfrak n$.
Let $x$ be a family as in~\eqref{eq:mixedfamily} over
$S$ for an ideal of definition contained in $\mathfrak n$.
Suppose its closed ordered chambers agree with those of
$y$ after translation of $x$ by $\delta\in\Gamma$.

There exist $W_j\in\mathfrak n$ for which~\eqref{eq:germweight}
holds with $y(W)$ in place of $y$. In the comparison~\eqref{eq:galleryiso}
the relation between $a_x$ and $a_y$ holds modulo $\mathfrak n$, while the
group equations hold over the entire base. In particular
\begin{equation}\label{eq:movingentry}
 \operatorname{res}((\xi_j^{y(W)})_{21})
           =\alpha_{s_j}(t_{j-1})v_j\,
                              \operatorname{res}((\xi_j^x)_{21}).
\end{equation}
If $x$ is another lower deformation with $l$ formal
variables then $W$ is an invertible change of formal
variables.
\end{prop}
\begin{proof}
Apply naturality to the identity on $S$ with target
ideal $\mathfrak n$; thus the relation between $a_x$ and $a_y$ is required only on the closed
fibre. Subscript $0$ on $x$
denotes reduction to that fibre. As in the proof of
Theorem~\ref{th:galleryseparate} we have
\[
             \kappa_0=a_{x,0}^{-1}\delta^{-1}a_y\in I,
       \qquad (R_i^{x,0})^{-1}\Sigma(\kappa_0)R_i^y\in I
                                  \quad(0\le i\le l)
\]
and the last discrepancy is $\kappa_0$.

Take $K\in I(\Delta_S)$ reducing to $\Sigma(\kappa_0)$.
We first choose $W=W(K)$ such that the ordinary partners
of
\[
                   i_u(K,W)=(R_u^x)^{-1}K R_u^{y(W)}
\]
belong to the ordinary Iwahori at every $u$. For $u=0$
this is automatic. Suppose it holds up to $j-1$.
Let $H_j$ be the $2\times2$ matrix $H$ of
Lemma~\ref{lem:wallquotient} applied to the previous
ordinary discrepancy and this pair of ordinary steps
with $W_j$ still zero. Its reduction modulo $\mathfrak n$
is upper triangular by Lemma~\ref{lem:shiftedI}, since all earlier variables vanish
there and the corresponding closed mixed discrepancy
belongs to the Iwahori. Hence $(H_j)_{22}$ is a unit. Turning on $W_j$
multiplies $H_j$ on the right by
$n_-(\alpha_{s_j}(t_{j-1})^{-1} W_j)$, where $t_{j-1}$
is the preceding ordinary torus. Thus there is exactly
one choice,
\begin{equation}\label{eq:solvebend}
                  W_j=-\alpha_{s_j}(t_{j-1})
                                      (H_j)_{21}/(H_j)_{22},
\end{equation}
and it lies in $\mathfrak n$. This gives the induction
and~\eqref{eq:movingentry}. The construction respects
congruence modulo each $\mathfrak n^a$ by the formulas
for ordinary partners and by the wall calculation:
reduction at the wall can equally be computed
from integral ordinary matrix entries by taking
coefficients after the fixed rescaling, so no division
of coefficients by a nonunit is involved.

The map
\[
                   K\longmapsto\Sigma i_l(K,W(K))
\]
takes the chosen set of $K$ into itself by
Lemma~\ref{lem:shiftedI}. If $K,K'$ agree modulo
$\mathfrak n^a$, the matrices $i_l$ agree after clearing
$\vpi^{2dl}$ modulo the same ideal, since the cleared
products use integral factors, with the rank-one
polynomials applied to the congruent entries and bends.
Hence the resulting matrices agree modulo
$\mathfrak n^{aQ/p}$ by the last assertion of that lemma.

Iterate starting at the constant lift of $\Sigma(\kappa_0)$.
As $Q/p>1$, the matrices, their inverses and the chosen
variables have limits in all digits by completeness.
Call the limits $K,W$. The group and inverse equations
pass to the limit by the digit formulas. To check the
actual Iwahori condition, first pass to the limit in
the cleared integral identity to obtain
\[
             \vpi^{2dl}K
                      =\Sigma\big(\vpi^{2dl}i_l(K,W)\big).
\]

The cleared matrices on the right before twisting have
zero initial digits below level $2dl$ in the power basis,
and the forbidden entries also at level $2dl$, by the
ordinary Iwahori calculation at every iterate. These
equalities of initial digits persist in the limit. The
division argument of Lemma~\ref{lem:shiftedI} now puts
$K$ in the Iwahori, since the residue after division
preserves the height filtration and belongs to the group.
Thus the partner construction applies to the limit, and
congruence at every order gives $W=W(K)$. No division by $p$ on the whole kernel of the initial digit
is used.

Put $\kappa=i_l(K,W)$. Then $\Sigma\kappa=K$,
$\kappa\bmod\mathfrak n=\kappa_0$ and
$\Sigma i_u(K,W)\in I$ at every cut. These are exactly
the relations for~\eqref{eq:galleryiso}, with the torus
ratios already computed. Hence~\eqref{eq:germweight}
applies. If $x$ itself is a lower deformation, the
projective map for $x$ factors through $W$ and the
projective map for $y$, whose differential has rank $l$
by Theorem~\ref{th:cutsections}. Thus the linear part
of $W$ is invertible and successive solution in each
total degree gives the formal inverse.
\end{proof}

\subsection{Propagation in an integral family}\label{sub:generic37-3}

\sectionopening{In this subsection, we deduce from
Proposition~\ref{prop:localgerm} that vanishing of a formal series at one
path persists throughout an integral family.}

Write $\mathbb P$ for the product of the projective
spaces of the lists $\mathbf f_i$. For a form $f$ on
this product, multihomogeneous of degree $g=(g_i)$, put
\[
        f_x(Y)= f\big((\mathbf f_i(x(Y)))_{i=0}^l\big),\qquad
                  b(g)_j=\sum_{i=0}^l g_i b_{ij}.
\]
The first expression is a formal series at the exact
path $x$. The same definition applies to an exact family
over a reduced $k$-algebra $A$ by using the pair
$(A[[Y]],(Y))$, which is reduced since power series over a
reduced ring embed in the product of the corresponding
series rings over residue fields. Its coefficients belong
to $A$ and specialize by naturality. In the comparison
of Proposition~\ref{prop:localgerm} we have
\begin{equation}\label{eq:compform}
                  f_y(W)=\prod_j v_j^{b(g)_j}\,
                               f\big((\mathbf f_i(x))_i\big).
\end{equation}
In particular the order of $f_x(Y)$ at a geometric
path depends only on the ordered chambers up to the
common translation.

If $D$ is reduced and
essentially of finite type over $k$, its completion
along any ideal is reduced: $D\to F_*D$ by
Frobenius is injective and the target with scalar action
by $p$-th powers is finite, by the monomials with
exponents less than $p$ in finitely many generators,
and localization. Complete this injection using
\cite[Lemma 97.1(1), tag 00MA, p.~226]{CA}.
On the target the topology is defined by the powers of
the ideal generated by the $p$-th powers of the original
ideal, cofinal with the original powers since
the ideal is finitely generated. Hence the completed injection
is Frobenius on the completion. The quotient
by the extended ideal remains the original quotient by
\cite[Lemma 97.4, tag 031C, p.~227]{CA}.

\begin{lemma}\label{lem:familypropagation}
Suppose $x$ is an exact family on an integral affine
variety over $k$. If $f_x(Y)$ specializes to the zero
series at one closed point, it vanishes identically.
\end{lemma}
\begin{proof}
Write $A$ for the coordinate ring and $S_0$ for the
completed local ring at the given point. The injection
$A\hookrightarrow S_0$ follows by integrality and faithful
flatness of local completion
\cite[Lemma 97.3, tag 00MC, p.~227]{CA}.
By the observation above $S=S_0[[Y]]$ is reduced. Apply
Proposition~\ref{prop:localgerm} to $x(Y)$ over $S$ and
the given geometric path $y$ at that point. In
\eqref{eq:compform} the left side is zero by hypothesis.
All multipliers are units, so the series from $A[[Y]]$
is zero in $S$; injectivity proves the lemma.
\end{proof}

The hypothesis concerns vanishing in all formal directions.
Vanishing of the value at the one point gives no such
propagation.

\section{The closed paths and a bound on their formal series}
\label{sec:closedpaths}

\sectionopening{In this section, we use the comparison of
Section~\ref{sec:localgerms} to bound the number of independent forms on the
deformations of closed paths.}

Assume from now on that every affine simple type occurs
in the word, written $T=(s_1,\ldots,s_l)$. Paths are $k$-valued unless an extension
is specified.

\subsection{A finite collection of projective towers}\label{sub:generic38-1}

\sectionopening{In this subsection, we apply Lemma~\ref{lem:walkbound} to
parametrize the closed paths by finitely many projective varieties.}

Let $s_{\rm prox}=\mathfrak s(dl)$ from
Lemma~\ref{lem:walkbound}. In Section~\ref{sec:gallpair}
require $\rho\ge100(s_{\rm prox}+l+1)$ before taking $e$.
Fix representatives $\gamma\in G(F)$ of the finitely
many rational chamber orbits. For every word $U$ of
length at most $\rho$ use the ordinary projective tower
$X_{UT}$ of Section~\ref{sec:galleries} based at the
identity. Write $A_0$ for the lift of the chamber
after $U$ and $A_i$ for the lift after the next $i$
steps. Use the reduced closed condition
\begin{equation}\label{eq:ballclosed}
                        A_0 I=\sigma(A_l)I
\end{equation}
and denote its locus by $Z_U$. Here $\sigma$ acts on
ordinary coefficients. Closedness follows by comparing
the finitely truncated flags of
Section~\ref{sec:opposite} at the depths $\Delta_\eta$.
The common truncation exists by the step bound for the
whole tower and the same bound on inverses. All lattices
define subbundles by the constant rank criterion, and equality
of the resulting Grassmannian coordinates is closed.

On each standard chart use the two by two matrices
of~\eqref{eq:pivots}. Lift each variable to its first
Witt digit, using the same signed permutation matrix,
and take the corresponding mixed steps. Let $C_i$ be
their successive products with indices as for $A_i$,
and $\widetilde\xi_j$ the rank-one matrices of the last
$l$ steps before the affine substitution. Over the
reduced chart of $Z_U$ the following is an exact family,
\begin{equation}\label{eq:ballpath}
 \begin{gathered}
       a=\gamma\Sigma C_l,\qquad
       h=\Sigma\big((\Sigma C_l)^{-1}C_0\big),\qquad
       \xi_j=\Sigma\widetilde\xi_j,\qquad
       c_i=\Sigma(a)R_i=\gamma\Sigma C_i .
 \end{gathered}
\end{equation}
Indeed the mixed discrepancy inside the parentheses
agrees at bound $2d(\rho+l)<e$ with
$(\sigma A_l)^{-1}A_0$, so Lemma~\ref{lem:shiftedI}
puts $h$ in the Iwahori. Both poles of $\gamma^{-1}a$
are at most $d(\rho+l)<4d\rho$. The product identities
are immediate, giving $c_l=a$.

At any $k$-point the agreements also give an equivalence
of the equality conditions on bounded ordinary and mixed
chambers, since $\Sigma$ is an automorphism over $k$.
In particular changing standard charts gives the same mixed
chambers, so by Theorem~\ref{th:cutsections} the projective
maps to $\mathbb P$ agree at every closed point of the
overlap. They agree as maps since the overlap is reduced
of finite type and $\mathbb P$ is separated. This gives
a morphism on each $Z_U$ for each centre $\gamma$.

Conversely take any exact geometric path with chambers
$c_i I$ and apply $\Sigma^{-1}$ to all its chambers.
Its starting chamber is $aI$ since $c_0=\Sigma(a)h$,
and $a^{-1}\Sigma(a)=R_l^{-1}$ has both poles at most
$dl$. By Lemma~\ref{lem:walkbound} choose a minimal gallery from a rational
chamber to $aI$ of length at most $s_{\rm prox}$.
By a common translation by $\Gamma$ use one of our
centres. Starting at this lift, take successive first
columns for the panels of this gallery and the subsequent path. Each
can be taken in one of the two standard charts with a parameter
in $k$, by Lemma~\ref{lem:wallquotient}. They define
points both on the mixed path and in the ordinary tower,
with the same residues. The last mixed chamber before
twisting has Frobenius equal to the initial one.
The agreement criterion gives~\eqref{eq:ballclosed}, and
\eqref{eq:ballpath} recovers the original ordered chambers
up to translation. In particular at a geometric point the initial gallery may
be replaced by a minimal gallery from the same centre to the same initial
chamber: this can be done in the ordinary
tower, retaining every subsequent chamber, and equality
of the bounded positions transfers to the mixed tower.

Thus the path images are the closed points of the
reduced closed subset $Z_0$ of $\mathbb P$ given by
the finite union of the images of the projective
$Z_U$ (the subscript $0$ is not a word $U$).
For a fixed multihomogeneous form, vanishing of its
whole lower series is constant on the closed points of
each irreducible subvariety of a $Z_U$: apply
Lemma~\ref{lem:familypropagation} on its reduced affine
opens inside the standard charts. Nonempty such opens
intersect in an open containing a closed point, where
the equivalence of the lower series criteria follows from
Proposition~\ref{prop:localgerm}.

\subsection{Propagation to all chambers}\label{sub:generic38-2}

\sectionopening{In this subsection, we extend the vanishing assertion of
Lemma~\ref{lem:familypropagation} from a single family to all paths.}

\begin{theorem}\label{th:propagation}
If $f_x(Y)=0$ for one geometric path then $f_y(Y)=0$
for every geometric path over $k$.
\end{theorem}
\begin{proof}
We show first that each tower point can be linked by
the preceding propagation argument to a constant path
at a rational chamber. Use the affine paving in the
proof of Proposition~\ref{prop:gallery}. At each step
the shorter Weyl position is a forced point and the
longer one a free affine line. Initial unions are closed
in the order putting the forced choice first at a first
difference. The endpoint on each cell has the position
given by the chosen subexpression.

Take $U$ reduced for the actual position $y$ of the
initial chamber from the centre. The initial gallery crosses
at every step with free parameters $a$ of length
$\ell(y)$. These coordinates on the position cell are
unique by taking successive shorter neighbours, and
regular functions of the chamber. For regularity, translate its lift by $\dot y^{-1}$
on the left. In the fully crossed parametrization the
result modulo $I$ is a product of negative affine root
factors with distinct roots, since a reduced expression
crosses distinct separating hyperplanes. Indeed pushing
each free parameter to the left gives the successive
positive inversion roots, which $y^{-1}$ takes to
negative roots. So the product is the negative
representative, regular by the inverse projections of
Section~\ref{sec:opposite}, with the truncation enlarged
to accommodate the translation. Recover the parameters
from its entries in increasing order of the positive
integers $-\psi(\beta)$ for these negative affine roots
$\beta$. At a given integer subtract the terms in
parameters already recovered. Remaining terms of that
weight can only be linear, since all these integers are
strictly positive and add under multiplication. Distinct
affine roots occupy distinct weight differences or loop
levels. Their linear vectors are nonzero by primitivity
and Weyl conjugation, so reading a nonzero coordinate
recovers each parameter regularly. This also
shows that the coordinate conventions, using signed
Weyl lifts and root vectors from the integral model,
can be taken over $\mathbf F_Q$.

Fix the cell of the remaining path and write $b$ for its free variables.
If the last Weyl position differs from $y$, condition
\eqref{eq:ballclosed} is impossible. Otherwise write
$G(a,b)$ for the regular coordinates just described
of the last chamber. On this affine cell the equations
for the reduced locus are obtained from
\begin{equation}\label{eq:affineball}
                            a=G(a,b)^{[Q]} .
\end{equation}
These equations already define a reduced locus with each
nonempty component of dimension $\# b$, since the
Jacobian in $a$ is the identity: at a closed
point the completed local map given by replacing $a$ by
$a-G(a,b)^{[Q]}$ and retaining $b$ is invertible, since
one solves successively by total degree, so the
completed quotient is a series ring in the increments
of $b$. In particular if $\# b>0$, the component through
the given point has positive dimension.

In this case its closure in $Z_U$ meets an earlier
cell; otherwise the closure would be this affine
component itself, projective and of positive dimension,
which is impossible since every regular function on
a projective integral variety has closed image in
$\mathbf P^1$ missing infinity, hence is constant.
Take a closed point of the earlier cell; vanishing as a whole series is unchanged by propagation
on the irreducible closure.

If the cell of the initial gallery has changed,
its new endpoint has shorter length since $U$ was reduced and some step no
longer crosses. Replace this gallery by a minimal one, preserving all
subsequent chambers. Otherwise the remaining path lies in a strictly earlier
cell. Induction first on the length of the initial gallery and then on the
finite ordered set of cells for the remaining path reduces to $\# b=0$.

In that case every step of the remaining path is forced, so it either stays
or decreases the length; since the last position is the
first, each step stays. All affine simple types occur,
so the first position has no right descent, hence is the
identity (consider the last letter of a reduced expression).
This is the constant path at the chosen centre, represented
by $a=\gamma$, $h=1$, $\xi_i=1$ for every $i$.

For any $\gamma\in G(F)$ and any step $j$ consider the
two affine families
\begin{equation}\label{eq:panelcurve}
 \begin{gathered}
 A_0(\tau)=\begin{pmatrix}1&0\\ \tau&1\end{pmatrix},
 \qquad A_\infty(\eta)=\begin{pmatrix}\eta&-1\\1&0\end{pmatrix},\\
       a=\gamma\rho_{s_j}(\widetilde A),\qquad h=1,\qquad
       \xi_j=(\Sigma\widetilde A)^{-1}\widetilde A,\qquad
       \xi_i=1\quad (i\ne j).
 \end{gathered}
\end{equation}
Here $\widetilde A$ replaces the variable in the chosen
matrix by its first-digit lift. These are exact families:
before step $j$ the chamber is that of
$\gamma\rho_{s_j}(\Sigma\widetilde A)$ and afterwards
that of $\gamma\rho_{s_j}(\widetilde A)$. On
$\eta=\tau^{-1}$ the two columns are proportional, as are
their twists, so the ordered chambers agree. At rational
parameters we obtain the constant paths through all
$Q+1$ rational chambers of the panel. Apply
Lemma~\ref{lem:familypropagation} on each of these
families and Proposition~\ref{prop:localgerm} on their
overlap. Since every type occurs and the rational
chambers are connected by the simple panels, the condition
holds or fails simultaneously at every constant rational path.
Together with the reduction to those paths this proves
the theorem.
\end{proof}

\subsection{A bound from the panel curves}\label{sub:generic38-3}

\sectionopening{In this subsection, we bound the orders needed to detect a
form at constant paths, using Theorem~\ref{th:propagation}.}

Write $\alpha_i$ for the finite root at $s_i$ and put
$C_{ij}=\alpha_i(\alpha_j^\vee)$. Before varying the field
choose an integer $B_0$ satisfying
\begin{equation}\label{eq:leadscale}
       B_0>\max\big(1,2l\max_{i,j}|C_{ij}|\big),
        \qquad H_i=B_0^{l-i},\qquad Q\ge B_0^{l+1},
\end{equation}
the last inequality restricting
the residue cardinality further. Let $r_\Gamma$ be the number
of rational chamber orbits. For a multidegree $g$ let
$V_g$ denote the space of values of forms of degree $g$
on the full lower series at all paths, i.e.\ the
quotient by forms vanishing on these series.

\begin{theorem}\label{th:panelorder}
For all integers $n'\ge0$ one has
\begin{equation}\label{eq:jetcount}
      \dim_k V_{n'g}\le
        r_\Gamma\binom{l+C_g n'}{l},\qquad
          C_g=l B_0^l(Q-1)\max_j |b(g)_j| .
\end{equation}
The constant is for the given arithmetic data. The
degree of growth in $n'$ is at most $l$.
\end{theorem}
\begin{proof}
Take $f$ of degree $n'g$ nonzero on the lower series.
For every $\gamma\in G(F)$ use the constant path with
$a=\gamma$, $h=\xi_i=1$. Let $\mathcal E$ be the union
of the supports of the series of $f$ there, nonempty
by Theorem~\ref{th:propagation}.

Choose $a\in\mathcal E$
minimal in the componentwise order, for example by
minimizing total degree. Choose $j$ maximizing $a_i H_i$.
Among exponents $\lambda\in\mathcal E$ with
$\lambda_i\le a_i$ for $i\ne j$ minimize
\[
                       \left(\sum_{i\ne j}\lambda_i,\ \lambda_j\right)
\]
lexicographically, obtaining $\beta$. Then $\beta_j\ge a_j$
by minimality of $a$. We have
\begin{equation}\label{eq:leadexp}
  \begin{gathered}
       \beta_i H_i\le\beta_j H_j\quad(1\le i\le l),\\
       \lambda\in\mathcal E,\quad \lambda_i\le\beta_i\ (i\ne j)
         \quad\Longrightarrow\quad
        \lambda_i=\beta_i\ (i\ne j),\quad \lambda_j\ge\beta_j .
  \end{gathered}
\end{equation}
Indeed the first minimum in the ordered pair forces
the equalities off $j$, and the second the
last inequality.

Choose a constant rational path exhibiting $\beta$ and
use its lift $\gamma$ in~\eqref{eq:panelcurve}. Deform
each of the two families in all $l$ lower variables $Y$.
Write $G_0(\tau),G_\infty(\eta)$ for the coefficients
of $\prod_{i\ne j}Y_i^{\beta_i}$ after setting $Y_j=0$
in the two series of $f$; they are polynomials by the
construction over the affine parameter rings.

At a rational parameter of either chart use the completed
local ring with parameter increment $t'$ and all $Y_i$.
Compare with the resulting constant rational path by
Proposition~\ref{prop:localgerm} and~\eqref{eq:compform}.
For $i\ne j$, $W_i$ is a unit times the individual $Y_i$
by~\eqref{eq:movingentry}. Also $W_j(t',0)$ has order one
in $t'$, since the lower-left entry in the moving step at
$Y=0$ reduces to $\tau-\tau^Q$ or $\eta^Q-\eta$.
By~\eqref{eq:leadexp} all coefficients having off-$j$
exponents at most $\beta_i$ with one strict inequality
vanish, irrespective of the exponent of $Y_j$, also
after the substitution since each of the off-$j$
variables carries its own factor, and multiplication
by a unit cannot create such a term. These vanishings
are polynomial identities on the chart, by injectivity
into its completion at a rational point.

For precisely the specified off-$j$ exponents and
$Y_j=0$, coefficient extraction now gives a unit times
\[
     \sum_{b\ge\beta_j}
          \Big[ Y_j^b\prod_{i\ne j}Y_i^{\beta_i}\Big]
              f_{\rm const}(Y)\ \cdot W_j(t',0)^b ,
\]
where $f_{\rm const}$ is the series for the constant
rational path based at this parameter. Thus the two
polynomials have order $\ge\beta_j$ at all rational
parameters in their charts. At $\tau=0$ it is exactly
$\beta_j$ by the choice of $\gamma$, so $G_0\ne0$.

On the overlap, fix a nonzero
geometric value $\tau$ and put $z_*=\tau^{-1}$. Use the
first chart as source and the second at $\eta=z_*$
as reference in Proposition~\ref{prop:localgerm}. At
$Y=0$ the second first column is the first times $z_*$
after the step, and the ratio before the step is $z_*^Q$.
Thus the ordinary tori $t_i$ at the origin are
$\alpha_j^\vee(z_*^Q)$ for $i<j$ and
$\alpha_j^\vee(z_*)$ for $i\ge j$, these being the
torus parts of the two chamber discrepancies before
twisting over the field. Hence $v_j=z_*^{1-Q}$
there, with all other $v_i=1$. By~\eqref{eq:movingentry}
the linear factors on $Y_i$ for $i\ne j$ are
$z_*^{Q C_{ij}}$ for $i<j$ and $z_*^{C_{ij}}$ for
$i>j$.

Since $W_j(0)=0$, the polynomial vanishings just
proved exclude any other contribution when extracting
our coefficient in~\eqref{eq:compform}. We obtain
\begin{equation}\label{eq:paneltransition}
 \begin{aligned}
           G_\infty(1/\tau)&=\tau^{-D'}G_0(\tau),\\
           D'&=(1-Q)n'b(g)_j
                  -\sum_{i<j}Q C_{ij}\beta_i
                  -\sum_{i>j} C_{ij}\beta_i .
 \end{aligned}
\end{equation}

The first equality holds as a Laurent polynomial
identity since $k$ is infinite. Hence $D'\ge(Q+1)\beta_j$, as
$G_0$ has at least $Q\beta_j$ zeros with
multiplicity in its affine chart, and
$D'-\deg G_0$ is the order at infinity. For $i<j$
we have $\beta_i\le\beta_j/B_0$ by~\eqref{eq:leadexp}.
For $i>j$ we have $\beta_i\le B_0^l\beta_j\le Q\beta_j/B_0$.
Together the absolute values of the two sums in
\eqref{eq:paneltransition} are bounded by $Q\beta_j/2$
by~\eqref{eq:leadscale}. Hence
\[
         \beta_j\le (Q-1)n'|b(g)_j|,\qquad
                          |\beta|\le C_g n'.
\]
The total order at a constant path is unchanged on
replacing it by the chosen representative of its orbit,
by Proposition~\ref{prop:localgerm}. Thus
the joint map on values into the Taylor coefficients
of total degree at most $C_g n'$ at the $r_\Gamma$
chosen paths is injective. Counting these coefficients
proves~\eqref{eq:jetcount}.
\end{proof}

\section{A projective model for the lower deformations}
\label{sec:projective}

\sectionopening{In this section, we algebraize the deformations of
Section~\ref{sec:closedpaths} and extend formal sections along the resulting
closed locus as rational sections.}

We normalize the projective image defined by the relations among the
power series of Section~\ref{sec:closedpaths} in its own function field and
determine which point of the normalization over a given point of the image is
specified by the series.

\subsection{The projective image}\label{sub:generic39-1}

\sectionopening{In this subsection, we use the dimension estimate in
Theorem~\ref{th:panelorder} to determine the dimension of the projective
image.}

Write $\mathbf h=(1,\ldots,1)$ for the Segre degree
on $\mathbb P$. In the algebra of polynomials of
degrees $a\mathbf h$, $a\ge0$, divide by the homogeneous
ideal of those vanishing as series at a fixed path.
Denote the graded quotient by $B$; it is
independent of the path by Theorem~\ref{th:propagation},
generated in degree one by the Segre monomials,
and a domain, since $f\mapsto(\text{series of }f)\,u^a$
($\deg f=a\mathbf h$) embeds it in $k[[Y]][u]$. Put $X_0=\operatorname{Proj}B$, an integral
closed subscheme of $\mathbb P$. Each lower deformation
gives a dominant map $\operatorname{Spec}k[[Y]]\to X_0$:
for a Segre monomial $s$ nonzero at the
path, $B_{(s)}\to k[[Y]]$ is injective
by the definition of $B$ and independence of the path.

At its centre $x_0$ the completed map
\begin{equation}\label{eq:segrecomplete}
                \widehat{\OO}_{X_0,x_0}\longrightarrow k[[Y]]
\end{equation}
is surjective. Indeed the ratios by $s$ obtained by
changing one factor at a time give every ordinary
projective coordinate on that open, and Theorem~\ref{th:cutsections}
gives $l$ such ratios with independent linear parts.
Minus their values at $x_0$, they are formal
coordinates by successive solution in each total degree,
so every series lifts; they are also algebraically
independent.

If $l+1$ algebraically independent rational functions
existed on $X_0$, write them with a common homogeneous
denominator of degree $b\mathbf h$, $b>0$. Clear the
monomials in them of degree at most $a$ by the $a$-th
power of this denominator. This gives
$\binom{a+l+1}{l+1}$ independent values in $V_{ab\mathbf h}$,
contradicting Theorem~\ref{th:panelorder} for large $a$.
Hence $\operatorname{trdeg}_k k(X_0)=l$, and
$\dim X_0=\dim\OO_{X_0,x}=l$ for every closed point $x$ by
\cite[Lemma 116.1, tag 00P0, p.~276]{CA} applied to
the integral affine charts.

\subsection{Normality and the selected points}\label{sub:generic39-2}

\sectionopening{In this subsection, we identify the points of the
normalization determined by the formal series of
Section~\ref{sec:closedpaths}.}

An integral finite type $k$-scheme has finite normalization.
Indeed on each affine the domain is Nagata by
\cite[Proposition 162.16(1),(5), tag 0335, pp.~451--452]{CA}.
Use the zero prime and the trivial extension of the
fraction field in
\cite[Definitions 162.1(2), 161.1(2), tags 032R, 032F,
pp.~446, 441]{CA}. These integral closures commute with
localization by clearing denominators in integral
equations. The normalization is surjective by lying
over, or directly by Nakayama's lemma on the nonzero
finite extension localized at each prime.

For any Noetherian normal domain $A$, the series ring
$A[[Y]]$ is integrally closed. First let $A$ be a
field or a discrete valuation ring. Then $A[[Y]]$ is
Noetherian by \cite[Lemma 31.2, tag 0306, p.~63]{CA}
and regular local: the variables, together with
a uniformizer in the second case, generate the maximal
ideal. Setting them successively to zero, starting with
the uniformizer if present, gives a prime chain of
that length, and the dimension is at most that length
by \cite[Proposition 60.9, tag 00KQ, p.~142]{CA}.
Thus it is factorial by
\cite[Lemma 125.2, tag 0AG0, p.~380]{MA}.
In general put $K=\operatorname{Frac}A$. A fraction integral
over $A[[Y]]$ lies in $K[[Y]]\cap\bigcap_{\operatorname{ht}\mathfrak p=1}A_{\mathfrak p}[[Y]]$,
since each such $A_{\mathfrak p}$ is a discrete valuation ring;
intersect coefficientwise, using
\cite[Lemmas 119.7(1),(5), 157.6(2), tags 00PD, 031T,
pp.~285, 430]{CA}.

Let $\mathscr X$ be the normalization of $X_0$ in
$k(X_0)$, and write $\pi:\mathscr X\to\mathbb P$ for
the resulting finite map. It is projective, and so is
$\mathscr X$ over $k$, by
\cite[Lemmas 45.16, 44.14, tags 0B3I, 0C4P,
pp.~109, 105]{Mor}, with base the spectrum of the field.
By dominance each lower deformation lifts uniquely
to $\mathscr X$: the map on fraction fields takes
each integral element to a fraction integral over
$k[[Y]]$, hence in $k[[Y]]$.
Let $x^+$ be the image of the closed point. Equivalent
paths give the same $x^+$, since Proposition~\ref{prop:localgerm}
identifies the two maps to projective space by a formal
isomorphism and hence identifies them also on rational
functions. Conversely the image in $\mathbb P$ determines
the path up to translation by Theorem~\ref{th:cutsections}.

\begin{prop}\label{prop:chosenlift}
At each selected point the induced map
\begin{equation}\label{eq:chosenlocal}
                   \widehat{\OO}_{\mathscr X,x^+}
                               \longrightarrow k[[Y]]
\end{equation}
is an isomorphism. The scheme $\mathscr X$ is smooth
of dimension $l$ there, and $d\pi$ is injective there.
\end{prop}
\begin{proof}
The map is onto since~\eqref{eq:segrecomplete} factors
through it. The source is a normal local domain:
the local ring is normal and excellent, being essentially
of finite type over $k$, so its completion is normal
by \cite[Proposition 54.3(1), Lemmas 54.2, 54.6, tags
07QW, 07QU, 0C23, pp.~138--139]{MA}.

It has dimension $l$
by the common fraction field and the closed point dimension
formula above, together with invariance of dimension
under completion of a Noetherian local ring
\cite[Lemma 45.1, tag 07NV, p.~112]{MA}. The target
is a domain of dimension $l$, so a nonzero kernel would
allow a prime chain of length $l$ in the quotient to
be extended by the zero prime of the source, a contradiction.
Hence $\OO_{\mathscr X,x^+}$ is regular, its
dimension and cotangent dimension being those of
$k[[Y]]$. Smoothness follows by
\cite[Lemma 140.2(1),(4), tag 00TS, p.~375]{CA}
at a closed point over the algebraically closed field.
The tangent assertion follows from~\eqref{eq:segrecomplete}
and~\eqref{eq:chosenlocal}.
\end{proof}

\subsection{The closed locus and all its thickenings}\label{sub:generic39-3}

\sectionopening{In this subsection, we prove that the chosen points of
Proposition~\ref{prop:chosenlift} form a closed locus and that the projective
coordinates separate its infinitesimal neighbourhoods.}

\begin{theorem}\label{th:closedlift}
The selected points are the closed points of a reduced
closed subscheme $Z\subset\mathscr X$. For each $a\ge1$
let $Z[a]$ be defined by $\mathcal I_Z^a$. The map
\begin{equation}\label{eq:cutembed}
                       \pi|_{Z[a]}:Z[a]\longrightarrow\mathbb P
\end{equation}
is a closed immersion for every $a$. In particular
$Z$ maps isomorphically onto $Z_0$.
\end{theorem}
\begin{proof}
Normalize each reduced irreducible component of every $Z_U$,
for the finitely many projective towers of
Section~\ref{sec:closedpaths}; these schemes are
projective by the same finiteness argument and cover
the tower points.

Take a normal affine open with
coordinate ring $A$ in one of them over a standard chart,
shrinking so that one Segre monomial is a unit at
order zero in the path family~\eqref{eq:ballpath}.
Deform this family using all lower variables. Every
relation of $B$ vanishes coefficientwise over $A$,
since it does so at every closed point, and every nonzero
homogeneous element of $B$ gives a nonzero series at
every closed point by Theorem~\ref{th:propagation}.
This gives a map to $X_0$ with
$k(X_0)\hookrightarrow\operatorname{Frac}A[[Y]]$.

By normality of $A[[Y]]$ the map lifts to
$\mathscr X$, and its specialization at a closed point of
the affine open is the selected lift of the
series there: write an integral element as a
ratio of equal homogeneous degree, clear its denominator
and specialize; the denominator remains a nonzero series,
so the specialized ratio is determined even if
the denominator vanishes at the origin.

Setting $Y=0$ now gives a map of the affine open to
$\mathscr X$. These maps agree on overlaps by the
closed point criterion on reduced schemes and separatedness,
so glue on every normalized component, with closed images
by properness. See \cite{Mor}, Lemmas 44.5 and
42.7(2), tags 01WC and 01W6, pp.~102 and 95.
The union with reduced structure is the required $Z$;
it has no other points over $Z_0$.

The map~\eqref{eq:cutembed} is finite and injective on
closed points, with injective differential at the
closed points by Proposition~\ref{prop:chosenlift}.
Thus a nonempty fibre over a closed point is a finite
local $k$-algebra with residue field $k$ and zero cotangent
space, hence equal to $k$ by Nakayama's lemma.
So $\OO_{\mathbb P}\to\pi_*\OO_{Z[a]}$ is
surjective on closed fibres, hence on
stalks by the same lemma, and the coherent cokernel
is zero. The case
$a=1$ identifies the reduced image with $Z_0$.
\end{proof}

The original maps on the reduced $Z_U$ now give maps to
$Z$. We also have a criterion for extending
a family to a completed chart. Suppose $A$ is a reduced
finite type $k$-algebra, $J$ radical and $S=\widehat A_J$.
If a family over $(S,JS)$ is given, its projective lists
induce a compatible map to the completion of $\mathscr X$
along $Z$. Indeed modulo $J^a$ check factorization through
the closed immersion~\eqref{eq:cutembed} at completed
local rings of closed points of $A/J$; these are $S_x/J^aS_x$,
$S_x$ the completed local rings of $A$, by the quotient
identification for Noetherian completion.

Each $S_x$
is reduced, and $S\to S_x$ exists by continuity.
Proposition~\ref{prop:localgerm} compares our family
there to a lower deformation at the closed path, with
parameters in the maximal ideal, so it maps to
$\mathscr X$ by~\eqref{eq:chosenlocal}. Modulo $J$ the
map to $\mathbb P$ has image in $Z_0$, already over $A/J$
by the closed point criterion. In the completed local ring at the
selected point we have
\[
                 \mathcal I_Z=\mathcal I_{Z_0}
                                    \widehat{\OO}_{\mathscr X,x^+}
\]
with $\mathcal I_{Z_0}$ taken in $\mathbb P$.

Indeed the
map from the completed ambient ring is onto by
\eqref{eq:segrecomplete}--\eqref{eq:chosenlocal}, and
the two quotients agree by $Z\simeq Z_0$. Hence
the image of $\mathcal I_Z$ lies in $JS_x$, which gives
the factorization modulo $J^a$ at $x$, and over $A/J^a$ by faithful
flatness at closed points; uniqueness by the closed immersions gives compatibility
and gluing.

\subsection{The lines on the projective model}\label{sub:generic39-4}

\sectionopening{In this subsection, we choose the line bundles on the
normalization required for the graded construction of
Section~\ref{sec:ring}.}

Use the free group $G'=\bigoplus_{i=0}^l\Z e_i$ and put
\[
                     \mathcal L_g=\pi^*\OO_{\mathbb P}(g).
\]
Use the usual multiplication and duality isomorphisms
for this notation. The individual $\mathcal L_{e_i}$
are generated by the lists of homogeneous coordinates.
A sufficiently large positive multiple $\eta^X$ of
$\mathbf h$ is a very ample degree. Indeed the inverse
images $U_s$ of nonvanishing Segre coordinates $s$ are
affine by finiteness. On each nonempty $U_s$ choose
finitely many generators of its $k$-algebra of functions.

For each such function $b$, the section $s^a b$ extends
to $\mathscr X$ for all large $a$. In the trivialization
on $U_t$ multiply by $(s/t)^a$ to clear denominators
on the principal open defined by $s/t$; the resulting
sections agree by integrality on dense intersections.
Together with the $s^a$ they define a closed immersion
on the corresponding affine opens of the target, since
their ratios include the chosen generators. The image
is closed by properness, so these opens and its complement
cover the target.

\subsection{Sections on the completion}\label{sub:generic39-5}

\sectionopening{In this subsection, we extend the dimension estimate of
Theorem~\ref{th:panelorder} to sections on the formal completion along the
closed locus.}

Write
\[
                  \widehat V_g=\varprojlim_a
                          H^0(Z[a],\mathcal L_g|_{Z[a]}).
\]
Here $g\in G'$ may have negative
entries. A formal section in this space has a series at
every path, by~\eqref{eq:chosenlocal} and the local
generator given by the lists: if $z_i$ is a coordinate
of block $i$ that is a unit at the path, $\prod_i z_i^{g_i}$
trivializes the line there, and the scalar series is the
function in this trivialization times $\prod_i z_i^{g_i}$
evaluated on the lists; it is independent
of the $z_i$ by the line transition rule.

\begin{prop}\label{prop:formalcount}
The comparison~\eqref{eq:compform}, the identity
theorem and the estimate~\eqref{eq:jetcount} hold also
for $\widehat V_g$, with the same constants. In
particular $\widehat V_0=k$.
\end{prop}
\begin{proof}
For a reduced finite type exact family over $A$ use
its lower deformation over $A[[Y]]$, the completion of
$A[Y]$ along $(Y)$. By the criterion following
Theorem~\ref{th:closedlift} this gives compatible maps
modulo $(Y)^a$ into $Z[a]$. In the indicated trivializations
a formal section gives a series with coefficients in
$A$. Indeed the trivializations on the opens where the chosen
entries are units at order zero give functions agreeing
by the transition rule, at every order.

The series
specializes to the given series on individual paths.
For the comparison at a completed local ring the maps
to projective space agree by Proposition~\ref{prop:localgerm}.
The maps to $Z[a]$ on the $a$-th neighbourhood of the
closed point agree by~\eqref{eq:cutembed}, since there
is only one such factorization. The local generators differ by
\eqref{eq:germweight}. This proves~\eqref{eq:compform}
in the limit also for formal sections and negative degrees.

Consequently Lemma~\ref{lem:familypropagation} and
Theorem~\ref{th:propagation} apply verbatim. The proof
of Theorem~\ref{th:panelorder} uses just these facts, the
comparison with~\eqref{eq:movingentry}, and polynomial
dependence of each Taylor coefficient on the panel
parameter, all of which we have verified here. Restriction
to the collection of series is injective: at
each order a section vanishing on all series vanishes
in every completed stalk on $Z[a]$ at a closed point,
by~\eqref{eq:chosenlocal}. Faithful flatness and the
closed point criterion on the support of a coherent image
give zero. Thus the estimate holds. In degree zero we
obtain a finite dimensional algebra injecting into any
one series ring by the identity theorem; it is a domain,
hence a field, hence equal to the algebraically closed
field $k$.
\end{proof}

\subsection{A single finite extension and common denominators}\label{sub:generic39-6}

\sectionopening{In this subsection, we use Proposition~\ref{prop:formalcount}
to obtain a single finite extension of function fields in which the formal
sections are rational.}

Here the sections have scalar coefficients; we make no
inference yet for systems of coefficients with nontrivial
changes of trivialization.

\begin{theorem}\label{th:formallift}
One may choose the normal integral projective model
$\mathscr X$ retaining the selected lifts, completed local
identifications, closed immersions~\eqref{eq:cutembed}
and lines above, with the following additional property.
Each formal section in
$\widehat V_g$ extends to a rational section of
$\mathcal L_g$ regular on a neighbourhood of $Z$.
For every $g$ and $z\in Z$ there is a global section
$s$ of some $\mathcal L_{a\mathbf h}$, $a>0$, with
$s(z)\ne0$, such that
\begin{equation}\label{eq:scalarden}
              s\,\widehat V_g\subset
              \operatorname{im}\left(
               H^0(\mathscr X,\mathcal L_{g+a\mathbf h})
                         \longrightarrow\widehat V_{g+a\mathbf h}
                                     \right).
\end{equation}

One denominator works for all formal sections of this
degree, and for any fixed finite collection of degrees
on increasing $a$.
\end{theorem}
\begin{proof}
For the moment denote the model and locus already
constructed by $X_b,Z_b$. Embed the algebra of formal
sections in nonnegative diagonal degrees in $k[[Y]][u]$
using any one path. This is possible by
Proposition~\ref{prop:formalcount} and compatibility
of the trivializations with multiplication. Let $L$ be its
field of ratios of equal homogeneous degree. It contains
$k(X_0)$ by restriction of the original coordinates.
Choose the $l$ independent rational parameters from
the proof of~\eqref{eq:segrecomplete}, with denominator
$s_0$ of degree $\mathbf h$.

Take $D$ elements of $L$ linearly independent over the
rational function field in these parameters. Give them
a common formal denominator of degree $a_0\mathbf h$.
Multiply their numerators by all monomials of degree
at most $r$ in the parameters, cleared by $s_0^r$.
This gives $D\binom{l+r}{l}$ linearly independent
formal sections of degree $(a_0+r)\mathbf h$ over $k$.
By Proposition~\ref{prop:formalcount},
\[
              D\binom{l+r}{l}
             \le r_\Gamma\binom{l+C_{\mathbf h}(a_0+r)}{l}.
\]
Dividing by $r^l$ and letting $r\to\infty$ bounds $D$
independently of $a_0$, proving that $L$ is finite
over the rational function field and hence over $k(X_0)$.

Normalize $X_b$ in $L$. The resulting $X'$ is again
finite over $X_0$ by the same Nagata argument.
On an affine open $\operatorname{Spec}A$ of $X_b$
meeting $Z_b$ trivialize the diagonal by a nonvanishing
Segre coordinate, shrinking the open as necessary.
Write $I$ for the ideal of $Z_b$, $S=\widehat A_I$ and
$A'$ for the integral closure of $A$ in $L$. Each
$u\in A'$ is a ratio of two diagonal formal sections
of the same degree. Write their functions in the chosen
trivialization as $a,b\in S$.

All maximal ideals of $S$ contain $IS$ and correspond
to the closed points of this part of $Z_b$. At each,
the maximal completion is the original completed local
ring of $A$. Indeed the maximal ideal is extended from
$A$ since $S/IS=A/I$, and all its power quotients
are unchanged by $I$-adic completion, by exactness on
finite modules and the containment $I\subset\mathfrak m$.
By the identity theorem $b$ is nonzero in each of these
completed domains. Thus $b$ is regular in $S$ by faithful
flatness at the maximal ideals. In each maximal completion
the fraction $a/b$ belongs to the ring by the integral
equation of $u$ and normality.

Consequently $a\in bS$
by faithful flatness applied locally to $S/bS$. This
defines compatible ring maps $A'\to S$ over $A$, since
all identities, including independence of the fraction,
hold on the completed domains through the field embeddings.
They agree on overlaps by the same criterion. Reducing modulo
$I$ gives a section of $X'\to X_b$ on $Z_b$. Its image
$Z'$ is closed and maps isomorphically to $Z_b$. Indeed
on these affines $A'\to S/IS=A/I$ is surjective.

At each closed point $x$ of $Z_b$ with chosen lift $x'$
we have maps
\[
          \widehat{\OO}_{X_b,x}
                  \longrightarrow\widehat{\OO}_{X',x'}
                  \longrightarrow\widehat{\OO}_{X_b,x}
\]
with identity composite. The middle ring is a normal
domain of dimension $l$ by the same excellence and
dimension argument as in Proposition~\ref{prop:chosenlift}.
Thus the second arrow is an isomorphism by the prime
chain argument there. It carries the ideal of $Z'$ to
that of $Z_b$ since the maps induce inverse isomorphisms
on the completed reduced loci. For every $a$, the
morphism $Z'[a]\to Z_b[a]$ exists since the ideal of
$Z_b$ maps into that of $Z'$.

It is finite, and is an
isomorphism by the completed local comparison.
Indeed over each closed point the finite algebra has
one maximal ideal above it, and the maximal-ideal
topology there is cofinal with the one induced from
the base, since the fibre algebra is Artinian local.
The finite direct image therefore completes to the
indicated local completion. Apply faithful flatness to
the kernel and cokernel of the structural map. This
proves also that all formal section spaces on $X',Z'$
are exactly the previous ones.

Use $X',Z'$ for $\mathscr X,Z$ from now on. Their
completed local rings and maps to $\mathbb P$ are as
above, so the model retains smoothness and the closed
immersions~\eqref{eq:cutembed}. On this finite extension
uniqueness of a lift is asserted only at its prescribed
centre, by the isomorphism on completed local rings.
The same proof of very
ampleness applies. Given a formal section $v$ of degree
$g$, take a large $a$ so that $a\mathbf h-g\ge0$. Multiply by a coordinate monomial of
this complementary degree nonzero on some path and
divide by a nonzero coordinate monomial of degree
$a\mathbf h$. The quotient is in $L$ by construction.
Undoing the monomial factors gives a rational section
of $\mathcal L_g$ on $\mathscr X$.

At a closed point of $Z$ its coefficient in a local trivialization lies both
in the fraction field of the local ring and in its completion, since its
image in the field of
the lower series is the prescribed series. This equality
holds even if the chosen monomial vanishes at the point,
since its whole series is nonzero by propagation.
For any such fraction $a'/b'$ one has
$a'\in b'\widehat{\OO}\cap\OO=b'\OO$ by faithful flatness.
The section is regular at this point, hence on an
open containing $Z$ by the closed point criterion. The
formal restriction is the original section, by the
injection into the collection of series.

Take finite bases in the given degrees by
Proposition~\ref{prop:formalcount}. All their rational
extensions are regular on a common open containing $Z$.
Choose a Segre coordinate $s_0$ nonzero at the given
$z$. On its affine open all the lines have coordinate
trivializations. Choose a principal open there containing $z$
inside the common regularity open. A sufficiently high
power of its defining function $h$ clears all the
affine denominators, since functions on this principal
open are the localization at $h$.

Multiplying this
power and the cleared sections by $s_0^a$ for sufficiently
large $a$ extends all of them globally. Indeed on the
other Segre opens use the corresponding trivializations and clear
the denominators on the intersections exactly as in
the very ampleness argument. The extension of this
power times $s_0^a$ is the desired $s$, nonzero at $z$.
This proves~\eqref{eq:scalarden}.
\end{proof}

\subsection{Homogeneous fractions in all block degrees}\label{sub:generic39-7}

\sectionopening{In this subsection, we realize the fractions of
Theorem~\ref{th:formallift} in the integral closure of a multigraded
coordinate ring.}

For later use we specify a single homogeneous algebra
in which the numerator and denominator in
\eqref{eq:scalarden} may be taken. Write
\[
  K_0=k(X_0),\qquad K=k(\mathscr X).
\] Choose a nonzero rational section of each
coordinate line on $X_0$ and represent its coordinates
by their coefficients times $T_i$ of degree $e_i$.
Let $C$ be the $k$-algebra generated by the resulting
elements of $K_0[T_0,\ldots,T_l]$. Put
\[
    C^+=\text{integral closure of } C
                    \text{ in } K(T_0,\ldots,T_l).
\]
The ratios within each block generate $K_0$ together,
by the product affine charts, and each block has a
nonzero entry.

Thus $\operatorname{Frac} C=K_0(T_0,\ldots,T_l)$.
Finiteness over $C$ follows from the same Nagata
argument as for $X'$ above, now with the finite
extension of this fraction field. Moreover $C^+$ lies
in $K[T_0,\ldots,T_l]$ by integral closedness there.
It is multigraded. Indeed scaling the variables by
elements of $k^\times$ preserves it. The finitely many
monomials occurring in a polynomial are independent
as functions of the scaling parameters since $k$ is
infinite. Hence evaluating at finitely many tuples
and inverting the resulting square matrix recovers
all homogeneous terms. For a homogeneous element one
can retain the homogeneous part of its monic equation
in the degree of the leading power. In particular
$C^+_0=k$ by algebraic closedness.

Let $s=z_0\cdots z_l\ne0$ be a product of one coordinate
per block. Write $A_0$ for the coordinate ring of
this open in $X_0$, and $A^+$ for its integral closure
in $K$. By transitivity of integral dependence $A^+$
is the coordinate ring of its preimage on $\mathscr X$.
Then
\begin{equation}\label{eq:gradedchart}
   C_s=A_0[z_0^{\pm1},\ldots,z_l^{\pm1}],\qquad
   C^+_s=A^+[z_0^{\pm1},\ldots,z_l^{\pm1}].
\end{equation}
The first equality follows from the coordinate ratios.
For the second use localization of integral closure
by clearing denominators in monic equations. The ring
on the right is integral over $C_s$ and integrally
closed. Indeed an integral element is Laurent over
$K$ and its homogeneous terms are again integral by
scaling. Remove each monomial unit and take the degree
zero part of the resulting monic equation to obtain
a coefficient integral over $A^+$.

Every element of $C^+$ homogeneous of positive diagonal
degree lies in the radical of the ideal generated by
these products $s$. In its homogeneous monic equation
all lower coefficients have strictly positive degree
in every block and each of their monomials in the
original generators contains such a product. Thus
homogeneous primes omitting a positive diagonal form
are exactly those in these charts. By~\eqref{eq:gradedchart}
they correspond to the points of $\mathscr X$, and
the degree-$g$ generators $z^g$ have the transition functions of $\mathcal
L_g$, including for negative
degrees. In particular a homogeneous element defines
a global section.

For a reduced closed subset $D$
take the homogeneous ideal of forms vanishing there.
Its localization at $s$ is the extension of the ordinary
ideal of $D$ on the chart. Indeed a homogeneous fraction
$b/s^u$ vanishing on this part of $D$ has $sb$ vanishing
on all of $D$. Powers localize accordingly. At a point
of the chart further homogeneous localization inverts
exactly the ordinary functions nonzero there, up to
monomial units, as follows by clearing powers of $s$.

At the prescribed point of~\eqref{eq:scalarden} choose
such a chart. For the finite list of basis sections $v$
of the formal spaces under consideration write their
rational expressions $f_v z^g$ in their respective degrees.
All $f_v$ lie in the localization of $A^+$ at the point.
Choose $h\in A^+$ nonzero there clearing all denominators.
In~\eqref{eq:gradedchart} the elements $h,hf_vz^g$
are homogeneous. For $a>0$ sufficiently large we therefore
have
\begin{equation}\label{eq:gradedden}
       t=s^a h\in C^+_{a\mathbf h},\qquad
       t(x)\ne0,\qquad t\widehat V_g\subset C^+_{a\mathbf h+g}.
\end{equation}
Here $x$ is the prescribed point. Equality with the
cleared forms holds as rational sections and thus
on the whole completion, since both sides are regular
near $Z$. We shall call homogeneous elements of $C^+$
\emph{forms} on this model.

\section{The two completed ordinary charts}\label{sec:twocores}

\sectionopening{In this section, we identify the completions of the ordinary
towers of Section~\ref{sec:opposite} along their cores with the corresponding
formal neighbourhoods in the model of Theorem~\ref{th:formallift}.}

The two halves of the ordinary gallery of Section~\ref{sec:opposite} occur in
opposite orders on the two sides. We specify the lifts at their junction
before comparing the completed local rings with those of the model of
Section~\ref{sec:projective}.

\subsection{Ordering the lifts}\label{sub:generic40-1}

\sectionopening{In this subsection, we order the two halves of the gallery so
that the arithmetic word of Section~\ref{sec:gallpair} is the same on both
sides.}

Take $D_0$ a reduced word of length $m>0$ containing
all affine simple types and $D_1=D_0^r$ its reverse.
Use $T=D_0D_1$ for the arithmetic construction, so
$l=2m$. On side $i=0,1$ the ordinary tower has words
$D_i,D_{1-i}$, in that order. Return to $q_0=1$ and
$q_1=Q$ for the two sides as in
Section~\ref{sec:opposite}. The exponents of the
two marked maps in Section~\ref{sec:evaldisplay}
are no longer in use. Write $\sigma_i$ for ordinary
coefficient $q_i$-power, so $\sigma_0\sigma_1=\sigma$.

On affine opens of the standard charts of $B_i^\circ$
use the ordinary lifts from~\eqref{eq:pivots},
\[
           1=a_0,\ldots,a_m,\qquad
                   b_0=\sigma_i(a_m),\ldots,b_m .
\]
The first path $(a_u)$ and the second path $(b_r)$ each consist of rank-one
steps. Put $P_-$ for the unique
negative representative of $b_m I$ and
$E=P_-^{-1}b_m\in I$. This representative varies regularly
by Section~\ref{sec:opposite}. Its entries are polynomials
in $z^{-1}$ of degree at most $dl$ since $P_-=b_m E^{-1}$.
Write $\mathcal J_i$ for the ideal of its differences
from one, coefficient by coefficient. Its radical is the
ideal of $C_i$. We complete along this reduced core.
The coefficient rings of the completed charts are
reduced by the observation before
Lemma~\ref{lem:familypropagation}.

For $0\le u,r\le m$ write the provisional lifts $L_u$
in the arithmetic order as follows. The column $B$ is
used to describe the initial and final lifts.
\begin{equation}\label{eq:seamtable}
 \begin{array}{c|cc|c|cc}
 i& L_u & L_{m+r} & B& L_0 & L_l I\\ \hline
 0&a_u&b_r&1&1&P_- I\\
 1&b_u&P_- a_r E&a_m&\sigma B&P_- B I .
 \end{array}
\end{equation}
The expressions agree at $u=m,r=0$, including as
matrices. Put $J_0=l$ and $J_1=m$. In both cases
$L_{J_i}I=P_- I$.

For $i=0$ take $A_u=L_u$ at every step. For $i=1$ do so up to $m$. At a later
step of type $s$ let $\xi$ denote the corresponding step matrix of the first
path before applying Frobenius. The desired relative element is
$D E^{-1}\rho_s(\xi)E$, with $D=A_{u-1}^{-1}L_{u-1}$
in the Iwahori and having torus one. Initially $D=1$.
Write the wall reductions of $D,E$ as $m_s(U_D)$
and $m_s(U_E)t_E$, respectively. Take as corrected
rank-one matrix
\begin{equation}\label{eq:seamcorrect}
                 m_u=U_D\,{}^{t_E^{-1}}
                           (U_E^{-1}\bar\xi U_E),\qquad
                 A_u=A_{u-1}\rho_s(m_u),
\end{equation}
where $\bar\xi$ is the ordinary reduction. Its wall
image agrees with that of the desired relative element.

The kernel calculation of Lemma~\ref{lem:wallquotient}
puts $A_u^{-1}L_u$ in the Iwahori with torus one.
This proves the induction, with regular formulas over
the whole chart. In particular no power has been put
on the original steps in the second half.

In the other parts of the table use the original step
matrices $m_u$. Thus
\[
        A_0=\sigma B,\qquad
        A_u=(\sigma B)\prod_{v=1}^u\rho_{s_v}(m_v),\qquad
        A_l^{-1}P_- B\in I,\qquad A_{J_i}I=P_-I .
\]
The poles of each $A_u$ and its inverse are at most
$dm+dl\le2dl$.

\subsection{The mixed families over these completions}\label{sub:generic40-2}

\sectionopening{In this subsection, we construct the mixed matrices
in~\eqref{eq:mixedfamily} using the two compatible lifts of
Theorem~\ref{th:looplift}.}

Use Theorem~\ref{th:looplift} with $c=10dl$,
$C=nc$, and write $H,\beta$ for the two lifts. Their
agreement bounds are at most $d\rho$ by the choice
in Section~\ref{sec:gallpair}. For each step matrix
$m_u$ lift the entries to the power basis through
degree $e-1$ by taking first-digit lifts of their
coefficients. Make the determinant one by multiplying
the second column by the inverse determinant, a unit
since the truncation has determinant one. Denote the
result by $\xi_u$. The agreement with $m_u$ is at
bound zero before affine substitution and at bound
$d$ afterwards. Take a mixed lift $\widetilde B$ of
$B$ by the same construction on its successive steps.
Put
\[
           \widetilde A_0=\Sigma\widetilde B,\qquad
           \widetilde A_u=\widetilde A_0\prod_{v=1}^u\rho_{s_v}(\xi_v).
\]
These lifts agree with $A_u$ at bound $2dl$.

For a rational lift $\gamma$ of a site set
\begin{equation}\label{eq:sitefamily}
 \begin{aligned}
        a&=\gamma\widetilde A_l,\qquad
        R_u=\Sigma\big(\widetilde A_l^{-1}\beta(P_-)\big)
                                                   \widetilde A_u,\\
        p_u&=\Sigma\big(\widetilde A_u^{-1}\beta(P_-)\big)
                                                   \widetilde A_u .
 \end{aligned}
\end{equation}
These satisfy~\eqref{eq:mixedfamily} with
$h=R_0$: indeed
$\widetilde A_l^{-1}\beta(P_-)\widetilde B$
agrees with $A_l^{-1}P_- B\in I$ at bound
$d\rho+3dl<e$, so its twist $h$ belongs to the
Iwahori by Lemma~\ref{lem:shiftedI}.

The bounds on
$(\gamma^{-1}a)^{\pm1}$ are immediate. On the
reduced core $\beta(P_-)=1$ and
$c_u=\gamma\widetilde A_u$; in particular $c_l=a$.
The last formula in~\eqref{eq:sitefamily} follows from
$p_u=\Sigma(R_u^{-1}R_l)R_u$. It has two-sided agreement
with the ordinary position
\begin{equation}\label{eq:siteposition}
                        g_u=\sigma(A_u^{-1}P_-)\,A_u
\end{equation}
at bound $d\rho+4dl\le2d\rho$.

At cut $J_i$, the first factor of~\eqref{eq:siteposition}
lies in the Iwahori because $A_{J_i}I=P_-I$.
Hence over any coefficient quotient $g_{J_i}\in I$ if and only if
$P_-=1$ there: a negative representative in the Iwahori has
no negative powers and its constant negative unipotent
lies in the positive Borel, which forces it to be $1$
over any ring by the open product cell. Thus the
ordinary position ideal is exactly $\mathcal J_i$.
Proposition~\ref{prop:ordposition} applies since
$2d\rho+B_*\le e$, giving on the completed chart
\begin{equation}\label{eq:siteorder}
       \mathfrak h_{J_i}\subset\mathcal J_i^{N_*},
                  \qquad
       \sqrt{\mathfrak h_{J_i}}=\sqrt{\mathcal J_i}.
\end{equation}
For the distinguished list only the displayed inclusion and radical comparison are used.

\subsection{Gluing and the rational sites}\label{sub:generic40-3}

\sectionopening{In this subsection, we glue the local maps and characterize
their images on closed points using the rationality criterion in
Proposition~\ref{prop:ordposition}.}

Use primes on the second choice of charts and lifts.
The matrix $\kappa=\widetilde A_l^{-1}\widetilde A'_l$
satisfies
\[
      \Sigma(\kappa)R'_l=R_l\kappa,\qquad a'=a\kappa,
       \qquad k_u=R_u^{-1}\Sigma(\kappa)R'_u
                             =\widetilde A_u^{-1}\widetilde A'_u .
\]
Since the same $P_-$ and $\beta(P_-)$ were used on
both sides, $k_u$ agrees at bound $4dl$
with $A_u^{-1}A'_u\in I$. Thus
Lemma~\ref{lem:shiftedI} applies and~\eqref{eq:germweight}
holds with the actual ordinary torus ratios, the
ordinary torus here and the one obtained from ordinary
partners there having the same $Q$-power.

The ratios are computed equally using $L_u$ since the
corrections have torus one. For the second half on side
one the consecutive torus values are
\begin{equation}\label{eq:seamtorus}
       \operatorname{tor}(E)^{-1}
          \operatorname{tor}(a_r^{-1}a'_r)\operatorname{tor}(E'),
                                 \qquad 0\le r\le m .
\end{equation}
The extra factors cancel between consecutive
values, including at $r=1$, so the edge units are those
of $(a_u)$ followed by $(b_r)$ on side zero, and of $(b_r)$ followed by $(a_u)$ on side one.

The lists therefore glue as projective coordinates.
The family criterion after Theorem~\ref{th:closedlift}
and the ensuing identification under finite extension
provide a map to the completion of $\mathscr X$ along
$Z$. These maps agree on overlaps since their reductions
at every order factor through~\eqref{eq:cutembed}.
Left translation of $\gamma$ by $\Gamma$ preserves
the map pointwise by the list comparison, whereas right
multiplication by a rational Iwahori element can change
the parametrization of a panel. We fix one lift
$\gamma_c$ of each site $c$, the same for the two sides
over the same chamber orbit; the subscript distinguishes it
from the changes of trivialization in~\eqref{eq:framecomp}.

\begin{prop}\label{prop:corepoints}
On each side the induced maps on $C_i$ are injective
on closed points, with mutually disjoint images for
different sites. Their union on closed points consists
of the paths of $Z$ whose chamber at $J_i$ is rational.
\end{prop}
\begin{proof}
On $C_i$ the chamber at $J_i$ is $\gamma_c I$, by
$P_-=1$ and agreement at the geometric point. If two
images agree then the sites coincide by Theorem~\ref{th:cutsections},
and the common translating element fixes
$\gamma_c I$, so is trivial by~\eqref{eq:tracepole};
hence the ordered mixed chambers agree. For two lifts
of each of these the discrepancy has agreement at
bound $4dl<e$ with the ordinary discrepancy.

Hence the
ordinary chambers agree by Lemma~\ref{lem:shiftedI}.
For $i=0$ the table~\eqref{eq:seamtable} gives the entire ordinary point. For
$i=1$ the second half recovers $(a_u)$ before application of Frobenius since
$P_-=1$ and $E\in I$, and the first half recovers $(b_r)$.
This proves injectivity.

Conversely translate the given rational chamber at
$J_i$ to its fixed representative $\gamma_c I$ and
use $\gamma_c$ as the origin of the mixed gallery.
On side zero the initial chamber is also $\gamma_c I$
since $c_0 I=\Sigma(c_l)I$. Reading the whole gallery
from this lift gives ordinary pivots by using one unit
coordinate in each rank-one first column. Their mixed
lifts realize the prescribed chambers, and the ordinary
endpoint is $I$ by the agreement criterion.

On side one read $c_m I,\ldots,c_l I$ first from
$\gamma_c$, to obtain the first path before applying Frobenius. Start the second path
at the Frobenius of the resulting endpoint lift. Its
chamber is $c_0 I$ since $\gamma_c$ is rational. Read
$c_0 I,\ldots,c_m I$ from this lift, with
the prescribed pivots at each step; its ordinary
endpoint is again $I$, and the
second path begins in ordinary coordinates at $\sigma a_m$.
This gives a point of $C_1$.

Its table has
$P_-=1$ and has the same ordered ordinary chambers
as the two pieces just read, since correcting at the junction
preserves them. All lifts, including those of the
reconstructed pieces, have both poles $\le2dl$
from the origin, so the agreement criterion over the
perfect field transfers equality of the ordinary
chambers to the mixed ones, as required.
\end{proof}

\subsection{The full formal neighbourhood}\label{sub:generic40-4}

\sectionopening{In this subsection, we compare the completed local rings of
the ordinary towers with those of the model at the points of
Proposition~\ref{prop:corepoints}.}

\begin{theorem}\label{th:corecompletion}
For each site $c$ on side $i$ the reduced map is a
closed immersion $C_i\to\mathscr X$ with image $C_c$
in $Z$, and the construction induces an isomorphism
\begin{equation}\label{eq:corecompletion}
              \widehat{B_i^\circ}_{C_i}\ \simeq\
                                      \widehat{\mathscr X}_{C_c}.
\end{equation}
The scheme $\mathscr X$ is smooth along these images.
\end{theorem}
\begin{proof}
At a closed point of $C_i$ the completed
local ring of the ordinary tower is
$S=k[[T_1,\ldots,T_l]]$ by the standard charts on the
smooth tower. Compare~\eqref{eq:sitefamily} to its
specialization $y$ by Proposition~\ref{prop:localgerm}
with $\delta=1$. We show that the substitution $W(T)$
has invertible linear part.

Write $\mathfrak n=(T_1,\ldots,T_l)$. The initial
Iwahori $h$ equals its constant term modulo
$\mathfrak n^{Q/p}$ in all digits: it is the
twist of $\widetilde A_l^{-1}\beta(P_-)\widetilde B$;
subtract the constant term before twisting and clear
at bound $d\rho+3dl\le e$, so that the cleared difference has
all digits in $\mathfrak n$, and apply the last assertion
of Lemma~\ref{lem:shiftedI}. The fixed point $K$ in
Proposition~\ref{prop:localgerm} is likewise one modulo
$\mathfrak n^{Q/p}$ since $\kappa_0=1$ and the final
discrepancy before twisting specializes to one, with
clearance $2dl$.

Suppose a tangent vector lies in the kernel of the
linear part of $W$. Carry the ordinary partner
calculations of that proposition to the dual numbers
in this direction. The two initial $h$ partners now
agree, the partner of $K$ is $1$ since $Q/p\ge2$, and
the target step matrices are constant since $W=0$ on
this test. For the source steps we use the
$m_u$ themselves as ordinary partners.

They are constant
as series in $z$ and lift exactly the truncated matrices.
Consequently the ordinary discrepancies in the proof
of~\eqref{eq:solvebend} say that the successive partial
products of the $m_u$ under the rank-one maps have the
same chambers as their constant specializations over
the dual numbers. As $\sigma B$
is constant on this test, every $A_u I$ is fixed.

On side zero each pivot is consequently constant, by
the rank-one column criterion of Lemma~\ref{lem:wallquotient}
starting with the fixed initial lift. On side one the first half recovers the
pivots of $(b_r)$ since its initial
lift $\sigma B$ is constant. In particular $P_-I$ is
constant and equals $I$, so $P_-=1$ over the dual numbers
by the negative representative criterion. The second half
therefore recovers the chambers of $(a_u)$ before Frobenius and hence also
their pivots. So the kernel is zero. All Iwahori comparisons in this
tangent calculation took place in ordinary loops, after
the integral comparisons on $S$.

It follows that $W(T)$ has a formal inverse. By
\eqref{eq:chosenlocal}, the definition of the selected
centre and the agreement of the projective lists,
the map to $\mathscr X$ induces an isomorphism of the
two full completed local rings, since both maps
from the completed ambient ring are onto and the
substitution identifies them. In particular the differential
is injective on the reduced core.

The core is projective and its map to $\mathbb P$
is injective on closed points; this map is finite.
Embed its graph in projective space over
the target. Over a given closed point take a hyperplane
missing the finite set of points in the fibre, and
remove the closed image of its intersection with the
graph.

On an affine open in the remaining neighbourhood
the graph is affine and proper, hence finite by
\cite[Lemma 45.11, tag 01WN, p.~108]{Mor}.
Such opens cover since the target has closed points
in every nonempty closed subset. The cotangent and
Nakayama argument for~\eqref{eq:cutembed} makes the
map a closed immersion. This identifies the core with
a reduced closed $C_c\subset Z$ since $Z\simeq Z_0$.
Images on one side are disjoint since an intersection
would contain a closed point.

For every $a\ge1$ the $a$-th neighbourhood of $C_i$
in $B_i^\circ$ maps to $Z[a]$, and in fact to the
$a$-th neighbourhood of $C_c$ in $\mathscr X$, since
the defining ideal of $C_c$ maps to zero on the reduced
core. This neighbourhood in the tower is projective,
being the corresponding thickening in the projective
$B_i$ supported within $B_i^\circ$, so the map is
finite by the same argument. The completed local ring
isomorphisms above induce the given isomorphism on the
reduced cores, hence identify the core ideals and
every quotient by their powers.

The finite maps on these neighbourhoods are isomorphisms
by the closed completion criterion in the proof of
Theorem~\ref{th:formallift}. The isomorphisms are
compatible at all orders and give~\eqref{eq:corecompletion}.
Smoothness along $C_c$ follows from
Proposition~\ref{prop:chosenlift} and the comparison in
Theorem~\ref{th:formallift}, since the smooth open
contains every closed point of $C_c$.
\end{proof}

\section{The line identifications and the common vanishing bound}
\label{sec:lineid}

\sectionopening{In this section, we verify the line bundle and vanishing
hypotheses of Section~\ref{sec:ring} on the two formal neighbourhoods of
Theorem~\ref{th:corecompletion}.}

For the verification of Hypothesis~\ref{hyp:raw}, recall the edge lines of
Section~\ref{sec:galleries}. Their coordinates transform
by the consecutive torus units of Lemma~\ref{lem:wallquotient}.
We write tensor products of lines, with their
linearizations, additively. On $B_i$
denote by $H_{\rm raw}$ the sum of the edge lines of
first path before Frobenius with coefficients $c_s=a'_s/2$ and by $S_{\rm
tail}$ the sum on the second path with the
same coefficients. The local height line of
Section~\ref{sec:localK} is
\[
                           \mathcal L=q_i H_{\rm raw}.
\]

Indeed on the first path $f_i$ raises the coefficients to the $q_i$-th power,
so the first-column transition units are raised to this power. The
linearization on the image of this path uses the $q_i$-th power of the
original action. The same identification holds in local trivializations with
their
torus actions since the rank-one charts and changes
are defined over the prime field.

\subsection{An equivariant determinant at the endpoint}\label{sub:generic41-1}

\sectionopening{In this subsection, we compute the contribution of each
gallery step to the relative determinant using the wall lattices of
Section~\ref{sec:gallpair}.}

At a column $\eta$ use the lattice
$\Lambda_\eta=\bigoplus_a z^{d_{\eta a}}k[[z]]e_a$.
On an ordinary chamber $pI$ take the relative dual
determinant
\[
       \mathcal D_\eta(p)=
       \det(p\Lambda_\eta/L)^\vee\otimes\det(\Lambda_\eta/L)
\]
using a common bottom lattice $L$ sufficiently deep.
The expression uses the subbundles of
Section~\ref{sec:opposite}. Shrinking $L$ adds two
mutually dual factors canonically cancelling, so we
may use any common sufficiently deep sublattice
locally for a comparison. The torus and loop scaling
preserve $\Lambda_\eta$ and a standard bottom, giving
a linearization. At the base chamber the normalization
gives the trivial line of weight zero.

Consider an edge from lift $p$ to $p'=p\rho_s(\xi)$.
By~\eqref{eq:walltuple} and the computation of
\eqref{eq:shiftword}, both lifts take the wall lattice
$\Lambda_{\eta,s}$ of depths $w_{\eta a}(s)$ to the
same lattice. Use $p z^L\Lambda_{\eta,s}$, $L\gg0$,
as common bottom in the
adjacent ratio; it is unchanged by allowed changes of
lifts by Lemma~\ref{lem:walltests}. The two quotients
have bases given by transport by the respective lifts
of the coordinate layers from $d_{\eta a}$ through
$L+w_{\eta a}(s)-1$ at coordinate $a$.

Under an
Iwahori discrepancy of torus $t_0$ the determinant
in these bases is
\[
           \prod_a\mu_a(t_0)^{L+w_{\eta a}(s)-d_{\eta a}}
                              =\lambda_{\eta,s}(t_0).
\]
Indeed apply the triangularity calculation
of~\eqref{eq:wallminor} over ordinary loops, with the
factor from the common $L$ cancelling. The coordinate
of a functional in the dual determinant changes by
this same factor since the functional is evaluated
on the changing basis. Thus in the ratio of the ending
to starting dual determinants the coordinate changes
by $v^{h_{\eta,s}}$ when the consecutive torus ratio
is $\alpha_s^\vee(v)$.

This identifies the ratio line with the edge line to
power $h_{\eta,s}$, together with the linearizations. The quotient is an ordinary trivial line on a
projective integral tower, and any discrepancy of the
linearizations is a character. Indeed each group
element acts in the given trivialization by a global
unit, constant on the tower. The character is trivial
at the fixed path of stays, where the endpoint ratio
is trivial and the edge line has weight zero. Thus
the product of the $\mathcal D_\eta$ with multiplicities
$m_\eta$, pulled back at the last chamber of $f_i$,
identifies equivariantly with
\begin{equation}\label{eq:ender}
                E_i^{\rm end}=q_iH_{\rm raw}+S_{\rm tail},
\end{equation}
by telescoping the adjacent ratios and~\eqref{eq:halfwalls}.

On $B_i^\circ$ project $P_-\Lambda_\eta$ to $\Lambda_\eta$
in the bounded quotient along the discarded lower
terms of Section~\ref{sec:opposite}. These terms have
$M_*j+D_* h_a<D_*h_\eta$ for $z^j e_a$. The projection
is invertible: the negative representative and
its inverse preserve the discarded terms before
truncation. For a vector in the kernel modulo the
common bottom subtract its projected part, which lies
in that bottom. Its inverse image then lies both in
$\Lambda_\eta$ and in the discarded terms, hence is
zero. Ranks agree by determinant one. This gives the
claim at each closed point and hence on the chart.

The determinant of the projection is a nonvanishing
section of $\mathcal D_\eta$, equivariant of
weight zero since the projection and the
normalization by the standard lattice commute with
the action. The product gives a specified equivariant
unit $\epsilon_i$ of~\eqref{eq:ender} on the negative
open. We use the same unit for all tensor powers.

\subsection{The arithmetic degrees and the local height line}\label{sub:generic41-2}

\sectionopening{In this subsection, we identify the two arithmetic line
bundles on the completed charts of Section~\ref{sec:twocores} and determine
their weights at the fixed points.}

Use
\[
               \ell_i=Q e_{J_i},\qquad
                    \mathcal L_i=\mathcal L_{\ell_i}
\]
in the free lattice of Section~\ref{sec:projective}.
The powers of the corresponding coordinate sections
generate these two lines. The point and differential
criteria used the original lists at \emph{all} cuts; the
$Q$-powers at these two cuts are taken only now, keeping the
model and all its other coordinates.

First at every basis degree $e_u$ give the completed
line its ordinary model on $B_i^\circ$ using the tensor
of edge lines with exponents $b_{uj}$ of~\eqref{eq:germweight},
in the order of~\eqref{eq:seamtable}: the
coordinate sections of the pulled-back
$\OO(1)$ in the local trivializations are the list
entries, which on changing trivialization transform by
these factors, on the second half of side
one by~\eqref{eq:seamtorus}. Write $H=H_{\rm raw}$
and $S=S_{\rm tail}$ in the next table. The two
special basis degrees give the following models, with
a common factor of $-2c_*$ suppressed,
\begin{equation}\label{eq:anchorlines}
 \begin{array}{c|cc}
       & e_{J_0}&e_{J_1}\\\hline
  0 &H+S&H+QS\\
  1 &H+S&QH+S .
 \end{array}
\end{equation}

At these two basis degrees add to the actual models
the following powers of $E_i^{\rm end}$,
\[
 \begin{array}{c|cc}
       &e_{J_0}&e_{J_1}\\\hline
  0&2c_*&2c_*Q\\
  1&2c_*&2c_*
 \end{array}
\]
with the corresponding powers of $\epsilon_i$ in the
identification with the completed line, all other
basis lines unchanged. Tensor products and
duals give linearized $\mathcal B_{c,g}$ on the
whole ordinary open, identified multiplicatively with
the completed $\mathcal L_g$ under~\eqref{eq:corecompletion};
no root of a trivialized line is involved.

By~\eqref{eq:ender} the corrected models at $e_{J_i}$
are trivial on their own sides, equivariantly. On side
zero the correction at $e_{J_1}$ gives
$2c_*(Q-1)H$. On side one the correction at $e_{J_0}$
gives the same expression on the first path before Frobenius.
Multiplication by $Q$ and $\mathcal L=q_iH$ thus give
\begin{equation}\label{eq:degreeparameters}
  \mathcal B_{c,\ell_i}\simeq\OO,\qquad
  \mathcal B_{c,\ell_{1-i}}\simeq\mathcal L^{a_i},\qquad
        a_0=2c_*Q(Q-1),\qquad a_1=2c_*(Q-1).
\end{equation}
These isomorphisms are equivariant
on $B_i^\circ$; no action on
$\mathscr X$ is assumed.

Generators on the ordinary opens: for the trivial line take $1$;
for the other line let
$y$ run over the endpoints of all binary choices on the first path. Project
the corresponding lattice before Frobenius in each
column to the monomial lattice $\dot y\Lambda_\eta$
along its coordinate complement modulo the common
bottom; the two ranks agree. Its determinant, with the target determinant
identified with the fixed
standard determinant by ordered monomial bases, is
a global section of the relative dual determinant.

Normalize this choice to be one at the monomial point
in the corresponding trivialization. A deeper common bottom
gives the same normalized determinant by cancelling
the identity on the added subspace. Take the product
with multiplicities $m_\eta$ and the power $q_i a_i$.
By the calculation above this is a section of the
second line of~\eqref{eq:degreeparameters}.

These sections are homogeneous since the projections
use coordinate subspaces stable under torus and loop
scaling. At a binary fixed point with endpoint $y$ on the first path the
corresponding section is nonzero and the fibre weight is $-q_i a_i r(y)$ by
Section~\ref{sec:localK}, so with the convention of
Section~\ref{sec:divisors} the section has weight $q_i a_i r(y)$. Every binary choice along the first path gives a fixed
point in the open by retracing that path in the second half.
At an arbitrary closed point of the open the scaling
orbit has a limit at zero by projectivity over the
contracting coefficient space.

The limit is fixed and
lies on the core, and fixed points are binary since
the coordinates on every invariant standard chart have
nonzero weights by regularity of $\psi$. A homogeneous
section nonzero at this limit is nonzero at the original
point by stability and closedness of its zero set.
Thus these sections generate on the whole
open, with absolute weights $\le a_i q_i S_i$,
$S_i$ as in Section~\ref{sec:ring}.

\subsection{A test at every specialization}\label{sub:generic41-3}

\sectionopening{In this subsection, we use Proposition~\ref{prop:ordposition}
to obtain a uniform order of vanishing for the sections in
Hypothesis~\ref{hyp:raw}.}

\begin{theorem}\label{th:rawactual}
Use the model of Theorem~\ref{th:formallift} and both
sets of sites. Take any reduced closed locus
$X_{\rm cov}\subset Z$ containing the cores. The
completed identifications and linearized lines satisfy
Hypothesis~\ref{hyp:raw} with
\begin{equation}\label{eq:srow}
                   s=Q c_*/K_*,\qquad K=2K_* .
\end{equation}
Here the constants satisfy~\eqref{eq:scale}, and in part
\textup{(b)} of that hypothesis $b=1$.
The model is smooth near every core, including the
retracing loci on side zero, independently of the
choice of moves.
\end{theorem}
\begin{proof}
Theorem~\ref{th:corecompletion} and the multiplicative
identifications just constructed give part (a).

The two arithmetic lines are globally generated and
$\eta^X$ is very ample. For part (b) take the global
sections of $\mathcal L_i$ which are $Q$-th powers of
the distinguished coordinates at $J_i$. Write $J$ for
their ideal in local trivializations, and $Y_i$ for the reduced
union of all cores on this side. By~\eqref{eq:siteorder},
at every completed core we have
\begin{equation}\label{eq:bothchartsorder}
      J\subset\mathcal J_i^{QN_*},\qquad
               \sqrt J=\sqrt{\mathcal J_i},\qquad
               QN_*\ge\lceil s\rceil .
\end{equation}
The last inequality follows from~\eqref{eq:costrow};
trivializations by the endpoint units do not affect
these ideals.
In particular $J^n\subset\mathcal J_i^a$ if
$nQN_*\ge a$.

On $Z$ the common zero set is $Y_i$ by
Propositions~\ref{prop:ordposition} and~\ref{prop:corepoints},
testing closed points. Suppose $x\in V(J)$ specializes
to some point of $Z$. Then $\overline{\{x\}}\cap Z$ contains a closed point $z$,
and $z\in Y_i$. In the completed local
ring of $\mathscr X$ at $z$, each local generator of
the ideal of $Y_i$ has some power in $J$, by
\eqref{eq:corecompletion} and~\eqref{eq:bothchartsorder}.
The same holds in $\OO_{\mathscr X,z}$
by faithful flatness; as $x$ corresponds there to
a prime containing $J$, $x\in Y_i$.
Hence every $x\notin Y_i$ with
$\overline{\{x\}}\cap X_{\rm cov}\ne\emptyset$ has one of the distinguished
sections nonzero at $x$. Each such section has the
required order at all cores on that side, proving (b).

Finally
\[
        a_0/s=2K_*(Q-1),\qquad
        a_1/s=2K_*(1-Q^{-1}),
\]
so~\eqref{eq:scale} holds. By~\eqref{eq:marksize} this
$K$ is fixed before $Q$ and $e$, even though the
interpolation degrees, $c_*$ and $N_*$ can vary with
them. Smoothness was proved in
Theorem~\ref{th:corecompletion}.
\end{proof}

\section{Incidence and equality on the completed overlap}
\label{sec:mixedoverlap}

\sectionopening{In this section, we identify the incidence locus of two
opposite cores and compute the induced map on completions. These are the
local comparisons required in Corollary~\ref{cor:geometric}.}

Use one site per rational chamber orbit on each side,
with representatives $\gamma,\gamma'$ for the two sites
under comparison. Let $i$ be the reference side,
$j=1-i$ the opposite side, $D=D_i$, $E=D_j$. We
verify the incidence and precision assertion of
Hypothesis~\ref{hyp:precision}, in fact with equality on a whole completion. The word
$T$ in Sections~\ref{sec:gallpair}--\ref{sec:twocores}
is always in arithmetic order $D_0 D_1$ in this
calculation, even on reference side one.

\subsection{The possible translation and its ordinary representative}\label{sub:generic42-1}

\sectionopening{In this subsection, we use the pole bound of
Section~\ref{sec:gallpair} to determine which translate can meet the
reference core.}

For $X_{\rm cov}$ use $Z$. As closed pieces take the
images of all the $Z_U$ in Section~\ref{sec:closedpaths},
with all their indicated origins, and the individual
cores. Use the ordered mixed lists of~\eqref{eq:ballpath}
and~\eqref{eq:sitefamily}; they give proper
parametrizations, and equality in $Z$ is
common translation by Theorem~\ref{th:cutsections}
and~\eqref{eq:cutembed}. Every chamber on each list is
within $\rho+l$ simple steps of the rational origin.
For the second case of~\eqref{eq:seamtable} start at
the middle chamber and traverse the first half backwards
or the second forwards. We can and do take $d\ge e_*$
from~\eqref{eq:mixbound} in the initial choice of
Section~\ref{sec:gallpair}. Then
$8e_*(\rho+l)\le100d\rho$, so Proposition~\ref{prop:frames}
gives the transition maps on $Z$ and the trivializations in~\eqref{eq:framecomp}.

If the opposite cores meet, there is therefore a
unique $\delta\in\Gamma$ taking the opposite list to
the reference one at their common points. The rational
element
\begin{equation}\label{eq:reachable}
                        G_0=\gamma^{-1}\delta\gamma'
\end{equation}
is reached from the base, modulo $I$, by a gallery of
type $D$ with stays allowed (the first
half if $i=0$, the second if $i=1$), and has both poles $\le dm$ by
Lemma~\ref{lem:walkbound}. Two reachable choices would give a conjugate of
their quotient with both poles $\le2dm$, so are
equal by~\eqref{eq:tracepole}. If no translate is
reachable the cores are disjoint.

Suppose now that a translate is reachable. Choose a
rational ordinary representative $g$ of the \emph{matrix}
$G_0$ in the sense of two-sided agreement at bound $dm$.
We also construct the path $r$ used in~\eqref{eq:four}.
The rational Weyl position of $G_0$
is a subexpression endpoint of $D$ by the panel rule.
Take a rational Iwahori decomposition $G_0=u_1\dot y u_2$
with the Weyl lift the product for that subexpression,
absorbing the torus unit into an Iwahori factor.

Use the ordinary partners of $u_1,u_2$ from
Section~\ref{sec:localgerms} and the same Weyl lift
with $\vpi$ replaced by $z$. This gives
$g\in G(\mathbf F_Q((z)))$ with the required agreement.
The ordinary subexpression gallery translated on the
left by the first ordinary factor is a rational $r$ of
type $D$ to $gI$. In particular $\sigma_i g=\sigma_j g=g$.

Two such partners for $G_0$ differ entrywise by
multiples of $z^{e-dm}$. On any lift $A'$ with both
poles at most $2dl$ their actions give the same chamber
and the same discrepancy torus, since the relative matrix
minus $1$ is divisible by
$z^{e-2dm-4dl}$ after conjugation by $A'$. This
uses agreement of the whole matrix: equal final
chambers $gI$ alone would allow a right Iwahori factor
moving intermediate chambers.

\subsection{The ordered ordinary chambers}\label{sub:generic42-2}

\sectionopening{In this subsection, we describe the chambers in the two
halves of the gallery which enter the incidence criterion of
Theorem~\ref{th:alloverlap}.}

Write the opposite core point as $(v,d')$ in the
notation of~\eqref{eq:four}. Here $v,d'$ have type $E$
from the base and $\operatorname{end}d'=\sigma_j
\operatorname{end}v$. Write $w=(d')^r$, of type $D$,
for its tail, from $\sigma_j\operatorname{end}v$ to
$o=I$. Put
\[
                       H_* = g\operatorname{end}v .
\]
At a closed point of the intersection the ordered
chambers have
\[
        \widetilde A_u^{-1}G_0\widetilde A'_u\in I
                     \qquad(0\le u\le l)
\]
with the lifts of~\eqref{eq:sitefamily}, primes for
the opposite side. By agreement at bound
$4dl+dm<e$, the same holds for $A_u^{-1}g A'_u$
in ordinary coordinates. For $i=0$ the last chamber
gives $H_*=o$, and for $i=1$ the middle chamber gives
the same equality. As the condition is closed by the bounded
coefficient conditions and the translating element is fixed,
necessity holds on the underlying intersection
over any residue extension.

On the opposite reduced core take the open where $H_*$
has a negative representative $h$. Complete along the
reduced closed set $H_*=o$. Locally we are over a
reduced complete ring $S$ with radical ideal $J$,
by Section~\ref{sec:localgerms}. Here $h=1$ modulo $J$
and its two poles are at most $2dm$ since
$hI=g\operatorname{end}v$. Define a point of the
reference completion by the following pair of ordinary
paths, the raw head and the tail,
\begin{equation}\label{eq:arithmeticbh}
              b_h=\big((\sigma_j h)^{-1}g w,\
                                (\sigma h)^{-1}g v\big).
\end{equation}

Indeed $g w_0=(\sigma_j h)I$, so the first path starts
at $o$, and $\sigma_i$ maps its endpoint $(\sigma_j h)^{-1}gI$
to $(\sigma h)^{-1}gI$, the start of the
tail. The negative representative of the last chamber
is
\begin{equation}\label{eq:negativeJ}
                            P_-=(\sigma h)^{-1}h .
\end{equation}
It is negative by the subgroup property and has both
poles at most $dl$ from the reference path. The
translated galleries are regular by the pivot formulas
and Lemma~\ref{lem:wallquotient}, working locally on
opens of unit pivots. The coefficient ideal of $P_--1$
and its radical map into $J$, so the map
to the reference completion is defined. In the ordinary
order of~\eqref{eq:four}, applying $\sigma_i$ also to
the first path of~\eqref{eq:arithmeticbh} gives the
last two blocks of the four-block path translated
by $(\sigma h)^{-1}$, since $\sigma_i\sigma_j=\sigma$.

More precisely write $I_h$ for the coefficient
ideal of $h-1$. Multiplication by $\sigma h$
preserves the coefficient ideal of a Laurent
matrix, by invertibility with Laurent inverse.
It takes $P_--1$ to $h-\sigma h$. Each
coefficient $x$ of $h-1$ lies in $J$,
so $(x-x^Q)=(x)$ by completeness.
Hence $\mathcal J_iS=I_h$, and the pullback
of the reduced core ideal lies between $I_h$
and $\sqrt{I_h}$.

In arithmetic order put $\lambda_h=(\sigma h)^{-1}g$.
For $0\le t\le m$ the chambers from
\eqref{eq:seamtable} in both orders are
\begin{equation}\label{eq:orderedopposite}
  \begin{array}{c|cc|cc}
       i&A'_t I &A'_{m+t} I&A_t I&A_{m+t}I\\ \hline
       0 &w_t &v_t &\lambda_h w_t&\lambda_h v_t\\
       1 &v_t &w_t &\lambda_h v_t&\lambda_h w_t .
  \end{array}
\end{equation}
For $i=0$ the two translating matrices in
\eqref{eq:arithmeticbh} are equal. For $i=1$ one has
$q_j=1$ and the second half of the arithmetic list
uses $P_-h^{-1}=(\sigma h)^{-1}$. Neither the terminal
right factor in~\eqref{eq:seamtable} nor the junction
corrections change these chambers. In particular
\[
                 A_u^{-1}\lambda_h A'_u\in I
                               \qquad(0\le u\le l).
\]

\subsection{The mixed comparison at every order}\label{sub:generic42-3}

\sectionopening{In this subsection, we compare the two systems of coordinates
on the formal neighbourhood of the incidence locus
using~\eqref{eq:corecompletion}.}

\begin{theorem}\label{th:alloverlap}
For a reachable translate~\eqref{eq:reachable} the
incidence on the opposite core is precisely $H_*=o$
on geometric points. Under~\eqref{eq:corecompletion},
the completed map from that core near incidence is
\eqref{eq:arithmeticbh}. Consequently
Hypothesis~\ref{hyp:precision} holds for every finite
precision $P$ allowed there.
\end{theorem}
\begin{proof}
Let $x$ be the reference family of~\eqref{eq:sitefamily}
at $b_h$ and $y$ the opposite family on the given
reduced core. Use the two lifts of
Theorem~\ref{th:looplift} with the same choices as
before. Put
\[
           \mathcal H=H(h),\qquad
           T_h=(\Sigma\mathcal H)^{-1}G_0,\qquad
           \kappa=\widetilde A_l^{-1}T_h\widetilde A'_l .
\]

Both lifts are defined since
\[
       \deg h\le 2dm\le10dl,\qquad \deg P_-\le dl .
\] The
opposite endpoint lift is $\beta(1)=1$.
Equations~\eqref{eq:negativeJ} and~\eqref{eq:langlift}
give the identity
\begin{equation}\label{eq:sigmath}
      \Sigma\big(\beta(P_-)^{-1}T_h\beta(1)\big)
              =\Sigma(\mathcal H^{-1}G_0)=T_h .
\end{equation}
At every cut,
substitution of~\eqref{eq:sitefamily} gives
\[
 \begin{aligned}
   k_u&=(R_u^x)^{-1}\Sigma(\kappa)R_u^y\\
      &=\widetilde A_u^{-1}
          \Sigma\big(\beta(P_-)^{-1}\widetilde A_l\kappa
                         (\widetilde A'_l)^{-1}\beta(1)\big)
                                            \widetilde A'_u
        =\widetilde A_u^{-1} T_h\widetilde A'_u .
 \end{aligned}
\]
In particular $k_l=\kappa$. Also
\[
         a_x\kappa=\gamma T_h\widetilde A'_l
            \equiv\gamma G_0\widetilde A'_l
            =\delta a_y \pmod{J}
\]
since $\mathcal H=1$ on the reduction; this is the
offset relation of~\eqref{eq:galleryiso} with element
$\delta^{-1}$.

By~\eqref{eq:orderedopposite} each $k_u$ has an ordinary
Iwahori partner $A_u^{-1}\lambda_h A'_u$ at bound
$4dl+d\rho+dm<e$. Hence $\Sigma k_u$ belongs to
the mixed Iwahori by Lemma~\ref{lem:shiftedI}.
Theorem~\ref{th:cutsections} or~\eqref{eq:germweight}
now identifies the projective maps over the complete
ring. The opposite map lands in $Z$ and the reference
one in $Z[a]$ modulo $J^a$ for every $a$, so
the joint closed immersion~\eqref{eq:cutembed}
over all cuts gives equality of the maps to
$\mathscr X$ at every order.
Taking $h=1$ gives
the converse incidence on geometric points.

Every reachable translate occurs. Take the rational
gallery $r$ above on the reference side followed by
its reverse. On the opposite side take
$v=d'=g^{-1}r^r$ in the notation of~\eqref{eq:four}.
This is allowed since coefficient powers fix the
rational gallery. Then $H_*=o$ and the comparison
takes the ordered lists into one another with translating
element $\delta$; the number of choices of $r$
does not affect the number of sites or translates.

Finally the ideal generated by the coefficients of the
entries of $h-1$ has radical equal to the ideal of the reduced
incidence, so their powers are cofinal by Noetherianity and
the comparison holds on either completion.
Pulling it back along a complete discrete valuation
arc centred at incidence gives equality at every order,
in particular modulo $\mathfrak n^{P k_h}$ as required
in~\eqref{eq:precision}, and equality when $h=1$.
For arcs centred outside incidence the necessary
condition already proved gives the required alternative.
\end{proof}

\subsection{The proper path maps}\label{sub:generic42-4}

\sectionopening{In this subsection, we show that the proper maps attached to
galleries respect the coefficient identifications of Section~\ref{sec:sim}.}

We verify the remaining geometric comparisons in
Section~\ref{sec:sim} on the same $\mathscr X$ and
$X_{\rm cov}=Z$. Let $R$ bound the length of the initial segment as required
in Subsection~\ref{subsec:transport}. In making the earlier
choices take $\rho\ge R+m$ and select $N_0$ with
\[
                   2d(R+2l)<N_0\le e .
\]
This is possible by~\eqref{eq:emark}. The
coefficient identification used in~\eqref{eq:mixbound}
is the one induced by $\theta$, since over the
perfect field $\ker\theta=\vpi^e\Delta_k$ and $\theta$ gives
the unique residue section after truncation. Thus the
mixed chambers in~\eqref{eq:rotpath} are exactly those
obtained by lifting the indicated ordinary pivots.

Take the oriented word $D_iD_{1-i}=BA$, $AB=D_0D_1$,
where $B$ is empty on side zero and $B=D_1$ on side
one. Write $a=|A|$, $b=|B|$. For each $g\in G(F)$
and each initial word $V$ of length at most $R+b$, the reduced
$O_V^\circ$ of Subsection~\ref{subsec:transport} is the
$Z_V$ of~\eqref{eq:ballclosed}. Use~\eqref{eq:ballpath}
with centre $g$ to give the proper map
\[
              \Phi^\circ_{g,V}:O_V^\circ\longrightarrow
                                     Z\subset\mathscr X .
\]
On closed points it is $y\mapsto(g\Sigma y_u)_u$,
$y$ the mixed tail. It is defined for every $g$
since the bound was on the offset relative to that
same rational origin; its image lies in $Z$ by the
description of closed points and reducedness, and it is
proper since the source is projective and the target
separated.

For the coefficients, first use each of the finitely many
chosen origins. For an arbitrary $g$ add this one
closed image to the family in
Proposition~\ref{prop:frames}, keeping the old choice of
a piece through every point. Then $m_X$ is unchanged
and the image has the required trivialization, independently
of adjoining other such images: for any
finite list the construction works simultaneously,
the pole estimate using only the radius, including
on a circuit of four overlaps.

Thus throughout a closed
intersection the same $\delta$ taking one list to the
other identifies the coefficient $v$ in the first trivialization with
$\rho(\delta)v$ in the second. Specializing along a
chain in one image respects these identifications by
the formula for $m_X$. Here and below $\rho(\delta)$
denotes the coefficient action (not the radius).

Use the placement of Subsection~\ref{subsec:K} in the
group of coherent classes with coefficients and the given
transition maps. On one such image place an integral cycle of
dimension $r$ with coefficient $v$ by projecting its structure
sheaf to Frobenius eigenvalue $p^r$ and transporting the
constant section $v$ in this trivialization. Support inclusions commute
with this projection, the same absolute Frobenius
being used. For an integral subvariety of a common image
the compatibility of the trivializations gives equal classes
already in the group with coefficients.

Thus all assumptions of~\eqref{eq:chartdesc}
hold. Concretely the proper map
\[
             \Psi_{g,U}=\Phi^\circ_{g,UB}R_U
\]
on $O_U$ takes the ordered path of~\eqref{eq:rotpath}
after $\sigma^2$. Apply $(\sigma^2)_*^{-1}$ to the
source cycle before pushing; in dimension $r$ this
multiplies by $Q^{-2r}$ and conjugates the equations
twice by the inverse field automorphism. Thus
a map purely inseparable on part of a tower still
contributes its full generic degree there. The proof
of~\eqref{eq:chartdesc} by the common finite cover
applies to these maps and proves precisely the
relations~\eqref{eq:pathrel}.

For the smaller chart take $P=C_i$ and $p=f_i|_{C_i}$
in the notation of Section~\ref{sec:sim}. This map
applies $\sigma_i$ to the raw head and leaves the
tail unchanged. Its image is based and closed at
the base chamber, so lies in $\mathfrak C_{D_iD_j}$.
Take for $\varphi_g$ the closed embedding at this
origin, using the trivialization at $g$ also when the orbit has
a different representative. It gives the path of
$p$ in~\eqref{eq:rotpath}: $P_-=1$ on the
core; on side zero the list has the ordinary order;
on side one the tail comes first, and the inverse
coefficient $Q$-power on geometric chambers recovers
the raw head from the transformed head.
These are
the two cases of~\eqref{eq:seamtable}, by the
mixed comparison at closed points. This proves
\eqref{eq:coretransport} with these embeddings.
On this chart the line classes are $0$ and
$a_i p^*H_{D_i}$ by~\eqref{eq:degreeparameters},
since $p^*H_{D_i}$ is $q_i$ times the raw head
class, as required in
Corollary~\ref{cor:open}.

For a check over a whole ball, the mixed steps in
\eqref{eq:ballpath} are already the $\Sigma$-powers
of the pivot lifts. The further $\Sigma$ in the
discrepancies of~\eqref{eq:germweight} therefore
gives $z_j^{Q^2}$ on the $j$-th edge, where $z_j$
is the ordinary pivot multiplier, regular on
each chart by the family construction there.
The block with exponents $b_{uj}$ on the unshifted
pivots thus has exponents $Q b_{uj}$, and the arithmetic
lines use one more $Q$ by $\ell_i=Qe_{J_i}$, giving
exactly the two columns of Subsection~\ref{subsec:K}
after the splice. Hence the two computations
of the $a_i$ agree.

If $g=\delta\gamma u$ for a chosen
representative $\gamma$, $\delta\in\Gamma$ and rational
$u\in I$, take the ordinary partner of $u$ fixing the
base, as in the construction after~\eqref{eq:reachable}.
Its simultaneous left translation on the two raw paths
is an automorphism of $C_i$, with inverse given by the
inverse matrix. It commutes with the coefficient powers
and preserves the seam.

Its mixed comparison at every
chamber agrees with the action of $u$, since the
two-sided agreement at bound zero can be multiplied by
each of the bounded path lifts. Composing this automorphism
with the embedding for $\gamma$ and transporting the coefficients
by the transition map for $\delta$ gives the required
embedding with the trivialization at $g$. Hence
extra representatives require no
change of the arithmetic model.

\subsection{Order of the choices}\label{sub:generic42-5}

\sectionopening{In this subsection, we specify the dependence of the
arithmetic bounds in Corollary~\ref{cor:geometric} on the word and the
radii.}

\begin{theorem}\label{th:realized}
For each group and product word in
Corollary~\ref{cor:geometric}, the data in parts
\textup{(1)} and \textup{(2)} of that corollary exist
in its full range of quantifiers. They may be used with
the coefficient action satisfying
Proposition~\ref{prop:colour}.
\end{theorem}
\begin{proof}
Fix a prime and a full $w$ for $G_0$ with connected Dynkin
diagram of rank at least two. Each factor of the product
element $(w^{-1},z,w^{-1},z)$ is full by the choice
of $z$ in Section~\ref{sec:interval}. Thus every
type occurs in a reduced word $D_0$ for the product.
Write $D_1=D_0^r$, $m=|D_0|$, $l=2m$.

Take $R>J+m$ and $h=4L_0+1$, where $L_0$ counts
positive roots in one factor. Choose the integral
data giving~\eqref{eq:symheight} with identical
choices in each factor, using
Corollary~\ref{cor:profiledegree} for $w,z$,
and the direct sum of the weight lists of
the matrix realization in
the product. In particular the degrees on the two
ordinary towers come from the multiplicities at the
weight cuts of this \emph{same} realization.
Choose $S_i$ to bound $|H(x)/2|$ for the endpoints
of every subexpression of every initial segment on side $i$,
even those with vanishing total coefficient, and $P$ as in
Hypothesis~\ref{hyp:precision}; these choices use only the ordinary
data.

Fix the step bound $d\ge e_*$ including the absolute values
$|\lfloor\mu_a(\lambda)\rfloor|$ at the finitely many wall
intersections chosen in Section~\ref{sec:ordered} (root and weight data
only). Choose the radius $\rho$ with
all the enlargements above, including those for
Lemma~\ref{lem:walkbound} and Theorem~\ref{th:looplift}.
Use~\eqref{eq:marksize} to fix $K=2K_*$.
In choosing $B_0$ in~\eqref{eq:leadscale} include from
the start the further bound of Section~\ref{sec:ordered},
\[
         B_0>16l\max_j a'_{s_j}\max_{i,j}|C_{ij}|,
\]
which uses only the word, the Cartan pairings and the
ordinary multiplicities. Require $Q=p^f$, $f\ge4$,
with~\eqref{eq:leadscale}.
Then impose~\eqref{eq:emark} on $e$ and use any field
in the resulting range. This order
does not bound the number of orbits or the degree of
an interpolating form as the field varies.

Choose the pair of groups of Theorem~\ref{th:latticepair}
as in Section~\ref{sec:gallpair}.
The chamber action of $\Gamma$ is free
by~\eqref{eq:tracepole} and has finitely many orbits
by cocompactness. Use the very same $\Gamma$ with the
sequence action in Proposition~\ref{prop:colour}.
Form the projective model of Theorem~\ref{th:formallift}.
Use $Z$ for the covered locus and the two completed
charts of Theorem~\ref{th:corecompletion}.
Theorem~\ref{th:rawactual} supplies the line and
order data, including smoothness and
\[
     s=Qc_*/K_*,\qquad
     a_0/s=2K_*(Q-1),\qquad a_1/s=2K_*(1-Q^{-1}).
\]
This proves part (1). By Theorem~\ref{th:alloverlap}
and the preceding subsection the incidence, moves,
multiplicative comparisons and placements in part (2)
hold for these choices; in particular the
transition from the opposite site into the reference
trivialization is $\rho(\delta)$ for~\eqref{eq:reachable}.

The measures of the word have the signs required in
Lemma~\ref{lem:small} by Lemma~\ref{lem:profiles}. Fix
the slopes $A,e_i,w_i$ and then a site on side zero.
This proves (2).
Theorem~\ref{th:simring} can then be used at sufficiently
large permitted dilations $N$, before considering any
occurrence at the resulting value~\eqref{eq:small};
no arithmetic bound depends on
$N$ or on an occurrence.
\end{proof}

The preceding comparisons supply the geometric data of
Corollary~\ref{cor:geometric}. Its part (3) concerns the
coefficient systems. We treat the special occurrence classes
by replacing the proposed occurrence by the module of
Section~\ref{sec:markedrow} and applying the norm estimate
of Theorem~\ref{th:stepclosed}.

\paperpart{Coefficient operators and Gaussian flags}\label{part:generic7}

\section{Additional sections and successive cuts}
\label{sec:ordered}

\sectionopening{In this section, we construct a regular immersion on the
model of Theorem~\ref{th:realized} and determine the successive quotients of
its conormal bundle.}

We continue with the model of
Theorem~\ref{th:realized}. For a closed path a
\emph{move} is a step at which the chamber changes.
We cut down to the locus with at most
two moves, in the normal directions
of $\mathscr X$ as well as on the projective towers
parametrizing $Z$. Since a scalar formula
of prescribed weight on path families need not a priori
give a regular section of the corresponding arithmetic
line, we first give a descent argument keeping
the same projective model for all these sections.

\subsection{Adjoining coordinates temporarily}\label{sub:generic43-1}

\sectionopening{In this subsection, we extend the description of sections in
Section~\ref{sec:localgerms} to finitely many scalar functions with a
prescribed transformation law.}

Retain $b(g)_j=\sum_{i=0}^l g_i b_{ij}$ from
Section~\ref{sec:localgerms}, where $g$ is a block
multidegree. Say that a scalar formula $T$ has weight
$b(g)$ if in~\eqref{eq:compform} it has the same
multiplication law as $f$, including agreement on
equivalent closed paths in the respective trivializations.
We require $T$ to be defined over reduced bases on
the families~\eqref{eq:mixedfamily} and natural under the
base changes used there; in particular its lower series
on an exact family over a reduced affine ring has regular
coefficients, and completion at a closed point gives
the corresponding formula on the completed family.
These conditions concern the full series.

\begin{lemma}\label{lem:extraform}
Let $g\in\mathbf N^{l+1}$. Suppose $T_\lambda$ are
finitely many such formulas of weight $b(g)$.
Each is represented on every lower germ in its
given trivialization by a unique element of $\widehat V_g$.
In particular they give rational sections of
$\mathcal L_g$ regular on a common open neighbourhood
of $Z$. They admit the simultaneous denominators
of~\eqref{eq:scalarden}.
\end{lemma}
\begin{proof}
For a choice $\xi$ of one entry in each list
$\mathbf f_i$ write $P_\xi(g)$ for the corresponding
product with exponents $g_i$. Add one projective factor
with coordinate list
\begin{equation}\label{eq:extralist}
         W=\big((P_\xi(g))_\xi,(T_\lambda)_\lambda\big).
\end{equation}

The first part of this list has no common zero. A form
of multidegree $(u,a)$ in the enlarged product gives
a scalar with the law~\eqref{eq:compform} of weight
$b(u+ag)$. The construction through
Theorem~\ref{th:closedlift} applies to this product
without knowing that the $T_\lambda$ descend:
the coefficients on the closed projective towers
are regular in every standard chart and the projective
values glue by the law on closed points and reducedness.
All comparisons and separations of ordered paths are
unchanged since we kept all old lists.
Lemma~\ref{lem:familypropagation} uses the multiplication
law under the completed substitution, with a unit
multiplier, and the coefficientwise vanishing criterion in a
reduced ring, both of which hold for the new forms. Thus
Theorem~\ref{th:propagation} still holds, with exactly
the same curves connecting constant paths. In the proof
of Theorem~\ref{th:panelorder}, the off-axis factors in
the substitution are those of~\eqref{eq:movingentry}
and do not depend on the forms.

The extracted coefficients
are regular on the two affine panels and their transition
is~\eqref{eq:paneltransition} with $b(u+ag)$. Hence
\eqref{eq:jetcount} holds for the new degree with
$C_{u+ag}$. The diagonal $(\mathbf h,1)$ in the enlarged
product has a fixed finite constant in this bound.
The original ratios still give $l$ independent linear
parts. It follows as in~\eqref{eq:segrecomplete} that
the enlarged integral image $X_{0,+}$ has dimension $l$
and each lower germ maps dominantly to it. Its normalization
$X_{b,+}$ has the completed isomorphisms~\eqref{eq:chosenlocal}.
The proof of Theorem~\ref{th:closedlift} applies verbatim to
the enlarged projective maps since the same lower series
on the normalized tower components give all their coordinates;
this gives the closed selected locus $Z_{b,+}$ and
the closed immersions of all $Z_{b,+}[a]$.

Let $X_b,Z_b$ denote the original first normalization
and selected locus, as in the proof of
Theorem~\ref{th:formallift}. Projection induces a
dominant morphism $X_{0,+}\to X_0$, by the defining
kernels of the series maps. It induces
$f:X_{b,+}\to X_b$: an integral fraction on
an affine chart of $X_0$ is regular on the normal
source above the chart, by its monic equation in each
local ring, compatibly with localization.
The map $f$ carries each selected germ into the original one,
since the lift along the birational finite map
is determined at the generic point of
the germ. Hence the selected loci correspond
bijectively on closed points and $f$ gives an isomorphism
on the completed ambient local rings there, by identifying
both with the same $k[[Y]]$.

For each $a\ge1$ this induces a map
\[
                   Z_{b,+}[a]\longrightarrow Z_b[a] .
\]
It is proper and affine. For affineness, cover the
target by the product charts specified by $\xi$ in the
original product. On the inverse image of such a chart
the coordinate $W_{\xi,0}$ for $P_\xi(g)$ is automatically
nonzero, since it is so at all closed points. Intersect
the closed immersion of $Z_{b,+}[a]$ proved above with the
affine product chart on which the original entries and
this further entry are nonzero; its source is exactly the
inverse image in question, hence affine. Finiteness follows by \cite[Lemma 45.11, tag 01WN, p.~108]{Mor}.

At $a=1$ the completed map from the original ambient
ring onto the new reduced locus is surjective. The
fibre and cokernel argument for~\eqref{eq:cutembed}
shows that this map of reduced loci is a closed immersion,
hence an isomorphism by surjectivity and reducedness.
Taking kernels identifies the two completed ideals
of the reduced loci and all their powers, and
the same completed finite algebra argument as in the
proof of Theorem~\ref{th:formallift} gives isomorphisms
of these thickenings for all $a$.

Write $\mathcal N$ for the new coordinate line on
$X_{b,+}$. The ratios $W_{\xi,0}/P_\xi(g)$ glue to a
nowhere zero section of
$\mathcal N\otimes f^*\mathcal L_{-g}$ on the union
of the opens with both entries nonzero, a neighbourhood
of $Z_{b,+}$, since their cross products agree on every
full lower series and hence on the projective image by the
kernel definition (or by dominance of one lower germ).
Dividing $W_\lambda$ by this section gives a
section of $f^*\mathcal L_g$ there with the desired
value in each local trivialization for the lower series; it descends on the
identified thickenings.

The passage from $X_b$ to
$\mathscr X$ preserves these thickenings and lines by
Theorem~\ref{th:formallift}. This gives the desired
element of $\widehat V_g$, unique by the series criterion of
Proposition~\ref{prop:formalcount}. The same theorem on formal sections
then gives the rational sections and the
denominators. The added projective
factor is not used in the definition of $\mathscr X$.
\end{proof}

\subsection{A scalar which records one move}\label{sub:generic43-2}

\sectionopening{In this subsection, we compute the character of the lower
entry in the rank-one coordinates of~\eqref{eq:mixedfamily}.}

For $1\le j\le l$ let $\alpha_j$
be the finite part, with sign, of the affine simple root, and put
\[
     d_j=a'_{s_j}=2c_{s_j},\qquad
     C_{ij}=\alpha_i(\alpha_j^\vee).
\]
Write $m_i=\operatorname{res}((\xi_i)_{21})$ for
the lower entry of the first rank-one column; at
a geometric point, step $i$ is a move if and only if $m_i\ne0$. Use the initial Iwahori element $h$ in
\eqref{eq:mixedfamily} and define
\begin{equation}\label{eq:movematrix}
   D_i^{\rm mov}=m_i^{Q-1}\alpha_i(\operatorname{tor}h),
 \qquad M_{ij}=
 \begin{cases}
        Q+1&i=j,\\
        Q C_{ij}&i<j,\\
        C_{ij}&i>j .
 \end{cases}
\end{equation}
The scalar $D_i^{\rm mov}$ transforms by $-M_{i,\bullet}$
in the convention of~\eqref{eq:compform}.

Indeed use the ordinary partners and units $t_i,v_i$
in the proof of~\eqref{eq:germweight}. The wall
calculation of~\eqref{eq:movingentry} gives
$m_i(y)=\alpha_i(t_{i-1})v_i m_i(x)$: in the
wall quotient left multiplication by an upper
unipotent fixes the lower entry of the first column, right
multiplication by an upper unipotent fixes the
first column, and the diagonal remaining on
the right contributes $v_i$. Moreover
\[
   \frac{\operatorname{tor}h_y}{\operatorname{tor}h_x}
               =t_0t_l^{-Q},\qquad
   t_j=t_0\prod_{r\le j}\alpha_r^\vee(v_r).
\]

The first identity follows from the initial ordinary
discrepancy $(h_x^\circ)^{-1}K_l^\circ h_y^\circ$
since $\operatorname{tor} K_l^\circ=t_l^Q$.
The multiplier on $D_i^{\rm mov}$ is thus
\[
           v_i^{Q-1}\prod_{j<i}v_j^{(Q-1)C_{ij}}
                     \prod_j v_j^{-Q C_{ij}}
                  =\prod_j v_j^{-M_{ij}},
\]
as $C_{ii}=2$, also when $m_i(x)=0$.
These formulas are natural on reduced families, with
regular coefficients after lower substitution. At a
closed path $x$, deforming on the right by $n_-([Y_i])$
gives
\begin{equation}\label{eq:movecoords}
     m_i(x(Y))=m_i(x)+\operatorname{res}((\xi_i)_{22})Y_i .
\end{equation}
It is $cY_i$, $c\in k^\times$, at a stay, by
the determinant equation, and a unit at a move.

\subsection{One ample line for the ordered equations}\label{sub:generic43-3}

\sectionopening{In this subsection, we choose the exponents of the sections
in~\eqref{eq:orderedforms} so that all the equations can be compared on the
same affine charts.}

Enlarge $B_0$ in~\eqref{eq:leadscale} initially to have
\[
          B_0>16 l\max_i d_i\max_{i,j}|C_{ij}|.
\]
This is independent of $Q$, $e$ and the interpolation
constants. Take $h^+_r=B_0^r$ ($0\le r\le l$) for now
and put $\eta=-b(h^+)$. Then
\[
 c_* d_j Q B_0^{j-1}
 \le\eta_j=c_*d_j\Big(Q\sum_{r<j}B_0^r+\sum_{r\ge j}B_0^r\Big)
 \le4c_* d_j Q B_0^{j-1},
\]
by the two geometric sums and $Q\ge B_0^{l+1}$.
For $J\subset\{1,\ldots,l\}$ solve for rational numbers
$u_{Ji}$ by
\[
           u_{Ji}=0\ (i\notin J),\qquad
           \sum_{i\in J}u_{Ji}M_{ij}=\eta_j\ (j\in J).
\]
In the unknowns $x_i=(Q+1)u_{Ji}/\eta_i$ the equations
divided by $\eta_j$ have diagonal one and off-diagonal
coefficients of absolute value $\le
4\max_i d_i\max_{i,j}|C_{ij}|/B_0$, using
$B_0^{i-j}\le1/B_0$ for $i<j$ and
$B_0^{i-j}/Q\le1/B_0$ for $i>j$. So the off-diagonal
matrix has $\ell^\infty$ operator norm $<1/4$,
the inverse series gives $|x_i-1|<1/3$, and $u_{Ji}>0$
for $i\in J$. Define
\[
               v_{Jj}=
            \frac{-\eta_j+\sum_i u_{Ji}M_{ij}}{c_* d_j(Q-1)} .
\]
Then $v_{Jj}=0$ for $j\in J$. Scale $h^+,\eta,u,v$ by one
positive integer to make them integral for every $J$.
The resulting $\mathcal H=\mathcal L_{h^+}$ is ample:
all entries of $h^+$ are positive, so the proof in
Section~\ref{sec:projective} for the diagonal applies
with the product monomials of degree $h^+$ in place of
the Segre coordinates. Their nonvanishing opens are
affine on $\mathscr X$ by finiteness.

For each $i$ choose a subset of the common indices of
the two lists $\mathbf f_{i-1},\mathbf f_i$, and write
$A_i^\lambda,B_i^\lambda$ for the sums over this subset
in that order; $\lambda$ specifies the choices for
all steps. At each closed path all these
sums can be made nonzero simultaneously: for each step take one
index nonzero in both lists if possible, and otherwise
one nonzero index for each, the supports then being
disjoint. This works even in characteristic two.

Take an integer $k_1>\max_{J,j}|v_{Jj}|$ and put
$g=(k_1,2k_1,\ldots,2k_1,k_1)$ in block order.
For $1\le b\le l$ use
\begin{equation}\label{eq:orderedforms}
 \begin{aligned}
        s_\lambda&=\prod_i(A_i^\lambda B_i^\lambda)^{k_1},\\
        t_{\lambda,b}
           &=\sum_{|J|=b}\prod_i
                  (D_i^{\rm mov})^{u_{Ji}}
                  (A_i^\lambda)^{k_1-v_{Ji}}
                  (B_i^\lambda)^{k_1+v_{Ji}} .
 \end{aligned}
\end{equation}
Here $s_\lambda$ is a section of $\mathcal L_g$, and the change
in weight from $\mathbf f_{i-1}$ to $\mathbf f_i$ is
$c_*d_i(Q-1)$ at position $i$ and zero elsewhere.
So the total change in each summand of $t_{\lambda,b}$
from $b(g)$ is
\[
        -\sum_i u_{Ji}M_{ij}+c_*d_j(Q-1)v_{Jj}
                       =-\eta_j=b(h^+)_j
\]
at position $j$. Thus by Lemma~\ref{lem:extraform}
the $t_{\lambda,b}$ are sections of $\mathcal L_{g+h^+}$
on one open neighbourhood of $Z$. There we use
\begin{equation}\label{eq:orderedratio}
         f_{\lambda,b}=t_{\lambda,b}/s_\lambda
             \quad\text{in }\mathcal H\quad(s_\lambda\ne0).
\end{equation}
These opens cover $Z$ by the closed point criterion.

\subsection{The radical in a lower chart}\label{sub:generic43-4}

\sectionopening{In this subsection, we use the local equations to determine
the support of the subscheme in Theorem~\ref{th:orderedcut}.}

Write $Z_2\subset Z$ for the reduced locus of paths
with at most two moves. It is closed: on each proper
tower in Section~\ref{sec:closedpaths} the condition
is a finite union of closed equalities of successive
chambers, preserved and reflected by the bounded
comparison, and $Z_2$ is the finite union of their closed images.
At $x\in Z_2(k)$ let $J_x$ be the moving set. In the
coordinates of~\eqref{eq:chosenlocal} put
\begin{equation}\label{eq:planeideal}
               I_2(x)=
       \bigcap_{\substack{J_x\subseteq J\subseteq\{1,\ldots,l\}\\
                          |J|\le2}}
                      (Y_i:i\notin J).
\end{equation}
Take a chart with $s_\lambda(x)\ne0$; ideals generated by
sections are formed in local trivializations.

\begin{lemma}\label{lem:movetest}
The radical of $(f_{\lambda,l},\ldots,f_{\lambda,3})$
in the completed local ring at $x$ is $I_2(x)$.
For any $\mu$ and $3\le b\le l$ one has
\[
       t_{\mu,b}s_\lambda-t_{\lambda,b}s_\mu
          \ \in\ \sqrt{(f_{\lambda,l},\ldots,f_{\lambda,b+1})}
\]
there, where at $b=l$ the preceding ideal is zero.
\end{lemma}
\begin{proof}
Pass to a prime quotient of $k[[Y]]$ killing all
preceding equations, and call $i$ moving there if $m_i\ne0$
in the quotient. The initial moves persist,
and by~\eqref{eq:movecoords} a new move is exactly a nonzero $Y_i$ at an
initial stay. In a domain
with fewer than $b$ moves all terms of $t_{\lambda,b}$
vanish.

If the set $J$
of moves has size $b$, precisely its term survives
and is nonzero by positivity of $u_{Ji}$ on $J$ and
invertibility of $s_\lambda$. Downward induction
from $l$ shows that after imposing the
preceding equations there are at most $b$ moves.

In the case of equality, over the fraction field the
nonzero ratio is
\[
          \prod_{i\in J}(D_i^{\rm mov})^{u_{Ji}}
            \prod_{i\notin J}(B_i^\lambda/A_i^\lambda)^{v_{Ji}}.
\]
At a stay the two lists are proportional by
Theorem~\ref{th:cutsections} applied to the whole
family over the prime quotient. So if $s_\mu\ne0$
the same ratio results, and otherwise $t_{\mu,b}=0$, all powers of the two
sums in every term being positive. This proves
the cross product membership, also with
fewer than $b$ moves. Finally every prime killing
all equations contains the coordinate ideal of its
moving set, of size $\le2$, and conversely all equations
vanish on each plane in~\eqref{eq:planeideal}; this gives the radical
formula.
\end{proof}

\subsection{Realizing the coordinate planes}\label{sub:generic43-5}

\sectionopening{In this subsection, we construct families of galleries to
prove the reverse ideal inclusion required after Lemma~\ref{lem:movetest}.}

\begin{prop}\label{prop:moveplanes}
In the same coordinates the completed ideal of
$Z_2\subset\mathscr X$ at $x$ equals $I_2(x)$.
\end{prop}
\begin{proof}
The equations vanish on $Z_2$ by the calculation
on closed paths and reducedness. Its completed local
ring is reduced by the Frobenius argument preceding
Lemma~\ref{lem:familypropagation}. Hence
its completed ideal contains $I_2(x)$. For
the converse we construct a family on each plane.
Fix $J$ in~\eqref{eq:planeideal} and use
\[
               S=k[[Y_i:i\in J]],\qquad\mathfrak n=(Y_i:i\in J).
\]
Use a closed exact path with offset $a$ representing
$x$. Retain the original initial Iwahori and deform
the steps in $J$ by the lower variables. Write
$R_i,R'_i$ for the original and resulting relative
products. Outside $J$ all steps are constant stays.

Any two prescribed simple walls in one factor, with
connected Dynkin diagram of rank $\ge2$, have a
common rational point of the closed base alcove (also for
repeated types and fewer walls). Without the affine wall use the
origin. Otherwise write $\theta=\sum n_\beta\beta$ for the highest root,
choose a simple root
$\beta$ outside the other prescribed walls of this
factor (possible by the rank assumption), and take the point with
$\beta=1/n_\beta$ and all other simple roots $0$; it lies on
$\theta=1$. Let $\lambda$ be the product of these choices. Use the diagonal change of basis
\[
                  U=\diag(\vpi^{\lfloor\mu_a(\lambda)\rfloor})_a .
\]
Include the finitely many absolute values of these
exponents in the initial bound $d$; this uses only
the group and selected walls. (In rank one the two
simple walls have no common point.)

Conjugation by $U$ makes the initial Iwahori factor,
all constant stays and the rank-one factors at selected
walls integral with integral inverses. Indeed, a monomial of degree $v$ in a
root-group entry for a root $\alpha$ at level $s$,
at position $(a,b)$, has weight difference
$v\alpha$. If $s+\alpha(\lambda)\ge0$ its order after
conjugation is bounded below by
\[
      vs+\lfloor\mu_a(\lambda)\rfloor
           -\lfloor\mu_b(\lambda)\rfloor
       \ \ge\ \lfloor v(s+\alpha(\lambda))\rfloor\ \ge\ 0.
\]
This applies to the integral positive and level-one
negative factors of the constant Iwahori elements
over the perfect ground field.

At a selected wall
equality $s+\alpha(\lambda)=0$ allows both root
directions. The deformed rank-one matrices there are
products of the two elementary groups and diagonal
units, by elimination using a unit in the first
column; no divisibility by
$\vpi$ is inferred from a zero first residue in $\Delta_S$.

Set $A=UR_lU^{-1}$, $B=UR'_l U^{-1}$; they
agree modulo $\mathfrak n$ on the digits. Form
\[
           E_0=1,\qquad E_{r+1}=A^{-1}\Sigma(E_r) B .
\]
Congruence of integral matrices in all digits modulo
$\mathfrak n^s$ improves to order $Qs$ under $\Sigma$
and integral multiplication preserves the improved
order; the successive differences start at order one.
The same argument with $A,B$ interchanged applies to
$E_r^{-1}$, and completeness of each digit gives integral
limits $E,E^{-1}$. Put $\Delta=U^{-1}EU$, so
$\Delta^{\pm1}$ have poles $\le2d$;
$\Delta$ lies in the group since the conjugated iterates
do by induction and their equations pass to the limit
after clearing the bounded poles. As $\Sigma U=U$,
\begin{equation}\label{eq:planeoffset}
          \Delta=R_l^{-1}\Sigma(\Delta)R'_l,\qquad
                   \Delta=1\bmod\mathfrak n .
\end{equation}

Use Lemma~\ref{lem:walkbound} with $c=dl$ to take
a rational origin $\gamma$ for $aI$ at distance
at most $s_{\rm prox}$, so $(\gamma^{-1}a)^{\pm1}$
have poles $\le ds_{\rm prox}$.
The new offset $a'=a\Delta$ satisfies the bound
$ds_{\rm prox}+2d<4d\rho$ over $S$ and gives
$\Sigma(a')R'_l=a'$ exactly by~\eqref{eq:planeoffset}.
Changing the ideal of definition from zero to
$\mathfrak n$ and taking the identity comparison
in~\eqref{eq:galleryiso} identifies the projective
values of this exact family with those of the original
lower family on our plane, the relative factors
being the same and the offsets agreeing on the reduction.

Over the algebraic closure of $\operatorname{Frac}S$
as residue field we can apply the same proximity
lemma to $a'$, since $(a')^{-1}\Sigma(a')=(R'_l)^{-1}$
has pole $\le dl$; its proof uses only that the
fixed field of $Q$-power on this algebraically closed
field is $\mathbf F_Q$, and the leading digit induction and
all step bounds are unchanged. Thus the tower
argument of Section~\ref{sec:closedpaths} realizes
this geometric path with an initial gallery of length at most
$s_{\rm prox}$, after changing the rational origin if
needed. The geometric path has at most two moves, so
its projective image lies in the closed image
of $Z_2$, and the equations of this image vanish
on the whole plane by injection into the geometric
fraction field.

Finally the completed local ring of the projective
product surjects onto that of the selected branch
by~\eqref{eq:segrecomplete} and~\eqref{eq:chosenlocal}.
Its quotient for the embedded $Z_2$ is $\widehat{\OO}_{Z_2,x}$
by~\eqref{eq:cutembed}. Hence
$\widehat{\OO}_{\mathscr X,x}\to S$ factors through $\widehat{\OO}_{Z_2,x}$,
and intersecting the kernels over all planes gives the reverse inclusion.
\end{proof}

\subsection{Powers and the conormal bundle}\label{sub:generic43-6}

\sectionopening{In this subsection, we show how taking powers of the local
equations in Lemma~\ref{lem:movetest} gives compatible successive closed
immersions.}

\begin{theorem}\label{th:orderedcut}
There is a closed subscheme $S_{\rm cut}\subset\mathscr X$
supported exactly on $Z_2$, of pure dimension two,
regularly immersed in codimension $l-2$. Writing
$\mathcal I$ for its ideal, $\mathcal I/\mathcal I^2$
has a filtration by subbundles with line quotients
\[
          \mathcal H^{-p^{r_b}}|_{S_{\rm cut}}
                              \qquad (b=l,l-1,\ldots,3)
\]
for integers $r_b\ge0$ and the single ample
line $\mathcal H$ constructed above.

With $\mathcal I_2$
the reduced ideal of $Z_2$ there is a common integer $\nu$
given in~\eqref{eq:cutdepth} below for which
$\mathcal I_2^{\nu n}\subseteq\mathcal I^n
\subseteq\mathcal I_2^n$ for all $n\ge1$.
\end{theorem}
\begin{proof}
Fix a closed $x\in Z_2$, and choose $\lambda$ with
$s_\lambda(x)\ne0$. Work in the completed local ring.
For a set of steps $J$ write $m_J=\prod_{i\in J}m_i$
and put $H_b=(m_J:|J|=b)$ for $3\le b\le l$,
$H_{l+1}=0$. By~\eqref{eq:movecoords} the $m_i$ are
units for $i\in J_x$ and in $k^\times Y_i$
otherwise. Thus $H_b$ is the intersection of the
coordinate ideals for sets of size $b-1$ containing $J_x$:
a term of a series survives on at least one such
plane if and only if its support together with $J_x$ has
size $<b$, and the other terms are divisible by
monomial generators of $H_b$ up to units; group terms by a dividing monomial.
In particular $H_3=I_2(x)$ is the completed ideal of $Z_2$
by Proposition~\ref{prop:moveplanes}. The prime argument
of Lemma~\ref{lem:movetest} up to step $b+1$ gives
\[
  \sqrt{(f_{\lambda,j}:j>b)}=H_{b+1},\qquad
  t_{\mu,b}s_\lambda-t_{\lambda,b}s_\mu\in H_{b+1}
                               \quad\text{for all }\mu .
\]

For $|J|=b$, $i\in J$ set
$e_{Ji}=(Q-1)u_{Ji}>0$ and
$E_b=\max_{|J|=b,\ i\in J}e_{Ji}$. Starting at
$D_{l+1}=0$ proceed down to $b=3$, choosing
\[
       q_b=p^{r_b}\ge\max(1,D_{b+1}),\qquad
       D_b=D_{b+1}+q_b E_b .
\]
These are independent of $x$ and $\lambda$. For
$K_b=(f_{\lambda,j}^{q_j}:j\ge b)$ we claim
$m_J^{D_b}\in K_b$ whenever $|J|=b$.
In the chosen trivializations~\eqref{eq:orderedforms}
gives
\[
    f_{\lambda,b}
        =\sum_{|J'|=b} U_{J'}\prod_{i\in J'}m_i^{e_{J'i}}
                   \qquad (U_{J'}\text{ units}).
\]
Raise to $q_b$ and multiply by $m_J^{D_{b+1}}$.

For $J'\ne J$ take $i\in J'\setminus J$. The corresponding
term is divisible by $m_{J\cup\{i\}}^{D_{b+1}}$, so belongs
to $K_{b+1}$ by induction (at $b=l$ there is no such term).
The remaining term is a unit times a product in which
each $m_i$, $i\in J$, has exponent $\le D_b$;
multiply by the complementary powers.

Consequently $y^{q_b}\in K_{b+1}$ for $y\in
H_{b+1}$, by Frobenius and the choice
of $q_b$; in particular this applies to the cross products
for \emph{all} $\mu$, including charts not containing $x$.
Also
\begin{equation}\label{eq:cutdepth}
      H_3^\nu\subseteq K_3\subseteq H_3,\qquad
              \nu=1+\binom l3(D_3-1).
\end{equation}
Indeed among $\nu$ generators of $H_3$ one occurs at
least $D_3$ times.

Contract the powered cross product memberships and the
two inclusions~\eqref{eq:cutdepth} to the local ring by
faithful flatness; they hold on a neighbourhood of $x$
(finitely many generators). Cover $Z_2$ by these
neighbourhoods. On an overlap
both denominators are units, and in a common trivialization the equations
$f_{\lambda,b}^{q_b}$ and $f_{\mu,b}^{q_b}$ for the line
$\mathcal H^{q_b}$ agree modulo the preceding powered ideal.
By downward induction from the zero ideal the powered ideals agree on the two
charts at each step. Thus the final
ideal glues, is the unit ideal off $Z_2$ by the two
inclusions, and extends by the unit ideal
to $\mathcal I$ on $\mathscr X$. Taking powers of
the inclusions gives the assertion for all $n$.

At a closed point of $Z_2$ the completed reduced locus
is a union of coordinate planes of dimension two,
since every set in~\eqref{eq:planeideal} extends to
a set of size two. So the cut has local dimension
two by invariance under completion and
nilpotent thickening. The ambient ring is regular
local of dimension $l$ by Proposition~\ref{prop:chosenlift}
and Theorem~\ref{th:formallift}, hence Cohen--Macaulay,
and these $l-2$ equations form a regular sequence by
\cite[Lemmas 106.3 and 104.2, tags 00NQ and 02JN,
pp.~253 and 250]{CA}. The regular sequence assertion
passes to every point of the cut by taking a closed
specialization in a chart and localizing back.
Each component has dimension two (take a closed point
on it off the other components), and
the quotient is Cohen--Macaulay by the same regular
sequence criterion.

The equations freely generate the conormal module
locally. Indeed a relation modulo $\mathcal I^2$
can be made zero by subtracting coefficients in the
ideal. Modulo the preceding equations the coefficient
of the last generator must be zero by regularity.
Subtract elementary relations with the earlier
generators to remove it and induct on the length.
All coefficients therefore belong to $\mathcal I$.
The spans of the initial segments give subbundles.
The transition matrices are triangular because each
equation agrees modulo the preceding ideal in trivializations
of its power of $\mathcal H$. It identifies the dual
of that power with the corresponding quotient. This
proves the filtration on the thickening itself.
\end{proof}

The exponents $r_b$ may depend on all
the arithmetic data; no uniform bound for them is
needed.

\section{Restriction to the locus of at most two moves}
\label{sec:sheets}

\sectionopening{In this section, we prove that formal sections with
coefficients are determined by their restrictions to the support of the
immersion in Theorem~\ref{th:orderedcut}.}

Write $X=\mathscr X$ and $Y=Z_2$.
We show that the scalar extension and denominator statements of
Theorem~\ref{th:formallift}, proved along $Z$, hold along $Y$,
and compare sections on the sheets specified by
the arithmetic moves, with arbitrary $k$-vector spaces
as coefficients.

\subsection{Sections on the sheets}\label{sub:generic44-1}

\sectionopening{In this subsection, we describe the coefficient systems using
the transition maps of Proposition~\ref{prop:frames} and formulate the
restriction theorem.}

For a reduced closed subset $D\subset Z$ let $D[n]$
be defined in $X$ by $\mathcal I_D^n$, $n\ge1$.
A sheet at $x\in D$ is indexed by $\delta\in\Gamma$,
with continuation
\[
      (x,\delta)\longmapsto(y,\delta m_X(x,y))
                          \qquad (x\le y,\ y\in D).
\]
Here $m_X$ is from Proposition~\ref{prop:frames}.
On an open set with a trivialization $s$ the sheet $s(x)$
continues to $s(y)$, and all others are given by
left translation. On an overlap the change is locally
constant: it is constant under specialization,
hence on each of the finitely many irreducible components of
the overlap by its generic point, and intersecting components
give the same constant.
These trivializations give a covering by copies of open subsets
of $D$, used also at every level $D[n]$ (same underlying topology).

Let $L$ be a line on $X$ and $V$ a $k$-vector space.
Write
\[
        \mathcal A_D(L;V)
        =\varprojlim_n H^0\big(\text{all sheets over }D[n],
                                        L|_{D[n]}\otimes_k V\big)
\]
using the pullback on each sheet. Thus in a local trivialization
there is one section for each element of $\Gamma$, with
the permutation on overlaps. At any finite order the
tensor in the definition is algebraic; no
common finite-dimensional coefficient
space over all sheets is required. The invariants for the left shifts
are the ordinary sections on the completion with
coefficients $V$. For a closed subset
with one specified sheet we use the same definition
on that sheet only. We write $\mathcal A_D(g;V)$ for
$L=\mathcal L_g$.

\begin{theorem}\label{th:restriction}
For every $L$ and $V$ as above the restriction
\[
                   \mathcal A_Z(L;V)
                       \longrightarrow \mathcal A_Y(L;V)
\]
is an isomorphism. Its inverse respects shifts of
sheets, linear maps of coefficient spaces, products
in either order and substitution of section-valued
linear maps as defined below.
In particular
\[
                 \widehat V_g\simeq\varprojlim_n
                         H^0(Y[n],\mathcal L_g|_{Y[n]})
\]
for all $g\in G'$, with the common denominator
property~\eqref{eq:scalarden} through any prescribed
point of $Y$.
\end{theorem}

At a
fixed order $n$ a section may be given by germs at all scheme
points in each sheet, agreeing under localization
from specializations to generalizations in the given
trivializations; together with reduction in $n$ this condition
is sufficient. Indeed near a point $y$ lift its germ
to a section on a trivializing open set and remove the closures
of all associated points of the level in this affine
chart which are not generalizations of $y$. The
remaining section agrees with the given germs at every
associated point there.

At a point $z$ of the remaining
open the difference from its prescribed germ vanishes
after localization at each associated generalization
of $z$, and these conditions detect equality, as follows.

For a finite module over a Noetherian ring, a nonzero
submodule contains a nonzero element with prime
annihilator, by taking a maximal annihilator. Iterating
on the quotient gives a finite filtration by cyclic
prime quotients since the increasing chain of submodules
stops. Every associated prime occurs among these primes.
Indeed a cyclic submodule isomorphic to a prime quotient
either meets the first filtration term nontrivially,
giving the same annihilator for a nonzero element there,
or embeds into the remaining quotient. Localization
introduces no further primes except localizations of the
original associated primes.

Given a prime annihilator
after localization, multiply a representative by one
element of the multiplicative set to clear the relations
for a finite generating set of the contracted prime.
The resulting element has exactly that annihilator
before localization. Thus a nonzero cyclic submodule
in the stalk survives at one of the tested
generalizations. For arbitrary $V$ apply this to each of
the finitely many basis coordinates of
the difference; embedded points
of the thickening are included. Sheaf gluing at finite order and
the inverse limit conclude.

For the lines $\mathcal L_g$ there is also a
description by fractions. At $(y,\gamma)$ and order
$n$ choose one homogeneous section $s$ nonzero at $y$
and a finite sum $t$ of homogeneous sections of degree
$g+\deg s$ with coefficients in $V$. Require for the
germs $\phi$ that
\begin{equation}\label{eq:germsections}
     s\phi(x,r,\delta)=t|_{x,r}\quad
       \text{if }x\le y,\quad r\le n,\quad
                       \delta m_X(x,y)=\gamma .
\end{equation}

Indeed a finite-level section has such a fraction
in a trivialization on a Segre open at $y$. Lift the finitely
many coefficients from the quotient of the stalk,
clear denominators there by one function nonzero at
$y$, and extend the numerator and denominator by the
same large power of the Segre coordinate as in
\eqref{eq:gradedchart}--\eqref{eq:gradedden}. Thus
both numerator and denominator may be taken in the
indicated degrees of $C^+$, with the given vector
coefficients for the numerator, and the equation holds
at the indicated generalizations by localization.
(Homogeneous sections are on $X$, including those
obtained on normalization.) Conversely~\eqref{eq:germsections}
gives exactly the localization and reduction compatibilities
shown above to be sufficient.

We will glue on closed subsets as well. On an affine
piece with two ideals $I,J\subset B$ use
\[
 0\longrightarrow B/(I^n\cap J^n)
 \longrightarrow B/I^n\oplus B/J^n
 \longrightarrow B/(I^n+J^n)\longrightarrow0 .
\]
The sum filtration is cofinal with powers of $I+J$.
For fixed $r$, Artin--Rees applied to $I^r\subset B$
with ideal $J$ gives
$I^r\cap J^n\subset I^rJ^r$ for all large $n$
\cite[Lemma 51.2, tag 00IN, p.~121]{CA}. Thus
$I^n\cap J^n\subset(I\cap J)^r$ for all large $n$,
and the other cofinality follows from
$(I\cap J)^n\subset I^n\cap J^n$; taking radicals
does not change the topology. Tensoring at
finite order with the line and the coefficient space
and using left exactness of inverse limits gives
the equalizer for formal sections on this closed union,
and by induction for every finite closed cover
with agreement on formal pairwise intersections,
locally in each trivialization of the covering.

We will also use substitution. A linear map from $V$
to $\mathcal A_D(L';V')$ acts at each finite level on
sections with coefficients $V$ by replacing each vector
in a local sum by its section at that level and in the
same sheet. This is well defined by bilinearity, has
line $L\otimes L'$, respects gluing and reduction, and
is associative by the same finite sum calculation.
In particular a bilinear coefficient operation is applied
in the prescribed order for a noncommutative algebra.

\subsection{Closed balls with a common choice of sheets}\label{sub:generic44-2}

\sectionopening{In this subsection, we compare the trivializations over two
families of closed subsets used to glue the extensions in
Theorem~\ref{th:restriction}.}

Use $b\ge\max(1,s_{\rm prox})$ with $3b\le\rho$,
possible by the choice in Section~\ref{sec:closedpaths}.
For a rational origin $gI$ and $t=b$ or $3b$ write
$B(g,t)$ for the reduced union of the images of all
the towers~\eqref{eq:ballclosed} with initial gallery of length
at most $t$, using $g$ in~\eqref{eq:ballpath}. Its
closed points are precisely the ordered paths having
a representative with first chamber at distance $\le t$
from $gI$: the converse to the tower
construction uses inverse coefficient power at a
geometric point, a reduced initial gallery and the successive
residue columns of the tail, and
recovers the
ordered chambers by the pole comparison and the closing condition.
The same
holds over any algebraically closed residue
extension. The small balls at the chosen representatives
of the rational chamber orbits cover $Z$ by
Lemma~\ref{lem:walkbound} applied to the endpoint,
since its coefficient power is the first chamber
and fixes the rational origin.

The origin determines a compatible trivialization on its whole
ball. Indeed add the relevant towers to the finite
cover as in Section~\ref{sec:mixedoverlap}, keeping
the old choices through each point. On two pieces
with the same origin any translating element has
conjugated poles at most $2d(3b+l)$, so is one.
For different origins the translating element is
constant on the overlap by Proposition~\ref{prop:frames}.

Writing $a(x)$ for the original choice at $x$, the
sheet of a ball is $s_g(x)=\delta_{g,a(x)}$ in that
notation. It obeys $s_g(x)m_X(x,y)=s_g(y)$ for $x\le y$
in the ball. Multiplying the origin by an element
of $\Gamma$ on the left multiplies this sheet on
the left. The sheets of nested balls of the same
origin agree. Two such pieces with their prescribed
sheets agree everywhere or nowhere over their common
base, by the constant transition.

Call a small ball in any one translated sheet $P$ and
enlarge it to the ball $T(P)$ of radius $3b$ in that
sheet. If another such small ball $P'$ meets $P$ in
the sheets, then
\begin{equation}\label{eq:ballengulf}
                              P'\subset T(P)
\end{equation}
in the sheets. Indeed at a common closed specialization
the two chamber lists coincide in the translated
trivializations, so the rational origins have distance $\le2b$,
and every list in $P'$ starts within $3b$ of the
first origin in the same trivialization. The tower
comparison gives the inclusion on closed points, and
then everywhere by closedness and the sheet comparison.
In particular for $(y,\gamma)\in P$ the
large piece contains all $(x,\delta)$ in~\eqref{eq:germsections}:
a small piece through such $(x,\delta)$
contains $(y,\gamma)$ by continuation; apply
\eqref{eq:ballengulf}. The same holds after
intersecting with $Y$.

\subsection{Refining the gallery cells}\label{sub:generic44-3}

\sectionopening{In this subsection, we refine the decomposition of
Proposition~\ref{prop:gallery} according to the steps at which the chamber
changes.}

\begin{prop}\label{prop:affineballs}
Each $B=B(g,t)$ has a finite increasing filtration
by reduced closed subsets from $B\cap Y$ to $B$.
Every nonempty successive difference is a disjoint
union of finitely many open and closed parts. Each
part is the image of a smooth integral affine variety
of dimension $r\ge2$ by a finite surjective radicial
morphism.
\end{prop}
\begin{proof}
Fix a Weyl position $y$ for the first chamber from
the rational origin and a reduced expression
for it. The corresponding minimal gallery has affine parameters
$a\in\mathbf A^{\ell(y)}$, uniquely determined on the
position cell by the successive shorter neighbours.

For the tail use the forced point and free line
decomposition of Proposition~\ref{prop:gallery}.
At current position $w$ and step $s$, the shorter
of $w,ws$ occurs at the forced point, the longer in
the free line. In the chart~\eqref{eq:pivots} a stay
corresponds to the chart indexed by $0$ with parameter zero;
for the other choice the lower entry of the first column is $-1$. Thus if
$\ell(ws)>\ell(w)$ there is a forced stay and a free
ascent, and if $\ell(ws)<\ell(w)$ a forced descent
and a free line at $w$, which we split as
$\{0\}\sqcup\mathbf G_m$. Both
strata are affine, and on each the set of moves is fixed.

The final position must be $y$, since the coefficient
power preserves the position. Write
$G(a,v)$ for the final chamber coordinates in the
same reduced expression, $v$ the
$r$ free moving parameters; they are regular by
the endpoint calculation in the proof of
Theorem~\ref{th:propagation}. The closing condition
in these coordinates is
\begin{equation}\label{eq:affineclosing}
                          a=G(a,v)^{[Q]} .
\end{equation}
Its derivative in $a$ is the identity, so
at a closed solution $a-G(a,v)^{[Q]}$ and $v$ are formal coordinates by
successive solution in each degree.
Hence the
nonempty solution scheme is smooth affine of dimension
$r$ with disjoint irreducible components, and
it is the reduced closed condition inside this
cell, agreeing with it on closed points.
The number of forced moves is the number of descents,
which equals the number of ascents since first and
last lengths agree, and every ascent is a free move.
Hence
\begin{equation}\label{eq:movelength}
                     \#\{\text{moves}\}\le 2r .
\end{equation}
Thus every cell outside $Y$ has $r\ge2$.

To obtain a closed filtration, order the initial Weyl positions
by length, breaking ties arbitrarily. In the projective tower
for a chosen reduced expression, the complement
of the open set of minimal initial galleries has image
at a shorter length, since some initial step does not
increase the length. On this open set take the original cells
of the remaining gallery in the order of
Proposition~\ref{prop:gallery}.

Within each cell order
the refinements lexicographically, zero before nonzero
at each possible free stay. Initial unions are closed
within this cell by successive addition of the zero
hyperplane before its complement, hence
closed together with the earlier original cells in the
open set, and adjoining its complement gives
closed sets in the whole projective tower. Intersect
them with the global closing condition and take their
proper images successively, adjoining $B\cap Y$ from
the outset.

At a nonempty difference the reduced inverse image
in the current closed source is exactly the new cell
with~\eqref{eq:affineclosing}. Indeed at a common
rational origin equality of image points forces equality
of the ordered lists, by the depth comparison, and these
determine the position of the first chamber, the
unique minimal initial gallery for that position and reduced
word, all tail choices and coordinates by
the panel rules, and the move count.
So no point of a new cell with more than two moves
has been removed, and a cell with at most two
moves adds nothing. This gives the inverse image
assertion at closed points, which suffice on the reduced
locally closed sets.

The map to the difference is proper by restriction from
the current closed source and passage to the reduction.
Its diagonal is surjective on underlying spaces, since
a nonempty open complement in the fibre product would
have a closed point, contradicting injectivity on closed
points. Hence each geometric fibre is one point, since
two distinct points over an algebraically
closed field would avoid the diagonal; and a residue field
extension with transcendence or nontrivial separable
part would give two distinct maps to a sufficiently
large algebraically closed field, by varying a transcendence
basis or an embedding.
So all residue extensions are
purely inseparable and the map is radicial. It is finite
by \cite[Lemma 44.1(1),(2), tag 02LS, p.~131]{MM}.
Its disjoint smooth components have disjoint closed
images covering the difference, as required.
\end{proof}

\subsection{Removing one stratum}\label{sub:generic44-4}

\sectionopening{In this subsection, we use the dimension bound
in~\eqref{eq:movelength} to prove invariance of formal sections at each stage
of the filtration in Proposition~\ref{prop:affineballs}.}

The dimension bound~\eqref{eq:movelength}
enters in both of the top two cohomology degrees.

\begin{lemma}\label{lem:stratum}
Let $X$ be projective of dimension $l$ over $k$,
smooth of dimension $l$ on an open $U$ containing
closed subsets $D\subset D'$ of $X$. Suppose
$T=D'\setminus D$ with reduced structure is the
image under a finite surjective radicial map from
a smooth integral affine variety of dimension $r\ge2$.
For every line $L$ on $X$ the map
\[
          \varprojlim_n H^0(D'[n],L|_{D'[n]})
                  \longrightarrow
          \varprojlim_n H^0(D[n],L|_{D[n]})
\]
is bijective.
\end{lemma}
\begin{proof}
Write
$\omega_X^\bullet$ for the dualizing complex of
\cite[Lemma 27.1(1)--(5), tag 0FVV, p.~69]{DS},
which needs only properness over $k$.

On $U$ this complex has the form $\omega_U[l]$
for an invertible sheaf $\omega_U$. Indeed, by part (5)
the derived Hom of a skyscraper at
a closed point of $U$ into the
dualizing complex is one residue field in degree
zero, computed in the local ring since all
sheaf Ext terms are supported at that point. The
regular local ring has a length-$l$ Koszul resolution
of the residue field on a regular system of parameters,
self-dual up to reversal and shift. Thus the derived
fibre of the dualizing complex is the
residue field in degree $-l$.

A finite module over this local ring
has a minimal free resolution of length $\le l$ (Auslander--Buchsbaum--Serre; see \cite{Eis95}):
with minimal generators at each step the differentials
vanish over the residue field, and Tor with that
field can be computed by its Koszul resolution. The Koszul complex is exact in
positive degrees by adjoining the nonzero divisors
successively using the cone of multiplication.

A bounded complex with coherent cohomology therefore
has a bounded finite free representative locally,
by resolving the cohomology modules and using successive
truncations. In such a representative each unit entry
of a differential splits off an acyclic pair, after which
the fibre just computed leaves one
free module of rank one in degree $-l$. Coherence
gives this on a neighbourhood, and closed
points suffice.

Apply the same proper duality in degree zero to
$L/\mathcal I_D^n L$. The dual of its space of sections
is
\[
         \operatorname{Ext}^l_U(\OO_U/\mathcal I_D^n,\,
                               \omega_U\otimes L^{-1}).
\]
Restriction to $U$ loses
nothing here, since the sheaf Ext terms are supported on $D$,
which is closed in $X$.
Put $M=\omega_U\otimes L^{-1}$. Taking algebraic
duals after passing to the direct limit yields (compare Hartshorne's formal duality \cite{Har70})
\begin{equation}\label{eq:stratumdual}
      \varprojlim_n H^0(D[n],L|_{D[n]})
            \simeq \operatorname{Hom}_k(H^l_D(U,M),k).
\end{equation}

Here $D[n]$ is proper over $k$ since its support is
closed in the projective $X$ and contained in $U$.
Indeed the ideal on $U$ glues to the unit ideal
on $X\setminus D$. The spaces on the left at each
level are finite-dimensional by
\cite[Proposition 19.1, tag 02O5, p.~49]{COH}. On the
right we use derived sections supported on $D$.
The comparison is natural in the closed subset.

We justify the direct limit identification in this
formula. For a Noetherian ring $A$, ideal $I$, and
module $N$, the submodule of $I$-power torsion is
$\varinjlim_n\operatorname{Hom}_A(A/I^n,N)$ by evaluation
at one. Taking an injective resolution computes the
derived functors by the same direct limit with Ext,
since filtered direct limits are exact. On an affine
this gives the cohomology with support of the associated
sheaf. Indeed,
for an injective module $E$ the $I$-power torsion is
injective: a map from an ideal $J$ to it kills
$I^sJ$ for some $s$ by finite generation,
hence $J\cap I^n$ for $n\gg0$ by Artin--Rees.
Extend by zero on $I^n$ and then use injectivity in
$E$ to extend to $A$; the image is killed by $I^n$.
The ideal extension criterion gives injectivity, since a
maximal partial extension from a submodule can be
extended over one more generator by applying this
criterion to the ideal carrying it into the submodule.

It follows that $\widetilde E$ is flasque. For an
open $\bigcup_i D(f_i)$ use $I=(f_i)$, a finite list,
and split off the torsion summand, zero on this open.
In the remaining injective summand a section on the
open, multiplied by a sufficiently large power of
any $f_i$, is represented on the entire open by an
element $e_i$ of the module: clear on
$D(f_i)$, then multiply by a further power to kill
the discrepancies on the finitely many $D(f_j)$,
using agreement after localization at $f_i$, with
one common exponent $a$.

The assignment $f_i^a\mapsto
e_i$ defines a homomorphism on the ideal generated by
these powers since every relation vanishes on the open
and hence is $I$-power torsion; extending to $A$ and
evaluating at one extends the section. Flasque sheaves are acyclic for sections
with support by the sequence of the open complement
and surjectivity of restriction, so a module injective
resolution sheafified on the affine computes the stated
cohomology with support.

For the global assertion take a sheaf injective resolution
of $M$. Evaluation at one maps Hom from the quotients
by ideal powers to sections with support, which is the
map just identified on every affine open: for
a finite module in the first argument one computes
sheaf Ext on the affine by a free resolution with finite
terms, using affine acyclicity
\cite[Lemma 2.2, tag 01XB, pp.~2--3]{COH}, so both
sides on affines give the same derived functors on
modules and the map is the stated identification in
degree zero, hence in every degree.

To glue the calculation use a finite
affine cover of $U$ with affine intersections. The
sheaf of homomorphisms to an injective sheaf is
flasque, by adjunction with extension by zero of the
source on a smaller open, and so is the sheaf of sections of an injective
sheaf with prescribed closed support (extend by zero off
the support, then to the larger open).
So both complexes are computed by
\v Cech double complexes, in which filtered direct
limits are exact and commute with the finite products.
Comparison on all intersections proves
\eqref{eq:stratumdual}.

For an injective resolution the sequence of supports
$D\subset D'$ has quotient the complex of sections
over $U\setminus D$ supported on $T$, since any such
section extends by flasqueness and remains zero off
$D'$. Hence, applying~\eqref{eq:stratumdual} twice,
it suffices to prove
\begin{equation}\label{eq:stratalvanishing}
          H^j_T(U\setminus D,M)=0 \qquad(j>l-r) ,
\end{equation}
since $l-1,l>l-r$.

We need two properties of the radicial map $P\to T$.
First, on affine opens of the target, writing $A\subset C$
for the corresponding finite extension of reduced rings, there is
$q=p^a$ with $C^q\subset A$. More generally take reduced Noetherian
rings of finite Krull dimension in characteristic $p$
with finite surjective radicial spectrum map. Their generic field
extensions are finite purely inseparable, so for
one $q_0$ the $q_0$-powers of the finitely
many algebra generators lie in the total quotient
ring of $A$, which is the product of its generic
fields (it is reduced, zero-dimensional and Noetherian). For
$A'=A[C^{q_0}]$, clear denominators of a finite set
of module generators. The conductor
$J=\{x\in A:xA'\subset A\}$ then contains a nonzero
divisor and is an ideal of both rings.

The map for
the intermediate ring is still surjective radicial,
by lying over and the residue field description, and so is
the induced map of reductions
modulo $J$. If $J\ne A$ induct on dimension
for these reductions; a further
$p$-power killing the nilradical of $A'/J$ then
carries $A'$ into $A+J=A$. In dimension zero
$J$ already contains a unit.
Including the initial power proves the assertion.

Second, $T$ is affine. On a finite affine cover of
$T$ choose one power as above. The maps $C\to A$,
$c\mapsto c^q$, commute with localization and define
a morphism of schemes $T\to P$ whose composites with
$P\to T$ are the corresponding absolute Frobenius
powers; the underlying maps are inverse homeomorphisms
since $P\to T$ is finite bijective. The
preimages in $P$ of the affine cover of $T$ form
an affine cover by finiteness, with affine inverse images
under $T\to P$, namely the
original members of the cover. Thus $T\to P$ is affine,
and $P$ is affine by hypothesis.

At a closed point $x\in T$ put $B=\OO_{U\setminus D,x}$
and let $\mathfrak a$ be the ideal of $T$ in it. The
finite algebra $C$ of $P$ over $B/\mathfrak a$ is
local since the fibre is one point, hence
a regular local ring of dimension $r$; $B$ is
regular local of dimension $l$. We claim
\[
                        \operatorname{pd}_B C\le l-r .
\]
Take a system of $r$ parameters of $B/\mathfrak a$,
whose dimension is $r$ by the homeomorphism.
Choose the parameters successively in the
maximal ideal outside the finitely many minimal primes
of maximal positive dimension in each quotient,
which lowers dimension at each step, filling
out the list in the maximal ideal if necessary.
The images in $C$ have zero-dimensional quotient
by finiteness and hence form a regular sequence by
\cite[Lemmas 106.3 and 104.2, pp.~253 and 250]{CA}.
Lift the parameters to the maximal ideal of $B$.
Starting with a minimal free resolution over $B$,
at each stage take the cone of multiplication by
the next lift; it resolves the next quotient since
the element is regular on the preceding module,
and remains minimal since the lift lies
in the maximal ideal. Thus the projective dimension
increases by $r$ in total, and the result is
$\le l$ by the Koszul argument above.

Frobenius pullback on $B$ is flat. Indeed
$B$ with action through any $q$-power is
finite over $B$, and its completion is the analogous module on
$\widehat B\simeq k[[y_1,\dots,y_l]]$ (smoothness
at a closed point) by cofinality of the ideal powers;
there the monomials with all exponents
$<q$ form a free basis since $k$ is perfect. Faithful flatness of completion
gives flatness over $B$.

Write $F_q$ for the $q$-power and $\mathfrak a^{[q]}$
for the ideal generated by the $q$-powers in
$\mathfrak a$. Use the power property for $C$ with
one $q$ to factor the natural quotient map as
\[
       B/\mathfrak a^{[q]}
       = B\otimes_{B,F_q}(B/\mathfrak a)
       \longrightarrow B\otimes_{B,F_q} C
       \longrightarrow B/\mathfrak a,\qquad
                    u\otimes v\longmapsto u v^q .
\]
Here $B$ in the first tensor position has right
action through $F_q$. The middle term has projective
dimension at most $l-r$, also after any further flat
Frobenius pullback.

For $j>l-r$ the transition on
$\operatorname{Ext}^j_B(-,M_x)$ from bracket power
$p^t$ to $p^t q$ is therefore zero for every $t$, as in Peskine--Szpiro \cite{PS73}.
The bracket powers are cofinal with the ordinary
ones by counting exponents of finitely many ideal
generators, so the direct limit of the sheaf Ext
terms vanishes at $x$ in these degrees. It is
quasi-coherent by the affine calculation, hence zero
everywhere, since a nonzero local section on a
finite type affine survives at a maximal ideal.

The higher cohomology of each of these
sheaf Ext terms on $U\setminus D$ is zero: the term
for $\mathfrak a^n$ is killed by
$\mathfrak a^n$ through the first argument;
filter by the ideal of $T$, whose pieces are sheaves
on the closed affine $T$, and use the long exact sequences.
So the local-to-global calculation of Ext by the same
finite affine \v Cech complexes has only the
degree-zero column of sheaf cohomology, and passing to
the direct limit, which commutes with sections on
this finite cover, proves~\eqref{eq:stratalvanishing}.
\end{proof}

\subsection{Arbitrary coefficients and the two radii}\label{sub:generic44-5}

\sectionopening{In this subsection, we deduce Theorem~\ref{th:restriction}
from the scalar case, allowing coefficient spaces of arbitrary dimension.}

\begin{proof}[Proof of Theorem~\ref{th:restriction}]
On each ball $B$ in the chosen trivialization,
Proposition~\ref{prop:affineballs} and
Lemma~\ref{lem:stratum} give bijectivity of scalar
restriction to $B\cap Y$, adding the disjoint parts
of one difference separately, each being closed in that difference.
The needed smooth
open about the support is supplied by
Proposition~\ref{prop:chosenlift} and
Theorem~\ref{th:formallift}.

On one sheet let $V_n$ be the finite-dimensional
space of scalar sections on $B[n]$. At this order
sections with coefficients $V$ are $V_n\otimes_k V$
by tensoring a finite affine equalizer. Thus their
formal sections are
\[
                \operatorname{Hom}_k
                    \big(\varinjlim_n V_n^\vee,V\big).
\]
The map on the direct limits of finite duals for
the two supports is an isomorphism since its algebraic
dual is the scalar isomorphism just proved (a
nonzero kernel is seen by a linear functional extended
from the kernel, a nonzero cokernel by a nonzero
functional vanishing on the image). This gives
bijectivity for every $V$, with finite-order
control: for any order on the larger
support, the corresponding finite-dimensional image
in the direct limit comes from one finite stage on
the smaller support, of order independent
of $V$ (not necessarily the given order).

Now take the data on all sheets over $Y$. For each
translated small piece $P$ use the isomorphism on
$T(P)$ to extend from $T(P)\cap Y$, then restrict
to $P$. If $P'$ meets $P$ in the sheets, the same
large extension is defined on all of $P'$ by
\eqref{eq:ballengulf}. There it coincides with the
extension obtained using $T(P')$ by injectivity
on $P'$ and agreement on $P'\cap Y$, so the
prescribed sections agree on the formal intersections.
Locally in a trivialization of the covering finitely many
closed pieces suffice: for each irreducible
component through a chosen point take a translated
small piece through its generic point in that trivialization,
which contains the continuation on that component by
closedness and the specialization law, and shrink away
from components missing the point. The finite
closed gluing above then gives the section
on this open set; the same agreement gives uniqueness,
so these sections glue over all the sheets.

Shifts and coefficient operations commute with
restriction. For a section-valued linear map extend
the section assigned to each vector separately; the
result is linear by uniqueness, and substitution on the
larger locus restricts to the prescribed substitution,
hence is its unique extension.
This includes both orders of
a product. Invariant scalars give the last
assertion, with~\eqref{eq:scalarden} applied at the
point of $Y\subset Z$ before restricting.
\end{proof}

\section{Evaluation with coefficients in a regular rank ring}
\label{sec:rankeval}

\sectionopening{In this section, we prove that sufficiently positive twists
admit formal sections with prescribed values at a point. The argument uses
the conormal filtration of Theorem~\ref{th:orderedcut}.}

We use the rank and Frobenius argument of
\emph{constantterm} \cite{CT} for coefficient systems on the
surface, with arbitrary vector
fibres, including the cohomological count and the
order of the quantifiers in evaluation.

A \emph{regular rank ring} here (compare \cite{vN60}, \cite{Goo79}) is a unital ring $R$
such that every $a\in R$ has an inner inverse $b$
with $aba=a$, and which admits a function
$\operatorname{rk}:R\to\R$ positive on nonzero elements,
satisfying
\[
    \operatorname{rk}(ab)\le\min(\operatorname{rk}a,
                                 \operatorname{rk}b),\quad
    \operatorname{rk}(e+f)=\operatorname{rk}e+\operatorname{rk}f
              \quad(e^2=e,\ f^2=f,\ ef=fe=0).
\]
We assume $p1_R=0$ and use
\[
       A=R\otimes_{\mathbf F_p} k,\qquad
       \sigma_A(r\otimes t)=r\otimes t^p,\qquad
       \varrho:\Gamma\longrightarrow R^\times
\]
with $\varrho$ any homomorphism. We continue to write
$X=\mathscr X$, $Y=Z_2$, $S=S_{\rm cut}$ and
$\mathcal I=\mathcal I_S$. Write $(m)$ for twist by
$\mathcal H^m$, with $\mathcal H=\mathcal L_{h^+}$
as in Theorem~\ref{th:orderedcut}. In particular
$\mathcal H$ is generated by its coordinate monomials.

A \emph{column} $D$ and a \emph{covector} $G$ of twist $m$
are elements of $\mathcal A_Y(mh^+;A)$ subject to
the respective conditions
\begin{equation}\label{eq:colrow}
        \operatorname{sh}_\gamma D=\varrho(\gamma)D,
       \qquad
        \operatorname{sh}_\gamma G=G\varrho(\gamma)^{-1}.
\end{equation}
The shift evaluates at the left translate of the sheet;
the names refer to the side on
which the transition acts, even with one entry.
Denote the resulting right and left $A$-modules by $L_m,L'_m$;
they are the sections on the completion along $Y$ of
systems $\mathcal E(m),\mathcal E'(m)$
with locally constant transition functions
on the base (Section~\ref{sec:sheets}), and we use the
same notation on every thickening. A covector times a column
is invariant; a column times a covector transforms by
conjugation.

\begin{theorem}\label{th:rankeval}
For each $m\in\Z$ both modules are finitely generated
projective on their respective sides. There is an
$m_0$ such that for every $m\ge m_0$, every closed
$x\in Y$ and every choice of sheet and scalar trivialization
there, the two evaluation maps
\[
                       L_m\to A,\qquad L'_m\to A
\]
are surjective. The same conclusions hold for the
corresponding sections on the sheets along $Z$,
evaluated at these points of $Y$.
\end{theorem}

\subsection{Dimension on finite projectives}\label{sub:generic45-1}

\sectionopening{In this subsection, we extend the rank on the coefficient
ring to the finite projective modules occurring in
Theorem~\ref{th:rankeval}.}

Assume $R\ne0$ and normalize $\operatorname{rk}1=1$;
orthogonal additivity gives $\operatorname{rk}0=0$.

Every principal right ideal is a summand since
$aR=abR$ for $aba=a$ and $ab$ is idempotent. Given
$eR$ for $e^2=e$, adjoining $v$ adds the summand
$(1-e)vR$ of $(1-e)R$, by restricting a projection
onto it. Thus every finitely generated right ideal
is a summand, and so is every finitely generated
submodule $N\subset R^d$: split its image under the first
projection, lift this projective image into $N$
as a graph, subtract its later
coordinates using the projection onto the image in
$R$, and reduce to the kernel in $R^{d-1}$, which
is finitely generated as a summand of $N$.
Induction also decomposes
$N$ into cyclic projectives.

Here a finite projective is a finitely generated projective.
Consequently
the image of a map of finite projectives splits in
the target, the surjection onto it splits, and kernels
and cokernels are finite projective; so are
intersections of two finite summands, by projection
of one modulo the other.

Assign $eR$ the dimension $\operatorname{rk}e$.
If $eR\simeq fR$, the isomorphism and its inverse
are given by $u\in fRe$, $v\in eRf$ with $uv=f$,
$vu=e$. Hence $f=uev$ and $e=vfu$ have equal ranks.
A decomposition of $eR$ gives orthogonal idempotents in
$eRe$ with sum $e$, so this assignment is additive
on such decompositions. For any two cyclic projective
decompositions of one module, let $P_i,Q_j$ be the
successive partial sums, starting with zero. Refine
$P_i/P_{i-1}$ by the images of $P_i\cap Q_j$ as $j$
increases.

The successive quotients are
\[
   (P_i\cap Q_j)\big/
        \big((P_{i-1}\cap Q_j)+(P_i\cap Q_{j-1})\big),
\]
symmetric in the two decompositions;
they are finite projective by the splittings
above and summands of cyclic projectives,
hence cyclic. Thus the sum of the ranks defines an
additive dimension $\dim_R$ independent of the decomposition,
vanishing only on $0$; the same argument on the
left applies to the opposite ring.
Matrix rings are regular rank rings, with rank the dimension
of the image on columns divided by the size: products
can only decrease either image dimension, the images
of orthogonal idempotents add directly, and an inner
inverse is obtained by the two image splittings.

For a finite subfield $k_0\subset k$ put
$A_0=R\otimes_{\mathbf F_p} k_0$. An image of a
finite matrix acting on columns over $A_0$ admits
a right $R$-linear projection $P$ by restriction
of scalars. Make it $A_0$-linear by replacing it by
\[
                 z\longmapsto\sum_i P(zu_i)v_i ,
\]
where $\sum_i u_i\otimes v_i$ is the idempotent of
the identity factor of $k_0\otimes_{\mathbf F_p}k_0$
(the Chinese remainder idempotent for the factor of the separable
minimal polynomial of a generator over $k_0$): then
$\sum_iu_iv_i=1$ and $\sum_i tu_i\otimes v_i=\sum_iu_i\otimes v_it$ for $t\in k_0$.
Thus the displayed map is $A_0$-linear,
takes values in the image and is the identity
there; the image is projective, so the matrix has an
inner inverse over $A_0$. Put
$\dim_{A_0}=\dim_R/[k_0:\mathbf F_p]$ on finite projectives;
extension to a larger finite
field preserves it, by a relative field basis.
All this applies on either side.

Every finite list of matrices, splittings and
identities over $A$ is defined over one $A_0$,
by the union of finite subfields and injectivity
on tensors. Hence $A$ is regular with the additive
faithful dimensions $\dim_A$ above. The
automorphism $\sigma_A$ fixes $R$, and every finite
list in $A$ is fixed by a common positive power;
in particular every finitely generated one-sided
ideal has finite orbit. We use this only over $k$.

\subsection{Cohomology with possibly infinite fibres}\label{sub:generic45-2}

\sectionopening{In this subsection, we derive cohomological estimates for the
two systems in~\eqref{eq:colrow} without assuming that their fibres have
finite dimension over $k$.}

On any fixed thickening of $Y$ write $\mathcal V$
for a Zariski locally constant system of $k$-spaces.
For a coherent sheaf $B$, $\mathcal V\otimes_k B$ is quasi-coherent,
locally a direct sum of copies of $B$.

Filter $B$ by multiplying successively by the ideals
of the reduced irreducible components, cycling until
zero; this terminates since their product lies in
the nilpotent nilradical. Each quotient
is killed by the ideal of one reduced component,
on which the coefficient system is constant
(identify the fibres through the generic point,
using constancy on each nonempty intersection of
trivializing open sets). For such a quotient, cohomology
with coefficients is ordinary cohomology tensored
by the fibre, by a finite affine \v Cech cover with
affine intersections and \cite[Lemma 2.2, tag 01XB,
pp.~2--3]{COH}.

The ordinary groups are finite
dimensional since the reduced component is proper
over $k$ and the quotient is coherent there
\cite[Proposition 19.1, tag 02O5, p.~49]{COH}. Thus for
the systems of~\eqref{eq:colrow} all these groups
for $B$ are finite projective over $A$ on the
appropriate side, using in each long exact
sequence the kernel and cokernel splittings
above and splitting the resulting extension of projectives.
For any $\mathcal V$ we also obtain
\begin{equation}\label{eq:systemserre}
          H^i(\mathcal V\otimes_k B(t))=0
                  \qquad(i>0,\ t\gg0).
\end{equation}
Apply \cite[Lemma 16.1(4), tag 0B5T, p.~42]{COH}
to the finitely many quotients with the restriction
of the ample line, and the exact sequences;
the bound on $t$ depends only on $B$ and the geometry, not
on $\mathcal V$.

On the surface $S$ write $\mathcal V^*$ for the full
algebraic dual system with inverse transposed changes.
We claim for every finite locally free $W$ that
\begin{equation}\label{eq:surfaceinfinite}
 H^i(S,\mathcal V\otimes_k W)^*
   \simeq H^{2-i}(S,\mathcal V^*\otimes_k
                          (W^\vee\otimes\omega_S)),
 \qquad
 \omega_S=\omega_U|_S\otimes
                        \det(\mathcal I/\mathcal I^2)^\vee ,
\end{equation}
where $U$ is the smooth open used in Lemma~\ref{lem:stratum}.
(The dual of a column system
can be much larger than the system of covectors.)

First restrict proper duality from $X$
to $S$. For the inclusion $\iota$, the right adjoint
to the exact $\iota_*$ takes $J$ to the module on $S$
corresponding to $\mathcal Hom_X(\iota_*\OO_S,J)$,
(factor each map through the elements
annihilated by $\mathcal I$), so it takes injectives
to injectives. Apply it to a bounded below injective
resolution of the proper dualizing complex of $X$.

The resulting complex $J^\bullet$ gives proper
duality on $S$ by adjunction and
\cite[Lemma 27.1(5), tag 0FVV, p.~69]{DS}, including
for quasi-coherent sources; cohomology is unchanged
by the closed pushforward, by the affine cover.
On $U$ the original dualizing complex is $\omega_U[l]$
by the argument of Lemma~\ref{lem:stratum}.
The Koszul resolution of the regular immersion of
codimension $c=l-2$ gives just the top sheaf Ext
against $\omega_U$, in degree $c$, with the inverse
determinant of the change of equations since one
dualizes the top wedge of the free module mapping
to the ideal. Thus $J^\bullet$ represents
$\omega_S[2]$.

For any coherent $B$ consider the evaluation map
\[
      \mathcal V^*\otimes_k\mathcal Hom_S(B,J^\bullet)
       \longrightarrow
      \mathcal Hom_S(\mathcal V\otimes_k B,J^\bullet).
\]
We show that it induces a quasi-isomorphism
\emph{after derived global sections}. Both sides
are contravariantly exact in $B$ term by term, since
restriction to an open preserves injectives
(extension by zero is an exact left adjoint) and
$\otimes_k$ is exact. The terms of the untensored
Hom complexes are flasque, since a map on a smaller
open extends by injectivity through the inclusion
of the extension by zero of its source. Apply derived
global sections to the short exact sequences of complexes
from the component filtration; the long exact sequences
reduce the comparison to $B$ annihilated by the ideal of
one reduced component. Only here is
flasqueness after tensoring on the left used.

On this component identify the system with a constant
space $V$ of basis $\mathcal B$. The same ideal kills
$\mathcal Hom_S(B,J^a)$ for every $a$, so the trivialization
on the component suffices on both sides. Direct sums
of flasque sheaves on this Noetherian space are
flasque, since every open is quasi-compact and a
section of a direct sum has finite support in the
index set there. Thus the left side gives ordinary
global Hom tensored by $V^*$, and the right side global
Hom from a direct sum, a product of complexes
of vector spaces; products being exact,
in degree $i$ the comparison on cohomology becomes
\[
  V^*\otimes_k E^i\longrightarrow
            \prod_{\mathcal B} E^i,\qquad
          E^i=\operatorname{Ext}^i_S(B,\omega_S[2]).
\]

This map is bijective since $\dim_kE^i<\infty$ by
proper duality and coherent finiteness (expand
a family on the right in a finite basis of $E^i$
to obtain the required functionals). Taking $B=W$, the first Hom complex
represents $W^\vee\otimes\omega_S[2]$. Apply proper
duality to $\mathcal V\otimes_k W$ on the right
and take degree $-i$ to obtain~\eqref{eq:surfaceinfinite}.

Consequently for $W=\OO_S(t)$ the groups on the left
before dualizing vanish for $i=0,1$ and $t\ll0$,
by~\eqref{eq:systemserre} for $\omega_S$ and the
full dual system. Thus the possibly nonzero $H^1$ occur only
in a fixed bounded interval of twists.

\subsection{Counting the missing leading terms}\label{sub:generic45-3}

\sectionopening{In this subsection, we use the conormal filtration of
Theorem~\ref{th:orderedcut} to bound the dimension of the obstruction to
lifting a leading term.}

Use columns first. Write $S_n$ for the scheme cut
out by $\mathcal I^n$, so $S_0=\varnothing$ and $S_1=S$;
these powers and those of the reduced ideal of $Y$
are cofinal. Set
\[
     G_{n,m}=\mathcal E|_S(m)\otimes_{\OO_S}
                      \operatorname{Sym}^n(\mathcal I/\mathcal I^2),
     \qquad
     B_{n,m}=H^0(S_n,\mathcal E|_{S_n}(m)).
\]
By regularity of the sequence,
$\mathcal I^n/\mathcal I^{n+1}$ is the indicated
symmetric power, by \cite[Definition 69.1 and
Lemma 69.2(1), tags 061P and 00LN, p.~163]{CA}
applied locally.

Write $-a_i$ for the exponents of
the conormal quotients of Theorem~\ref{th:orderedcut}
in their filtration order, so each $a_i>0$. Triangular
changes of basis give a filtration of $G_{n,m}$
by the quotients
\[
       \mathcal E|_S(m-a\cdot\beta),\qquad
           \beta\in\N^c,\quad |\beta|=n .
\]
Order the monomials so that replacing one factor
by one of earlier index gives an earlier monomial;
no splitting of the flag is used.

For fixed $m$ both $H^0(G_{n,m})$ and $H^1(G_{n,m})$
vanish for $n$ sufficiently large, by the negative
twist assertion. The sequence
\[
     0\longrightarrow H^0(G_{n,m})\longrightarrow B_{n+1,m}
       \longrightarrow B_{n,m}\longrightarrow H^1(G_{n,m})
\]
shows that the $B_{n,m}$ stabilize, so their limit $L_m$
is finite projective. Filter it by the
kernels of the maps to $B_{n,m}$; the successive
quotients embed in $H^0(G_{n,m})$ by taking the first
remaining term, with images $T_{n,m}$.

For $c\ge1$, $m\ge0$ we obtain
\begin{equation}\label{eq:lostleading}
\begin{aligned}
 \mathcal D_m
    &:=\sum_{n\ge0}\dim_A\big(H^0(G_{n,m})/T_{n,m}\big)\\
    &=\sum_{n\ge0}\dim_A H^0(G_{n,m})-\dim_A L_m\\
    &\le\sum_{n\ge0}\dim_A H^1(G_{n,m})
      \le\sum_{\beta\in\N^c}
          \dim_A H^1(S,\mathcal E|_S(m-a\cdot\beta))
       =O\big((1+m)^{c-1}\big).
\end{aligned}
\end{equation}
Indeed telescope the dimensions in the displayed
exact sequences and use the monomial filtration.
All kernels, images and quotients involved are
finite projective. Only a bounded interval of values
of $m-a\cdot\beta$ contributes, and for each value
the first $c-1$ indices have $O((1+m)^{c-1})$
possibilities and determine the last one.

Fix a closed point $x\in Y$. For $m$ sufficiently
large depending on $x$, evaluation on the \emph{whole}
graded space is surjective in the range
\begin{equation}\label{eq:gradsurj}
  H^0(G_{n,m})\longrightarrow G_{n,m}(x),\qquad
                  0\le n\le \left\lfloor
                     \frac{m}{2\max_i a_i}\right\rfloor .
\end{equation}
Tensor the monomial filtration with the ideal of $x$
in $S$; exactness persists because the quotients are
locally free, possibly of infinite rank. Every resulting
quotient has twist $\ge m/2$ with the same coherent
ideal factor, so its $H^1$ vanishes
by~\eqref{eq:systemserre}, proving~\eqref{eq:gradsurj}.

\subsection{Frobenius extraction}\label{sub:generic45-4}

\sectionopening{In this subsection, we use Frobenius to compare values of
sections in different degrees in the proof of Theorem~\ref{th:rankeval}.}

Write $F$ for absolute $p$-Frobenius. In local trivializations
use
\[
    \Phi(r\otimes b)=r\otimes b^p
    \quad\text{on}\quad
    R\otimes_{\mathbf F_p}\OO_X=A\otimes_k\OO_X .
\]
Thus $\Phi$ fixes $R$; its exponent is $p$, even when the end
relation on paths uses a larger $Q$.

The morphism $F$ is finite: on a finite type chart
over the perfect field $k$ the monomials in algebra
generators with all exponents $<p$ generate
over $p$-th powers. On the smooth locus $F_*\OO_X$
is locally free. Indeed, as in Lemma~\ref{lem:stratum}, at
a closed point the finite module completes to
Frobenius on $\widehat{\OO}\simeq k[[y_1,\dots,y_l]]$, since powers
of the maximal ideal and of the ideal generated
by its $p$-th powers are cofinal, and $\widehat{\OO}$ is free
over its $p$-th powers on the parameter
monomials; lift an induced residue basis and use
faithful flatness of completion.

For $0\le t<p$ take one $C$ large enough that all
\[
        \mathcal Hom_X(F_*\mathcal H^t,\OO_X)(C)
\]
are globally generated, by coherence on the projective $X$,
\cite[Lemma 16.1(2), tag 0B5T, p.~42]{COH}
and generation of $\mathcal H$. At any fixed closed
$x\in Y$ choose from the generators a dual basis
near $x$, after trivializing the twists. For
$m=ps+t$ the chosen maps give
\[
       F_*\mathcal H^m
          \simeq (F_*\mathcal H^t)\otimes\mathcal H^s
                 \longrightarrow\mathcal H^{s+C}
\]
by the $p$-th powers of the transition functions; tensor over
$\mathbf F_p$ with $R$.
The maps are $\sigma_A^{-1}$-semilinear on coefficients and commute with
the transitions by $\varrho$, which lie in $R$. They act on the
completion, since a multiple of the $p$-th power
of an element of $\mathcal I^n$ lies in
$\mathcal I^n$ in local trivializations and the ideal
generated by these powers contains a power of
$\mathcal I$ by finite generation. This gives
maps $L_m\to L_{s+C}$, and
likewise for covectors.

Choose trivializations at $x$ with $O=\OO_{X,x}$ and maximal
ideal $\mathfrak m$. For each $f\in L_m$ we have
as a full local germ
\begin{equation}\label{eq:rankextract}
                   f=\sum_i b_i\Phi(f_i),
                 \qquad b_i\in O,\quad f_i\in L_{s+C}.
\end{equation}
Here the $b_i$ are the local functions of the basis dual to the above maps in the
finite free module near $x$, and the $f_i$ are the images of $f$;
the formula passes to the completion
by continuity. A full germ means compatible
jets modulo every power of $\mathfrak m$, here obtained
from sections modulo powers of $\mathcal I$.

Let $J_m\subset A$ be the image of evaluation of $L_m$.
These finitely generated right ideals increase with
$m$, by multiplication by a section of $\mathcal H$
of value $1$ in the chosen trivialization. If $\lfloor m/p\rfloor+C<m$, evaluation
of~\eqref{eq:rankextract} gives
\[
      J_m\subseteq\sigma_A(J_{\lfloor m/p\rfloor+C})
          \subseteq\sigma_A(J_{m-1})\subseteq\sigma_A(J_m).
\]
Iterating the outer inclusion around a finite orbit
shows that all are equalities: $J_m=J_{m-1}$
and $\sigma_A(J_m)=J_m$. Call the stable ideal $J(x)$;
the threshold is independent of $x$ and of the trivializations.

In~\eqref{eq:rankextract} we may now take all $f_i\in L_m$:
multiply them by the same section
of $\mathcal H^{m-s-C}$ nonzero at $x$ and divide
$b_i$ by the $p$-th power of its local function.
Iterating gives, for each $N$, an expression with $\Phi^N$ and
coefficients in $O$. In completed
parameters $Y_1,\ldots,Y_l$, $\Phi^N$ acts by
$\sigma_A^N$ on the coefficients and by $Y_j\mapsto Y_j^{p^N}$, so modulo
$\mathfrak m^{p^N}$ only the values inside $\Phi^N$
contribute. Hence every Taylor coefficient of every
$f\in L_m$ lies in $J(x)$. This
uses only finite jets; the algebraic tensor of $A$ with a power series
ring is not identified with the space of arbitrary $A$-valued series.

\subsection{Surjectivity}\label{sub:generic45-5}

\sectionopening{In this subsection, we combine the estimate for leading terms
with Frobenius to obtain both evaluation statements of
Theorem~\ref{th:rankeval}.}

\begin{proof}[Proof of Theorem~\ref{th:rankeval}]
For $c\ge1$, take $m$ above the stabilization threshold.
In the chosen trivializations the value at $x$ of a leading
term in $T_{n,m}$ belongs to
\[
        A\otimes_k \big(\mathcal I_x^n/
                                      \mathfrak m\mathcal I_x^n\big)
\]
since $\mathcal I_x^{n+1}\subset\mathfrak m\mathcal I_x^n$.
By Artin--Rees for $\mathcal I_x^n\subset O$ and
the ideal $\mathfrak m$,
\cite[Lemma 51.2, tag 00IN, p.~121]{CA}, choose $N$
with
\[
        \mathcal I_x^n\cap\mathfrak m^{p^N}
                                      \subset\mathfrak m\mathcal I_x^n.
\]

Thus the scalar fibre map factors through the image
of $\mathcal I_x^n$ in $O/\mathfrak m^{p^N}$, and
extends $k$-linearly to this finite jet space
by a choice of complement. Starting at any $\mathcal I$-order
$\ge\max(n+1,p^N)$, both reductions are defined,
and the Taylor coefficient assertion puts all
coordinates of the value of the leading term
in $J(x)$.

Put $b_x=\dim_A J(x)\le1$. In~\eqref{eq:gradsurj}
the fibre is free over $A$ of rank
$\binom{n+c-1}{c-1}$, so surjectivity there and the
constraint on $T_{n,m}$ give codimension
$\ge(1-b_x)\binom{n+c-1}{c-1}$ in the whole section space.
Summing and applying~\eqref{eq:lostleading},
\[
 (1-b_x)\binom{\lfloor m/(2\max_i a_i)\rfloor+c}{c}
                    \le\mathcal D_m=O((1+m)^{c-1}).
\]
Letting $m\to\infty$ for fixed $x$ gives
$b_x=1$, so $A/J(x)$, finite
projective of dimension zero, is zero. Since
the stabilization threshold is common to all
points, surjectivity holds above it
for every $x$. No
positive lower bound for nonzero ranks is needed.

For covectors apply the entire argument to left modules.
Equivalently use $R^{\rm op}$ and the homomorphism
$\gamma\mapsto\varrho(\gamma)^{-1}$ into its units.
If $c=0$ the cut is all of the integral $X$ by
its dimension and codimension-zero regular immersion.
The systems are then constant by the generic point
argument, and generation of the twists for $m\ge0$
and coherent finiteness suffice. Finally use
Theorem~\ref{th:restriction} and the shift identities
to transport the modules between $Y$ and $Z$.
\end{proof}

In particular we can require $m$ to be a sufficiently
large multiple of a prescribed integer. Choose finite
generating families $D_1,\ldots,D_v$ of columns on
the right and $G_1,\ldots,G_u$ of covectors on the left
in such a twist. At each closed sheet over $Y$,
in any trivialization, their respective values generate $A$
as right and left ideals. (This does not yet give
one covector with unit values at every such sheet.)

\subsection{A matrix over the local ring before completion}\label{sub:generic45-6}

\sectionopening{In this subsection, we express the Frobenius relation for the
invariant products in~\eqref{eq:colrow} over the local ring before
completion.}

Fix one closed $x\in Y$ and one sheet. Include in
each family a section taking value one there. Use
the arrays
\[
   G=(G_i)_{u\times1},\qquad D=(D_j)_{1\times v},\qquad
                  w=GD=(G_iD_j)_{i,j}.
\]
Each entry is invariant, hence a section along
$Y$ with constant coefficients in $A$. For the
trivial scalar system the $H^0$'s of the thickenings
in degree $2mh^+$ stabilize by the proof above;
tensoring at each finite level
puts all entries in $A\otimes_k\widehat V_{2mh^+}$
by Theorem~\ref{th:restriction}. By
Theorem~\ref{th:formallift} they are rational
sections regular near $Z$ with finitely many constant
coefficients. In the local trivialization,
$w\in M_{u,v}(R\otimes_{\mathbf F_p}O)$. This ring
of coefficients injects into the ring of full
series over $A$ by choosing an $\mathbf F_p$-basis
of $R$ and using injectivity of $O\to\widehat O$.

Apply the same-degree form of~\eqref{eq:rankextract}
to each entry of $G$ and $D$. Express the extracted
covectors by the left generators, and the extracted columns
by the right generators. Applying $\Phi$ to the
constant coefficients and using the scalar $b_i$
of~\eqref{eq:rankextract} gives square matrices $b,a$
of sizes $u,v$ over $R\otimes_{\mathbf F_p}O$ such that
\begin{equation}\label{eq:rankperiod}
        G=b\Phi(G),\qquad D=\Phi(D)a,\qquad
                             w=b\Phi(w)a.
\end{equation}
The first two equations are in full germs; the third
holds over $R\otimes_{\mathbf F_p}O$ by
injectivity.

We need an inner inverse of $w$
over this ring; inversion in full germs
does not suffice: for $R=\mathbf F_p(T)$, $O=k[z]_{(z)}$,
the formal inverse of $1-Tz$ has coefficients $1,T,T^2,\ldots$, which lie
in no finite-dimensional $k$-subspace of $A$,
whereas every element of $R\otimes_{\mathbf F_p}O$
uses only such a subspace.

\section{Frobenius and factorization on the sheets}
\label{sec:rankfactor}

\sectionopening{In this section, we prove a matrix factorization for the
Frobenius relation of Section~\ref{sec:rankeval} and apply it to products of
equivariant sections.}

We first prove the algebraic assertion needed
in~\eqref{eq:rankperiod}. Unsubscripted tensor products of
rings are over $\mathbf F_p$,
$R$ is as in Section~\ref{sec:rankeval}, and
$\Phi$ is the $p$-power on the second factor.

\begin{lemma}\label{lem:rankmatrix}
Let $O$ be the local ring at a closed smooth point
of an integral variety over $k$. Suppose
$w\in M_{u,v}(R\otimes O)$, $b$ and $a$ square
of sizes $u,v$ over this ring, satisfy $w=b\Phi(w)a$.
Then some $x\in M_{v,u}(R\otimes O)$ satisfies
$wxw=w$. Over an arbitrary field $K$ of characteristic
$p$ in place of $O$ we have the stronger assertion
\begin{equation}\label{eq:rankfield}
         \Phi(w)a x b\Phi(w)=\Phi(w).
\end{equation}
\end{lemma}

We prove the field assertion first, following the
Laurent polynomial method of \textit{constantterm} \cite{CT}.
It suffices to treat single elements for arbitrary
regular rank rings: place $w$ in the upper right
block in size $u+v$, and $b,a$ in the
first and second diagonal blocks of two matrices,
with zeros elsewhere, and absorb the matrix ring
into $R$ by Section~\ref{sec:rankeval}; the lower
left block of the solution gives~\eqref{eq:rankfield}.
Assume $R\ne0$.

\subsection{A dimension estimate for Laurent supports}\label{sub:generic46-1}

\sectionopening{In this subsection, we estimate the dimension of submodules
with prescribed Laurent support in preparation for
Lemma~\ref{lem:rankmatrix}.}

Use the ring $P=R[\Z^d]$ with central monomials $T^\alpha$.
Write $P_E$ for its free left $R$-module on a finite
set $E\subset\Z^d$. Order exponents lexicographically.
For a left ideal $L$ set
\[
  \delta(L)=\sup\{\dim_R Rv_0:\ v\in L,\ 
            \supp v\subseteq\{\alpha:\alpha\ge0\}\},
           \qquad v=\sum_\alpha v_\alpha T^\alpha.
\]
Here $\ge$ refers to that total order; such $v$ are called
admissible. Then $0\le\delta(L)\le1$ by the normalization, and
$L$ need not be finitely generated.

For every finitely generated left $R$-submodule
$V\subset L\cap P_E$ one has
\begin{equation}\label{eq:laurentsize}
                     \dim_R V\le |E|\delta(L).
\end{equation}
Indeed filter by successive vanishing at the positions of
$E$ in increasing order; each image in the current
coefficient is a finitely generated left ideal, hence
principal, and lifting the generator and shifting its
position to zero (no earlier terms) bounds that quotient by $\delta(L)$. Conversely,
for admissible $v$,
$\dim_R\sum_{\alpha\in E}RT^\alpha v\ge|E|\dim_R Rv_0$, since in the filtration on
$E+\supp v$ the quotient at each
$\alpha\in E$ contains $Rv_0$.

For $a\in P$ we have
\begin{equation}\label{eq:laurentmonotone}
      \delta(La)\le\delta(L),
      \qquad\text{with equality exactly when }
             L\xrightarrow{\ \cdot a\ } La
             \text{ is injective}.
\end{equation}
Take admissible $y\in La$ with
lift $z\in L$, and admissible $v\in L$ with $va=0$.
Let $B_N=[0,N)^d\cap\Z^d$.
For the span of the $B_N$-shifts of $z,v$ the
image and kernel of $\cdot a$ have dimensions $\ge
N^d\dim_R Ry_0$ and $\ge N^d\dim_R Rv_0$,
and the span is supported in a set of size $\le(N+C)^d$.
By~\eqref{eq:laurentsize}, dividing by $N^d$,
letting $N\to\infty$ and
taking the supremum over $y$,
\[
                   \delta(La)+\dim_R Rv_0\le\delta(L).
\]
A nonzero kernel element can be shifted so that its first
coefficient is $v_0\ne0$, so equality
forces injectivity. Conversely, if $\cdot a$ is injective,
the span of the $B_N$-shifts of an admissible
element of $L$ has image of the same dimension,
$\le(N+C')^d\delta(La)$ with $C'$
depending on the element and $a$, and the same limit
gives the reverse inequality. In particular right multiplication
by a nonzero
Laurent polynomial over $\mathbf F_p$ preserves $\delta$,
its first coefficient being a unit.

Let $U_q$ dilate exponents by the positive integer
$q$ with coefficients fixed. The left ideal $L^{(q)}$
generated by $U_q(L)$ consists of
\[
          \sum_{\alpha\in B_q} T^\alpha U_q(v_\alpha),
                                 \qquad v_\alpha\in L .
\]
These expressions are closed under monomial shifts
by reducing exponents modulo $q$. Their different
residue classes have disjoint supports. Thus the
class of zero in an admissible expression has
$v_0$ admissible in $L$ and determines its constant
term. Taking also the elements $U_q(v)$ gives
$\delta(L^{(q)})=\delta(L)$. For $d=0$ all these
box counts hold with one position.

\subsection{Division with bounded enlargement of support}\label{sub:generic46-2}

\sectionopening{In this subsection, we use~\eqref{eq:laurentsize} to control
the exponents needed for division under the Frobenius relation.}

Let $w,a,b\in P$ satisfy
\begin{equation}\label{eq:laurentperiod}
                 g w=b\,U_p(w)a,\qquad
                 0\ne g\in\mathbf F_p[\Z^d].
\end{equation}
Set $N=Pw$. We claim there is $r$ such that for
\emph{every} left ideal $L\supseteq N$ of the same
$\delta$ and every $v\in L$ there is $u\in P$ with
\begin{equation}\label{eq:laurentdivision}
             gv=uw,\qquad
             \supp u\subseteq\supp v+[-r,r]^d .
\end{equation}
In support estimates boxes mean their lattice points.

For $q=p^n$ with $n\ge1$, iteration gives
\begin{equation}\label{eq:laurentdilate}
   U_q(g)w=b_q U_q(w)a_q,\qquad
         \supp b_q,\ \supp a_q\subseteq[-Cq,Cq]^d .
\end{equation}
Indeed successive substitution gives
\[
     g^{1+p+\cdots+p^{n-1}}w
      =b\,U_p(b)\cdots U_{p^{n-1}}(b)\,
                U_q(w)\,U_{p^{n-1}}(a)\cdots U_p(a)a
\]
with the products running over $n$ factors each.
The sum of exponents is at most $q$. Incorporate
the additional power of $g$ giving $g^q=U_q(g)$
in the left multiplier. This proves the estimate
with a fixed integer $C$.

Now $L^{(q)}a_q$ contains $U_q(g)N$, so its $\delta$
equals $\delta(N)$ by~\eqref{eq:laurentmonotone},
so $\cdot a_q$ is injective
on $L^{(q)}$. The left ideal
\[
                  P_q=\{z:U_q(g)z\in L^{(q)}a_q\}
\]
contains $N$ and $L^{(q)}a_q$ and has
$\delta(P_q)=\delta(N)$, again by invariance under
nonzero scalar multiplication.

Put $S_0=\supp v$ and $r=2C+2$. If
\eqref{eq:laurentdivision} fails, take a left
$R$-linear map $\phi:P\to R$ satisfying
\[
       \phi(gv)\ne0,\qquad \phi(fw)=0
                           \quad(\supp f\subseteq S_0+[-r,r]^d).
\]
Indeed the image of the indicated finite
source space is a summand of a finite support space containing
$gv$; project to a complement,
take a coordinate detecting the projection of $gv$,
and extend by zero at all other exponents.

Take any admissible $z=uw\in N$ with $u,z$ supported
in $[-t,t]^d$. For $q\ge t$ let
\[
          S_1=S_0+[-C,C]^d,\qquad J_q=q S_1+B_q,
\]
where $q S_1$ is the dilation by $q$. Inside $P_q$
take the sum of the left $R$-spans of the two lists
\[
       T^\beta z\quad(\beta\in J_q),\qquad
       T^\alpha U_q(v)a_q\quad(\alpha\in B_q).
\]
They are supported in $q S_1+[-t,q-1+t]^d$ (for the
second list divide $\alpha$ plus an exponent of
$a_q$ by $q$ with remainder in $B_q$; the quotient
lies in $[-C,C]^d$). The first span has dimension
$\ge q^d|S_1|\dim_R Rz_0$ since the boxes in
$J_q$ are disjoint.

Modulo the first span, the second maps onto $q^d$
copies of $R\phi(gv)$ by sending the multiplying
coefficients $f'_\alpha$ to $f'_\alpha\phi(gv)$.
For well-definedness consider a relation
\[
            fuw=f'U_q(v)a_q,\qquad
                      f\in P_{J_q},\quad f'\in P_{B_q}.
\]
Multiply by $U_q(g)$ and apply~\eqref{eq:laurentdilate}.
Both factors before the final $a_q$ lie in $L^{(q)}$,
since $w,v\in L$, so cancellation gives
\[
                    fub_q U_q(w)=f'U_q(gv).
\]
In residue class $\alpha$ remove $T^\alpha$ and divide
the exponents by $q$: the left side becomes $u'_\alpha w$
with $\supp u'_\alpha\subseteq
S_0+[-2C-2,2C+2]^d$, since $\supp f\subseteq qS_1+B_q$,
$\supp u\subseteq[-t,t]^d$ with
$t\le q$, and $\supp b_q\subseteq[-Cq,Cq]^d$;
the right side becomes $f'_\alpha gv$.
Applying $\phi$ proves well-definedness, and the coefficients
can be prescribed independently, giving surjectivity.
Thus~\eqref{eq:laurentsize} on the sum of the spans
gives
\[
 q^d\big(|S_1|\dim_R Rz_0+\dim_R R\phi(gv)\big)
                     \le |S_1|(q+2t)^d\delta(N).
\]
Letting $q=p^n\to\infty$ with $z$ fixed and then taking
the supremum over $z$ gives $\dim_RR\phi(gv)=0$,
contradicting faithfulness. This
proves~\eqref{eq:laurentdivision}.

\subsection{One multiplier by periodic averaging}\label{sub:generic46-3}

\sectionopening{In this subsection, we combine translates of the solutions
in~\eqref{eq:laurentdivision} to obtain a single identity with a scalar
denominator.}

Enlarge $r$ to include the support of $w$ in
$[-r,r]^d$. We first use~\eqref{eq:laurentdivision}
with $L=N$ to prove
\begin{equation}\label{eq:rankmult}
                    wxw=g^m w\qquad (x\in P,\ m\ge0)
\end{equation}
for some $x,m$. Choose a large positive multiple
$h$ of $p$ with
\[
                      2h+4r\,2^d<M=4h+1 .
\]
Call a left $R$-linear map $P\to P$ periodic if
it commutes with all translations by $M\Z^d$.
Write $B(a,t)=a+[-t,t]^d+M\Z^d$.

For a finite set $S'$ of centres and $t\ge0$ with
$2t+4r|S'|<M$, we construct a periodic $X$ and
an integer $m\ge0$ such that
\[
            g^m v-X(v)w\ \text{vanishes on all }
                         B(a,t),\quad a\in S',\ v\in N .
\]
Take $X=0,m=0$ for no centres. Remove a centre $a$
and apply induction to the other centres at radius
$t+2r$, which satisfies the required inequality.
The residual $z=g^m v-X(v)w$ lies in $N$ and vanishes
on these enlarged old boxes. Hence by
\eqref{eq:laurentdivision} there is $gz=u'w$ with
$u'$ supported in the complement $E$ of all old boxes of radius
$t+r$; this choice need not be linear in $v$.

Consider the linear map that multiplies on the right
by $w$ and retains the output on $a+[-t,t]^d$, from
inputs supported on
\[
                   E\cap(a+[-t-r,t+r]^d).
\]
Choose an inner inverse of it between these finite free left $R$-modules
(image splittings), apply it to the restriction of an arbitrary
output to the box, repeat for the translates by
$M\Z^d$, and add the resulting inputs. This defines
a periodic linear map $Y'$ into $P_E$ (with the
same finite-support convention for infinite $E$),
the sum for each output being finite.

On each target box the product $u'w$ comes from
the corresponding finite map, by the support bound
on $w$, and a correction on another translate cannot
reach this box since $2t+2r<M$. Thus $Y'(gz)w=gz$
on $B(a,t)$, and both sides
vanish on the old boxes of radius $t$ since their
inputs are supported in $E$. Replacing $m$ by $m+1$
and $X$ by
\[
          v\longmapsto gX(v)+Y'\big(g(g^mv-X(v)w)\big)
\]
proves the induction.

Use the $2^d$ centres $\{0,2h\}^d$ at radius $h$;
their boxes cover, since $[-h,h]\cup[h,3h]$
represents all $4h+1$ residues. Sum the
conjugates of $X$ by the translations over the
$M^d$ residue classes; by periodicity this is independent
of representatives, so the sum commutes with all
translations, and being left $R$-linear it is left
$P$-linear, hence right multiplication by its value
$x$ at $1$. Each conjugate satisfies the
required equation on $N$ since $N$ is translation
invariant, and $M^d=1$ in $R$.
Taking $v=w$ proves~\eqref{eq:rankmult}.

Next use~\eqref{eq:laurentdivision} with
\[
                  L=\{v:gv\in N^{(p)}a\}.
\]
Here $N^{(p)}a\supseteq gN$, so $\delta(N^{(p)}a)=\delta(N)$ and
$\cdot a$ is
injective on $N^{(p)}$; $L$ contains
$N$ and $N^{(p)}a$ and has the same $\delta$,
as multiplication by $g$ preserves it.
The division assertion at $U_p(w)a$ gives
$g U_p(w)a=uw$, and
\[
   U_p(w)a x b U_p(w)a
          =U_p(w)a x g w
          =u w x w
          =g^{m+1}U_p(w)a.
\]
Cancel the final $a$ on $N^{(p)}$ to get
\begin{equation}\label{eq:rankstrong}
             U_p(w)a x b U_p(w)=g^{m+1}U_p(w).
\end{equation}

\subsection{Passage to fields}\label{sub:generic46-4}

\sectionopening{In this subsection, we pass from~\eqref{eq:rankmult} to the
matrix identity over function fields.}

Over $K=\mathbf F_p(T_1,\ldots,T_d)$ the tensor
$R\otimes K$ is the localization of $P$ at nonzero
scalar Laurent polynomials. On $P$ the operator
$\Phi$ is $U_p$. For $w=b\Phi(w)a$ in the localization
clear the scalar denominators separately, writing
\[
    W=c_w w,\qquad A_1=c_a a,\qquad B_1=c_b b
\]
in $P$. Then $gW=B_1 U_p(W) A_1$ in $P$ for
$g=c_w^{p-1}c_a c_b$, the scalar polynomials acting injectively.
Applying~\eqref{eq:rankstrong} and substituting back gives
\[
      \Phi(w)a x b\Phi(w)
             =g^{m+1}(c_w^p c_a c_b)^{-1}\Phi(w).
\]
Rescaling $x$ gives~\eqref{eq:rankfield}, also for matrices by
the initial block argument.

Suppose $K/F$ is finite separable and the field
assertion holds over $F$. In an $F$-basis $e_i$
of $K$ denote by a bar the representation by
multiplication matrices, extended by $R$.
The $e_i^p$ are again a basis: $K=F K^p$
since $K/F K^p$ is separable and purely
inseparable, and the $F$-span of the $e_i^p$
contains $K^p$ and is closed under products by
the basis multiplication formulas. Let $C$ have
columns the new basis in the old one. Applying
$p$-power to the expansions of products gives
\[
          \overline{\Phi_K(w)}
                     =C\,\Phi_F(\bar w)\, C^{-1}.
\]
For a single $w$ apply the matrix assertion over
$F$ to $\bar w$ with multipliers $\bar b C$ and
$C^{-1}\bar a$. Conjugating the result by $C$
gives~\eqref{eq:rankfield} on the barred entries,
with $x$ in $R\otimes\operatorname{End}_F K$.

For the descent adjoin the finitely many
separable generators one at a time. In a simple step
take the separability element $\sum_i u_i\otimes v_i$
of $K/F$ as in Section~\ref{sec:rankeval}, by the
Chinese remainder idempotent for the generator.
Use
\[
        \operatorname{End}_F K\longrightarrow K,\qquad
              T\longmapsto\sum_i T(u_i)v_i .
\]
Its restriction to multiplication operators is the
identity, since $\sum_i u_iv_i=1$, and $K$-linear
on the target side, and on the source side by
$\sum_i t u_i\otimes v_i=\sum_i u_i\otimes v_i t$.
Tensoring by $R$ gives an $(R\otimes K)$-bimodule
retraction; applying it to the equation with the barred
entries, where the unknown occurs once between
known factors, proves~\eqref{eq:rankfield}
over $K$, also for matrices by the block argument.

Finally for arbitrary $K$ place the finitely many
coefficients of the given equation in a subfield
$K_0$ finitely generated over $\mathbf F_p$, where the
equation holds by injectivity on tensors.
If $\operatorname{trdeg}K_0=d$, then
$[K_0:K_0^p]=p^d$. Indeed for a purely transcendental field $F_0$ on a transcendence
basis the monomials with all exponents
$<p$ are a basis over $F_0^p$, by clearing
denominators and grouping exponents.

Compare
$[K_0:F_0^p]$ through $F_0$ and through $K_0^p$,
using $[K_0:F_0]=[K_0^p:F_0^p]$.
Starting at $K_0^p$ adjoin successively $y_i\in K_0$
outside the current field until $K_0$ is reached.
Each adjunction has degree $p$, since $y_i^p$ lies in
the field and no lower positive power of $y_i$
does: a proper monic factor of
$T^p-y_i^p$ would be $(T-y_i)^j$, $0<j<p$,
with coefficient $-jy_i$. Thus there are $d$ such
elements, and the monomials in them with all exponents
$<p$ form a basis over $K_0^p$.

They are algebraically independent over $\mathbf F_p$:
otherwise decompose a polynomial relation of least
total degree into these monomials times $p$-th
powers of polynomials; independence over $K_0^p$
makes each nonzero coefficient polynomial give
a relation of lower degree. Now $K_0$ is finite
over $F=\mathbf F_p(y_1,\ldots,y_d)$ and
$K_0=F K_0^p$, so $K_0=F K_0^{p^n}$ for all $n$.
For large $n$ the $p^n$-th powers of the field
generators are separable over $F$, by removing
powers of $p$ from the exponents in each irreducible
polynomial until it has nonzero derivative.
So $K_0/F$ is finite separable, and the preceding
two steps give~\eqref{eq:rankfield} over $K_0$,
hence over $K$.

\subsection{Descent to the local ring}\label{sub:generic46-5}

\sectionopening{In this subsection, we remove the denominators
in~\eqref{eq:rankfield} at the given smooth point.}

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:rankmatrix}]
Write $W=\Phi(w)$ and apply~\eqref{eq:rankfield}
over $\operatorname{Frac}O$, obtaining $x_0$ there.
For $t\in O$ and $z$ a matrix over $R\otimes O$ of
the size of $x_0$, one has
\begin{equation}\label{eq:localden}
          wzw=tw\quad\Longleftrightarrow\quad
                            W a z b W=t W .
\end{equation}
For $\Rightarrow$ multiply $wzw=tw$ on the left
by $W a x_0$ and on the right by $x_0 b W$, using
$W a x_0 b W=W$ and $w=b W a$; the
equality holds over $O$ since the tensors inject
into those over the field. For $\Leftarrow$ multiply
by $b$ and $a$ on the outside.

The $t$ for which such a $z$ exists form an ideal
$I\subset O$ by linearity and centrality, and $I\ne0$ by clearing
the denominators in $x_0$. By Section~\ref{sec:rankeval}
$F_*O$ is finite free. For a basis $u_\alpha$
let $\kappa_\alpha$ be the additive coordinate maps,
so that
\[
       t=\sum_\alpha u_\alpha\kappa_\alpha(t)^p,\qquad
         \kappa_\alpha(h^pt)=h\kappa_\alpha(t).
\]

For $t\in I$ apply $1_R\otimes\kappa_\alpha$ entry
by entry to the second equality in~\eqref{eq:localden}.
The outer factors come out as $w$, preserving the
order in $R$, giving
\[
            w(1_R\otimes\kappa_\alpha)(azb)w
                                       =\kappa_\alpha(t)w.
\]
Hence $\kappa_\alpha(I)\subseteq I$, and
the expansion in the basis gives $I\subseteq I^p
\subseteq I^2\subseteq I$. If $I\subseteq\mathfrak m$
then $I=\mathfrak m I$, so $I=0$ by Nakayama, a contradiction.
Thus $1\in I$.
\end{proof}

\subsection{The product in the other order}\label{sub:generic46-6}

\sectionopening{In this subsection, we use Lemma~\ref{lem:rankmatrix} to
factor a scalar section near a prescribed point of $Y$.}

We return to the data of Section~\ref{sec:rankeval},
with the algebra $C^+$ of~\eqref{eq:gradedchart},
and write $\otimes_k$ explicitly for scalar extension
from $k$.

\begin{theorem}\label{th:rankfactor}
Given $R,\varrho$ as above, for every scheme point
$x\in Y$ there are a scalar form $s\in C^+$ nonzero
at $x$, a degree $g_1\in G'$ and finite lists
\[
          F_i\in\mathcal A_Z(g_1;A),\qquad
          H_i\in\mathcal A_Z(\deg s-g_1;A)
\]
such that
\begin{equation}\label{eq:orderedfactor}
 \operatorname{sh}_\gamma F_i=\varrho(\gamma)F_i,\qquad
 \operatorname{sh}_\gamma H_i=H_i\varrho(\gamma)^{-1},
 \qquad
                       \sum_i F_i H_i=s\,1_A .
\end{equation}
The same choices work by coefficient change for
every unital map $R\to\Lambda$ to a $k$-algebra
with central scalars. One can choose the list $H_i$
before $x$ and the targets, with left ideal of values
equal to the full algebra at every closed sheet
over $Y$.
\end{theorem}

\begin{proof}
We first establish propagation from one zero full germ.
The space $Y$ is nonempty by the constant paths,
and connected, since the scalar formal functions
on it are $k$ by Theorem~\ref{th:restriction} and
Proposition~\ref{prop:formalcount}, whereas an open and
closed decomposition would give a compatible nontrivial
idempotent at all levels.

Let $D_0$ be a reduced irreducible component of $Y$.
Take an affine open of $U$ meeting $D_0$ with
coordinate ring $B$ and ideal $J$ of this part
of $D_0$. Its $J$-adic completion $\widetilde B$
is Noetherian and every maximal ideal comes from
a closed point of this part of $D_0$. Indeed
$J\widetilde B$ lies in the Jacobson radical by
the geometric series and $\widetilde B/J\widetilde B
=B/J$.

The maximal local completions are the
original smooth maximal completions, by reduction
modulo all powers as in the proof of
Theorem~\ref{th:formallift}. Each maximal localization
is a domain by faithful flatness of local completion.
Thus $\widetilde B$ is reduced with finitely many disjoint irreducible
components, and has no nontrivial
idempotent since $B/J$ is a domain and $J\widetilde B$
is in the Jacobson radical. Hence
$\widetilde B$ is a domain and injects into the full
completion at every such maximal ideal.

A locally constant system restricts to the constant
one along $D_0$ by continuation from its generic
point. Hence in an affine trivialization of a line bundle, a formal
section with these coefficients vanishing in one
full germ vanishes along this entire affine
part of $D_0$: apply each $k$-linear functional on
the fibre, use the injection just proved, and
detect zero at each finite order in the algebraic
tensor. Any two such charts meeting $D_0$ have
a common closed point on $D_0$, so vanishing
propagates along the component. At a closed point
of intersection with another component, restriction
to either component preserves the full germ, by
reduction modulo powers of the maximal ideal.

Connectedness and closed gluing from
Section~\ref{sec:sheets} give vanishing along all of
$Y$ (the gluing argument applies in each trivialization, hence
to these systems). Here
vanishing is required at every order of one germ.

For $R=0$ use the scalar form one with zero sections.
Otherwise choose $m$ sufficiently large as in
Theorem~\ref{th:rankeval} and fix the two generating
lists there, before $x$. We may take $x$ closed,
since nonvanishing at a closed specialization implies
nonvanishing at the original point. Choose the local
trivializations used in~\eqref{eq:rankperiod}, keeping
the original lists. Instead of
including entries of value one, choose a constant
covector $P$ and a constant column $Q'$ over $A$ with
$PG$ and $DQ'$ of value one, by
surjectivity; the equations~\eqref{eq:rankperiod}
use only generation of the two modules.

By Lemma~\ref{lem:rankmatrix} take $X_1$ over the
uncompleted local coefficient ring with $w X_1 w=w$.
In the ring of full local series this gives
\[
                  (PG)(D X_1 G-1)(DQ')=0 .
\]
The two end factors are units there by the finite
geometric series at each order, so
\begin{equation}\label{eq:cancelrank}
                             D X_1 G=1
\end{equation}
in the full germ. Regard the entries of $X_1$ as
rational sections of $\mathcal H^{-2m}$ with finitely
many coefficients in $R$, regular at $x$.

For each
scalar section the functions multiplying it into a
regular section form a coherent ideal, $(v):u$ in a
local trivialization for the expression $u/v$, independent of the trivialization.
The intersection of
these finitely many ideals is the unit
ideal near $x$. Twist by $\mathcal H^N$ with $N>2m$
so large that the twisted ideal is generated, again
by \cite[Lemma 16.1(2), tag 0B5T, p.~42]{COH},
and take a section $s_0$ of it nonzero at $x$.

The entries $U_{ji}$ of $s_0X_1$ are now global
sections of $\mathcal H^{N-2m}$ with constant
coefficients in $A$. The difference
\[
                  \sum_{j,i} D_j U_{ji} G_i-s_0\,1_A
\]
belongs to the system with conjugation transitions.
Its full germ is zero by~\eqref{eq:cancelrank}, so
it vanishes along $Y$ by propagation.
Use~\eqref{eq:gradedden} on $s_0$ to get scalar forms
$t,s$ with $t(x)\ne0$ and $t s_0=s$ on the completion,
where $\deg s=\deg t+Nh^+$. Put
\[
               F_i=t\sum_j D_j U_{ji},\qquad H_i=G_i,
                           \qquad g_1=\deg t+(N-m)h^+ .
\]
These satisfy~\eqref{eq:orderedfactor} on the sheets
over $Y$ with the displayed multiplication order.
Theorem~\ref{th:restriction} extends the sections
and the equations to the sheets over $Z$.

For every unital map $f:R\to\Lambda$ as in the
statement, $r\otimes z\mapsto f(r)z$ defines a
$k$-algebra map $A\to\Lambda$. Apply it at every
finite order; this preserves the identities and,
applied to expressions for $1$,
the pointwise left ideal condition. No rank
assumption on $\Lambda$ and no surjectivity of
base change on the full spaces of sections is needed.
\end{proof}

In~\eqref{eq:orderedfactor} the nonvanishing point
lies in $Y$; the equations hold on $Z$, but no
nonvanishing is asserted at a prescribed point
of $Z\setminus Y$, and $F_i,H_i$ are not interchanged.

\section{An inverse from finite jets on all sheets}
\label{sec:rankinverse}

\sectionopening{In this section, we construct the inverse needed in
Theorem~\ref{th:coloursymbol} with a scalar factor independent of the
coefficient algebra.}

We need one scalar denominator for operations
with several coefficient algebras, obtained from
a Frobenius matrix construction and an
interpolation proof of the inverse, with a rank estimate
valid for all actions of the coefficients and
all later scalar embeddings.

\subsection{Matrix coefficients and products}\label{sub:generic47-1}

\sectionopening{In this subsection, we show that the rank bounds
defining~\eqref{eq:quotmat} are compatible with changes of coefficients and
that sections commute with products.}

Let $B_0$ be any unital $\mathbf F_p$-algebra and
$B=B_0\otimes_{\mathbf F_p} k$. In an abelian
category with a finite nonnegative real-valued
additive length $\ell$, put
$\operatorname{rk}T=\ell(\operatorname{im}T)$ for
a morphism $T$. For a rectangular matrix $M$ over
$B$ say that $r\ge0$ bounds its rank if
\[
                   \operatorname{rk}M_W\le r\ell(W)
\]
for every unital action of $B$ on an object $W$ in
every such category, with $M_W$ the block map between
the indicated finite sums (only a
ring action is required).

Either matrix dimension is a bound.
Bounds add for sums, by factoring through the
sum of the images, and persist on multiplication
on either side by any compatible matrix and on
passage through a unital ring homomorphism on entries,
since an image of a composite is a quotient of a
subobject of either image and an action pulls back
along a homomorphism. If $CA=1_m$ for matrices with
$A$ of size $n\times m$ and $n\ge m$, the complementary
projector
$1_n-AC$ has bound $n-m$ by this splitting.

For $j=1,2,\ldots$ put $e=j!$, $q=p^e$ and
$D_e=q^l$. Form the $k$-algebra and diagonal map
\begin{equation}\label{eq:quotmat}
  \mathcal M(B)=
    \left(\prod_j M_{D_e}(B)\right)\Big/
         \{\text{sequences with rank bounds }o(D_e)\},
        \qquad \jmath_B:B\longrightarrow\mathcal M(B).
\end{equation}
By the rules above the denominator is a
two-sided ideal and $\mathcal M$ is functorial in $B_0$;
$\jmath_B$ is the class of the constant diagonal matrices.

\begin{lemma}\label{lem:sectionproducts}
For $D=Y$ or $Z$, any line $L$ on $X$ and any
family of $k$-spaces $V_i$ the natural map
\[
          \mathcal A_D\left(L;\prod_i V_i\right)
                          \longrightarrow
                      \prod_i\mathcal A_D(L;V_i)
\]
is an isomorphism. An equality of sections can be
tested on all maximal-ideal jets at all closed
sheets. Multiplication by a nonzero global scalar
section of any line on $X$ is injective on these
full systems.
\end{lemma}

\begin{proof}
On an irreducible component choose the continuation
of one sheet from its generic point. At each finite
order along the component the scalar section space
is finite dimensional by properness, and tensor
with a constant space computes sections by a finite
affine equalizer; tensoring this finite-dimensional
space commutes with arbitrary products. Passing to
inverse limits, for each continued sheet the
given family assembles along its component.
On a part of an intersection where the sheets
agree the sections so obtained agree, since the
projections detect equality of tensors
(on an affine trivialization write a tensor with
coefficients in a product using finitely many
independent scalar vectors). The closed gluing of
Section~\ref{sec:sheets} on each such open set proves
the assertion. This uses properness on the continued components, not
commutation of tensor with products on
an arbitrary affine open.

For the jet criterion apply scalar functionals and work
at a fixed finite order of the thickening. An element
vanishing in every jet at a closed point vanishes
in the stalk there by injectivity into the local
completion; a nonzero scalar section on an affine
sheet has a nonzero stalk at some closed
point by finite generation; and the functionals separate
the finite tensors. Finally $X$ is integral and smooth
along $D$, so a nonzero scalar section has nonzero
image in each full local series domain; cancel
there after applying each functional and use the
jet criterion.
\end{proof}

\subsection{A common denominator for the Frobenius trivializations}\label{sub:generic47-2}

\sectionopening{In this subsection, we choose a common denominator for the
iterates of Frobenius and use it to prove Theorem~\ref{th:jetinverse}.}

Choose a constant path $x_0\in Y$ and put
$E_e=F^e_*\OO_X$, for $e\ge0$. This coherent sheaf
is torsion free since $X$ is integral, and locally
free of rank $D_e=p^{el}$ at $x_0$ by the argument
of Section~\ref{sec:rankeval} with $q=p^e$.
There is a scalar form $t$ of positive diagonal
degree nonvanishing at $x_0$ such that $E_1$ is
free on its nonvanishing open: in a chart
of~\eqref{eq:gradedchart} about $x_0$ take a principal
open in the free locus and multiply its defining function
by a high power of the chart coordinate to
make a form vanishing off the chart.

Write $H$ for the line bundle of $t$. Clear the denominators of
the trivialization and its inverse by the same $t^u$, $u\ge1$, obtaining
\[
    B_1:(H^{-u})^{\oplus D_1}\to E_1,\qquad
    R_1:E_1\to(H^u)^{\oplus D_1}
\]
whose compositions in both orders equal scalar
multiplication by $t^{2u}$, with the appropriate
line twists. To clear, work in the two coherent
Hom sheaves on a finite affine cover trivializing
$H$, localize at $t$ and clear a power on each
open; the extensions agree on
the intersections by torsion freeness, which also gives the identities.
Put $J=H^{2u}$ and $s=t^{2u}$. For every $e\ge0$
we claim there are maps
\begin{equation}\label{eq:rankframes}
     B'_e:(J^{-1})^{\oplus D_e}\longrightarrow E_e,
     \qquad R'_e:E_e\longrightarrow J^{\oplus D_e},
      \qquad R'_e B'_e=B'_e R'_e=s^2\,1 ,
\end{equation}
again reading compositions with twists. For $e=0$
take multiplication by $s$ in each direction.

For $e+1$ start with $D_e$ copies of $B_1$ twisted
by $H^{-u}$, then use
\[
     (F_*H^{-pu})^{\oplus D_e}
       \xrightarrow{\,F_*t^{pu-2u}\,}
     (F_*H^{-2u})^{\oplus D_e}
       \xrightarrow{\,F_*B'_e\,} E_{e+1}.
\]
In the reverse direction apply $F_*R'_e$, the
same power $t^{pu-2u}$ inside the pushforward
and copies of $R_1$ twisted by $H^u$, using
$E_1\otimes H^a=F_*H^{pa}$ (transition functions). On the free side the middle
composition contributes the inside exponent
$2(pu-2u)+4u=2pu$, giving $2u$ outside. The remaining
pair gives another $2u$. On the $E_{e+1}$ side the
inside exponent is $2pu+2(pu-2u)+4u=4pu$, again
giving $4u$ outside. This proves~\eqref{eq:rankframes}
also for $p=2$.

Let $L=\mathcal L_g$ be generated by its sections
and take a scalar section $a$ of $L$ nonzero at $x_0$
(in our applications a coordinate monomial).
Write
\[
                        P=L\otimes J^2,\qquad b=a s^2 .
\]
Thus $b(x_0)\ne0$. For a section
$f\in\mathcal A_Y(L;B)$ define
\begin{equation}\label{eq:dilrank}
  D_e(f)=R'_e\,m(a^{q-1}f)\, B'_e,\qquad
  D(f)=[(D_e(f))_j]\in\mathcal A_Y(P;\mathcal M(B)),
  \qquad e=j!,\quad q=p^e .
\end{equation}
Here $m$ is left multiplication inside the pushforward
with $F^e_* L^q=E_e\otimes L$. In the tensor description
$B_0\otimes_{\mathbf F_p}\OO_X=B\otimes_k\OO_X$
all scalar operations fix $B_0$, so
the entries are in the line $P$.

These operations are continuous on the completion:
for an ideal $I$ locally generated by $h$ elements,
$I^{qhn}\subseteq (I^n)^{[q]}$ ($h,n\ge1$),
the right side being generated by the $q$-th
powers of elements of $I^n$, since in a monomial of
degree $qhn$ some generator occurs
$\ge qn$ times; so an inside factor in $(I^n)^{[q]}$
gives an outside factor in $I^n$ after
extraction, also for maximal-ideal jets.
At each $e$ this gives a matrix of sections on the
sheets; assemble the sequence by
Lemma~\ref{lem:sectionproducts} and apply the
quotient map on the coefficients. The jet order needed
may vary with the term of the sequence.

The operation $D_e$ is additive and
$\lambda\mapsto\lambda^{1/q}$-semilinear on the scalar factor of $B$
(extracting $\lambda$ from inside
the pushforward gives $\lambda^{1/q}$ outside).
Each $\lambda\in k$ satisfies $\lambda^{1/q}=\lambda$
for $j\gg0$, since $[\mathbf F_p(\lambda):\mathbf F_p]$ divides $j!$
eventually, so $D$ is
$k$-linear. Likewise for fixed $v,v'\in B$,
\[
          D(vfv')=\jmath_B(v)D(f)\jmath_B(v').
\]
Indeed each of the two elements uses only finitely
many scalars and the order in $B_0$ is preserved.
Finitely supported sequences of matrices vanish
in~\eqref{eq:quotmat}. The operation commutes with
sheet shifts and with homomorphisms of $B_0$.

\begin{theorem}\label{th:jetinverse}
If $f$ has a unit value in $B$ on every closed sheet
over $Y$, there is a section
$N(f)\in\mathcal A_Y(P;\mathcal M(B))$ with
\begin{equation}\label{eq:twosidedjet}
                 D(f)N(f)=N(f)D(f)=b^2\,1 .
\end{equation}
The section $N(f)$ is unique. Both factors and the
identities extend to all sheets over $Z$.
\end{theorem}

\begin{proof}
At a closed sheet $x$, invert $f$ in full jets in
the inverse line, by the geometric series after
taking out the unit constant term. Denote this
inverse by $f_x^{-1}$. For a local solution take
\[
             N^*_{e,x}=R'_e\,m(a^{q+1} f_x^{-1})\,B'_e .
\]
In both orders the product with $D_e(f)$ in the
jets at $x$ is $b^2\,1$: the middle composition
gives $s^2$, the inner factor $a^{2q}$ contributes $a^2$
after Frobenius direct image, and the remaining
composition gives another $s^2$. These are only full
germs; the global section is obtained by
approximating them in the rank bounds.

Enumerate the closed sheets; they are countable since $k$ is
countable, $Y$ is of finite type, and $\Gamma$
is discrete in a second countable
group. At index $j$ take the first at most $j$
sheets in this enumeration as a set $T$, exhausting
a finite list if shorter. Set $n=q(l+1)j$. Use
compatible scalar trivializations at these points and let
$V_n$ be the direct sum over $T$ of the scalar
spaces of jets modulo the $n$-th powers of the
maximal ideals. For $0\le i\le q$ let $U_i$ be
the image of
\[
         \mathcal A_Y(J^q\otimes L^i;k)
                                      \longrightarrow V_n,
                   \qquad m_i=\dim_k U_i .
\]

For coefficients $B$ the image is exactly
$U_i\otimes_k B$. Apply scalar functionals for
the inclusion, and lift a scalar basis for the
converse. Multiplication by a section of $L$
nonvanishing at the finitely many points makes
$m_i$ nondecreasing. Such a section exists by
generation and infinitude of $k$, by avoiding
finitely many proper linear subspaces.

Since $\dim_kV_n\le|T|n^l$ (monomials of total degree
$<n$ in $l$ parameters), telescoping gives $0\le i<q$
with
\[
                  m_{i+1}-m_i\le |T|n^l/q .
\]
Left multiplication by the jets of $f$ induces a
matrix of free right $B$-modules
\[
     A:U_i\otimes_k B\longrightarrow U_{i+1}\otimes_k B .
\]
Products of sections give the inclusion into the
stated target, and multiplication depends only on
jets. A left inverse $C$ is given by left multiplication
by the jet inverses followed by projection onto
$U_i\otimes_k B$ along a scalar complement.

The columns of $B'_e$ are global scalar sections
$y_\beta$ of $J^q$, by moving $J$ inside the
pushforward. Let $Y_0$ have columns the jets of
$a^{i+1}y_\beta$ in $U_{i+1}$, viewed with scalar
coefficients in $B$. Lift each column of $C Y_0$
by the chosen scalar basis lifts of $U_i$, then
multiply by $a^{q-1-i}$. This gives sections
\[
               w_\beta\in
                  \mathcal A_Y(J^q\otimes L^{q-1};B).
\]
The error columns $f w_\beta-a^q y_\beta$ on these
jets, with all scalar jet coordinates stacked as
coordinate functionals, form a matrix with rank bound $m_{i+1}-m_i$,
since it comes from $(AC-1)Y_0$ by scalar expansion
and multiplication by $a^{q-1-i}$. Left multiplication
in these jets by $a f_x^{-1}$
is a matrix over $B$, so the same bound holds for
the columns
\begin{equation}\label{eq:inverseerrors}
                a w_\beta-a^{q+1} f_x^{-1}y_\beta .
\end{equation}
No inverse of $a$ is used at these sheets.

Apply $R'_e$ to the pushed-forward columns $a w_\beta$,
using $F^e_* (J\otimes L)^q=E_e\otimes J\otimes L$.
This gives a matrix $N_e$ of sections in line $P$.
For each $x\in T$ the difference from $N^*_{e,x}$
modulo the $j$-th power of the maximal ideal is
obtained by the same extraction on~\eqref{eq:inverseerrors},
since the maximal ideal is generated by $l$
parameters and $n\ge qlj$. In scalar jet bases each
output coordinate is obtained by applying
$1_{B_0}\otimes(\lambda\mapsto\lambda^{1/q})$
entrywise and then a scalar matrix
on the left, by inverse Frobenius
semilinearity, with the same map on each column.
Hence each output coordinate matrix of
the difference has rank bound, divided by $D_e$,
at most
\[
           \frac{|T|n^l}{qD_e}
                \le \frac{j((l+1)j)^l}{p^{j!}}\longrightarrow0 .
\]

Every closed sheet and every jet occur
for all $j\gg0$, using compatible
jet coordinates. Assembling the $N_e$ and passing to
the quotient as in~\eqref{eq:dilrank} gives
$N(f)$ with the same jets there as the
classes of the local matrices, so the local
product identities give~\eqref{eq:twosidedjet} by
Lemma~\ref{lem:sectionproducts}. If two sections
satisfy the identities, $b^2$ times their difference
vanishes by associativity; cancel by
the same lemma. Theorem~\ref{th:restriction} gives
the final extension.
\end{proof}

\section{Independent copies of the coefficient operators}
\label{sec:operatorrings}\label{part:generic8}

\sectionopening{In this section, we construct the coefficient rings used in
Section~\ref{sec:state} and establish the rank properties needed when
independent copies are adjoined.}

We relate the coefficient calculations to the
colours in Proposition~\ref{prop:colour}, obtaining
exact equations from finite tests while allowing a
later change of the action on the coefficients, via
the independent copies and operator constructions of
\textit{constantterm} \cite{CT} in a ring version.

\subsection{The ring and its finite projectives}\label{sub:generic48-1}

\sectionopening{In this subsection, we compare projective summands by length
and construct projections of prescribed rank in
Lemma~\ref{lem:operatorlength}.}

Use a regular rank ring $\mathscr R$ as in
Section~\ref{sec:rankeval}, of characteristic $p$,
with fixed normalized rank $r$. Then
$r(x+y)\le r(x)+r(y)$, since
$\operatorname{im}(x+y)\subset\operatorname{im}x+\operatorname{im}y$
and the cyclic projective dimensions of the images
are the ranks. For the last assertion, $aba=a$
implies $r(a)=r(ab)$ by the product inequalities.
Write $\mathcal P(\mathscr R)$ for the category
of finite projective right modules, with idempotent
matrices as objects (representing their images).

The arrows from $e$ to
$f$ are rectangular matrices $x=f x e$.
Section~\ref{sec:rankeval} proves this is an abelian
category with all exact sequences split. Write
$\ell$ for its additive dimension and use
$\operatorname{rk}$ for the length of an image,
including for rectangular matrices. For a matrix
$x=(x_{ij})$,
$\max_{i,j}r(x_{ij})\le\operatorname{rk}(x)\le\sum_{i,j}r(x_{ij})$,
by composing with the coordinate arrows and using
subadditivity.

Fix an uncountable set $\Xi$ and an action of
$\operatorname{Sym}(\Xi)$ by rank-preserving ring automorphisms.
A \emph{support} of $x\in\mathscr R$ is a countable
$D\subset\Xi$ such that $\sigma(x)=x$ for every
permutation $\sigma$ fixing $D$ pointwise. We assume:
\begin{enumerate}
\item The ring is complete for the distance $r(x-y)$,
and $0<r(x)<1$ for some $x$.
\item Every element has a support. For elements with
disjoint supports, $xy=yx$ and $r(xy)=r(x)r(y)$.
\item For any countable $D\subset\Xi$, a permutation
fixing $D$ pointwise and any countable list of ring
elements, one unit implements that permutation on
the list by conjugation and has a support disjoint
from $D$.
\end{enumerate}

Call such a ring an \emph{operator ring}. All central elements are fixed by all
permutations by (3). An injection $\lambda:\Xi\to\Xi$
acts on an element with support $D$ by extending
$\lambda|_D$ to a permutation, possible since
$|\Xi\setminus D|=|\Xi\setminus\lambda(D)|=|\Xi|$. This prescription
is independent of the extension and of the chosen
support, by first extending on the union of any
two proposed supports. By the same argument on finite
lists it is a unital rank-preserving homomorphism,
moving supports by $\lambda$. Hence matrix
data can be copied with mutually disjoint supports,
avoiding a prescribed countable set.

\begin{lemma}[compare \cite{Goo79}]\label{lem:operatorlength}
In $\mathcal P(\mathscr R)$, $V$ is isomorphic to a
summand of $W$ if and only if $\ell(V)\le\ell(W)$;
objects of equal length are isomorphic; and
$\{r(e):e\in\mathscr R,\ e^2=e\}=[0,1]$.
\end{lemma}
\begin{proof}
Two nonzero objects have a common nonzero summand
up to isomorphism: choose nonzero cyclic
summands with projectors $e,f$. Move $f$ by a
permutation to disjoint support, using (3) to keep
its isomorphism type. The product with $e$ is a
projector of positive rank by (2), splitting in
both.

Split off isomorphic summands in succession, at
each stage of length at least half the supremum
possible in the two remaining objects, stopping
if this supremum is zero. In each of the two
directions add the successive isomorphisms, extended
by zero on the respective complements. These sums
are Cauchy since the lengths removed are summable.
Matrix spaces in fixed sizes are complete by the
entry bounds above, and products are continuous
by the product inequalities. Thus the two limits
are mutual inverses on the images of their products,
as follows by passing the two identities $xyx=x$
and $yxy=y$ to the limit. Those products are
projections dominating every earlier partial
projection, since this holds for the partial sums
from that stage onwards.

If both final complements were nonzero, they
would have a common summand of positive length,
available at every stage, contradicting the choice
and summability. This
proves both comparison assertions by additivity
and faithfulness.

Choose a projector of rank $t\in(0,1)$, taking
$ab$ with $aba=a$ if necessary.
Use $n$ disjointly supported copies. The products
choosing each copy or its complement are orthogonal
projectors adding to one. Each rank is bounded by
$\max(t,1-t)^n$ by (2), since finite unions of the
supports support the corresponding products. Partial
sums approximate any desired rank from below with
arbitrarily small error. For an exact rank start
with zero and at each step fill at least half the
remaining deficit without exceeding it, using one
such approximation and comparison inside the current
complement. The sum converges to the required
projector by completeness and continuity of rank.
\end{proof}

In particular, for every $n$ there is a full set of
matrix units of size $n$: split $1$ into $n$ summands
of length $1/n$ by comparison and use isomorphisms
with the first one. Move all the matrix units off
any prescribed countable set. One can choose finitely
or countably many such systems with pairwise disjoint
supports.

A unital rank-preserving embedding induces an exact
length-preserving functor on the finite projectives,
by applying it to matrices. All split identities
persist and the lengths of cyclic summands persist,
proving the assertion also for all matrix ranks. An
equivariant such embedding into another
operator ring is called an \emph{extension}.

For $c\ge0$ there is an exact functor scaling lengths
by $c$. First take $c\in[0,1]$. Choose a projector
$e$ of rank $c$ and copy by an injection missing
its support. Restrict each copy to the $e$-part
in every coordinate. This is well-defined by
commutation and respects all split identities.
A cyclic summand of projector $f$ now has length
$r(e)r(f)$ by independence, proving the assertion.
For general $c$ take $a$ copies at scale $c/a$, where
$a\in\Z$, $a\ge\max(1,c)$. All these
functors preserve the action of central scalars.

For $W$ of positive length $m$, scaling by $1/m$
and identifying the image of $W$ with the unit
object by Lemma~\ref{lem:operatorlength} gives
\begin{equation}\label{eq:opnormalize}
 \xi_W:\operatorname{End}(W)\longrightarrow\mathscr R,
          \qquad r(\xi_W(x))=\operatorname{rk}(x)/m .
\end{equation}
For $\prod_i\operatorname{End}(W_i)$ (finite), with
$W_i\neq0$ and weights $\lambda_i\ge0$, $\sum_i\lambda_i=1$,
scale each by $\lambda_i/\ell(W_i)$ and take
the direct sum. This gives a unital representation
in $\mathscr R$ realizing the weighted average of
normalized ranks, including when some weights vanish.

\subsection{Rank limits}\label{sub:generic48-2}

\sectionopening{In this subsection, we show that the permutation actions and
the independence conditions needed in Section~\ref{sec:state} persist under
the indicated rank quotients.}

For an ultrafilter $\mathcal U$ on a
set $I$ and normalized regular rank rings $R_i$
write
\begin{equation}\label{eq:ringultra}
     \prod_{\mathcal U}^{r} R_i
        =\big(\prod_i R_i\big)/
                     \{x:\lim_{\mathcal U} r_i(x_i)=0\}.
\end{equation}
The quotient is a regular rank ring with rank the
ultralimit. Indeed the inequalities show that the
denominator is an ideal and the rank well-defined,
and partial inverses may be taken componentwise.
To check orthogonal additivity take representatives
$u,v$ of orthogonal idempotents.

At each index
suppress subscripts and take the common kernel of
\[
                 u^2-u,\quad v^2-v,\quad uv,\quad vu
\]
on the unit object. Its colength is bounded by the
sum of the four ranks, tending to zero. It is
invariant under $u,v$ since on each vector there
the four identities imply the same identities on
its images. Thus the restrictions are orthogonal
projectors, and restricting $u,v,u+v$ changes each
rank by at most this colength. Passing to the limit
proves additivity. The same argument works if the
ranks on the factors are seminorms obtained by
representations as above, by first mapping into
the rings with faithful rank.

In each fixed matrix size the rank in the quotient
is the ultralimit of the ranks. Split the image
at each index and decompose it into as many cyclic
summands as there are first indices, allowing zeros, by
first-coordinate projection as in
Section~\ref{sec:rankeval}. The decompositions,
isomorphisms and splittings are matrices of fixed
sizes and their identities pass to the quotient.
The length is thus the sum of the ultralimits of
the scalar projector ranks.

If the factors are complete then the quotient is
complete. From a Cauchy sequence take a subsequence
with successive distances less than $2^{-n}$ at
step $n$. After choosing a representative of one
term, change the next representative to equal it
off the large set where the distance is less than
$2^{-n}$. Take the componentwise limits of the
resulting representatives. The uniform summable
bound proves convergence in the quotient.

Another
case we use is a free ultrafilter on $\N$ with
arbitrary factors. In this case take the successive
distance bounds as above, and at index $i$ take
the term of greatest index at most $i$ through which
all the successive inequalities hold there, starting
at one. The selected indices tend to infinity along
the ultrafilter by the finite intersection property.
The telescoping bound proves convergence without
taking a limit in any factor.

\begin{prop}\label{prop:oplimit}
For every field $K$ of characteristic $p$ there is
an operator ring with $K$ in its centre.
The rank quotient of
copies of an operator ring over a countable index
set, with the diagonal permutation action, is an
extension by the constant embedding. For an arbitrary
index set there is an extension also containing a
unital rank-preserving copy of the full rank quotient,
with the two embeddings agreeing on central constants.
\end{prop}
\begin{proof}
For existence, following von Neumann \cite{vN36}, \cite{vN60}, take the
algebraic tensor product of copies of $M_2(K)$
indexed by $\Xi$, meaning the union of its finite
tensor products with unit insertions.

The ordinary
normalized ranks agree on inclusions, and this is
a regular rank ring by finite matrix calculations.
Take the quotient~\eqref{eq:ringultra} of a sequence
of copies by a free ultrafilter on $\N$. It is
complete by the preceding paragraph, contains $K$
centrally and has rank $1/2$ projectors.

Permute the tensor indices on representatives.
Each element is supported on a countable union of
finite sets of indices. For two such unions disjoint,
commutation and multiplication of ranks follow at
each stage from tensor products of ordinary matrices
and then by passage to the limit. These conclusions
hold also for any two disjoint supports in the
definition: fixing the first declared support
pointwise, move its extra indices away from the
second declared support. Then fixing the second
declared support pointwise, move its extra indices
away from the entire first union. This changes
neither element and gives representatives with
disjoint sets of indices.

For a permutation fixing $D$ pointwise and a countable
list, at index $n$ take its restriction to the finite
union of the indices of the first $n$ representatives
there. Extend this finite partial bijection to a
finite permutation fixing $D$, by closing the finite
chains in the union of its source and image.
Permuting those tensor factors is implemented by
a permutation matrix on their tensor product of
two-dimensional spaces, using only indices outside
$D$. The sequence of these units gives (3), since
each listed element has the desired image for all
large $n$.

For an operator ring and countably many factors
in the rank quotient, take unions of the supports
of the representatives and use the same argument
about disjoint declared supports. Apply (3)
componentwise, taking the union of the supports
of the implementing units. The remaining properties
and the constant embedding follow from the rank
quotient calculation.

For arbitrary $I$ identify the indices of the original
ring with $\Xi\times\Xi$ by a bijection. In the
full rank quotient retain those classes having
representatives supported in $D_0\times\Xi$ for a
single countable $D_0\subset\Xi$ depending on the
family; the support of each component is countable.
The new permutations act on the first coordinate
alone. This is a subring since finite unions suffice. Completeness follows
from the same successive representative construction,
using a countable union of the first-coordinate
sets and, in each component, a countable union of
the supports of the representatives. The latter union
supports the limit by continuity.

For regularity take inner inverses componentwise.
Permute the extra indices of each inverse into one
new first-coordinate block outside $D_0$, keeping
the input support fixed; this preserves the equation
and gives a family of the required kind. The previous
argument for disjoint supports now works on the
first-coordinate sets.

For (3), let $\pi$ fix a countable $D$ pointwise.
Take one countable $D_0$ working for the whole
list. In component $i$ let $U_i\subset D_0\times\Xi$
be a countable support of all the inputs. Implement
$\pi\times 1$ on that list by a unit with support
disjoint from $U_i\cap(D\times\Xi)$, using (3) for
the original ring. Fix the input and output supports
$U_i\cup(\pi\times 1)U_i$ pointwise and move any
other indices of the unit into a single common
first-coordinate block outside $D_0\cup\pi D_0\cup D$.
This is possible by extending a bijection between
countable subsets of the remaining uncountable set. Within
the fixed supports the points of $D\times\Xi$
were already avoided since $\pi$ fixes $D$.
Thus the new unit still works and the first-coordinate
support of the resulting family is countable and
disjoint from $D$.

Finally choose $i_0\in\Xi$. The injection
$i\mapsto(i,i_0)$ on constants gives the equivariant
embedding. The injection $i\mapsto(i_0,i)$ on arbitrary
families places the entire quotient in the subring,
preserving the ranks. Both maps agree on central
constants, which are permutation invariant. In
particular the intermediate rank condition holds.
\end{proof}

\section{From finite tests to the colour operators}
\label{sec:state}

\sectionopening{In this section, we use the rank quotients of
Section~\ref{sec:operatorrings} to pass from approximate relations on finite
sets to a covariant family of projections.}

Use the action on the probability space $(\Omega,\mu)$
of Section~\ref{sec:colours} and abbreviate
$T_\gamma\omega$ to $\gamma\omega$; the argument
applies to any measure-preserving Borel action of a
countable group on a second countable Borel
probability space. A colour is a Borel set $A$, with
indicator $\chi_A\in\{0,1\}$, also in characteristic
$p$. The following finite hypothesis is needed for
one operator ring only, before all later rings in
which the equations are used.

\begin{hyp}[Finite tests]\label{hyp:statetests}
Let $\mathscr R$ be an operator ring. For every
finite $T\subset\Gamma$ with $1\in T$, every finite
list of colours and every $\epsilon>0$, require:
\begin{enumerate}
\item Take a finite product $P$ of endomorphism rings
of nonzero objects in $\mathcal P(\mathscr R)$,
with a weighted average $r_0$, with weights $\ge0$
of sum $1$, of the ranks divided by the respective
object lengths. Take objects $V,W$ in
this category with $m=\ell(W)>0$, a unital
homomorphism $\Phi:P\to\operatorname{End}(V)$
and a finite-valued Borel family $b_\omega:W\to V$
such that
\begin{equation}\label{eq:statelower}
        r_0(x)\le \frac1m\int_\Omega
           \operatorname{rk}(\Phi(x)b_\omega)\,d\mu(\omega)
                                       +\epsilon\qquad(x\in P).
\end{equation}
\item There are elements $x_A,r_\gamma\in P$ for
the two lists, $r_1=1$, and finite-valued Borel
$d_\gamma:\Omega\to\operatorname{End}(W)$ such that
each of the following families $f_\omega:W\to V$
satisfies~\eqref{eq:statesmall} below.

\begin{equation}\label{eq:statetests}
 \begin{aligned}
     &\Phi(x_A)b_\omega-\chi_A(\omega)b_\omega,
                                     &&A\text{ listed},\\
     &\Phi(r_{\gamma\eta}-r_\gamma r_\eta)b_\omega,
                                     &&\gamma,\eta,\gamma\eta\in T,\\
     &\Phi(r_\gamma)b_\omega-b_{\gamma\omega}d_\gamma(\omega),
                                     &&\gamma\in T .
 \end{aligned}
\end{equation}
The requirement for each family is
\begin{equation}\label{eq:statesmall}
  \exists z\in P,\qquad
     r_0(1-z)\le\epsilon,\qquad
        \frac1m\int_\Omega\operatorname{rk}(\Phi(z)f_\omega)
                                        \,d\mu(\omega)\le\epsilon .
\end{equation}
The multiplier $z$ may depend on the family.
\end{enumerate}
\end{hyp}

A factor of $P$ may be replaced by the centralizer
of a projector, which is the product of the
endomorphism rings of the image and the kernel
(omitting a zero object). Also, if given only
subobjects $B_\omega\subset V$ of lengths at most
$m$, with finitely many values and measurable
fibres, one may take $b_\omega$ with these images
by Lemma~\ref{lem:operatorlength}. For subobjects
$U,U'$ of one object write
\[
                  \operatorname{exc}(U,U')
                            =\ell(U)-\ell(U\cap U').
\]

For the last line of~\eqref{eq:statetests} it suffices
that, for some $z$ as above,
\[
   \int_\Omega\operatorname{exc}\big(\Phi(zr_\gamma)B_\omega,
                    \Phi(z)B_{\gamma\omega}\big)\,d\mu(\omega)
                    \le\epsilon m .
\]
Project the map $\Phi(zr_\gamma)b_\omega$ onto the
second subobject and lift the projection through
$\Phi(z)b_{\gamma\omega}$ by splitting. The resulting
$d_\gamma(\omega)$ gives exactly this excess as
the error rank, by the kernel of the complementary
projection; only finitely many choices are made.

\subsection{The exact identities}\label{sub:generic49-1}

\sectionopening{In this subsection, we formulate the simultaneous identities
for group elements and Borel sets needed in Theorem~\ref{th:coloursymbol}.}

For an operator ring $\mathscr T$ and an ultrafilter
$\mathcal D$ on $I$ use the algebra
\begin{equation}\label{eq:randomquot}
 M=\left(\prod_{i\in I}
    \{\text{finite-valued Borel functions }\Omega\to\mathscr T\}\right)
    \Big/\left\{f:\lim_{\mathcal D}
            \int_\Omega r(f_i(\omega))\,d\mu(\omega)=0\right\}.
\end{equation}
Here Borel means measurable fibres; the ideal
condition follows from the rank inequalities. We have
central indicators $\chi_A$ by constant
sequences and automorphisms $m_\gamma$ induced by
$f_i(\omega)\mapsto f_i(\gamma^{-1}\omega)$, by
measure preservation. Put $F=\mathbf F_p$ and
$A_S=S\otimes_F k$ for an $F$-algebra $S$.

\begin{theorem}\label{th:statelimit}
Under Hypothesis~\ref{hyp:statetests} there are an
extension $\mathscr T$ of $\mathscr R$, a unital
regular rank subring $R\subset\mathscr T$ with
restricted rank, a homomorphism
$\Gamma\to R^\times$, $\gamma\mapsto g_\gamma$,
and elements $e_A\in R$ for every colour, with
\begin{equation}\label{eq:colourstate}
\begin{aligned}
  e_\Omega&=1,\qquad e_Ae_B=e_{A\cap B},\qquad
                     e_{A\sqcup B}=e_A+e_B,\\
  g_\gamma e_Ag_\gamma^{-1}&=e_{\gamma A},\qquad
                          r(e_A)=\mu(A).
\end{aligned}
\end{equation}
Moreover:
\begin{enumerate}
\item For a countable family of tuples
$(v_{s1},\ldots,v_{sd})$ in $A_R$ each generating
the unit left ideal there, one tuple
$u_1,\ldots,u_d\in R$ gives
$\sum_i u_i v_{si}\in A_R^\times$ for every $s$.

\item There are a choice of~\eqref{eq:randomquot},
an $F$-linear map $\alpha:R\to M$ and elements
$z_\gamma\in M$ satisfying
\begin{equation}\label{eq:randomcross}
      \alpha(xe_A)=\chi_A\alpha(x),\qquad
      \alpha(xg_\gamma^{-1})=m_\gamma(\alpha(x))z_\gamma .
\end{equation}
The $k$-linear extension
$\bar\alpha:A_R\to A_M$ carries every unit to a unit.
\end{enumerate}
\end{theorem}

\subsection{The quotient and its left multipliers}\label{sub:generic49-2}

\sectionopening{In this subsection, we identify the kernel detected by the
finite tests of Hypothesis~\ref{hyp:statetests} and deduce the covariance and
rank formulas.}

Take errors $\epsilon_n\to0$, finite increasing group
lists exhausting $\Gamma$ and increasing finite colour
lists exhausting the countable algebra generated by
a countable base. This algebra is dense in measure
among the Borel sets: its closure for
$\mu(\cdot\triangle\cdot)$ is closed under complements,
finite unions, and countable unions (by finite partial
unions and $\mu(\Omega)<\infty$). Thus for each
colour $A$ there are tested colours $A_n$ with
$\mu(A_n\triangle A)\to0$. Use nonempty lists
including $\Omega$ throughout.

Use the finite data of Hypothesis~\ref{hyp:statetests}
for these choices. For a free ultrafilter
$\mathcal U$ on $\N$ set
\[
   \Pi=\prod_n P_n,\qquad
   I_0=\{x:\lim_{\mathcal U}r_{0,n}(x_n)=0\},\qquad
   R=\Pi/I_0,\qquad
   \mathscr T=\prod_{\mathcal U}^r\mathscr R .
\]
Each $P_n$ is regular by the matrix splittings,
so $\Pi$ and $R$ are regular. Representing $P_n$
by~\eqref{eq:opnormalize} and its weighted version
gives the inclusion $R\subset\mathscr T$ with
the indicated rank by~\eqref{eq:ringultra}.
The constant embedding is the separate extension
of $\mathscr R$ into $\mathscr T$ by
Proposition~\ref{prop:oplimit}.

For every finite $S\subset I_0$ there is $z\in1+I_0$
with $zS=0$ in $\Pi$: start with $z=1$; for the next
$a\in S$ put $u=za$, choose $v$ with $uvu=u$ and
replace $z$ by $(1-uv)z$, which kills $a$ and
preserves the earlier annihilations and $z\in1+I_0$.

Write $f\sim0$ for a sequence of finite-valued
Borel families $f_{n,\omega}:W_n\to V_n$ for which
there is $z\in1+I_0$ with
\[
       \lim_{\mathcal U}\frac1{m_n}
         \int_\Omega\operatorname{rk}
              \big(\Phi_n(z_n)f_{n,\omega}\big)\,d\mu(\omega)=0 .
\]
Write $f\sim f'$ for the corresponding difference
condition. To add two relations with multipliers $z,z'$,
kill $1-z,1-z'$ on the left by a common multiplier
$w\in1+I_0$; then $w=wz=wz'$, and use subadditivity.
For multiplication on the left by $\Phi(x)$,
$x\in\Pi$, kill $x(1-z)$ on the left and use
monotonicity. Right composition by finite-valued
Borel endomorphisms of $W_n$, multiplying by indicators
and translating the argument by any fixed group
element also preserve the relation.

For the last
assertion use measure preservation. With the index
$n$ implicit on $\Phi,b$ we have
\begin{equation}\label{eq:testedkernel}
                   \Phi(x)b\sim0\quad\Longleftrightarrow\quad x\in I_0 .
\end{equation}
In the forward direction apply~\eqref{eq:statelower}
to $zx$ with the corresponding multiplier $z$ and use $[zx]=[x]$.
In the other direction annihilate $x$ exactly.
Continuity of $\Phi_n$ for $r_{0,n}$ is not used.

Take $e_A=[(x_{A_n})]$, $g_\gamma=[(r_\gamma)]$,
assigning arbitrary representatives at any missing
initial stages. Equations~\eqref{eq:statetests}
and~\eqref{eq:statesmall} give
\[
        \Phi((x_{A_n}))b\sim\chi_A b,\qquad
        \Phi(r_\gamma)b_\omega
                     \sim b_{\gamma\omega} d_\gamma(\omega),
\]
since replacing $\chi_{A_n}$ by $\chi_A$ changes the normalized integrated rank by at most
$\mu(A_n\triangle A)$.
Independence of approximants and the group law
follow from~\eqref{eq:testedkernel} and the middle
test of~\eqref{eq:statetests}. In particular
$g_1=1$ and $g_\gamma$ is a unit.

The Boolean
identities follow by applying the indicator relations
in succession or adding them. Both
$\Phi(r_\gamma (x_{A_n}))b_\omega$ and
$\Phi((x_{(\gamma A)_n}) r_\gamma)b_\omega$ are
equivalent to $\chi_A(\omega)b_{\gamma\omega}
d_\gamma(\omega)$, using the colour identity at
$\gamma\omega$ in the second case; this proves
covariance. To bound $r(e_A)$ from above, use the
multiplier $z$ for the first relation and apply
\eqref{eq:statelower} to $z(x_{A_n})$. In the limit
only the indicator part contributes, giving
$r(e_A)\le\mu(A)$. Since
$r(e_A)+r(e_{\Omega\setminus A})=1=\mu(A)+\mu(\Omega\setminus A)$
by orthogonal additivity, equality holds. This gives~\eqref{eq:colourstate}.

\subsection{A simultaneous choice over finite fields}\label{sub:generic49-3}

\sectionopening{In this subsection, we construct a single element satisfying
several approximate invertibility conditions in the proof of
Theorem~\ref{th:statelimit}.}

For a finite field $E/F$ and $y\in P_*\otimes_F E$,
where $P_*$ is a product as above with normalized
weighted rank $r_*$, write
\[
   d_E(y)=\max_{\lambda\in\Hom_F(E,F)}
                            r_*\big((1\otimes\lambda)y\big).
\]
This controls each scalar coordinate without a
basis uniform in the tests.

\begin{lemma}\label{lem:simunits}
Let $U$ be a left $P_*$-module and let a finite list
of $P_*$-linear tests
$L_s:U\to P_*\otimes_F E_s$ be given for finite
subfields $E_s\subset k$. Extend each test linearly
over $E_s$ on its own input. Suppose for each $s$
there is a $u^{(s)}\in U\otimes_F E_s$ with
$d_{E_s}(L_s(u^{(s)})-1)\le\delta_s$.
Then for every $\eta>0$ there are $u\in U$ and units
$v_s\in P_*\otimes_F E_s$ with
\[
                      d_{E_s}(L_s(u)-v_s)\le\delta_s+\eta .
\]
\end{lemma}
\begin{proof}
Expand the candidates in a common finite list
$u_1,\ldots,u_t\in U$ with coefficients $c_{si}\in E_s$,
padding by zeros.

Take $N$ with $t/N<\eta$.
In $\mathscr R$ choose $t$ mutually disjointly
supported systems of $N$-square matrix units avoiding
all presentation projectors and all entries of all
$L_s(u_i)$ in scalar bases, possible since only
countably many indices have been used. Acting
componentwise on the projective coordinates gives
commuting systems of matrix units in $P_*$ commuting
with every coefficient under consideration. The diagonal
matrix units have normalized rank $1/N$, being
isomorphic with sum $1$.

Write $S_i$ for the forward shift in the $i$-th
system, with last column zero. Take $u=\sum_i S_i u_i$.
For test $s$ replace each $S_i$ temporarily by the
companion matrix $C_{si}$ of $(X-c_{si})^N$ in
the basis $1,X,\ldots,X^{N-1}$. The sum
\[
                 Y_s=\sum_i(C_{si}-c_{si})L_s(u_i)
\]
is nilpotent: the differences $C_{si}-c_{si}$ commute
with one another and with the tested coefficients,
and $(C_{si}-c_{si})^N=0$, so every monomial of
degree $>t(N-1)$ in them vanishes.

Take $v_s=1+Y_s$, a unit. Replacing the companions
by the shifts changes each term only through the
last column of that matrix system: $(S_i-C_{si})L_s(u_i)$ has the last diagonal matrix unit
of system $i$ as right identity since this projection
commutes with $L_s(u_i)$. The same holds after
every scalar functional since this projector is
defined over $F$. Thus the total change in $d_{E_s}$ is at
most $t/N$. The other error is exactly
$L_s(u^{(s)})-1$, proving the lemma.
\end{proof}

Apply this lemma to the first assertion of
Theorem~\ref{th:statelimit}. For each tuple fix
a finite field $E_s$ containing all scalars in its
entries and in coefficients $w_{si}$ satisfying
$\sum_i w_{si}v_{si}=1$. The equality holds over
$E_s$ by injectivity of tensor extension.
Lift all entries to $\Pi\otimes_F E_s$. Evaluation
at $n$ is well-defined, since using a finite basis
identifies this tensor with the product of the
$P_n\otimes_F E_s$. The errors in the lifted
equations tend to zero along $\mathcal U$ in
$d_{E_s}$ for each fixed $s$, since there are
finitely many coefficient functionals.

At stage $n$
use the first at most $n$ tests, with $P_*=P_n$,
domain $(P_n)^d$ and $L_s(u)=\sum_i u_i v_{si,n}$
with the lifted entries. Take the lifted tuples as candidates
with errors $\delta_s$ and $\eta=1/n$, obtaining a
common tuple at this stage. Its classes $u_i\in R$ give the assertion
for every $s$, since for each fixed $s$ the
approximating units and their inverses give an
inverse pair modulo the coefficient ideal, again
by a finite field basis. Off the eventual test set
one may use the unit one for both.

\subsection{An additive operator preserving units}\label{sub:generic49-4}

\sectionopening{In this subsection, we apply Lemma~\ref{lem:simunits} to
obtain an additive map satisfying the unit condition for all finite scalar
extensions.}

We prove assertion (2) of Theorem~\ref{th:statelimit}.
For every unit $v\in A_R^\times$ fix a finite
field $E_v$ containing the scalars needed for
$v,v^{-1}$ and choose lifts $v^*,w^*$ respectively
in $\Pi\otimes_F E_v$. Use the directed set of
pairs $\tau=(D_\tau,T_\tau)$ of finite subsets of
$I_0$ and of $A_R^\times$, ordered by inclusion.
Choose an ultrafilter $\mathcal V$ containing every
tail. For each $\tau$ use $z_\tau\in1+I_0$ killing
$D_\tau$ on the left. For $v\in T_\tau$ all scalar
coefficients of
$w^*z_\tau v^*-1$ belong to $I_0$. Kill them on
the left by $w_{\tau,v}\in1+I_0$, to obtain
\begin{equation}\label{eq:killbefore}
         w_{\tau,v}w^*z_\tau v^*=w_{\tau,v}
                              \quad\text{in }\Pi\otimes_F E_v .
\end{equation}
Thus the order of the two corrections is
fixed before applying the maps $\Phi_n$.

For each $\tau,n$ take a single unknown
$h:V_n\to W_n$, a left module variable over
$P_*=\operatorname{End}(W_n)$ with rank normalized
by $m_n$. The finite tests of Lemma~\ref{lem:simunits}
are
\[
        h\longmapsto h\,\Phi_n((z_\tau v^*)_n)b_{n,\omega}
     \qquad(v\in T_\tau,\ b_{n,\omega}\text{ in its finite range}),
\]
with scalar extensions understood. Put
$M_{n,\omega}=\Phi_n((w_{\tau,v})_n)b_{n,\omega}$
for this test. Choose a partial inverse $K$ of
$M_{n,\omega}$ by the splittings and use
$K\Phi_n((w_{\tau,v}w^*)_n)$ as the candidate
over $E_v$. Its test equals the projector
$K M_{n,\omega}$ by~\eqref{eq:killbefore}.

It is defined over $F$ in the coefficient factor,
so the error in $d_{E_v}$ is
\[
             1-m_n^{-1}\operatorname{rk}(M_{n,\omega}).
\]
For fixed $\tau,v$ its integral tends to zero along
$\mathcal U$ by~\eqref{eq:statelower} applied to
$(w_{\tau,v})_n$, whose $r_{0,n}$ tends to one.
Choose a common $h_{\tau,n}$ by
Lemma~\ref{lem:simunits} with extra error $1/n$;
it is independent of $\omega$.

In~\eqref{eq:randomquot} take the ultrafilter on
pairs $(\tau,n)$ which takes the limit over $n$
along $\mathcal U$ first, then over $\tau$ along
$\mathcal V$: a set is large if its
$n$-section is $\mathcal U$-large for a
$\mathcal V$-large set of $\tau$. Write $\xi_n$
for~\eqref{eq:opnormalize} with $W_n$, followed
by the constant embedding into $\mathscr T$. Put
\begin{equation}\label{eq:randomformula}
\begin{aligned}
 \alpha([x])
   &=\left[\omega\longmapsto
      \xi_n\big(h_{\tau,n}\Phi_n((z_\tau x)_n)b_{n,\omega}\big)
                                                  \right]_{\tau,n},\\
 z_\gamma
   &=\left[\omega\longmapsto
           \xi_n\big(d_{\gamma^{-1},n}(\omega)\big)\right]_{\tau,n}.
\end{aligned}
\end{equation}
The first formula descends since for $x\in I_0$
the tail with $x\in D_\tau$ kills $x$ exactly.

It is $F$-linear, and $f\sim0$ implies
\[
  \left[\omega\longmapsto\xi_n\big(h_{\tau,n}
              \Phi_n((z_\tau)_n) f_{n,\omega}\big)\right]_{\tau,n}=0 .
\]
Indeed, for a multiplier $z$ as above take the tail
with $1-z\in D_\tau$; then $z_\tau=z_\tau z$ and the
rank bound follows
by~\eqref{eq:opnormalize} and monotonicity.

Apply this observation after multiplying the colour
and group relations by $\Phi(x)$ on the left.
For the group relation take $\gamma^{-1}$, obtaining
$b_{n,\gamma^{-1}\omega}d_{\gamma^{-1},n}(\omega)$
in place of $\Phi_n(r_{\gamma^{-1}})b_{n,\omega}$.
Since $h_{\tau,n}$ and $\Phi_n((z_\tau x)_n)$ are
independent of $\omega$, the two results are exactly
\eqref{eq:randomcross}.

For a fixed tested unit $v$ use the tail with
$v\in T_\tau$. The preceding simultaneous choice
means that the lift of $\bar\alpha(v)$ by
\eqref{eq:randomformula} with $v^*$ differs from
a family of units over $E_v$ by an error going to
zero in each integrated coefficient rank: choose
one approximating unit per distinct value
of $b_{n,\omega}$ and apply the unital map $\xi_n$
to its entries.

This gives finite-valued Borel
families of both units and inverses. Off the
tail use one for both. The bound is the integrated
projector error above plus $1/n$, with the limits
in the indicated order. A fixed finite field basis
again identifies the quotient on these coefficients
with $M\otimes_F E_v$. Thus these two families give
mutually inverse elements there, hence in $A_M$.
This finishes the proof of Theorem~\ref{th:statelimit}.

\section{Formal operators for colours and their realizations}
\label{sec:formalsymbol}

\sectionopening{In this section, we combine the factorization in
Theorem~\ref{th:rankfactor} with the inverse in Theorem~\ref{th:jetinverse}
to construct two operations on coefficient systems.}

We use Theorem~\ref{th:statelimit} to construct
the coefficients of two operations: the first places
the group and the colour projectors on every object
with a prescribed rank formula; the second uses
already assigned projectors and intertwines arrows
which translate them. All formulas on the sheets
are chosen before the category, its central scalars
and their embedding.

\subsection{The identities on the sheets}\label{sub:generic50-1}

\sectionopening{In this subsection, we derive the identities for the formal
sections from the covariance and invertibility assertions of
Theorem~\ref{th:statelimit}.}

Use Hypothesis~\ref{hyp:statetests} for a single
operator ring and fix the data given by
Theorem~\ref{th:statelimit}. Put
\[
             B_\lambda=\mathcal M(A_R),\qquad
             B_\sigma=\mathcal M(A_M).
\]
Write $\jmath$ for the two maps of~\eqref{eq:quotmat}.
Extend $m_\gamma$ to $B_\sigma$ by the identity on
$k$ and entrywise on matrices, and write
$\operatorname{col}(A)=\jmath(\chi_A)$ there.
The following equations use only these algebras.
For a line on $X$ we suppress the pullback to
the sheets in writing products.

\begin{theorem}\label{th:coloursymbol}
Under the stated hypothesis there are lines $C_0,P$
in the block degrees and forms $c_0,b$ of these
lines both nonzero at a prescribed constant path
$x_0$. There is a pair of sections $\varphi,\psi$
in $\mathcal A_Z(P;B_\lambda)$ satisfying
\begin{equation}\label{eq:pairlabel}
 \begin{aligned}
       \psi\varphi=\varphi\psi&=b^2\,1,\\
       \operatorname{sh}_\gamma\psi&=\psi\jmath(g_\gamma)^{-1},
              &\operatorname{sh}_\gamma\varphi&=\jmath(g_\gamma)\varphi .
 \end{aligned}
\end{equation}

There are a $k$-space $V_0$, sections
$\mathscr E_A\in\mathcal A_Z(C_0;V_0)$ indexed by
colours and a $k$-linear map
\[
             \Sigma:V_0\longrightarrow
                    \mathcal A_Z(C_0\otimes P^2;B_\sigma)
\]
such that
\begin{equation}\label{eq:colourletters}
 \begin{aligned}
   \mathscr E_{A\sqcup B}&=\mathscr E_A+\mathscr E_B,
         &\operatorname{sh}_\gamma\mathscr E_{\gamma A}&=\mathscr E_A,\\
   \operatorname{sh}_\gamma\Sigma(v)&=m_\gamma(\Sigma(v)),
         &\Sigma[\mathscr E_A]&=c_0^2 b^2\operatorname{col}(A).
 \end{aligned}
\end{equation}
Here brackets mean substitution on the coefficient
factor as in Section~\ref{sec:sheets}, and
$\mathscr E_A=0$ if $\mu(A)=0$.
\end{theorem}
\begin{proof}
Work along $Y$ first. Apply Theorem~\ref{th:rankfactor}
with $\varrho(\gamma)=g_\gamma$ and the path $x_0$.
Use $c_0$ for the scalar form, $C_0$ for its line
and $F_i,H_i$, $1\le i\le d$, for the lists.
The $H_i$ generate the covector module in a common
sufficiently high twist $L=\mathcal H^m$ as in the
proof of that theorem. At the countably many closed
sheets over $Y$ choose local trivializations of $L$;
the tuples of values generate the unit left ideal.
Take the common tuple from Theorem~\ref{th:statelimit}
and put
\[
              u=\sum_i u_i H_i,\qquad
              \operatorname{sh}_\gamma u=u g_\gamma^{-1}.
\]
It has unit values at all these sheets, hence so
does $\bar\alpha(u)$ (applying $\bar\alpha$ on the
coefficient factor), now in $A_M$, by the same theorem.

Choose a coordinate monomial $a$ of $L$ nonzero
at $x_0$ and use Section~\ref{sec:rankinverse} with
this choice for both algebras, giving one $P$
and $b=a s^2$ for both. Put
\[
                       \psi=D(u),\qquad\varphi=N(u).
\]
Then~\eqref{eq:twosidedjet} and the shift and
constant multiplication rules for $D$ give the
products and the shift of $\psi$ in~\eqref{eq:pairlabel}.
To get the other shift, left multiply
$(\operatorname{sh}_\gamma\psi)(\operatorname{sh}_\gamma\varphi)
=b^2\,1$ by $\jmath(g_\gamma)\varphi$ and cancel
$b^2$ by Lemma~\ref{lem:sectionproducts}.

For $x\in A_R$ write $x^\gamma=g_\gamma x g_\gamma^{-1}$
and put
\[
        T_x=D(\bar\alpha(ux)),\qquad
        T=T_1,\quad N=N(\bar\alpha(u)),\qquad
                         \sigma_0(x)=T_x N ,
\]
with $ux$ formed before applying $\bar\alpha$. By
construction $TN=NT=b^2\,1$. Since
$u g_\gamma^{-1}x^\gamma=u x g_\gamma^{-1}$,
equation~\eqref{eq:randomcross} and the properties
of $D$ give
\[
        \operatorname{sh}_\gamma T_{x^\gamma}
                  =m_\gamma(T_x)\jmath(z_\gamma),\qquad
        T_{e_A}=\operatorname{col}(A)T .
\]
Consequently
\begin{equation}\label{eq:randomlead}
 \operatorname{sh}_\gamma\sigma_0(x^\gamma)
                   =m_\gamma(\sigma_0(x)),\qquad
                \sigma_0(e_A)=b^2\operatorname{col}(A).
\end{equation}

Indeed, abbreviating the shift to $\operatorname{sh}$
and the translation to $m_\gamma$, we have
\[
\begin{aligned}
 b^2\operatorname{sh}\sigma_0(x^\gamma)
    &= m_\gamma(T_x)m_\gamma(N)m_\gamma(T)
                             \jmath(z_\gamma)\operatorname{sh}N\\
    &=m_\gamma(T_x N)\operatorname{sh}(TN)
      = b^2 m_\gamma(\sigma_0(x)).
\end{aligned}
\]
Cancel $b^2$ in full sections; no inverse of
$z_\gamma$ is needed. The map $\sigma_0$ is
$k$-linear, by the factorial choice
in~\eqref{eq:dilrank}.

Take
\[
 V_0=M_d(A_R),\qquad
 \mathscr E_A=(H_i e_A F_j)_{ij},\qquad
 U(v)=\sum_{i,j} F_i v_{ij} H_j,\qquad
 \Sigma(v)=\sigma_0[U(v)] .
\]
The first two identities in~\eqref{eq:colourletters}
follow from~\eqref{eq:colourstate} and the two shifts
in~\eqref{eq:orderedfactor}. Null colours have $e_A=0$
by faithfulness. The shift of $U(v)$ is its conjugate
by $g_\gamma$, so~\eqref{eq:randomlead} gives the
asserted shift of $\Sigma(v)$. Finally
\[
              U[\mathscr E_A]
                      =\sum_{i,j}F_i H_i e_A F_j H_j
                      =c_0^2 e_A .
\]
Use associativity of substitutions at each finite
order and the second identity of~\eqref{eq:randomlead}
to prove the last assertion of~\eqref{eq:colourletters}.
The degrees follow by multiplication, and
Theorem~\ref{th:restriction} transports all sections
and identities to $Z$.
\end{proof}

\subsection{Changing the coefficient category}\label{sub:generic50-2}

\sectionopening{In this subsection, we transport the identities of
Theorem~\ref{th:coloursymbol} to exact functors on categories with an
additive length.}

Let $K$ be any field with an embedding $\iota:k\to K$.
Call a small abelian $K$-linear category with finite
additive length positive on nonzero objects
\emph{admissible over $\mathscr T$} if it has a
$K$-linear exact length-preserving functor
\[
                  J_0:\mathcal C\to\mathcal P(\mathscr Q)
\]
for an operator ring $\mathscr Q$ extending $\mathscr T$
and containing $K$ centrally. Such a functor
is faithful by the image rank. We may also require
$\mathscr Q$ to extend a fixed further extension
of $\mathscr T$. Objects and arrows are identified
up to a choice of small representatives.
A Boolean family on $W$ means endomorphisms $P_A$
satisfying the first line of~\eqref{eq:colourstate}
with $P$ in place of $e$. A representation of a
$k$-algebra on an object is relative to $\iota$
if each $t\in k$ acts as $\iota(t)\cdot1$.

\begin{theorem}\label{th:colouraction}
For every such $\mathcal C$ there are $K$-linear
exact length-preserving functors $T_\lambda,T_\sigma$
to admissible categories, retaining the required
extension, with the following properties.
\begin{enumerate}
\item There is an action of $B_\lambda$ relative
to $\iota$ by natural endomorphisms of $T_\lambda$.
On $T_\lambda(W)$ the elements $\jmath(g_\gamma)$
and $\jmath(e_A)$ give group elements $G_\gamma$
and a Boolean family $P_A$, with
\begin{equation}\label{eq:colourvolume}
         G_\gamma P_A=P_{\gamma A}G_\gamma,\qquad
                   \operatorname{rk}P_A=\mu(A)\ell(W).
\end{equation}

\item For any $W$ with a Boolean family in $\mathcal C$
such that $\operatorname{rk}P_A\le c_W\mu(A)$
for all $A$ and some $c_W<\infty$, there is an
action $\rho_W$ of $B_\sigma$ relative to $\iota$
on $T_\sigma(W)$, depending on this family. For
every $f:W\to W'$ with $fP_A=P'_{\gamma A}f$ for
all $A$ between objects with such families,
\begin{equation}\label{eq:colourmap}
   \rho_W(\operatorname{col}(A))=T_\sigma(P_A),\qquad
   T_\sigma(f)\rho_W(v)
                 =\rho_{W'}(m_\gamma v)T_\sigma(f)
                       \qquad(v\in B_\sigma).
\end{equation}
\end{enumerate}
The functors and target categories may be fixed
independently of $\iota$ and of the Boolean
families. In particular the second construction
can be applied to the category obtained from the first.
\end{theorem}

\begin{proof}
Use two injections of $\Xi$ with disjoint images.
Apply the first to the matrices of $J_0$ to obtain
$J$. Use the second on the given copy of $\mathscr T$
and act diagonally on the coordinates of $J(W)$,
writing $\eta_W(y)$ for this action of $y\in\mathscr T$.
Every presentation projector and every arrow
commutes with these copies by disjointness of
supports, so these are natural endomorphisms, and
\begin{equation}\label{eq:disjointaction}
       \operatorname{rk}\big(\eta_{W'}(y)J(f)\big)
                                  =r(y)\operatorname{rk}(f)
                                     \qquad(f:W\to W').
\end{equation}

Indeed, copy a splitting of the image of $J_0(f)$
and a decomposition into cyclic summands along the
first injection. On each summand the product of
its projector with a range projector for $y$ in
the other copy has rank equal to the product of
the ranks. A partial inverse for $y$ is copied too,
so these projections compute exactly the image
in question.

For the first assertion this already acts by
$R\subset\mathscr T$ with the desired ranks.
For the second take the same $J$ and, for a
finite-valued Borel $x:\Omega\to\mathscr T$, use
\begin{equation}\label{eq:simpleaction}
 \begin{aligned}
     I_W(x)&=\sum_{y\in x(\Omega)}
                   \eta_W(y)J(P_{x^{-1}(y)}),\\
     \operatorname{rk} I_W(x)
        &=\sum_{y\in x(\Omega)}
                    r(y)\operatorname{rk} P_{x^{-1}(y)}
          \le c_W\int_\Omega r(x(\omega))\,d\mu(\omega).
 \end{aligned}
\end{equation}
The equality holds by the orthogonal decomposition
on the colour fibres and~\eqref{eq:disjointaction}.
Common refinements and the Boolean identities give
a unital homomorphism with $I_W(\chi_A)=J(P_A)$.
Since $(m_\gamma x)^{-1}(y)=\gamma x^{-1}(y)$, we get
$J(f)I_W(x)=I_{W'}(m_\gamma x)J(f)$ under
the stated condition on $f$.

Take the full rank quotient of copies of $\mathscr Q$
with the ultrafilter in~\eqref{eq:randomquot}.
Apply the last assertion of Proposition~\ref{prop:oplimit}
to obtain an extension containing this quotient.
The unrestricted copy, applied on constant families
of the matrices of $J$, gives the next functor,
which is $K$-linear, exact and length-preserving.
The equivariant embedding retains the original
operator ring and the two copies agree on central
constants, which remain central by their componentwise
actions. The bound in~\eqref{eq:simpleaction} and
the matrix rank formula in Section~\ref{sec:operatorrings}
give the action of $M$ on this functor, with the
asserted indicator and intertwining properties.
Here $c_W$ may depend on $W$; the bound is needed
for arbitrarily small positive measures as well as
for null sets.

Extend these preliminary actions of $R,M$ to $A_R,A_M$
by $\iota$ into the central scalars. To pass to
the two matrix algebras in~\eqref{eq:quotmat}, write
$\widetilde{\mathscr Q}$ for the operator ring of
either preliminary target. Choose an injection
$\lambda$ whose image has uncountable complement,
and for each $j$ choose full matrix units
$E^{(j)}_{ab}$ of size $h=D_e$ supported outside
this image, by moving their countable support into
that complement. For the
induced ring homomorphism also written $\lambda$,
put
\[
     \Theta_j:M_h(\widetilde{\mathscr Q})
                    \longrightarrow\widetilde{\mathscr Q},
              \qquad
     (y_{ab})\longmapsto\sum_{a,b}E^{(j)}_{ab}\lambda(y_{ab}).
\]

This is a unital homomorphism with
$\Theta_j(\operatorname{diag}(y,\dots,y))=\lambda(y)$, fixing central
scalars on diagonals. For rectangular block matrices
it divides the rank of the flattened matrix by $h$.
Indeed, dropping superscripts, the identification
\[
    \widetilde{\mathscr Q}\longrightarrow
             (E_{11}\widetilde{\mathscr Q})^{\oplus h},
       \qquad t\longmapsto(E_{1b}t)_b,\qquad
                   (t_a)_a\longmapsto\sum_a E_{a1}t_a
\]
with its indicated inverse identifies the map
with restriction of the copied flattened matrix
to the first diagonal summand in every coordinate.
All $h$ such restricted maps have equal ranks
by the matrix units, and their direct sum gives
the full copied map. This also holds for matrices
with source and target cut out by presentation
projectors.

For each $j$ act by the coefficient matrix on $h$
copies of the preliminary image of $W$, then group
the $h$ indices inside each presentation entry and
apply $\Theta_j$. This acts on the same $\lambda$-copy
of the preliminary image at every $j$, since the
projector repeated diagonally maps to its $\lambda$-copy.

Take a countable rank quotient over $j$ by a free
ultrafilter. Sequences of matrices with bounds $o(h)$
act here with ranks at most $o(1)\ell(W)$, so the
actions factor through~\eqref{eq:quotmat}. The
functors are the preliminary functors followed by
$\lambda$ and the constant embedding. They retain
the prescribed extension since this countable
rank quotient is again an extension, by the constant
embedding on the operator ring. Since the construction
uses only unital homomorphisms and the same copying
of the presentation matrices for all arrows, it
preserves the naturality on the first
action and the translated intertwining on the second,
which holds entry by entry before compression. For
$\jmath$ applied to fixed elements one gets just
the corresponding constant copies of the preliminary
actions, proving~\eqref{eq:colourvolume}
and~\eqref{eq:colourmap}.

The target categories can be the finite projectives
of the respective final rings. The functors on
objects and arrows were chosen without reference to
the scalar embedding or the projectors; hence one
can use the second construction on the first
target with~\eqref{eq:colourvolume}, and use
\eqref{eq:colourmap} with the arrows $G_\gamma$
and $P_A$ for covariance and commutation.
\end{proof}

These conclusions require only the finite
test hypothesis and the geometry
proved above. Applying them to the degree in
Corollary~\ref{cor:geometric} also requires
comparison on the marked varieties.

\section{Selecting common levels from a density estimate}
\label{sec:statelayers}\label{sub:generic51-1}

\sectionopening{In this section, we deduce the finite tests of
Hypothesis~\ref{hyp:statetests} from estimates for intersections with a
family of subspaces.}

We prove a sufficient condition for
Hypothesis~\ref{hyp:statetests} using only finite
families of subspaces. The thresholds are selected
simultaneously for all prescribed operators, with
error independent of the number of subspaces and
of $|T|$.

\proofstep{Subspaces and maximizing intersections}
We integrate the lengths of the
maximizing subspaces and use a common sequence of levels to prove
Theorem~\ref{th:layertests}.

Work in $\mathcal P(\mathscr R)$ for an operator ring;
a subspace is a subobject, hence a finite projective
summand. In a fixed object $B$ put
\[
        \partial(D,E)=\ell D+\ell E-2\ell(D\cap E).
\]
This is a complete metric. Kernels and images
of the addition map give modularity
$\ell(D+E)+\ell(D\cap E)=\ell D+\ell E$.
Intersecting the two successive intersections inside
the middle subspace gives the triangle inequality.
For nested subspaces, intersection with a fixed
subspace, addition of a fixed subspace and image
by a fixed arrow do not increase the length
difference, by the induced injections or surjections
of quotients; inserting $D\cap E$ gives the same
contraction for $\partial$ in general.

For completeness, given a projector $e$ onto $D$,
choose a complement of $E\cap\ker e$ in $\ker e$
and put it in the kernel of a projector $e'$ onto
$E$, possible since its sum with $E$ is direct and
splits. The difference $e-e'$ vanishes
on that complement and on $D\cap E$. As
$\ell(E\cap\ker e)\le\ell E-\ell(D\cap E)$,
\[
                    \operatorname{rk}(e-e')\le\partial(D,E).
\]
Conversely the excess of either image over the
other is at most $\operatorname{rk}(e-e')$ by
factoring through the quotient by the other image.
On a Cauchy subsequence with summable successive
distances choose successive projectors in this
manner; they converge to an idempotent whose image
is the required limit. In particular monotone
sequences converge to their joins or meets, by
boundedness of the lengths and continuity of the
lattice operations.

For a finite list of subspaces $L_i\subset B$ and
$c_i\ge0$ put
\[
       f(D)=\sum_i c_i\ell(D\cap L_i),\qquad
       P_f(t)=\sup_{D\subset B}\big(f(D)-t\ell D\big)
                                      \quad(t\ge0).
\]
Call $f$ a mass function. It is increasing,
Lipschitz and supermodular:
\[
                f(D+E)+f(D\cap E)\ge f(D)+f(E).
\]
Indeed $(D\cap L_i)+(E\cap L_i)\subseteq(D+E)\cap L_i$;
apply modularity to the left side.

\begin{lemma}\label{lem:maxmass}
For each $t$ there is a greatest maximizer $M_f(t)$;
it decreases with $t$ and satisfies
\begin{equation}\label{eq:massintegral}
                    \int_0^\infty\ell M_f(t)\,dt=f(B).
\end{equation}
For mass functions $f,g$ with $f(E)-f(D)\le g(E)-g(D)$
for all $D\subseteq E$, we have $M_f(t)\subseteq M_g(t)$.
\end{lemma}
\begin{proof}
The objective $f(D)-t\ell D$ is supermodular, so
the deficit of $D+E$ from the supremum is at most
the sum of the deficits of $D$ and $E$. Take a sequence
with deficits at most $2^{-i}$ and form the join
of each tail by increasing limits of finite sums.
These tail joins decrease to a maximizer by continuity
and the tail bound. Among maximizers take a sequence
with lengths tending to the supremum of such lengths;
the join is a maximizer of this length. Its sum with
any maximizer is a maximizer of no larger length,
so it contains every maximizer.

The increment comparison holds also with the larger
penalty $t'$ on $f$ and the smaller one $t$ on $g$.
Indeed, for $D=M_f(t')$ and $E=M_g(t)$ the increment
of the $g$ objective from $E$ to $D+E$ is at least
its increment from $D\cap E$ to $D$ by supermodularity.
The latter is at least the corresponding increment
for the $f$ objective at $t'$, which is nonnegative.
Greatestness of $E$ gives $D\subseteq E$; with $g=f$
this proves monotonicity. Evaluating at the
two endpoint maximizers gives
\[
   (t'-t)\ell M_f(t')\le P_f(t)-P_f(t')
                          \le(t'-t)\ell M_f(t)
                                  \qquad(t'\ge t).
\]
Now $P_f(0)=f(B)$ and $M_f(t)=0$ for $t>\sum c_i$.
Summing and refining the two Riemann sums proves
\eqref{eq:massintegral}.
\end{proof}

\begin{hyp}[Density estimate]\label{hyp:sepmass}
For each $T$ and colour list as in
Hypothesis~\ref{hyp:statetests} and each $\delta>0$,
require a finite Borel partition $\mathcal C$ refining
those colours, an object $B\in\mathcal P(\mathscr R)$,
a finite index set $J$, $m>0$, and finite-valued
Borel families of subspaces $X'_j(\omega)\subseteq
X_j(\omega)\subseteq B$ with
\begin{equation}\label{eq:masstotal}
       \sum_j\ell X_j(\omega)\le m,\qquad
       \int_\Omega\sum_j\ell X'_j(\omega)\,d\mu
                                           \ge(1-\delta)m .
\end{equation}
For the listed elements take automorphisms
$g_{\gamma,C}$ of $B$, $C\in\mathcal C$, with
$g_{1,C}=1$.

With $C=C(\omega)\ni\omega$, require for a.e.\
$\omega$, each listed $\gamma$ and each listed triple
$\gamma,\eta,\gamma\eta$
\begin{equation}\label{eq:masstransport}
 \begin{aligned}
       g_{\gamma,C}X'_j(\omega)&\subseteq X_j(\gamma\omega),\\
       g_{\gamma,C(\eta\omega)}g_{\eta,C}\big|_{X'_j(\omega)}
                                &=g_{\gamma\eta,C}\big|_{X'_j(\omega)} .
 \end{aligned}
\end{equation}
Finally put
\[
      f_C(D)=\int_C\sum_j\ell(X_j(\omega)\cap D)\,d\mu,\qquad
                        f=\sum_C f_C .
\]
Define $f'_C,f'$ in the same way with $X'_j$.
The required density estimate is
\begin{equation}\label{eq:massentropy}
       \int_0^\infty\Big(P_f(t)-\sum_C P_{f_C}(t)\Big)
                                          \frac{dt}{t}\le\delta m .
\end{equation}
Only the unprimed data occur in this last inequality.
\end{hyp}

\begin{theorem}\label{th:layertests}
Hypothesis~\ref{hyp:sepmass} implies
Hypothesis~\ref{hyp:statetests} in the same operator
ring. More precisely, if $0<u\le1/6$, $a=1+u$,
$\delta\le u$ and $3\delta\le u\log a$, then the
given mass data suffice with $\epsilon=6u$.
\end{theorem}
\begin{proof}
Use the subspaces
\[
            U(t)=M_f(t),\qquad V_C(t)=M_{f'_C}(t).
\]
By Lemma~\ref{lem:maxmass},
\[
      V_C(t)\subseteq M_{f_C}(t)\subseteq U(t),
                      \qquad
      g_{\gamma,C}V_C(t)\subseteq U(t).
\]

Indeed, for $D\subset E$ the successive quotients
of intersections with $X'_j$ inject into those with
$X_j$. After transport by $g_{\gamma,C}$ they
inject into those with $X_j(\gamma\omega)$ for the
transported pair $g_{\gamma,C}D\subset g_{\gamma,C}E$.
Integration over $C$, using measure preservation
and nonnegativity of increments on its translated
complement, gives the last inclusion by the same
lemma applied to the transported function.

For a tuple $V$ of subspaces write
\[
        o(V)=\sum_C\ell V_C-\ell\Big(\sum_C V_C\Big).
\]
This is the kernel length for addition and increases
upon enlarging any subspace. Test the supremum
$P_f(t)$ on the sum of the $M_{f_C}(t)$. By monotonicity
of each $f_C$ we obtain
\[
             P_f(t)-\sum_C P_{f_C}(t)\ge t\,o(V(t)).
\]
Put
\[
          d(t)=o(V(t))+\ell U(at)-\sum_C\ell V_C(at).
\]
It bounds from above the kernel length of
\begin{equation}\label{eq:addlayers}
            \bigoplus_C V_C(t)/V_C(at)
                  \longrightarrow U(t)/U(at)
\end{equation}
under addition, since the image has length at
least $\ell(\sum_C V_C(t))-\ell U(at)$. In
particular $d(t)\ge0$.

These functions are measurable by monotonicity. By~\eqref{eq:massentropy} and
\eqref{eq:massintegral},
\[
             \int_0^\infty a\, d(t)\,dt
                    \le a\delta m+f(B)-f'(B)\le3\delta m .
\]
Choose $t_*>0$ with $at_*|\mathcal C|\ell B\le um$,
and $s$ large enough that $a^st_*>|J|$. Take
$t_i=t_0a^i$ with $t_0$ distributed on $[t_*,at_*]$
according to $dt_0/(t_0\log a)$.

Substituting $t=t_0a^i$ on consecutive intervals gives
\[
  \mathbb E_{t_0}\sum_{i=0}^{s-1} t_{i+1}d(t_i)
   =\frac{a}{\log a}\int_{t_*}^{a^st_*}d(t)\,dt
   \le \frac{3\delta m}{\log a}.
\]
We may therefore fix $t_0$ so that
\begin{equation}\label{eq:layertelescope}
       U(t_s)=0,\qquad
         \sum_{i=0}^{s-1}t_{i+1}d(t_i)\le um .
\end{equation}
The vanishing uses the bound by $|J|$ for the sum
of weights of $f$.

\proofstep{Retained subspaces}
Write
\[
  U_i=U(t_i),\qquad V_{i,C}=V_C(t_i).
\]
For $0\le i<s$ take $q_i:U_i\to B_i=U_i/U_{i+1}$
and set
\[
 \begin{aligned}
  D_{ij}(\omega)&=X'_j(\omega)\cap V_{i,C(\omega)},&
          \beta_{ij}(\omega)&=q_i D_{ij}(\omega),\\
  M(\omega)&=\sum_{i,j}\ell\beta_{ij}(\omega),&
                    Z_0&=\sum_i t_{i+1}\ell B_i .
 \end{aligned}
\]
We have $M(\omega)\le m$ by bounding each image
by the corresponding graded piece of $X'_j(\omega)$
for the filtration $U_i$. Also
\begin{equation}\label{eq:layerlarge}
 \begin{aligned}
 \int M\,d\mu
      &=\sum_{i,C}\big(f'_C(V_{i,C})-
                         f'_C(V_{i,C}\cap U_{i+1})\big)\\
      &\ge (1-3u)m .
 \end{aligned}
\end{equation}
Indeed the increment from $V_{i+1,C}$ to
$V_{i,C}\cap U_{i+1}$ is at most $t_{i+1}$
times their length difference by maximality at
$t_{i+1}$, and the direct sum of these quotient
spaces is contained in the kernel
in~\eqref{eq:addlayers}; so the sum of these increments
is at most $um$ by~\eqref{eq:layertelescope}.

The remaining sum telescopes. At $i=0$ the loss
from $f'(B)$ is at most $t_0|\mathcal C|\ell B\le um$
by maximality, and $f'(B)\ge(1-u)m$.

For every subspace $Y_0\subseteq B_i$,
\begin{equation}\label{eq:layerupper}
 \int\sum_j\ell(\beta_{ij}(\omega)\cap Y_0)\,d\mu
            \le f(q_i^{-1}Y_0)-f(U_{i+1})
            \le t_{i+1}\ell Y_0 .
\end{equation}
For the first inequality, the intersection
is the image of $D_{ij}\cap q_i^{-1}Y_0$, contained
in the image of $X_j\cap q_i^{-1}Y_0$. The second
uses maximality at $t_{i+1}$. Taking $Y_0=B_i$
gives $Z_0\ge(1-3u)m$. Maximality at $t_i$ gives
$t_i\ell B_i\le f(U_i)-f(U_{i+1})$, so
$Z_0\le (1+u)m$.

Take
\[
        P=\prod_i\operatorname{End}(B_i),\qquad
        r_0(x)=Z_0^{-1}\sum_i t_{i+1}\operatorname{rk}(x_i),
                 \qquad V=\bigoplus_{i,j}B_i
\]
omitting zero layers, with $\Phi$ the diagonal
action; $\sum_i t_{i+1}\ell B_i/Z_0=1$. Choose $W$ of length $m$ and $b_\omega$ with
image $\bigoplus_{i,j}\beta_{ij}(\omega)$ as after
Hypothesis~\ref{hyp:statetests}. Taking $Y_0=\ker x_i$
in~\eqref{eq:layerupper} proves
\[
   \int\operatorname{rk}(\Phi(x)b_\omega)\,d\mu
         \ge (1-3u)m-Z_0(1-r_0(x))\ge m(r_0(x)-4u),
\]
so~\eqref{eq:statelower} holds.

\proofstep{Transport and composition}
The maps $q_i g_{\gamma,C}$ on $V_{i,C}$ descend
to $V_{i,C}/V_{i+1,C}$ since $g_{\gamma,C}V_{i+1,C}
\subseteq U_{i+1}$. The sum of the maps on the
quotients takes the kernel in~\eqref{eq:addlayers}
at $t_i$ to a subspace $N_{\gamma,i}\subset B_i$
of length at most $d(t_i)$; modulo $N_{\gamma,i}$
it descends to the image of addition. Extend from
the image and lift from the quotient using splittings,
obtaining an endomorphism $r_{\gamma,i}$ of $B_i$
with
\begin{equation}\label{eq:layeraction}
          r_{\gamma,i} q_i v\equiv q_i g_{\gamma,C}v
                          \pmod{N_{\gamma,i}}\qquad(v\in V_{i,C}).
\end{equation}

For the identity use $r_{1,i}=1$. To obtain $x_A$
for a listed colour, do the same with identity or
zero on each cell, according to membership in $A$.
Take $z_i$ a projection with kernel the analogous
error subspace in $B_i$; this gives zero after left
projection in the first test of~\eqref{eq:statetests},
with
\[
              r_0(1-z)\le um/Z_0\le2u
\]
by~\eqref{eq:layertelescope}.

For a listed product $\gamma\eta$ take a projection
$z_i$ with kernel
\[
                N_{\gamma\eta,i}
                   +r_{\gamma,i}N_{\eta,i}+N_{\gamma,i}.
\]
Thus $r_0(1-z)\le6u$. Fix
$j,\omega$ where the transport identities hold,
and abbreviate $g=g_{\gamma,C(\eta\omega)}$,
$h=g_{\eta,C(\omega)}$. Put
\[
            L_i=X_j(\eta\omega)\cap U_i\cap g^{-1}U_i,
                  \qquad D'_i=D_{ij}(\eta\omega).
\]

Both $D'_i$ and $hD_{ij}(\omega)$ lie in $L_i$:
for the first use $gV_{i,C(\eta\omega)}\subset U_i$,
and for the second also use $gh=g_{\gamma\eta,C(\omega)}$
on the primed subspace, by~\eqref{eq:masstransport}.
Restrict $v\in D_{ij}(\omega)$ by the condition
\[
                           hv\in D'_i+L_{i+1}.
\]
The codimension is at most
$\ell L_i-\ell(D'_i+L_{i+1})$ by the induced map
to the quotient in $L_i$. On this restriction the
projected product defect kills $q_i v$: write
$hv=v'+w$ with $v'\in D'_i$, $w\in L_{i+1}$.

Then $q_i w=q_i gw=0$, and~\eqref{eq:layeraction}
first for $\eta$ and then for $\gamma$ gives
\[
   z_i r_{\gamma,i}r_{\eta,i}q_i v
      =z_i r_{\gamma,i}q_i v'=z_i q_i g v'
      =z_i q_i gh v=z_i r_{\gamma\eta,i}q_i v .
\]
The rank of the difference on the image $\beta_{ij}(\omega)$
is bounded by the same codimension. Also
\[
     \ell\beta_{ij}(\eta\omega)=\ell q_iD'_i
                     \le \ell(D'_i+L_{i+1})-\ell L_{i+1}.
\]
Adding, telescoping over $i$ and summing over $j$,
the total defect rank on
the image of $b_\omega$ is at most $m-M(\eta\omega)$.

For transport by $\eta$ alone project away $N_{\eta,i}$
and use $L_i=X_j(\eta\omega)\cap U_i$ in the same
restriction. The projected image of $q_i v$ under
$r_{\eta,i}$ then belongs to $z_i\beta_{ij}(\eta\omega)$.
The same telescope bounds the excess over the
projected target by $m-M(\eta\omega)$.

The integral of either bound is at most $3um$ by
measure preservation and~\eqref{eq:layerlarge}.
For the single transport choose the right factors
by the excess argument after
Hypothesis~\ref{hyp:statetests}. This proves all
three tests at the asserted error, with the same
layers throughout.
\end{proof}

\section{Entropy of subspaces and independent tests}
\label{sec:rankentropy}

\sectionopening{In this section, we bound the error in distinguishing the
colours of Section~\ref{sec:statelayers} by the decrease in an entropy
functional under independent observations.}

To establish~\eqref{eq:massentropy} we use many
binary tests on a possibly large space, and need an
entropy bound in terms of their probabilities alone.
Throughout this section $W=\mathscr R$ is the unit
object of an operator ring, $\ell(W)=1$; $\log$ is
the natural logarithm, $H$ is entropy to base two,
and $H_{\rm n}=(\log 2)H$.

\subsection{A variational formula}\label{sub:generic52-1}

\sectionopening{In this subsection, we express the entropy in terms of the
maximizers of Lemma~\ref{lem:maxmass} and estimate its change under a
partition.}

For mass functions on $W$ as in
Lemma~\ref{lem:maxmass} put
\begin{equation}\label{eq:peakentropy}
      G(f)=\int_0^\infty
       \big(P_f(t)-\one_{t\le1} f(W)\big)\frac{dt}{t}.
\end{equation}
At zero the numerator has absolute value at most
$t$ by the test $W$, and at large $t$ it vanishes.
Taking suprema shows $G$ is convex. A change of
variables gives
\begin{equation}\label{eq:entropyhom}
               G(cf)=cG(f)+c\log c\, f(W)\qquad(c\ge0)
\end{equation}
with $0\log0=0$.

A finite weighted flag $y$ consists of
$0=F_0\subset\cdots\subset F_s=W$ with nonincreasing
real weights $y_i$ on the successive quotients.
Write
\[
      f[y]=\sum_i y_i(f(F_i)-f(F_{i-1})),\qquad
           \operatorname{tr} e^y
               =\sum_i e^{y_i}\ell(F_i/F_{i-1}).
\]
Here $\operatorname{tr} e^y\in\R$; no exponential in the coefficient ring is used.
We claim
\begin{equation}\label{eq:entropyvar}
              G(f)=\sup_y\big(f[y]-\operatorname{tr} e^y\big).
\end{equation}

Indeed, substitute $t=e^s$ in~\eqref{eq:peakentropy}
and take in the supremum the flag subspace of weight
at least $s$. Integration for the $i$-th block
uses
\[
    \int_{\R}(\one_{s\le y_i}-\one_{s\le0})\,ds=y_i,
                 \qquad \int_{-\infty}^{y_i}e^s\,ds=e^{y_i}.
\]
This proves the upper bound for every test flag.
Conversely, on $[-R,R]$ use a fine mesh and the
maximizers $M_f(e^s)$ at its left endpoints as
constant tests up to the next endpoint. Take $W$
below $-R$ and $0$ above $R$; these decreasing
subspaces form a finite weighted flag up to endpoint
conventions. The integrated
loss on the interval tends to zero with the mesh
since every objective and the supremum are
$1$-Lipschitz in $t$. Below the interval the loss
is at most $e^{-R}$ and above it is zero for large
$R$. This proves~\eqref{eq:entropyvar}.

For mass functions $a_v$, $v\in V$ finite, with
$a_v(W)\le1$, and $p=(p_v)_{v\in V}\in[0,\infty)^V$
define
\begin{equation}\label{eq:deficiency}
       D_a(p)=G\Big(\sum_v p_v a_v\Big)-\sum_v G(p_v a_v).
\end{equation}
It is homogeneous of degree one by~\eqref{eq:entropyhom}.
\begin{lemma}\label{lem:massconcave}
The function $D_a$ is superadditive, nonnegative
and increasing in the coordinate order. For any
partition $\mathcal C$ of $V$ let $p^C$ be $p$
restricted to $C$ and extended by zero. If $s=\sum_vp_v>0$,
\begin{equation}\label{eq:entropygroup}
   0\le D_a(p)-\sum_{C\in\mathcal C}D_a(p^C)
        \le s H_{\rm n}(\mathcal C;p/s)\le s\log|\mathcal C|.
\end{equation}
In particular $D_a(p)\le s\log |V|$.
\end{lemma}

\begin{proof}
Two finite weighted flags $y,z$ admit a common
direct sum splitting: in each intersection
of their subspaces choose a complement of the sum
of the two predecessor intersections, starting
with the zero subspaces. By induction the blocks in
each rectangle of indices span the corresponding
intersection, and their lengths add to its length
by modularity, since the two predecessors meet
in the doubly preceding intersection; this proves
directness in the full rectangle.

On each common block put $u=\log(e^y+e^z)$, evaluated
on its two weights, and order the blocks by
decreasing $u$. For a subspace $L$ let $m_i$ be
the increments of $\ell(L\cap\cdot)$ on this new
chain, one block at a time. For $K\subseteq L$
its increments are bounded individually by the
$m_i$, by injection into successive quotients.
If $E$ is the sum of a subset of the blocks, take
$K=L\cap E$, whose increments outside this subset
vanish; thus $\ell(L\cap E)$ is at most the sum
of the $m_i$ for the selected blocks. Expand a
flag weight as its minimum plus nonnegative jumps
on the successive subspaces. With $f_L(D)=\ell(L\cap D)$ we get
\[
       f_L[y]\le\sum_i m_i y_i,\qquad
       f_L[z]\le\sum_i m_i z_i,\qquad
       f_L[u]=\sum_i m_i u_i ,
\]
where the weights on the right refer to the common
blocks. The minimum term is exact even when negative.

For $p,p'$ put $r_v=p_v+p'_v$ and
$q_v=p_v/r_v$ when $r_v>0$, omitting zero terms.
Concavity of $\log$ gives for $q\in[0,1]$
\[
    \log(e^y+e^z)\ge qy+(1-q)z+h(q),\qquad
                h(q)=-q\log q-(1-q)\log(1-q),
\]
by using $e^y/q,e^z/(1-q)$ and taking limits
at the endpoints.

Apply this on each common block to each summand
$f_L$ of $a_v$ with $q=q_v$. Multiply by $r_v$
and sum, using the preceding three relations.
Since $\operatorname{tr}e^u=\operatorname{tr}e^y+
\operatorname{tr}e^z$, taking the suprema
in~\eqref{eq:entropyvar} yields
\[
 G\Big(\sum_v r_v a_v\Big)\ge
      G\Big(\sum_v p_v a_v\Big)+G\Big(\sum_v p'_v a_v\Big)
                      +\sum_v r_v h(q_v)a_v(W).
\]
By~\eqref{eq:entropyhom} the last correction is
exactly $\sum_v(G(r_v a_v)-G(p_v a_v)-G(p'_v a_v))$.
This proves superadditivity. Summing the one-entry
cases gives $D_a\ge0$, hence monotonicity.

For~\eqref{eq:entropygroup} take $s=1$ by homogeneity.
Use convexity of $G$ on the conditional mixtures
$\sum_{v\in C}p_v a_v/p(C)$ with probabilities
$p(C)=\sum_{v\in C}p_v>0$. By~\eqref{eq:entropyhom}
this bounds the difference in~\eqref{eq:entropygroup}
by
\[
             -\sum_{C:p(C)>0}\log p(C)
                          \sum_{v\in C}p_v a_v(W)
                     \le-\sum_{C:p(C)>0}p(C)\log p(C).
\]
The latter is $\le\log|\mathcal C|$ by
concavity of $\log$ applied to $1/p(C)$.
Take the discrete partition for the last assertion.
\end{proof}

\subsection{A binary observation on an independent copy}\label{sub:generic52-2}

\sectionopening{In this subsection, we compare the functional
in~\eqref{eq:deficiency} before and after a binary observation on a second
family of subspaces.}

For a nonnegative finite weighted flag $\alpha$ and
$t>0$ let $\alpha_t$ be its subspace of weight $\ge t$, and
\[
               a_\alpha(D)=\int_0^\infty
                                  \ell(\alpha_t\cap D)\,dt.
\]
This is a mass function. For a family $(\alpha_v)$
write $D_\alpha$ for~\eqref{eq:deficiency} with
these mass functions. We also use decreasing families
of cuts with finite total integral; for those the
formula makes sense by monotonicity of the integrand. We use~\eqref{eq:deficiency} only for
finite flags.

A support of a subspace of $W$ is a countable
set of indices whose pointwise stabilizer preserves
it; an image projector may use more indices. For a finite flag supported on a set $S$
we can choose projections splitting it and move
their additional supports away from any specified
countable set disjoint from $S$, using a permutation
fixing $S$; likewise for the common splitting
of two flags. A greatest maximizer of a mass function
supported on $S$ is supported there by uniqueness.

Thus for two finite systems on disjoint supports,
first choose projection data on one side avoiding
the other support, then choose them on the other
side avoiding the supports of the first
choices. Across the two systems the projectors now
commute and intersections of their images have the
product lengths by the operator ring axioms. This
extends to finitely many disjoint supports, and
requires simultaneous splitting on one support only
for the specified single flag or pair.

For families $\alpha_v,\beta_v$ on disjoint supports
give each pair the product flag
\begin{equation}\label{eq:productcuts}
      (\alpha_v\beta_v)_t
                   =\sum_{r s\ge t}\alpha_{v,r}\cap\beta_{v,s},
\end{equation}
using their positive weights $r,s$ in the sum.
With splittings on the two supports as above, the
common blocks have product lengths and product weights.
Thus the weight distribution is the distribution of
the product of independent variables; in particular
total masses multiply.
The same construction for several disjoint supports
gives associativity by the simultaneous blocks.

Let a binary test on the second support be a finite
chain $0=F_0\subset\cdots\subset F_d=W$ supported
there with $b_i\in\{0,1\}$ attached to the $i$-th interval. Put
\[
         q^b_v=\sum_{i:b_i=b}
            \big(a_{\beta_v}(F_i)-a_{\beta_v}(F_{i-1})\big)
\]
(probabilities for total mass one), and write
$p q^b$ for coordinatewise products.

\begin{lemma}\label{lem:binaryobs}
For finite nonnegative flags $\alpha_v,\beta_v$ of
total masses at most one in the two independent
systems,
\begin{equation}\label{eq:binaryobs}
           D_{\alpha\beta}(p)
                    \le D_\alpha(p q^0)+D_\alpha(p q^1).
\end{equation}
\end{lemma}
\begin{proof}
Refine the test chain, retaining each binary coordinate on its
subintervals. We may arrange that for each cut $E$
of every $\beta_v$ and consecutive $L\subset M$
of the chain, the increment of $\ell(E\cap\cdot)$
is zero or $h=\ell(M/L)$.

Indeed, inserting
$L+(E\cap M)$ gives a full increment first and
a zero increment second. Previous zero or full
increments remain so by additivity and the length
bound. Only finitely many cuts are involved, and
all inserted spaces are supported on the second
set of indices. On an interval with $h>0$ the thresholds
giving full increments for $\beta_v$ form an
initial segment of length $c_v\ge0$, so the mass
increment is $h c_v$.

For every $L\subseteq Z\subseteq M$ we have
\begin{equation}\label{eq:testinterval}
 a_{\alpha_v\beta_v}(Z)-a_{\alpha_v\beta_v}(L)
                  =c_v\big(a_{\alpha_v}(Z)-a_{\alpha_v}(L)\big).
\end{equation}
Split the refined chain together with $\beta_v$
using projections on indices disjoint from those of
a splitting of $\alpha_v$. By the full or zero
condition at every threshold, there is a complement
$C$ of $L$ in $M$ entirely at weight $c_v$. Projection onto it along $L$
inside $M$ preserves $Z$, since $Z$ contains $L$.
In the chosen splitting the cuts of $\alpha_v$
and the product cuts respect that projection.
Therefore the increments are read on $Z\cap C$
and~\eqref{eq:productcuts} multiplies the weights
there by $c_v$, also if $c_v=0$.
The splittings here may depend on $v$.

Put $a=\sum_v p_v c_v a_{\alpha_v}$. We have
\begin{equation}\label{eq:testbound}
                  a(Z)-a(L)-t\ell(Z/L)\le h P_a(t).
\end{equation}
Take a new splitting
$W=L\oplus C\oplus C'$ with $M=L\oplus C$,
using indices disjoint from projections for all
first-family cuts, the maximizer $M_a(t)$ and
their intersections. These last spaces have the
first support by uniqueness and the lattice
operations, and can be represented by separate
projectors there with the required avoidance.
All are preserved by the three splitting projections.
Each intersection of a first-family cut with
$M_a(t)$ has its length multiplied by the length
of a summand on restriction to that summand,
and so does $M_a(t)$.

In the maximizer replace its summand on $C$ by
$Z\cap C$. The other two summands still contribute
$(1-h)P_a(t)$ and the new contribution on $C$
is the left side of~\eqref{eq:testbound}. Maximality
proves the bound.

For a supermodular objective $F$ with $F(0)=0$,
its maximum is at most the sum over the intervals
of the maxima of $F(Z)-F(L)$ on $L\subseteq Z\subseteq M$.
Indeed, split successively at intermediate subspaces
$H$ by $F(Z)\le F(Z\cap H)+F(Z+H)-F(H)$.
Apply this to $\sum_v p_v a_{\alpha_v\beta_v}-t\ell$.
Equations~\eqref{eq:testinterval}--\eqref{eq:testbound}
bound its maximum by the sum over intervals of
$hP_a(t)$ with the respective $a$.

For a single $v$ the corresponding upper bound
is an equality: a flag with weights $z_i$
on blocks of length $h_i$ has maximum
$\sum_i h_i(c z_i-t)_+$ at coefficient $c\ge0$.
The increments of any tested subspace are at
most the block lengths, and one can take the
initial segment on which $c z_i-t>0$. For fixed $v$ the
values $c_v$ on intervals with probabilities $h$
give exactly the distribution of weights of
$\beta_v$, by telescoping at every threshold.
The equality follows from the product distribution.

Subtract the individual equalities from the bound
on the sum and integrate with $dt/t$, using cancellation
of the linear terms in~\eqref{eq:peakentropy}.
The result is the upper bound
$\sum_{\text{intervals}} h D_\alpha(p c)$, where $c$
is the vector of interval weights. Group according
to the value of $b_i$ and use homogeneity and superadditivity
from Lemma~\ref{lem:massconcave}, giving~\eqref{eq:binaryobs}.
\end{proof}

For decreasing cuts of finite total integral the two
masses are still defined by the same increments, the
integrands being measurable by monotonicity and
bounded in absolute value by the integrable total
length. If cuts shrink then the increments
can only decrease, by injection on each successive
quotient of intersections. More generally, either mass changes by at most
\begin{equation}\label{eq:flagLone}
         d_1(\alpha,\beta)
               =\int_0^\infty\partial(\alpha_t,\beta_t)\,dt.
\end{equation}
At each threshold compare both lists of increments
to those for $\alpha_t\cap\beta_t$ and sum the two
excesses; the integrand is measurable since the
intersections are nested too. We use tests on finite
flags lying below given integrable ones, cut by cut.

\subsection{A common number of independent tests}\label{sub:generic52-3}

\sectionopening{In this subsection, we iterate Lemma~\ref{lem:binaryobs} to
choose a common number of trials for the density estimate.}

Consider finite nonempty sets of data $\mathcal U$,
fine cells $\mathcal B$ and coarse colours $\mathcal C$,
with a map $\mathcal B\to\mathcal C$.
Let the index set $V$ be a nonempty subset of
$\mathcal U\times\mathcal B$, writing $u(v),q(v),c(v)$
for the datum, cell and colour.

Let $\sum_v p_v\le1$.
For each $y$ in a finite nonempty set $\mathcal Y$,
each datum $u$ and each of $n$ successive trials
take decreasing cuts of total integral one on $W$,
with disjoint supports for distinct trials (for fixed
$y$); fix such a support for each trial. Replace each family of cuts by a
finite nonnegative flag below it, supported on
the same designated indices of that trial.
For $v\in V$ let $\alpha_{j,y,v}$ be the product
of the first $j$ replacement flags for $y,u(v)$,
the empty product having weight one on $W$.
Write $D_{j,y}$ for their functional~\eqref{eq:deficiency}.

\begin{prop}\label{prop:decode}
Suppose that for each $y$, each block of $r$ consecutive
trials and each pair of fine cells of different colours,
some trial in the block admits a binary test for which
the original probability of the outcome $1$ is
$\ge2/3$ for all data in the first cell and $\le1/3$
for all data in the second. Here the test is
supported on the indices of that trial and the
probabilities refer to the cuts before replacement.
Put
\[
       b=|\mathcal B|,\qquad\theta=2\sqrt2/3,\qquad
       L=rR\max\{1,\tbinom b2\},\qquad R\in\Z_{>0}.
\]

For $j+L\le n$ one has
\begin{equation}\label{eq:decode}
             D_{j+L,y}(p)\le
                    \sum_c D_{j,y}(p^c)+(b-1)\theta^R .
\end{equation}
In particular for $0<\eta<1$ choose $R$ with
$(b-1)\theta^R\le\eta$ and put
\[
           D_*=L\left(1+
                 \frac{1+\log(b|\mathcal C|)}{\eta}\right).
\]
If $n\ge D_*(1+\log|\mathcal U|)$ then one multiple
$0\le j\le n-L$ of $L$ satisfies
\begin{equation}\label{eq:commonprefix}
       \frac1{|\mathcal Y|}\sum_y
          \left(D_{j,y}(p)-\sum_c D_{j,y}(p^c)\right)\le2\eta .
\end{equation}
\end{prop}
\begin{proof}
For a test on trial $i+1$ let $z_v$ be its original
probability of the value $1$; the two masses after
replacement are at most $z_v$ and $1-z_v$.
Lemmas~\ref{lem:binaryobs} and~\ref{lem:massconcave}
give, for every input vector,
\[
         D_{i+1,y}(p)\le D_{i,y}(p z)+D_{i,y}(p(1-z))
                                           \le D_{i,y}(p).
\]

In a block of $L$ trials assign $R$ intervals of $r$
consecutive trials to each unordered pair of cells of different
colours, keeping all intervals disjoint. Use the specified
tests in these intervals, and ignore the other
trials by the last inequality (with a trivial test). Iterate from the last trial
backwards to get an upper bound
$\sum_x D_{j,y}(p_x)$, with $x$ the sequences of
outcomes and $p_x$ obtained by multiplying the entries
of $p$ by the successive probabilities of the two
outcomes; $\sum_x p_x=p$. This iteration on real
vectors needs no simultaneous measurement of the
test flags.

If two cells have current masses $a_q,a_{q'}$,
the sum over the two outcomes of the geometric
means of the new masses is
\[
        \sqrt{a_q a_{q'}}
             \left(\sqrt{z z'}+\sqrt{(1-z)(1-z')}\right),
\]
where $z,z'$ are the conditional averages of the
chances in the cells under the current weights
(zero cell masses give zero). The factor is $\le1$
by Cauchy--Schwarz, and $\le\theta$ in a test
designated for the pair: for
$z=\sin^2\phi$, $z'=\sin^2\phi'$ with angles in
$[0,\pi/2]$ the factor is $\cos(\phi-\phi')$,
maximal under the stated separation at the two
endpoints $2/3,1/3$. Thus for cells of different
colours,
\[
       \sum_x\sqrt{p_x(q)p_x(q')}
                    \le\theta^R\sqrt{p(q)p(q')},
                 \qquad
       p_x(q)=\sum_{v:q(v)=q}(p_x)_v .
\]

For a probability vector $\nu$ on the colours,
\[
    H_{\rm n}(\nu)\le 2\log\sum_c\sqrt{\nu_c}
                   \le\sum_{c\ne c'}\sqrt{\nu_c\nu_{c'}}
\]
by concavity of $\log$ at the points $1/\sqrt{\nu_c}$,
$\nu_c>0$, and by $\log t\le t-1$ for $t=(\sum_c\sqrt{\nu_c})^2$.

Apply this in~\eqref{eq:entropygroup} to the
normalization of each nonzero $p_x$. Bound the
square root of each colour mass by the sum of
the square roots of its fine cell masses. After
summing over outcomes the entropy error is at most
\[
            \theta^R\sum_{q\ne q'}\sqrt{p(q)p(q')}
                       \le (b-1)\theta^R\sum_v p_v
\]
by Cauchy--Schwarz. The other terms satisfy
$\sum_x D_{j,y}(p_x^c)\le D_{j,y}(p^c)$ by
superadditivity. This proves~\eqref{eq:decode}.

For~\eqref{eq:commonprefix}, bound each bracket
by the drop in $D_{j,y}(p)$ over the next block
plus $\eta$ using~\eqref{eq:decode}. Sum over the
$\lfloor n/L\rfloor$ complete blocks and average
over $y$. The total of the drops for each $y$ is
at most
\[
         D_{0,y}(p)\le\log|V|
                   \le\log\big(|\mathcal U|b|\mathcal C|\big).
\]
By the bound on $n$, this divided by
$\lfloor n/L\rfloor$ is at most $\eta$, so some block
(possibly starting at the first trial) has the
required average.
\end{proof}

\section{Gaussian flags and comparison of probabilities}
\label{sec:gaussianflags}

\sectionopening{In this section, we estimate the variation of the densities
attached to Gaussian flags and construct the simultaneous binary tests of
Proposition~\ref{prop:decode}.}

In the construction of \textit{constantterm} \cite{CT}, a
family of flags with specified normal distributions
supplies the tests of Proposition~\ref{prop:decode};
we state the portion needed, the construction of the
flags being a separate step.

For finite partitions write $P\le Q$ for refinement
by $Q$ and $P\vee Q$ for common refinement. With
$p_A$ the probability of the atom $A$, put
\[
        H(P)=-\sum_A p_A\log_2 p_A,\qquad
                  H(P\mid Q)=H(P\vee Q)-H(Q).
\]
Writing joint probabilities as marginal times
conditional identifies $H(P\mid Q)$ with average
conditional entropy and gives the chain rule.
Further conditioning decreases it by concavity of
$-x\log_2 x$, and $H(P)\le\log_2 r$ for $r$ atoms,
as in Lemma~\ref{lem:massconcave}.

\begin{hyp}[Gaussian flags]\label{hyp:gaussianflags}
In one operator ring, for each nonempty finite
uniform probability space $X'$ assign a decreasing
family of cuts $Y_P(t)\subset W$ for every partition
$P$ of $X'$ and every real $t$. For any finite
system of increasing chains of partitions, each
starting with the trivial partition and with the
terminal partitions mutually independent, require
the following joint realization.
\begin{enumerate}
\item Attach to each step $P\le Q$ a centred normal
variable of variance $H(Q)-H(P)$ (zero if the
variance is zero), independent over all steps of
all chains.
\item There is a map from Borel events of this
finite system of normal variables to subspaces of
$W$ taking finite unions to sums and probabilities
to lengths. For a join $P$ of any choice of one
initial segment on each chain, let $Y_P$ denote in this
system the sum of all variables in the chosen
initial segments. Then $\{Y_P\ge t\}$ maps to the assigned
cut $Y_P(t)$.
\end{enumerate}
\end{hyp}

In particular the same partition, however realized
in such systems on $X'$, gives the same cuts; no
common event map on all systems is required. A permutation pullback is treated as
a partition on $X'$ itself.

\subsection{Products of separate trials}\label{sub:generic53-1}

\sectionopening{In this subsection, we relate the distance between products
of densities to the conditional entropies of their defining partitions, as
required in Section~\ref{sec:digits}.}

An event map preserves inclusion by the union rule.
It takes the empty and full events to $0,W$ by
faithfulness. The image of an intersection is
contained in the intersection of the two images
and the lengths are equal by modularity. Thus
symmetric difference measure becomes the distance
$\partial$. The map respects almost sure equality
and countable increasing unions and decreasing
intersections by completeness. Hence it suffices
to prescribe the weak cuts at rational thresholds.

In a finite collection of trials take one model of
Hypothesis~\ref{hyp:gaussianflags} for each required
uniform space, allowing repetitions. Within a trial
there are countably many systems of finite chains;
choose an event map for each. For each map include
images of the countable algebra of rational boxes
and take all rational cuts of all flags. Choose a
projector for each of these countably many spaces.
The union of their supports is countable.

Every
event image is supported on this union by metric
approximation, since permutations preserve distance:
the events approximable by this algebra in
symmetric difference measure form a sigma algebra
by finite approximation to countable unions. This
choice of supports includes the event images even
when a choice of complement cannot be recovered
from the cuts alone. Relabel by a permutation so
that the trials have pairwise disjoint supports.

For one chosen system in each trial use the product
of the corresponding ordinary probability laws.
There is an event map on this product sending a
rectangle to the intersection of the individual
images. For finite collections of rectangles
partition each factor by the component events. In each factor the images of these cells
form a direct sum decomposition of $W$, since
they sum to $W$ and their lengths sum to one.

Choose the corresponding splitting projections on
disjoint supports across factors as in
Section~\ref{sec:rankentropy}. The product cells
give a direct decomposition with product lengths.
Refining the partitions is compatible, by inclusion
of the pieces and equality of the sum of their
lengths with the original length. This defines the
map on finite unions of rectangles, preserving the
required operations and lengths. Extend by metric
density and completeness, by the same countable
union argument.

For an increasing list $P=(P_0,\ldots,P_{w-1})$
in a trial, join the trivial start to it as needed.
For $\beta>0$ put in the single-chain system
\begin{equation}\label{eq:flagtilt}
          Z_P=\frac{\beta}{w}\sum_{i=0}^{w-1}Y_{P_i},
       \qquad
          E(P)=\exp\big(Z_P-\tfrac12\operatorname{Var}Z_P\big).
\end{equation}
We use this as a flag by the images of its
superlevel events. Its total mass is $\mathbb E E(P)=1$,
by integrating the level indicators and completing
the square; for zero variance $E(P)\equiv1$. For several trials take
the product of these densities in the event map
just constructed; its exponent is
$\sum Z_P-\frac12\sum\operatorname{Var}Z_P$, summed
over the trials.

All these cuts are independent of the choice of
systems realizing the lists as successive joins of
initial segments. Indeed, a strict cut of a positive linear
combination is a countable union of intersections
of rational strict cuts, using rational lower
bounds whose linear combination exceeds the threshold.
Weak cuts follow by decreasing limits. For two
nested partitions $P\le Q$ given by joins of
initial segments, take on each chain the longer of the two
segments. Their join is $P\vee Q=Q$. Since entropy is additive
across the independent chains, extending the segments for $Q$
in this way adds only steps of zero variance.

Thus in every such system
$\operatorname{Cov}(Y_P,Y_Q)=H(P)$ by independence of
the increments; in particular the variance
in~\eqref{eq:flagtilt} is fixed by the list, and the
assigned cuts determine all these positive combinations.
In particular for products $F_j$ of the first $j$
densities we have
\[
              (F_j)_s\cap(E(P_{j+1}))_t
                           \subseteq (F_{j+1})_{st}\qquad(s,t>0)
\]
when $P_{j+1}$ denotes the list in the next trial;
the empty product has full cut at one.

If $f,g$ are two such normalized exponentials, of
centred linear statistics $Z,Z'$ in a common
normal system, then
\begin{equation}\label{eq:varcomparison}
            d_1(f,g)=\mathbb E|f-g|
                   \le\sqrt{\operatorname{Var}(Z-Z')}.
\end{equation}
The equality follows by integrating the symmetric
differences of the superlevel events. Completing the
square gives
\[
         \mathbb E\sqrt{fg}=
               \exp\big(-\operatorname{Var}(Z-Z')/8\big).
\]
Apply Cauchy--Schwarz to
$(\sqrt f-\sqrt g)(\sqrt f+\sqrt g)$, obtaining
the bound $2\sqrt{1-\exp(-\operatorname{Var}(Z-Z')/4)}$,
and use $1-e^{-x}\le x$. This applies to products
with a common system in each trial, the variances
adding over the trials.

\subsection{Movement of the lists}\label{sub:generic53-2}

\sectionopening{In this subsection, we bound the effect of replacing several
partitions by interlacing refinements in~\eqref{eq:interlacemove}.}

Number trials from one and list entries from zero.
For lists $P_{l,i},Q_{l,i}$ in trial $l$ write
$F_j(P)$ for the product of the densities of
the $P$-lists through trial $j$. Suppose
$P_{l,i}\le Q_{l,i}\le P_{l,i+1}$ (only the first
inequality at the last index). In the common
interlaced chain of each trial the increments from
$P_{l,i}$ to $Q_{l,i}$ are independent, whence
\begin{equation}\label{eq:interlacemove}
 d_1(F_j(P),F_j(Q))\le\frac{\beta}{w}
    \left(\sum_{l=1}^j\sum_{i<w}
           (H(Q_{l,i})-H(P_{l,i}))\right)^{1/2}.
\end{equation}

For general increasing lists with
$H(Q_{l,i}\mid P_{l,i})\le\xi$, change from
$P$ to $P\vee Q$ one index at a time in decreasing
order of $i$, in all trials together. Each change
is interlacing, since the next entry, if present,
has already been replaced. By~\eqref{eq:interlacemove} the change
per index is at most $\beta\sqrt{j\xi}/w$, hence
at most $\beta\sqrt{j\xi}$ in total. If the reverse
conditional bounds also hold, then
\begin{equation}\label{eq:smallmove}
          d_1(F_j(P),F_j(Q))\le 2\beta\sqrt{j\xi}.
\end{equation}

For increasing lists on $0,\ldots,2w$ denote
the odd sublists by $P^o,Q^o$. Suppose in every
trial, suppressing $l$, that
\[
  H(Q_i\mid P_{i+1}),\ H(P_i\mid Q_{i+1})\le\xi
       \quad(i<2w),\qquad H(Q_{2w}\mid Q_0)\le\Theta .
\]
Then
\begin{equation}\label{eq:oddmove}
 d_1(F_j(P^o),F_j(Q^o))\le
            2\beta\sqrt{j\xi}+\frac{2\beta}{w}\sqrt{j\Theta}.
\end{equation}
Indeed, use the five lists with entries
\[
 P_{2i+1},\quad P_{2i+1}\vee Q_{2i},\quad
 P_{2i+1}\vee Q_{2i+2},\quad Q_{2i+2},\quad Q_{2i+1}.
\]
The first and third changes are bounded by
$\beta\sqrt{j\xi}$ each by the one-sided argument.
The middle two lists involving joins interlace,
and the sum of the entropy increments in a trial is
bounded by
$\sum_{i<w} H(Q_{2i+2}\mid Q_{2i})\le\Theta$
by conditioning and the chain rule. For the final
change in reverse order the same assertion follows
by nesting. Apply~\eqref{eq:interlacemove} to both.

\subsection{One test for all candidates}\label{sub:generic53-3}

\sectionopening{In this subsection, we give conditions under which the same
binary observation distinguishes two classes of distributions in
Proposition~\ref{prop:decode}.}

In a trial fix partitions $A_i,B_i$, $0\le i<m_0$.
Consider a finite family of candidates with possibly
different systems realizing the same $A_i,B_i$.
For each candidate suppose there are chains
$P_{a,i}$, $0\le i\le m_0$, with trivial starts
and mutually independent terminal partitions.
Distinguish the chain with index $0$ and suppose
\begin{equation}\label{eq:fixedtests}
 \begin{split}
       A_i&=\bigvee_a P_{a,i},\qquad
       B_i=P_{0,i+1}\vee\bigvee_{a\ne0}P_{a,i},\\
       D&=P_{e,m_0},\qquad H(P_{0,m_0})=V_0>0 ,
 \end{split}
\end{equation}
where $e,D$ depend on the candidate and $V_0$ is
fixed.

\begin{lemma}\label{lem:fixedbit}
If $\beta^2 V_0\ge 80$, there is one binary test
on this trial with probability of one at least
$2/3$ for $e=0$ and at most $1/3$ for $e\ne0$,
under any cuts of total integral one within
$d_1$-distance $1/6$ of the candidate's density
for the constant list $D$.
\end{lemma}
\begin{proof}
In each model
\[
           Z_*=\sum_{i<m_0}(Y_{B_i}-Y_{A_i})
\]
is the terminal sum on the distinguished chain.
Weighting the law by
$\exp(\beta Y_D-\beta^2 H(D)/2)$, as
in~\eqref{eq:flagtilt}, preserves its variance
$V_0$ and gives mean $\beta V_0$ if $e=0$, zero
otherwise, by completing the square and
independence. Thus $Z_*\ge\beta V_0/2$ has
probability at least $19/20$ or at most $1/20$,
respectively, by the second moment bound
$4/(\beta^2 V_0)$.

We realize a test using only the assigned
cuts. Choose indicators of rational level sets for all
the $Y_{A_i},Y_{B_i}$ on a finite grid. List all
subsets $S_1,\ldots,S_d$ of the indices of these indicators by
decreasing cardinality, breaking ties arbitrarily.
For $0\le k\le d$ use the subspace
\[
            L_k=\sum_{h\le k}
                         \bigcap_{j\in S_h} U_j ,
\]
where $U_j$ is the cut of the $j$-th indicator, and the empty
intersection is $W$. In each model $L_k$ is the
image of the event that the indices at which the indicator is
$1$ form one of the first $k$ subsets, since every
strict superset of $S_h$ occurs before $S_h$. Thus the
increment of the mass of the candidate's density
on $L_{k-1}\subseteq L_k$ is the tilted probability
of precisely pattern $S_k$, by integration over
the levels. Repeated subspaces may be omitted.

On this interval take the indicator of the event above, with the
coordinates rounded down to the nearest point of the grid and
restricted to its endpoints outside the grid. As the mesh
tends to zero and the range increases to the whole
line, these decisions converge almost surely,
since the tilted $Z_*$ has a continuous law. As
there are finitely many candidates, a single grid
gives chances $>5/6$ and $<1/6$ respectively; the
resulting test is supported on this trial. Now apply~\eqref{eq:flagLone}.
\end{proof}

\section{Arithmetic digits and the density estimate}
\label{sec:digits}

\sectionopening{In this section, we use the arithmetic action of
Proposition~\ref{prop:colour} to construct partitions which distinguish the
prescribed sets and vary little under a finite set of translations.}

\begin{theorem}\label{th:digitmass}
For the probability action of
Proposition~\ref{prop:colour}, Hypothesis~\ref{hyp:gaussianflags}
implies Hypothesis~\ref{hyp:sepmass} in the same operator
ring.
\end{theorem}

We give the arithmetic construction of \textit{constantterm} \cite{CT}
with explicit bounds for separation and transport: the binary
test distinguishes points of different colours, while each
listed group element changes the density little in the
distance~\eqref{eq:flagLone}. The partitions retain both
ends of long blocks of digits, so a transformed entry is
recovered from a slightly longer block, up to an
exponentially small exceptional probability.

\subsection{Finite coordinates for the colours}\label{sub:generic54-1}

\sectionopening{In this subsection, we reduce the separation of colours in
Hypothesis~\ref{hyp:sepmass} to the separation of finitely many local
coordinates.}

Fix $T\ni1$, the colours and $\delta>0$ as in
Hypothesis~\ref{hyp:sepmass}. Choose
\[
            0<\eta<1,\qquad (1+4|T|)\eta\le\delta .
\]
Write $\gamma\omega=T_\gamma\omega$ and denote
the cocycle $b(\gamma,\omega)$
of~\eqref{eq:meascoord} by $\mathfrak a(\gamma,\omega)$.
Choose a finite symmetric set $S\subset\Lambda\times\Gamma$
containing one such that
\[
     E_0=\{\omega:\mathfrak a(\gamma,\omega)\in S
                      \text{ for every }\gamma\in T\},
                  \qquad \mu(E_0)\ge1-\eta ,
\]
using countability of $\Lambda\times\Gamma$ and
$|T|<\infty$. Take a finite Borel partition $\mathcal C$ refining
the specified colours, $E_0$ and all tests
$\mathfrak a(\gamma,\omega)=g$ for these $\gamma$
and $g\in S$.

By the compact restriction in the proof of
Proposition~\ref{prop:colour}, choose a compact
$\Omega_0$ of measure at least $1-\eta$, finitely
many coordinate vectors $u_v$ from~\eqref{eq:meascoord}
and numbers $K\ge1$, $\Delta>0$ as follows, where
$v$ is a coordinate index and $r\ge1$ the size of
the list (adding a vector if necessary). The vectors take values in $F_v^{d_v}$
where $F_v=\R$ or $\Q_\ell$, with
$|\ell|_\ell=\ell^{-1}$, and
\begin{equation}\label{eq:arithshift}
           u_v(\gamma\omega)=A_{v,\mathfrak a(\gamma,\omega)}
                                            u_v(\omega)
\end{equation}
for rational matrix representations $A_{v,g}$.

On $\Omega_0$ all entries have norm at most $K$.
For $\omega,\omega'\in\Omega_0$ of distinct colours
in $\mathcal C$,
\begin{equation}\label{eq:arithapart}
        |u_{v,i}(\omega)-u_{v,i}(\omega')|_v\ge 2\Delta
                              \quad\text{for some }v,i .
\end{equation}
If $\Omega_0$ meets only one colour take any
$\Delta>0$. Both $\Omega_0$ and the list
are chosen before any digit parameters.

\subsection{Truncations and permutations}\label{sub:generic54-2}

\sectionopening{In this subsection, we choose digit partitions on which the
transformations of Proposition~\ref{prop:colour} can be compared with
permutations of finite sets.}

Work at one $v$, suppressing it in $d,F,A_g$.
Use an integer base $b\ge2$, a power of $\ell$
if $F=\Q_\ell$, to be prescribed below.
At level $j\ge0$ put
\[
 \begin{array}{lll}
 F=\R:      & [z]_j=b^{-j}\lfloor b^j z\rfloor,
                       & h_j=b^{-j-1},\\
 F=\Q_\ell: & [z]_j\in\Z[1/\ell]\cap[0,b^j),\
           z-[z]_j\in b^j\Z_\ell, & h_j=b^j .
 \end{array}
\]
The local representative exists uniquely: clear
a power of $\ell$ in the denominator and take the
least nonnegative integral residue at the resulting
precision.

These Borel maps satisfy
$|z-[z]_j|_v\le b^{-j}$, and finer truncations determine
coarser ones. In both cases
\[
       [z]_{j+1}-[z]_j=d_j(z)h_j,\qquad
       d_j(z+a h_j)\equiv d_j(z)+a\pmod b\quad(a\in\Z)
\]
with digits $d_j(z)\in\{0,\ldots,b-1\}$, by the
floor and residue rules respectively. On a ball of radius $Cb^{-j}$, $C\ge1$, the
truncation at $j$ has at most
$B(C)=\lceil 2C+3\rceil$ values: in the real case
count the mesh intervals meeting the ball;
in the local case the index of the subgroup of
radius $b^{-j}$ in the largest one of radius at
most $Cb^{-j}$ is at most $C$.

Take $s\ge2$ divisible by $b$ and by all denominators
of entries of $A_g,A_g^{-1}$, $g\in S$. Use a
large integer $N\ge2$ and set
\[
       m_0=N^4,\qquad w=N^2,\qquad M=s^{2m_0},\qquad
       X_v=\{0,\ldots,M-1\}^{d+1}.
\]
Give $X_v$ the uniform law. For $x=(x_0,\bar x)$
with covector $\bar x=(x_1,\ldots,x_d)$ and a column
$z\in F^d$ write
\[
     Z_z(x)=\lambda(x_0+\bar x z),\qquad
       \lambda=
       \begin{cases}1/M& (F=\R),\\ 1&(F=\Q_\ell).\end{cases}
\]
Let $\tau_g$ fix $x_0$ and act on the covector by right
multiplication by $A_g^{-1}$ modulo $M-1$ with
representatives $0,\ldots,M-2$, unless the covector
has an entry $M-1$, in which case fix it. Since the
denominators are invertible modulo $M-1$ and so is
the matrix over that ring, $\tau_g$ is a permutation,
and the order on the covectors gives
\begin{equation}\label{eq:rowperm}
       \tau_{gh}=\tau_g\circ\tau_h\qquad(g,h,gh\in S).
\end{equation}

On $\Omega_0$ take the rounded column
$z=z_v(\omega)=[u_v(\omega)]_{2m_0}$ entrywise,
extended by one occurring value elsewhere; each
entry has norm $\le K+1$ and error $\le b^{-2m_0}$
on $\Omega_0$. Keeping
the zeroth truncation and $2m_0$ digits gives
a finite set $\mathcal U_v$ with
\begin{equation}\label{eq:alphabet}
    \log|\mathcal U_v|\le C_{1,v}N^4,\qquad
       C_{1,v}=d\big(\log B(K)+2\log b\big).
\end{equation}
Define increasing partitions $P_{z,i}$ of $X_v$,
$0\le i\le 2w$, according to the value, for $a=iN$, of
\begin{equation}\label{eq:ends}
      \left(\big(x_j\bmod s^a,\lfloor x_j/s^{2m_0-a}\rfloor\big)_
                          {1\le j\le d},\
                           [Z_z(x)]_{m_0+a}\right).
\end{equation}

Here $a\le 2N^3\le m_0$; $P_{z,0}$ is the partition by
$[Z_z]_{m_0}$ alone. The added end blocks and digits
give
\begin{equation}\label{eq:digitscost}
       H(P_{z,2w}\mid P_{z,0})\le C_{2,v}N^3,\qquad
            C_{2,v}=4d\log_2 s+2\log_2 b .
\end{equation}

\subsection{Carries under a change of coordinates}\label{sub:generic54-3}

\sectionopening{In this subsection, we bound the conditional entropy arising
from carries under a change of coordinates and prove~\eqref{eq:arithmove}.}

For $\omega,\gamma\omega\in\Omega_0$ with
$g=\mathfrak a(\gamma,\omega)\in S$, write $z,z'$
for their respective rounded data. We claim, for
all $i<2w$ and sufficiently large $N$,
\begin{equation}\label{eq:arithmove}
 \begin{gathered}
 H(P_{z',i}\circ\tau_g\mid P_{z,i+1}),\
 H(P_{z,i}\mid P_{z',i+1}\circ\tau_g)\le\xi_N,\\
          \xi_N=C_3(1+N^4)2^{-N},
 \end{gathered}
\end{equation}
where $\circ$ denotes pullback and $C_3$ depends
only on the finite list of places and matrices,
the bases and the integers $s$.

Put $a=iN$ and $t=2m_0-a-N$. For points
$x,\widetilde x$ with equal end blocks at $i+1$,
the integral covector $L=\overline{\widetilde x}-\bar x$
is divisible by $s^{a+N}$ and has each ordinary
absolute value $<s^t$. Let $C_4\ge1$ bound the
maximum real absolute column sum for all the
matrices and their inverses. Remove covectors with
any entry $M-1$ and covectors with a transformed entry
within $C_4s^t+2$ of a multiple of $s^{t+N}$ in
the usual integer metric. The removed probability
is bounded by
\[
           \frac{d}{M}+d\,\frac{2C_4s^t+5}{s^{t+N}},
\]
since the transformed covector is uniform and
$s^{t+N}$ divides $M$.

On retained points with
equal finer blocks, $L A_g^{-1}$ is an integer
covector divisible by $s^a$, by the choice of $s$ and
$N\ge1$, with entries of absolute value
$\le C_4s^t$. This covector equals the difference of the transformed
covectors modulo $M-1$. Adding it to the first transformed
covector crosses no multiple of $s^{t+N}$, in particular
neither $0$ nor $M$, and cannot reach $M-1$; so
it is the actual difference, and the transformed end
blocks agree at $i$.

Suppose also that the finer $Z_z$ truncations
agree. The transformed difference of $Z_{z'}$
values differs from the original $Z_z$ difference by
\[
                 \lambda L(A_g^{-1}z'-z).
\]
Every entry of $\lambda L$ has norm $\le1$
in $F$. By~\eqref{eq:arithshift} and rounding,
this error has norm at most $C_5 b^{-2m_0}$ with
$C_5$ depending only on the finite list of local
matrix norms and the dimensions. Thus the
transformed difference has norm at most
$C_6 b^{-(m_0+a+N)}$ with $C_6=1+C_5$, since
$a+N\le m_0$. In the local case this gives equal
truncations at $m_0+a$ once $b^N\ge C_6$. In the
real case remove also points at which the transformed
$Z_{z'}$ lies within $C_6 b^{-(m_0+a+N)}$ of a
multiple of $b^{-(m_0+a)}$.

Given the transformed covector, $x_0$ gives a
uniform translated mesh of step $1/M$ over a unit
interval. Modulo
$b^{-(m_0+a)}$ there are $M/b^{m_0+a}$ equally
likely positions, so the excluded probability
is at most $(2C_6+2)b^{-N}$, since
$b^{m_0+a+N}\mid M$, giving equal coarser
truncations on the remaining pairs.

Thus after deletion of a set of probability
$e\le C_7 2^{-N}$ the transformed value at $i$ is constant on
each finer atom at $i+1$. Adjoining the indicator of
the omitted set to this value, the conditional
entropy in the first direction is at most
\[
       -e\log_2 e-(1-e)\log_2(1-e)+e\log_2|X_v|
         \le \frac{e\log(1/e)+e}{\log 2}
                         +2e(d+1)N^4\log_2 s,
\]
with the continuous convention at zero. This gives
the first bound of~\eqref{eq:arithmove}, using
monotonicity of $e\log(1/e)+e$ for $0<e<1$.
For the reverse bound apply the same computation
to $A_g^{-1}$ acting in reverse and pull back by
$\tau_g$, which preserves entropy; the calculation
uses only the coordinate identity and the bounds at
the two points.

\subsection{A test for a coordinate difference}\label{sub:generic54-4}

\sectionopening{In this subsection, we construct partitions to which
Lemma~\ref{lem:fixedbit} applies whenever a specified coordinate
distinguishes two cells.}

Fix a reference $u_0=u_v(\omega_0)$, $\omega_0\in\Omega_0$,
and put
\[
       \zeta_0=Z_{u_0}(x),\qquad
       \zeta_j=\lambda x_j\quad(1\le j\le d).
\]
The first $m_0$ digits of all these variables are
independent uniform base-$b$ digits. For the covector
entries this follows from $b^{m_0}\mid M$. Given
the covector, in the real case $\zeta_0$ is a
translated uniform mesh modulo one, with exactly
$M/b^{m_0}$ points in each half-open interval of
length $b^{-m_0}$. In the local case subtracting
the zeroth truncation leaves $x_0$ translated by
a fixed integral element of $\Z_\ell$, which
gives uniform residues modulo $b^{m_0}$. Thus
the conditional law of this first block does not
depend on the covector.

Let $A_i$ be the partition by the first $i$ digits of every
variable, $B_i$ these and the next digit of $\zeta_0$,
for $0\le i<m_0$; these are the fixed partitions
in~\eqref{eq:fixedtests}. Classify the rounded $z$
satisfying either of
\begin{equation}\label{eq:digitclasses}
 \begin{array}{ll}
 (+)& |z_j-u_{0,j}|_v\le1/b\quad\text{for all }j,\\
 (-)& |z_j-u_{0,j}|_v\ge\Delta/2\quad\text{for some }j .
 \end{array}
\end{equation}
Require $1/b<\Delta/2$. Put $c_0=1$,
$c_j=z_j-u_{0,j}$ for $j\ge1$. Use $e=0$ in
$(+)$ and choose one indicated $e\ne0$ in $(-)$.
For $a_j=c_j/c_e$ we have
\[
             a_e=1,\qquad Z_z/c_e=\sum_{j=0}^d a_j\zeta_j .
\]
With $R_0=\max(1,2/\Delta)$,
$A_0^*=(2K+2)R_0$ and $L_0=1+d(K+1)$,
\[
     |1/c_e|_v\le R_0,\qquad |a_j|_v\le A_0^*,\qquad
         |\zeta_j|_v,\ |Z_z|_v\le L_0 .
\]
In $(+)$, $|a_j|_v\le1/b$ for $j\ne0$.

Change only the digit of coordinate $e$ at each
position $i$, to
\begin{equation}\label{eq:digitreplace}
 d_i\left(\sum_{j=0}^d a_j
             \big([\zeta_j]_{\nu_j(i)}-[\zeta_j]_0\big)\right),
 \qquad
 \nu_j(i)=\begin{cases}i&e=0,\ j\ne0,\\
                       i+1&\text{otherwise}.
          \end{cases}
\end{equation}
The differences of truncations use only the
specified digits. Given all preceding digits and
all other current digits, the map on the old
$e$-digit is a translation modulo $b$, by the digit
rule and $a_e=1$. So the finite arrays are permuted
bijectively (invert in increasing order of
positions). This preserves all $A_i$. It
preserves $B_i$ too, since when $e=0$ the changed
digit uses only earlier digits and the current
digit of $\zeta_0$, and when $e\ne0$ this latter
digit stays unchanged.

For the new independent blocks let $P_{a,i}$ be the partition by
the first $i$ digits of block $a$ and put
$D=P_{e,m_0}$. This proves~\eqref{eq:fixedtests}
for the same $A_i,B_i$ throughout, with
$H(D)=V_0=m_0\log_2 b$.
We claim the simultaneous bound
\begin{equation}\label{eq:digitread}
     H(D\mid P_{z,0}),\ H(P_{z,0}\mid D)
                        \le C_{*,v}\,m_0
\end{equation}
with $C_{*,v}$ independent of $b,s,N$.

Given $[Z_z]_{m_0}$, consider the additional data
$([\zeta_j]_0)_{0\le j\le d}$. These zeroth truncations satisfy
\[
    H\bigl(([\zeta_j]_0)_{0\le j\le d}\bigr)
            \le (d+1)\log_2 B(L_0).
\]
The expression inside $d_i$
in~\eqref{eq:digitreplace} differs from
\[
            [Z_z]_{m_0}/c_e-\sum_j a_j[\zeta_j]_0
\]
by norm at most $L_1 b^{-(i+1)}$ with
$L_1=(d+1) A_0^*+R_0$, since truncation at $i$
instead of $i+1$ occurs only with coefficients of
norm $\le1/b$. Hence, the given data being fixed,
the cut at $i+1$, and so the changed digit, has at
most $B(L_1)$ values. Thus
\[
       H(D\mid P_{z,0})\le(d+1)\log_2 B(L_0)+m_0\log_2 B(L_1).
\]
Conversely $H(P_{z,0})\le H(D)+\log_2 B(L_0)$ by
recording the bounded zeroth truncation and $m_0$
digits. Expanding the joint entropy in both orders
gives~\eqref{eq:digitread} with
\[
        C_{*,v}=(d+2)\log_2 B(L_0)+\log_2 B(L_1).
\]

\subsection{Choosing the parameters in order}\label{sub:generic54-5}

\sectionopening{In this subsection, we choose the bases and the number of
trials so that the hypotheses of Lemma~\ref{lem:fixedbit} and
Proposition~\ref{prop:decode} hold simultaneously.}

Take $C_*\ge1$ with $C_*\ge C_{*,v}$ for all $v$, and
choose the bases with
\begin{equation}\label{eq:largebases}
           1/b_v<\Delta/2,\qquad \log_2 b_v\ge23040 C_* ,
\end{equation}
and then the corresponding $s_v$. On $\Omega_0$
choose a finite partition $\mathcal B$ into
nonempty Borel cells refining $\mathcal C$ with
the diameter of each entry of $u_v$ less than
$\min(\Delta,1/(2b_v))$ on each cell (by
sufficiently fine truncations of the bounded vectors),
independently of $N$ and of the number of trials. Take
\[
        C_2=\max_v C_{2,v},\qquad
                  \beta=(288 C_* N^4)^{-1/2}.
\]
For $C_2\le C_*N$, the two conditional entropies
between $D$ and every odd $P_{z,i}$ are bounded by
$2C_*N^4$: $P_{z,i}$ refines $P_{z,0}$,
so the first bound in~\eqref{eq:digitread} persists
and the reverse bound increases at most by the
entropy bound in~\eqref{eq:digitscost}.

By~\eqref{eq:smallmove} for a single trial the
density of the odd list is within
$2\beta\sqrt{2C_*N^4}=1/6$ of that for the constant
list $D$, and $\beta^2 V_0\ge80$
by~\eqref{eq:largebases}; so Lemma~\ref{lem:fixedbit}
gives a single test distinguishing all
the data of the two kinds in~\eqref{eq:digitclasses}.
The argument applies after pulling every partition
in a trial back by any fixed permutation of $X_v$,
since it uses only preservation of the identities
for initial segments and of the distributions; no
ring automorphism implementing it is needed.

Now take $R,L,D_*$ as in Proposition~\ref{prop:decode}
for $\mathcal B,\mathcal C,r,\eta$. Choose a positive
integer $k_0\ge D_*(1+\sum_v C_{1,v})$ and take
$n=k_0 N^4$ trials, repeating the $r$ places cyclically.
Put
\[
 \mathcal U=\prod_v\mathcal U_v,\qquad
 \mathcal Y=\prod_v\operatorname{Sym}(X_v),\qquad
   \sigma_g y=(\tau_{g,v}\circ y_v)_v\quad(g\in S).
\]
Each place occurs once in the two products,
regardless of $n$. Thus
$n\ge D_*(1+\log|\mathcal U|)$ by~\eqref{eq:alphabet},
and $\sigma_g\sigma_h=\sigma_{gh}$ on the triples
of~\eqref{eq:rowperm}.

Write $u(\omega)$ here for the tuple of rounded
columns. Use disjoint trial supports as in
Section~\ref{sec:gaussianflags}. At a trial for
$v$ take the odd list of $P_{z,i}\circ y_v$
with $z=z_v(\omega)$, for the density
\eqref{eq:flagtilt}. Denote the product of the
first $j$ densities by $F_{j,y,u(\omega)}$.
At $\gamma\omega\in\Omega_0$ with
$\omega\in\Omega_0$ and $g=\mathfrak a(\gamma,\omega)\in S$
the corresponding lists for $\sigma_g y$ use
$P_{z',i}\circ\tau_{g,v}\circ y_v$. Equations
\eqref{eq:oddmove}, \eqref{eq:digitscost}
and~\eqref{eq:arithmove} give, simultaneously
for $0\le j\le n$,
\begin{equation}\label{eq:allprefixmove}
 \begin{aligned}
 d_1(F_{j,y,u(\omega)},F_{j,\sigma_g y,u(\gamma\omega)})
      &\le 2\beta\sqrt{j\xi_N}
                   +2\beta N^{-2}\sqrt{j C_2 N^3}\\
      &\le 2\sqrt{\frac{k_0}{288 C_*}}
                           \left(\sqrt{\xi_N}+\sqrt{C_2/N}\right).
 \end{aligned}
\end{equation}
Choose $N$ sufficiently large \emph{after} $k_0$
so that this bound is $\le\eta$, the preceding
requirements hold, and
$b_v^{-2m_0}\le\min(1/(2b_v),\Delta/2)$ for all $v$.

For two fine cells of different colours choose one
representative in each. By~\eqref{eq:arithapart}
some place separates them in an entry by at least
$2\Delta$. Take the first representative as
reference at that place; the diameter and rounding
bounds put every datum of the first cell in $(+)$
and of the second in $(-)$. Each block of $r$
consecutive trials contains this place. Thus the tests
just constructed satisfy the precise hypotheses of
Proposition~\ref{prop:decode} for each $y$.

\subsection{Rounding, transport and total mass}\label{sub:generic54-6}

\sectionopening{In this subsection, we replace the densities by finite flags
and estimate the resulting error in the transport inequalities of
Hypothesis~\ref{hyp:sepmass}.}

In each trial replace the density $f$ by the
finite flag for the weight
\[
                   f^{[h]}=\min(h,\lfloor hf\rfloor/h).
\]
This uses the old cut at $k/h$ throughout
$((k-1)/h,k/h]$ for $1\le k\le h^2$ and zero
above $h$, so the flag stays on the designated
trial support and lies below the original at every
threshold. Its mass loss is at most
$1/h+\mathbb E(f-h)_+$, tending to zero by integrability.
Choose a single positive integer $h$ so large that
each loss is $\le\eta/n$, possible since all
lists of trials, data and permutations are finite. The products $\alpha_{j,y,u}$ of the
first $j$ rounded flags have weights in
$h^{-j}\Z\cap[0,h^j]$. Their cuts lie below
$F_{j,y,u}$ by the product rule and their masses
lie in $[(1-\eta/n)^j,1]\subset[1-\eta,1]$, also
for the empty product.

Take $V$ to consist of the occurring pairs of
datum and fine cell on $\Omega_0$, and let $p_v$ be
the measure of the set where $v\in V$ occurs; thus
$\sum_vp_v=\mu(\Omega_0)$ (no renormalization).
Proposition~\ref{prop:decode} gives a common $j$
satisfying~\eqref{eq:commonprefix}. Set
\[
     B=\bigoplus_{y\in\mathcal Y} W,\qquad H=h^j,\qquad
     J=\{1,\ldots,H^2\},\qquad m=H|\mathcal Y|.
\]
For $l\in J$ put
\[
       X_l(\omega)=\bigoplus_y(\alpha_{j,y,u(\omega)})_{l/H}
                           \quad(\omega\in\Omega_0),
\]
and $X_l=0$ elsewhere. Integrating the step flags
gives
$(1-\eta)m\le\sum_l\ell X_l(\omega)\le m$
on $\Omega_0$.

If $\mathfrak a(\gamma,\cdot)$ takes the specified
value $g\in S$ on $C\in\mathcal C$, let $g_{\gamma,C}$
send summand $y$ identically onto summand $\sigma_g y$.
Use the identity if no such value occurs; thus
$g_{1,C}=1$. Put
\[
    E_1=\bigcap_{\gamma\in T}\gamma^{-1}(E_0\cap\Omega_0),
    \qquad
    X'_l(\omega)=\bigcap_{\gamma\in T}
             g_{\gamma,C(\omega)}^{-1} X_l(\gamma\omega)
                                     \quad(\omega\in E_1),
\]
and $X'_l=0$ elsewhere. Since $1\in T$,
$X'_l\subseteq X_l$; all families are finite-valued
and Borel. On $E_1$ the multiplication law on
all of $B$ for each listed triple follows
from~\eqref{eq:rowperm} and the cocycle identity,
since the original and every required intermediate
point lie in $E_0$. Outside $E_1$
the primed subspaces vanish, so
\eqref{eq:masstransport} holds throughout.

For $U\subseteq U_0$ and $V\subseteq V_0$ write
$\operatorname{ex}(U,V)=\ell U-\ell(U\cap V)$.
Then
\[
    \operatorname{ex}(U,V)
           \le \partial(U_0,V_0)+\ell V_0-\ell V .
\]
The left side increases on replacing $U$ by $U_0$,
and intersecting with $V$ instead of $V_0$ increases it by
at most $\ell(V_0/V)$. Apply this at each threshold
to the original and translated rounded flags on
corresponding summands, below their exact flags
in~\eqref{eq:allprefixmove}. The integrated right
side is $\le2\eta$, and the integrated excess is
$1/H$ times the sum over the $H^2$ respective cuts. Summing in $y$ and
$\gamma$ gives a loss of at most $2\eta |T|m$
on $E_1$, since codimensions in an intersection
are subadditive, and $\mu(\Omega\setminus E_1)\le2|T|\eta$
by invariance and the union bound. Consequently
\[
        \int\sum_l\ell X'_l\,d\mu
                         \ge (1-(1+4|T|)\eta)m ,
\]
which gives~\eqref{eq:masstotal}.

\subsection{The density inequality for arbitrary test subspaces}\label{sub:generic54-7}

\sectionopening{In this subsection, we pass from the estimates on the
separate summands to the density inequality in Theorem~\ref{th:digitmass}.}

For a mass on a direct sum given by a nonnegative
combination of intersections with block diagonal
subspaces, the peak is the sum of the separate
peaks. Indeed, order the summands and take the
successive images $D_y$ of an arbitrary test $D$
by intersecting $D$ with each partial sum and projecting onto
the last summand of that sum. The kernel is the intersection
with the preceding partial sum, so
$\ell D=\sum_y\ell D_y$. For a block subspace
$\bigoplus L_y$ the successive images of its
intersection with $D$ lie in $D_y\cap L_y$.
This proves $\le$; direct sums of separate tests
give equality.

The $y$-summand of $f$ in
Hypothesis~\ref{hyp:sepmass} is
$H\sum_{v\in V}p_v a_{\alpha_{j,y,u(v)}}$ by
the step integration, and for $f_C$ one replaces
$p$ by $p^C$. Use $P_{Ha}(t)=H P_a(t/H)$ and
change variables; the linear terms
of~\eqref{eq:peakentropy} cancel, as do the
individual terms in~\eqref{eq:deficiency}, giving
\[
 \int_0^\infty\left(P_f(t)-\sum_C P_{f_C}(t)\right)\frac{dt}{t}
       = H\sum_y\left(D_{j,y}(p)-\sum_C D_{j,y}(p^C)\right)
       \le 2\eta m
\]
by~\eqref{eq:commonprefix}, with the same
$m=H|\mathcal Y|$ as in the length estimate. This proves~\eqref{eq:massentropy} and completes
the proof of Theorem~\ref{th:digitmass}.\hfill$\square$

\section{A polynomial separating the exchange matrix}
\label{sec:exchange}\label{part:generic9}

\sectionopening{In this section, we construct a polynomial obstruction to the
matrix decompositions that occur in the proof of
Theorem~\ref{th:exchangegap}.}

We turn to the existence problem in
Hypothesis~\ref{hyp:gaussianflags}. We use the route
of \textit{constantterm} \cite{CT} from exchange matrices to
flags on many copies of a vector space. To start
it we give a six-point construction using the
spectral flat theorem of OpenAI with community
contributions. The essential uniformity here is in
an extra dimension $d$ which may be arbitrarily
large even at fixed $N$.

\subsection{The planar tensor estimate}\label{sub:generic55-1}

\sectionopening{In this subsection, we deduce the estimates for
Lemma~\ref{lem:exchangepoly} from the planar case of the spectral flat
theorem.}

In this and the following construction sections
logarithms of cardinalities and entropies are to
base two. Work over $K=\mathbf F_p$. For a finite
set of $\ge2$ points of $\R^2$, give each point one
tensor factor of finite dimension over $K$ (compare Strassen's asymptotic spectrum \cite{Str88}). We use
the following instance of \cite[Theorem 1.2, p.~4,
with the definitions of \S\S2.1--2.2, pp.~8--9]{OAI}.

There is a single function $F$ on the tensors for
this set of points with values in $\R_{\ge0}$
and a scale $\delta>0$ as follows.
\begin{enumerate}
\item $F(0)=0$, $F(1)=1$, where $1$ is the unit
tensor in one-dimensional spaces, and applying a
linear map at each point does not increase $F$.
\item $F$ multiplies on tensor products with
factors regrouped at each point and adds on
direct sums with the blocks separated at every point.
\item A \emph{wire} of dimension $a$ between
$x,y$ means the tensor $\sum_{i=1}^a e_i\otimes e_i$
at these two points, with a unit at every other point.
For $T\ne0$ put $\mathfrak p(T)=\delta\log_2 F(T)$.
For the wire $T$ of dimension two, $\mathfrak p(T)=|x-y|$.
\end{enumerate}

Indeed, the theorem gives the spectral flat in
dimension two over every field; restrict the
placement to the indicated set of positive diameter.
The definition of spectral space gives the common
scale and function. This import uses
only a finite field, including $p=2$, for which
the proof closes in \cite[p.~85]{OAI} before any
transfer to other fields.

Every nonzero tensor restricts to $1$ (select one
nonzero entry and rescale). For a wire $T$ of
dimension $a$, $\mathfrak p(T)=|x-y|\log_2 a$: tensoring
wires multiplies dimensions and restriction can
decrease dimension, so squeeze $a^l$ between the two consecutive
powers of two enclosing it and divide the resulting bounds by $l$.
The diagonal tensor of dimension two on all points has
$\mathfrak p$-value $\delta$ by additivity. It is a restriction
of the product of binary wires along any spanning tree:
at each vertex keep only the terms for which all incident
indices agree and retain their common index.
Thus $\delta$ is bounded above by the length of
each such tree, as in \cite[(2.1), p.~9]{OAI}.

\subsection{A uniform polynomial separation}\label{sub:generic55-2}

\sectionopening{In this subsection, we show that the polynomial in
Lemma~\ref{lem:exchangepoly} separates the exchange matrix for every
multiplicity $d$.}

Write $[a]=\{1,\ldots,a\}$ for positive integers.
Fix an integer $q\ge100$ and set
\[
     N=2^q,\qquad J_*=\lfloor 2^{\sqrt q/2}\rfloor,\qquad
            \epsilon_*=2^{-20}.
\]
On $K^N\otimes K^N\otimes K^d$ let $S_d$ exchange
the first two factors, acting identically on the
third.

\begin{lemma}\label{lem:exchangepoly}
For each $d\ge1$ there is a homogeneous polynomial
over $K$ in the entries of a matrix of size $N^2d$
taking value one at $S_d$ and vanishing on
\begin{equation}\label{eq:exchangeclass}
      \sum_{\nu=1}^{J_*}W_\nu\otimes A_\nu+E,\qquad
      W_\nu\in M_N,\quad A_\nu\in M_{Nd},\quad
      \operatorname{rank} E\le\epsilon_* N^2d
\end{equation}
over every extension of $K$; the degree may depend
on $d$.
\end{lemma}
\begin{proof}
Take $s=3/\sqrt q$ and use the points
\[
 x=(-1,s),\quad x'=(1,s),\quad y=(-1/2,0),\quad
 y'=(1/2,0),\quad z=(0,s),\quad o=(0,0).
\]

The tree $xz,x'z,yo,y'o,zo$ gives
$\delta\le3+s\le3.3$. Group the first indices
at $x,y$ of sizes $N,Nd$ and the column indices
at $x',y'$ of the same sizes respectively. Use
unit output spaces at $z,o$. Put
$h=\lfloor\epsilon_* N^2d\rfloor\ge1$, and use the
following three products of wires (dimensions in
parentheses).
\[
 \begin{array}{c|l}
 X& xy'(N),\quad yx'(N),\quad yy'(d)\\
 P& xz(N),\quad x'z(N),\quad yo(Nd),\quad y'o(Nd),\quad zo(J_*)\\
 E_0& xy(N),\quad x'y'(N),\quad yy'(h)
 \end{array}
\]
The first is the tensor of $S_d$. In the second,
use the entries of the tables $W_\nu,A_\nu$ as
the two local functionals at $z,o$, respectively,
where the index on $zo$ selects the common summation index
$\nu$. Contracting gives the sum of tensor products
in~\eqref{eq:exchangeclass}. In the third write
$E=GH$ through an $h$-dimensional space.

At $y$
map the indices $(i,\alpha)$ of the two tensor factors of dimensions $N,h$
to the $Nd$ output with coefficients
$G_{(i,j),\alpha}$ for the output index $j$.
At $y'$ use $H_{\alpha,(i',j')}$ in the same way.
This realizes the arbitrary rank error. So
all of~\eqref{eq:exchangeclass} is obtained by
local maps from $V=P\oplus E_0$, by identifying
the output blocks at each point.

For $t=\log_2 d$ we have
\[
 \begin{aligned}
       \mathfrak p(X)&=3q\sqrt{1+4/q}+t,\\
       \mathfrak p(P)&=3q+t+s\log_2 J_*\le3q+t+3/2,\\
       \mathfrak p(E_0)&\le q\sqrt{1+36/q}+2q+t-20
                                              \le3q+t-2 .
 \end{aligned}
\]
The difference $\mathfrak p(X)-(3q+t)$ is
$12/(\sqrt{1+4/q}+1)>5.8$. Hence both $\mathfrak p(P)$
and $\mathfrak p(E_0)$ are less than $\mathfrak p(X)-\delta$,
so $F(V)=F(P)+F(E_0)<F(X)$, uniformly in $d$
since $t$ enters all three expressions equally.

For the polynomial conclusion give the local maps
independent indeterminates and let $L$ denote their
tensor product. With $B$ variables, $(LV)^{\otimes l}$
has at most $(l+1)^B$ coefficient tensors. Each
is itself a local image of $V^{\otimes l}$, since
the variables at distinct points are disjoint and
one can take the specified coefficient in each
tensor power of a local map. If $X^{\otimes l}$
lay in their $K$-span we would have
\[
                      F(X)^l\le(l+1)^B F(V)^l,
\]
since a scalar may be absorbed into one factor
and ordinary addition is obtained from a separated
direct sum by local maps. This fails for large $l$.

Choose a linear
functional over $K$ killing the coefficient span
and taking value one at $X^{\otimes l}$. Its
evaluation on the $l$-th power of a variable
output tensor is the required homogeneous polynomial.
The vanishing holds as a formal identity in the
input tables, hence over every extension. We have
made no density assumption on the points over
the finite field.
\end{proof}

\section{One pair of subspaces for all matrices in a list}
\label{sec:rankwitness}

\sectionopening{In this section, we use Lemma~\ref{lem:exchangepoly} to
construct two subspaces satisfying the required inclusions for the entire
matrix space $\mathcal W$.}

For a vector space $M$ over $K=\mathbf F_p$
specify subspaces of its finite powers, including
all full powers, closed under
intersections, finite products, images and inverse
images by scalar matrices, and a strictly increasing
dimension $r$ on the specified spaces, with
$r(0)=0$, $r(M)=1$ and
\[
          r(U)=r(fU)+r(U\cap\ker f)
\]
for scalar matrices $f$. We call this a linear
space with rank, and consider only specified
subspaces, also in flags. The real-valued $r$ may
differ from vector space dimension. Addition on a
product gives modularity, and coordinate projection
gives additivity on products. Linear maps with specified
graphs also have the image and kernel identity
on subspaces, by using both projections from the
restricted graph.

For $I=[N]$ and $Z\subseteq M^I$, denote by
$Z^{\rm hor},Z^{\rm col}\subseteq M^{I\times I}$
the subspaces of matrices $(x_{ij})$ with $(x_{ij})_{j}\in Z$ for all $i$,
respectively $(x_{ij})_{i}\in Z$ for all $j$.

\begin{theorem}\label{th:exchangegap}
Let $N,J_*,\epsilon_*$ be as in
Lemma~\ref{lem:exchangepoly}. For any subspace
$\mathcal W\subseteq M_N(K)$ of dimension at
most $J_*$ there is a linear space with rank
and two specified subspaces $Z,Z'\subseteq M^I$
such that
\begin{equation}\label{eq:exchangegap}
  w Z\subseteq Z'\quad(w\in\mathcal W),\qquad
  r(Z^{\rm hor})-
   r\big(Z^{\rm hor}\cap (Z')^{\rm col}\big)
                       \ge \epsilon_* N^2 .
\end{equation}
\end{theorem}

We prove the theorem by a square-zero algebra
and a rank on systems of linear equations, following
the exchange argument of \textit{constantterm} \cite{CT},
realizing the rank in a form also usable for limits.

\subsection{A bound for the rank of block matrices}\label{sub:generic56-1}

\sectionopening{In this subsection, we associate to matrices over a
square-zero extension an integer bound derived from the polynomial separation
in Lemma~\ref{lem:exchangepoly}.}

Take $K'=K(t)$, an infinite field. Put $D=I^2$,
$V=M_D(K')$ and
\[
   J=\operatorname{span}_{K'}(\mathcal W)\otimes M_I(K')
        \subseteq V,\qquad
   A=K'\oplus V,\qquad (c,v)(b,w)=(cb,cw+bv).
\]
This is a commutative algebra with square-zero
ideal given by $\tau(v)=(0,v)$. For each rectangular
block format let $\mathcal Z_h$ be the polynomial
closure over $K'$ of matrices with every block
in $J$ plus a matrix of ordinary rank at most $h$
in the flattened format, i.e.\ the common zero
set of all polynomials vanishing on those sums.

For a matrix $X$ over $A$ let $X_1$ be its $V$-part
viewed as a block matrix and $X_0$ its scalar part
amplified by $1_D$. Set
\[
    C(X)=\min\{h\in\Z_{\ge0}:(LXR)_1\in\mathcal Z_h
           \text{ for all compatible matrices }L,R\text{ over }A\}.
\]
If $X$ has $b$ columns, then $C(X)\le 2bN^2$
because $(LXR)_1=(LX)_0R_1+(LX)_1R_0$ is a sum
of two terms each factoring through $bN^2$
scalar coordinates. Composition on either side
does not increase $C$, so invertible changes of
the two bases preserve it, and
\begin{equation}\label{eq:costlaws}
   C(X\oplus Y)\le C(X)+C(Y),\qquad
   C\begin{pmatrix}X&B\\0&Y\end{pmatrix}\ge C(X\oplus Y).
\end{equation}

For the first bound separate a product through
$X\oplus Y$ into its two terms. The inclusion
$\mathcal Z_h+\mathcal Z_l\subseteq\mathcal Z_{h+l}$
before closure is subadditivity of ordinary rank;
it survives closure by applying each vanishing
polynomial with first one and then the other
argument fixed. For the second inequality scale
the first horizontal block by $u\ne0$ and the first
block column by $u^{-1}$; only $B$ changes,
to $uB$. For each fixed test $L,R$ the resulting
polynomial conditions persist at $u=0$, since
$K'$ is infinite.

For block matrices $H$ over $V$, the bound
$C(\tau H)\le\operatorname{rank} H$ holds with
ordinary flattened rank, since only scalar
multipliers act on $H$; if every block lies
in $J$, then $C(\tau H)=0$. Conversely, for the
single entry $P=\tau(S_1)$ over $A$,
\begin{equation}\label{eq:costexchange}
               C(P^{\oplus d})\ge\epsilon_* N^2d
                          \qquad(d\ge1).
\end{equation}
Indeed, the identity test, reordered with the
direct sum index last, yields $S_d$. A $d\times d$
array of blocks in $J$ becomes
$\sum W_\nu\otimes A_\nu$ for a basis $W_\nu$ of
$\mathcal W$, with arbitrary $Nd$ by $Nd$
matrices $A_\nu$. Each pair of auxiliary indices
has an independent $N$ by $N$ coefficient matrix
for each basis element. Ordinary rank is unchanged
by the reordering. Lemma~\ref{lem:exchangepoly}
over $K'$ excludes the polynomial closures for
every smaller value of $h$.

\subsection{An additive rank by averaging increments}\label{sub:generic56-2}

\sectionopening{In this subsection, we average the increments of $C$ under
direct sums to obtain the additive rank needed in
Theorem~\ref{th:exchangegap}.}

Direct the pairs $(\mathcal D,l)$ of finite sets
of finite $A$-matrices and positive integers by
inclusion and increasing $l$. Take an ultrafilter
$\mathscr U$ containing all tails, extending the
filter they generate (by the axiom of choice). For each pair
choose an integer
$L\ge\max(l,l^2\sum_{Y\in\mathcal D} C(Y))$.
Take independent uniform integers $h_Y\in[0,l)$
and $h\in[0,L)$ and put
\[
  B_0=\bigoplus_{Y\in\mathcal D}Y^{\oplus h_Y},\qquad
  B=B_0\oplus P^{\oplus h},\qquad
  u_X(B)=C(B\oplus X)-C(B).
\]

The bounds $0\le u_X(B)\le C(X)$ follow by
projection and~\eqref{eq:costlaws}, so
$\rho(X)=\lim_{\mathscr U}\mathbb E u_X(B)$
exists. Once $Y\in\mathcal D$, shifting $h_Y$
by one changes the expectation of $u_X$ by at
most $C(X)/l$, by telescoping. Hence
\[
       u_{Y\oplus X}(B)=u_Y(B)+u_X(B\oplus Y)
      \quad\Longrightarrow\quad
           \rho(Y\oplus X)=\rho(Y)+\rho(X).
\]
The composition and triangular inequalities persist,
holding after adjoining $B$ on both sides with
identity maps on that summand. Also
\[
       \mathbb E_h u_P(B)=
             \frac{C(B_0\oplus P^{\oplus L})-C(B_0)}{L}
                               \ge\epsilon_* N^2-1/l
\]
by~\eqref{eq:costexchange} and
$C(B_0)\le l\sum_{Y\in\mathcal D}C(Y)$.

Consequently
\[
          a_0=\rho(1)\ge\rho(P)\ge\epsilon_*N^2>0,\qquad
                          r_0=\rho/a_0 .
\]
The matrix function $r_0$ is normalized, nonnegative,
zero at zero, monotone under products on either side,
additive on direct sums and bounded below on a
block triangular matrix by the sum on the diagonal
blocks. In particular a sum has rank at most the
sum of the ranks, by factoring through the direct
sum. Adding columns can increase rank by at most
the rank of those columns.

\subsection{Dimensions of systems of linear equations}\label{sub:generic56-3}

\sectionopening{In this subsection, we use matrix rank to assign dimensions
to projections of solution spaces, as required in
Lemma~\ref{lem:rankrealize}.}

The next calculation (compare \cite{Mal80}, \cite{Sch85}) holds for any normalized
matrix rank $r_0$ with the preceding properties on
a unital, possibly noncommutative, algebra $A$ over
a central field $K$ (as used in
Section~\ref{sec:ringtests}). The variables belong
to a left $A$-module, and the linear terms
$\sum_j a_j x_j$, with coefficients on the left, give
$K$-linear maps. For $b$ free variables use systems
\[
       U(x)\ \Longleftrightarrow\ \exists z,\ Ex+Fz=0,
\]
allowing the tuple $z$ to be empty. Assign
\begin{equation}\label{eq:lineardim}
              d(U)=b-r_0[\,E\ F\,]+r_0(F).
\end{equation}
Then $d(U)\in[0,b]$ by the column bounds. Systems
are closed under intersection,
linear substitution and existential projection.

If $U$ implies $V(x)$ given by
$\exists w,\ Gx+Hw=0$ in all $A$-modules, then
$d(U)\le d(V)$. Indeed, in the module on generators
$x,z$ with just the defining relations of $U$,
one can take $w=Lx+Tz$ in the equations for $V$, so
\[
              [\,G+HL\ \ HT\,]=B[\,E\ \ F\,]
\]
for some matrix $B$. In the matrix
\[
           \begin{pmatrix} E&F&0\\G&0&H\end{pmatrix}
\]
moving the second column block to the front
gives a lower bound $r_0(F)+r_0[\,G\ H\,]$
by triangularity.
Subtracting $B$ times the first horizontal block from
the second gives an upper bound
$r_0[\,E\ F\,]+r_0(H)$, since the new lower
block factors through $H$. This proves $d(U)\le d(V)$;
in particular universally equivalent systems have
equal dimensions.

Formula~\eqref{eq:lineardim} gives
\[
 d(U(x,y))=d(\exists y,\ U(x,y))+d(U(0,y))
\]
with the indicated free variables in each term,
by cancellation of the rank involving the
$y$-columns and the columns for the auxiliary variables together. Applying
this to both projections from graphs of linear
maps proves the image and kernel identity. Products
give sums of dimensions by block additivity, and
addition on a product gives modularity. In particular
$d(\operatorname{im} F)=r_0(F)$ by using $x=Fz$.

For nested systems the difference in dimensions
does not increase under image by a fixed linear
map (compare kernels) or under intersection with
a fixed system (modularity). For inverse image by a linear map
intersect first with its image and cancel the
common kernel. Here all inclusions of nested
systems are valid on all modules.

\subsection{Realization of the dimension function by subspaces}\label{sub:generic56-4}

\sectionopening{In this subsection, we construct a module in which the
dimension comparisons of Lemma~\ref{lem:rankrealize} determine inclusion of
the corresponding subspaces.}

We give the argument also allowing named linear
subspaces of fixed finite powers.
A system may then assert membership of linear
terms in these named subspaces, along with the scalar
equations, before existentially quantifying the
auxiliary variables; the resulting subspaces are
$K$-linear. We use two notions of \emph{validity}.
\begin{enumerate}
\item In the calculation just made, validity means
truth for every left $A$-module, without named
subspaces and with the terms just described.
\item Given a family of linear spaces with rank and
such named subspaces, each interpreted as a specified subspace,
take the ultralimit of the ranks of every system,
with scalars in $K$. Validity means truth on a set
of members belonging to the ultrafilter.
\end{enumerate}
In the second case all the dimension identities
and gap inequalities for valid inclusions follow
by taking limits, since each verification requires
only finitely many inclusions. Every system in
$b$ free variables defines a specified space with
rank in $[0,b]$ on each member.

\begin{lemma}\label{lem:rankrealize}
In either case there is a module with the indicated
named subspaces, on which the systems give a linear space
with rank, using the assigned dimensions. For any
two systems in the same variables the corresponding subspace
inclusion is equivalent to
\begin{equation}\label{eq:dimimpl}
                         d(U\cap V)=d(U)
                   \qquad\text{for }U\subseteq V .
\end{equation}
\end{lemma}
\begin{proof}
Require every implication $U\Rightarrow V$ for
which the equality in~\eqref{eq:dimimpl} holds.

For each pair $U_*,V_*$ with
$d(U_*\cap V_*)<d(U_*)$ we construct one model
satisfying all the requirements and refuting this
one inclusion. Start with symbols for a tuple
and auxiliary variables for $U_*$, subject to its
equations and membership conditions (the starting atoms).
Maintain that for every finite collection of imposed
atoms containing these, projection to the starting
tuple gives dimension $d(U_*)$. Say that a finite
set of atoms forces a system on terms if the
corresponding implication, with those terms
substituted, is valid in the sense just specified.

At each round take every finite set of imposed
atoms which forces the premise of a required
implication on a tuple of current linear terms.
For each such instance adjoin the conclusion,
with new symbols for its auxiliary variables, imposing all
its atoms. To check the invariant for finitely
many additions, include also all the old forcing
atoms and all atoms of each of these additions.
Terms involving extra symbols are treated by
adjoining unrestricted variables to the old
system. Under these constraints imposing the conclusion
with its existential quantifiers does not decrease the dimension.

Indeed, pull back the inclusion $U\cap V\subseteq U$
along the tuple of terms, intersect with the old
constraints and project to the starting variables;
a dimension gap of zero stays zero at every step. The new variables are distinct for different
instances, so finitely many conclusions can be
imposed successively. Removing the extra conditions
used to check the invariant cannot reduce the
dimension, and the starting atoms still give the
original upper bound.

After countably many rounds take the module of
linear terms modulo equalities forced by some
finite set of imposed atoms. Interpret membership
in each named subspace by finite forcing of that
membership. Since finite unions of forcing sets are
allowed and finitely many valid implications hold
together, the equalities form a linear congruence and the named subspaces are well-defined
linear subspaces. Any true system admits terms for its auxiliary variables,
and each of its finitely many atomic assertions
is forced by some finite set; a common finite set
forces the premise, so at some round the required
conclusion was added. On the other hand,
truth of $V_*$ on the starting tuple would give
finite forcing with projection of dimension at
most $d(U_*\cap V_*)$, a contradiction.

Take the direct sum over all pairs with positive
gap. These systems commute with direct sums since
tuples have finite support and the auxiliary variables can be
taken zero elsewhere, and each failure survives by
projection to its summand. This proves the claimed
criterion and makes dimensions well-defined, since
mutual inclusion forces equal assigned dimensions.
A strict inclusion has strict dimension inequality
by applying the criterion in the other direction.
The required closure operations are given by
systems, for which the dimension identities were
proved. In the first case we restrict
scalars to $K$, retaining the specified subspaces
from the $A$-systems.
\end{proof}

\subsection{The two trace maps}\label{sub:generic56-5}

\sectionopening{In this subsection, we apply Lemma~\ref{lem:rankrealize} to
the square-zero extension and compute the rank difference in
Theorem~\ref{th:exchangegap}.}

Apply Lemma~\ref{lem:rankrealize} in its first
case, obtaining $M_0$. Use matrix units
$E_{\alpha\beta}$ of $V$, $\alpha,\beta\in D$.
Put
\[
       M=\operatorname{im}\big(\tau(E_{\alpha\beta})\big)_
                              {\alpha,\beta\in D}\subseteq M_0^D .
\]
The flattened block matrix before applying $\tau$,
with entry $\one_{i=\alpha}\one_{j=\beta}$ at
$((\alpha,i),(\beta,j))$, has ordinary rank one.
Therefore $d(M)\le1/a_0$ by the bound for $C$ and
$\rho\le C$.

In $M^I$ take
\begin{equation}\label{eq:tracepair}
 \begin{split}
     Z&=\left\{y:\ y_{j,(i,l)}
               =\sum_{h\in I}\tau(E_{(i,l),(j,h)})v_h
                         \text{ for some }v\in M_0^I\right\},\\
     Z'&=\left\{y:\ \sum_i y_{i,(i,l)}=0
                                          \text{ for every }l\right\}.
 \end{split}
\end{equation}
The first formula gives an element of $M$ for
each $j$, by setting the unused arguments to zero.
For $w\in\mathcal W$ the partial trace in the
second formula applied to $wy$ for $y\in Z$ has
coefficient
\[
     \sum_{i,j}w_{ij}\tau(E_{(i,l),(j,h)})
                         =\tau(w\otimes E_{lh})
\]
from $v_h$ to the $l$-th component, where $E_{lh}$
is the matrix unit on $I$. The block before $\tau$
belongs to $J$, so $C(\tau(w\otimes E_{lh}))=0$,
and the image has dimension zero. Strictness gives
$wZ\subseteq Z'$.

On arrays use the map $z\mapsto\sum_{u,i} z_{u,i,(u,i)}$,
which kills $(Z')^{\rm col}$ by the partial trace
within each column $i$ at $l=i$. On the horizontal vector of index $u$ of
an array in $Z^{\rm hor}$ use $v_h=\one_{h=u}v$
for a common $v\in M_0$. The result is
\[
                 \sum_{u,i}\tau(E_{(u,i),(i,u)})v=Pv.
\]
Thus $M\ne0$. Retain the specified subspaces in
its powers and normalize $r=d/d(M)$. The image
and kernel identity gives
\[
   r(Z^{\rm hor})-r(Z^{\rm hor}\cap (Z')^{\rm col})
        \ge\frac{d(PM_0)}{d(M)}
        \ge\frac{\rho(P)/a_0}{1/a_0}
        \ge\epsilon_* N^2 .
\]
This proves Theorem~\ref{th:exchangegap}.\hfill$\square$

\section{Distances and projections of flags}
\label{sec:flagmetric}

\sectionopening{In this section, we prove the projection estimates needed in
Section~\ref{sec:manylevels} without assuming the existence of complements.}

As in Section~\ref{sec:rankwitness}, $r$ is the additive dimension;
$r(M^A)=|A|$ for finite $A\ne\emptyset$, and averages over $A$ divide by
$|A|$.

\subsection{Limits and subquotients}\label{sub:generic57-1}

\sectionopening{In this subsection, we show that the dimension identities of
Section~\ref{sec:rankwitness} pass to subquotients and to the completion for
the rank metric.}

For subspaces in one power put
\[
             \partial(U,V)=r(U)+r(V)-2r(U\cap V).
\]
The triangle inequality follows by intersecting
the two overlaps in the middle subspace.
For a nested pair the dimension gap contracts
under intersection, sum, image and inverse image
with the other argument fixed, by modularity and the
image and kernel identity; inserting $U\cap V$ gives
contraction for $\partial$ in general. Products add
distances.

One may take a specified subquotient $H/J$ as
base, using subspaces in its powers whose inverse
images are specified in the powers of $H$. Use
the dimension of the inverse image less that of
the corresponding power of $J$, normalizing by
$r(H)-r(J)$ when positive. Images are computed
by taking the image upstairs and adding the target
kernel, inverse images by imposing the lifted
condition on representatives. Subtracting the
kernel dimensions gives the dimension identities
in the quotient. More generally take a finite
direct sum of such subquotients by using the
product of the numerators modulo the product of
the denominators, retaining subspaces mixing the
summands. For a direct power as new base the
normalization divides dimensions by the number of
coordinates.

For an ultralimit with named specified subspaces
in fixed numbers of variables we use the second case of
Lemma~\ref{lem:rankrealize}. A named space with
full first projection and zero vertical kernel
in the limiting dimensions really is a graph in
the realization. Identities of linear maps,
inclusions and relations of specified subspaces
pass whenever the corresponding dimension gaps
tend to zero, by writing compositions, images and
kernels as systems. An old constant space means its
new realization with the same rank operations; no
embedding of its underlying vectors is required.

In particular, to complete in $\partial$, name
all Cauchy sequences of specified subspaces of
fixed numbers of variables, using a free ultrafilter on the
positive integers. Each system in such names
again gives a Cauchy sequence, since it uses only
finite intersections, linear inverse images and
coordinate projections, which contract as above;
so it agrees in the realization with an already
named space. Mutual distances are the ordinary
limits, so this is the completion for each number of variables. Constant
sequences preserve all old finite calculations.
In a complete space increasing and decreasing
sequences of subspaces have limits since their
dimensions converge and the distances are the
differences of dimensions. These give the joins
and meets by continuity of intersection.

\subsection{The law of two flags}\label{sub:generic57-2}

\sectionopening{In this subsection, we express the distance between two flags
in terms of their intersection dimensions and compare it with the distance on
successive quotients, as needed in Section~\ref{sec:manylevels}.}

A bounded real flag $x$ on a space of dimension
$d_0>0$ consists of decreasing specified subspaces
$x(u)$, left continuous in $\partial$, full far to
the left and zero far to the right; at a jump it
uses the weak upper cut. Given two
flags $x,y$ there is a joint law of weights $X,Y$
with
\begin{equation}\label{eq:jointcuts}
             \Pr(X\ge u,\ Y\ge v)=
                    r\big(x(u)\cap y(v)\big)/d_0 .
\end{equation}
For finite flags enumerate their subspaces in
increasing order $U_i,V_j$, including zero at
index zero and the whole space at the last index.
Write $C_{ij}=U_i\cap V_j$.

The nonnegative
dimensions
\[
        r\big(C_{ij}/(C_{i-1,j}+C_{i,j-1})\big)
                         \qquad (i,j\ge1)
\]
are the mixed differences of $r(C_{ij})$. Here
and below dimensions of pieces of a filtration
are taken before any renormalization. The sum
is $d_0$, so division by $d_0$ gives the law.
For general bounded flags use nested grids with
mesh tending to zero, rounding down to grid values.
The finite laws are compatible by the rectangle
identity and telescoping. Realize them on a
probability interval by subdividing each cell
into cells for the finer probabilities.

The two
coordinates have bounded increasing limits, and for
every threshold $u$ the event that the first
limit is at least $u$ is the intersection of
the events that its grid value is at least $u'$
for grid points $u'$ increasing strictly to $u$:
a threshold already on the grid has the
same test on every refinement, and each weight
differs from its limit by at most the current
mesh. Use this argument for both limits and
left continuity to get~\eqref{eq:jointcuts}.
This construction also
gives uniform grid approximation of integrals of
continuous functions of the two bounded weights.

Put
\[
      [x,y]=\mathbb E(XY),\qquad \|x\|^2=[x,x],\qquad
                         d(x,y)^2=\mathbb E(X-Y)^2 .
\]
These laws concern pairs; no joint probability
model for three flags is used.

Interpolations are constructed for finite flags,
and the inequalities pass to bounded flags by
limits. Order the index pairs coordinatewise. For an order ideal $I$ let $C_I$
be the sum of the $C_{ij}$ in it. Along any
linear extension of the order the dimension
increase on adding a cell is at most its mixed
difference above, since both predecessors are
present. The final dimension is the sum of these
bounds, so every increase attains its bound.

Every ideal is an initial segment of some
extension, so $r(C_I)$ is the sum over its cells.
Union gives sum, and intersection gives intersection
by modularity and equality of dimensions. Any
weights decreasing in both indices define a flag
by the order ideals where the weight is at least
the threshold, and its law with any other such
flag is calculated on the same cells.

For a fixed specified $H$ the function
$I\mapsto r(H\cap C_I)$ is supermodular, since
$(H\cap C_I)+(H\cap C_{I'})\subseteq H\cap(C_I+C_{I'})$. For a bounded flag
$w$ set
\begin{equation}\label{eq:signedmass}
   m_w(H)=\int_\R
        \big(r(H\cap w(u))-\one_{u\le0}r(H)\big)\,du .
\end{equation}
For $w$ given by weights on the cells, $m_w(H)$
is the minimum of linear expressions in those
weights, one for each linear extension, with
coefficients the successive increments of
$r(H\cap C_I)$. Indeed their sum
on an ideal dominates its value, since computing
each increment with preceding cells outside that
ideal removed can only decrease it by supermodularity.
For the extension ordering the weights from high
to low, equality holds at all level ideals.
Integrating gives the formula, first for nonnegative
weights and then by translation.

Thus $m_w(H)$ is concave in the cell weights.
For any third flag $z$, take $H=z(v)$ and
integrate in $v$ after translating $z$ to
nonnegative weights. This gives concavity of
$[z,w]$, since the correction for the translation
is linear in the mean of $w$. For the interpolant
$x_t$ with weights $(1-t)X+tY$, $0\le t\le1$,
the cell law computes the squared norm exactly.
We obtain
\begin{equation}\label{eq:flagconvex}
 d(z,x_t)^2\le(1-t)d(z,x)^2+t d(z,y)^2-t(1-t)d(x,y)^2.
\end{equation}
Zero distance gives equality of all cuts by
\eqref{eq:jointcuts} and strict dimension. If
$d(z,x),d(z,y)>0$, set
$t=d(z,x)/(d(z,x)+d(z,y))$ and use nonnegativity
to get the triangle inequality.

The cell law gives
$d(x,x_t)=t d(x,y)$, $d(y,x_t)=(1-t)d(x,y)$, and
\eqref{eq:flagconvex} forces uniqueness among flags
at these distances. At $t=1/2$, apply the triangle inequality between
$z,w$ through $x_{1/2}$ and square using
$(a+b)^2\le2a^2+2b^2$, to get
\begin{equation}\label{eq:flagquad}
 d(x,y)^2+d(z,w)^2\le
     d(x,z)^2+d(x,w)^2+d(y,z)^2+d(y,w)^2 .
\end{equation}
The triangle and quadrilateral inequalities extend
to all bounded flags by simultaneous grid
approximation, using the pair laws for each term.

For a common finite filtration $(V_i)$ replace each subspace $U$ by the
direct sum of the images of $U\cap V_i$ in $V_i/V_{i-1}$. Ranks are
unchanged, while an intersection on each quotient contains the
image of the intersection. Thus upper rectangle masses do not
decrease, nor do pairings (integrate after translating both flags
to nonnegative weights; the marginal laws are unchanged), and
distances do not increase. The calculation uses the actual relative
dimensions of all the layers.

\subsection{Projection to a closed sublattice}\label{sub:generic57-3}

\sectionopening{In this subsection, we maximize a linear perturbation of the
mass of a subspace to construct the projection in
Lemma~\ref{lem:metricprojection}.}

Assume completeness in $\partial$. Let $\mathcal S$
be a closed sublattice containing zero and the full
space. Define $(P_{\mathcal S}x)(t)$ as the greatest
maximizer on $\mathcal S$ of
\[
                    G_x(t,H)=m_x(H)-t r(H).
\]
We give the details for signed weights.
The objective is continuous by boundedness of
the weight range and the intersection contraction.
It is supermodular. Choose approximants with
deficits at most $2^{-i}$. Take the join of each
tail by increasing limits and then the decreasing
limit of these joins; since the deficit of a join
is at most the sum of the deficits, this gives a
maximizer. Among maximizers take increasing finite
joins with dimensions tending to the supremum
of the maximizing dimensions. Their limit is
greatest, by adjoining any other maximizer and
using strictness.

For $u<v$, replace the two maximizers by their
sum at $u$ and intersection at $v$. By supermodularity
the total increase is at least $v-u$ times the dimension
of the later subspace modulo its intersection with
the earlier one; thus they are nested. The limit
from below maximizes at the endpoint and contains
the corresponding greatest maximizer, giving left
continuity. The original weight bounds persist:
translate the weights of
$x$ into $[0,A]$ and compare the
objective with its values at zero and the full space
for $t>A$ and $t\le0$.

On the entire lattice the greatest maximizer is
$x(t)$, since
\[
  G_x(t,H)=\int_t^\infty r(H\cap x(u))\,du
               -\int_{-\infty}^t (r(H)-r(H\cap x(u)))\,du.
\]
The first integral is at most the same integral
with $r(x(u))$ and the second is $\ge0$, both
bounds being attained at $x(t)$. Equality in
the second forces $H\subseteq x(t)$ by nesting and
left continuity. In particular projection fixes
the flags with cuts in $\mathcal S$.

\begin{lemma}\label{lem:metricprojection}
Let $y=P_{\mathcal S}x$. Projection preserves
means and contracts distances, and for every flag
$z$ with cuts in $\mathcal S$ one has
\begin{equation}\label{eq:projpyth}
      [x,z]\le[y,z],\qquad [x,y]=\|y\|^2,\qquad
      d(x,y)^2+d(y,z)^2\le d(x,z)^2 .
\end{equation}
\end{lemma}
\begin{proof}
For $u<v$ write $a=r(y(u))-r(y(v))$. Comparing
the two maximizers gives
\[
                u a\le m_x(y(u))-m_x(y(v))\le v a .
\]
For $H\in\mathcal S$ the upper bound persists with
$y(u),y(v)$ replaced by $H\cap y(u),H\cap y(v)$,
including in $a$.

Indeed, the mass increment is at
most the increase from $y(v)$ to $y(v)+(H\cap y(u))$
by supermodularity; apply maximality at $v$ and
modularity of $r$.
Sum over a grid from below the lower weight bound
to above the upper one. The endpoint sums weighted
by the successive dimension drops bracket $m_y(H)$,
by integrating the decreasing function
$r(H\cap y(u))$ with the correction in
\eqref{eq:signedmass}, and differ by at most
$d_0$ times the mesh. Hence
\[
               m_x(H)\le m_y(H),\qquad
               m_x(y(u))=m_y(y(u)).
\]
For the equality, use the two-sided inequality
along the part of the grid starting at $u$, including
$u$ as endpoint; equivalently, the increments for
$y(u)$ below this endpoint vanish. Taking $H$ full
gives the assertion about means. Integrating at the
cuts of $z$, after translating if necessary, gives
the two bracket relations, and expanding the squares
gives the distance inequality.

For $y'=P_{\mathcal S}x'$ use the last inequality
with $z=y'$ and its counterpart for $x'$ with
$z=y$, add, and apply~\eqref{eq:flagquad} with
diagonals $x,y'$ and $x',y$; cancelling yields
$d(y,y')^2\le d(x,x')^2$.
\end{proof}

\subsection{Bounds on linear maps}\label{sub:generic57-4}

\sectionopening{In this subsection, we prove that projection preserves bounds
on the shift of a filtration and apply this to the coordinate exchanges of
Section~\ref{sec:bitexchanges}.}

A linear map $g$ with specified graph has filtration shift at most $l\ge0$ from $x$ to $y$ if
\[
                  g x(t)\subseteq y(t-l)\quad(t\in\R).
\]
Shift bounds add under composition. If the identity has shift at
most $l$ in both directions, then $|X-Y|\le l$
a.s.\ for the pair law, by the cut inclusions at
rational levels, so $d(x,y)\le l$. An invertible such map acts
isometrically on flags by transporting their
subspaces.

If both the map and its inverse have shift at most $l$ on a flag, its
displacement is at most $l$.
\begin{lemma}\label{lem:projectcost}
The same bound on the shift holds after projecting $x,y$
to sublattices $\mathcal S,\mathcal T$ as above
provided
\begin{equation}\label{eq:costclosed}
 (H,J)\in\mathcal S\times\mathcal T\quad\Longrightarrow\quad
       (H\cap g^{-1}J,\ gH+J)\in\mathcal S\times\mathcal T .
\end{equation}
\end{lemma}
\begin{proof}
Apply $(a,b)\mapsto ga+b$ to
$(H\cap x(u))\times(J\cap y(u-l))$.

The kernel
identifies with $H\cap g^{-1}J\cap x(u)$ and
the image lies in $(gH+J)\cap y(u-l)$. Thus
replacing $H,J$ by the two spaces on the right
of~\eqref{eq:costclosed} does not decrease the
sum of the intersection dimensions. Integrate
with the zero-level corrections. The shift by
$l$ adds $l r(J)$ for the old second term and
$l r(gH+J)$ for the new one. On the full spaces
$r(H)+r(J)=r(H\cap g^{-1}J)+r(gH+J)$ by the
same map. Therefore $G_x(t,H)+G_y(t-l,J)$ does not
decrease. At the two greatest maximizers the second
space cannot enlarge, so $gH\subseteq J$ there.
\end{proof}

On a coordinate set $A\times B$ we can form
the repetition $\operatorname{rep}_A x$ of a
flag on $B$, given at each level by taking its
product over $A$; by our normalization repetition
is isometric. The spaces obtained by repetition are
precisely those stable under the matrix units on
$A$: the diagonal units split the coordinates and
the other units identify the corresponding
subspaces. They form a closed sublattice, so we can
project to repetitions.
If all these units have shift at most $L$ on a flag $x$ on
$A\times B$, let $w(t)$ be the sum of their images
of $x(t)$. This is a repetition flag.

The sums and
images are left continuous by the contractions in
$\partial$. The diagonal units and the shift bounds give
\[
                     x\le w\le x+L,
\]
where inequalities are cutwise and adding a
constant translates weights. Projection $P$ to
repetitions respects inequalities by
Lemma~\ref{lem:projectcost} for the identity
and commutes with translations by the maximizer
definition. Thus $Px\le w\le Px+L$, so
$x\le Px+L$ and $Px\le x+L$.

On disjoint coordinate factors the maps on one
commute with the matrix units on the other, so
\eqref{eq:costclosed} holds on projecting away
the latter. In particular projection to repetitions
on a factor preserves repetition on a disjoint
factor. For nested factors the repetition lattices
are nested, so projection to either maps the other
into itself. Hence among any collection
of projections on disjoint or nested factors all
the squared distances
\[
                        d(x,Px)^2
\]
are nonincreasing under any of these projections.

Indeed, by~\eqref{eq:projpyth} each is the squared
distance to the corresponding lattice of flags,
and a contraction preserving that lattice cannot
increase the distance.
Finally, for commuting isometric involutions $g,h$
use~\eqref{eq:flagquad} on $x,gx,ghx,hx$ in cyclic
order; the two diagonals have the same length, giving
\begin{equation}\label{eq:swapadd}
                   d(x,ghx)^2\le d(x,gx)^2+d(x,hx)^2 .
\end{equation}
For a flag $x$ indexed by binary sequences, take a second copy of the index
set and repeat $x$ over it. Let $D_x(S)$
be its displacement when exchanging the binary coordinates
in positions $S$ with their new counterparts.
Thus
\[
 D_x(S\mathbin{\triangle} T)^2\le D_x(S)^2+D_x(T)^2,\qquad
                  |D_x(S)-D_y(S)|\le 2d(x,y),
\]
by~\eqref{eq:swapadd} and the triangle inequality;
no monotonicity in $S$ is assumed.

\section{Simultaneous exchanges of binary sequences}
\label{sec:bitexchanges}

\sectionopening{In this section, we use Theorem~\ref{th:exchangegap} to
construct flags with large displacement under simultaneous exchange and small
filtration shifts under prescribed matrices.}

We specify integral matrices, reduce them over $K$, and measure
filtration shifts as in Section~\ref{sec:flagmetric}, following the
construction with repeated copies of \textit{constantterm} \cite{CT} and using
Theorem~\ref{th:exchangegap} for every $q\ge100$.

\subsection{Choosing the maps}\label{sub:generic58-1}

\sectionopening{In this subsection, we choose the permutations and signs
needed in Theorem~\ref{th:wideflags} and assign integer bounds to the shifts
of the generating matrices.}

For each sufficiently large $m=2^a$ put
\begin{equation}\label{eq:levelsize}
     h=2^{4m},\quad L=mh,\quad n_0=24m,\quad
     j=a+4m+1,\quad 2^j=2L,\quad b=h+2 .
\end{equation}
Take $\Sigma=[h]$ and $\Lambda=\{0,1\}^L$ locally
in this construction. Choose permutations
$\pi_\lambda$ of $\Sigma$, $\lambda\in\Lambda$,
at mutual Hamming distances $>h/2$: the
fraction of permutations agreeing with a given
one at $\ge h/2$ coordinates is at most
$1/(h/2)!$, by choosing those coordinates and
permuting the others. Since
\[
                  (h/2)!\ge(h/8)^{3h/8}\ge 2^{mh}
\]
for $m\ge3$, deletion of a ball after each choice
works. Also choose sign vectors
$w_i\in\{-1,1\}^{n_0}$ for $i\in\Sigma$ at mutual
Hamming distances $>6m$: a ball contains at most
$3^{6m}(4/3)^{24m}$ vectors by expanding
$(1+1/3)^{24m}$. Multiplying this bound by $2^{4m}$
gives less than $2^{24m}$ since $3^{18}>2^{28}$.
Make all these choices before choosing any spaces.

Consider the following countable family of matrices, each
acting on an initial segment of the binary coordinates and as
the identity elsewhere; the shift bounds are requirements on
the flags constructed below.
\begin{enumerate}
\item The matrix units on the first binary coordinate have shift at most $C$.
The permutation interchanging the two halves of the first $2^{i+1}$ binary
coordinates has shift at most $C(i+1)$ for $i\ge0$.
\item Include all matrix units on the first $2^i$ binary coordinates with a
finite common bound $L_i\ge1$ on their shifts (which may be increased).
\item For each $j$ in~\eqref{eq:levelsize} include
a map and its inverse, each with shift at most $C(j+1)$,
as follows. The first $b$ binary coordinates consist of two
distinguished coordinates and $r\in B=\{0,1\}^{\Sigma}$,
and the last $L$ of the first $2^j$ binary coordinates give $\lambda$. Here
$b\le L$. The two distinguished coordinates
are unchanged, and their four values choose the
identity, one of the two shears
\[
             G_+=(I+E_{01})^{\otimes L},\qquad
             G_-=(I+E_{10})^{\otimes L}
\]
on the last $L$ binary coordinates, or the permutation
\begin{equation}\label{eq:bitquestion}
        \mathcal Q(r,\lambda)=(r\circ\pi_\lambda,\lambda).
\end{equation}
All unused coordinates are unchanged; the two
shears fix $r$ and have integral inverses.
\end{enumerate}
Assign distinct integer lengths $c\ge3$ to the generators as upper bounds for
their shifts. Use a fixed number of consecutive integers at each level for
the first and third rules
and one further integer per level for a countable
enumeration of all the other matrix units. Thus an
absolute $C$ suffices, and the sum of $2^{-c}$
over the generators is at most $1/4$.
There is no linear growth requirement on the $L_i$.

\subsection{Auxiliary copies indexed by binary sequences}\label{sub:generic58-2}

\sectionopening{In this subsection, we enlarge the set of coordinates so that
Theorem~\ref{th:exchangegap} applies to all products of bounded weighted
length at once.}

\begin{lemma}\label{lem:largeswap}
Let $n=2^I$ be sufficiently large. For every
integer $T\ge1$ there is a complete linear space
with rank and a bounded flag $x$ on $T$ positions
of $n$ binary coordinates each, such that at each position every prescribed
generator with initial block of length $\le n$ satisfies its shift bound, and
\begin{equation}\label{eq:largeswap}
       D_x(\mathrm{all})^2\ge\kappa nT,\qquad
                                 \kappa=\epsilon_*/18 .
\end{equation}
\end{lemma}
\begin{proof}
Replace each position by $2^k$ copies of its
$n$ binary coordinates, indexed by binary sequences of length $k$.

This gives $q=2^k Tn$ binary coordinates. In the copy indexed by zero at each
position use all prescribed generators whose initial block has length at most
$n$. Also include the permutation of the copies obtained by flipping
binary coordinate $l+1$ of the index, with length $l+3$ for $0\le l<k$. Now
$\sum2^{-c}\le1/2$ at a position, so the words at
that position, including the empty one, have total
weight $\le2$ by the geometric series. If $c(g)$ is the assigned length of a generator $g$,
the length and weight of a formal word $w=g_1\cdots g_r$ are
\[
            \ell_c(w)=\sum_{i=1}^r c(g_i),\qquad 2^{-\ell_c(w)} .
\]

Generators at distinct positions commute, so every
global word is represented by a tuple of words of
the same total length. The number of products of length at most
$W=\lfloor\sqrt q/2\rfloor-T$ is at most
$2^{W+T}\le2^{\sqrt q/2}$. Take $k$ so large
that $q\ge100$ and $W\ge\sqrt q/3$, and apply
Theorem~\ref{th:exchangegap} to the span
of this entire list, including the identity,
on $N=2^q$ coordinates.

For $0\le i\le W$ let
$F_i=\sum_{\ell_c(w)\le i}wZ$,
zero below this range and full above. The flag
$y(t)=F_{\lfloor-t\rfloor}$ satisfies each prescribed shift bound since
multiplying by a generator increases the length of a word by its assigned
length.
On a square array, the horizontal cut at zero contains
$Z^{\rm hor}$, while the column cut at $-W$ is
contained in $(Z')^{\rm col}$. Thus their pair
law gives mass $\ge\epsilon_*$ to
$\{\text{horizontal weight}\ge0,\ \text{column weight}<-W\}$,
and transposition gives the reverse event the same
mass. Consequently
\[
                    D_y(\mathrm{all})\ge\sqrt{2\epsilon_*}\,W .
\]

Let $u_l$ be the displacement exchanging precisely
all blocks whose indices are supported in the first $l$ binary coordinates,
at all positions. Reverse coordinate $l+1$ of each copy index
at every position in both copies; this moves the
repeated flag by at most $(l+3)\sqrt T$ by
\eqref{eq:swapadd} for the commuting involutions,
since the flips in the unused copy have no
effect. Conjugation takes the exchange defining
$u_l$ to the exchange of the other half of the
blocks defining $u_{l+1}$, and the two displacements
differ by at most $2(l+3)\sqrt T$ by the triangle
inequality and isometry. Thus by~\eqref{eq:swapadd}
\[
  u_{l+1}\le\sqrt2\,u_l+2(l+3)\sqrt T,\qquad
  u_0\ge2^{-k/2}u_k-C_{\rm addr}\sqrt T,\qquad
  C_{\rm addr}=2\sum_{l\ge0}(l+3)2^{-(l+1)/2}.
\]
Here $u_k=D_y(\mathrm{all})$. Take $n$ so large
that $C_{\rm addr}/\sqrt n\le\sqrt{2\epsilon_*}/6$.
Since $W\ge\sqrt q/3$, we obtain
$u_0^2\ge\epsilon_* nT/18$.

Include all copies with nonzero index in the base space by taking the
corresponding power of $M$ and dividing dimensions by its coordinate
multiplicity. The displacement for exchange of all remaining coordinates is
$u_0$, since the copies with nonzero index in the second factor contributed
only repetitions; the shift bounds at index zero still hold. Complete in rank
as in
Section~\ref{sec:flagmetric}, giving the assertion.
\end{proof}

\section{Prescribing finitely many levels together}
\label{sec:manylevels}

\sectionopening{In this section, we deduce simultaneous second moment and
pairing estimates from the displacement bound of Lemma~\ref{lem:largeswap}.}

The displacement in Lemma~\ref{lem:largeswap} may concentrate on a few
positions; we need estimates for a prescribed finite list of shorter initial
blocks on the same base space.

\subsection{Exchange of an initial segment}\label{sub:generic59-1}

\sectionopening{In this subsection, we estimate the displacement under
exchange of the first $b$ binary coordinates by comparing the two halves of a
block, using the maps of Section~\ref{sec:bitexchanges}.}

Write $D_s(i)$ for the displacement under interchange of the
first $2^i$ binary coordinates at position $s$ for a flag
satisfying the prescribed shift bounds. Its projection to
repetitions in the first binary coordinate of position $s$
differs from the flag by shifts of at most $C$ in both
directions. After repetition over a second copy the projection
is fixed by interchanging this coordinate with its counterpart,
so $D_s(0)\le 2C$ by the triangle inequality. Conjugating
a first-half exchange by the internal half-swap
on both copies gives the second-half exchange, and
the half-swap moves the repeated flag by at most
$C(i+1)$.

As in the proof of
Lemma~\ref{lem:largeswap}, we obtain
\begin{equation}\label{eq:smallswap}
 \begin{gathered}
 D_s(0)\le2C,\qquad
 D_s(i+1)\le\sqrt2\,D_s(i)+2C(i+1),\\
 D_s(i)\le C_1 2^{i/2},\qquad
 C_1=2C+2C\sum_{i\ge0}(i+1)2^{-(i+1)/2}.
 \end{gathered}
\end{equation}
The bound also holds for the maximum $B_i$ over
initial blocks of lengths at most $2^i$. Indeed, an initial block of length
between $2^i$ and $2^{i+1}$ consists of the first half and an initial segment
of the second half, and conjugation carries the latter exchange to the
corresponding one in the first half. This gives
$B_{i+1}\le\sqrt{B_i^2+(B_i+2C(i+1))^2}
             \le\sqrt2 B_i+2C(i+1)$.
In particular, exchanging the first
$b\ge1$ binary coordinates has displacement at most $C_2\sqrt b$, where $C_2=\sqrt2 C_1$.

\subsection{Selecting positions}\label{sub:generic59-2}

\sectionopening{In this subsection, we select distinct positions where the
lower bounds in~\eqref{eq:positiondefect} persist with small losses under the
other projections.}

Choose $i_0$ so large that
\[
      2C\sum_{i\ge i_0}(i+1)2^{-(i+1)/2}\le\sqrt\kappa/8.
\]
Given levels $i_l\ge i_0$, $1\le l\le h_0$,
repetitions allowed, choose $I\ge\max_l i_l$
so that $n=2^I$ is above the threshold in
Lemma~\ref{lem:largeswap}, where $h_0\ge1$.
Let $P_{s,i}$ project to repetitions on the first
$2^i$ binary coordinates of position $s$, and
$\Delta_{s,i}(x)=d(x,P_{s,i}x)^2$.
For the original flag of that lemma
\[
    \mathcal E(x)=\sum_{s=1}^T\sum_{i=0}^I\Delta_{s,i}(x)
                       \le T C'_I,\qquad
                 C'_I=\sum_{i=0}^I L_i^2 .
\]
All its individual terms are nonincreasing under
any of the listed projections, also at positions
where some original shift bounds may fail.

Take $L_*\ge\max_{i\le I}L_i$ so large that
$\beta=\kappa n/(32L_*^2)\le1$. Given $\gamma>0$,
put
\[
    U=\sum_{i=0}^{h_0}h_0^i,\qquad
    0<\alpha<\frac{\beta\gamma}{3h_0U},\qquad
                J>C'_I/\alpha\quad(J\text{ integral}).
\]
Choose $T$ after all these quantities, large enough
that
\[
    2Jh_0L_*\le\sqrt{\kappa nT}/2,\qquad
    4Jh_0L_*^2\le\kappa nT/16,\qquad
                          h_0^2/(\beta T)<1/3 .
\]
While some sequence of at most $h_0$ projections
decreases $\mathcal E$ by more than $\alpha T$,
apply one such sequence. There are fewer than $J$
applications, so at the resulting flag $y$ at most
$Jh_0$ positions have had a projection applied.

We have $d(x,y)\le Jh_0L_*$ by the bounds
on the individual terms. Hence
\[
         \kappa nT/4\le D_y(\mathrm{all})^2
                                      \le\sum_s D_s(I)^2 ,
\]
where $D_s$ refers to $y$, by~\eqref{eq:largeswap}
and~\eqref{eq:swapadd}. Even at positions already
used,
$D_s(I)^2\le4\Delta_{s,I}(y)\le4L_*^2$
by comparison with a repetition, so used positions
contribute at most $\kappa nT/16$, as do unused
positions with $D_s(I)^2<\kappa n/16$. Consequently
at least $\beta T$ unused positions satisfy
$D_s(I)\ge\sqrt{\kappa n}/4$.

All the original shift bounds hold there. Dividing
the recursion in~\eqref{eq:smallswap} by $2^{(i+1)/2}$
and descending from $I$ to $i_0$ loses at most
$\sqrt\kappa/8$. Thus on these good positions
\begin{equation}\label{eq:positiondefect}
        D_s(i)\ge\sqrt{\kappa 2^i}/8,\qquad
        \Delta_{s,i}(y)\ge\kappa 2^i/256
                                   \quad(i_0\le i\le I).
\end{equation}

Choose $v_l$ independently and uniformly among
the good positions. For fixed $l$ consider any
product of at most $h_0$ projections $P_{v_k,i_k}$, $k\ne l$, and condition
on $(v_k)_{k\ne l}$. The decrease of $\mathcal E$ from $y$ under this
product is $\le\alpha T$ and all individual drops are $\ge0$, so the
conditional expected drop of $\Delta_{v_l,i_l}$ is $\le\alpha/\beta$.
By Markov's inequality and a union bound, the
probability of any such drop exceeding $\gamma$
is at most $h_0U\alpha/(\beta\gamma)<1/3$, and
that of a collision is at most $h_0^2/(\beta T)<1/3$. Fix distinct positions with
all the asserted bounds and put $P_l=P_{v_l,i_l}$.

\subsection{A common centre and its successive quotients}\label{sub:generic59-3}

\sectionopening{In this subsection, we pass to the successive quotients of a
common filtration to obtain the flags of Proposition~\ref{prop:manylevels}.}

Put $z=P_{h_0}\cdots P_1y$. Omitting $P_l$ gives $y_l$, and omitting both $P_l$
and $P_k$ gives $y_{lk}$. Thus $z$ is repeated on all selected initial blocks
and $y_l$ on all except possibly the $l$-th.
Put
\[
              a_l=\Delta_{v_l,i_l}(y),\qquad
                        d_l=d(y_l,P_l y_l)^2 .
\]
Then for $l\ne k$,
\begin{equation}\label{eq:omitproj}
 \begin{gathered}
   a_l-\gamma\le d_l\le a_l,\qquad
   d_l\le d(y_l,z)^2\le a_l,\\
              d(y_l,y_k)^2\le d_l+d_k+4\gamma .
 \end{gathered}
\end{equation}
The first bounds hold by selection. The middle
lower bound follows from~\eqref{eq:projpyth} and
the upper bound because the difference at the
omitted step is at most $\sqrt{a_l}$ and the
subsequent projections contract. Similarly
$d(y_{lk},y_l)^2\le a_k$ and $d(y_{lk},y_k)^2\le a_l$.
On the other hand
\[
  d(y_{lk},z)^2\ge d(y_{lk},P_l y_{lk})^2+d(P_l y_{lk},z)^2
                         \ge a_l+a_k-2\gamma
\]
by~\eqref{eq:projpyth} first for $l$ and then for
$k$, the additional projection still giving a
sequence omitting $k$ of length $\le h_0$.
Equation~\eqref{eq:flagquad} for the diagonals
$y_{lk},z$ and $y_l,y_k$ proves the final inequality
of~\eqref{eq:omitproj}. The identity between $y_l$ and $z$ has shift
$\le L_{i_l}$ in both directions: this holds at the omitted step by the bounds
on the matrix units and persists under the later projections by
Lemma~\ref{lem:projectcost}.

Set
\[
  J_l=\{0,1\}^{2^{i_l}},\qquad m_l=|J_l|.
\] Remove
the repeated coordinates from $z$, obtaining
$z_0$ on the remaining coordinate set, of size
$a$, including the unused suffixes at the chosen
positions. Removing the repeated coordinates in $y_l$
gives $b_l$ on the product of $J_l$ and this common set,
satisfying all prescribed shift bounds for maps acting
within $J_l$. Its squared distance to any flag repeated from the common factor is
at least $d_l$, by repeating both back and using
\eqref{eq:projpyth}.

In the selection above take $\gamma=\theta^2$
with $0<\theta<1$. Round the weights $u$ of
$z_0$ to $\theta\lfloor u/\theta+v\rfloor$
using one uniform $v$ in $[0,1]$. The resulting
flag $z'$ uses old weak cuts at the corresponding
thresholds. The error is conditionally centred
and bounded by $\theta$, so in the pair law with
$b_l$ the expected squared distance increases by
at most $\theta^2$. Since each excess over $d_l$
is $\ge0$, some single $v$ gives simultaneously
\begin{equation}\label{eq:roundedcentre}
     0\le d(b_l,\operatorname{rep}_{J_l} z')^2-d_l
                         \le f_0=2h_0\theta^2 ,
\end{equation}
since the sum of the excesses has expectation
at most $f_0$ by~\eqref{eq:omitproj}.

For mesh values $c$ put $V_c=z'(c)$ and
$Q_c=V_c/V_{c+\theta}$. Use as new base
$\bigoplus_c Q_c$ on the finitely many nonzero
layers, dividing dimensions by $a$. Keep all
mixed subspaces as in Section~\ref{sec:flagmetric}.
On $Q_c^{J_l}$ take at $t$ the image of
$b_l(t+c)\cap V_c^{J_l}$ and take the direct sum
over $c$ as $F_l(t)$. The law of $F_l$ is the
difference of the weights in~\eqref{eq:roundedcentre},
with $b_l$ first, by subtracting successive
intersection dimensions. The shift bounds persist since
the maps act on $J_l$ only, and all weights have
absolute value $\le L_{i_l}+1$.

\begin{prop}\label{prop:manylevels}
For any such list of levels and all sufficiently
small $\theta>0$ the constructed flags have
\begin{equation}\label{eq:simultaneous}
 \begin{gathered}
   \|F_l\|^2\ge\kappa 2^{i_l}/512,\qquad
                 |\mathbb E F_l|\le\sqrt{f_0},\\
       [F_l^{\rm hor},F_k^{\rm col}]\ge-2\gamma
                                                    \qquad(l\ne k),
 \end{gathered}
\end{equation}
the pair being formed on the $m_k\times m_l$
rectangular array ($m_k$ lines of length $m_l$).

For every specified subspace $Y$ of the new base,
\begin{equation}\label{eq:allbias}
       m_{F_l}(Y^{J_l})\le m_l\big(f_0/(2\theta)+\theta/2\big).
\end{equation}
\end{prop}
\begin{proof}
The squared norm is at least $d_l$, which is
at least $\kappa 2^{i_l}/256-\gamma$
by~\eqref{eq:positiondefect} and~\eqref{eq:omitproj}.
Take $\gamma\le\kappa 2^{i_0}/512$. Translating
the rounded centre by a constant optimally would
decrease its squared distance to $b_l$ by the
square of the difference of the means. The
resulting squared distance would still be at least
$d_l$, so~\eqref{eq:roundedcentre} proves the
second bound.

For the third, take both flags
on $J_l,J_k$ and the common coordinate set. Passage to
successive quotients does not increase distances, and
subtracting the same $c$ on each layer preserves them,
so the squared pair distance is $\le d_l+d_k+4\gamma$
by~\eqref{eq:omitproj}. Use the squared norm
lower bounds $d_l,d_k$ and expand.

To prove~\eqref{eq:allbias}, filter $Y$ by the
successive partial sums of the direct sum and represent its
successive images by
$V_{c+\theta}\subseteq Z_c\subseteq V_c$.
The dimension of $Y^{J_l}\cap F_l(t)$ is at
most the sum of the corresponding intersection
dimensions for the successive images, with the
new normalization. In layer $c$ the latter
intersection before normalization has dimension
\[
     r\big(b_l(t+c)\cap Z_c^{J_l}\big)
                   -r\big(b_l(t+c)\cap V_{c+\theta}^{J_l}\big).
\]
Indeed, any representative in $V_c^{J_l}$ of a
class in $Z_c^{J_l}/V_{c+\theta}^{J_l}$
lies in $Z_c^{J_l}$; the correction terms for
$Y$ add exactly. Integrating and changing variables
gives
\[
 a\,m_{F_l}(Y^{J_l})\le
   \sum_c\big(G_{b_l}(c,Z_c^{J_l})-
                       G_{b_l}(c,V_{c+\theta}^{J_l})\big).
\]

Promote $Z_c/V_{c+\theta}$ from weight $c$ to
$c+\theta$ in $z'$ simultaneously over $c$;
the intermediate subspaces are nested and give
another flag on the common coordinate set. For
$c<u\le c+\theta$ this replaces the old cut
$V_{c+\theta}$ by $Z_c$. Denote the decrease
in squared distance to $b_l$, after repetition,
by $\Delta$. We have
\[
 \frac{a m_l}{2}\Delta=
 \sum_c\int_c^{c+\theta}
   \big(G_{b_l}(u,Z_c^{J_l})-
                  G_{b_l}(u,V_{c+\theta}^{J_l})\big)\,du .
\]
Indeed, the change in the pairing integrates the
differences of $m_{b_l}$ by~\eqref{eq:signedmass}
and the joint law.

The change in the other squared
norm uses $(c+\theta)^2-c^2=2\int_c^{c+\theta}u\,du$
for each piece. The decrease is at most $f_0$ by
\eqref{eq:roundedcentre}. The integrand for $c$
is affine of slope $-m_l r(Z_c/V_{c+\theta})$,
and $\sum_c r(Z_c/V_{c+\theta})\le a$. Hence the value of the sum at the left endpoints exceeds its mean by at most $a m_l\theta/2$.
Division by $a$ proves~\eqref{eq:allbias}.
\end{proof}

\section{Independent subspaces at disjoint sites}
\label{sec:indepflags}

\sectionopening{In this section, we use the simultaneous estimates of
Proposition~\ref{prop:manylevels} to construct subspaces whose ranks multiply
on disjoint sets of indices.}

The subspaces considered are projections of solution spaces of systems of
linear conditions; the auxiliary variables are kept when maximizing the
ranks of these systems.

\subsection{An integral against a subspace}\label{sub:generic60-1}

\sectionopening{In this subsection, we integrate the dimensions of
intersections with a fixed subspace to extend~\eqref{eq:allbias} from the
base space to its finite powers.}

For $X\subseteq M^a$, $Y\subseteq M^t$ in a
linear space with rank, put
\[
       X\boxtimes Y=\{z\in M^{a\times t}:
                \text{each column is in }X,\
                \text{each horizontal vector is in }Y\}.
\]
For a bounded flag $F$ in $M^a$ put
\begin{equation}\label{eq:flagbias}
    \beta_F(Y)=\int_\R
       \big(r(F(u)\boxtimes Y)-\one_{u\le0}a r(Y)\big)\,du .
\end{equation}
For $t=1$ this is $m_F(Y^a)$. If $\beta_F(Y)\le c$
for all $Y$ in one variable, then $\beta_F(Y)\le tc$
for all $Y$ in $t$ variables. Indeed, filter $Y$ by its intersections with the first $j$
coordinate subspaces taken together and let $Y_j\subseteq M$
be the successive images.

The corresponding
filtration by columns of $F(u)\boxtimes Y$
has successive images contained in $F(u)\cap Y_j^a$.
Since $\sum_j r(Y_j)=r(Y)$,
the correction terms add exactly. Filtering by
summands, the same proof gives the sum of the
respective bounds for a direct sum of flags over
separate base summands (normalized as the sum),
also for tests $Y$ mixing the summands.

If $F$ has mean zero and $G$ is a bounded flag
in $M^t$, then
\begin{equation}\label{eq:biaspair}
                  at[F^{\rm col},G^{\rm hor}]
                        =\int_\R\beta_F(G(v))\,dv .
\end{equation}
Indeed, write each weight as the integral of the
upper-cut indicator less $\one_{u\le0}$,
multiply, and integrate first in the variable of
$F$. The correction for $G$ pairs with the zero
mean of $F$. For a scalar matrix $A$ from $b$
variables to $t$ variables and $X\subseteq M^b$ we have
\begin{equation}\label{eq:biaskernel}
          \beta_F(X)+\beta_F(Y)\le
          \beta_F(X\cap A^{-1}Y)+\beta_F(AX+Y).
\end{equation}

Indeed, on arrays at level $u$ apply $A$ in the
horizontal coordinate of the first array and add the
second. The kernel identifies with
$F(u)\boxtimes(X\cap A^{-1}Y)$, since scalar
combinations of columns remain in $F(u)$, and
the image is contained in $F(u)\boxtimes(AX+Y)$.
Rank and nullity on the horizontal vectors without column
conditions make the corrections cancel.

\subsection{Symmetry at the finite stages}\label{sub:generic60-2}

\sectionopening{In this subsection, we average the flags of
Proposition~\ref{prop:manylevels} over permutations and prove equality in the
integral estimate for presentations omitting a specified index.}

Use the uncountable set $\Xi$ of
Section~\ref{sec:operatorrings}, calling its
elements sites. Use the infinite set of levels $j$
of~\eqref{eq:levelsize} with $j\ge i_0$. Initially
take a finite nonempty subset $S$ of sites and
a finite nonempty subset of levels. Apply
Proposition~\ref{prop:manylevels} with one index for
each pair $(s,j)$ on these lists. Put $N=|S|$.
Take a direct sum of the common base over
\[
                 (\pi,c)\in \operatorname{Sym}(S)\times[N!]^{S},
\]
normalizing to dimension one. On copy $(\pi,c)$
let $F_{s,j}$ be the original flag indexed by
$(\pi^{-1}s,j)$. The moment and pairing estimates
\eqref{eq:simultaneous} average, and~\eqref{eq:allbias}
holds on the sum by the filtration argument.

A permutation $\sigma$ of $S$ acts by
\[
                   (\pi,c)\longmapsto
                        (\sigma\pi,c\circ\sigma^{-1}),
\]
relabelling the flags. At each site $s$ and
for every $d\le N$ take the $d\times d$ matrix
units acting on coordinate $c_s$, by the same
identification $[N!]\simeq[d]\times[N!/d]$ at
every site. They preserve all flags, commute
across distinct sites and are conjugated to the
appropriate units under relabelling; none of these
operations divides in $K$.

Pass to an ultralimit along tails of the finite
site and level sets ordered by inclusion, with
errors tending to zero. Precisely, also direct by
increasing positive integers $k$ and at each stage
choose $\theta$ small enough that $\sqrt{f_0}$,
$2\gamma$ and $f_0/(2\theta)+\theta/2$ in
\eqref{eq:simultaneous} and~\eqref{eq:allbias}
are at most $1/k$ for the finite list,
possible since $f_0=2h_0\theta^2$. Use
Lemma~\ref{lem:rankrealize} with names for the
rational cuts, the graphs of the matrix units
and those of finitary permutations, meaning
permutations moving only finitely many sites.
An unavailable name can denote zero before it
becomes available. Complete in $\partial$ and
recover actual flags by left limits along rational
levels; a raw rational cut can differ from that
limit only at one of the countably many jumps of
dimension. The bounds on filtration shifts pass to the
limit by taking rational thresholds increasing to the given one, since the
bounds are integers.

All the integrals of one or two cut dimensions
in these bounds pass to the limit. On the fixed
bounded weight ranges for given levels, upper and
lower rectangular grid sums in each variable
differ by at most the mesh times the ambient
dimension, times the length of the other range
if present, by monotonicity; the zero-level
corrections are explicit.

Means,
second moments and pairings can be written using
these integrals by translating weights and
integrating level indicators. Thus the resulting
flags are centred, retain the squared norm lower
bounds, satisfy $\beta_F(Y)\le0$ for every
specified $Y$ and have nonnegative cross pairings
at distinct sites. The bound on $\beta$ persists
in the completion by continuity in $Y$.
Equation~\eqref{eq:biaspair} forces each such
cross pairing to be zero; its integrand is $\le0$
and left continuous, so it vanishes at every level.

Call the actual rational cuts just obtained and
the specified graphs the \emph{primary subspaces}.
A primary presentation is a system as in
Lemma~\ref{lem:rankrealize} using these subspaces
and scalar equations. The sites displayed by a
cut or matrix unit are its one site, those of a
permutation graph its moved sites. A presentation
displays the union of these finite sets for its
named subspaces. For $F=F_{s,j}$ we have
\begin{equation}\label{eq:omitbias}
          \beta_F(Y)=0\quad\text{when a presentation of }Y
                                               \text{ omits }s .
\end{equation}

Indeed, the full and zero spaces give equality,
as do the cuts at other sites by the preceding
pairing argument. The graph of an operator preserving
the cuts of $F$ gives equality by projection onto
the first variable of the array graph.
With all $\beta$ nonpositive,
\eqref{eq:biaskernel} gives closure of equality
under intersections and sums by $A=1$, under
scalar images by $Y=0$ and under scalar inverse
images by $X$ full; products follow by separating
coordinates. This proves~\eqref{eq:omitbias},
including all existential projections. Similarly
an operator at sites disjoint from those displayed
by a presentation preserves the presented subspace,
since it also acts on the auxiliary variables;
e.g.\ the units at one disjoint site and finitary
permutations with disjoint moved sites.

\subsection{Maximizing the ranks of systems with auxiliary variables}\label{sub:generic60-3}

\sectionopening{In this subsection, we enlarge the systems of
Lemma~\ref{lem:rankrealize} so that the dimensions of their projections can
be compared under restriction.}

Write each primary presentation $\lambda$ in
the form $X_\lambda=\pi_\lambda H_\lambda$, where
$H_\lambda$ is the intersection of its conditions in both the free
and the auxiliary variables and $\pi_\lambda$
retains $a_\lambda$ free variables. Add a separate
named subspace $A_\lambda$ in these $a_\lambda$ variables for each
presentation, displaying the same sites, since
existential projection need not commute with
restriction: the graph in $(K^2)^2$ of the
interchange of the coordinate vectors projects onto
$K^2$, while restricting both variables to $K e_1$
first leaves $0$. We must control the ranks of the
projected spaces under restriction without assuming
that the auxiliary variables can be chosen in the
restricted subspace.

For a linear space with rank let its \emph{dimension vector} consist of the
dimensions of all systems in this enlarged language. Let $\mathcal P$ be the
compact set of dimension vectors satisfying the following conditions.
\begin{enumerate}
\item There are the specified graphs with their
group, matrix unit, disjoint commutation and
relabeling laws. In particular each finitary
permutation implements relabeling on all named subspaces,
including $A_\lambda$, and each unit at any site
outside the displayed set of a named subspace preserves it.
\item The raw rational cuts at level $j$ decrease,
are full below $-(L_j+1)$ and zero above $L_j+1$.
All prescribed bounds on shifts for initial blocks hold for these cuts.
For the corresponding left-continuous flags we
require zero mean and $\beta_F(Y)\le0$ for every
presentation in the enlarged language, with
equality as in~\eqref{eq:omitbias}.
\end{enumerate}
The dimension vector $\rho_0$ constructed above with
$A_\lambda=X_\lambda$ satisfies the conditions,
by substitution; its rational cuts are those of
the left-continuous flags.

For a general dimension vector we keep track of the rational cuts separately and use
their left limits in the flag integrals. We require neither that the cuts
agree with these limits nor a lower bound
on moments. For compactness, place the
coordinates in the product of their closed
dimension intervals. By Lemma~\ref{lem:rankrealize}
arbitrary ultralimits are realized; all algebraic
conditions say that dimension gaps of particular
systems vanish; and the integral conditions are closed
by the uniform grid estimates just given, with
left limits formed after completion.

The presentations use the original named subspaces, since
left limits could make the dimension coordinates
discontinuous at jumps.

Consider positive unital real linear functionals
$\mathcal L$ on continuous real functions on
$\mathcal P$ with the expected dimension of each
raw primary cut fixed at its value for $\rho_0$.
These form a nonempty compact set: evaluation at
$\rho_0$ is one member, and the defining
conditions are closed in the product of intervals
$[-\|f\|_\infty,\|f\|_\infty]$ over continuous
$f$. The same constraints fix the expectations
of the squared flag norms by grid approximation.
Well order the primary presentations up to
relabeling of the finitely many displayed sites.

For each representative in order maximize over
the previous maximizers the expectation of
\begin{equation}\label{eq:profileobjective}
  S_\lambda=r(H_\lambda\cap\pi_\lambda^{-1}A_\lambda)
          -\frac12 r(A_\lambda)
          +\frac{r(A_\lambda)^2}{8(a_\lambda+1)} .
\end{equation}
At limit stages take intersections; compactness
gives a final $\mathcal L$. By maximality at the
first strict increase, no admissible functional
weakly increases all these expectations and strictly
increases one. Relabelled presentations have equal
values at each point of $\mathcal P$.

Let $E=\bigcap\{f^{-1}(0):f\ge0\text{ continuous},\ \mathcal L(f)=0\}$. It is
nonempty by compactness, since otherwise a finite
sum of such functions would have positive minimum. If $f=0$ on $E$, for each $\eta>0$
the compact set $\{|f|\ge\eta\}$ can be covered
by finitely many positive loci of these null
functions; a suitable multiple of their sum plus
$\eta$ bounds $|f|$, so $\mathcal L(|f|)=0$.
In particular $\mathcal L(f)\le\max_E f$ for all
$f$ by taking the positive excess.

Replace $A_\lambda$ by $X_\lambda$ throughout one
relabeling orbit. Substitution gives a continuous
map of $\mathcal P$ into itself since the same
sites suffice, and leaves every other objective
and every raw primary cut unchanged. The first
term of~\eqref{eq:profileobjective} equals
\[
         r(\ker(\pi_\lambda|_{H_\lambda}))
                    +r(A_\lambda\cap X_\lambda).
\]
The derivative of the last two terms as a function
of $r(A_\lambda)$ lies in $[-1/2,-1/4]$, so
shrinking to $A_\lambda\cap X_\lambda$, then enlarging
to $X_\lambda$, strictly improves the objective unless
$A_\lambda=X_\lambda$. Composing $\mathcal L$ with the
substitution cannot improve the expectation, so the
nonnegative improvement has expectation zero.

Thus at every point of $E$,
\begin{equation}\label{eq:auxequals}
                     A_\lambda=X_\lambda
                        \quad\text{for every }\lambda
\end{equation}
simultaneously, even for an uncountable language.

\subsection{Restriction and quotient}\label{sub:generic60-4}

\sectionopening{In this subsection, we compare the ranks before and after
restriction to $Y$ and passage to the quotient to prove the product
formula~\eqref{eq:profileindep}.}

Fix a primary presentation $Y\subseteq M^t$, $t>0$,
with variable rank $v=r(Y)$. Relabel all named subspaces
by one injection of $\Xi$ into the complement of
the sites of $Y$; every finite part agrees with
a finitary permutation and preserves all ranks.
In particular the copied operators preserve $Y$
and $\beta_F(Y)=0$ for every copied flag.

For $0<v<t$ form the two structures on $Y$ and
$M^t/Y$ with dimensions normalized by $v$ and
$t-v$. A copied named subspace $X$ in $a$
variables gives the restriction $X^+=X\boxtimes Y$
and the quotient $X^-$ given by the
image of the $t$-fold repetition in $(M^t/Y)^a$, so
\begin{equation}\label{eq:profilesplit}
            v r_+(X^+)+(t-v)r_-(X^-)=t r(X).
\end{equation}
The graph identities and inclusions persist since
the relevant operators preserve $Y$; so do those
for the scalar matrices with prescribed shifts, which act only on the
$a$ horizontal vectors of each repeated array.

For a presentation of $Z$ in $b$ variables in either
system denote by $\widetilde Z$ its inclusion or
its full inverse image, respectively; it has a
presentation in the old structure. For restriction,
require also every auxiliary variable to lie in $Y$.
For quotient, check each linear equality modulo
$Y$ and each named subspace by allowing addition of
a tuple in $Y$ to a representative lying in the
repeated named subspace; eliminating the auxiliary variables gives the full
inverse image of the resulting subspace. The extra sites used are among
those of $Y$.
If the original presentation omitted one site,
the lift omits its copied site.

The array definitions give
\begin{equation}\label{eq:liftbias}
 \begin{split}
       v\beta_{F^+}(Z)&=\beta_F(\widetilde Z),\\
       (t-v)\beta_{F^-}(Z)&=\beta_F(\widetilde Z)-b\beta_F(Y).
 \end{split}
\end{equation}
For restriction these are the same arrays with
the original dimensions. For quotient lift each
of the $b$ columns through the image cut. The
horizontal conditions hold precisely in $\widetilde Z$.
The kernel on the arrays consists of $b$ copies
of $F(u)\boxtimes Y$, and the dimension correction
is as displayed because
$r(\widetilde Z)=(t-v)r_-(Z)+bv$ in this case.
This holds at all continuity levels, which suffices
for the integrals.

Taking the
full space in one variable proves zero means, since
$\beta_F(Y)=0$ and the original mean vanishes.
Hence $\rho_+,\rho_-$ are admissible, including
nonpositivity and~\eqref{eq:omitbias}. Their coordinates are
continuous for $0<v<t$ by the lift description
and normalization.

Set $\chi(v)=4v(t-v)/t^2$. On continuous functions
on $\mathcal P$ use the positive unital map
\[
 f\longmapsto
 (1-\chi(v))f(\rho)+\chi(v)
                \left(\frac vt f(\rho_+)+\left(1-\frac vt\right)f(\rho_-)\right)
\]
for $0<v<t$, with original values at the endpoints;
the resulting functions are continuous even at the endpoints by
boundedness. Composing $\mathcal L$
with the map preserves the required marginal
expectations by~\eqref{eq:profilesplit}.

Consider the first term in~\eqref{eq:profileobjective}.
For the intersection of all its conditions, including
membership in $A_\lambda$ and keeping
all auxiliary variables, restriction commutes
with intersection. In the quotient, the image
of this intersection is contained in the intersection
of the images. Thus its weighted dimension does
not decrease, by the image and kernel identity.
The linear term in $r(A_\lambda)$ is preserved
by~\eqref{eq:profilesplit} since $A_\lambda$ itself
is a named subspace. The convex square strictly increases
at any point with $0<v<t$ where the two normalized
dimensions of that named subspace differ.

All objective improvements are nonnegative, so by
maximality each has expectation zero and vanishes
on $E$. Hence on $E$ we have $r_+(A_\lambda^+)=r(A_\lambda)$
by~\eqref{eq:profilesplit}. Using~\eqref{eq:auxequals}
for the original dimension vector, including for the copied
named subspace, proves
\begin{equation}\label{eq:profileindep}
        r(X\boxtimes Y)=r(X)r(Y)
             \quad\text{for primary presentations on disjoint sites}.
\end{equation}
Indeed, a further finitary permutation fixing the
sites of $Y$ moves the copied sites to any desired
disjoint finite set. The cases $v\in\{0,t\}$ are
immediate.

\subsection{A single dimension vector for unbounded levels}\label{sub:generic60-5}

\sectionopening{In this subsection, we use the upper bound
in~\eqref{eq:smallswap} to obtain a single system with large second moments
at arbitrarily high levels.}

\begin{lemma}\label{lem:manymoments}
There exists a dimension vector in $E$ such that
\begin{equation}\label{eq:manymoments}
               \|F_{s,j}\|^2\ge(\kappa/1024)2^j
\end{equation}
for an unbounded set of levels $j$ as
in~\eqref{eq:levelsize}, simultaneously at all
sites $s$.
\end{lemma}
\begin{proof}
Fix a site. For every dimension vector, exchanging the flag there with a
second repeated copy has squared
displacement at least $2\|F_{s,j}\|^2$, since
\eqref{eq:biaspair} applies also to its own cuts,
with nonpositive integrand by the defining inequalities
and continuity from the raw cuts.

The upper bound
in~\eqref{eq:smallswap} still applies, since the
shift bounds pass to left limits.
Consequently the continuous functions
$Z_j=2^{-j}\|F_{s,j}\|^2$ satisfy
\[
                   0\le Z_j\le C_1^2/2,\qquad
                   \mathcal L(Z_j)\ge\kappa/512 ,
\]
the latter by the fixed marginal dimensions
and~\eqref{eq:simultaneous}. All sites have equal
values by finitary permutations.

Project $E$ to the countably many coordinates
$Z_j$, obtaining a compact metrizable set, which
carries a probability law with the prescribed
expectations. In any finite
projection the expected vector lies in the closed
convex hull of the image, by
$\mathcal L(f)\le\max_E f$ for linear combinations
of the coordinates, since a point outside that
hull is separated by the direction from its
nearest point. Take finite distributions on the
compact image matching the first $n$ expectations
within $1/n$. Choose finite refining Borel
partitions of the image with diameters tending
to zero by ordered finite ball covers and common
refinements; by diagonal selection a subsequence
converges on the masses of all their cells.

Subdivide a probability interval recursively
according to these limiting masses, compatible
under each refinement. Away from the countably
many endpoints the nested closures have a unique
common point, measurable as the limit of chosen
cell representatives. Uniform continuity shows
that continuous expectations of this law are the
subsequential limits, giving the required coordinate
expectations. Each event $Z_j\ge\kappa/1024$
therefore has probability at least
$\kappa/(512 C_1^2)$ by the upper bound on $Z_j$,
so the decreasing intersection of the tail unions
has at least this probability. Lift any point
in it to $E$.
\end{proof}

\section{Complements and the ring of operators}
\label{sec:flagoperators}

\sectionopening{In this section, we construct the operator ring of
Theorem~\ref{th:flagoperators} from the independent subspaces of
Section~\ref{sec:indepflags}.}

\begin{theorem}\label{th:flagoperators}
There is an operator ring $\mathscr R$ of
characteristic $p$ as in Section~\ref{sec:operatorrings}
with bounded flags on the unit repeated over the
coordinate sets of $2^j$ binary coordinates, for unbounded levels $j$
of~\eqref{eq:levelsize}. They satisfy the prescribed
shift bounds of Section~\ref{sec:bitexchanges},
have mean zero and obey~\eqref{eq:manymoments}
and $\beta_F(Y)\le0$ for every subspace on every
finite coordinate set, using length for dimension.
\end{theorem}

Here the subspaces of finite free right modules
are the summands as in
Section~\ref{sec:operatorrings}. We first work
in the linear space with rank, before the
identification with these summands.

\subsection{Implementing permutations}\label{sub:generic61-1}

\sectionopening{In this subsection, we realize permutations by invertible
linear maps while retaining the rank formula~\eqref{eq:profileindep}.}

Choose the dimension vector of Lemma~\ref{lem:manymoments}.
Retain as specified subspaces all primary presentations
and then complete. Every permutation
of $\Xi$ preserves dimensions and the lattice
and scalar operations, since each finite part
agrees with a finitary permutation; hence it
acts on the completion. Use the convention
on supports of Section~\ref{sec:operatorrings}
for subspaces. Each subspace has a countable
support, the union of the sites displayed by
an approximating sequence.

Equation~\eqref{eq:profileindep} persists for
disjoint countable supports, even if they are
given only by their pointwise stabilizers. Indeed
for supports $S,T$ move any extra sites of the first
finite approximation off $T$ by a permutation
fixing $S$. Move extra sites of the second off
the first moved list by a permutation fixing $T$.
This preserves both errors, and fresh sites
exist by uncountability. Apply~\eqref{eq:profileindep}
to the moved approximants and use continuity.

Take a rank ultrapower on the positive integers
for a free ultrafilter, using the second case of
Lemma~\ref{lem:rankrealize} with names for all
sequences for each fixed number of variables. Every new system
again names a sequence by applying it coordinatewise.
Thus the subspaces are exactly sequences modulo
zero limiting distance. This ultrapower is complete.
Indeed pass to a Cauchy subsequence with successive
distances $<2^{-i}$. At coordinate
$k$ take the last term up to $k$ for which the
preceding initial list of these inequalities holds
at that coordinate. Each fixed finite list holds
on a set in the ultrafilter. The geometric tail
bounds the distance of the corresponding term to
the limit so constructed.

Permutations act coordinatewise and the countable
union of representative supports is a support.
For disjoint stabilizer supports move the extra
sites of these countable unions off one another as
above. This leaves the classes unchanged and proves
\eqref{eq:profileindep} by the coordinatewise
calculation. The selected flags on constant
sequences retain their shift bounds, means and moment
bounds. Nonpositivity of $\beta_F$ holds against
all new subspaces by the uniform grid argument
of Section~\ref{sec:indepflags}.

Let $\sigma$ be a permutation fixing a countable
$D\subset\Xi$ pointwise, and let a countable
list of subspaces be given. At coordinate $k$
approximate the first $k$ representatives within
$1/k$ by primary presentations. Choose a finitary
permutation fixing $D$ and agreeing with $\sigma$
on all their displayed sites, by closing the
finitely many paths of the partial permutation
outside $D$. The named invertible graph of this
permutation and its inverse have supports disjoint
from $D$. Its action on the approximants agrees
with $\sigma$. Thus the sequence gives one
invertible map $u$ with specified graph supported
off $D$ which implements $\sigma$ on the entire
list, acting on each coordinate. The error for a
fixed entry is $\le2/k$ once it is listed.

\subsection{From small intersections to complements}\label{sub:generic61-2}

\sectionopening{In this subsection, we use the independence
in~\eqref{eq:profileindep} to approximate complementary subspaces and then
pass to the limit in rank.}

Write $M$ for the resulting base space. At a
fresh site take $b$ by $b$ matrix units, put
$T=e_{11}M$ and use
\[
 P:T^b\longrightarrow M,\quad
      (v_i)\longmapsto\sum_i e_{i1}v_i,\qquad
               P^{-1}v=(e_{1i}v)_i .
\]
The graphs are specified and $r(T)=1/b$ by
the mutually isomorphic diagonal images.
If $X\subseteq M$ and $D\subseteq M^b$ have
supports avoiding that site, put $C=P(D\cap T^b)$.
Then
\begin{equation}\label{eq:simplecompress}
          r(C)=r(D)/b,\qquad
                         r(X\cap C)=r(X^b\cap D)/b .
\end{equation}
The first equality follows from
\eqref{eq:profileindep}. For the second intersect
the graph of $P$ with $X^{b+1}$. Its dimension
is $r(X)$ by~\eqref{eq:profileindep}. It projects
injectively, hence onto, both $X^b\cap T^b$ and $X$,
which have that dimension. Intersect also with $D$
on the source and apply~\eqref{eq:profileindep}
to $X^b\cap D$ and $T$.

For rational $0\le c\le1-r(X)$ choose $C\subseteq M$
of rank $c$ by sums of diagonal matrix unit images.
Let $t=r(X\cap C)$. Use the internal implementation
above for a permutation moving a support of $X+C$
off one of $X\cap C$. Its invertible map $u$
gives
\[
                r((X\cap C)\cap u(X+C))=t\,r(X+C).
\]
Form
\[
            D=\{(a,b+u^{-1}a):a,b\in C\},\qquad r(D)=2c.
\]
The first projection of
$D\cap X^2$ has kernel isomorphic to $X\cap C$
and image $(X\cap C)\cap u(X+C)$, since solvability
for the second coordinate means $u^{-1}a\in X+C$.
By~\eqref{eq:simplecompress} with two units on
a fresh site, we obtain a new $C$ of the same
rank $c$ but with intersection dimension
\[
          t(1+r(X+C))/2\le t-t^2/2 .
\]
Iterating, $r(X\cap C)\to0$; taking $c\to1-r(X)$
gives approximate complements with
arbitrarily small intersection and missing dimension.

For exact complements set
$D_X(C)=r(X\cap C)+1-r(X+C)$. Take an approximate
complement $B$ of $X\cap C$ with both errors
at most $\eta$, and put $Y=C\cap B$. Then
\[
        r(X\cap Y)\le\eta,\qquad
        r(C)-r(Y)\le1-r(B)\le r(X\cap C)+\eta ,
\]
so $r(X+C)-r(X+Y)\le2\eta$ by modularity.
Take a similar approximate complement $E'$ of
$X+Y$ and put $C'=Y+E'$. We have
\[
        r(E')\le1-r(X+C)+3\eta,\qquad
                        \partial(C,C')\le D_X(C)+4\eta ,
\]
since both contain $Y$. Moreover
\[
         r(X\cap C')\le r(X\cap Y)+r((X+Y)\cap E')\le2\eta
\]
by mapping modulo $Y$, and $1-r(X+C')\le\eta$.
Thus $D_X(C')\le3\eta$. Iterating with a
summable sequence of positive errors gives a
Cauchy sequence, whose limit is a complement
by continuity and strict dimension.

For a subspace in more variables complement its
last-coordinate image in $M$ and complement
the kernel of this projection in the preceding
coordinates by induction. The direct sum of the
two complements is disjoint from the original
subspace and spans together with it. Indeed first
resolve the last coordinate and then the remaining
ones modulo the kernel.

\subsection{Endomorphisms and projectives}\label{sub:generic61-3}

\sectionopening{In this subsection, we identify the specified maps with
matrices over an endomorphism ring and verify the properties required in
Section~\ref{sec:operatorrings}.}

Take $\mathscr R$ to be the endomorphisms of $M$
with specified graphs. Sums, compositions and
inverses of bijections have specified graphs,
and $K$ acts centrally. Specified maps of finite
powers are precisely the matrices over this ring,
by coordinate insertion and projection. Projection
along any specified complement has specified
graph. Invert a matrix on a complement of its
kernel onto its image and extend the inverse
by zero on a complement of the image. In particular
$xyx=x$ is soluble for every $x\in\mathscr R$.

Give each matrix the dimension of its image as
rank. This is faithful, subadditive, monotone
under multiplication on either side and additive
on orthogonal idempotents. The graphs of $x,y\in\mathscr R$ have distance
$2r(x-y)$, by computing $\ker(x-y)$.
A limit of such graphs has full domain and zero
vertical kernel by continuity of projection and
intersection. Hence the ring is complete in rank,
and there are projectors of rank $1/2$ also in
characteristic $2$.

Relabeling graphs gives rank-preserving ring
automorphisms with countable supports for the
elements. For $x,y$ supported on disjoint sets,
apply~\eqref{eq:profileindep} to their graphs.
The space of $2\times2$ arrays satisfying the
two graph conditions has dimension $1$. Projection
to the upper left entry is injective and hence
onto. Reading the bottom right entry in the two
orders shows $xy=yx$. Also
\[
      r(xy)=r(y)-r(\ker x\cap\operatorname{im} y)
              =r(y)-(1-r(x))r(y)=r(x)r(y),
\]
again by~\eqref{eq:profileindep}, since the
kernel and image have the respective supports.
The implementing map $u$ for a countable list
of graphs is a unit. It sends the graph of $x$
to that of $uxu^{-1}$ by acting on both coordinates.
This verifies all the operator axioms.

Every specified subspace is an idempotent image.
For idempotents $e,f$ in a fixed size, inclusion
of their images on $M$ amounts to $fe=e$, which
is also inclusion of the corresponding summands
on the free right module. The inner inverse
equations give the same formulas for kernels
and images in both interpretations, hence also
for sums and intersections. Length agrees with
image dimension on cyclic summands by definition
and therefore on all summands by decomposition.
This identifies the flags with flags of summands
with the asserted distributions and shift bounds.
It proves Theorem~\ref{th:flagoperators}.\hfill$\square$

For a nonzero base object of length $m$, the
map~\eqref{eq:opnormalize} identifies its scaled
copy with the unit at length multiplier $1/m$.
In particular a flag on its repetitions transfers
with all normalized pair laws and scalar operations.
For finite flags this is exactness and scaling,
and for bounded flags one can use the grid
approximations, or apply the map to each cut,
using distance scaling for left continuity.

\section{Uniform moment bounds and the two shears}
\label{sec:clipflags}

\sectionopening{In this section, we use fourth moments to bound the weights
of the flags of Theorem~\ref{th:flagoperators} while retaining a positive
lower bound for exchange displacement.}

Let $x$ be one of the flags of
Theorem~\ref{th:flagoperators} with $n'=2^j=2L$
binary coordinates. From~\eqref{eq:biaspair} its pairing with
the transposed repetition is nonpositive. Thus
the full exchange has displacement at least
\[
                c_0\sqrt{n'},\qquad c_0=\sqrt{\kappa/512}.
\]
We use
$r$ for length and $d$ for the normalized flag
distance as before.

\subsection{Two estimates on tails}\label{sub:generic62-1}

\sectionopening{In this subsection, we express a tail integral in terms of
intersections of cuts and estimate the effect of truncation
in~\eqref{eq:tailclip}.}

For two bounded flags $x,y$ in ambient dimension
$d_0$ write $X,Y$ for their paired weights as in
\eqref{eq:jointcuts}. We say that they are within
$b$ in weights if the identity has filtration shift $\le b$ in both
directions; by~\eqref{eq:jointcuts}
and faithfulness, this means $|X-Y|\le b$ almost surely. For any $a\in\R$,
\begin{equation}\label{eq:tailex}
 \mathbb E(X-Y-a)_+=\frac1{d_0}
       \int_\R\big(r(x(t))-r(x(t)\cap y(t-a))\big)\,dt .
\end{equation}
Indeed integrate over $Y+a<t\le X$. Suppose
$x,x'$ and $y,y'$ are each within $b$ in weights.
At $a+2b$ the integrand for $x,y$ is bounded by
that for $x',y'$ at $a$ with $t$ replaced by $t-b$.

This uses $x(t)\subseteq x'(t-b)$,
$y(t-a-2b)\supseteq y'(t-b-a)$ and the two
monotonicities of the excess dimension.
Integrating
over $a\ge0$, doubling and adding the reversed
inequality gives
\begin{equation}\label{eq:tailreplace}
        \mathbb E\big((|X-Y|-2b)_+^2\big)\le d(x',y')^2 .
\end{equation}

For $b>0$ use the flag
\[
            J_b(x,y)(t)=(x(t)\cap y(t-b))+y(t+b).
\]
It is within $b$ in weights of $y$. If $y,z$
are within $w\le b/2$ in weights then $J_b(x,y)$
and $J_b(x,z)$ are within $w$, since the operation
is monotone in each argument and translates under a
common translation. The two cuts at $t$ both contain
\[
              (x(t)\cap y(t-b+w))+y(t+b+w);
\]
subtract its dimension from that of $J_b(x,y)(t)$,
which by modularity is
\[
         r(x(t)\cap y(t-b))+r(y(t+b))-r(x(t)\cap y(t+b)),
\]
and the same formula with each $y$ threshold
increased by $w$ applies to the common subspace.
Integrate the difference, divided by $d_0$.
Equation~\eqref{eq:tailex} in both directions
gives the result
\begin{align*}
 &\mathbb E\big[(X-Y-b+w)_+-(X-Y-b)_+\\
 &\hspace{42pt}+(Y-X-b)_+-(Y-X-b-w)_+\big]
             \le w\Pr(|X-Y|>b/2).
\end{align*}
Indeed the two differences lie in $[0,w]$
and are nonzero on disjoint events contained in
$\{|X-Y|>b/2\}$.
By~\eqref{eq:tailex} this bounds the expected
positive difference of the resulting weights. Reverse
$y,z$, add, and use the bound $w$ for the absolute
difference. Thus
\begin{equation}\label{eq:tailclip}
 d(J_b(x,y),J_b(x,z))^2\le
         w^2\big(\Pr(|X-Y|>b/2)+\Pr(|X-Z|>b/2)\big).
\end{equation}
The probabilities here are in the respective
pair laws.

\subsection{A fourth moment estimate}\label{sub:generic62-2}

\sectionopening{In this subsection, we compare exchanges in three copies of
the coordinate set to obtain the uniform fourth moment
estimate~\eqref{eq:uniformfourth}.}

Let $y,u$ be repetitions of the selected flag
on the first and second coordinate sets, respectively,
and set $P(t)=\Pr(|Y-U|>t)$. Repeat further over
a third copy for exchanges with the first.
Take $b\ge4C(j+1)$ and apply~\eqref{eq:tailclip}
to $J_b(u,y)$ and its transforms in the recursion
\eqref{eq:smallswap} using the first and third
copies. The projection of $y$ to repetitions in the first binary
coordinate is fixed by exchanging this coordinate between the
first and third copies. The two identity bounds give a shift
$\le2C$ in both directions between $y$ and its image.

An internal
half-swap at step $i$ moves it by $\le C(i+1)$
in weights. All these operations fix $u$, so
the two probabilities in~\eqref{eq:tailclip} are
equal. The displacements of $J_b(u,y)$ are thus
at most the preceding weight bounds times
$\sqrt{2P(b/2)}$.

Apply the same recursion now with distances only.
The internal half-swap may be made on the first
and third copies together, since the third
half-swap fixes $J_b(u,y)$. This bounds its full
exchange displacement by $C_1\sqrt{2n'P(b/2)}$.
The law of the weight difference between $y$ and
its full exchange with the third copy is that
defining $P$, by repetition.
Use $J_b(u,y)$ and
its transform as the approximants in
\eqref{eq:tailreplace}, obtaining
\[
              b^2P(3b)\le2C_1^2 n'P(b/2).
\]
For smaller $b$ simply use $P(3b)\le P(b/2)$.
Since $(j+1)^2/2^j\le9/4$ for $j\ge0$,
\[
        P(t)\le C_3^2 n't^{-2} P(t/6),\qquad
        C_3^2=\max(18C_1^2,324 C^2)\qquad(t>0).
\]
Three iterations give
$P(t)\le\min(1,(6C_3\sqrt{n'}/t)^6)$.
Integration against $4t^3\,dt$, splitting at
$6C_3\sqrt{n'}$, gives
$\mathbb E(U-Y)^4\le3(6C_3)^4(n')^2$.

Since $t\mapsto t^3$ is increasing, the cubed weights
of $u$ give another bounded flag whose pairing
with $y$ is nonpositive by~\eqref{eq:biaspair},
using the zero mean of $y$. Convexity of the
fourth power at $U$ gives
$U^4\le(U-Y)^4+4U^3Y$. Hence for the original
weight $X$ of $x$,
\begin{equation}\label{eq:uniformfourth}
             \mathbb E X^4\le C_4^4 (n')^2,\qquad
                                     C_4=3^{1/4}6 C_3 .
\end{equation}
Hence truncation at $\pm A$ moves $x$ by
$\le C_4^2 n'/A$ in $d$. Applying a common
nondecreasing continuous $1$-Lipschitz function
to two flags' weights does not increase their
distance, since the joint cuts give the transformed
pair law.

\subsection{Separating the auxiliary coordinates}\label{sub:generic62-3}

\sectionopening{In this subsection, we separate the auxiliary coordinates
from the last $L$ binary coordinates to estimate the displacements of the two
shears and the permutation in~\eqref{eq:bitquestion}.}

For the data~\eqref{eq:levelsize} write again
$B=\{0,1\}^{\Sigma}$ and $\Lambda=\{0,1\}^L$.
Set
\[
 A_*=\max(1,16C_4^2/c_0),\qquad
 c_*=\frac{c_0}{4A_*},\qquad
                     D_*=\frac{2\sqrt2 C_2+2C}{A_*}.
\]

\begin{prop}\label{prop:twoshears}
For unbounded $m$ of~\eqref{eq:levelsize} there is
a flag $Y$ on the unit indexed by $\Lambda$ and
weights in $[-1,1]$, with full exchange displacement
at least $c_*$. The displacements by $G_+,G_-$
and by $\mathcal Q$ of~\eqref{eq:bitquestion}
are each at most
\begin{equation}\label{eq:threebounds}
                     \eta_m=2D_*/\sqrt m .
\end{equation}
For $\mathcal Q$ measure displacement on the
repetition over all of $B$.
\end{prop}
\begin{proof}
The distances for exchange of the two halves of
$x$ differ by $\le2Cj$ by the internal
half-swap, and their squared sum is $\ge2c_0^2L$
by~\eqref{eq:swapadd}. Since $j/\sqrt L\to0$,
the last half has displacement $\ge
c_0\sqrt L/2$ for large $m$. Truncate at
$\pm A_*\sqrt L$. The displacement loss is
$\le4C_4^2\sqrt L/A_*$ by~\eqref{eq:uniformfourth}
and the triangle inequality, leaving
$\ge c_0\sqrt L/4$.

Exchange the first $b=h+2$ binary coordinates in the other
half with $b$ additional binary coordinates. Apply the generator
of Section~\ref{sec:bitexchanges} for the four values of the
two distinguished coordinates, then interchange the blocks again.
On the original flag the displacement is at most
\[
                         2 C_2\sqrt b+C(j+1)
\]
by the estimate for initial blocks following~\eqref{eq:smallswap} and the
shift bounds on the generator and its inverse. Both exchanges contribute,
since the first half may carry part of the flag.
Truncation preserves this upper bound. Divide all
weights by $A_*\sqrt L$. Since $b\le 2h$ and
$(j+1)/\sqrt h\le 7m/2^{2m}\le2$ for the levels
under consideration, the resulting displacement
is at most $D_*/\sqrt m$. The exchange
of the last half still has displacement $\ge c_*$.

Regard the first half as a base object of length
$2^L$ and use~\eqref{eq:opnormalize} to pass to
the unit, preserving all normalized quantities.
We now have $Y$ on $\Lambda$ and the conjugated
operator uses the additional coordinates for
the two distinguished indices and $r$. Its squared
displacement is the average over the four equal parts.
Indeed the repeated flag and its image are direct
sums on those parts, so the intersection dimensions
add. Thus each individual distance is
$\le2D_*/\sqrt m$, proving~\eqref{eq:threebounds}.
\end{proof}

\section{Width against random signs}
\label{sec:width}

\sectionopening{In this section, we deduce a lower bound for the expected
width of a flag from the displacement estimates of
Proposition~\ref{prop:twoshears}.}

For $f:\Lambda\to\R$ let $D_f$ be the diagonal
flag with these weights on the coordinate summands
of the unit repeated over $\Lambda$. Define
\[
              W_Y(f)=-[Y,D_f]-[Y,D_{-f}] .
\]
The following theorem is the form of the flag
construction of \textit{constantterm} \cite{CT} we use both
for the action and for later comparisons.
All signs below are real numbers, including when
$p=2$.

\begin{theorem}\label{th:wideflags}
For each prime $p$ there is one operator ring of
characteristic $p$ and one constant $K_0\ge1$
with the following property for unbounded
positive integers $n$. There are finite nonempty
sets $\Lambda,\Sigma$, permutations $\pi_\lambda$
of $\Sigma$, signs $w_{i,l}$ for $i\in\Sigma$,
$l\in[n]$, and a finite flag $Y$ on the unit
repeated over $\Lambda$. For independent fair
signs $\xi_{i,l}$ set
\[
          f_\xi(\lambda)=|\Sigma|^{-1/2}
             \sum_{i\in\Sigma,\ l\in[n]} \xi_{i,l} w_{\pi_\lambda(i),l}.
\]

Then for $B=\{0,1\}^{\Sigma}$ and the permutation
$\mathcal Q(r,\lambda)=(r\circ\pi_\lambda,\lambda)$,
\begin{equation}\label{eq:wideflags}
 \|Y\|\le1,\quad
 d(\operatorname{rep}_B Y,\mathcal Q\operatorname{rep}_B Y)
                   \le K_0/\sqrt n,\quad
             \mathbb E_\xi W_Y(f_\xi)\ge\sqrt n/K_0.
\end{equation}
The same data and bounds persist under any unital
rank-preserving embedding into another operator ring.
\end{theorem}

\subsection{The contribution of a coordinate subset}\label{sub:generic63-1}

\sectionopening{In this subsection, we measure the failure of a subspace to
split over a coordinate subset and its complement and prove the approximation
in Lemma~\ref{lem:coordinateapprox}.}

Take the flag of Proposition~\ref{prop:twoshears}
and write $d_0=|\Lambda|$. For $S\subseteq\Lambda$
let $E_S$ be its coordinate space. Put
\[
 u_X(S)=r(X)-r(X\cap E_S)-r(X\cap E_{S^c}),\qquad
 H_*(S)=\frac1{d_0}\int_{-1}^1 u_{Y(t)}(S)\,dt .
\]
These functions are nonnegative, invariant under
$S\mapsto S^c$ and submodular. Indeed the two
intersections give independent subspaces of $X$
in direct sum, and $S\mapsto r(X\cap E_S)$ is
supermodular by the inclusion of the sum of
intersections in the intersection with the sum.
They vanish at $S=\emptyset,\Lambda$. We have
\begin{equation}\label{eq:widthgap}
          W_Y(f)=\int_\R H_*(\{\lambda:f(\lambda)\ge t\})\,dt .
\end{equation}

To check this, order the coordinate values and
write $f$ as its minimum plus a sum of successive
gaps times the indicators of the upper sets.
For $-f$ use minus that minimum and the negatives
of the gaps, or its own minimum with the gaps on
the complementary sets. In the pair law with
$Y$ each positive gap on $S$ contributes the gap
times $m_Y(E_S)/d_0$ to the bracket, by
\eqref{eq:signedmass}. Combining the two expansions
gives for that gap the coefficient
\[
          \frac{m_Y(E_\Lambda)-m_Y(E_S)-m_Y(E_{S^c})}{d_0}
               =H_*(S)
\]
in the width. The correction terms cancel by
additivity, proving~\eqref{eq:widthgap}.

In particular the width is even, unchanged by
constant shifts, positively homogeneous and
submodular for coordinatewise minima and maxima.
It is also convex, as for the Lov\'asz extension \cite{Lov83}. The sorted expression for
\eqref{eq:widthgap} is a linear expression with
the successive increments of $H_*$ in descending
coordinate order as coefficients. In any order
the sum of those increments over a given subset
is at most its value by diminishing increments.
Thus the sorted expression is the maximum over
all orders, using the upper sets of the sorted
values and the zero total increment.

Each bracket with $D_f$ is similarly a minimum
of linear expressions, with successive increments
of $m_Y(E_S)/d_0$, by supermodularity. Each such
coefficient has absolute value $\le1/d_0$, since
the successive increment before division
is the mean weight in the single-coordinate
quotient, in $[-1,1]$. Hence $|W_Y(f)-W_Y(g)|\le2\|f-g\|_2$ for the
normalized Euclidean norm $\|f\|_2=(d_0^{-1}\sum_\lambda f(\lambda)^2)^{1/2}$.

\begin{lemma}\label{lem:coordinateapprox}
For every $\eta>0$ and subspace $X$ there is
a direct sum $Z$ of subspaces on the individual
coordinates with
\[
                \partial(X,Z)\le4\mathbb E_S u_X(S)+\eta
\]
for the uniform distribution on all subsets $S$.
\end{lemma}
\begin{proof}
On two copies let $T_S$ interchange the copies of each
coordinate in $S$. Both $X^2$ and
$T_S X^2$ contain two copies of
$(X\cap E_S)+(X\cap E_{S^c})$, so their
distance is $\le4u_X(S)$. The function
\[
                    V\longmapsto\mathbb E_S\partial(V,T_S X^2)
\]
is submodular by the distance formula and invariant
under all the interchanges, which act by symmetric
difference on $S$. Sum all translates of a subspace
with value within $\eta/2^{d_0}$ of the infimum.

By submodularity adjoining each translate raises
the value by $\le$ its excess over the infimum,
since the value on the intersection is at least
the infimum. We obtain an invariant $U$ with
\[
       \partial(U,X^2)=\mathbb E_S\partial(U,T_S X^2)
                               \le4\mathbb E_S u_X(S)+\eta .
\]
Let $V$ be the second projection of $U$ and $Z$
the sum of the intersections of $V$ with the
individual coordinates. If $(x,0)\in U$, interchanging
one coordinate at a time puts each individual
coordinate of $x$ in $V$, so $x\in Z$. Thus, by restriction to the first copy, the
excess dimension of $X$ over $Z$ is at most
that of $X^2$ over $U$; by projection, the excess
of $Z$ over $X$ is at most that of $V$ over $X$,
hence at most that of $U$ over $X^2$. Adding proves
the assertion.
\end{proof}

\subsection{An integral word for transposition}\label{sub:generic63-2}

\sectionopening{In this subsection, we factor the exchange matrix over $\Z$
and use Proposition~\ref{prop:twoshears} to bound the contribution of the
shear factors.}

For an invertible matrix $g$ write
$s_X(g)=\partial(X,gX)/2$; then $s_X(gh)\le s_X(g)+s_X(h)$
by isometry and the triangle inequality.
In the order of binary indices $(0,0),(1,0),(0,1),(1,1)$ put
\[
 \begin{aligned}
  D_+&=\diag(I+E_{10},I),& D_-&=\diag(I,I-E_{01}),\\
  H_+&=\begin{pmatrix}I&I\\0&I\end{pmatrix},
                   & H_-&=H_+^{\mathsf t}.
 \end{aligned}
\]
Direct multiplication gives
\[
 \begin{aligned}
      P&=D_+H_+D_+^{-1}H_+^{-1}=I+E_{(1,0),(0,1)},\\
      T&=D_-H_-D_-^{-1}H_-^{-1}=I-E_{(0,1),(1,0)}.
 \end{aligned}
\]
Indeed the upper block in the first commutator
is $E_{10}$ and the lower block in the second is
$-E_{01}$. On the two moving coordinates $PTP$
is $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Changing the sign of the output at $(0,1)$
gives exact exchange of the binary coordinates. These identities
hold over $\Z$, hence also in characteristic $2$.

Take the $L$-fold tensor power of this word,
regrouped by the two coordinate sets. Write $R(X)$
for $X$ on the second factor repeated over
the first. Each of the seven block diagonal
factors, counting the output sign, fixes $R(Z)$
for a coordinate sum as in
Lemma~\ref{lem:coordinateapprox}, since it acts
only on the first factor for each fixed index of the second. Its contribution
to $s_{R(X)}$ is thus
$\le d_0\partial(X,Z)$ by the triangle inequality.
The four upper and two lower tensor shears or
their inverses contribute $d_0s_X(G_+)$ and
$d_0s_X(G_-)$ per occurrence, respectively.
For the whole transposition $\tau$ let the
approximation error tend to zero to obtain
\[
       s_{R(X)}(\tau)\le d_0\left(
             28\mathbb E_S u_X(S)+4s_X(G_+)+2s_X(G_-)\right).
\]

Twice the integral of $s_{Y(t)}(g)$ is $d_0$
times the expected absolute difference of the
weights in $Y,gY$, by~\eqref{eq:tailex}. Thus
the integral for each shear is $\le d_0\eta_m/2$
by Cauchy--Schwarz and~\eqref{eq:threebounds}.
For the transposition on the repetition the
integral is $\ge d_0^2 c_*^2/4$, since the
absolute differences are $\le2$ and the
squared distance is $\ge c_*^2$. This yields
\[
           c_*^2\le112\max_S H_*(S)+12\eta_m.
\]
Hence for all sufficiently large selected $m$ there is
$S\subseteq\Lambda$ with
\begin{equation}\label{eq:splitwidth}
                             H_*(S)\ge c_*^2/224 .
\end{equation}

\subsection{A real Gaussian comparison}\label{sub:generic63-3}

\sectionopening{In this subsection, we compare the width for real normal
variables with the average over coordinate subsets in
Lemma~\ref{lem:coordinateapprox}.}

Use independent standard \emph{real} normal
variables $x_{i,l}$ (no Gaussian flags are assumed). Put $n=n_0=24m$ and
\[
       X_\lambda=(nh)^{-1/2}
             \sum_{i,l}x_{i,l} w_{\pi_\lambda(i),l}.
\]
For $\lambda\ne\mu$, $\operatorname{Var}(X_\lambda-X_\mu)>1/2$.
Indeed more
than $h/2$ indices use different sign words,
which differ in more than $n/4$ entries, each of
squared difference $4$. The increment variances
thus dominate those of
$X'=G\one_S/\sqrt2$ with an independent standard
normal $G$ and $S$ from~\eqref{eq:splitwidth}.

Convolve $W_Y$ with a smooth nonnegative
compactly supported probability kernel at
small scale. The result $F$ has bounded first
and second derivatives by the Lipschitz bound,
retains submodularity and is invariant under
constant shifts. Hence its Hessian has
the constant vector in its kernel and nonpositive off-diagonal
entries; for the latter, apply submodularity
to a two-coordinate rectangle and pass to the
mixed derivative. For
$A=\operatorname{Cov}(X)-\operatorname{Cov}(X')$
and $V_t=\sqrt t X+\sqrt{1-t}\,X'$ (compare \cite{Sle62}, \cite{Kah86}),
\begin{align*}
 \frac d{dt}\mathbb E F(V_t)
       &=\frac12\sum_{i,j} A_{ij}\mathbb E F_{ij}(V_t)\\
       &=-\frac14\sum_{i,j}(A_{ii}+A_{jj}-2A_{ij})
                                     \mathbb E F_{ij}(V_t)\ge0
                                           \qquad (0<t<1).
\end{align*}

Indeed in the derivative the term in
$X_i F_i(V_t)/(2\sqrt t)$ integrates by parts
in each independent standard normal, whose density
has derivative minus the variable times the density.
The chain rule gives
$\tfrac12\sum_j\operatorname{Cov}(X)_{ij}\mathbb E F_{ij}(V_t)$,
and the other term gives the negative covariance
expression for $X'$; this also covers singular
covariance matrices. Bounded derivatives and
finite first moments justify differentiation
locally and convergence of the expectations at
the endpoints. For the second equality use
vanishing on the constant vector and symmetry, and for the inequality
use the comparison of increment variances.

Convolution converges uniformly to $W_Y$ as
the scale goes to zero. Since
$\mathbb E|G|=\sqrt{2/\pi}$ by direct integration,
\eqref{eq:widthgap} gives
\[
             \mathbb E W_Y(X)\ge\mathbb E W_Y(X')
              =H_*(S)/\sqrt\pi\ge\lambda_0,
          \qquad \lambda_0=c_*^2/(224\sqrt\pi).
\]

\subsection{Conversion to fair signs}\label{sub:generic63-4}

\sectionopening{In this subsection, we truncate the normal variables and use
convexity to obtain the independent signs in Theorem~\ref{th:wideflags}.}

Truncate each $x_{i,l}$ at $\pm B_0$ with
$B_0=\max(1,\sqrt3/\lambda_0)$. The errors are
independent, centred and have variance
$\le3/(16B_0^2)$ since $(|G|-B_0)_+\le G^2/(4B_0)$
and $\mathbb E G^4=3$ by integration by parts.
Each entry of $X$ has the same error bound on
variance, so the loss in expected width is
$\le\sqrt3/(2B_0)\le\lambda_0/2$ by the
Lipschitz estimate.
Given the truncated variables, take conditionally
independent signs whose means are those values
divided by $B_0$. By independence and symmetry, these are
unconditionally independent fair signs.

The conditional expectation of $f_\xi$
is $\sqrt n/B_0$ times the vector obtained by
the truncation in $X$. Convexity and homogeneity
give
\[
              \mathbb E_\xi W_Y(f_\xi)
                         \ge\sqrt n\,\lambda_0/(2B_0).
\]
Together with~\eqref{eq:threebounds} this proves
\eqref{eq:wideflags} for bounded flags with
$K_1=\max(1,2\sqrt{24}D_*,2B_0/\lambda_0)$
in place of $K_0$.

Finally round toward zero on a mesh of size
$\delta'<1/(10K_1\sqrt n)$. The resulting
finite flag uses the old weak or strict upper
cuts, the strict ones obtained as increasing
limits. Its norm is $\le1$ and displacement
increases by $\le2\delta'$. Each bracket with
a diagonal changes by $\le\delta'\|f\|_2$,
using the pair law and rounding the first weight.
Since $\mathbb E_\xi\|f_\xi\|_2^2=n$, the loss in
expected width is $\le2\delta'\sqrt n$.
Thus $K_0=2K_1$ suffices, uniformly over the
unbounded sequence. The asserted persistence
under embeddings follows from preservation of
the split identities and lengths for finite flags
in Section~\ref{sec:operatorrings}. This completes
the proof of Theorem~\ref{th:wideflags}.\hfill$\square$

\section{Approximating the distances of partitions}
\label{sec:partdist}

\sectionopening{In this section, we use Theorem~\ref{th:wideflags}
to approximate entropy differences for nested partitions by
squared flag distances and to obtain a lower bound for arbitrary pairs.}

Work now in any operator ring having
\eqref{eq:wideflags} with a common $K_0$ for
unbounded $n$. On its unit the summands of
finite free right modules form a complete linear
space with rank by the split identities in
Section~\ref{sec:rankeval} and the metric completeness
in Section~\ref{sec:statelayers}. We use
Section~\ref{sec:flagmetric} in this space.

\begin{theorem}\label{th:partdist}
For any finite nonempty uniform probability space
$X$ and $\epsilon>0$ there exist finite centred
flags $y_P$ on the unit, simultaneously for all
partitions $P$ of $X$, such that
\begin{equation}\label{eq:entropydist}
 \begin{aligned}
     d(y_P,y_T)^2&\ge2H(P\vee T)-H(P)-H(T)-\epsilon,\\
     d(y_P,y_T)^2&\le H(T)-H(P)+\epsilon
                                           &&(P\le T).
 \end{aligned}
\end{equation}
\end{theorem}

Recall $P\le T$ means $T$ refines $P$. The
first inequality also applies to incomparable
partitions.

\subsection{Projection along the fibres of a function}\label{sub:generic64-1}

\sectionopening{In this subsection, we compare the projections associated
with two partitions and their common refinement by
Lemma~\ref{lem:projectcost}.}

Let $f$ be a function on the coordinate set. We project to flags split by the
fibres of $f$:
each cut is the sum of its intersections with
the coordinate parts on those fibres. These
subspaces form the closed sublattice invariant
under all fibre projectors. Write $P_f$ for
the flag projection and $c_f(x)=d(x,P_f x)$.
Since all coordinate projectors commute,
Lemma~\ref{lem:projectcost}, applied to each
projector associated with a fibre of $g$ with shift zero,
shows that $P_f$ preserves $g$-splitting.
The joint split condition is splitting by
$(f,g)$ since the products are joint-fibre
projectors. By contraction towards the spaces
split by $g$, and then by using $P_g P_f x$
as a competitor, we have
\begin{equation}\label{eq:labelsub}
         c_g(P_f x)\le c_g(x),\qquad
         c_{(f,g)}(x)\le c_f(x)+c_g(x).
\end{equation}
For any function $h$ we have $c_{h\circ f}(x)\le c_f(x)$ by inclusion of the
corresponding sublattices.

Suppose $x$ is repeated over an additional coordinate set $A$. Then $P_f x$
splits over $A$ even when $f$ depends on the additional coordinate. For flags
split over $A$, the intersection formula separates the minimization of
squared distance into one problem for each $a\in A$. Thus $c_f(x)^2$ is the
average of the squared projection distances on these summands. If $f$ is
independent of $a$, uniqueness shows that $P_f x$ is itself a repetition.
Projection preserves the mean.

For $f$ valued in a finite elementary abelian
$2$-group use that group as an additional coordinate set
and let $\delta_f(x)$ be the displacement of the
repetition by $(u,i)\mapsto(u+f(i),i)$. The
repetition splits by $u$ and its translate by
$u+f(i)$. Joint splitting determines $f$, so
\eqref{eq:labelsub} and the translated competitor
give $c_f(x)\le \delta_f(x)$. Conversely the repetition
of $P_f x$ is translation invariant, so
$\delta_f(x)\le2c_f(x)$. By~\eqref{eq:swapadd}
$\delta_{f+g}(x)^2\le \delta_f(x)^2+\delta_g(x)^2$ in the
same group. Apply this to separate binary coordinates
in a product, repeating over the others, to obtain
\begin{equation}\label{eq:bitlabel}
               c_{(f_1,\ldots,f_b)}(x)^2
                                \le4\sum_i c_{f_i}(x)^2 .
\end{equation}

\subsection{Projection for a permuted word}\label{sub:generic64-2}

\sectionopening{In this subsection, we compare projection distances for
sets of different cardinalities using the permutations in
Theorem~\ref{th:wideflags}.}

On $\Lambda$ with the permutations of
Theorem~\ref{th:wideflags}, repeat $x$ over
$[a]^\Sigma$ for an integer $a\ge1$. For the
function $(r,\lambda)\mapsto r\circ\pi_\lambda$ denote the distance to the
projection by $p_x(a)$ and
the resulting flag by $x^{(a)}$. Keep the same
permutations and sign words on the enlarged coordinate sets,
ignoring extra coordinates for these data.
Identifying $[2]$ with $\{0,1\}$, we have
\[
              p_x(2)\le d(\operatorname{rep}_B x,
                                     \mathcal Q\operatorname{rep}_B x).
\]
Indeed, the image of the repeated flag under $\mathcal Q^{-1}$ splits over
the fibres of this function, and the inverse permutation has the same
displacement.

For any fixed binary sequence $l$ on $\Sigma$, projection along the fibres of
$\lambda\mapsto l\circ\pi_\lambda$ moves the flag by at most $2p_x(2)$.
Apply~\eqref{eq:labelsub} to the functions $r\circ\pi_\lambda$ and
$(r+l)\circ\pi_\lambda$ on the same uniform space of binary sequences, with
addition modulo two. Both projection distances equal $p_x(2)$ by uniformity,
and the sum of the two functions modulo two recovers $l\circ\pi_\lambda$
independently of $r$. The same bound holds when $l$ depends on an additional
independent coordinate, by averaging squared distances.

Consequently
\begin{equation}\label{eq:alphabetcomp}
        p_x(a)\le4\sqrt b\,p_x(2)\quad(a\le2^b),\qquad
        p_x(a)\le p_x(c)+2p_x(2)\quad(a\le c).
\end{equation}
For the first inequality fix an injection
$[a]\hookrightarrow\{0,1\}^b$. For the uniform array
$r\in[a]^\Sigma$ let $l_\nu(r)\in\{0,1\}^\Sigma$ be the
$\nu$th binary coordinate of its image. The fibres of
$r\circ\pi_\lambda$ are precisely the simultaneous fibres of
$l_\nu(r)\circ\pi_\lambda$, $1\le\nu\le b$. Each of the
latter projections has distance at most $2p_x(2)$ by the
fixed-sequence estimate above and independence of $r$ from
the original flag. Applying~\eqref{eq:bitlabel} in the product
of $b$ copies of $\{0,1\}^\Sigma$ gives
\[
                 p_x(a)^2\le 4b(2p_x(2))^2 .
\]
No independence among the $b$ functions of $r$ is needed.
For the second inequality take a uniform array with entries
in $\{0,\ldots,ac-1\}$. The maps
$j\mapsto\lfloor j/c\rfloor,\lfloor j/a\rfloor$
are uniformly distributed on sets of sizes $a,c$, respectively.

The latter together with parity of the former
determines the former, since each block of length
$a$ meets at most two consecutive blocks of
length $c$. For either quotient map $q$, identify
$\{0,\ldots,ac-1\}$ with $\operatorname{im}q\times F$ by
choosing a bijection from each fibre onto a fixed set $F$.
The flag is repeated over the whole auxiliary array. The map
$q(r)\circ\pi_\lambda$, where $q$ acts coordinatewise, is
independent of the $F^\Sigma$ coordinate. Thus its projection
distance is $p_x(|\operatorname{im}q|)$. The parity of the
first quotient need not be uniform. Its projection distance
is at most $2p_x(2)$ by the same fixed-sequence estimate,
averaged over the independent auxiliary array. Now
apply~\eqref{eq:labelsub}.

For two independent sets of coordinates, the joint function takes values in
the product set. Projecting first according to the $a$-valued symbols
and using~\eqref{eq:projpyth}
with the joint projection as competitor gives,
together with~\eqref{eq:labelsub},
\begin{equation}\label{eq:alphabetproduct}
            p_{x^{(a)}}(b)\le p_x(b),\qquad
            p_x(a)^2+p_{x^{(a)}}(b)^2\le p_x(ab)^2 .
\end{equation}
Here the joint projection splits over the fibres of the second function, and
the first projection repeats over the second coordinate set. This argument
does not require the metric projections to commute.

\subsection{A lower bound for the binary projection distance}\label{sub:generic64-3}

\sectionopening{In this subsection, we bound the expected width in terms of
the distance to the projection for the set $\{0,1\}$,
obtaining~\eqref{eq:Lbit}.}

For bounded flags one has
\begin{equation}\label{eq:bracketlip}
                    |[x,z]-[y,z]|\le d(x,y)\|z\|.
\end{equation}
For finite $z$ pass to the successive quotients of the filtration by its
cuts. Both brackets with $z$ are unchanged, since each cut of $z$ is a term
of the filtration, and the distance does not increase by
Section~\ref{sec:flagmetric}. On each layer $z$
has constant weight, so use ordinary Cauchy--Schwarz
for the two induced flags with the layer probabilities,
then use grids for bounded $z$.

With the sign data at a chosen length $n$ let
\[
                 L(x)=n^{-1/2}\mathbb E_\xi W_x(f_\xi)
\]
on any of the successive coordinate sets. Repetition
does not change $L$, and projection from $x$ to
$x^{(a)}$ changes it by $\le2p_x(a)$,
by~\eqref{eq:bracketlip} and
$\mathbb E_\xi\|f_\xi\|_2^2=n$.

We claim
\begin{equation}\label{eq:Lbit}
                           L(x)\le4\sqrt n\,p_x(2).
\end{equation}
Indeed width is subadditive by the convexity
and homogeneity argument of Section~\ref{sec:width},
which applies to arbitrary bounded flags by
rescaling. Split $f_\xi$ into its $n$ terms indexed
by $l$. Each term depends only on the image of the fixed
binary sequence corresponding to $(w_{i,l})_i$ under the
permutation. On projecting to this image, the width
of this term vanishes, since the term is constant
on every split part and the two brackets cancel.
The corresponding projection distance is $\le2p_x(2)$.
The term has expected squared normalized norm $1$,
so~\eqref{eq:bracketlip} bounds its expected width
by $4p_x(2)$. Summing proves~\eqref{eq:Lbit}.

\subsection{Simultaneous stabilization for finitely many cardinalities}\label{sub:generic64-4}

\sectionopening{In this subsection, we iterate the projection
inequality~\eqref{eq:alphabetproduct} to obtain a positive limiting constant
for logarithmic growth.}

Fix $N\ge2$ and $\delta>0$. Start with the flag of
Theorem~\ref{th:wideflags} at a large available $n$.
Whenever for some $a,b\le N$ we have
\[
                  n\big(p_x(b)^2-p_{x^{(a)}}(b)^2\big)>\delta ,
\]
replace $x$ by $x^{(a)}$. By~\eqref{eq:alphabetproduct},
$\sum_{b\le N}n p_x(b)^2$ then drops by more than
$\delta$; its
initial value is
$\le16 K_0^2 N\lceil\log_2 N\rceil$
by~\eqref{eq:alphabetcomp} and~\eqref{eq:wideflags}.
Every replacement changes $L$ by $\le8K_0\sqrt{\lceil\log_2 N\rceil/n}$,
since $p_x(2)$ does not increase. Choose the
length $n$ so large that
\[
   \sqrt n\ge16K_0^2\sqrt{\lceil\log_2 N\rceil}
      \left(1+\frac{16K_0^2N\lceil\log_2 N\rceil}{\delta}\right).
\]
The
process stops with $L(x)\ge1/(2K_0)$ and hence
$\sqrt n\,p_x(2)\ge1/(8K_0)$ by~\eqref{eq:Lbit}.

Choose $N\to\infty$, $\delta\downarrow0$, then
increasing $n$ as just prescribed. By
\eqref{eq:alphabetcomp} and diagonal extraction
we may arrange
$\sqrt n\,p_x(a)\to l(a)$ for every fixed $a$.
The squared limits are unchanged with $x^{(b)}$
for every fixed $b$ by the stopping rule. Hence
\eqref{eq:alphabetcomp} and~\eqref{eq:alphabetproduct}
give
\[
  l(ab)^2\ge l(a)^2+l(b)^2,\qquad
  l(a)\le l(c)+2l(2)\quad(a\le c),\qquad
  0<\mathcal R=\sup_{a\ge2}\frac{l(a)^2}{\log_2 a}<\infty .
\]
For fixed $b\ge2$ take $r=\lfloor\log_b a\rfloor$.
Then $\sqrt r\,l(b)\le l(a)+2l(2)$ by applying
the inequalities first to $b^r$ and then to $a$.
Divide by $\sqrt{\log_2 a}$, take $\liminf_{a\to\infty}$
and then $\sup_b$. The matching upper bound is
the definition of $\mathcal R$. We obtain
\begin{equation}\label{eq:alphabetlimit}
                  l(a)^2=\mathcal R\log_2 a+o(\log_2 a).
\end{equation}

\subsection{Simultaneous approximation for all partitions}\label{sub:generic64-5}

\sectionopening{In this subsection, we apply~\eqref{eq:alphabetlimit} to
sequences of fixed symbol multiplicities to prove both bounds in
Theorem~\ref{th:partdist}.}

Take $M$ a multiple of $|X|$. Use the uniform
space of sequences of length $M$ with every symbol
of $X$ occurring equally often. For a partition
$P$ take the word of its cell names. The
resulting partition $P'$ is uniform by transitivity
under position permutations and has
\[
     a_P=\frac{M!}{\prod_{A\in P}(M|A|/|X|)!}
     \quad\text{cells},\qquad
                   \log_2 a_P=M H(P)+O_X(\log(M+1)).
\]
For example use
$\int_1^b\log t\,dt\le\sum_{i=1}^b\log i\le\int_1^b\log t\,dt+\log b$. Joins are preserved
and refinement fibres are uniform by the same
transitivity.

Repeat a stabilized flag over the product of copies of this sequence space indexed by $\Sigma$.
For each $P$ project to the $P'$ value through
$\pi_\lambda$ to obtain $z_P$ at distance $p_x(a_P)$.
For $P\le T$, equation~\eqref{eq:projpyth} gives
\[
                   d(z_P,z_T)^2\le p_x(a_T)^2-p_x(a_P)^2 .
\]
In general put $D=P\vee T$. Any jointly split
flag is at distance $\ge
p_{x^{(a_P)}}(a_D/a_P)$ from $z_P$. Indeed
identify a sequence with its $P'$ value, a uniform
index in the $D'$ refinement and a uniform
unused index, by choosing bijections of the equal
fibres.

The projection to $P'$ repeats over the
last two factors. Joint splitting forces splitting
by the value of the refinement index, since
each $D'$ value determines that index. The same
argument holds for $z_T$. Project $z_P$ to the
$T'$ value. The result remains split by the
$P'$ value, and $z_T$ is an admissible competitor
in~\eqref{eq:projpyth}. Thus
\[
       d(z_P,z_T)^2\ge
         p_{x^{(a_P)}}(a_D/a_P)^2+
         p_{x^{(a_T)}}(a_D/a_T)^2 .
\]

Scale weights by $\sqrt{n/(M\mathcal R)}$. For
fixed $M$ the scaled bounds converge to the
corresponding differences and sums of
$l(\cdot)^2/(M\mathcal R)$ by stabilization.
As $M\to\infty$ the factorial estimate
and~\eqref{eq:alphabetlimit} give the right sides
of~\eqref{eq:entropydist} before the errors.
Bounded arguments of $l$ contribute zero in
the limit, including a trivial refinement.
Thus choose $M$ large first, then $n$ sufficiently
far out for that $M$, simultaneously for all the
finitely many pairs. Subtract the common mean,
approximate by finite flags and centre again,
starting with smaller error tolerances and using
continuity of these finitely many distances.
Finally use~\eqref{eq:opnormalize} at the
reciprocal of the total coordinate count to
obtain flags on the unit. This proves
Theorem~\ref{th:partdist}.\hfill$\square$

\section{A common centre for the partition systems}
\label{sec:commoncentre}

\sectionopening{In this section, we use Theorem~\ref{th:partdist} to
associate compatible flags to partitions occurring in different chains of
refinements.}

For a single chain the increments can be constructed independently.
Hypothesis~\ref{hyp:gaussianflags} also requires that a partition occurring
in several chains give the same flag in each. Following the cube construction
of \textit{constantterm} \cite{CT}, we use the midpoint of the flags of the trivial
partition and the partition into points.

\subsection{Indexing the successive refinements}\label{sub:generic65-1}

\sectionopening{In this subsection, we represent each refinement by an
additional partition so that entropy differences determine the estimates
in~\eqref{eq:cubedist}. Lemma~\ref{lem:partitionmidpoint} gives the limiting
distances to the common midpoint.}

Fix a finite nonempty uniform space $X$ and put
$H_0=\log_2|X|$. If $|X|=1$ take the zero
weight and the deterministic law: the cut is $1$
for $t\le0$ and $0$ for $t>0$, and the projector
of an event is $1$ if the event contains the
zero vector, and $0$ otherwise. Suppose
$H_0>0$. For each strict refinement $e=(P,T)$
put $h_e=H(T)-H(P)>0$. In each $P^m$ cell of
$X^m$ number the $T^m$ cells $1,2,\dots$ in descending
order of conditional probability, fixing the tie order once for this pair.
Let $R_e$ be the partition determined by this
index $I$ alone. We have
\begin{equation}\label{eq:stepindex}
     P^m\vee R_e=T^m,\qquad
         m h_e\le H(R_e)\le m h_e+O_X(\log(m+1)).
\end{equation}

Indeed the conditional entropy given $P^m$
is $m h_e$, by independent sampling. For the
conditional probability $p'$ at index $I$ we
have $I\le1/p'$, so $\mathbb E\log_2 I\le m h_e$.
For the unconditional probabilities $p_I$ use
concavity of the logarithm to obtain
\[
     H(I)-\mathbb E\log_2 I
       =\mathbb E\log_2(1/(I p_I))
       \le\log_2\sum_{j\le |X|^m}1/j
       \le\log_2(1+m\log|X|).
\]
The inner logarithm at the last step is natural.

In a system of Hypothesis~\ref{hyp:gaussianflags}
remove repeated steps and trivial chains. No two
remaining chains have a common nontrivial partition,
since two independent terminal partitions cannot
determine the same nonconstant event. After these removals there are
finitely many systems up to reordering. Append one extra step from the
join of the terminals to the point partition if
needed. Denote the finite set of all steps in
this system by $E$. Independence gives
$\sum_{e\in E}h_e=H_0$. For $A\subseteq E$ put
\[
              R_A=\bigvee_{e\in A}R_e,\qquad
                            h(A)=\sum_{e\in A}h_e .
\]

If $A$ is a union of initial segments of the chains before the extra step,
then $R_A=P^m$, where $P$ is the join of the last partitions in the nonempty
segments (the empty join being the trivial partition), by
successive applications of~\eqref{eq:stepindex}. In particular $R_E$ is
the point partition after including any extra
step. Entropy subadditivity and~\eqref{eq:stepindex}
give $H(R_A)\le m h(A)+O_X(\log(m+1))$. Applying
this bound to the complement of $A$ gives the
reverse estimate since the join is $R_E$.

For every $m$ apply Theorem~\ref{th:partdist} to
all partitions of $X^m$ at once, with $\epsilon=1$,
and divide the weights by $\sqrt m$. Write $x_A$
for the flag of $R_A$, suppressing $m$ and the
choice of system. The bottom, top and all $P^m$
have the same flags in every system where they
occur. Let $o$ denote the midpoint of the flags at the bottom and the top.

\begin{lemma}\label{lem:partitionmidpoint}
For each of the systems just constructed and every $A,B\subseteq E$, we have
$d(x_A,o)^2\to H_0/4$ as $m\to\infty$ and
\begin{equation}\label{eq:cubedist}
                   d(x_A,x_B)^2\longrightarrow h(A\triangle B).
\end{equation}
All the flags $x_A$ and $o$ have mean zero.
\end{lemma}
\begin{proof}
The identity $R_A\vee R_B=R_{A\cup B}$ gives the
lower bound in~\eqref{eq:entropydist}, and for
comparable $A,B$ it also supplies the upper bound
using the second line there. In general use
\eqref{eq:flagquad} cyclically on
$A\cap B,A,A\cup B,B$, with the corresponding
flags. The four edges and the other diagonal
are comparable, with sum of squared edge lengths
tending to $2h(A\triangle B)$ and the other
squared diagonal to $h(A\triangle B)$.

For a pair of finite flags split both at once.
In each $C_{ij}$ of Section~\ref{sec:flagmetric}
choose a complement of the sum of the two
predecessors. By induction the pieces span each
intersection, and their dimensions sum to $1$
on the whole object, so the sum is direct and
gives the same midpoint as the ideal construction
of that section. For the common midpoint $o$,~\eqref{eq:flagconvex} gives
\[
          \limsup_m d(x_A,o)^2\le
          \tfrac12(h(A)+h(E\setminus A))-H_0/4=H_0/4 .
\]
For $\bar A=E\setminus A$ the distance of $x_A$
to $x_{\bar A}$ tends to $\sqrt{H_0}$, so the
triangle inequality forces
$d(x_A,o)^2\to H_0/4$. Each $x_A$ is centred by construction, and in the
simultaneous splitting the mean of the midpoint is the average of the two
endpoint means, hence $0$.
\end{proof}

\subsection{Fourth moments of differences}\label{sub:generic65-2}

\sectionopening{In this subsection, we average independent copies of the
flags in~\eqref{eq:cubedist} to control fourth moments without changing
distances.}

For fixed $m$ take $k$ copies of the entire
finite list of flags, including $o$ and chosen
simultaneous splittings for every pair. Move
all copies to disjoint countable supports by
permutations. For each flag use the sum of
its weights over the copies divided by $\sqrt k$.
The resulting cut at a threshold is the sum
over tuples of upper-cut intersections for which
the normalized sum of the levels reaches that
threshold.

Indeed products of the corresponding
splitting projectors on distinct copies commute
across copies, are orthogonal for different tuples
of exact weights, and have ranks the products of
the separate ranks. A tuple of upper cuts contains
exactly the appropriate summands, proving the
formula independently of choices of splittings.
Using simultaneous splittings for a pair gives
as pair law the two sums of independent copies
of the original pair. In particular common flags
remain common across the systems.

All distances and means persist by independence
and zero means. The transformed $o$ is still the
midpoint by the equal half-distances and uniqueness.
For any difference $D$ in a pair law the new
fourth moment is
\[
           k^{-1}\mathbb E D^4+
                    3(1-1/k)(\mathbb E D^2)^2,
\]
by expansion since terms with a singleton index
vanish. Choose $k=k(m)$ with
first term $\le1$ for all pairs within
each system including $o$. The second terms are
uniformly bounded by~\eqref{eq:cubedist} and
the distances to $o$. Retain the same names for
the transformed flags.

\subsection{One filtration for all the flags}\label{sub:generic65-3}

\sectionopening{In this subsection, we estimate how much intersection
dimensions can increase on passing to successive quotients of the filtration
defined by the common midpoint, as in~\eqref{eq:oppcentre}.}

For any opposite pair $x,y$ let $w$ be its
midpoint. Write $\one_U$ for the flag with
weight $1$ on $U$ and $0$ on the quotient. Put
\[
 F_t(U)=\tfrac12\big([x,\one_U]+[y,\one_U]\big)-t r(U),
 \qquad
 \Delta_{x,y}(t)=\mathbb E(W-t)_+-F_t(o(t))
\]
where $W$ has the weight law of $w$. The maximum
of $F_t$ is $\mathbb E(W-t)_+$. Indeed split $x,y$
jointly, order the summands by decreasing midpoint
weight and pass $U$ to the successive factors.
The two brackets do not decrease by the
filtration inequality of Section~\ref{sec:flagmetric}.
On each factor the upper bound is the positive
part of the midpoint weight less $t$, times
the dimension, attained simultaneously on the
sum of the positive factors. Thus $\Delta_{x,y}\ge0$.

We have the integral identity
\begin{equation}\label{eq:centredeficit}
    \int_\R\Delta_{x,y}(t)\,dt
     =\frac12\left(\frac{d(x,o)^2+d(y,o)^2}{2}
                                -\frac{d(x,y)^2}{4}\right).
\end{equation}
For $R$ greater than all absolute weights integrate
from $-R$ to $R$, outside which the deficit vanishes.
The first term integrates to $\mathbb E(W+R)^2/2$.
The integrated brackets with $o(t)$ give
$[x,o]+R\mathbb E X$ and $[y,o]+R\mathbb E Y$,
and the integral of $t r(o(t))$ is
$(\|o\|^2-R^2)/2$. Use
$W=(X+Y)/2$ in the pair law and expand.
This proves~\eqref{eq:centredeficit}.

Sum~\eqref{eq:centredeficit} over all opposite
pairs in all the finitely many systems and
denote the result by $\gamma_m$; then
$\gamma_m\to0$. Set $\tau_m=\sqrt{\gamma_m+1/m}$.
Averaging over offsets in $[0,\tau_m)$ gives
one mesh of step $\tau_m$ on which the sum
of all these nonnegative deficits over mesh
points is $\le\gamma_m/\tau_m$.
Split the common filtration with successive
layers
\[
                          o(t-\tau_m)/o(t)
\]
over mesh points $t$, omitting zero layers.
Use one splitting for the whole list. Pass every
$x$ to its induced flags on the layers and
subtract $t$ on the indicated layer. Write
$z(x)$ for the resulting flag on the unit.

Distances do not increase since the common shifts
cancel on each layer and taking successive images
can only decrease the distance. The marginal
law of $z(x)$ is the difference law with $o$
up to an additive error $\le\tau_m$. Indeed
the weights of $o$ in $[t-\tau_m,t)$ are grouped
at $t$, by subtraction of their cut intersections
with each cut of $x$. Hence, by the preceding control of
differences with $o$, the means tend to
$0$, the squared norms to $H_0/4$, and the fourth
moments of the resulting weights are uniformly
bounded.

For an opposite pair $x,y$ and $a+b>0$,
\begin{equation}\label{eq:oppcentre}
             (a+b) r\big(z(x)(a)\cap z(y)(b)\big)
                                    \le 2\gamma_m/\tau_m.
\end{equation}
In layer $t$ let $U$ be the full inverse image
of the intersection on that layer in
$o(t-\tau_m)$. The bracket with $x$ increases
from $o(t)$ to $U$ by $\ge(t+a)r(U/o(t))$. Indeed its upper-cut dimensions
on the quotient are
\[
                 r(U\cap x(c))-r(o(t)\cap x(c)).
\]
They are already full at $c=t+a$ by the definition
of $U$. Integrating with the correction in
\eqref{eq:signedmass} gives the lower bound,
including for negative $t+a$. Use $t+b$ for $y$.
The maximality bound for $F_t$ gives
$\Delta_{x,y}(t)\ge(a+b)r(U/o(t))/2$.
Summing over the mesh proves~\eqref{eq:oppcentre}.

\subsection{A first rank limit and the opposite pairs}\label{sub:generic65-4}

\sectionopening{In this subsection, we use Proposition~\ref{prop:oplimit} to
pass to a ring in which opposite vertices have opposite weights in their
joint distribution.}

Take the rank quotient $\mathscr R_1$ of the
operator ring over $m$ for a free ultrafilter on
the positive integers, as in
Proposition~\ref{prop:oplimit}. It is an operator
ring containing the original via constant sequences. For each vertex $A$ let $U_A(q)$
be the image in the quotient of the sequence
of cuts $z(x_A)(q)$ for dyadic rational $q$.
The images do not depend on the projectors used,
by mutual absorption. Put
\[
                    z_A(t)=\bigcap_{q<t}U_A(q).
\]
The cut families are left continuous, but their
weights need no longer be bounded.

There are pair laws with the required upper
rectangles. Indeed use nested finite dyadic
grids expanding at both ends with mesh tending
to zero, retaining the two exterior cells. The
ultralimits of the cell probabilities for any
pair are consistent under refinement, by the
intersection and dimension formulas for the
rank quotient. Realize them on an interval by
successive subdivisions. The marginal fourth
moment bounds control both tails by Markov's
inequality, so the nested cell closures give
finite numbers $Z_A,Z_B$ almost surely.

Checking
all dyadic levels $<t$ detects
whether a limiting weight is $\ge t$,
regardless of how atoms at grid boundaries were
approached. By rank continuity of the decreasing
meets this gives~\eqref{eq:jointcuts} with
$z_A,z_B$. The same construction works for the
marginals.

Expectations of continuous functions of truncated
weights pass to the limit by uniform grid
approximation. Fourth moment bounds pass by
truncation, and give uniform integrability of
the squares by
$\mathbb E(|Z|^2\one_{|Z|>R})\le\mathbb E|Z|^4/R^2$.
Mixed products are uniformly integrable too by
Cauchy--Schwarz or $2|Z_A Z_B|\le Z_A^2+Z_B^2$.
Thus
\begin{equation}\label{eq:cubeopposites}
 \begin{gathered}
     \mathbb E Z_A=0,\qquad \mathbb E Z_A^2=H_0/4,\qquad
      \mathbb E(Z_A-Z_B)^2\le h(A\triangle B),\\
                   Z_{\bar A}=-Z_A\quad\text{in the pair law}.
 \end{gathered}
\end{equation}
For the distance bound use~\eqref{eq:cubedist}
and the fact that taking the successive images
did not increase distances.

For the last assertion,
$Z_A+Z_{\bar A}>0$ would be
detected by two strictly lower dyadic
thresholds with positive sum. Each such event
has probability $0$ by~\eqref{eq:oppcentre}
since $\gamma_m/\tau_m\to0$, and there are
countably many such pairs. Hence $Z_A+Z_{\bar A}\le0$
almost surely, with mean $0$; this uses only pair laws.

\section{From opposite pairs to Gaussian flags}
\label{sec:realgauss}

\sectionopening{In this section, we use the opposite weights
in~\eqref{eq:cubeopposites} to construct commuting projections and obtain
independent normal increments for each chain.}

\begin{theorem}\label{th:realgauss}
If an operator ring satisfies~\eqref{eq:wideflags}
for unbounded $n$ with fixed $K_0$, two successive
countable rank ultrapowers give an extension
satisfying Hypothesis~\ref{hyp:gaussianflags}.
The original finite flags retain the same bounds.
In particular such an operator ring exists for
every $p$.
\end{theorem}
\begin{proof}
Use Section~\ref{sec:commoncentre} for each uniform
space $X$ with $|X|>1$. We continue
in $\mathscr R_1$, the first of the two ultrapowers.
First work within a single system of chains.

\proofstep{Commutation at all thresholds}
For $A,B\subseteq E$ and real $t,s$ put
\[
    U_t=z_A(t),\qquad U'_t=\bigvee_{v>-t}z_{\bar A}(v),
                         \qquad V_s=z_B(s).
\]
The join can use rational $v$. By
\eqref{eq:cubeopposites} the first two spaces
are complementary: $U'_t$ represents
$\{Z_{\bar A}>-t\}$, the complement of
$\{Z_A\ge t\}$ in this pair law, so
$r(U_t\cap U'_t)=0$ and $r(U_t)+r(U'_t)=1$. Consequently
\[
             \Delta(t,s)=r(V_s)-r(V_s\cap U_t)-r(V_s\cap U'_t)
                                     \ge0,
\]
with equality precisely when projection onto
$U_t$ along $U'_t$ preserves $V_s$.

Write $Z^{(R)}$ for truncation at $\pm R$. Then
\begin{equation}\label{eq:splitintegral}
     \int_{[-R,R]^2}\Delta(t,s)\,dt\,ds
               =-\mathbb E Z_A^{(R)}Z_B^{(R)}
                -\mathbb E Z_{\bar A}^{(R)}Z_B^{(R)} .
\end{equation}
The expectations use their respective pair laws.
Indeed an integrated threshold indicator contributes
the truncated weight plus $R$, for either weak or
strict inequality. The term $r(V_s)$
contributes $2R(\mathbb E Z_B^{(R)}+R)$. The
other contributions subtract the two expected
products with $R$ added to each truncated weight, and the two opposite
truncated means sum to zero.
Equation~\eqref{eq:cubeopposites} gives
\[
                \mathbb E Z_A Z_B\ge H_0/4-h(A\triangle B)/2 .
\]

The corresponding lower bounds for $A,B$ and
$\bar A,B$ add to zero. By square integrability
the right side of~\eqref{eq:splitintegral} therefore
has nonpositive limit. The nonnegative integrals
increase in $R$, so each vanishes, and both covariance
bounds are equalities:
\begin{equation}\label{eq:exactcube}
                 \mathbb E Z_A Z_B=H_0/4-h(A\triangle B)/2 .
\end{equation}
Also $\Delta=0$ almost everywhere.
Approach arbitrary $t,s$ from below by a
coordinatewise increasing sequence from this
full-measure set. The weak cuts decrease to
their prescribed limits and $U'_t$ is approached
by increasing joins because the threshold there
is strict. Rank continuity of the intersections
shows $\Delta(t,s)=0$ everywhere.

\proofstep{Joint law in one system}
It follows that the projections onto $U_t$
along $U'_t$ commute. Each preserves both the
image and, by taking increasing joins of the
opposite cuts, the kernel of every other. For
any finite list of rational thresholds multiply
these projectors or their complements to obtain
orthogonal idempotents for Boolean patterns.
They sum to $1$, so their ranks are
consistent probabilities. Realize the countably
many rational tests on an interval by successive
subdivision.

By the marginal laws the
realized weights are finite almost surely: for each vertex the rational tests
are nested outside a null set, and their probabilities
tend to $1$ and $0$ at the two ends. The
supremum of the true thresholds is the weight.
For each rational $t$ the intersection of the
tests at smaller rational levels has the same
probability as the test at $t$ by left continuity.
Thus the tests have the asserted weak convention
almost surely, and all the pair laws agree with
the previous ones.

For commuting idempotents the rank of the
difference is the probability of the symmetric
difference by the four Boolean parts, also in
characteristic $2$. Thus the event map extends
in rank to all Borel events modulo null sets.
Indeed sets approximable by the rational threshold
algebra in symmetric difference measure form a
$\sigma$-algebra, by finite approximation to countable
unions. All limiting idempotents commute and
respect Boolean operations by continuity of
multiplication, complementation and the union
formula $e+f-ef$. In particular their images
take unions to sums. Countable increasing unions
and decreasing intersections correspond to rank
limits.

In this law put $G_e=Z_{\{e\}}-Z_\varnothing$.
Equation~\eqref{eq:exactcube} gives
\[
 \mathbb E\big((Z_A-Z_\varnothing)(Z_B-Z_\varnothing)\big)
                                                  =h(A\cap B).
\]
Consequently
\begin{equation}\label{eq:subsetsums}
    \mathbb E G_eG_{e'}=h_e\one_{e=e'},\qquad
                     Z_A+Z_E=\sum_{e\in A} G_e
                                        \quad\text{almost surely}.
\end{equation}
For the second identity, expand the mean square
of the difference with $Z_A-Z_\varnothing$ and
use $Z_E=-Z_\varnothing$.

The \emph{images} of the upper cuts of $Z_A+Z_E$
are determined by $z_A,z_E$ alone. For a strict
superlevel of a sum, take the countable union
of intersections of rational upper cuts with
sum of the thresholds strictly above the desired
level. For the weak version take decreasing
limits. Images of intersections are intersections
for commuting projectors, so this construction
uses just the image spaces, without any choices
of complementary projections. This is why the
positive sign on $Z_E$ in~\eqref{eq:subsetsums}
is useful. For a union of initial segments with join $P$
the cut family $z_A$ comes from the same sequence
for $P^m$ in all the systems. The top $z_E$
is common too. Thus we have identical images
whenever these joins give the same partition.

\proofstep{Independent normal increments}
For each $k$ take $k$ copies of all the systems
for $X$ on disjoint countable supports in
$\mathscr R_1$. Include in the supports the
rational event projectors for each system, which
suffices by the preceding approximation. For a
fixed system use products of commuting projectors
across copies for each finite partition. Their
ranks multiply and the orthogonal sums are the
identity, giving the ordinary independent product
on rectangles and then on Borel events by rank
completion. By~\eqref{eq:subsetsums} the normalized
sums of the copied variables $Z_A+Z_E$ are
precisely the subset sums of the vector
\begin{equation}\label{eq:cltvector}
                    k^{-1/2}\sum_{i=1}^k G^{(i)}
\end{equation}
of normalized sums of independent copies of $G$.
By the same positive-sum argument their threshold
images agree across systems for each common $P$.

Let $N$ have independent centred
normal coordinates of variances $h_e>0$. The
normalized sums of independent copies of $N$
have its law by orthogonal invariance of the
product standard normal density in each coordinate.
For a bounded smooth function with bounded first
and second derivatives and uniformly continuous
Hessian, replace the summands in~\eqref{eq:cltvector}
one at a time by independent copies of $N/\sqrt k$
(Lindeberg's method \cite{Lin22}).
Expand at the sum of the other variables. The
constant, linear and quadratic expectations match
by independence, zero means and~\eqref{eq:subsetsums}.

For a bounded modulus of continuity $\omega$ of
the Hessian, the remainder in a replacement is
bounded by the sum for $V=G,N$ of
\[
                    k^{-1}\mathbb E\big(|V|^2\omega(|V|/\sqrt k)\big)
\]
by integration along the segment. The sum over
all replacements tends to zero by dominated
convergence. For each finite Boolean pattern of
subset-sum thresholds, sandwich each half-space
indicator by smooth $[0,1]$-valued functions
with transition in a strip of width $\eta$
on the appropriate side, obtained
by integrating a smooth bump of integral $1$ on
an interval of length $\eta$. Multiply the bounds
for the pattern, let $k\to\infty$ and then
$\eta\downarrow0$. The limiting Gaussian
law gives each boundary hyperplane measure $0$
since every nonempty subset sum has positive
variance. Empty sums are deterministic and are
tested exactly. Adding disjoint patterns proves
convergence for all the asserted events.

Take the second rank quotient $\mathscr R_2$
over $k$, again for a free ultrafilter. For each
system the sequences of projectors for rational
subset-sum thresholds in~\eqref{eq:cltvector},
including the individual coordinates, now give
exactly the independent normal probabilities.
As above this extends to a Boolean map of
Borel events with the prescribed ranks. Real
thresholds follow by monotone limits. For each
partition $P$ use in any chain containing $P$
the images for the sum of the increments up to and including $P$, normalized
as in~\eqref{eq:cltvector}.

These are
identical across systems by the image identities
before passage to the quotient.
Omit the extra coordinate by pulling events back
from the original coordinates. Restore repetitions
and trivial chains by deterministic zero increments.
This gives exactly Hypothesis~\ref{hyp:gaussianflags}.
Both countable rank quotients work simultaneously
for all $X$, using one representative for each
positive finite cardinality and transporting by
bijections. Proposition~\ref{prop:oplimit} gives
extensions throughout and Theorem~\ref{th:wideflags}
gives existence and persistence of the finite
flag bounds.
\end{proof}

\begin{cor}\label{cor:actualoperators}
For the arithmetic action of
Proposition~\ref{prop:colour} there exists an
operator ring satisfying Hypothesis~\ref{hyp:statetests}
and retaining~\eqref{eq:wideflags} with one common
constant. In particular the operator constructions
of Theorems~\ref{th:statelimit}, \ref{th:coloursymbol}
and~\ref{th:colouraction} are available for that
action on the indicated admissible categories.
Corollary~\ref{cor:centraladmissible} below supplies
such categories with prescribed central field.
\end{cor}
\begin{proof}
Use Theorem~\ref{th:realgauss}, then
Theorems~\ref{th:digitmass} and~\ref{th:layertests}.
The subsequent extensions preserve~\eqref{eq:wideflags}
by Theorem~\ref{th:wideflags}.
\end{proof}

\paperpart{The marked incidence and the step-function estimate}\label{part:generic10}

\section{Extending the central field}\label{sec:centralfield}

\sectionopening{In this section, we extend the centre of an operator ring
while retaining a prescribed field of constants for the coefficient changes
of Section~\ref{sec:lengthlimits}.}

The coefficient category of Theorem~\ref{th:colouraction} requires a central
field in an extension of a fixed operator ring. A Laurent variable may give
an imperfect field of constants, so we allow this case.

\begin{theorem}\label{th:centralfield}
Let $\mathscr R$ be an operator ring. Its centre $C$ is
a field. Suppose $B\subset C$ is a subfield and we are
given a family of field embeddings $i_\alpha:B\to K_\alpha$.
There is an extension $j:\mathscr R\to\mathscr S$ of
operator rings and embeddings $k_\alpha:K_\alpha\to
Z(\mathscr S)$ such that
\[
                   k_\alpha i_\alpha=j|_B .
\]
For a single finite extension $L$ of $C$ one may take
$\mathscr S=\mathscr R\otimes_C L$, with centre $L$.
\end{theorem}

Write $R=\mathscr R$. The ring $R$ is simple. Indeed for
$a\ne0$ finitely many copies of $aR$ have total length
$\ge1$. By Lemma~\ref{lem:operatorlength} they
have $R$ as a summand. Lift the section through the
surjection from the corresponding copies of $R$
by left multiplication by $a$. Composition with the
retraction expresses $1$ as $\sum_j u_j a v_j$.
Hence each $0\ne c\in C$ is invertible,
and $c^{-1}\in C$. Furthermore
\begin{equation}\label{eq:centralfixed}
                 C=R^{\operatorname{Sym}(\Xi)}
\end{equation}
by the unit implementation property in one direction
and commutation on disjoint supports in the other,
taking the empty set as one support. Consequently
extensions of operator rings map $C$ into the centre.

For any simple regular rank ring $A$ complete in rank
distance, comparison as in Lemma~\ref{lem:operatorlength}
holds as well. For its first step take nonzero cyclic
summands $eA,fA$. By simplicity $fAe\ne0$.
A nonzero arrow in this corner has a nonzero image
isomorphic to a summand of the source and of the
target. The successive splitting and convergence
argument of that lemma applies unchanged.

It follows
that under any unital homomorphism to a nonzero regular
rank ring with $r(1)=1$ the normalized
ranks of \emph{all} matrices stay
the same. Indeed for an arbitrary finite projective
$M$ compare $b$ copies of $M$ with $a$ copies of the
unit for positive integers $a,b$. Every split inclusion
persists. Thus the new length of $M$ is bounded above
and below by the same rational cuts. Apply this to
images, whose splittings also persist.

\begin{proof}[Proof of Theorem~\ref{th:centralfield}]
\emph{Finite extensions of the centre.}
Set $A=R\otimes_C L$ for $h=[L:C]<\infty$. In a
$C$-basis $(\lambda_i)$ of $L$, $A$ is free of
rank $h$ as a right $R$-module. For every matrix
over $A$ take the rank of the induced map over $R$
divided by $h$, denoted by $r_A$. The sum and product
bounds, orthogonal additivity and normalization
follow by restriction of scalars, which preserves
the old ranks. For $x=\sum x_i\lambda_i$ we have
\begin{equation}\label{eq:scalarcoef}
              r(x_i)\le h r_A(x),\qquad
                     r_A(x)\le\sum_i r(x_i).
\end{equation}

For the first inequality restrict to the $1$-line
and project to one coordinate. For the second use
invertibility of the $\lambda_i$. Hence $r_A$ is
faithful and $A$ is complete. The action on the
coefficients is well-defined by~\eqref{eq:centralfixed},
and supports are precisely common supports of the
coefficients. We already have commutation on disjoint
supports and the requisite units implementing
permutations on a countable list.

For $C$-linearly independent $a_1,\ldots,a_m\in R$
there exist $u_j,v_j\in R$, $1\le j\le N$, with
\begin{equation}\label{eq:interpolatecoeff}
              \sum_j u_j a_i v_j=\delta_{i1}1_R .
\end{equation}
Indeed the sub-bimodule generated by the tuple in
$R^m$ is $R^m$. For $m=1$ this is simplicity.
By induction its projection to the first $m-1$
coordinates is full. The kernel in the last coordinate
is an ideal. If it is $0$, this sub-bimodule is the graph
of a bimodule map $R^{m-1}\to R$. Such a map is
a linear combination of the coordinates with central
coefficients, by evaluating on unit vectors. This
contradicts independence of the tuple. Thus we have
the full sub-bimodule, proving~\eqref{eq:interpolatecoeff}.

For $0\ne x\in A$ regroup in a basis of its coefficient
span to write $x=\sum a_i\mu_i$ with independent
$a_i\in R$ and $\mu_i\in L$, $\mu_1\ne0$.
Choose $N$-square matrix units $F_{ij}$ supported
away from all $a_i,u_j,v_j$. Put
\[
           e=F_{11},\qquad
           W=\mu_1^{-1}\sum_j F_{1j}u_j,\qquad
           V=\sum_j F_{j1}v_j .
\]
Then $eW=W$, $Ve=V$ and $WxV=e$. The ideal of $x$
contains $e$, hence every $F_{ii}$, so
$A$ is simple. The centralizer of $R$ in $A$ is $L$
by applying commutation to the coefficients in the
original basis. Hence $Z(A)=L$. Also $y=VW$ satisfies $yxy=y$ and $y\ne0$
since $WxyxV=e$.

We use these partial inverses to obtain regularity.
Begin with $P=Q=1$ and maintain projections with
$a=xP=Qx=QxP$. If $a\ne0$, choose $b=PbQ$ with
$bab=b$ and rank $\ge$ half the supremum possible.
This supremum is positive: for a nonzero
$b_0$ satisfying $b_0ab_0=b_0$, the element
$Pb_0Q$ still satisfies the same partial inverse
identity, and $aPb_0Qa=ab_0a$ is nonzero by
multiplication by $b_0$ on both sides. The two
projections $ba=bx$, $ab=xb$ are absorbed on both
sides by $P,Q$, respectively, and have rank $r_A(b)$.
Replace
\[
                   (P,Q)\longmapsto(P-bx,Q-xb).
\]
The new pair again satisfies $a=xP=Qx=QxP$.

The ranks removed are summable by orthogonal
additivity, so the $b$'s sum in rank distance to
some $B'$. The terminal projections
$P_\infty=1-B'x$, $Q_\infty=1-xB'$ are absorbed by
every earlier pair. If $xP_\infty\ne0$, a nonzero
partial inverse in that corner would work in every
earlier corner, contradicting the half-supremum
choice and summability. Thus $xB'x=x$.

To check independence of ranks take $x,y\in A$ with
disjoint supports and $x\ne0$. Take $u$ with $xux=x$,
moving its additional support away from the given
support of $y$ while fixing the given support of $x$.
Put $e=xu$. An injection of sites missing the supports
of $x,u$ and fixing the support of $y$ induces an
endomorphism $\eta$ of $A$. Here the construction by
partial permutations in Section~\ref{sec:operatorrings}
uses only countable supports. Hence
$z\mapsto e\eta(z)$ is a unital map to $eAe$, which
is regular by compressing inner inverses. Its
normalized rank is $r_A/r_A(e)$, with lengths on
projectives computed by images on powers of $eA$
and the same division. By the normalized rank
comparison proved above,
\[
                 r_A(ey)=r_A(e)r_A(y).
\]
As $ey=xyu$, $xy=eyx$ and $r_A(e)=r_A(x)$, this
proves independence and finishes the finite case,
with no separability assumption.

\emph{Arbitrary extensions of the centre.}
Let $L/C$ be any field extension. Each finite list
$D\subset L$ containing $0,1$ can be realized in a
finite extension $L_D/C$ preserving the listed sum
and product identities, nonvanishing and the listed
constants from $C$. Indeed include inverses of
the listed nonzero elements. Choose a maximal
algebraically independent sublist $t_1,\ldots,t_a$.
The generated field over $C$ is finite over
$C(t_1,\ldots,t_a)$. Write its multiplication matrices
over this latter field and specialize the $t_i$ in
an algebraic closure of $C$ away from all denominators.

The choice exists by the polynomial root bound and
induction since the algebraic closure is infinite.
The specialized matrices commute and have a common
eigenvector over that closure, by successive restriction
to eigenspaces of the remaining commuting operators.
Their eigenvalues are a realization as desired by
the matrix identities, including those for inverses.
These finitely many eigenvalues lie in some finite
extension $L_D$.

Use an ultrafilter on the lists containing all tails
under inclusion. Apply the construction of
Proposition~\ref{prop:oplimit} to the rings
$A_D=R\otimes_C L_D$. We note explicitly that it
works for varying operator rings on the same sites
with equivariant embeddings of a common $R$. Indeed
the proof of regularity, completeness, independence
and implementation in the subring supported on
countably many first-coordinate blocks is componentwise.

A projector of intermediate rank comes from $R$.
For the equivariant copy of $R$, apply the first
injection of sites of that proof after the given
embedding at each index. For the copy of the entire
rank quotient apply the second injection componentwise.
The two embeddings agree on $C$ by~\eqref{eq:centralfixed}.
A family of central elements in the factors has empty
support and is central already in the full quotient,
and each of these injections fixes such elements.

Represent $z\in L$ by the chosen value at $D$ if
$z\in D$ and by $0$ otherwise. These central elements
give a unital field embedding by the identities on
tails. It agrees on $C$ with the required extension.

\emph{Simultaneous fields.}
Form the commutative tensor product over $B$ of $C$
and all the $K_\alpha$ via the specified embeddings.
For any cardinality this is nonzero, since in the
direct system of finite products every insertion of
a unit is injective, by extending that unit to a basis
in the new factor. A maximal ideal gives a field
quotient $L$ containing each field unitally and hence
injectively. Their copies agree on $B$. Apply the
preceding construction to $L/C$.
\end{proof}

\begin{cor}\label{cor:centraladmissible}
For the arithmetic data fix $\mathscr T$ from
Theorem~\ref{th:statelimit} using
Corollary~\ref{cor:actualoperators}. Given any field
$K$ of characteristic $p$, any further extension
of $\mathscr T$ admits an extension $\mathscr Q$
containing $K$ centrally. Whenever an embedding
$\iota:k\to K$ is given, the finite projectives
of $\mathscr Q$ are admissible over $\mathscr T$
and both actions of Theorem~\ref{th:colouraction}
apply for this $\iota$. In addition a
specified common subfield of the old centre and $K$
can be preserved. The same family~\eqref{eq:wideflags}
and the same constant work throughout.
\end{cor}
\begin{proof}
Apply Theorem~\ref{th:centralfield}, using the
prime field for $B$ if no larger field is specified.
Take $J_0$ to be the identity in the definition of
admissibility. The persistence assertion follows
from Theorem~\ref{th:wideflags}.
\end{proof}

The coefficient algebra $A_R$ in
Section~\ref{sec:formalsymbol}, with $R$ there the
ring of the group elements and the Boolean family,
still uses the tensor product over the prime field.
An action of this algebra needs two commuting actions.
The map on the tensor product need not be injective.
For example, if two actions agree on a finite subfield
strictly larger than the prime field then for $t$
in the difference $t\otimes1-1\otimes t$ acts by zero,
although it is nonzero by applying a linear functional
taking $1,t$ in the first factor to $0,1$. This does not affect substitution or inverse identities.

\section{Limits of categories with a real length}\label{sec:lengthlimits}

\sectionopening{In this section, we show that the realization by finite
projective modules is compatible with the rescaled limits of
Lemma~\ref{lem:lengthquot}.}

We use the same family of flags throughout the successive limits and changes
of scale and of central field. A \emph{length} in this section
is an additive function $\ell:\operatorname{Ob}\to[0,\infty)$
on a small abelian category with $\ell(X)=0$ only for $X=0$. The rank of an arrow is the length
of its image. Such categories need not have objects
of finite composition length.

\subsection{Bounded families}\label{sub:generic68-1}

\sectionopening{In this subsection, we quotient the category of bounded
families by those of limiting length zero and describe the morphisms in
Lemma~\ref{lem:lengthquot}.}

Let $(\mathcal D_i,\ell_i)$ be such categories,
$\lambda_i>0$ real numbers and $\mathcal U$
an ultrafilter on the index set. Use the category
of families $X=(X_i)$ satisfying
\[
               \sup_i\lambda_i\ell_i(X_i)<\infty
\]
and arbitrary componentwise arrows. One may always
put zero outside a member of $\mathcal U$ if bounds
or assignments are given only there. This is an
abelian category, since the bounds pass to finite
sums and subquotients. Put
\[
                     L(X)=\lim_{\mathcal U}\lambda_i\ell_i(X_i).
\]
$L$ is additive. Call a morphism a \emph{denominator}
if its kernel and cokernel have $L=0$. We write
$\mathcal D_{\mathcal U,\lambda}$ for the category
obtained by inverting the denominators
(compare Gabriel's quotient \cite{Gab62}).

\begin{lemma}\label{lem:lengthquot}
The category $\mathcal D_{\mathcal U,\lambda}$ is
abelian with length $L$. The quotient functor is exact,
and every arrow is an ordinary arrow up to isomorphism
of the source. More precisely for a diagram representing
an arrow in this quotient, with $s$ a denominator,
\begin{equation}\label{eq:rooflength}
      X\xleftarrow{s}D\xrightarrow{f}Y,\qquad
      \operatorname{rk}(fs^{-1})
            =\lim_{\mathcal U}\lambda_i\operatorname{rk}(f_i).
\end{equation}
Exact functors killing the families of length zero
induce exact functors out of this quotient. Common
linearity over a field passes to the quotient.
\end{lemma}
\begin{proof}
Families of $L=0$ are closed under extensions and
subquotients. Denominators are closed under composition
by the exact sequence, for composable arrows $a,b$,
\[
 0\to\ker a\to\ker(ba)\to\ker b\to
 \operatorname{coker}a\to\operatorname{coker}(ba)\to
 \operatorname{coker}b\to0 ,
\]
with arrows induced by $a$, inclusion followed by
projection, and $b$ in the middle. Exactness follows
by factoring at $\ker b\cap\operatorname{im}a$ and
$\operatorname{im}b/\operatorname{im}(ba)$.

In particular
if two of $a,b,ba$ are denominators then so is the
third. The pullback of a denominator
has the same kernel and its cokernel injects into the
old cokernel, so it is again a denominator.
Dually the property persists in pushouts.

Use the diagrams in~\eqref{eq:rooflength}, called
roofs, with equality on a common refinement by
denominators into the two intermediate objects.
This is transitive by pulling back the two refinements
over the middle roof. Two maps of a refinement that
agree after the left arrow of a roof agree on a further
refinement, since their difference maps into its null
kernel and one may restrict to the kernel of the
difference. Compose roofs by pulling back the outgoing
map of the first against the incoming denominator of
the second. Refining either of these roofs by a
denominator refines that pullback by a denominator.

This proves independence of choices, and the universal property
of the iterated pullback gives associativity.
Finite direct sums are products in this
category. Indeed take a common refining source
by pullback to obtain an arrow to the sum with
specified components. For uniqueness, finitely many
component equalities have a common refinement.
Pull back their separate refinements and equalize
the finitely many maps to either original roof
using the kernel observation above.

Denominators become invertible by reversing their
arrows. For the composite using a pullback over the
same target, the two projections from that pullback
agree on the diagonal. The diagonal is a denominator
by the two-out-of-three property, which verifies
the inverse also on that side. The pushout of the
two arrows of a roof now represents the same arrow
by a diagram $X\to E\leftarrow Y$ with right arrow
a denominator. Conversely pull back such a diagram.
These operations give the same construction with
arrows reversed.

Indeed the dual category of fractions
has the same universal property, since a functor
inverting denominators must send a roof to the
corresponding composite with an inverse, and this
assignment respects composition by the defining
pullback square. In the dual description finite
direct sums are also coproducts, and the comparison
between coproduct and product is the ordinary
isomorphism. Thus the diagonal and codiagonal
define addition of parallel arrows, distributive
under composition by their naturality. On roofs
with a common incoming denominator it is the sum
of the numerators followed on the right by the
inverse of this denominator. In particular each
arrow has an additive inverse.

An ordinary $f$ becomes zero exactly if its image
has length zero. For sufficiency refine by $\ker f$.
For necessity $f$ vanishes after a denominator,
hence factors through its null cokernel.
An ordinary kernel remains universal since a roof
into the source killed by $f$ has numerator whose
composite with $f$ has null image. Refine by the
kernel of this composite to obtain the factorization.
Uniqueness follows from monicity before localization
and the zero criterion, on passing to a common
refinement. Dually the same holds for cokernels.
Every roof is an ordinary arrow up to an isomorphism,
so coimages map isomorphically to images and the
quotient is abelian. The quotient functor is exact.

The value of $L$ is unchanged by a denominator.
Conversely an ordinary arrow becoming invertible
has null kernel and cokernel by exactness and the
zero criterion. Factoring isomorphisms as roofs
therefore gives well-defined length on the quotient.
Additivity, faithfulness and~\eqref{eq:rooflength}
follow on ordinary arrows and hence on all roofs.
An exact functor killing null objects inverts
denominators and stays exact on roofs by the
kernel and cokernel calculation. Scalars commute
with all denominators, giving the linearity assertion.
\end{proof}

\subsection{Keeping specified entries}\label{sub:generic68-2}

\sectionopening{In this subsection, we refine the construction of
Theorem~\ref{th:centralfield} to retain the entries of matrices supported on
a prescribed countable set.}

Let $R_i$ be operator rings on the same sites, each
with an extension $j_i:R\to R_i$ from one fixed
operator ring $R$. Write $U=\prod^r_{\mathcal U}R_i$.
As in the proof of Theorem~\ref{th:centralfield}
there is an operator ring $S$ with an extension
$\mu:R\to S$ and a unital rank-preserving embedding
$\nu:U\to S$. For a countable index set we can use
$S=U$ and $\mu(x)=[j_i(x)]$; in general the
identifications need care.

\begin{lemma}\label{lem:keepentries}
Given countable $H\subset\Xi$ one may arrange
\begin{equation}\label{eq:keepentries}
             \nu([j_i(x)])=\mu(x)
                  \qquad(x\in R\text{ supported on }H).
\end{equation}
Central families in $U$ represented by central
elements in each factor map to central elements
of $S$. In particular if $R_i$ contain specified
central copies of $K$, the diagonal copy of $K$
under $\nu$ is central, and agrees with $\mu$
on any common subfield whose embeddings coincide
in each $R_i$.
\end{lemma}
\begin{proof}
Use the subring supported on countably many
first-coordinate blocks of $\Xi\times\Xi$ in
Proposition~\ref{prop:oplimit}.

For $\mu$ use
$s\mapsto(s,b)$ with one fixed $b\in\Xi$. For
$\nu$ choose $c\notin H$ and an injection
$\gamma:\Xi\to\Xi\setminus\{b\}$, and use on
the full arrays the injection
\[
             s\longmapsto
                \begin{cases}
                    (s,b)&s\in H,\\
                    (c,\gamma(s))&s\notin H .
                \end{cases}
\]
The first-coordinate support lies in
$H\cup\{c\}$, and the embeddings agree on every
element supported in $H$ since $j_i$ is equivariant.
Both injections leave the respective central elements
fixed by~\eqref{eq:centralfixed}. The assertions follow.
\end{proof}

For example one may choose a representative family
of the finite flags of~\eqref{eq:wideflags}, one
for each of the unbounded integers being used,
and put the supports of the entries of all their
finitely many projectors for each integer into
$H$. Both embeddings then retain these projectors, and
their supports remain valid in later rings by
equivariance.

More generally a separable set in rank distance
has a common countable support: take the union of
the supports of a countable dense subset and use
continuity of the rank-preserving permutations.
The same support works on adjoining arbitrary central
scalars by~\eqref{eq:centralfixed}. In particular
all colour entries of~\eqref{eq:colourstate}
can be kept at once. Indeed
\[
       r(e_A-e_B)=r(e_{A\triangle B})=\mu(A\triangle B)
\]
since $(e_A-e_B)^2=e_{A\triangle B}$ and
$(e_A-e_B)^3=e_A-e_B$, also
in characteristic $2$. Use the countable dense
algebra of colours of Section~\ref{sec:state}.

For a Boolean family in a fixed presentation as
in Theorem~\ref{th:colouraction}(2), the same
calculation gives
$\operatorname{rk}(P_A-P_B)\le c_W\mu(A\triangle B)$.
This bounds the distance of each corresponding
pair of presentation entries by projection and
inclusion. Hence one may include the entries of
all these families for a countable list of given
presentations. The assertion concerns those
entries before any change of presentation.

In general~\eqref{eq:keepentries} fails
for some $x\in R$, even for $R_i=R$ with the identity
embeddings. For each $s\in\Xi$ take $2\times2$ matrix
units on countable supports pairwise disjoint as
$s$ varies, by moving a fixed support to disjoint copies.
Use the first diagonal projector $e_s$ and the unit
$w_s$ interchanging the two diagonal projectors.
Take $\mathcal U$ on finite subsets $I$ of $\Xi$
containing all tails. Then
\[
                 w=\left[\prod_{s\in I}w_s\right]\in U^\times
\]
conjugates each constant $e_s$ to $1-e_s$. If there were agreement for all constants, $\nu(w)$ would
conjugate each $\mu(e_s)$ to $1-\mu(e_s)$. Some $\mu(e_s)$ has
support disjoint from the countable support of $\nu(w)$,
forcing $\mu(e_s)=1-\mu(e_s)$, impossible.

\begin{prop}\label{prop:lengthrealize}
If each $\mathcal D_i$ is admissible over $R$
for a fixed field $K$, then so is
$\mathcal D_{\mathcal U,\lambda}$. For given
realizations in finite projectives over $R_i$
one may use the ring $S$ above. Its retained
extension of $R$ is $\mu$ and the arrays of
matrices in the construction are mapped by $\nu$.
\end{prop}
\begin{proof}
Realize each $\mathcal D_i$ in $\mathcal P(R_i)$
and scale there by $\lambda_i$ using
Section~\ref{sec:operatorrings}. For each family
object $X$ fix $b_X\in\Z$ bounding all the
resulting lengths. By Lemma~\ref{lem:operatorlength}
at each $i$ we may split its realization into the
free module of size $b_X$, using an inclusion
and retraction chosen once for the object.
Represent each arrow by composing with the source
retraction and target inclusion. All identities and
compositions hold in these idempotent presentations.

Take the resulting arrays of fixed-size matrices
into $U$ and then by $\nu$ into $S$. The matrix
rank identity of Section~\ref{sec:operatorrings}
shows that the resulting projectors and arrows
give length $L$ and the rank on the right
of~\eqref{eq:rooflength}. The functor is $K$-linear
by the central family assertion. On a short exact
sequence the images in the factors are split exact;
passing the splitting identities to the quotient in
the same fixed sizes proves exactness before
localization. By Lemma~\ref{lem:lengthquot} the
functor factors through the quotient with all the
claimed properties.
\end{proof}

We also use two consequences.

\begin{enumerate}
\item Suppose a diagram of objects and arrows is
given in the factors up to errors, with a scaled
bound for each object. Each specified equation
of arrows holds after passage to the quotient if
the scaled rank of its defect tends to zero along
$\mathcal U$. For two consecutive arrows $a,b$
through $X$, exactness there follows if
\[
   \lim_{\mathcal U}\lambda_i\operatorname{rk}(b_ia_i)=0,\qquad
   \lim_{\mathcal U}\lambda_i
       \big(\operatorname{rk}a_i+\operatorname{rk}b_i-\ell_i X_i\big)=0 .
\]
Indeed the first condition gives inclusion of
the image into the kernel and the second equality
of their lengths. This works simultaneously for any
set of specified equations and exactness tests,
since each individual test passes to the quotient.
No common large set for all the equations is required.
When using~\eqref{eq:keepentries}, equality with the
retained matrix is asserted for constant entries
in the indicated presentations. A change of scale
or of presentation need not leave an entry constant.

\item A set-sized directed system of extensions of
operator rings has a common extension respecting all
transition identities. Use an ultrafilter containing
all tails and the rank quotient, retaining families
admitting a single countable support of all their
representatives on $\Xi$. This variant of
Proposition~\ref{prop:oplimit} uses no extra index
in the sites. For completeness take countable
unions of common supports. For regularity move the
extra support of an inner inverse into one fixed
fresh countably infinite set while fixing the common
support of the input, separately at each index.

For implementation on a countable list, fix the
common support of the list and its image, choose
the implementing units avoiding the prescribed
countable set and move their surplus sites to a
fresh common countably infinite set also avoiding
that set. Commutation and independence for disjoint
declared supports follow by moving surplus common
supports as in Proposition~\ref{prop:oplimit}.
Represent an element of an earlier ring by its
transition images on the corresponding tail, zero
elsewhere. The support of the initial element is a support of
this family. These embeddings are equivariant,
agree on overlaps by the transition identities, and
preserve ranks, in particular an intermediate
one.
\end{enumerate}

\section{One marked chamber and its relations}\label{sec:markedrow}

\sectionopening{In this section, we reduce exclusion of the specified
eigenvalue to an operator norm estimate for the probability action of
Section~\ref{sec:colours}.}

Return to the data of Theorem~\ref{th:realized}. For
one fixed prime and full word take the allowed field
and place, slopes, a side-zero site $c_*$ and a
sufficiently large permitted dilation $N$, in this
order. Use $G=G_0^4$ and the product word $y$ of
Hypothesis~\ref{hyp:single}, with $m=\ell(y)$,
$h=4|\Phi^+(G_0)|+1$ and word bound greater than
$J+m$. Write
\[
     t_N=r_0 r_1>0,\qquad
     b_0=Q^{-m/2}\sqrt{t_N},\qquad b_1=Q^{m/2}\sqrt{t_N}
\]
as in~\eqref{eq:critical} and Theorem~\ref{th:reeres}.
Following the degree calculation with coefficients of \textit{constantterm} \cite{CT},
we compute the coefficient at $c_*$ before assuming occurrence. The
corresponding coordinate functional over the complex group algebra will be
tested on the probability space of Section~\ref{sec:colours}.

\subsection{A presented module}\label{sub:generic69-1}

\sectionopening{In this subsection, we express the panel equations over the
group algebra and compute the coefficient of the point class in
Proposition~\ref{prop:markedrow}.}

Put $A=\C[\Gamma]$ and write $\mathcal C$ for
the finite set of orbits of arithmetic chambers.
Use representatives $u_c=g_c I$, the same on
either side. The normalized whole-panel matrix
over $A$ is
\begin{equation}\label{eq:panelmatrix}
     (\mathsf B_s)_{cd}=Q^{-1/2}
                   \sum_{\gamma u_d\sim_s u_c}\gamma .
\end{equation}
Here $\sim_s$ includes equality; by freeness each
chamber occurs once in its panel. Applying $\gamma^{-1}$
to the incidence proves $\mathsf B_s^*=\mathsf B_s$,
with involution on $A$ given by complex conjugation
of coefficients and inversion of group elements.
For a left $A$-module a tuple indexed by $c$ extends
uniquely to an equivariant chamber function. The
normalized panel action on this function has exactly
the matrix~\eqref{eq:panelmatrix}. Thus the expansion
of $C_y$ using $N_s=B_s-Q^{-1/2}$ gives the matrix
$\mathsf C_y$, and $C_{y^{-1}}$ gives $\mathsf C_y^*$.

Take all affine simple words $b$ of length at most
$J$, including the empty word, as a list $\mathcal W_J$.
Let $\mathsf B_b$ be the product in word order and put
$d=|\mathcal C|\,|\mathcal W_J|$. On a column $u$
with blocks $u_b$ indexed by the chambers define
\begin{equation}\label{eq:chamberrows}
 \begin{aligned}
      F_J&=(\mathsf B_b)_{b\in\mathcal W_J},\qquad
                         q_*=(F_J)_{c_*,\bullet},\\
      D u&=\left( (\mathsf B_s u_b)_{s\ {\rm finite\ simple},\,b\in\mathcal W_J},
                   \ (\mathsf C_y\mathsf C_y^*-t_N)F_J u\right),\\
      C_{\rm occ}&=1-M^{-1}D^*D,\qquad
          M> \sum_{ij}\norm{D_{ij}}_1^2 .
 \end{aligned}
\end{equation}
The last norm is the sum of absolute coefficients
in the group basis.

Take the free left module $\mathcal F=A^{1\times d}$ of covectors and put
\[
        \mathcal H=\mathcal F/\mathcal R,\qquad
        \mathcal R=\sum_l A\,D_{l,\bullet} .
\]
For $v\in\mathcal F$ write $[v]$ for its class and put $\mathbf
e=([e_i])_{1\le i\le d}$, a column formed from the standard basis of
$\mathcal F$. Define the chamber functions by their values at the
representatives,
\begin{equation}\label{eq:universalpair}
          f_0=F_J\mathbf e,\qquad
          f_1=t_N^{-1/2}\mathsf C_y^* F_J\mathbf e .
\end{equation}
Every block of $\mathbf e$ gives an equivariant
chamber function killed by the finite simple
whole-panel sums.

By the triangular expansion, $f_0,f_1$ lie in the
spans of words of length $\le J$, $\le J+m$, respectively,
on such functions.
They satisfy $C_y f_1=\sqrt{t_N}f_0$ and
$C_y^*f_0=\sqrt{t_N}f_1$ at every chamber, since
$D\mathbf e=0$. We have not imposed the finite
sign condition on the translates by affine panels.

\begin{prop}\label{prop:markedrow}
Consider the group on $W$ defined in Section~\ref{sec:cut}
with coefficient module $\mathcal H$. There exists
a class $\phi$ such that
\begin{equation}\label{eq:markedclass}
      \operatorname{tw}(\omega)\phi=\phi,\qquad
      \mathscr D\phi=[\OO_{\rm pt}]\otimes
                            (-1)^{m+1}r_0 b_0[q_*]
                         \quad\text{on } V_* .
\end{equation}
Here $\rm pt$ is a closed point of the graph, and
we use the chosen trivialization at the target in~\eqref{eq:detclass}.
Here $(-1)^{m+1}r_0b_0\ne0$; the
formula does not presuppose $[q_*]\ne0$.
\end{prop}
\begin{proof}
The two chamber
equations hold by~\eqref{eq:universalpair}, with the
same depth bounds as in Corollary~\ref{cor:geometric}.
The open calculation in Proposition~\ref{prop:simclasses}
uses only the finite sign relations on the starting
tuples and equivariance. In detail, the chamber transport
of Proposition~\ref{prop:arithstep} uses linearity in the coefficient for a
common translate and sums over finite sets of lifts at a panel. Its
conclusion enters
Corollary~\ref{cor:open} on the short span, with
the same ordinary coherent class at every site of a
given side.

These operations are defined for any
complex left $A$-module. In the divisor calculation
the coefficient in~\eqref{eq:simclass} is
$\gamma_c(\eta_{Y_c}) f_i(u_c)$. On its own divisor
inverse transport cancels $\gamma_c$. For a
contribution from the other side, at a base prime $x$
of a contributing site $d'$ the coefficient is
\[
           \gamma_c(x)^{-1}\gamma_{d'}(x) f_{1-i}(u_{d'})
                     = f_{1-i}(\gamma u_{d'}),
\]
where $\gamma u_{d'}$ is the unique reachable translate.
This is the comparison of local trivializations in Theorem~\ref{th:realized}.
The Euler tests in Theorem~\ref{th:reeres} can be made
in a basis of the finite span of the incoming vectors.
Thus we have~\eqref{eq:openpower} and~\eqref{eq:labels}
with these $b_i$. The kernel and twist identities of
Proposition~\ref{prop:simres} and the multiplication
and graph restrictions in Section~\ref{sec:cut} use
only additivity in exact sequences and transport of coefficients.

Take $\beta_0=b_0,\ \beta_1=-r_0$ and the classes
$\Xi_i$ in the proof of Proposition~\ref{prop:exclusion},
with $f_c=f_i(u_c)$. This step uses
$r_i\beta_i+b_i\beta_{1-i}=0$ to choose the corrections
and injectivity of $\tau-1$ on $K_i$ to deduce
$\sum_i(T_{1-i}-1)^h\Xi_i=0$. It precedes the use
of the degree vanishing there. Thus
\[
                   \phi=\sum_i P(T_{1-i})\pi(\Xi_i)
\]
is fixed by $\operatorname{tw}(\omega)$ by the
difference of powers. In the proof of
Theorem~\ref{th:det} the point computations work
also when the coefficient vanishes. They give the point coefficient
\[
      (-1)^m(\beta_0\mu_{00}+\beta_1 b_0) f_0(u_{c_*})
                    =(-1)^{m+1} r_0 b_0[q_*]
\]
since $\mu_{00}=0$. Indeed the corrections
have support disjoint from the graph, the Laurent
multipliers specialize to $1$, and the last
hyperplane power gives a point on the projective
factor over the same point of $P_*$. This
proves~\eqref{eq:markedclass}.
\end{proof}

\subsection{The norm required at the marked chamber}\label{sub:generic69-2}

\sectionopening{In this subsection, we relate the decay
in~\eqref{eq:markednorm} to approximation by the chamber relations and to
vanishing of the degree after a change of coefficients.}

Write $U$ for the unitary action on the probability
space of Section~\ref{sec:colours}, with
$U(\gamma)f=f(T_\gamma^{-1}\,\cdot\,)$. For the
sequence action restricted to $\Gamma$ use $\rho$.
Use both actions entrywise on matrices.

In the next lemma $\mathcal C$, $u_c=g_cI$, $\mathsf B_s$, $\mathsf C_y$,
$\mathcal W_J$, $F_J$, $q_*$ and $D$ are as
in Subsection~\ref{sub:generic69-1}, and $I\subset G(F)$
is the Iwahori subgroup. For chambers, $gI\sim_s g'I$ means
$g^{-1}g'\in P_s:=I\cup I\dot sI$, a condition independent of the
representatives since $P_s$ is left and right $I$-stable. Write
$\mathcal A_I=C_c(I\backslash G(F)/I)$ with convolution and $\vol(I)=1$,
so that $T_w,N_w,B_s,C_y\in\mathcal A_I$ as in Sections~\ref{sec:sign}
and~\ref{sec:interval}. Let $P_y$ be the noncommutative polynomial in
the $B_s$ obtained by expanding $C_y=\sum_x a_{xy}(Q^{-1/2})N_x$, with
$N_x$ the product of the $N_s=B_s-Q^{-1/2}$ along a reduced word
of $x$; thus $C_y=P_y(B)$ in $\mathcal A_I$ by~\eqref{eq:IM}, and
$\mathsf C_y=P_y(\mathsf B)$. Write $P^*$ for the polynomial with
conjugated coefficients and reversed words.

\begin{lemma}\label{lem:occcolumn}
Let $\sigma$ be a unitary action of $G(F)$ on a Hilbert space
$H_\sigma$; continuity is not assumed. Put $\rho=\sigma|_\Gamma$,
extended linearly to $A$ and entrywise to matrices over $A$. For
$f\in\mathcal A_I$ and $h\in H_\sigma^I$ put
\begin{equation}\label{eq:cosetaction}
   \sigma(f)h=\sum_{xI\subset G(F)} f(x)\,\sigma(x)h,\qquad
   v(h)=(\sigma(g_c)h)_{c\in\mathcal C}\in H_\sigma^{\mathcal C}.
\end{equation}
Then the following hold.
\begin{enumerate}
\item $\sigma(f)h\in H_\sigma^I$ and
$\sigma(f_1*f_2)h=\sigma(f_1)\sigma(f_2)h$. For every affine simple $s$,
\[
   Q^{1/2}\sigma(B_s)h=\sum_{pI\subset P_s}\sigma(p)h,
\]
a sum over $Q+1$ cosets.
\item \textup{(Panel sum.)} For every affine simple $s$ and $c\in\mathcal C$,
\begin{equation}\label{eq:panelsum}
   Q^{1/2}\,\sigma(g_c)\sigma(B_s)h
      =\sum_{d\in\mathcal C}\ \sum_{\gamma\in\Gamma:\ \gamma u_d\sim_s u_c}
           \rho(\gamma)\,\sigma(g_d)h ,
\end{equation}
with finitely many nonzero terms; equivalently
$\rho(\mathsf B_s)v(h)=v(\sigma(B_s)h)$.
\item For every word $b=(s_1,\ldots,s_k)$ in affine simple reflections,
$\rho(\mathsf B_b)v(h)=v(\sigma(B_b)h)$, where
$\mathsf B_b=\mathsf B_{s_1}\cdots\mathsf B_{s_k}$ and
$B_b=B_{s_1}\cdots B_{s_k}$. Moreover
\[
   \rho(\mathsf C_y)v(h)=v(\sigma(C_y)h),\qquad
   \rho(\mathsf C_y^*)v(h)=v(\sigma(C_y^*)h).
\]
\item Let $\xi_0=\sum_{b\in\mathcal W_J}\sigma(B_b)h_b$ with
$h_b\in V_-(\sigma)$, and suppose
$\sigma(C_y)\sigma(C_y^*)\xi_0=t_N\xi_0$. Then the column
$u\in H_\sigma^d$ with blocks $u_b=v(h_b)$, that is
$u_{b,c}=\sigma(g_c)h_b$, satisfies
\begin{equation}\label{eq:occcolumn}
   \rho(D)u=0,\qquad \rho(q_*)u=\sigma(g_{c_*})\xi_0,\qquad
   \norm{\rho(q_*)u}=\norm{\xi_0}.
\end{equation}
\end{enumerate}
Every element of the span of the $\sigma(B_b)h$, $b\in\mathcal W_J$,
$h\in V_-(\sigma)$, has the form in \textup{(4)}.
\end{lemma}
\begin{proof}
(1) Since $h$ is $I$-fixed and $f$ is right $I$-invariant, each term
of~\eqref{eq:cosetaction} depends only on $xI$, and only the finitely
many cosets in the compact support of $f$ contribute. For $i\in I$,
left $I$-invariance of $f$ and the bijection $xI\mapsto ixI$ give
\[
   \sigma(i)\sigma(f)h=\sum_{xI}f(x)\sigma(ix)h
     =\sum_{xI}f(i^{-1}x)\sigma(x)h=\sigma(f)h .
\]
With $\vol(I)=1$ and left $I$-invariance of $f_2$,
$(f_1*f_2)(z)=\sum_{xI}f_1(x)f_2(x^{-1}z)$. Substituting $z=xy$, so
that $yI\mapsto xyI$ is a bijection for fixed $x$,
\[
   \sigma(f_1*f_2)h=\sum_{xI}f_1(x)\sum_{yI}f_2(y)\sigma(xy)h
     =\sigma(f_1)\sigma(f_2)h ,
\]
where $\sigma(f_2)h\in H_\sigma^I$ by the first part. The unit of
$\mathcal A_I$ is $T_1=\one_I$, and $\sigma(\one_I)h=h$. By the
paragraph after~\eqref{eq:IM}, $\vol(I\dot sI)=Q$, so $I\dot sI$ is the
union of $Q$ cosets $xI$, disjoint from $I$ since the $I\dot wI$,
$w\in\W$, are disjoint. Thus $\sigma(T_s)h=\sum_{xI\subset I\dot sI}\sigma(x)h$
and, by $B_s=N_s+Q^{-1/2}=Q^{-1/2}(T_s+T_1)$,
\[
   Q^{1/2}\sigma(B_s)h=\sum_{xI\subset I\dot sI}\sigma(x)h+h
      =\sum_{pI\subset P_s}\sigma(p)h .
\]

(2) Put $\varphi_h(gI)=\sigma(g)h$, well defined on chambers as $h$ is
$I$-fixed. For $\gamma\in\Gamma$,
$\varphi_h(\gamma gI)=\sigma(\gamma)\sigma(g)h=\rho(\gamma)\varphi_h(gI)$.
Since $P_s$ is a subgroup (Subsection~\ref{sub:generic3-1}), the relation $\sim_s$ is symmetric and the chambers $y\sim_s u_c$ are exactly the $g_cpI$, $pI\subset P_s$,
and distinct cosets $pI$ give distinct chambers. By~(1),
\[
   Q^{1/2}\sigma(g_c)\sigma(B_s)h=\sum_{pI\subset P_s}\sigma(g_cp)h
       =\sum_{y\sim_s u_c}\varphi_h(y).
\]
The chamber action of $\Gamma$ is free with the finitely many orbits
$\Gamma u_d$, $d\in\mathcal C$ (proof of Theorem~\ref{th:realized},
by~\eqref{eq:tracepole} and cocompactness). Hence
$(d,\gamma)\mapsto\gamma u_d$ is a bijection from
$\{(d,\gamma)\in\mathcal C\times\Gamma:\gamma u_d\sim_s u_c\}$ onto the
$Q+1$ chambers $y\sim_s u_c$: every chamber is $\gamma u_d$ for some
$d$ and $\gamma$, and $\gamma u_d=\gamma'u_{d'}$ forces $d=d'$ and then
$\gamma^{-1}\gamma'u_d=u_d$, so $\gamma=\gamma'$. Therefore
\[
   \sum_{y\sim_s u_c}\varphi_h(y)
     =\sum_{d\in\mathcal C}\sum_{\gamma u_d\sim_s u_c}\varphi_h(\gamma u_d)
     =\sum_{d\in\mathcal C}\sum_{\gamma u_d\sim_s u_c}\rho(\gamma)\sigma(g_d)h ,
\]
which is~\eqref{eq:panelsum}. By~\eqref{eq:panelmatrix} its right side
is $Q^{1/2}\sum_d\rho((\mathsf B_s)_{cd})\sigma(g_d)h
=Q^{1/2}(\rho(\mathsf B_s)v(h))_c$.

(3) The extension of $\rho$ to matrices is linear and multiplicative,
$\rho(XY)=\rho(X)\rho(Y)$, since $\rho$ is an algebra homomorphism from $A$ to the bounded operators on $H_\sigma$.
By~(1), $\sigma(B_s)$ maps $H_\sigma^I$ into itself, so~(2)
applies to $\sigma(B_{s_{j+1}}\cdots B_{s_k})h$ at each step. Induction
on $k$ gives
\[
  \rho(\mathsf B_b)v(h)
    =\rho(\mathsf B_{s_1})\,v(\sigma(B_{s_2}\cdots B_{s_k})h)
    =v(\sigma(B_{s_1})\sigma(B_{s_2}\cdots B_{s_k})h)
    =v(\sigma(B_b)h),
\]
using the multiplicativity in~(1); for $k=0$ both sides are $v(h)$.
Since $v$ and $\rho$ are linear, $\rho(P(\mathsf B))v(h)=v(\sigma(P(B))h)$
for every noncommutative polynomial $P$. For $P=P_y$ this is the first
displayed identity. The involution on matrices over $A$ is conjugate
linear and reverses products, and $\mathsf B_s^*=\mathsf B_s$ (after
\eqref{eq:panelmatrix}); hence $\mathsf C_y^*=P_y^*(\mathsf B)$. The
involution $f^*(x)=\overline{f(x^{-1})}$ of $\mathcal A_I$ has the same
properties, and $B_s^*=B_s$ since $T_s^*=T_{s^{-1}}=T_s$ and $Q^{-1/2}$
is real; hence $C_y^*=P_y^*(B)$, which gives the second identity.

(4) The vectors $h_b\in V_-(\sigma)\subset H_\sigma^I$ are $I$-fixed,
and so is $\xi_0$ by~(1). By~(3) and the block form of $F_J$,
\[
   \rho(F_J)u=\sum_{b\in\mathcal W_J}\rho(\mathsf B_b)v(h_b)
     =v\Big(\sum_b\sigma(B_b)h_b\Big)=v(\xi_0).
\]
Its $c_*$-entry is $\rho(q_*)u=\sigma(g_{c_*})\xi_0$, of norm
$\norm{\xi_0}$ as $\sigma(g_{c_*})$ is unitary. For a finite simple $s$
the definition of $V_-(\sigma)$ gives $\sigma(T_s)h_b=-h_b$, so
$\sigma(B_s)h_b=Q^{-1/2}(\sigma(T_s)h_b+h_b)=0$ and, by~(2),
$\rho(\mathsf B_s)u_b=v(\sigma(B_s)h_b)=0$. These are the first blocks
of $\rho(D)u$. For the last block, by~(3) applied to the $I$-fixed
vectors $\xi_0$ and $\sigma(C_y^*)\xi_0$,
\[
   \rho\big((\mathsf C_y\mathsf C_y^*-t_N)F_J\big)u
     =\rho(\mathsf C_y)\rho(\mathsf C_y^*)v(\xi_0)-t_Nv(\xi_0)
     =v\big(\sigma(C_y)\sigma(C_y^*)\xi_0-t_N\xi_0\big)=0 .
\]
Thus $\rho(D)u=0$, proving~\eqref{eq:occcolumn}.

Finally, a finite sum $\sum_i\sigma(B_{b_i})h_i$ with $b_i\in\mathcal W_J$
and $h_i\in V_-(\sigma)$ equals $\sum_{b\in\mathcal W_J}\sigma(B_b)h_b$
with $h_b=\sum_{b_i=b}h_i$, and $V_-(\sigma)$ is a linear subspace.
\end{proof}

\begin{prop}\label{prop:markednorm}
Suppose for the chosen test that
\begin{equation}\label{eq:markednorm}
             \lim_{n\to\infty}
                \norm{U(q_* C_{\rm occ}^{\,2n}q_*^*)}=0 .
\end{equation}
Then $t_N$ does not occur at $(y,J)$. For one omission
at each required place, a single permitted dilation there
suffices. A proof of~\eqref{eq:markednorm} for arbitrarily
large such dilations also gives the corresponding repeated
omissions in Corollary~\ref{cor:geometric}.
\end{prop}
\begin{proof}
By Proposition~\ref{prop:colour}(1) applied to the
single group algebra element in~\eqref{eq:markednorm}
we get
\[
           \norm{\rho(q_*)\rho(C_{\rm occ})^n}^2
              =\norm{\rho(q_* C_{\rm occ}^{\,2n}q_*^*)}
                      \longrightarrow0 .
\]

Here ${}^*$ is the Hilbert adjoint under either
representation, and the norm identity holds on the Hilbert completion. Suppose $\xi_0\in U_J$ is a
nonzero vector with $C_y C_y^*\xi_0=t_N\xi_0$.
Write $\sigma$ for the sequence action of $G(F)$, so that
$\rho=\sigma|_\Gamma$. The finite sign vectors in the definition of $U_J$ in Section~\ref{sec:interval} lie in $V_-(\sigma)$, as the action there is by finite coset sums. By the last assertion of
Lemma~\ref{lem:occcolumn}, $\xi_0=\sum_{b\in\mathcal W_J}B_b h_b$ with
$h_b\in V_-(\sigma)$, and by Lemma~\ref{lem:occcolumn}(4) the column
$u_{b,c}=\sigma(g_c)h_b$ satisfies
\[
                   \rho(D)u=0,\qquad
                   \rho(q_*)u=\sigma(g_{c_*})\xi_0\ne0 .
\]

Lemma~\ref{lem:occcolumn} acts on Hilbert vectors, so needs no
value of a representative of an $L^2$ function at
a chamber. Since $\rho(C_{\rm occ})u=u$, the two
displayed equations contradict the norm limit.
Finally $0<t_N\le c Q^h$ with the uniform $c$ of
Lemma~\ref{lem:small}, so the claimed sufficiency
follows as in Corollary~\ref{cor:geometric}.
\end{proof}

One convenient sufficient estimate uses arbitrary
columns $u\in L^2(\Omega_{\rm ar},\mu)^d$, where
$\Omega_{\rm ar}$ denotes the probability space.
For every $\epsilon>0$ seek a finite $B_\epsilon$
such that
\begin{equation}\label{eq:requiredcolumn}
           \norm{U(q_*)u}
                \le\epsilon\norm{u}+B_\epsilon\norm{U(D)u}.
\end{equation}
By density it suffices to have it on simple Borel functions.
In fact~\eqref{eq:requiredcolumn} for
all $\epsilon>0$ is equivalent to~\eqref{eq:markednorm}.
Indeed $C=U(C_{\rm occ})$ is a positive contraction
by the choice of $M$ in~\eqref{eq:chamberrows},
the triangle inequality and Cauchy--Schwarz over
the column indices.

The operators $(1-C)C^j$ decrease
in the order of self-adjoint operators, since the
successive differences are $(1-C)C^j(1-C)$.
Summing over $0\le j\le2n$ gives
\begin{equation}\label{eq:markeddecay}
       (2n+1)(1-C)C^{2n}\le1-C^{2n+1}\le1,\qquad
       \norm{U(D)C^n}^2\le M/(2n+1).
\end{equation}
Apply~\eqref{eq:requiredcolumn} to $C^n u$, let
$n\to\infty$ for fixed $\epsilon$, then
$\epsilon\downarrow0$. This gives
$\norm{U(q_*)C^n}\to0$, equivalent to~\eqref{eq:markednorm}
by taking the adjoint. Conversely choose $n$ with
$\norm{U(q_*)C^n}\le\epsilon$. Sum the telescoping
differences $C^j(1-C)u$ to bound
$\norm{(1-C^n)u}$ by
$n M^{-1}\norm{U(D)}\norm{U(D)u}$. Multiplying by
$U(q_*)$ gives~\eqref{eq:requiredcolumn}. Here
$B_\epsilon$ may grow as $\epsilon\downarrow0$.

\begin{prop}\label{prop:rowclosure}
At fixed test data and fixed $N$, each of the following
is equivalent to~\eqref{eq:markednorm}.
\begin{enumerate}
\item $U(q_*)$ is in the operator norm closure of
$\{U(aD):a\in A^{1\times l}\}$, where $l$ is the
first dimension of $D$.
\item Every $A$-linear map $L:\mathcal H\to H_*$ kills
$[q_*]$, where $H_*$ denotes the full bounded-sequence
quotient for $U$ with the fixed free ultrafilter.
\item All images of $\phi$ in~\eqref{eq:markedclass}
under these changes of coefficients have zero
degree in the chosen trivialization.
\end{enumerate}
\end{prop}
\begin{proof}
The identity
\[
   q_*(1-C_{\rm occ}^n)
      =\left(M^{-1}q_*\sum_{j=0}^{n-1} C_{\rm occ}^j D^*\right)D
\]
gives (1) under the norm limit. Conversely an
approximation within $\epsilon$ by $U(aD)$ gives
\eqref{eq:requiredcolumn} with $B_\epsilon=\norm{U(a)}$.

A map on $\mathcal F$ is determined by the column $u$ of images of its
standard basis. It descends exactly when
$\rho(D)u=0$, and then $L([q_*])=\rho(q_*)u$.
Apply~\eqref{eq:requiredcolumn} to bounded representatives
of the finitely many entries. Taking the ultralimit and then
letting $\epsilon\downarrow0$ proves (2). If the estimate
fails for some $\epsilon>0$, choose for each $n\ge1$
a unit column $u_n$ with
\[
      \norm{U(q_*)u_n}>\epsilon+n\norm{U(D)u_n}.
\]
Since $\norm{U(D)u_n}\le\norm{U(q_*)}/n$, their classes
give a map violating (2). This uses the whole sequence
quotient, but no continuity of its group action.

Finally, the construction uses equivariant linear transport
of coefficients, and the degree of a closed point over the ground
field here is $1$. Thus the degree in (3) is exactly
$(-1)^{m+1}r_0 b_0 L([q_*])$, proving the last equivalence.
\end{proof}

This locates the criterion between the two versions of
Corollary~\ref{cor:geometric}(3). The full vanishing there
implies (3) above. Every occurrence gives the particular
column of Lemma~\ref{lem:occcolumn}(4) used in
Proposition~\ref{prop:markednorm}, so (2)
excludes it. Arbitrary
solution columns are not identified with columns of that form.
Even a kernel inclusion for $U$ on the original Hilbert
space would leave a difficulty. For instance with $g$ the
bilateral shift on $\ell^2(\mathbb Z)$, the operator $1-g$ has
zero kernel, but the normalized indicators of intervals of
length $n$ have defect $\sqrt{2/n}$ and norm $1$. The
estimate~\eqref{eq:requiredcolumn} for this operator and marked
operator $1$ fails.

\section{Removing the grading stabilizers}\label{sec:freecover}

\sectionopening{In this section, we construct a finite graded cover on which
the class of Proposition~\ref{prop:markedrow} can be studied on ordinary
projective schemes.}

Fix the test of Section~\ref{sec:markedrow}. We must preserve the relation
with coefficients and the coefficient on the graph. We follow the finite
cover argument of \textit{constantterm} \cite{CT}, allowing for inseparability. All
schemes in this section are over
$k=\overline{\mathbf F}_p$.

\subsection{The three smooth loci}\label{sub:generic70-1}

\sectionopening{In this subsection, we choose the cover of
Proposition~\ref{prop:freecover} to preserve smoothness along the loci used
in the restriction to the graph.}

Keep the algebra $S$, the character $\theta$ and
$W$ in~\eqref{eq:var} and~\eqref{eq:semist}.
Write $Z_W$ for its covered locus and
$\widetilde V_*$ for the closed subscheme of $W$ used in the restriction
before quotienting by the grading torus. Thus
\[
                 V_*=P_*\times\mathbf P^{h-1}
\]
is its quotient. The open $W$ is smooth near $Z_W$:
away from the special divisors this follows from the Laurent coordinate
charts over the smooth neighbourhood of the selected
paths, by Theorem~\ref{th:realized}. At each divisor
we have the regular degeneration parameter with
smooth special fibre in Hypothesis~\ref{hyp:simult}.

The local ring is regular by
\cite[Lemma 106.7, tag 00NU, p.~254]{CA}. Restoring
Laurent coordinates and adjoining polynomial variables
preserves smoothness. Here and below we use
\cite[Lemma 25.8, tag 0B8X, p.~48]{Var} over the
perfect field $k$, on reduced neighbourhoods of the
regular points. Such neighbourhoods exist since the
nilradical is coherent.

By Theorem~\ref{th:simring} and
Proposition~\ref{prop:smoothcut} choose one sufficiently
large $j$ for which all three properties hold.
\begin{enumerate}
\item The forms of degree $j\omega$ have no common
zero on $Z_W$.
\item Two forms $a_1,a_2$ of this degree are algebraically
independent over $R$.
\item There is a form $w_0$ of this same degree
vanishing on $\widetilde V_*$ and defining a smooth
hypersurface there.
\end{enumerate}
For (1) any multiple of a generating
degree works, by taking powers of the corresponding
sections. In (3) we choose a new equation
at that degree, since powering a smooth equation can
destroy the differential.

\begin{prop}\label{prop:freecover}
There is a nonzero finite free $\widehat D$-graded
$S$-algebra $S'$ with a homogeneous basis and
$S'_0=k$. For $W'$ the inverse image of $W$ the
following hold.
\begin{enumerate}
\item The inverse images of the three indicated
spaces are smooth on the inverse images of their
indicated smooth loci.
\item $W'$ is the open for the same character $\theta$.
It is covered by principal opens of positive ray
degrees on which the entire grading is given by
Laurent variables. Its quotient in these charts is
projective.
\end{enumerate}
\end{prop}
\begin{proof}
By Proposition~\ref{prop:char} the character
$\theta$ is in the full interior of every cone of
degrees active on $W$.

The active cone at a point
is generated by the degrees of those members of a
homogeneous algebra generating list which do not
vanish there. Indeed a nonvanishing homogeneous form
has a nonvanishing monomial in the list; for an
ordinary prime pass to its largest homogeneous
subideal, prime as in Section~\ref{sec:sim}. Hence
there are finitely many such cones.

Choose a basis $d_i$ of $\widehat D$. All the
degrees on the following list have positive last
coordinate and belong to the full interiors of
all active cones, for sufficiently large $n_i$,
\[
                   \theta,\qquad d_i+n_i\theta .
\]
We shall generate each of these degrees everywhere
over $W$ by adjoining integral elements. At an
intermediate step the new cones contain the old,
so the same interior conditions hold. The last
coordinate of every element degree in use is
nonnegative by~\eqref{eq:var} and the choices of
degrees to adjoin.

\emph{One equation.}
Let $A'$ be the current algebra and $\eta$ the
chosen degree. Adjoin a variable $b$ of degree
$\eta$ and impose a single monic equation of
degree $M\eta$ with $M$ sufficiently divisible.
Consider the three
spaces at the current step times the affine
$b$-line. For the two closed tests use their
homogeneous closures and restrict to the open.
Choose a finite homogeneous generating list,
including $b$ and homogeneous elements giving a
finite principal cover of the open.

Such elements
come from $W$ by pullback. Stratify by the zero
and nonzero pattern of the list. For each nonempty
stratum kill the inactive elements and invert the
active ones, retaining any nilpotents. The resulting
affine ring is
\begin{equation}\label{eq:patternring}
                          B[\Delta],
\end{equation}
where $\Delta$ is the lattice generated by the
active degrees and $B$ is the degree zero part.
Indeed the active elements are units generating
the algebra together with their inverses. Laurent
monomials lifting a basis of $\Delta$ give the
group algebra description. Laurent monomials of
degree zero from a basis of the kernel of the
exponent map and their inverses generate $B$
as a $k$-algebra.

By interiority a monomial $q$ of degree $M\eta$
can be chosen in the active variables with all
their exponents as large as prescribed. Indeed
subtract a small positive rational multiple of
the sum of all active degrees from $\eta$, express
the result by nonnegative rational coefficients,
clear denominators and multiply the identity.
In particular $q$ times each of the above chosen
Laurent generators of $B$ is polynomial. Take
$M$ common to all the strata. We may require that
the monomial for a stratum with $b=0$ involves
only old variables. In all these statements take
the generating list apart from $b$ from the old
algebra.

Use a finite-dimensional space $E$ of forms in
$A'[b]$ containing $b^M$ and these monomials
$q$ and their indicated products on all strata.
After division by $q$ on a given stratum the
restrictions are functions on $\Spec B$ and
contain the constant and algebra generators.
Consequently at each closed point of $\Spec B$
with cotangent dimension $r$, the condition
that the function and its differential vanish
has codimension $1+r$ in $E$. Indeed the linear
parts of the generators span the cotangent space
and their constants can be subtracted.

For the dimension count, including
possibly singular strata, use a polynomial presentation
of $B$ and stratify its reduced point set by the
rank of the Jacobian of generators of the defining
ideal, keeping a nonzero minor for each rank.
On each piece $r$ is fixed and one can test the
differential in $r$ coordinates by elimination
using the minor. The piece has dimension $\le r$. For each irreducible component of the piece take a
closed point in the component. Its height on the
reduced closure of that component is the dimension
of the component. This height is $\le$ the
local dimension of $B$, hence $\le r$.

This uses
\cite[Proposition 60.9 and Lemma 116.1,
tags 00KQ and 00P0, pp.~142 and 276]{CA} for
the local bound and the closed-point heights of
finite type domains. Solving the $1+r$ independent
linear conditions on pieces where a coefficient
minor is nonzero gives dimension
$\le\dim E-1$ for the pairs of a point and a bad
choice. Their image in $E$ has proper closure,
by transcendence degree on each irreducible
component. There is no dimension contribution
from inverting the Laurent coordinates of
$\Delta$ since the ratios by $q$ have degree zero.

Thus one can ensure that on every such stratum
the equation has nonzero differential at each of
its closed zeros. Indeed at a zero multiplication
by $q$ multiplies the differential by a unit and
the map from the cotangent space of $\Spec B$
to that of~\eqref{eq:patternring} is split injective
at a closed point, by evaluating the Laurent
coordinates there. The differential therefore
does not vanish in the ambient test either. At
a smooth point it is part of a regular parameter
system, so the cut is smooth there by
\cite[Lemma 106.3, tag 00NQ, p.~253]{CA} and
\cite[Lemma 25.8, tag 0B8X, p.~48]{Var}.
Testing at closed points suffices since the
nonsmooth locus on each smooth open is closed
there and our schemes are of finite type over $k$.

We can also require that the coefficient of $b^M$
be nonzero. No higher power occurs by the last
coordinate, and the leading coefficient is a scalar
since $A'_0=k$. At a generic point of each component
of the old base locus of degree $\eta$, the stratum
with $b=0$ supplies a nonvanishing monomial. Thus
we can impose that the constant coefficient in $b$
not vanish identically on any of those components.
These are finitely many additional conditions
avoiding proper subspaces, and $k$ is infinite.
Scale the chosen equation to be monic.

The quotient is free over $A'$ on $1,b,\dots,b^{M-1}$
and still has degree
zero part $k$ by the positive last coordinate.
The new base locus lies in $b=0$ over the zero set
of the constant coefficient on the old base locus.
As the maps are finite, the dimension strictly
drops if the base locus is still nonempty. Repeating
gives generation on the whole inverse open and
preserves the three smoothness assertions. Doing
this successively for the finite list of degrees
gives $S'$ as claimed.

\emph{Taking the quotient.}
The inverse image of $W$ equals the open for the
same ray in $S'$. For the nontrivial inclusion,
if a form of positive ray degree in $S'$ does not
vanish, write a monic relation for it over $S$,
keeping the component of the degree of its highest
power. Some lower coefficient is nonzero there and
has positive ray degree.

On this open the active
degrees now generate the whole lattice as a group
by the list just treated. By the interior argument
a nonvanishing ray monomial is divisible by all
the active generators at any chosen point, using a
finite homogeneous list including the old generators.
Localizing there gives the Laurent description
\eqref{eq:patternring} with $\Delta=\widehat D$,
since the inverted homogeneous elements supply
units in all degrees.

The ring $\bigoplus_{a\ge0} S'_{a\theta}$ is
finitely generated by the exponent argument at
the end of Proposition~\ref{prop:char}, with degree
zero part $k$. Its Proj is projective by passage
to a Veronese, as in Proposition~\ref{prop:oneRees}.
The degree zero rings of the Laurent charts are
precisely the degree zero ray localizations defining
this Proj. For coverage, any prime in such a ray
chart before the further Laurent localizations
lifts to the full localized algebra. Localize at
that prime in degree zero and reduce by it. The
result is nonzero since projection to degree zero
splits the inclusion as modules over that part.
The lifted point is in one of the Laurent opens
and the corresponding downstairs prime is in its
chart. This proves the quotient assertion.
\end{proof}

\subsection{One component above the graph}\label{sub:generic70-2}

\sectionopening{In this subsection, we choose a component above the graph and
determine the multiplicity of the finite map in~\eqref{eq:finitegraph}.}

Every reduced irreducible component
of $\Spec S'$ maps onto $\Spec S$. Indeed a nonzero
element of the domain $S$ acts injectively by freeness.
If it belonged to a minimal prime of $S'$ it would become
nilpotent in the nonzero zero-dimensional local ring
there, impossible. This proves dominance, and finiteness
gives surjectivity. The torus preserves each component
since the product of the torus with that component
is irreducible and the identity acts trivially.
Hence each reduced component has homogeneous ideal.

Over a neighbourhood of $Z_W$ the components upstairs
are disjoint and reduced: the preimage
is smooth there by Proposition~\ref{prop:freecover},
and the local rings at its points are domains by
\cite[Lemma 125.2, tag 0AG0, p.~380]{MA}.
Remove the finite-map images of the nonreduced locus
and the pairwise intersections of distinct components.
There each component is an open and closed summand of
a finite free cover and thus finite locally free.

On each component the Laurent quotient is integral
projective by the same chart description, or by
passing to the quotient of the ray algebra by the
homogeneous ideal. It is smooth near the inverse
covered locus, since in Laurent charts both
dimension and cotangent dimension at a closed point
increase by $\operatorname{rank}\widehat D$ on
adjoining the Laurent coordinates, as is seen from the product
with a split torus.

After descent in the Laurent charts the inverse image of the test subscheme
is smooth by the same argument. It is finite locally free over $V_*$ because
the grading coordinates are already invertible downstairs near
$\widetilde V_*$. On these charts taking degree
zero of a graded free module with homogeneous basis
gives a free module of the same rank, by multiplying
each basis element by a homogeneous unit of the
opposite degree. Choose a nonempty connected component $V'$ of this inverse
image. It is integral
by smoothness, and contained in a unique ambient
component, whose quotient we denote by $Y_1$.
We have
\begin{equation}\label{eq:finitegraph}
            \nu:V'\longrightarrow V_*
              \quad\text{finite locally free of constant rank }e_V>0 .
\end{equation}
Indeed $V'$ is an open and closed summand and
$V_*$ is connected; in particular $\nu$ is
surjective. We fix this $V'$ even if there are
several such components.

For any closed point
$z$ of $V_*$ the pullback of $\OO_z$ has total
length $e_V$ on $V'$. Indeed the fibre algebra
has $k$-dimension $e_V$, and a composition series
has $1$-dimensional factors since $k=\bar k$. This also computes the Euler characteristic
since a finite scheme over $k$ is affine. Thus it
is immaterial whether the fibre is reduced or the
characteristic divides $e_V$.

\section{The incidence and the marked restriction}\label{sec:incidencerow}

\sectionopening{In this section, we carry the class of
Proposition~\ref{prop:markedrow} to a projective family and compute its
restriction on the special fibre.}

The same class will yield a relation among twists and a nonzero scalar
multiplying the point coefficient of Proposition~\ref{prop:markedrow}.
Write $X=\mathscr X$ and $Z_X=X_{\rm cov}$ for
the original projective scheme and the full selected
locus. In this section and the following ones the
letter $P$ denotes the incidence scheme. We write
$P_{\rm lab}$ for the line called $P$ in
Theorem~\ref{th:coloursymbol}.

\subsection{The projective bundle}\label{sub:generic71-1}

\sectionopening{In this subsection, we construct the incidence scheme from
the forms of Section~\ref{sec:freecover} and verify regularity of the
parameter sequence along its zero set.}

Take a finite list of forms of degree $j\omega$ as
in Section~\ref{sec:freecover}, generating on $Z_W$
and including $w_0,a_1,a_2$. Such a list exists by
quasi-compactness. Use their sections on $Y_1$ to
define a rational map to projective space, with
$w_0$ first. Take the reduced closure $Q_1$ of
its graph. It is integral projective, and the map
$Q_1\to Y_1$ is an isomorphism near the inverse
covered locus by generation there.

We use $V'$
also for the resulting closed scheme in $Q_1$.
The pullback $L$ of the hyperplane line from the
target has generating sections $S_0,\ldots,S_s$.
Near the covered locus it identifies with the line
of degree $j\omega$, with these sections given by
the list. In particular $S_0$ there is given by
$w_0$, which is nonzero since the chosen component
dominates $\Spec S$ before restriction and Laurent
descent. We have $s\ge1$ by the independent pair.

In the projective space of parameters $[u_0:\cdots:u_s]$
use the incidence
\begin{equation}\label{eq:incidencerow}
 \begin{aligned}
       P&=\left\{(x,[u])\in Q_1\times\mathbf P^s:
                           \sum_{i=0}^s S_i(x)u_i=0\right\},\\
       p_1&:P\to Q_1,\qquad \tau_P:P\to\mathbf P^s,\qquad
                          T=\tau_P^*\OO(1),\\
       P_0&=\{u_1=\cdots=u_s=0\}\subset P,\qquad
                         Z_*=V'\times[1:0:\cdots:0]\subset P_0 .
 \end{aligned}
\end{equation}
Let $Y_P$ be the entire inverse covered locus in $P$,
and $z_*$ the generic point of $Z_*$. The evaluation
map $\OO^{s+1}\to L$ on $Q_1$ is surjective and
its kernel $\mathcal E$ is locally free of rank $s$.
Thus $p_1$ is its bundle of lines, in particular
flat and surjective, so $P$ is integral
projective and smooth near $Y_P$.

\begin{lemma}\label{lem:parametersrow}
For any ordering of $u_1,\ldots,u_s$ and any choice of positive powers, each
initial segment of the resulting sequence is regular on $P$ at its common
zeros.
The fibre $P_0$ is smooth along $Z_*$. The structure
sheaf of $Z_*$ is perfect on $P_0$ and on $P$.
\end{lemma}
\begin{proof}
Work over an integral affine chart trivializing $L$.
At a common zero of an initial segment choose a chart $u_b\ne0$ with $b$
outside the segment. Dehomogenize and write $H$ for the incidence equation.
Modulo any subset of the variables in this segment the polynomial
$H$ remains nonzero, since the term of $S_0$ survives
as a constant when $b=0$, or with variable $u_0/u_b$
otherwise.

The restriction of $S_0$ to a nonempty
affine chart is nonzero by integrality of $Q_1$.
To check a new variable $x$ after quotient by powers
of earlier variables, let $A$ be the ambient polynomial
ring with just those earlier powers killed. Then
$x$ is regular on $A$ and $H$ is regular on $A/(x)$.
For the latter, filter by total degree
in the truncated variables. The associated graded
pieces are free over the polynomial ring in the
remaining variables over the affine domain, and
the action is by the nonzero polynomial with all
truncated variables and $x$ set to zero. If
$xa=Hb$ in $A$, reduction modulo $x$ gives $b=xc$,
so $a=Hc$ by cancellation. This proves regularity
of $x$, hence also of its powers, on $A/(H)$.

The zero fibre is $\{S_0=0\}\subset Q_1$, smooth
along $V'$ by Proposition~\ref{prop:freecover}
and Laurent descent. In each of the two smooth
ambient neighbourhoods the quotient to $Z_*$ has
regular source and target local rings. Its ideal
is generated locally by part of a regular system
of parameters, by
\cite[Lemmas 106.3 and 106.4, tags 00NQ and
00NR, pp.~253--254]{CA}. The Koszul resolutions
there and the zero sheaf off $Z_*$ give perfection.
\end{proof}

\subsection{Dominance with the parameters}\label{sub:generic71-2}

\sectionopening{In this subsection, we prove the dominance needed to compare
the generic fibre with $X_\kappa$ in Section~\ref{sec:coveredgraph}.}

Away from the special divisors there is a morphism to $X$ obtained by
forgetting the polynomial coordinates, the Laurent coordinates and the
parameter tori. Composing with $Q_1\to Y_1$ gives a morphism on the inverse
image of this open set in $Q_1$. Indeed the map before descent is
invariant and hence descends on each Laurent
chart by using the identity values of the Laurent
variables. It is dominant by the dominance of the
finite component and the description of this open set.

\begin{lemma}\label{lem:dominantrow}
The rational map $P\dashrightarrow X\times\mathbf P^s$
given by this projection and $\tau_P$ is dominant.
For $\kappa=k(t_1,\ldots,t_s)$, $t_i=u_i/u_0$, the
generic fibre $B$ of $\tau_P$ is integral projective
over $\kappa$ and has a dominant rational map to
$X_\kappa$. If $d_P=\dim P$, then
$\dim B=d_P-s$.
\end{lemma}
\begin{proof}
The field $k(X)$ embeds in $\operatorname{Frac}R$
by the Laurent chart away from the special divisors. The ratio of the
sections given by $a_1,a_2$ is transcendental over
$k(X)$. Indeed a polynomial relation, pulled back
to the fraction field of the graded component and
cleared of denominators, would be a nontrivial
polynomial relation over $R$ on $a_1,a_2$, by
dominance before taking the quotient.

If the asserted rational map were not dominant,
a nonzero homogeneous polynomial in the parameters
over $k(X)$ would vanish on the generic hyperplane
over $k(Q_1)$. Choose $b$ with $S_b\ne0$ and solve
there for $u_b$.

In $k^s$ choose $s$ independent
tuples of the other coordinates so that at each
tuple the original polynomial as a polynomial
in $u_b$ is nonzero. This is possible by avoiding
the zero locus of one nonzero coefficient and
successively the span of the previous tuples, since
a nonzero polynomial with coefficients in an
extension field of $k$ does not vanish on all of $k^s$
($k$ infinite, one-variable root bound).
The solved values would be algebraic over $k(X)$.
By the invertible linear system over $k$, all
ratios $S_i/S_b$ would then be algebraic over
$k(X)$, a contradiction.

The assertions about $B$ follow by localization,
base change of a projective embedding, and
transcendence degree as in
\cite[Lemma 116.1, tag 00P0, p.~276]{CA}.
In particular the local rings of $B$ are those
of $P$ at the corresponding points over the
generic parameter. We use integrality over
$\kappa$ without assuming geometric integrality
over this imperfect field.
\end{proof}

\subsection{Pullback of the coefficient class and its twists}\label{sub:generic71-3}

\sectionopening{In this subsection, we check that the pullback of the class
in~\eqref{eq:markedclass} respects the coefficient relations and satisfies a
polynomial identity under tensoring by $T$.}

We use the ungraded presentation with coefficients of
Section~\ref{sec:sim} on $P$, with anchors in $Y_P$.
For such an anchor $a$ write $q(a)$ for its
contracted homogeneous prime on $W$. Namely,
pass to $Y_1$ and take the homogeneous prime in
the Laurent chart lying over the ordinary prime,
then contract to $S$. In a ring $B[\widehat D]$
that prime is the extension of the prime
of $B$. The definition agrees on overlaps by
localization in the Laurent coordinates. Comparable
anchors have comparable contractions, since a
chart around the specialization contains its
generalization. Use the moves
\[
                    m_P(a,b)=m_W(q(a),q(b)).
\]
Here $m_W$ denotes the moves used on $W$ in
Section~\ref{sec:cut}. Use the same rule on
$Q_1$ before the projective bundle pullback.

Let $\mathscr B$ be the following operation on
symbols with coefficients on $W$. Pull the graded module
to the chosen finite component on $W'$, descend
in its Laurent charts, pass through the graph
isomorphism near the covered locus and pull back
by $p_1$. A symbol at $x$ with coefficient $v$
uses, at each anchor $a$ in its pulled support,
the coefficient
\begin{equation}\label{eq:contractlabel}
                             m_W(x,q(a))^{-1}v .
\end{equation}
This uses a left action of $\Gamma$.

To justify the definition: the original module is
supported on the covered locus and the finite component
is flat over a neighbourhood of that locus as proved
in Section~\ref{sec:freecover}. Outside the inverse
covered locus the corresponding sheaves are zero.
Laurent descent is exact by the degree zero description
and extension back by the Laurent variables. Through
the graph isomorphism we can extend by zero to
$Q_1$, since the support is closed in the whole
scheme. Indeed the
inverse image of the closed covered locus lies
in the isomorphism open. The remaining
pullback is flat.

A coherent sheaf supported in a union of finitely
many reduced closed integral subsets admits a
filtration by sheaves killed by their individual
ideals. Some power of the product of the ideals
kills it by noetherianity and a finite affine cover,
and one multiplies successively by the factors.
When two filtrations are used, take their refinements
by intersections as in Section~\ref{sec:sim}.
On a common subquotient killed by both indicated
ideals refine further over the components of the
intersection. At the corresponding generic points
the two coefficients agree after transport because
\[
       m_P(a,b)m_W(x,q(b))^{-1}=m_W(x,q(a))^{-1}
                         \qquad(a\le b).
\]

Here each component on which we start is in
the inverse image of the closure of $x$. Hence the
class is independent of filtration, and splicing
filtrations of a subsheaf and quotient proves
additivity. The same formula proves compatibility
with~\eqref{eq:symmove}. Hence $\mathscr B$
is defined on classes with coefficients and commutes with homomorphisms of
the coefficient module.

\begin{prop}\label{prop:twistrow}
Let $\zeta=\mathscr B\phi$ with $\phi$ as in
Proposition~\ref{prop:markedrow}. Write $T$ also
for tensoring by the line in~\eqref{eq:incidencerow}.
Then
\begin{equation}\label{eq:twistrow}
                         (1-T)^s\zeta=0 .
\end{equation}
\end{prop}
\begin{proof}
Let $\xi$ be the class on $Q_1$ before the last
pullback. On this support the twist by $j\omega$
descends to tensor by $L$. Hence $L\xi=\xi$ by
\eqref{eq:markedclass}. For $E_i$ the operation
of tensoring by $\bigwedge^i\mathcal E$, the
locally split sequence with quotient line $L$
gives
\[
           E_0=1,\qquad E_i+L E_{i-1}=\binom{s+1}{i}
                             \quad(1\le i\le s).
\]
Indeed the quotient of the exterior power of the
trivial bundle by that of the kernel has just one
factor from the quotient line. All these sequences
stay exact on tensoring by a coherent sheaf.
Induction gives $E_i\xi=\binom si\xi$.

On $P$ the inclusion of the tautological line
$T^{-1}$ in $p_1^*\mathcal E$ gives a nowhere
vanishing section of $p_1^*\mathcal E\otimes T$.
Exterior multiplication by it gives an exact
complex even after tensor by a pulled sheaf,
since locally contraction by a dual vector taking
value $1$ is a homotopy. For an anchor on $Q_1$
the preimage of its reduced closure is an integral
projective bundle, so we can use one anchor on
this whole complex with the same coefficient. Its
alternating relation gives
\[
                        \sum_{i=0}^s(-T)^i p_1^*(E_i\xi)=0 .
\]
Substitution gives~\eqref{eq:twistrow}.
\end{proof}

\subsection{The marked Euler functional}\label{sub:generic71-4}

\sectionopening{In this subsection, we use the finite map
in~\eqref{eq:finitegraph} to compute the multiplicity of the point class in
the Euler characteristic.}

For every anchor $a$ of $Y_P$ whose closure meets
$Z_*$, $q(a)$ lies outside the special divisors by generalization
from that intersection. Denote its image on $X$
by $x_a$ and put
\[
                      \epsilon(a)=\gamma_{c_*}(x_a)^{-1}.
\]
For $a\le b$ with the latter closure meeting $Z_*$
we have
\begin{equation}\label{eq:markedread}
                 \epsilon(a)m_P(a,b)=\epsilon(b)
\end{equation}
by~\eqref{eq:framecomp}. Thus for $i_*:Z_*\to P$
the rule
\[
              [a,\mathcal F,v]\longmapsto
          [L i_*^*\mathcal F]\otimes\epsilon(a)v
\]
defines a map $\mathscr D_P$ to
$G_0(Z_*)_\C\otimes\mathcal H$, using $0$ on
disjoint support. As in~\eqref{eq:detclass}
we take the alternating Tor class. It is bounded
by Lemma~\ref{lem:parametersrow}, additive by the
long exact Tor sequence and compatible with the
moves by~\eqref{eq:markedread}.

\begin{prop}\label{prop:incidencemark}
Under $Z_*\simeq V'$ the same class as in
\eqref{eq:twistrow} satisfies
\begin{equation}\label{eq:incidencemark}
 \begin{aligned}
              \mathscr D_P\zeta
                 &=[\nu^*\OO_{\rm pt}]\otimes
                                    (-1)^{m+1}r_0 b_0[q_*],\\
        (\chi(Z_*,-)\otimes1)\mathscr D_P\zeta
                 &=e_V(-1)^{m+1}r_0 b_0[q_*].
 \end{aligned}
\end{equation}
\end{prop}
\begin{proof}
Work first on a single symbol at $x$ of $W$
whose closure meets the graph.

After passing
to the finite component and through the projective
bundle map, its coefficient at a contributing factor
is~\eqref{eq:contractlabel}. Left multiplication
by $\epsilon(a)$ therefore gives exactly the
value at $x$ in~\eqref{eq:detclass}, by applying
the identity for the target trivialization to $x\le q(a)$.
Consequently all these factors may be added before
taking the alternating restriction, with the same
coefficient after transport. For disjoint support both sides
are $0$.

On ordinary sheaves, resolve locally on the smooth
Laurent quotient near the original graph by finite
free modules, as in~\eqref{eq:detclass}. Pullback
to the chosen component is flat there, since in
these charts the finite graded free algebra descends
to a finite free algebra and the component is an
open and closed summand locally above the graph.
The graph construction of $Q_1$ is an isomorphism
there and $p_1$ is flat, so the pulled
complex resolves the sheaf entering the restriction.
On $Z_*$ the composite back to the original ordinary
scheme factors as $\nu$ followed by the original
graph inclusion.

Since $\nu$ is flat, the resulting
homology sheaves are the pullbacks of the original
Tor sheaves. These identifications are canonical by
the comparison of free resolutions, hence
glue. This proves
$\mathscr D_P\mathscr B=\nu^*\mathscr D$ on the
group with coefficients. Use~\eqref{eq:markedclass} and the
fibre length computation following~\eqref{eq:finitegraph}.
\end{proof}

This calculation is on the special fibre and
precedes any division by denominators
of formal sections; the product identities
transported to the graph below are cleared
of denominators before transport.

\section{The full covered locus on the graph}\label{sec:coveredgraph}\label{sub:generic72-1}

\sectionopening{In this section, we compare the inverse images of the two
closed loci under the projections of the graph of
Lemma~\ref{lem:dominantrow}, including the fibres over the special divisors.}

We work both over the ground field and over the generic point of the
parameter space. For $M=P$ over $k$ or $M=B$ over $\kappa$
write $X_M=X$ or $X_\kappa$, respectively, and
write $Z_M$ for the corresponding inverse image of
$Z_X$ on $X_M$. Write $Y_M$ for the
inverse image on $M$ of $Y_P$, including the
parts over the special divisors. The moves on
base changes are pulled back on scheme points.
Take the reduced closure of the graph of the
rational projection of Lemma~\ref{lem:dominantrow},
\begin{equation}\label{eq:rationalgraph}
                     M\xleftarrow{\ \pi\ } G_M
                           \xrightarrow{\ f_X\ } X_M .
\end{equation}

Both maps are projective dominant with integral
source and target, and $\pi$ is birational, since
away from the special divisors the graph is that of a morphism
to a separated scheme. For $B$ the graph is
obtained from the first graph by localization
in the parameter variables, since the localized
graph is integral with the localized open dense.

\begin{prop}\label{prop:boundarygraph}
One has equality of closed sets
\begin{equation}\label{eq:boundarygraph}
                  \pi^{-1}(Y_M)=f_X^{-1}(Z_M).
\end{equation}
More precisely over a divisor with index $c$,
the image on $X$ belongs to $C_c$. In particular
$Y_B$ is nonempty.
\end{prop}
\begin{proof}
Away from the special divisors this is the definition of the
covered locus. Fix a site $c$ on side $i$ and
recall the construction in Section~\ref{sec:ring}.
On $X$ we have the distinguishing form $\sigma_c$
of degree $b_i'\ell_i$ and forms $F_\alpha$ of
degree $b\ell_i$, $b\mid b_i'$. In
$U_c=\{\sigma_c\ne0\}$ the functions
$F_\alpha^{b_i'/b}/\sigma_c$ cut out $C_c$
set-theoretically.

Write $\underline A$ for the lower lift of a
form $A$ in the semiample algebra. These lifts
are multiplicative by~\eqref{eq:allow}. The lower
lift of $F_\alpha$ is divisible by $s_c$ in $R$:
its lower weight is zero on every site of
this side and the third list following
\eqref{eq:allow} includes its lift with same-side
weights $n_0 q_i>0$, leaving all others at their
lower weights. Multiplying by the corresponding
positive powers of the parameters gives precisely
the lower lift. The lower lift of $\sigma_c$ is
nonzero everywhere on the indicated divisor
in $U$, by construction of its chart.

Take $A$ in a generating list of sections of
$\mathcal L_i^{b_i'}$ and also take
$A=F_\alpha^{b_i'/b}$. For a point on the graph
with images $y$ on $P$ and $x$ on $X$ one has
\begin{equation}\label{eq:boundarylift}
             \underline A(y)\,\sigma_c(x)
                  =\underline{\sigma_c}(y)\, A(x).
\end{equation}
This is an identity of sections, since the two lower
lifts have the same degree and descend to sections of
the same line in the Laurent charts of the component
of Section~\ref{sec:freecover}. Pull this line back
through $Q_1$ and $P$. The relation holds on the
dense open part of the graph because the parameters in the
two lifts contribute the same factor, hence
everywhere by integrality, and
on the localized graph.

At $y$ over the divisor choose $A$ with $A(x)\ne0$;
then the identity gives $\sigma_c(x)\ne0$. Taking the
powers of the $F_\alpha$ next and using divisibility
gives $F_\alpha(x)=0$ for every $\alpha$, thus
$x\in C_c$ by the description of $U_c$. The entire
divisor is covered, and $C_c\subset Z_X$. This
proves~\eqref{eq:boundarygraph} on the boundary
in both directions. Being proper dominant, $f_X$
is surjective. The locus $Z_X$ contains the
constant paths, so $Z_B$ and hence $Y_B$ are
nonempty. The marked subvariety $Z_*$ itself lies
in the special parameter fibre.
\end{proof}

\proofstep{The sheets at the boundary}
We extend the identification of the
sheets of Section~\ref{sec:sheets} across the special divisors and to the
formal completions.

We use sheets in the convention of
Section~\ref{sec:sheets}. Their names are multiplied
on the right by the moves along specialization,
and translations act on the left. Write $Z_a$ for
the finite family of closed pieces on $Z_X$ and
$s_a(x)$ for the name on $Z_a$ in the proof of
Proposition~\ref{prop:frames}. Include the cores.
On overlaps $s_a=\delta_{ab}s_b$, and around a
closed walk of at most four overlaps the product
of transitions is $1$. These assertions apply
to the selected lifts used in Theorem~\ref{th:realized}.

\begin{lemma}\label{lem:graphnames}
The system of sheets on $Y_M$ is locally trivial on open sets. For $y\le
y_1,y_2$ in $Y_M$ the element
\[
                       m_M(y,y_1)^{-1}m_M(y,y_2)
\]
is independent of the common generalization $y$.
On the common closed set of~\eqref{eq:boundarygraph}
the two induced systems of sheets are identified
equivariantly. This identification works on the
formal completions as well.
\end{lemma}
\begin{proof}
Consider first $M=P$. At a divisor of index $c$
remove the other divisors and the closures of
the inverse images away from the special divisors of all pieces
$Z_a$ disjoint from $C_c$. These closures miss
the divisor: on $G_P$ the inverse image
of $Z_a$ is closed, and its image on $P$ is closed
by properness. It contains the indicated preimage on the open set and misses the divisor by
Proposition~\ref{prop:boundarygraph}.

Choose the section with value $1$ on this divisor. At a point of the
remaining open set outside the divisors lying over $x\in Z_a$, choose the
value
$\delta_{ca}s_a(x)$. The latter is independent of
the piece by the triangle identity through $c$.
For $x$ specializing to the core it equals
$\gamma_c(x)^{-1}$ by Proposition~\ref{prop:frames}.
Any specialization from outside the divisors to the
divisor gives such a specialization to the core
on $X$.

Indeed the closure on $G_P$ of the point
of the graph above the open set maps by $\pi$ onto the
closure of the point on $P$, by properness,
and we just proved the boundary assertion for
$f_X$.
The move to the divisor is $\gamma_c(x)$, and
within the divisor it is $1$. Thus the choices
transport by the indicated moves. Away from
the divisors use the local trivializations on $Z_X$. This proves local triviality.

For the assertion on two endpoints, when both
lie outside the divisors, use Proposition~\ref{prop:frames}.
If the common generalization belongs to a divisor
then both endpoints belong to that same divisor
and the result is $1$. For a common generalization outside the divisors over
$x\in Z_a$ and two endpoints
on divisors $c,d$, the result is
$\delta_{ca}\delta_{ad}$, independent of $a$ by
the four-overlap identity and equal to $1$ for
$c=d$. If the first endpoint lies outside the divisors over
$x_1\in Z_b$ and the second on the divisor $c$,
the result is
\[
                        s_b(x_1)^{-1}\delta_{ba}\delta_{ac}.
\]
Indeed $x_1\in Z_a$ and
$m_X(x,x_1)=s_a(x)^{-1}s_a(x_1)$. Independence
again follows by a walk of four overlaps, and
the reverse ordering uses the inverse. These
checks pass to $B$ by contraction.

For a graph point with images $y,x$ in $P,X$
on the common support, put
\[
       d(y,x)=
         \begin{cases}
            1&\text{away from the special divisors},\\
            \gamma_c(x)^{-1}&\text{over the divisor of index }c .
         \end{cases}
\]
The second case is defined since $x\in C_c$.
For specializations on the graph one has
\begin{equation}\label{eq:graphname}
         m_P(y,y')d(y',x')=d(y,x)m_X(x,x') .
\end{equation}
Away from the special divisors this is the definition of the
moves. For a specialization to or within a
divisor it follows from~\eqref{eq:framecomp}
and the two rules for divisor moves. For example
in the first of those cases the left side is
$\gamma_c(x)\gamma_c(x')^{-1}$. Thus right
multiplication by $d(y,x)$ identifies the systems
and commutes with all left translations.

In the local trivializations the resulting change is constant
under specialization by~\eqref{eq:graphname}, hence
locally constant by the finite component argument in
Section~\ref{sec:sheets}. The same holds on the
localized graph by projection of the points.
Nilpotent thickenings have the same topology. Also
the powers of the two pulled ideals define cofinal
systems on $G_M$, since they have the same radical
by~\eqref{eq:boundarygraph}. Explicitly, on a finite
affine cover raise each of finitely many ideal
generators to a power lying in the other ideal, and
use a power exceeding the sum of the exponents
on each chart. This proves the last assertion.
\end{proof}

\section{Algebraizing the ordinary sections}\label{sec:scalargraph}\label{part:generic11}

\sectionopening{In this section, we use the graph of
Section~\ref{sec:coveredgraph} to identify formal sections of torsion-free
sheaves with germs and obtain finite orders of detection.}

Keep the notation of~\eqref{eq:rationalgraph}.
We first treat a coherent sheaf with ordinary
scalar coefficients; this is later applied
to the entries of certain presentations and
uses no positivity of the Euler functional.

For a closed locus $D$ in a projective scheme $V$
and a coherent sheaf $F$ write
\[
     \widehat\Gamma_D(V,F)=
             \varprojlim_n\Gamma(V,F/\mathcal I_D^n F),
            \qquad
     \Gamma_{(D)}(V,F)=\varinjlim_{O\supset D}\Gamma(O,F),
\]
where the second limit is over open neighbourhoods.
Both constructions are unchanged by replacing
$\mathcal I_D$ by a coherent ideal with the same
radical, by the cofinality argument in
Lemma~\ref{lem:graphnames}.

\begin{theorem}[compare \cite{HM68}, \cite{Har70}]\label{th:scalargraph}
For $(V,D)$ equal to $(X_M,Z_M)$ or $(M,Y_M)$
in either of the two cases $M=P,B$, and every
coherent torsion-free $F$, restriction gives an
isomorphism of finite-dimensional vector spaces
over the corresponding field
\begin{equation}\label{eq:scalargraph}
          \Gamma_{(D)}(V,F)
                    \xrightarrow{\ \sim\ }
                              \widehat\Gamma_D(V,F).
\end{equation}
Given a very ample line $H$ and $y\in D$ there
is a section $a$ of $H^l$ for some $l>0$, with
$a(y)\ne0$, such that
\begin{equation}\label{eq:scalargden}
             a\,\widehat\Gamma_D(V,F)\subset
                   \operatorname{im}\Gamma(V,F\otimes H^l)
\end{equation}
under formal restriction.

For any specified finite
list of sheaves one can take the same $a$.
\end{theorem}
\begin{proof}
All schemes $V$ here are integral projective and
$D\ne\varnothing$, by Proposition~\ref{prop:boundarygraph}
and the constant paths. Hence the displayed map is
injective for any torsion-free coherent $F$:
if a representative has zero formal restriction,
at each point of $D$ its germ belongs to every
power of the maximal ideal times the local module
and hence is zero. Here we use exactness and faithful
flatness of completion for finite modules over a
Noetherian local ring, by
\cite[Lemmas 97.1 and 97.3, tags 00MA and 00MC,
pp.~226--227]{CA}. Vanishing on a nonempty open
suffices by torsion-freeness.

\emph{From high twists to torsion-free sheaves.}
Suppose finite dimensionality and extension hold
for $H_0^l$, $l\gg0$, for some very ample line $H_0$. There is a
surjection from a sum of sufficiently negative
powers of $H_0$ onto the dual $F^\vee$. Indeed use
the projective embedding, apply
\cite[Lemma 14.1(1), tag 01YS, p.~35]{COH} to
the closed pushforward and restrict the surjection.
To make any source twist more negative use a
generating list of sections of a positive power.
Dualizing and using $F\subset F^{\vee\vee}$ gives
an embedding of $F$ into a sum $E$ of the powers
already handled. The evaluation map is injective
since it is generically an isomorphism and $F$
is torsion-free.

Completion of this short exact sequence with cokernel
$C$ is exact, by Lemma 97.1 just cited on affine
opens. Hence the formal sections of $F$ inject into
those of $E$ and are finite-dimensional. Extend
the image of a given formal section to one open
neighbourhood. Its image in $C$ vanishes formally
and therefore in every stalk along $D$ by local
faithful flatness. Remove the support of that
image to get an extension in $F$. Its formal
restriction is the original section by injectivity
into the formal sections of $E$.

\emph{The original model.}
Use $H_0=\mathcal L_{\eta^X}$ chosen very ample
on $X$. The assertions for its high powers on
$(X,Z_X)$ are Proposition~\ref{prop:formalcount}
and Theorem~\ref{th:formallift}. They concern the
whole selected locus of this model.

\emph{Passage to $\kappa$.} At each order the
space of sections is finite-dimensional by
\cite[Lemma 14.1(3), tag 01YS, p.~35]{COH}
on a projective embedding. It commutes with the
field extension by the kernel computation for
sections using a finite affine cover with affine
intersections and flatness of $\kappa/k$.
For such a sequence of finite-dimensional spaces
the images from higher orders at a fixed order
stabilize. The transition between consecutive
stable images is surjective, by computing both
images with the same sufficiently high order.

Thus the stable images are also the images from
the inverse limit, by successive lifting. Their dimensions are bounded by the finite
dimension of that limit, hence eventually
constant, so the stable images eventually
map isomorphically to each other. They commute
with the field extension by their finite-stage
description. This proves that formation of the
whole formal space commutes with extension in
this case. A basis extending on neighbourhoods
over $k$ gives extensions of the resulting basis
over $\kappa$. Applying the first step proves
\eqref{eq:scalargraph} on both $X_M$.

\emph{Formal functions on the graph.}
For a proper map $g:V_1\to V_2$ of Noetherian
schemes and coherent $F_1$ we use
\begin{equation}\label{eq:gformal}
 \widehat\Gamma_{D_2}(V_2,g_*F_1)
      \simeq
 \widehat\Gamma_{g^{-1}D_2}(V_1,F_1)
\end{equation}
for closed $D_2\subset V_2$. The direct image
is coherent by
\cite[Proposition 19.1, tag 02O5, p.~49]{COH}.
On affine opens of $V_2$ the isomorphism is
\cite[Theorem 20.5, tag 02OC, pp.~54--55]{COH}
in degree zero for the defining ideal. The
canonical maps commute with restriction to smaller
affine opens. They identify the sheaves on the
underlying closed set and therefore global sections.

\emph{Continuity at finite orders.} On an affine base with ideal $I$, write
$H=\Gamma(V_1,F_1)$, restricting $V_1$ to that
inverse open. There is a constant $c$ such that
\begin{equation}\label{eq:formalcontrol}
               I^n H\ \subset\
               \Gamma(V_1,I^n F_1)\ \subset\
                     I^{n-c}H\qquad(n\ge c).
\end{equation}
Indeed by \cite[Lemma 20.1, tag 02O8, p.~52]{COH}
in degree zero the graded module of the middle
spaces is finite over the Rees algebra.

Take $c$
bounding degrees of homogeneous generators. The
inclusions give the corresponding assertion on
the inverse limit. An element zero to order $n$
on the right of~\eqref{eq:gformal} has a
representative modulo $I^nH$ in the middle
space of~\eqref{eq:formalcontrol}, by the kernel
of ordinary restriction. Hence it is zero to
order $n-c$ on the left. The forward map at
order $n$ uses only order $n$ on the left.
The constants may be maximized over a finite
affine cover for fixed sheaf and ideals.

For a line $L'$ on $M$ the direct image
$(f_X)_*\pi^*L'$ is torsion-free on $X_M$.
A nonzero function on a nonempty affine open
pulls to a nonzero function on the inverse open
by dominance and hence acts injectively on this
line by integrality. Apply~\eqref{eq:gformal} to
$f_X$ and use~\eqref{eq:boundarygraph}. This gives
finite-dimensionality and neighbourhood extension
for $\pi^*L'$ along $\pi^{-1}Y_M$ from the result
on $X_M$.

On an open neighbourhood of $Y_M$ the local rings
of $M$ are regular, by smoothness near $Y_P$
and the localization description for $B$.
There $\pi_*\OO_{G_M}=\OO_M$. Indeed on a normal
affine the sections upstairs give a finite algebra
by properness and coherence, inside the common
function field by integrality and birationality.
Hence it is the original ring, since
regular local rings are integrally closed,
by \cite[Lemma 125.2, tag 0AG0, p.~380]{MA}.

Trivializing $L'$ gives the same direct image
calculation for its pullback. Thus~\eqref{eq:gformal}
for $\pi$ identifies the formal spaces in question.
Given an extension near $\pi^{-1}Y_M$, remove the
proper image of the closed complement of its
domain and shrink to the preceding neighbourhood.
The direct image equality now gives an extension
on $M$. By the first step we obtain~\eqref{eq:scalargraph}
for all coherent torsion-free $F$ on $M$.

\emph{A common multiplier.}
For a finite list take extending bases on one open
$O$ containing $D$. Choose a positive-power section
$b$ of $H$ not vanishing at $y$ with
$\{b\ne0\}\subset O$, by a homogeneous equation
of the complement in the projective embedding.
For $O=V$ any coordinate with $b(y)\ne0$
works. In a finite affine trivializing cover
the sections over $\{b\ne0\}$ are in the localized
modules. A common power of $b$ clears all the
denominators, and the results agree on overlaps
by torsion-freeness and integrality. This gives
global sections after the common multiplication,
with the asserted formal restrictions since
they agree with the products on $O$ by the
same argument. This proves~\eqref{eq:scalargden}.
\end{proof}

\begin{cor}\label{cor:scalarjets}
Under Theorem~\ref{th:scalargraph}, any finite list
of spaces in~\eqref{eq:scalargraph} is detected by
one finite order along $D$, and also by a finite
list of jets at closed points of $D$. If $d:F_1\to F_2$
is a map of vector bundles, then
\begin{equation}\label{eq:scalarkernel}
        \ker\big(\widehat\Gamma_D(V,F_1)\to
                  \widehat\Gamma_D(V,F_2)\big)
               =\widehat\Gamma_D(V,\ker d)
               =\Gamma_{(D)}(V,\ker d)
\end{equation}
under the natural maps, with the same detection
for this space.
\end{cor}
\begin{proof}
Kernels of restriction to the successive orders
decrease in a finite-dimensional space and have
zero intersection.

For the second assertion take
jets modulo powers of maximal ideals at closed
points of $D$. A formal section killed by every
such jet vanishes at each finite order. Indeed
the germ at each such point of its section of the
finite quotient is zero by separation in the
maximal-ideal topology. A nonzero section at a
finite order would have a nonzero germ at a closed
point of its support. Now intersect the kernels of
the jet tests in the finite-dimensional space.
A finite subcollection suffices, by
decreasing the dimension while the intersection
is nonzero. These arguments work on direct sums.
Finally $\ker d$ is torsion-free. Use exactness
of completion on coherent sheaves, left exactness
of global sections and Theorem~\ref{th:scalargraph}.
\end{proof}

In fact any one closed point $x$ of $D$ suffices
for each finite list of torsion-free sheaves,
using a sufficiently high order. If all jets at
$x$ vanish on a neighbourhood section, the section
vanishes near $x$ and hence by integrality and
torsion-freeness on its whole domain. Use
\eqref{eq:scalargraph} and the same descending
kernel argument. We allow the residue field of
$x$ to be larger than the base field.

\emph{Spreading maps from $B$ to $P$.} For coherent
sheaves $F_1,F_2$ on $P$, every finite list in
$\Hom_B(F_1|_B,F_2|_B)$ after multiplication by
one nonzero parameter polynomial is contained in
\begin{equation}\label{eq:spreadmap}
 \bigcup_{l\ge0}
 \left\{\left.\frac{f}{u_0^l}\right|_B:
           f\in\Hom_P(F_1,F_2\otimes T^l)\right\}.
\end{equation}
On $\{u_0\ne0\}$ use a finite affine cover with
affine intersections. Localization at the nonzero
parameter polynomials commutes with the Hom modules
on these charts by finite presentation, and with
the equalizer by flatness.

After clearing parameters
this gives maps on $\{u_0\ne0\}$. They extend after
multiplication by powers of $u_0$ with the corresponding
twists by lifting from localizations of the coherent
Hom sheaves on a finite affine cover, then killing
the finitely many differences on overlaps by a
further power. For equations use the same argument
on the differences of the two sides, first in the
parameter localization and then on the remaining
charts. Homogenizing the clearing polynomials gives
denominators in the parameters, which need only
be invertible on $B$.

\section{Uniform detection for ordinary systems}\label{sec:uniformjets}

\sectionopening{In this section, we use the formal comparison of
Theorem~\ref{th:scalargraph} to recover germs from jets of bounded order.}

Let $(V,D)$ be as in Theorem~\ref{th:scalargraph}. Write twists by the very
ample line bundle $H$ additively. The jet order will be independent of
the ranks of the free sheaves in the factorizations. Morphisms are of
sheaves, with no equivariance for any additional algebra
acting on the coefficients.

\subsection{Factoring scalar multiplications}\label{sub:generic74-1}

\sectionopening{In this subsection, we deduce the uniform order in
Theorem~\ref{th:uniformfactors} from local factorizations of scalar
multiplication.}

Let $F$ be quasi-coherent on $V$ or on a neighbourhood
of $D$. Suppose given finitely many sections
$c_l\in H^0(V,H^{a_l})$ whose nonvanishing opens
cover $D$, and maps on a neighbourhood of $D$ with
\begin{equation}\label{eq:uniformfactors}
 \begin{gathered}
          E_l=\OO_V(-d_l)^{(I_l)},\qquad
          F\xrightarrow{b_l} E_l(a_l)
                   \xrightarrow{w_l(a_l)} F(a_l),\\
                  w_l(a_l)b_l=c_l\,1_F .
 \end{gathered}
\end{equation}
The sets $I_l$ indexing the direct sums are arbitrary.
Use any finite set of twists $t$ to test. We seek
bounds depending on $V,D,H$, a chosen closed point
$x$ of $D$, the lists of twist integers in
\eqref{eq:uniformfactors} and the tests, independent
of the index sets, maps and $F$. Put
\[
     D[n]=V(\mathcal I_D^n),\qquad
     J_x[n]=\Spec(\OO_{V,x}/\mathfrak m_x^n)\subset D[n].
\]
A neighbourhood section is taken as a germ along
the \emph{whole} of $D$ as in~\eqref{eq:scalargraph}.

\begin{theorem}\label{th:uniformfactors}
In this situation the neighbourhood sections of
each $F(t)$ map isomorphically to the formal
sections along $D$. They inject into the sections
over $J_x[r]$ for a common $r$. For each prescribed
$n$ there is a common $N\ge n$ such that
\begin{equation}\label{eq:uniformimage}
 \begin{aligned}
    &\operatorname{im}\big(\Gamma(D[N],F(t)|_{D[N]})
                        \to\Gamma(D[n],F(t)|_{D[n]})\big)\\
    &\hspace{16mm}=\operatorname{im}\big(\Gamma_{(D)}(V,F(t))
                        \to\Gamma(D[n],F(t)|_{D[n]})\big).
 \end{aligned}
\end{equation}
In particular, for $n\ge r$ evaluating this image
on $J_x[n]$ gives the germ space faithfully.
\end{theorem}
\begin{proof}
For the middle terms the scalar result applies
to every coordinate.

At finite order a section of
a direct sum has finitely many nonzero
coordinates, since this holds on each member of
a finite affine cover.
The same argument applies on any open neighbourhood
since $V$ is Noetherian. A formal section also
has this property as a compatible family, since
each of its coordinates is determined by a single
jet order common to the scalar line, by
Corollary~\ref{cor:scalarjets}. Hence for the middle
terms formal sections are the direct
sums of the scalar germ spaces.

For any finite list of twists $u$ take one
detecting order at $x$ for all the lines of
degrees $u+a_l-d_l$. If a germ or formal section
of $F(u)$ vanishes on this jet, its images by
all $b_l$ vanish by that choice. Hence the products
with all $c_l$ vanish, and the
opens $\{c_l\ne0\}$ cover $D$. This proves detection,
and injectivity from germs to formal sections.

Given a formal section $v$ of $F(t)$, extend
each $b_l(v)$ to a neighbourhood section in the
middle term, using the direct sum assertion.
Applying $w_l$ with the appropriate twist gives
germs $v_l$ in $F(t+a_l)$ restricting formally
to $c_l v$. The equalities
\[
                           c_i v_l=c_l v_i
\]
hold as germs by the injectivity just proved on
the twists $t+a_i+a_l$. Choose a neighbourhood
on which all these finitely many identities hold.
Dividing $v_l$ by $c_l$ on the corresponding opens
and gluing gives an extension of $v$.

For~\eqref{eq:uniformimage}, choose $n'\ge n$ and
$\ge$ the common detecting order for
$F(t+a_i+a_l)$ for all $t,i,l$. For the finitely
many scalar lines of degrees $t+a_l-d_l$, choose
$N\ge n'$ so that the images from $D[N]$ at
$D[n']$ have stabilized. These images are precisely
the germ images by the stable image argument in
Theorem~\ref{th:scalargraph}. The choice of $N$
works on arbitrary direct sums of these lines by
the finite support assertion at a fixed order.

Now take a section over $D[N]$. Apply the $b_l$
and choose neighbourhood lifts of their restrictions
to $D[n']$. The resulting $v_l$ as above restrict
to the required multiples of the original section
at $D[n']$. Hence all the cross products agree on
$J_x[n']$, hence as germs. The divided
sections glue to the desired germ agreeing at
$D[n']$, thus also at $D[n]$. The reverse inclusion
is restriction.
\end{proof}

\subsection{Equations and quotients}\label{sub:generic74-2}

\sectionopening{In this subsection, we apply Theorem~\ref{th:uniformfactors}
to kernels and to quotients with lifts of scalar multiplication on a
neighbourhood of $D$.}

Consider a map $f:F\to G$ with factorizations of
the form~\eqref{eq:uniformfactors} for both sheaves.
The germ kernel at a twist $t$ can be obtained by
imposing the equations on a single jet on the
finite-order images for the unknowns. Namely take
$n$ detecting both spaces and $N$ from
Theorem~\ref{th:uniformfactors} for $F(t)$. Inside
the image of
\[
          \Gamma(D[N],F(t)|_{D[N]})
                         \longrightarrow\Gamma(J_x[n],F(t)|_{J_x[n]})
\]
take the kernel of the induced map to
$\Gamma(J_x[n],G(t)|_{J_x[n]})$. Every vector
in this kernel is the restriction of a unique
germ and the equation on its germ holds by
detection for $G(t)$.

This also proves the analogous
image assertion using sections on $D[N]$ satisfying
the equation there. Indeed the unique germ
satisfies the equation on a neighbourhood and can
be restricted to $D[N]$. This compares
section kernels and needs no flatness
for restricting a kernel sheaf.

For quotients we use splittings after multiplication by sections. Let
$F'\xrightarrow{g} F\xrightarrow{q} G\to0$
be exact near $D$, and suppose that the germ
spaces of $F$ are computed as just described,
possibly as kernels. Suppose there are sections
$c_l$ as above and maps $r_l:G\to F(a_l)$ with
$q(a_l)r_l=c_l\,1_G$ on a neighbourhood.

Take a common jet detecting germs of $F(u+a_l)$
for all $l$, with $u=t$ and $u=t+a_i+a_j$
for all $i,j$. This jet detects germs of $G(u)$
as well: if a germ has zero jet then so does each
image by $r_l$, which hence vanishes as a germ, so
the products by the $c_l$ vanish
on the whole cover. This
works also for a kernel sheaf $F$, since a germ
vanishing on a jet has vanishing image on that
jet in the ambient sheaf, and the map into the
ambient germ space is injective.

If $F$ itself has factorizations~\eqref{eq:uniformfactors}
with scalars $c'_j$, one can even apply the theorem
to $G$. Compose $r_l$ with those factorizations,
twisted by $a_l$, and then with the appropriately
twisted $q$. The resulting scalars $c_l c'_j$
have nonvanishing loci covering $D$.

To compute germs
of $G(t)$ use unknown germs $v_l$ of $F(t+a_l)$
and the finite list of equations
\begin{equation}\label{eq:uniformquotient}
                        c_i q(v_l)=c_l q(v_i).
\end{equation}
The images $q(v_l)/c_l$ glue on their nonvanishing
opens to give a germ. Conversely every germ $v$
is so obtained using $r_l(v)$. Apply the preceding
finite-order comparisons to the unknowns and
impose~\eqref{eq:uniformquotient} on a common
detecting jet for $G(t+a_i+a_l)$. To recover the jet of $G(t)$, divide by any
$c_l$ nonvanishing at $x$. Taking this jet large
enough to detect $G(t)$ gives exactly the quotient
germ space. For a larger prescribed jet raise all
orders.

If $F$ is a kernel computed in an ambient jet, first recover the unique kernel germ from
the stable image, apply $q$ to that germ, and only then
restrict the result to the target jet. The ambient jet
need not contain the intrinsic jet of $F$. For instance
over $k[x,y]_{(x,y)}$ the kernel of the linear form $(a,b)\mapsto xa+yb$
is free on $(-y,x)^t$. Its inclusion reduces to $0$
at the closed point while its own fibre has dimension $1$.
A quotient map of sheaves by itself need not be a
surjection of germs of sections along the whole locus.

In an abelian category
with length, take a commuting square
\[
 \begin{array}{ccc}
       F&\xrightarrow{d}&G\\
       {\scriptstyle u}\downarrow&&\downarrow{\scriptstyle v}\\
       F'&\xrightarrow{d'}&G'
 \end{array}
\]
and let $h:\ker d\to\ker d'$ be the induced map.
Then
\begin{equation}\label{eq:kernelerror}
     \ell\ker h+\ell\operatorname{coker}h
      \le \ell\ker u+\ell\operatorname{coker}u+\ell\ker v .
\end{equation}

Indeed $\ker h\subseteq\ker u$, and the
image of $\operatorname{coker}h\to\operatorname{coker}u$
has length $\le\ell\operatorname{coker}u$. Its kernel is
\[
        (\ker d'\cap\operatorname{im}u)/u(\ker d)
                \simeq u^{-1}(\ker d')/(\ker d+\ker u) .
\]
The numerator on the right modulo $\ker d$ embeds
by $d$ into $\ker v$. This proves the inequality.

\begin{remark}
All these finite-order tests are stated for ordinary
sheaves and their actual maps. After changing the
coefficient category it suffices to construct new
ordinary factorizations with the same lists of
degrees. No invariance of an arbitrary ordinary
splitting under this change is implied. Also an
argument on the level of underlying vector spaces
does not give a comparison of ranks until the maps
or the indicated images are realized in the length
categories.
\end{remark}

\section{Uniform factorizations from cohomology}\label{sec:cohfactor}

\sectionopening{In this section, we derive the factorizations of
Section~\ref{sec:uniformjets} from vanishing for large positive and negative
twists.}

The intermediate free sheaves in Section~\ref{sec:uniformjets} may have
arbitrarily many generators. A finite projection gives free resolutions with
prescribed shifts. We then use the diagonal over $k$ and the socles of the
closed fibres of the projection to descend to the original scheme. The
residue extensions of $\kappa$ may be inseparable.

Use a very ample line $H$ on $B$ and write $F(t)$
for $F\otimes H^t$. Put $D=\dim B$ in this section.
Let $c_*\ge1$ be an integer, independent of the
quasi-coherent sheaves to be tested. Consider the
following conditions on such a sheaf,
\begin{equation}\label{eq:pairvanish}
 \begin{aligned}
          H^i(B,F(t))&=0 &&(i>0,\ t\ge c_*),\\
          H^i(B,F(-t))&=0 &&(i<D,\ t\ge c_*).
 \end{aligned}
\end{equation}

\begin{theorem}\label{th:cohfactor}
Given $c_*$ and a prescribed lower bound for the
$d_l$, there is a finite list of sections $c_l$
and degrees $a_l,d_l$ as in~\eqref{eq:uniformfactors}
covering $Y_B$, valid simultaneously for every
quasi-coherent $F$ satisfying~\eqref{eq:pairvanish}.
For each such $F$ one has the factorizations
\eqref{eq:uniformfactors} on all of $B$. In
particular $F$ is flat near $Y_B$.

If $G\to F$ is a surjection of quasi-coherent
sheaves whose kernel satisfies the first line
of~\eqref{eq:pairvanish}, the same $c_l$ may
be chosen to give maps $F\to G(a_l)$ lifting
$c_l\,1_F$.
\end{theorem}

The sections and twists
are chosen before $F$, the factorizations
after $F$. Thus for a family in which
the coefficient action changes, it suffices that
both bounds hold with the same constant in each
ordinary realization.

For $D=0$ the integral projective scheme $B$ is
the spectrum of a finite extension of $\kappa$.
Take a vector space basis over this extension,
use any trivialization of $H$, and lift basis
elements for the last assertion. Suppose henceforth
$D>0$.

\subsection{Projection with regular points over one direction}\label{sub:generic75-1}

\sectionopening{In this subsection, we choose the finite projection used in
Theorem~\ref{th:cohfactor} so that its fibre over a prescribed direction lies
in the regular locus.}

Fix a closed point $x\in Y_B$. Fix an open $O$ of
$B$ containing $Y_B$ obtained from a smooth open
of $P$ by localization in the parameters.
For some $m>0$ embed $B$ by $H^m$ with the point
ideal $\mathcal I_x(m)$ generated by sections.
For this last assertion apply
\cite[Lemma 14.1(1), tag 01YS, p.~35]{COH}
to the closed pushforward of $\mathcal I_x$
in the original embedding and twist the finitely
many source lines to nonnegative degrees.

Choose $D$ hyperplanes $z_1,\ldots,z_D$ through
$x$ with finite common zero scheme in $O$. At
each step require that the hyperplane contain
no remaining positive-dimensional irreducible
component, and no component of the remaining
intersection with $B\setminus O$, even if that
component is a point. These are finitely many
proper linear conditions to avoid, by generation
away from $x$, and $\kappa$ is infinite.
The positive-dimensional components drop in
dimension at every cut and the closed complement
starts in dimension $\le D-1$, proving the
claim. Choose $z_0$ nonvanishing on the finite
intersection in the same way.

Let $S$ in this section be the homogeneous coordinate
domain of this embedding and $A=\kappa[z_0,\ldots,z_D]$.
Then $S$ is finite over $A$: since its Proj is empty,
$S/(z_0,\ldots,z_D)$ vanishes in high degrees,
each coordinate being
nilpotent there by looking on its principal open.
Lifting a finite homogeneous spanning list modulo
these forms now gives generation over $A$ by
degree induction. Also
$\operatorname{trdeg}_\kappa\operatorname{Frac} S=D+1$
by adjoining the single Laurent coordinate $z_0$
on its nonvanishing open and using
\cite[Lemma 116.1, tag 00P0, p.~276]{CA}.
Finiteness implies algebraic independence of the
$D+1$ forms.

Thus $A$ is polynomial and we have
a finite projection (graded Noether normalization, compare \cite{Eis95})
\[
                       \pi_B:B\to\mathbf P^D_\kappa,
             \qquad \pi_B^*\OO(1)=H^m.
\]
Indeed after inverting any one of the $z_i$ the
finite homogeneous generators give degree zero
generators after division by suitable powers.
Use the homogeneous prime $\mathfrak q$ of $x$
in $S$ and its contraction
$\mathfrak p=(z_1,\ldots,z_D)$ in $A$.

\subsection{A uniform multiplier over the polynomial ring}\label{sub:generic75-2}

\sectionopening{In this subsection, we use~\eqref{eq:pairvanish} to control
the degrees in a free resolution over the polynomial ring.}

Take $g\ge c_*$ at least the prescribed lower bound
and $a_0=D+1$. For any $F$ as in the theorem use
\[
        V=(\pi_B)_*F(g),\qquad
        M=\bigoplus_{j\ge a_0}H^0(\mathbf P^D,V(j)).
\]
This is a graded $S$-module and a graded $A$-module,
with associated sheaves $F(g)$ and $V$. Indeed restriction to a principal coordinate open
is given by the degree zero localization even for
the truncated module. Given a section on that
open, clear powers of the coordinate on a finite
affine trivializing cover, then clear the differences
on overlaps as for~\eqref{eq:spreadmap}. Increasing
the power reaches the specified truncation.
A section restricting to $0$ is killed by a power
by the same affine test. Only
quasi-coherence is used. By finiteness of the projection,
the twist identity and the affine direct image
formula \cite[Lemma 2.4, tag 089W, p.~3]{COH},
\[
          H^i(\mathbf P^D,V(j))=H^i(B,F(g+mj)).
\]

\begin{lemma}\label{lem:resuniform}
There is a resolution by graded free $A$-modules
\begin{equation}\label{eq:linearresolution}
    0\longrightarrow F_D\longrightarrow\cdots
       \longrightarrow F_0\longrightarrow M\longrightarrow0,
       \qquad F_j=A(-a_0-j)\otimes_\kappa U_j ,
\end{equation}
where the $U_j$ are $\kappa$-vector spaces of arbitrary
dimension. There is $T_0\ge0$ independent
of $F$ such that multiplication by $z_0^{T_0}$
on $M$ factors through $F_0(T_0)$ over $A$.
\end{lemma}
\begin{proof}
Use the Koszul resolution on $z_0,\ldots,z_D$ to
compute $\operatorname{Tor}^A_i(\kappa,M)$ at total
degree $l$, as for Castelnuovo--Mumford regularity \cite{Mum66}.

For $l<a_0$ the complex is $0$. For
$l\ge a_0$ consider first the untruncated complex
of sections, with sheaf terms direct sums of
$V(l-i)$. The sheaf complex is locally contractible
since one of the coordinates is a unit in each
coordinate chart. Every term has zero higher
cohomology by $l-D-1\ge0$ and~\eqref{eq:pairvanish}.
Hence its sections are exact, by working
from the left along the successive short exact
sequences of images.
Truncation removes only terms with $i>l-a_0$.

Consequently homology is possible only for
$i=l-a_0$ and $0\le i\le D$, since for
$l-a_0\ge D+1$ nothing is removed. Choose
homogeneous basis lifts of the module modulo
the positive ideal of $A$ and do the same on
successive syzygies. They generate by induction
on degree, since all the modules are bounded
below. The differentials in this free resolution
become zero modulo the positive ideal, as the
chosen generators give bases there. Hence its
spaces of generators are exactly the Tor groups
just calculated, proving~\eqref{eq:linearresolution}.

We claim that for all sufficiently large $t$,
uniformly in $F$ and the vector space $U'$, one has
\begin{equation}\label{eq:gradedext}
      \operatorname{Ext}^j_{\mathrm{gr}\, A}
                    (M,A(t)\otimes_\kappa U')=0\qquad (j>0),
\end{equation}
using degree zero maps. Sheafify~\eqref{eq:linearresolution}
on $\mathbf P^D$ and twist by $-t-D-1$. For $t\ge0$
the terms indexed by $j$ have cohomology only
in degree $D$, where it is
\[
                     U_j\otimes_\kappa A_{t+a_0+j}^* .
\]

For the line calculation see
\cite[Lemma 8.1, tag 01XT, p.~16]{COH}.
In detail, the alternating complex of the standard
affine cover computes cohomology by
\cite[Lemma 2.6, tag 01XD, p.~3]{COH}
and commutes with arbitrary direct sums.
In negative degree decompose it into monomials.
For a monomial with a nonempty proper set of
negative exponents the subcomplex on coordinate
sets containing those indices is contractible,
using a further index outside the set and the
alternating insertion and deletion signs.
Those with all exponents negative survive in
degree $D$ and pair with the stated polynomial
degree by the coefficient of $(z_0\cdots z_D)^{-1}$
in the product. The pairing respects multiplication.

Compute the double complex of the finite affine cover and the sheaf
resolution in both orders. In the resolution direction, exactness on affine
intersections leaves only $V(-t-D-1)$. In the other direction only
cohomological degree $D$ contributes. The resulting complex has homology
$H^{D-j}(\mathbf P^D,V(-t-D-1))$ at position $j$. For
$j>0$ its homology therefore vanishes once
$m(t+D+1)-g\ge c_*$ by~\eqref{eq:pairvanish}.
Apply the exact functor $\Hom_\kappa(-,U')$ to
this complex. The result is the complex computing
\eqref{eq:gradedext}. Indeed by finite dimension
of each polynomial degree
\[
 \Hom_\kappa(U_j\otimes A_{t+a_0+j}^*,U')
      =\Hom_\kappa(U_j,A_{t+a_0+j}\otimes U') ,
\]
with the required differentials by the monomial
pairing. Here $\dim U_j=\infty$ is allowed.

Choose $T_0$ large enough for~\eqref{eq:gradedext}
at $t=T_0-a_0-j$ for all $0\le j\le D$.
Thus $\operatorname{Ext}^{>0}_{\mathrm{gr}\,A}(M,F_j(T_0))=0$. Starting at the left of~\eqref{eq:linearresolution}
and using the long exact sequences, the same
holds for each successive image with this twist.
In particular
$\operatorname{Ext}^1_{\mathrm{gr}\,A}(M,\ker(F_0\to M)(T_0))=0$. Multiplication by $z_0^{T_0}$ from $M$
to $M(T_0)$ therefore lifts to $F_0(T_0)$, proving
the lemma.
\end{proof}

\subsection{Two free factorizations on the finite dual}\label{sub:generic75-3}

\sectionopening{In this subsection, we factor scalar endomorphisms of the
dual module over both rings in Lemma~\ref{lem:finitesocle}.}

Put $D_S=\Hom_A(S,A)$ with $S$ acting by multiplication
on the argument. We temporarily forget the gradings.

\begin{lemma}\label{lem:finitesocle}
There are $u,v\in A\setminus\mathfrak p$ such
that $u\,1_{D_S}$ factors through a finite free
$A$-module over $A$, and $v\,1_{D_S}$ through a
finite free $S$-module over $S$.
\end{lemma}
\begin{proof}
Over $\mathfrak p$ all local rings of $S$ are
regular of dimension $D$. Indeed invert
$z_0$ and take the degree zero coordinate chart
of $B$, retaining also the Laurent variable $z_0$.
The simultaneous zero scheme of $z_i/z_0$ for
$1\le i\le D$ in this chart is finite over
$\kappa$ and lies in $O$.

For each closed point
in it with residue field $L'$, the extension
$L'\otimes_\kappa\kappa(z_0)$ is the field
$L'(z_0)$, since it is a localization of a
polynomial domain and finite-dimensional over
$\kappa(z_0)$. These give all the points over
$\mathfrak p$, by passing to the reduced Artin
quotient and extending the nilpotent kernel.
At each one the local ring is the localization
of the polynomial extension of the chart local
ring at its extended prime. The old local ring
is regular of dimension $D$ by the choice of $O$
and \cite[Lemma 116.1, tag 00P0, p.~276]{CA}.
The new maximal ideal is still generated by its
$D$ parameters, and a chain of primes of length
$D$ extends to the new ring. Thus the dimension
and the cotangent dimension are $D$.

Write $T=S\otimes_A A_{\mathfrak p}$. In the local
rings at each maximal ideal of $T$, the $z_1,\ldots,z_D$
are a system of parameters by finiteness over
$A_{\mathfrak p}$. They form a regular sequence by
\cite[Lemmas 106.3 and 104.2, tags 00NQ and 02JN,
pp.~253 and 250]{CA}. The Koszul complex for these
variables over $A_{\mathfrak p}$ resolves its residue
field $K=\kappa(z_0)$. After tensoring with $T$
it is exact in positive degrees, since this holds
at every maximal ideal.
Thus $\operatorname{Tor}_1^{A_{\mathfrak p}}(K,T)=0$.
Lift a $K$-basis modulo $\mathfrak p$ to obtain
a surjection from a finite free $A_{\mathfrak p}$-module
by Nakayama. Its kernel has zero reduction by the
Tor vanishing, hence is zero by Nakayama again.
This proves freeness over $A_{\mathfrak p}$.

Each local Artin factor $E$ of $T/\mathfrak p T$
has a $1$-dimensional socle over its residue field
$L'_{\!E}$. Indeed in the corresponding regular
local ring $W$ of $T$ compute
$\operatorname{Tor}_D^W(E,L'_{\!E})$. Resolving
$E$ by the $z_i$ gives $L'_{\!E}$ in that degree.
Resolving $L'_{\!E}$ by a minimal set of generators
of the maximal ideal, a regular sequence by
Lemma 106.3 just cited, gives in that degree the
annihilator of the maximal ideal in $E$.
Choose a $K$-linear functional on $E$ whose
restriction to the socle is nonzero. The associated
multiplication pairing is nondegenerate, since
any nonzero ideal contains a simple submodule,
hence the entire socle. A nonzero radical
of the pairing would give an ideal on which the
functional vanished. This uses no field trace.

Sum the functionals over these factors and lift
to an $A_{\mathfrak p}$-linear functional on $T$
by freeness. The determinant of the multiplication
pairing is a unit by its reduction. It therefore
identifies $T$ with $(D_S)_{\mathfrak p}$ as
$T$-modules. This gives both free
factorizations over $A_{\mathfrak p}$. For the
second, localization also uses $A\setminus\mathfrak p$
on the $S$-modules. Since the modules in both
factorizations are finitely presented, clear the
denominators in the maps, then in their composite
identities. This gives the indicated $u,v$.
\end{proof}

\subsection{A uniform higher extension bound}\label{sub:generic75-4}

\sectionopening{In this subsection, we use the diagonal to find a common
annihilator of the extension groups in~\eqref{eq:diagonalann}.}

\begin{lemma}[compare \cite{IT16}]\label{lem:diagonalann}
There are $n\ge1$ and $w\in S\setminus\mathfrak q$
such that
\begin{equation}\label{eq:diagonalann}
                w\,\operatorname{Ext}^{n+1}_S(M',N')=0
                            \quad\text{for all }S\text{-modules }M',N'.
\end{equation}
\end{lemma}
\begin{proof}
Use the multiplication map $\mu:S\otimes_k S\to S$
over the original perfect field $k$. Its source
$R_0$ is Noetherian since $S$ is essentially of
finite type over $k$, as $\kappa=k(t_1,\ldots,t_s)$ and
$S$ is of finite type over $\kappa$. The local ring
$(R_0)_{\mu^{-1}\mathfrak q}$ is regular.

Indeed choose a finite type
domain over $k$ giving $S$ after localization,
by taking generators over $\kappa$ together with
the parameters inside $S$. Its local ring at the
contraction of $\mathfrak q$ is $S_{\mathfrak q}$,
regular by the proof of Lemma~\ref{lem:finitesocle}.
Thus the model is smooth there by
\cite[Lemma 25.8, tag 0B8X, p.~48]{Var}.
The product over $k$ is smooth near that diagonal
point by base change and composition
\cite[Lemmas 35.4 and 35.5, tags 01VA and 01VB,
p.~69]{Mor}. To apply Lemma 25.8 also on the
product, note that a tensor product of reduced
$k$-algebras is reduced here.

Indeed Frobenius
takes a $k$-basis of either factor to a linearly
independent set, by injectivity and perfectness of
$k$. The simple tensors of these new sets are
linearly independent, so Frobenius on the product
ring is injective too. Thus $(R_0)_{\mu^{-1}\mathfrak q}$ is regular; no
geometric regularity of the
fibre over $\kappa$ is needed.

Resolve the finite $R_0$-module $S$ by finite free
$R_0$-modules. For $n\ge\max(1,\dim(R_0)_{\mu^{-1}\mathfrak q})$ the $n$-th syzygy
is projective at $\mu^{-1}\mathfrak q$, by
\cite[Proposition 110.1, tag 00O7, p.~265]{CA}.
Indeed its first Ext is zero by dimension shifting
from the finite free resolution bound on the
localized diagonal module.
As in Lemma~\ref{lem:finitesocle}, clear the
localized factorization of the identity on this
syzygy through a finite free module. This gives
$s\notin\mu^{-1}\mathfrak q$ whose multiplication
on the syzygy factors through a free $R_0$-module.

Every short exact sequence of syzygies in the
resolution splits over the right copy of $S$.
Indeed the augmentation quotient $S$ is free
over it and $R_0$ is free over it by taking a
$k$-basis in the first factor. The successive
kernels are therefore projective over the right
copy by induction. After tensoring over that
copy with $M'$ we obtain a resolution of $M'$
by free left $S$-modules, since $S\otimes_k M'$
is free on a $k$-basis of $M'$. Multiplication
by $s$ on the original resolution gives a chain
map on this one inducing $w=\mu(s)$ on $M'$.
On its $n$-th syzygy it factors through a free
left module by the splitting and factorization
just proved.

By naturality of the dimension
shifting isomorphism to first Ext of this syzygy,
multiplication by $w$ is zero in~\eqref{eq:diagonalann}.
Indeed, in each short exact sequence
the connecting map from Ext of its kernel to
the next higher Ext of its quotient commutes with
this chain map, by pulling back extensions.
On first Ext of the last syzygy the pullback
factors through first Ext of a free module, which
is zero. Pullback by $w$ on $M'$ is multiplication
by $w$ on Ext, as one also sees using the scalar
chain map lifting it. \end{proof}

\subsection{Returning to the original algebra}\label{sub:generic75-5}

\sectionopening{In this subsection, we combine Lemmas~\ref{lem:finitesocle}
and~\ref{lem:diagonalann} to obtain the required factorizations over $S$.}

\begin{proof}[Proof of Theorem~\ref{th:cohfactor}]
Start at $M_0=M$ from~\eqref{eq:linearresolution}
and form exact sequences of ungraded $S$-modules
\[
       0\longrightarrow M_i\longrightarrow
       C_i=\Hom_A(S,M_i)\longrightarrow M_{i+1}
                         \longrightarrow0 ,
       \qquad b\longmapsto (s'\mapsto s'b).
\]
Here $S$ acts on $C_i$ by multiplication on the
argument, and the inclusion splits over $A$ by
evaluation at $1$.

Write $a_i'=z_0^{T_0}u^i$ with $u$ from
Lemma~\ref{lem:finitesocle}. Multiplication by
$a_i'$ on $M_i$ factors through a free $A$-module
over $A$. This holds for $i=0$ by
Lemma~\ref{lem:resuniform}. Given such a
factorization for $M_i$, apply $\Hom_A(S,-)$.
The factorization of $a_i'$ on $C_i$ now passes
through a direct sum of copies of $D_S$ over $S$,
since $S$ is finite over $A$ and precomposition
makes the induced arrows $S$-linear. Therefore
\begin{enumerate}
\item multiplication by $a_i'u$ on $C_i$ factors
through a free $A$-module over $A$, hence gives
the induction step on $M_{i+1}$ by the $A$-splitting,
\item multiplication by $a_i'v$ on $C_i$ factors
through a free $S$-module over $S$, and so kills
$\operatorname{Ext}^j_S(C_i,N')$ for every $j>0$
and every $N'$.
\end{enumerate}
The long exact sequences in the first variable
now give
\begin{equation}\label{eq:commonann}
          b\,\operatorname{Ext}^1_S(M,N')=0
             \quad\text{for all }N',\qquad
           b=w\prod_{i=0}^{n-1}(a_i'v)\notin\mathfrak q.
\end{equation}

Indeed $w\operatorname{Ext}^{n+1}_S(M_n,N')=0$
by Lemma~\ref{lem:diagonalann}.
If $r\in S$ and $r\operatorname{Ext}^{i+2}_S(M_{i+1},N')=0$,
then $r\operatorname{Ext}^{i+1}_S(M_i,N')$ lies in the
image of $\operatorname{Ext}^{i+1}_S(C_i,N')$,
which $a_i'v$ kills.

The generators of $M$ over $A$ in
\eqref{eq:linearresolution} give a graded
surjection
\[
                     S(-a_0)\otimes_\kappa U_0\longrightarrow M
\]
over $S$. Take its kernel for $N'$ in~\eqref{eq:commonann}.
The connecting image of $b\,1_M$ in this first
Ext is zero by $S$-linearity of the connecting map.
Thus $b\,1_M$ lifts to the displayed free module.
Take a homogeneous component $b_e$ of $b$ outside
the homogeneous prime $\mathfrak q$. For each homogeneous element of degree
$j$, retain the component of degree $j+e$ in its lift and extend additively.
The resulting
map is still $S$-linear, as is checked by applying
the prescription to a homogeneous multiplier.
Its composite with the surjection is $b_e\,1_M$.

Sheafify on $B$ and untwist by $H^g$. We obtain
exactly~\eqref{eq:uniformfactors} with $a_l=me$,
$d_l=g+ma_0$, $c_l=b_e$ and $I_l$ a basis of
$U_0$. Only the maps and the index set depend
on $F$; the section and degrees depend only
on $B,H,x,c_*$ and the chosen lower bound. The
resulting nonvanishing opens for the closed points
$x$ cover $Y_B$, since a nonempty closed complement
there would contain a closed point. Choose a finite
subcover. On these opens a unit multiple of the
identity factors through a direct sum of invertible
sheaves. Hence the stalks of $F$ are direct summands
of free modules and are flat.

Finally, each column of $w_l$ comes from a global
section of $F(d_l)$. If $G\to F$ has kernel as
in the theorem these sections lift to $G(d_l)$
by the long exact sequence and $d_l\ge c_*$.
Choose a lift of each column independently. The
resulting map on the direct sum, twisted and
composed with $b_l$, gives the claimed lift of
$c_l\,1_F$.
\end{proof}

Let $j:B\to P$ be the morphism of the generic
fibre. On an open of $P$ whose generic fibre
lies where $F$ is flat, $j_*F$ is flat as well.
Indeed on an affine over a parameter chart the
inverse image is affine by localization. Its module
is flat over that localization since it is so at
every prime. For this last criterion, tensor any
injection and localize its new kernel at each
prime. The localized kernels are $0$, hence so
is the original kernel, since any nonzero element
has a maximal ideal containing its annihilator.
Restriction of scalars along a flat localization
now gives flatness on the given affine.

In particular
we can arrange flatness on a neighbourhood of
$Y_P$ by applying the proof above at every closed
point of $O$. It applies there verbatim since only
membership of $x$ in $O$ was used to find the
projection. In this assertion $O$ was the inverse
image of the chosen smooth neighbourhood of $Y_P$.

If $H$ is restricted from a very ample line on $P$,
the finite lists of multipliers in the theorem
spread to $P$ with parameter twists by~\eqref{eq:spreadmap}.
Multiplying the forward map $b_l$ by any further
scalar section multiplies the return composite by
that section as well, after giving the return map
the new twist. We may thus increase the scalar
degrees on a finite refinement using sections
nonzero on the corresponding opens. Only the
finite list of scalar sections is spread this way.

For a warning on extra linearity, let $L/\kappa$
be obtained by adjoining a $p$-th root of $t_1$.
It has degree $p$, since the $t_1$-adic order
of $t_1$ is $1$. On $\Spec L$ take the sheaf $L$
with right coefficient action also by $L$.
The bounds~\eqref{eq:pairvanish} are automatic in
dimension zero. But a factorization of a nonzero
scalar through direct sums of $L\otimes_\kappa L$
linear over both actions would make $L$ projective
over that tensor product. In
$L\otimes_\kappa L\simeq L[\epsilon]/(\epsilon^p)$
the multiplication map onto $L$ has no module
section, since no lift of $1$ is killed by
$\epsilon$. Thus ordinary factorizations may
have to be constructed anew in each realization.

\section{Both systems of operators on the incidence}\label{sec:incsymbols}

\sectionopening{In this section, we transfer the symbols of
Section~\ref{sec:formalsymbol} to the incidence scheme of
Section~\ref{sec:incidencerow}.}

Corollary~\ref{cor:actualoperators} gives the symbols for the arithmetic
action. We choose a common form whose powers give the two scalar factors in
the compositions. The invariant operator attached to each letter will be
global. These choices precede the choice of coefficient category, its scalar
embedding and a basis of the space of letters.

Here we have fixed the ramified data. In
particular the initial chamber equations in
Section~\ref{sec:markedrow} impose the finite
sign conditions before the short affine words
are applied. We use the scalar extension theorem
on the full covered locus of that incidence and
the operators for the same arithmetic action.
The constants in the following geometric
calculations may depend on this choice.
The Frobenius index below varies on one fixed
scheme, independently of the residue cardinality
and ramification thresholds.

\subsection{Transport along the graph}\label{sub:generic76-1}

\sectionopening{In this subsection, we descend formal sections along the
graph and compare their line bundles in Lemma~\ref{lem:linepull}.}

Fix any very ample $H$ on $P$. Write $t$ in a line
argument on $P$ for $H^t$. The notation
$\mathcal A_{Y_P}(t;V)$ refers to all the sheets
of Lemma~\ref{lem:graphnames}, using the convention
of Section~\ref{sec:sheets}. A local trivialization over an open of $Y_P$
indexes the sheets by elements of $\Gamma$. Continue the index by the
prescribed moves. On each chart take the inverse limit of sections on the
finite thickenings with algebraic coefficient space $V$ at each order. Impose
agreement under changes of trivialization. By~\eqref{eq:graphname}, the index
$\eta$ above $y$ corresponds to $\eta d(y,x)$ above $(y,x)$ on the graph,
compatibly with left translation.

\begin{lemma}\label{lem:linepull}
There are an integer $t>0$ and a nonzero form
$D_0\in H^0(P,H^t)$ with the following property.
For every $i,j\ge0$ and every $k$-space $V$ there
are maps
\begin{equation}\label{eq:linepull}
 \mathcal A_{Z_X}(C_0^i\otimes P_{\rm lab}^j;V)
       \longrightarrow
                   \mathcal A_{Y_P}((2i+j)t;V),
 \qquad
         c_0\longmapsto D_0^2,\quad b\longmapsto D_0
\end{equation}
where the last two assignments refer to the corresponding
single factors with scalar coefficients. They are linear,
natural in $V$, commute with shifts and respect tensor
products, coefficient contractions and substitutions.

The form and $t$ may be changed by multiplying $D_0$
by any nonzero form of nonnegative degree in $H$ and
increasing $t$ accordingly.
\end{lemma}
\begin{proof}
On $G_P$ the forms $f_X^*c_0,f_X^* b$ are both
generically nonzero by dominance. On the dense open
where $\pi$ is an isomorphism choose a nonempty
principal open of $P$, given by $a\ne0$ for a
homogeneous polynomial $a$ of positive degree in the
coordinates of $H$, such that both forms trivialize
their lines there (such opens form a basis). The inverses of the two forms are regular
sections of the dual lines over $\{\pi^*a\ne0\}$.

By localization on a finite affine trivializing cover,
multiplication by sufficiently high powers of $\pi^*a$
extends them globally with the corresponding twists.
The local choices agree on overlaps by integrality.
Taking $D_0=a^r$ for sufficiently large $r$, and powers
$2r,r$ in this order, gives homomorphisms
\[
 f_X^* C_0\longrightarrow\pi^*H^{2t},
             \qquad f_X^* P_{\rm lab}\longrightarrow\pi^*H^t
\]
with images of the two forms exactly $\pi^*D_0^2$
and $\pi^*D_0$. This gives the desired identities
globally on the graph, without using
$\pi_*\OO_{G_P}=\OO_P$ away from the marking.
Use tensor products of these homomorphisms in the
indicated pairs of degrees. Even if two products
of the source lines are isomorphic, we keep their
given expressions in these two lines.

Pull systems to the graph by $f_X$, using the
identification of sheets above. The inverse images of
the two supports on $G_P$ agree, and the two sets
of ideal powers are cofinal by
Lemma~\ref{lem:graphnames}. Apply the line maps.
For descent by $\pi$ take affine opens of $P$ in
the regular neighbourhood used in the proof of
Theorem~\ref{th:scalargraph}, small enough that the
sheets are trivialized over their intersections with $Y_P$. On each such open
and for each continued sheet, scalar
descent is~\eqref{eq:gformal}, since the direct
image of the pulled line is the original line
there.

For an arbitrary coefficient space $V$, choose a basis and descend each
scalar coordinate. By~\eqref{eq:formalcontrol},
to determine the resulting coordinates at order $n$
it suffices to know the upstairs coordinates at one
order $n+c$, independent of the coordinate. By
quasi-compactness the preimage is covered by finitely
many charts for the chosen sheet. Its index is locally constant in each
induced trivialization, so we may take a finite cover by opens on which the
index is fixed. There
are only finitely many nonzero coordinates in the
union at order $n+c$, by the algebraic tensor
condition at finite order. The downstairs family
therefore has the required finite support at order
$n$; no support bound uniform in all sheets and
orders is needed.

The descents agree under change of chart by uniqueness
after pullback. The pullback map from the completed
line on each of these charts is injective, also with
coefficients by taking coordinates. Products and
linear contractions agree by checking upstairs, since
they did before descent. In a substitution one first
writes the outer section at the tested order using
finitely many coefficient vectors, then uses the
sections assigned to just those vectors at that
order.

The result is independent of that expression
by linearity. Pullback on both sides gives the same
substitution with the tensor product line maps, so
injectivity gives equality downstairs. The same
argument applies to shifts using~\eqref{eq:graphname}.
Multiplying the two line maps by the pullbacks of
the square and first power of another form proves
the last assertion.
\end{proof}

\subsection{Two actions on one object}\label{sub:generic76-2}

\sectionopening{In this subsection, we realize the two operator actions of
Section~\ref{sec:formalsymbol} with compatible scalar actions under
Frobenius.}

Let $\mathcal C$ be admissible in the sense of
Section~\ref{sec:formalsymbol} for the chosen operator
ring, over a field $K$ with a given embedding
$\iota_{\rm ext}:k\to K$. The identity on the category
of finite projectives of a retained extension with
these central scalars is an example. Such extensions
exist by Theorem~\ref{th:centralfield}. For $e\ge0$
write $q_e=p^e$ and put
\begin{equation}\label{eq:internalscalar}
                \iota_e(z)=\iota_{\rm ext}(z^{1/q_e})
                         \qquad(z\in k).
\end{equation}
Here $k=\overline{\mathbf F}_p$ is perfect, and an external scalar $z$,
acting inside a Frobenius pushforward as $z^{q_e}$,
has external action $\iota_e(z^{q_e})=\iota_{\rm ext}(z)$.
In the two actions,~\eqref{eq:internalscalar} applies only to the additional
scalar factor. We take no roots in $K$ or of any previously assigned Laurent
variable. The index $e$ may also be kept fixed for
the whole argument.

Use the first functor of Theorem~\ref{th:colouraction},
then its second construction on the first target.
Denote their composite by $J$ and the final category
by $\mathcal C'$. Both functors are exact, $K$-linear
and preserve lengths. On $J(W)$ denote by $\lambda_e$
the first action carried through by the second functor,
and by $\rho_e$ the second action for the Boolean
family on $T_\lambda(W)$. Both representations are
relative to $\iota_e$ and are defined on the same
object for all $e$. In fact the family of the first
action is independent of $e$ since it comes from
$\jmath(e_A)$ before the new scalar extension.

The same holds for the group operators. We denote
their images after both functors by $P_A,G_\gamma$.
Indeed~\eqref{eq:colourvolume} verifies the bound
for applying the second action, with $c_W=\ell(W)$.
Naturality of the first action on arrows gives the
hypothesis of~\eqref{eq:colourmap} with translation
$1$ for every arrow in the image of $T_\lambda$.
Consequently the second action too is natural
on the original category.

Applying that equation
also to the first group operators and to the
commuting Boolean projections gives, for $u\in B_\sigma$,
\begin{equation}\label{eq:twosame}
 \begin{aligned}
       \rho_e(\operatorname{col}(A))&=P_A,
           &\operatorname{rk}P_A&=\mu(A)\ell(W),\\
       G_\gamma P_A G_\gamma^{-1}&=P_{\gamma A},
           &P_A\rho_e(u)&=\rho_e(u)P_A,\\
       \rho_e(m_\gamma u)&=G_\gamma\rho_e(u)G_\gamma^{-1}.
 \end{aligned}
\end{equation}
The underlying functor $T_\sigma$ can be applied
to every endomorphism from the first action.
Only the translated intertwining formula requires
the stated condition on the arrow.

Let $\mathcal D$ be the algebra
of natural endomorphisms of $J$ (the category may
be taken small). Write $\mathcal D_e$ for this algebra
with the $k$-structure of~\eqref{eq:internalscalar}.
In the example $\mathcal C=\mathcal P(\mathscr Q)$
one may take the final category to be
$\mathcal P(\mathscr S)$ for the operator ring of
the construction. In this case
\begin{equation}\label{eq:actioncentralizer}
             \mathcal D=C_{\mathscr S}(j(\mathscr Q))
\end{equation}
for the underlying unital rank-preserving embedding
$j:\mathscr Q\to\mathscr S$ of the composite functor.
In fact its construction uses the indicated copies
of the presentation entries and constant embeddings
in the rank quotients.

Thus $J(\mathscr Q)\cong\mathscr S$ as a right $\mathscr S$-module.
Evaluation there must commute with the left
multiplications by $j(\mathscr Q)$. The inclusions
and projections of sums force the diagonal action
on free objects, then the retraction maps force
the restrictions to projectives. Conversely these
rules work for each element of the centralizer.
The embedding $j$ here is that used for the objects
and arrows. The extension retaining the original
operator ring need not be given by this same
embedding.

\subsection{A common scalar for the two products}\label{sub:generic76-3}

\sectionopening{In this subsection, we choose one form whose powers give both
scalar factors in Theorem~\ref{th:singleden}.}

Write $\mathscr E_A,\Sigma,\psi,\varphi$ also for
the systems after~\eqref{eq:linepull}. On the
algebra factors use $\rho_e$ for $\Sigma$ and
$\lambda_e$ for $\varphi,\psi$. Use a subscript
$e$ for the resulting sections with coefficients
in $\mathcal D_e$. Thus the scalar and vector
operations in a substitution with $\mathscr E_A$
are $k$-linear for exactly these structures.

\begin{theorem}\label{th:singleden}
One can fix $t,D_0$ in Lemma~\ref{lem:linepull}
so that, simultaneously for all the above choices,
the following hold. Put
\[
                c=D_0^6,\qquad c'=D_0^2,\qquad
                       h_{\rm in}=c c'=D_0^8 .
\]
The systems $\mathscr E_A,\Sigma_e,\psi_e,\varphi_e$
have degrees $2t,4t,t,t$.

The first is additive on
disjoint unions and zero on null sets. They satisfy
\begin{equation}\label{eq:realpair}
 \begin{aligned}
        \operatorname{sh}_\gamma\mathscr E_{\gamma A}
             &=\mathscr E_A,
           &\Sigma_e[\mathscr E_A]&=cP_A,\\
        \operatorname{sh}_\gamma\Sigma_e(v)
             &=G_\gamma\Sigma_e(v)G_\gamma^{-1},
           & [P_A,\Sigma_e(v)]&=0,\\
        \operatorname{sh}_\gamma\psi_e&=\psi_e G_\gamma^{-1},
           &\operatorname{sh}_\gamma\varphi_e&=G_\gamma\varphi_e,\\
        \psi_e\varphi_e&=\varphi_e\psi_e=c'1 .
 \end{aligned}
\end{equation}
There is a $k$-linear map
\[
          B_e:V_0\longrightarrow H^0(P,H^{6t})\otimes_k\mathcal D_e
\]
with the following identities on the sheets,
\begin{equation}\label{eq:singleletter}
 \begin{aligned}
           B_e(v)&=\psi_e\Sigma_e(v)\varphi_e,\\
           B_e[\mathscr E_A]&=c\,\psi_e P_A\varphi_e,\qquad
           \varphi_e B_e(v)=c'\Sigma_e(v)\varphi_e .
 \end{aligned}
\end{equation}
In the chosen embedding by $H$, the section $D_0$
and the scalar coordinates of $B_e$ may be written
by homogeneous polynomials, with lifts linear in
the latter sections.
\end{theorem}
\begin{proof}
Start with the $D_0,t$ of Lemma~\ref{lem:linepull}.
Equations~\eqref{eq:realpair} follow from
\eqref{eq:pairlabel}, \eqref{eq:colourletters}
and~\eqref{eq:twosame}.

For example the scalar in
the substitution becomes $(D_0^2)^2 D_0^2=D_0^6$.
The product $\psi_e\Sigma_e(v)\varphi_e$ is
defined in the common endomorphism algebra, with shift
\[
          \psi_e G_\gamma^{-1}
           \big(G_\gamma\Sigma_e(v)G_\gamma^{-1}\big)
                                       G_\gamma\varphi_e .
\]
The adjacent inverses cancel, so the product is invariant and, in each
local trivialization, independent of the sheet. It therefore defines an
ordinary formal section of $H^{6t}$ with these coefficients.

For any constant coefficient space $V$ the formal
sections of this line with coefficients in $V$ are
\[
               \widehat\Gamma_{Y_P}(P,H^{6t})\otimes_k V .
\]
Indeed choose a scalar detecting order by
Corollary~\ref{cor:scalarjets}. Only finitely many
coordinates in a basis of $V$ occur at this order on
a finite cover. Every other coordinate vanishes at
every order by detection. This assertion concerns
ordinary formal sections. The all-sheet sections
used before taking the product need not have a
single finite coordinate set.

By~\eqref{eq:scalargden} take a nonzero section $s_0$
of $H^l$ which sends the entire scalar formal space
of degree $6t$ into global sections. We may increase
$l$ by multiplying $s_0$ by powers of a nonzero
coordinate. In all sufficiently high degrees every
global section is represented by a polynomial.
Indeed apply \cite[Lemma 14.1(4), tag 01YS, p.~35]{COH}
on the ambient projective space over $k$ to the
coherent ideal of $P$, obtaining vanishing of its
first cohomology in these degrees. Choose $l$ so
that this applies to $l,t+l$ and $6(t+l)$, and
choose linear splittings of the finite-dimensional
restriction maps.

Now replace $D_0$ by $s_0 D_0$ and $t$ by $t+l$,
as allowed in Lemma~\ref{lem:linepull}. The four
sections in the displayed order of the theorem
are multiplied by $s_0^2,s_0^4,s_0,s_0$,
respectively. Hence the new invariant product
is $s_0^6$ times the old one. A single factor
$s_0$ already gives a global section, even for
coefficients in $\mathcal D_e$, by the scalar
choice and the tensor description above. The
remaining five factors preserve globality. This
choice is made once on $P$, before choosing
$e$ or the category. It invokes no assertion on
all formal sections of the \emph{new} degree.

The resulting global lift is unique by injectivity
of restriction to the completion along $Y_P$ for
a line on the integral scheme, applied coordinatewise.
Hence it is linear in $v$; this is $B_e$.
Its two remaining identities follow by substitution
and by the adjacent product $\varphi_e\psi_e=c'1$,
respectively. They are identities on the sheets.
No commutation between arbitrary elements of the two
represented algebras was used.
\end{proof}

\subsection{Ordered products and finite orders}\label{sub:generic76-4}

\sectionopening{In this subsection, we extend~\eqref{eq:singleletter} to
ordered products and restrict the identities to infinitesimal thickenings.}

Write $B_e^{[j]}$ and $\Sigma_e^{[j]}$ on $V_0^{\otimes j}$
for the products in the written order, with
empty product $1$; the rightmost
factor acts first, and $B_e^{[j]}$ is global.
On the sheets, induction from the leftmost letter in
\eqref{eq:singleletter} gives
\begin{equation}\label{eq:wordframe}
        \varphi_e B_e^{[j]}(v)
               =(c')^j\Sigma_e^{[j]}(v)\varphi_e
                              \qquad(v\in V_0^{\otimes j}).
\end{equation}
For a word of colour sections the adjacent pair
identities give, when $j\ge1$,
\[
 B_e^{[j]}[\mathscr E_{A_1}\otimes\cdots\otimes\mathscr E_{A_j}]
       =c^j(c')^{j-1}\psi_e P_{\bigcap_i A_i}\varphi_e .
\]

The colour sections contribute $2tj$ to the degree. The two represented
products therefore have degrees $8tj$ and $6tj$, corresponding to $h_{\rm
in}^j$ and $c^j$. Equations
\eqref{eq:realpair}--\eqref{eq:wordframe} are
polynomial identities in the sections before
any division. These scalar forms can vanish on
the locus where the operators are tested.

Let $C\subset P$
be a closed subscheme supported on $Y_P$, with
ideal $I$ and a chosen sheet over its support.
One can always use the following observation
on individual sheet charts. Write $C^{[q_e]}$
for the subscheme cut out by the ideal generated
by $q_e$-th powers of local sections of $I$. If
$I$ has $l$ generators on an affine, then
\[
        I^{l(q_e-1)+1}\subset I^{[q_e]}\subset I
\]
by counting exponents. Some fixed power of the
marking ideal belongs to $I$ by radical containment,
using finite covers. Thus all the identities above
restrict to $C^{[q_e]}$ at a finite order for each
$e$. On any quasi-compact chart there one section
has a finite coefficient expansion. There is no
bound assumed on the number of terms as $e$ varies.

For a line $L$ write $F_P$ for absolute Frobenius
on $P$ and $G_e(L)=(F_P^e)_*L$. The underlying
topology of Frobenius is unchanged. The scalar
action on sections gives
\begin{equation}\label{eq:froborder}
    G_e(L)\otimes_{\OO_P}\OO_C
               =(F_P^e)_*(L|_{C^{[q_e]}})
\end{equation}
as sheaves on $P$, with extension by zero
understood. Indeed a local generator of $I$ acts
inside by multiplication by its $q_e$-th power.
This identity can then be tensored externally
with any module annihilated by $I$, with no
flatness assumption on that module. The degrees
in~\eqref{eq:wordframe} are inside $G_e$. We use
\eqref{eq:froborder} to act at these finite orders
before passing to families.

\section{Uniform local trivializations of Frobenius direct images}\label{sec:frobframe}

\sectionopening{In this section, we construct local trivializations near
$Y_P$ of the Frobenius direct images with the uniform twists needed in
Section~\ref{sec:compactcoh}.}

Use additive notation for tensor products of lines,
so $G_e(0)=(F_P^e)_*\OO_P$. We distinguish internal
and external twists. For lines $L,N$ on $P$,
\begin{equation}\label{eq:frobtwist}
          G_e(L)\otimes N=G_e(L+q_e N).
\end{equation}
This follows by writing the transition functions
of $N$ in the scalar action on the pushforward.
Here and below $d=\dim P$ and $r_e=q_e^d$.
The base of the incidence is $\mathbf P^s$ and
$T$ is its pulled hyperplane line.

\begin{lemma}\label{lem:uniformframes}
One can choose a very ample $A_f$ on $P$ with
$H=2A_f$ and $H-T$ very ample, and finitely many
sections $s_i$ of $2A_f$ with
$Y_P\subset\bigcup_i\{s_i\ne0\}$, such that for every $e\ge0$ there
are maps
\begin{equation}\label{eq:uniformframes}
   \OO_P(-A_f)^{r_e}\xrightarrow{v_{i,e}}
            G_e(0)\xrightarrow{l_{i,e}}\OO_P(A_f)^{r_e},
       \qquad
       l_{i,e}v_{i,e}=s_i1,\qquad v_{i,e}l_{i,e}=s_i1 .
\end{equation}
In products we insert the necessary line twists
of the maps. For the second product this means
$v_{i,e}(2A_f)l_{i,e}:G_e(0)\to G_e(0)(2A_f)$.

After fixing $H$, for any finite list of lines $L$
there is also a common positive multiple $A$ of $H$
and a cover by nonvanishing opens of forms of
degree $2A$, with the two identities above for
each $G_e(L)$ using shift $A$. For all integral
multiples of one line the cover may be fixed
with the shifts allowed to vary.
\end{lemma}
\begin{proof}
\emph{The rank and the free locus.}
Frobenius is finite. On an affine of finite type
over the perfect field $k$, monomials in algebra
generators with all exponents below $q_e$ generate
over the $q_e$-th powers. The modules $G_e(L)$
are torsion-free by integrality.

For the function
field $E$ of $P$ and a rational subfield $E_0$
generated by a transcendence basis over $k$, we have
\[
 [E:E_0]=[E^{q_e}:E_0^{q_e}],\qquad
 [E_0:E_0^{q_e}]=q_e^d.
\]
The second equality follows from the monomial
basis, the first from the field isomorphism onto
the powers. Computing $[E:E_0^{q_e}]$ in the two
ways gives the claimed rank $r_e$. No separability
of $E/E_0$ is needed.

Here we use \cite[Lemma 116.1, tag 00P0, p.~276]{CA}
on the finite type affine domains of $P$ for the
transcendence degree and the dimension at a closed point.
At a regular closed point of $P$ take $d$ generators
of the maximal ideal. Their monomials with all
exponents below $q_e$ span the fibre of $G_e(0)$.
Indeed the fibre is computed by killing the
$q_e$-th powers of the generators. A power of the
maximal ideal of exponent $d(q_e-1)+1$ already
lies in this ideal. Expand successively modulo
the powers of the maximal ideal, using the
residue field $k$ whose elements are $q_e$-th
powers. Nakayama's lemma gives a surjection
from a free module of rank $r_e$ on the stalk.

The kernel is torsion-free of rank zero, hence
zero. Trivializing $L$ gives the same result
for $G_e(L)$. A basis on the stalk extends to a
basis on an open by finite presentation. Thus
we have the required free neighbourhood for
$G_1(0)$ at $Y_P$, since $P$ is regular near
$Y_P$ and a nonempty closed part of $Y_P$
contains a closed point.

\emph{Iteration of the first Frobenius factorization.}
Take $L'=m'(H_0+T)$ with $H_0$ very ample,
and finitely many sections $h_i$ of $L'$ whose
nonvanishing loci cover $Y_P$ and are contained
in opens where $G_1(0)$ is free. Indeed the sum
of a very ample and a generated line is very
ample by the graph embedding and the Segre map.
Choose principal opens and raise to a common degree.
On each of the indicated opens clear a basis
and its inverse by the same power $h_i^u$, $u>0$,
with $u$ independent of $i$. For the inverse use
localization of Hom from the finitely presented
$G_1(0)$.

The cleared local maps glue by agreement
on a dense open and torsion-freeness of their
targets. Suppressing $i$, we get
\[
      \OO_P(-uL')^{p^d}\xrightarrow{v}G_1(0)
           \xrightarrow{l}\OO_P(uL')^{p^d},
            \qquad lv=vl=h^{2u}1 .
\]
The equalities hold everywhere by the same
torsion-freeness. Set
\[
               A_f=2uL',\qquad H=4uL',
                             \qquad s_i=h_i^{4u}.
\]
Both $A_f$ and $H-T$ are very ample by the
same graph argument.

For $e=0$ take $v_0=l_0=h^{2u}$. Write $F_*= (F_P)_*$ and $(a)$ temporarily
for twist by $aL'$. Given the forward and reverse
maps $v_e,l_e$ for $e$, use the following composite
for $e+1$,
\[
\begin{aligned}
 \OO_P(-2u)^{p^d r_e}
   &\xrightarrow{v(-u)^{\oplus r_e}}
           F_*\big(\OO_P(-pu)^{r_e}\big)\\
   &\xrightarrow{F_*(h^{pu-2u})}
           F_*\big(\OO_P(-2u)^{r_e}\big)
     \xrightarrow{F_*v_e}G_{e+1}(0).
\end{aligned}
\]
The reverse composite is
\[
\begin{aligned}
    G_{e+1}(0)&\xrightarrow{F_*l_e}
            F_*\big(\OO_P(2u)^{r_e}\big)
       \xrightarrow{F_*(h^{pu-2u})}
            F_*\big(\OO_P(pu)^{r_e}\big)\\
       &\xrightarrow{l(u)^{\oplus r_e}}
                  \OO_P(2u)^{p^d r_e}.
\end{aligned}
\]
Here the outer identifications are~\eqref{eq:frobtwist}.

Here $pu-2u=(p-2)u\ge0$, including $p=2$. In the product starting on the free
side the internal exponent is $2(pu-2u)+4u=2pu$.
This is $2u$ externally. Adding the exponent
from $lv$ gives $4u$. In the product starting on
$G_{e+1}(0)$ the exponent from $vl$ contributes
$2pu$ internally, giving $2pu+2(pu-2u)=4pu-4u$
between the two inner maps. The product $v_e l_e$
adds $4u$, with total $4pu$, again $4u$ externally.
We may compute in any local trivialization of $L'$. This proves~\eqref{eq:uniformframes}.

\emph{Internal lines.}
Refine the cover using principal opens of sections
$h'$ of a common positive multiple $D$ of $A_f$,
trivializing all the given lines $L$. Clearing both
directions by $(h')^b$ gives maps
\[
                  \OO_P(-bD)\longrightarrow L
                               \longrightarrow\OO_P(bD)
\]
with products $(h')^{2b}$. Multiply each map by
$(h')^{(q_e-1)b}$, enlarging the source and target
twist magnitudes to $q_e bD$ on the outer terms.
Push forward to get
\[
                    G_e(0)(-bD)\longrightarrow G_e(L)
                                \longrightarrow G_e(0)(bD)
\]
with products again $(h')^{2b}$, now external.
Compose with~\eqref{eq:uniformframes} with the
appropriate external shifts.

This gives shift
$A_f+bD$ and products $s_i(h')^{2b}$. The
clearing exponents may be equalized over the
finite list. To make the shift a multiple of
$H$ one can use a further cover by nonvanishing
opens of sections of $A_f$ and multiply both
maps by such a section, if required. For powers
of a single line use powers of its trivializations,
or of their inverses for negative multiples, with
clearing exponent $|j|b$ for the $j$-th multiple.
All these refinements use the same opens.
\end{proof}

Henceforth fix this $H$ before making the choice
in Theorem~\ref{th:singleden}. In particular
$Y_P$ and the local trivializations of its sheets in
Lemma~\ref{lem:graphnames} are already fixed.
We write $F(n)=F\otimes H^n$ again.

\subsection{Two exact operations on families}\label{sub:generic77-1}

\sectionopening{In this subsection, we define the two exact functors on
Frobenius families used in Proposition~\ref{prop:famflat}.}

We use the following functors $\mathfrak F$ on
families indexed by $e\ge0$.
\begin{enumerate}
\item For arbitrary $k$-vector spaces $U_e$ take
\begin{equation}\label{eq:tailfam}
         \mathfrak F_e(U_e)=\prod_{e\ge0}U_e
                           \bigg/\bigoplus_{e\ge0} U_e .
\end{equation}
This operation is exact since one can solve
the kernel and lifting conditions on a tail,
choosing values independently there.
\item In the setting of~\eqref{eq:actioncentralizer}
use the category $\mathcal P(\mathscr S)$ over $K$.
On families with $\sup_e r_e^{-1}\ell(U_e)<\infty$
take the quotient of Lemma~\ref{lem:lengthquot}
for the weights $1/r_e$ and a fixed free ultrafilter
$\mathcal U$ on the nonnegative integers. Follow this
by the exact realization of
Proposition~\ref{prop:lengthrealize} in projectives
over a further operator ring $\mathscr Q^+$.
Use the notation $\mathfrak F_e(U_e)$ for this
operation as well, specifying the case. In this case
for any family of arrows between allowed families,
\begin{equation}\label{eq:divfam}
       \operatorname{rk}\mathfrak F_e(f_e)
                  =\lim_{\mathcal U}
                            \frac{\operatorname{rk} f_e}{r_e}.
\end{equation}
For $f_e=1$ this is the length formula for objects.
\end{enumerate}
In~\eqref{eq:divfam} use the same presentations
of an object in every diagram containing it.

There is only one realization at this step.
The coefficient space for either operation is
over the external $k$, embedded in $K$ by
$\iota_{\rm ext}$ in the second case. Both
functors commute with tensoring by a fixed
finite-dimensional external vector space, as is
seen using a basis and naturality for scalar matrices.
In the second case we use the underlying right
modules of the realized projectives in ordinary
sheaf calculations. Exact sequences of projectives
in this abelian category are split as module
sequences by regularity, so this passage is exact.

For the first operation a fixed internal coefficient
space $V$ occurs with external action
$z\cdot v=z^{q_e}v$. Denote this space by $V_{(e)}$.
For a space of sections $M$ with the same change of
scalars, the natural rule is
\begin{equation}\label{eq:alphabalance}
              M_{(e)}\otimes_k V_{(e)}
                          =(M\otimes_k V)_{(e)} .
\end{equation}
Indeed all balancing relations on the right
come from those on the left since $k$ is perfect.
In the second operation an internal coefficient
$z$ on the geometric sections acts externally by
$z^{1/q_e}$, which on the operator factor acts
through~\eqref{eq:internalscalar}.

\subsection{The sheaf of sections of a family}\label{sub:generic77-2}

\sectionopening{In this subsection, we construct the sheaf associated to the
graded sections and, for~\eqref{eq:divfam}, prove the
isomorphism~\eqref{eq:internaliso} for multiplication by a nonzero internal
section.}

For a coherent
sheaf $U$ with $\dim\operatorname{supp}U\le b$,
\begin{equation}\label{eq:sectbound}
          h^0(P,U(n))=O_U\big((1+n)^b\big)
                         \qquad(n\ge0).
\end{equation}
For a proof choose a section of $H$ inducing an
injection on $U$ and cutting the dimension of its
support by at least one. On each of a finite
affine trivializing cover take a prime filtration
of the finite module. To obtain such a filtration
in a nonzero module take a nonzero element with
annihilator maximal among annihilators of nonzero
elements. This ideal is prime by multiplying the
element by any factor outside it.

Take the
corresponding cyclic submodule and repeat in the
quotient, terminating by the ascending chain
condition. Avoid vanishing at the finitely many
primes in these filtrations. This is possible
over $k$ by generation and infinitude of the field.
Multiplication is injective on each factor and
all generic support points were avoided, as the
support on each affine is the union of the closed
sets of the primes. For zero-dimensional support
the multiplication is an isomorphism. In higher
dimension the successive increments of $h^0$ are
bounded by the section counts for the quotient of
$U$ by the image of $U(-1)$, in the corresponding
twists. Induction and summation prove the bound.

The same $O((1+n)^b)$ holds with $nH$ replaced
by $nN$ for any fixed line $N$. Choose $a>0$
large enough that $aH-N$ is generated by sections,
using \cite[Lemma 14.1(1), tag 01YS, p.~35]{COH}
on the closed pushforward of $-N$.
Choose a section injecting on $U$ by the filtration
argument and multiply by its $n$-th power.

In either of the two operations take a coefficient
family $W_e$, arbitrary for~\eqref{eq:tailfam} and
satisfying $\sup_e\ell(W_e)<\infty$ for~\eqref{eq:divfam}.
For fixed lines $L,N$ take the graded module
with degree $n$ part
\begin{equation}\label{eq:famsections}
    M(L,N)_n=
       \mathfrak F_e\left(H^0(P,G_e(L)\otimes N(n))
                                           \otimes_k W_e\right),
       \qquad n\in\mathbb Z.
\end{equation}
In particular the spaces inside $\mathfrak F$
satisfy the bound for~\eqref{eq:divfam} by
\eqref{eq:frobtwist} and~\eqref{eq:sectbound}
with the fixed external line $N(n)$ for each $n$.

The homogeneous coordinate ring in the embedding by
$H$ acts by external sections, internally by their
$q_e$-th powers. For $N=0$ denote by
$\mathcal S(L;W_\bullet)$ the quasi-coherent sheaf
of this graded module. We often suppress $W_\bullet$.
It is defined by the degree zero parts of localizations
at the coordinate forms, with the evident agreements.
A finite change of the low cutoff for forming the
graded module has no effect since denominators on
these opens may be raised arbitrarily.

\begin{prop}\label{prop:famflat}
The sheaf of $M(L,N)$ identifies naturally with
$\mathcal S(L)\otimes N$. One has
\begin{equation}\label{eq:highfam}
 \begin{aligned}
          H^0(P,\mathcal S(L)\otimes N(n))&=M(L,N)_n,\\
          H^b(P,\mathcal S(L)\otimes N(n))&=0
                                                    \qquad(b>0)
 \end{aligned}
\end{equation}
whenever $N(n)$ is ample. The sheaf $\mathcal S(L)$
is flat near $Y_P$, with pairs of maps as in
Lemma~\ref{lem:uniformframes} and constant coefficient
$\mathfrak F_e(W_e^{r_e})$ on the free side.
In case~\eqref{eq:divfam} multiplication by any
nonzero internal section $b$ of any line $L'$ gives
an isomorphism
\begin{equation}\label{eq:internaliso}
         R_b:\mathcal S(L)\xrightarrow{\ \sim\ }\mathcal S(L+L').
\end{equation}

This assertion applies to the ordinary sheaves
even where the external restriction of $b$ is zero.
\end{prop}
\begin{proof}
For the first assertion cover $P$ by charts
$\{h\ne0\}$ of sections of positive multiples
of $H$ on which $N$ is trivial. Multiply the trivialization and its inverse
by a common power of $h$ to extend both maps.
These give opposite homogeneous maps of our graded
modules with products a power of $h$ by external
multiplication. On localization and division by the
clearing powers they are inverses.

On overlaps the
change is the transition function of $N$, since the
two local isomorphisms agree after this change before applying
$\mathfrak F$. More explicitly, on a principal open
in the overlap the transition function is represented
by a homogeneous fraction of degree zero. Clearing
its denominator makes the identity one of global
sections of a line by integrality, so gives the
same identity in the localized module. This proves
the assertion, compatibly with multiplication by
external sections.

For~\eqref{eq:highfam} write $x_0,\ldots,x_a$ for
the coordinates of $H$. The augmented cochain
Koszul complex of $x_0^m,\ldots,x_a^m$, $m\ge1$,
has degree $j$ term
$\bigoplus_{I\subset\{0,\ldots,a\},\,|I|=j}\OO_P(jm)$. Its differential adds one index with the
corresponding signed multiplication. The complex
is locally contractible since some coordinate is
a unit in a local trivialization. Tensor it by
$G_e(L)\otimes N(n)$. For fixed $m$, every term
has zero higher cohomology for all sufficiently
large $e$. Indeed the line inside the direct image
is $L+q_e(N+(n+jm)H)$ and $N+(n+jm)H$ is ample.

Take a very ample multiple of the latter line,
separate the finitely many residues of $q_e$
modulo that multiple, and apply the same high
vanishing \cite[Lemma 14.1(4), tag 01YS, p.~35]{COH}
to the corresponding closed pushforwards.
The direct image by Frobenius changes the scalar
structure and leaves the underlying sheaves of
abelian groups unchanged.

Thus the resulting complex of global sections is
exact on a tail. For example the double complex
with the finite affine coordinate cover computes
zero by local contractibility on every intersection
and computes the section complex by acyclicity.
Tensor by $W_e$ and use exactness of $\mathfrak F$.
We obtain an exact augmented complex for $M(L,N)$
in the indicated degrees. Pass now to the filtered
colimit over $m$, multiplying a summand indexed by
$I$ by $\prod_{i\in I}x_i$ at each transition.
The augmented complex obtained is the affine
\v Cech complex of the sheaf twisted by $n$, with
$M(L,N)_n$ as its augmentation.

Indeed division
by $\prod_{i\in I}x_i^m$ identifies each colimit
with the homogeneous localization of the required
degree. Exactness of the colimit proves both
assertions of~\eqref{eq:highfam} since the intersections
are affine, by
\cite[Lemma 2.6, tag 01XD, p.~3]{COH}.
The family operation was applied to finite complexes
before the colimit, so no commutation
of an infinite product with localization is needed.

Apply the two maps of~\eqref{eq:uniformframes} with shift $A$ to
\eqref{eq:famsections}, using $N=0$ and the
corresponding twists. For the free terms their
graded sheaves are the sheaves with constant coefficient spaces
\[
                \OO_P(\pm A)\otimes_k
                               \mathfrak F_e(W_e^{r_e}).
\]
Indeed each scalar section space in any one degree
is fixed and finite dimensional. The graded module
of sections of an ordinary line gives that line
upon sheafification, since on the standard opens
a sufficiently high power of the coordinate clears
any section by localization and gluing.

The two products on the graded modules and then
on the sheaves are the same external forms as
in the lemma. On each nonvanishing open, one
of the arrows to the corresponding twisted free
module is an isomorphism, with inverse given by
the other arrow divided by that form. This proves
flatness as an ordinary $\OO_P$-module on their
union. It allows infinite-dimensional underlying
vector spaces.

Finally consider the map in~\eqref{eq:internaliso}
at fixed degree $n$. On scalar sections it is
injective by integrality. Its cokernel is contained
in the section space of
\[
      \big((L+L')/bL\big)\otimes H^{q_e n},
\]
where the quotient denotes the cokernel of
$b:L\to L+L'$ in sheaves. This is a twist of
a fixed sheaf supported in dimension at most
$d-1$. By~\eqref{eq:sectbound} the dimension is
$O_n(q_e^{d-1})$ when $d\ge1$, and it is zero
when $d=0$. Tensoring by $W_e$ and dividing by
$r_e$ gives vanishing limiting length, so the
degree map is an isomorphism by~\eqref{eq:divfam}.
Sheafification gives~\eqref{eq:internaliso}.
In particular tensoring this isomorphism with
\emph{any} sheaf preserves it. This conclusion
was obtained before restriction to the support.
\end{proof}

\begin{example}\label{ex:internalfibre}
On $\mathbf P^1$ let $x$ be a
coordinate vanishing at a point $o$, viewed in
a local trivialization of $\OO(1)$. On the fibre at $o$ the
Frobenius module is $k[x]/(x^{q_e})$ with
external scalars acting by $q_e$-th powers.
Internal multiplication by $x$ has kernel and
cokernel of dimension one at every level,
so survives as a nonisomorphism in the tail
construction. Both defects disappear after
normalization by $q_e$. Using the
varying form $x^{q_e}$ gives the zero map on
this fibre at every index. The fixed form in
\eqref{eq:internaliso} is essential.
\end{example}

\section{Compact coefficients in every degree}\label{sec:compactcoh}

\sectionopening{In this section, we compare cohomology with coherent
coefficients supported on $Y_P$ with the two family operations of
Section~\ref{sec:frobframe}.}

Here a \emph{compact coefficient} means a coherent
sheaf $U$ on $P$ supported on $Y_P$, with arbitrary
scheme structure on its support. In particular an
ideal of a thickening of $Y_P$ annihilates $U$.
We continue with the two family operations and
the notation of Section~\ref{sec:frobframe}.

\begin{theorem}\label{th:compactcoh}
For any compact coefficient $U$, line $L$, $n\in\mathbb Z$
and $b\ge0$ there is a natural identification
\begin{equation}\label{eq:compactcoh}
 H^b(P,\mathcal S(L)\otimes U(n))
     =\mathfrak F_e\left(
            H^b(P,G_e(L)\otimes U(n))\otimes_k W_e\right).
\end{equation}
In~\eqref{eq:divfam} the indicated families meet
the length bound, and the cohomology is a finite
projective over $\mathscr Q^+$. For each fixed
$U,L$ all positive cohomology on the left and
inside the family vanishes for $n$ sufficiently
large, uniformly in $e$ and in the coefficient
spaces.

The high threshold is independent of
$L$ as well if one allows an initial segment of
indices depending on $L$ to be discarded. For
$L=jH$, $j\ge0$, the uniform high threshold works
without discarding any indices.
\end{theorem}
\begin{proof}
\emph{Degree zero.}
Take the pairs of maps in Lemma~\ref{lem:uniformframes} with a common shift
$A$ that is a positive multiple of $H$. Denote the sections giving the two
composites by $s_i$. Put
$C_{ji,e}=l_{j,e}v_{i,e}$. For fixed $e$, a section
of $G_e(L)\otimes U(n)$ is equivalent to a tuple
of sections $m_i$ of $U(n)(A)^{r_e}$ satisfying
\begin{equation}\label{eq:frameequations}
            C_{ji,e} m_i=s_i m_j\quad\text{for all }i,j
            \quad\text{in }\ H^0(P,U(n)(3A))^{r_e}.
\end{equation}

A section $m$ gives the tuple $m_i=l_{i,e}m$. Conversely
on $\{s_i\ne0\}$ take $s_i^{-1}v_{i,e} m_i$.
By the equations its coordinates under all $l_{j,e}$
are the prescribed ones. These coordinates determine
it locally by~\eqref{eq:uniformframes}, so the sections
agree on overlaps. They extend by zero off the
support of $U$. This proves the claim. The same
proof works on tensoring with $W_e$ and for the
corresponding pair of maps for $\mathcal S(L)$. Global sections of a
constant vector space tensored with a coherent sheaf
are the tensor product with its global sections,
since the finite affine cover and its intersections
compute the kernel and commute with direct sums.

Each $C_{ji,e}$ is a matrix with entries in the
fixed finite-dimensional space $H^0(P,2A)$;
expand in a basis of it. The corresponding composite
for $\mathcal S(L)$ is the combination of those
same basis sections with the images by $\mathfrak F$
of the coefficient matrices acting on $W_e^{r_e}$.
This follows already on the graded modules of the
free terms, where multiplication by each fixed
section acts on finite-dimensional external spaces.
Thus the system of equations for $\mathcal S(L)$
is obtained by applying $\mathfrak F$ to
\eqref{eq:frameequations} tensored with $W_e$.
In~\eqref{eq:divfam} each space of unknowns or
equations has length at most a fixed multiple of
$r_e\ell(W_e)$, by finite dimensionality of the
scalar spaces on $U$.

So does the kernel. Exactness proves~\eqref{eq:compactcoh}
in degree zero. To compare two systems of maps, use the
union of the lists, allowing different shifts
$A_i$ and target $U(n)(2A_i+A_j)$ in the
$(j,i)$ equation. Projecting a solution back to
either list gives the same section. This also
proves compatibility with refinements. Naturality
in $U$, in coefficient arrows and for external
multiplications follows from the tuple description.

\emph{A common high bound.}
Resolve $U$ by sums of negative powers of $H$,
through more terms than the length of a finite
affine cover of $P$. Use
\cite[Lemma 14.1(1), tag 01YS, p.~35]{COH}
on successive closed pushforwards and restrict the
surjections to $P$. Tensor with $G_e(L)$ or
$\mathcal S(L)$. The resolution stays exact at
every position preceding the last. This follows
from flatness near $Y_P$. At a point outside
the support of $U$ the original resolution of zero
is split in the required positions, by splitting
successive surjections onto free modules over
the local ring. Equivalently one can adjoin the
last kernel and obtain an exact sequence which
remains exact on tensoring.

Twist by $nH$. Each displayed free term of the
resolution now gives a sum of the sheaf in question
with twist $n-a$ for one of finitely many $a$.
Take $n$ so that all $n-a\ge1$. For $\mathcal S(L)$
these terms are acyclic by~\eqref{eq:highfam}.
For $G_e(L)$ use the acyclicity of $L+q_e(n-a)H$
for $q_e(n-a)$ sufficiently large in terms of $L$,
by the high vanishing on projective space already
used. This works simultaneously for every $e$ on
raising the threshold for $n$, or for all sufficiently
large $e$ at the original threshold.

If $L=jH$,
$j\ge0$, a threshold valid for $L=0$ works for all
such $L$ since the twist only increases. Successive
shifts in cohomological degree now give vanishing
of positive cohomology for the tensors with $U(n)$.
Indeed each shift injects a positive cohomology group
into the next higher cohomology group of a kernel.
The last groups vanish above the length of the
affine cover by the same affine \v Cech calculation.
Constant vector coefficients do not affect the
vanishing.

\emph{All degrees.}
For arbitrary fixed $n$ take $m$ large enough that
$n+m$ is in the common high range for all $e$ with
the fixed $L$. Tensor the augmented cochain Koszul
complex used in Proposition~\ref{prop:famflat} by the
respective sheaves with $U(n)$. Removing the initial
term gives a resolution by acyclic sheaves, with
the first remaining term in cohomological degree zero.
Global sections of the resolution therefore compute
cohomology. This follows directly by taking the
double complex with the affine cover, since the
resolution is split on each coordinate open. All
its global section terms compare naturally by the
degree-zero calculation, including the differentials.
Apply exactness of $\mathfrak F$ to this finite
complex. Its cohomology also satisfies the length
bound as a subquotient, giving~\eqref{eq:compactcoh}.

The comparison does not depend on increasing $m$.
The cochain maps multiplying a term by the product
of its indexed coordinates are the identity on
the augmented sheaf and are compatible with the
section identifications.
\end{proof}

\subsection{Transport of maps on compact coefficients}\label{sub:generic78-1}

\sectionopening{In this subsection, we establish the naturality
of~\eqref{eq:compactcoh} for morphisms varying with the Frobenius exponent.}

Use the same family
operation on source and target. For each $e$ take
a map
\begin{equation}\label{eq:compfamilymap}
 f_e:G_e(L)\otimes U\otimes_k W_e
                 \longrightarrow G_e(L')\otimes U'\otimes_k W'_e
\end{equation}
linear over $\OO_P$ and over the coefficient ring
on the right, where $U,U'$ are compact coefficients.
Here $k$ is the coefficient ring in~\eqref{eq:tailfam},
and $\mathscr S$ in~\eqref{eq:divfam}. All these
scalar actions are external. We claim there is a
well-defined map
\[
      [f]:\mathcal S(L;W_\bullet)\otimes U
                 \longrightarrow\mathcal S(L';W'_\bullet)\otimes U'
\]
compatible with addition, compositions and identities,
inducing the maps obtained by applying $\mathfrak F$
in~\eqref{eq:compactcoh} in every degree.

To prove the claim, write $l_{i,e},v_{i,e}$ for
the two maps for the source and add primes for the target.
Consider the matrices
\[
         R_{ji,e}=l'_{j,e} f_e v_{i,e}.
\]
Allow shifts $A$ for the source and $A'$ for the
target. The scalar parts belong to the fixed
finite-dimensional space
\[
                \Hom_P\big(U(-A),U'(A')\big).
\]
Indeed the sheaf Hom is coherent and has finite
global sections by projectivity. This also works
with arbitrary coefficient dimension.

For a fixed
source coefficient vector, a map from $U(-A)$ into the sum of
copies of $U'(A')$ lands in a finite subsum by
finite generation on a finite affine cover.
Expanding in a basis of the displayed Hom gives
coefficient maps $W_e^{r_e}\to (W'_e)^{r_e}$.
Their linearity over the coefficient ring follows
by uniqueness. Apply $\mathfrak F$ to these finitely
many maps and recombine with the scalar basis,
obtaining matrices $R_{ji}$. This construction on the
free sides is independent of bases and preserves
composition. In fact composition of scalar maps
between fixed coherent sheaves has fixed structure
constants in any such bases. There is no restriction
on the matrix size within a coefficient map.

On the intersection of the source and target
charts of indices $i,j$, respectively, use
\begin{equation}\label{eq:compframearrow}
                     (s'_j s_i)^{-1}v'_j R_{ji} l_i .
\end{equation}
The same expression with index $e$ is $f_e$ on
this intersection. To check independence of the
charts after the family operation, it suffices
to check the global equations
\[
        R_{ji} C_{ik}=s_i R_{jk},
            \qquad C'_{hj} R_{ji}=s'_j R_{hi}.
\]
Before applying the functor these identities follow
from~\eqref{eq:uniformframes}. Afterwards they follow from the composition
rule above.

For example two source choices
agree by composing on the source with the free
arrow $v_k$ on its chart and using the first
equation. Target choices agree by the second
equation. This glues~\eqref{eq:compframearrow}
on a neighbourhood of the supports, hence on all
of $P$ by zero elsewhere. The argument applies
to the union of any two finite systems of trivializations.
For composition of two families, multiplication
of the two coefficient matrices through a common
intermediate chart gives the matrix of the
composite times the intermediate $s_i$. This
identity holds before the operation and therefore
after it. Division on that chart proves composition.
The assertions for sums and identities follow from
the same formula.

To check the induced map on sections, the target
tuple $(m'_j)$ of the image of $(m_i)$ is the unique
solution in the target section tuples of
\[
                         s_i m'_j=R_{ji}m_i
                              \qquad\text{for all }i,j .
\]
Indeed these equations recover the section on every
source chart using~\eqref{eq:compframearrow}, and
the charts cover the supports. They hold globally
for the transported section map since
$l'_j[f]v_i=R_{ji}$, verified locally by the two
global equations above. Applying $\mathfrak F$ to
the equations before transport now proves the
assertion by uniqueness and~\eqref{eq:frameequations}.
The argument applies to every external twist.
Applying it on the coordinate Koszul resolution
proves the claim for every cohomological degree.

Two consequences will be useful. First, suppose
$f_e$ is the restriction to $U$ of a family of
global arrows between the Frobenius sheaves with
coefficients, with $U=U'$. Then $[f]$ is the
restriction of the map defined from the graded
action on~\eqref{eq:famsections}. For the composites
with the maps $v_{i,e},l_{j,e}$ this follows from the expansion
over the fixed scalar spaces of maps between the
outer lines, followed by tensoring with $U$.
Equation~\eqref{eq:compframearrow} gives the result.
In particular it applies to internal multiplication
with operator coefficients. Second, all the
constructions commute with further external
tensoring by a fixed coherent sheaf. Indeed the
fixed scalar matrices simply tensor with its
identity in~\eqref{eq:compframearrow}. There is no
inference that tensoring preserves an arbitrary
kernel in the construction of a section space.

\subsection{The ambient calculation and parameter fibres}\label{sub:generic78-2}

\sectionopening{In this subsection, we extend the comparison of
Theorem~\ref{th:compactcoh} to line bundles on $P$ and their restrictions to
parameter fibres.}

There is also a direct comparison for the whole
of $P$, where no flatness along the boundary
away from $Y_P$ has been assumed.

\begin{cor}\label{cor:ambientfamily}
For every external line $N$ and $b\ge0$,
\begin{equation}\label{eq:ambientfamily}
     H^b(P,\mathcal S(L)\otimes N)
        =\mathfrak F_e\left(H^b(P,G_e(L)\otimes N)
                                                   \otimes_k W_e\right).
\end{equation}
For any initial segment of any ordering of $u_1,\dots,u_s$,
with arbitrary positive powers, let $P'$ be the
scheme cut out on $P$. The Koszul complex on
these powers tensored with $\mathcal S(L)$ resolves
$\mathcal S(L)|_{P'}$, with no positive homology.
The analogous assertion holds at each index for
$G_e(L)$.

The comparison~\eqref{eq:ambientfamily}
holds for the restrictions to $P'$ on both sides.
If the sum of the powers is $a$, higher cohomology
of the family sheaf on $P'$ vanishes with external
twist $nH$ for $n\ge a+1$. In particular this
holds for $n\ge s+1$ for the list of unpowered
parameters defining $P_0$.
\end{cor}
\begin{proof}
For~\eqref{eq:ambientfamily} use the same augmented
coordinate complex with a power $m$ so large that
$N+mH$ is very ample. Such an $m$ exists by high
generation and the graph embedding. After removal
of the initial term the outer complex is acyclic
termwise by~\eqref{eq:highfam} and the inner one
is acyclic termwise on a tail, by the proof there.
For each of these finitely many terms the section
comparison is the one defining the graded module.
The same argument as for~\eqref{eq:compactcoh}
proves the result, including the length bound.

On $G_e(L)$ the parameter maps act internally by
the corresponding $q_e$-th powers. By
Lemma~\ref{lem:parametersrow} these still form
a regular sequence at the common zeros. Elsewhere
one entry is a unit in a local trivialization, so the
positive homology vanishes. Indeed adjoining one
element to a Koszul complex gives the cone of
multiplication by that element, and inductively
the only possible new positive homology is its
kernel on the preceding quotient. Regularity
kills this kernel.

After external twist $nH$ with $n\ge a+1$, all
terms of the ambient Koszul complex use lines
\[
             nH-iT=(n-i)H+i(H-T),\qquad 0\le i\le a .
\]
They are very ample, so higher cohomology vanishes
for the individual terms on a tail by the argument
for~\eqref{eq:highfam}. The section complex on that
tail has no positive homology and its zeroth homology
is the sections of the restriction, which has zero
higher cohomology. This follows by comparing the two
orders of computation with the affine cover, or by
breaking the resolution into short exact sequences.
The graded modules of sections thus have these
identities in each indicated $n$ after applying
$\mathfrak F$. The cokernel at degree zero in
homological indexing meets the length bound because
the last free position does.

Localizing the graded modules and taking the
degree zero parts is exact, and only the high
degrees are needed. The family Koszul complex
therefore has no positive homology. Its degree
zero homology is the restriction by right
exactness of tensor product. For $n\ge a+1$ its
terms twisted by $nH$ are again acyclic, now
by~\eqref{eq:highfam}. This proves both vanishing
and the comparison of zeroth cohomology with
the family of restrictions in these twists.
For $N+nH$ in place of $nH$ the proof is the
same once $n$ is large enough for all lines
$N+nH-iT$ to be very ample.
All comparisons commute with external
multiplication. Apply the coordinate resolution
on $P'$ with a large common power, starting
with $N$, to deduce the assertion for every
$b$ and $N$.
\end{proof}

When $U$ has support on $Y_P$ and the same external
twist, the section comparisons in the two arguments
are compatible with maps from ambient sections
to compact sections. For example, for a map
$\OO_P\to U$, compose first with each $l_{i,e}$.
On the free sides this just tensors the map on
scalar sections with the identity on $W_e^{r_e}$.
The tuple equations then give compatibility by
uniqueness. The same holds for a map $\OO_{P'}\to U$
by precomposing with the ambient quotient and
using surjectivity on sections in high twists.
All lower degree comparisons follow by the
coordinate resolution. In particular the transition
to a closed scheme on $Y_P$ can be made either by
the ambient high calculation or by the compact
equations, with the same result.

\section{The word algebra and its first action}\label{sec:wordalgebra}

\sectionopening{In this section, we construct a sheaf of algebras from the
ordered products of Section~\ref{sec:incsymbols} and compute the ranks of its
colour projections.}

On a closed subscheme $C$ supported on $Y_P$, a colour and a
choice of sheet determine a section of $\mathcal B_1|_C$. Its
action with coefficients annihilated by the ideal of $C$
induces a projection in every cohomological degree.

\subsection{Arrays of words}\label{sub:generic79-1}

\sectionopening{In this subsection, we define multiplication on the graded
spaces in~\eqref{eq:wordarrays} by concatenation.}

For word length $j\ge0$ and external degree
$n\in\mathbb Z$ take
\begin{equation}\label{eq:wordarrays}
 \mathfrak B_{j,n}=
 \frac{\displaystyle\prod_{e\ge0}
     \left(H^0(P,H^{q_e n+2tj})\otimes_k V_0^{\otimes j}\right)}
 {\displaystyle\bigoplus_{e\ge0}
     \left(H^0(P,H^{q_e n+2tj})\otimes_k V_0^{\otimes j}\right)} .
\end{equation}
The spaces inside are internal. External $z\in k$
acts by $z^{q_e}$ at index $e$. A homogeneous
external scalar section $a$ acts centrally by
$a^{q_e}$. Use scalar multiplication of sections
and ordered concatenation on the tensor factors,
separately at each $e$. These operations are
balanced, and changing finitely many terms of
either array makes only a finite change in their
product. They define a unital associative algebra
on the direct sum over lengths and degrees. In
particular the length-zero summand includes arrays
of scalars and their sections.

Write $\mathcal B_j$ for the associated sheaf
in the external grading, and put
$\mathcal B=\bigoplus_{j\ge0}\mathcal B_j$.
This is a sheaf of $\OO_P$-algebras,
using localizations at the external central
coordinates. By~\eqref{eq:alphabalance},
\begin{equation}\label{eq:wordsheaf}
       \mathcal B_j=\mathcal S\big(2tjH;
                                  (V_0^{\otimes j})_{(e)}\big)
                         \quad\text{using~\eqref{eq:tailfam}}.
\end{equation}
Thus $\mathcal B$ is flat as an ordinary sheaf
of modules on a common neighbourhood of $Y_P$,
using Lemma~\ref{lem:uniformframes} for powers
of one line and Proposition~\ref{prop:famflat}.
It has the parameter resolutions of
Corollary~\ref{cor:ambientfamily} with the stated
high vanishing bounds. Indeed direct sums preserve
exactness and commute with the finite affine
cohomology calculation. Its quotient on $P_0$
is flat near the induced marking on $P_0$ by
base change.

The algebra includes all arrays of a fixed word
length with a finite expansion at each $e$. It
does not require a common bound on the numbers
of summands. For example if $V_0$ has independent
vectors $v_1,v_2,\ldots$, the tensors
$\sum_{i=1}^e v_i\otimes v_i$ have rank $e$ by
contraction with the dual of their span.
Multiplying by a fixed nonzero form in degree
$4t$ gives a degree-zero array of length two
which cannot be written as a fixed finite sum
of products of degree-zero arrays of length one.
This follows by evaluating in the function field
and dividing by the form. We construct the action
directly on the displayed spaces.

\subsection{The represented action}\label{sub:generic79-2}

\sectionopening{In this subsection, we use~\eqref{eq:wordframe} to construct
the action on the sheaves $\mathcal I^L(W)$ of
Proposition~\ref{prop:firstwords}.}

Use the setting of~\eqref{eq:actioncentralizer}
for the entire category $\mathcal P(\mathscr Q)$.
For $W$ in this category take $W_e=J(W)$ for
all $e$ and use~\eqref{eq:divfam}. Put
\[
                  \mathcal I^L(W)=\mathcal S(L;W_\bullet),
                            \qquad \mathcal I(W)=\mathcal I^0(W).
\]
These are right $\mathscr Q^+$-modules, with
commuting external $\OO_P$-action.

\begin{prop}\label{prop:firstwords}
Each $\mathcal I^L(W)$ has a natural left
$\mathcal B$-action commuting with the right
module structure, and $R_b$ of~\eqref{eq:internaliso}
is linear for these actions. The functor on $W$
is exact. For an arrow $f:W\to W'$ and any
$n\in\mathbb Z$, $i\ge0$, one has
\begin{equation}\label{eq:firstwordrank}
 \operatorname{rk} H^i\big(P,\mathcal I^L(f)(n)\big)
      =\operatorname{rk} f\cdot
           \lim_{\mathcal U} r_e^{-1}
                    h^i\big(P,G_e(L)(n)\big).
\end{equation}

The same assertion holds on tensoring both sheaves
in this formula with any fixed compact coefficient,
or on restricting to $P'$ as in
Corollary~\ref{cor:ambientfamily}.
\end{prop}
\begin{proof}
For an array of degree $n$ and length $j$, replace
each elementary tensor at $e$ by
\[
      a\otimes v_1\otimes\cdots\otimes v_j
                  \longmapsto
             a B_e(v_1)\cdots B_e(v_j).
\]
Use $1$ for the empty product and extend additively,
obtaining a single global section with endomorphism
coefficients of internal degree $q_e n+8tj$.
Its scalar parts multiply the geometric entries
inside Frobenius and its endomorphisms act on
$J(W)$.

This gives an external map
\[
       G_e(L)\otimes_k J(W)
              \longrightarrow
              G_e(L+8tjH)(n)\otimes_k J(W).
\]
Indeed the scalar balancing is exactly
\eqref{eq:internalscalar} and the degree follows
by~\eqref{eq:frobtwist}. Apply this map to section
arrays in~\eqref{eq:famsections}, giving a graded
map and then a sheaf map
$\mathcal I^L(W)\to\mathcal I^{L+8tjH}(W)(n)$.
Compose with $R_{h_{\rm in}^j}^{-1}$ on this
target, twisted by $n$, to obtain the required
degree $n$ map. At the family step the total
map at each $e$ has rank bounded by the length
of its source on each fixed graded piece, so
there is no estimate depending on the number
of summands of the array. Every equality used
in the coefficient algebra is exact there at
the single index $e$. In particular a discarded
finite initial segment of indices presents no
difficulty.

All these maps commute with the internal scalar
multiplications as the line arguments change.
The degrees add and the operators compose in
the order of concatenation, with the rightmost
one acting first. Since the scalar inverses also
commute in these squares and the powers in the
denominators add, the construction preserves
products. It preserves the identity and sends
external coordinates to their ordinary
multiplications. It therefore localizes at those
coordinates, giving the left sheaf action.
The endomorphisms used in it are natural in $W$
by Section~\ref{sec:incsymbols}. Exactness on $W$
holds since exact sequences in $\mathcal P(\mathscr Q)$ split and the
constructions are additive.

Finally, at each level the morphism induced by $f$ on cohomology is a scalar
identity tensored with $J(f)$, by
Theorem~\ref{th:compactcoh} or
Corollary~\ref{cor:ambientfamily}.
Since $J$ preserves ranks, this map has rank $\operatorname{rk} f$ times
the indicated dimension.
The normalized dimension sequences are bounded
by the same results applied with a free object of
rank one. Taking~\eqref{eq:divfam} proves all
the formulas.
\end{proof}

\subsection{Representatives on a compact scheme}\label{sub:generic79-3}

\sectionopening{In this subsection, we use Theorem~\ref{th:compactcoh} to
represent sections of $\mathcal B_j(n)$ on a closed subscheme supported on
$Y_P$ by arrays of sections on its Frobenius thickenings.}

Let $C\subset P$ be a closed subscheme supported
on $Y_P$ with ideal $I$. We first make no choice
of sheet. Sections of $\mathcal B_j(n)|_C$ are
identified by Theorem~\ref{th:compactcoh} and
\eqref{eq:froborder} with arrays on a tail,
\begin{equation}\label{eq:compactwords}
    \beta_e\in
    H^0\big(C^{[q_e]},H^{q_e n+2tj}|_{C^{[q_e]}}\big)
                                             \otimes_k V_0^{\otimes j}.
\end{equation}
The external action is the same as in~\eqref{eq:wordarrays}.

Choose a finite homogeneous list $a_\nu$ of degrees
$d_\nu$ generating $I$ as a sheaf, using high
generation of the embedding ideal of $C$ in
projective space and restricting to $P$.
Write $R_m=H^0(P,H^m)$. For $g$ sufficiently
large there is an exact sequence
\begin{equation}\label{eq:wordlift}
\begin{aligned}
      \bigoplus_\nu R_{q_e(g-d_\nu)+2tj}
             &\xrightarrow{(a_\nu^{q_e})} R_{q_e g+2tj}\\
             &\longrightarrow
       H^0\big(C^{[q_e]},H^{q_e g+2tj}|_{C^{[q_e]}}\big)
                               \longrightarrow0 .
\end{aligned}
\end{equation}
The lower bound on $g$ is independent of $j,e$.

Indeed continue this prescribed presentation of
$\OO_C$ through more terms than the affine cover
bound by sums of negative powers of $H$. Apply
the resolution argument in
Theorem~\ref{th:compactcoh} to $G_e(2tjH)$.
For large $g$ the needed section maps are
surjective onto the kernels, since their
obstructions in degree one inject by dimension
shifting into groups above the cover bound.
For this take at least three more terms
than that bound. The first differential is
external multiplication by the $a_\nu$, giving
the displayed powers internally. The last
term is~\eqref{eq:froborder} with the indicated
twists. Undo the scalar change using perfectness
and tensor the sequence with $V_0^{\otimes j}$
if desired.

For a positive homogeneous $f$ of degree $l$ the
array $f^{m q_e}\beta_e$ therefore has global
lifts at the common degree $g=n+ml$ for large $m$.
Two lifts differ by the sum of the $a_\nu$ times
arrays of degrees $g-d_\nu$, by~\eqref{eq:wordlift}.
Here the number of summands in this expression
can be fixed before $e$, since the same finite
list generates $I$. Thus each lift gives the
same restriction to $C$, and division by $f^m$
on the chart gives back $\beta$. Compatibility
of this restriction with~\eqref{eq:compactwords}
was proved at the end of Section~\ref{sec:compactcoh}.

It follows by this description that multiplication
of compact sections is exactly ordered multiplication
of the arrays, on all of $C^{[q_e]}$ at each
index of a tail. Indeed one can multiply both
sections by high powers of the same external
coordinate, lift them, take their product and
restrict. Division on the chart and the coordinate
cover give equality of sections. This argument
uses only finitely many external localizations.
It does not turn a sequence of localizations
depending on $e$ into one localization.

For the action on a compact coefficient $U$
killed by $I$, use formula~\eqref{eq:compactwords}.
Substitute $B_e^{[j]}$ into $\beta_e$ on
$C^{[q_e]}$ and use~\eqref{eq:froborder}.
Tensor externally with $U$. This gives maps
of the form~\eqref{eq:compfamilymap}, with the
target twists of Proposition~\ref{prop:firstwords}.
Transport them as in~\eqref{eq:compframearrow}
and divide by $R_{h_{\rm in}^j}$. The result
is the restriction of our algebra action evaluated
on this section of $\mathcal B_j(n)|_C$.
For a section lifted from a global array this
follows by the compatibility of the transported
maps with restriction. The general assertion
follows by the same multiplication by external
coordinates and division on their charts.

\subsection{The colour projection on each sheet}\label{sub:generic79-4}

\sectionopening{In this subsection, we identify the action
of~\eqref{eq:wordcolour} with a conjugate of the original projection and
compute its rank.}

Let $\eta$ be a choice of sheet on the underlying
support of $C$, continuing by the moves. Define
\begin{equation}\label{eq:wordcolour}
  E_{\eta,A}\in H^0(C,\mathcal B_1|_C)
\end{equation}
by taking~\eqref{eq:compactwords} with $n=0,j=1$
and restricting $\mathscr E_A$ on this sheet to
$C^{[q_e]}$. These restrictions are defined by
Section~\ref{sec:incsymbols}. For two choices
related by a fixed left translation we have
\begin{equation}\label{eq:wordshift}
                     E_{\gamma\eta,\gamma A}=E_{\eta,A}.
\end{equation}
Indeed the shift evaluates on the left translate
of the sheet. The assignment is additive for disjoint
colours, vanishes for null colours, and is compatible with restriction
to a smaller closed scheme. In particular on
overlaps use $(I+I')^{[q_e]}=I^{[q_e]}+(I')^{[q_e]}$
and the locally constant transition between sheet indices.
Each such change has only finitely many values
on a quasi-compact overlap.

\begin{theorem}\label{th:firstcolour}
Let $I U=0$. On $\mathcal I^L(W)\otimes U$ the
actions of the elements~\eqref{eq:wordcolour}
form a Boolean family of $\mathcal B$-linear,
right $\mathscr Q^+$-linear endomorphisms
$\Pi_{\eta,A}$. It is natural in $W$ and in
maps of compact coefficients carrying the same
choice of sheet. It has the shift
rule~\eqref{eq:wordshift}. For every $i,n$,
\begin{equation}\label{eq:firstcolourrank}
 \begin{aligned}
      &\operatorname{rk} H^i\big(P,\Pi_{\eta,A}(n)\big)\\
      &\qquad =\mu(A)\ell(W)\lim_{\mathcal U}
               r_e^{-1} h^i\big(P,G_e(L)\otimes U(n)\big).
 \end{aligned}
\end{equation}
In particular the rank is $\mu(A)$ times the
length of the cohomology in question.

The same
formula holds for finite intersections by replacing
$A$ by the intersection.
\end{theorem}
\begin{proof}
Take the restrictions of $\varphi_e,\psi_e$ on
the specified sheet to $C^{[q_e]}$. As in the
compact action calculation these give maps
\[
    \Phi:\mathcal I^L(W)\otimes U
              \longrightarrow\mathcal I^{L+tH}(W)\otimes U,
      \qquad
    \Psi:\mathcal I^L(W)\otimes U
              \longrightarrow\mathcal I^{L+tH}(W)\otimes U .
\]
Both are defined for every source twist $L$,
with the same notation for all twists. By preservation of composition
and~\eqref{eq:realpair},
\[
                  \Psi\Phi=\Phi\Psi=R_{c'}.
\]

Here and below we suppress external tensoring with
$U$ on the scalar maps. The maps $\Phi,\Psi$ commute with all internal scalar
maps after the corresponding twists.
Hence $\Phi^{-1}=R_{c'}^{-1}\Psi$ by~\eqref{eq:internaliso}.
This argument makes no division in the local
ring of $C$.

On the target the constant endomorphisms $P_A$
of $J(W)$ give the family of maps acting as
the identity on the geometric factor and as $P_A$
on the coefficient factor. Write $P_A$ also for
their transported maps. Substitution of the
colour in~\eqref{eq:singleletter} gives
\begin{equation}\label{eq:conjugateproj}
           \Pi_{\eta,A}
              =R_{h_{\rm in}}^{-1} R_c\Psi P_A\Phi
              =\Phi^{-1}P_A\Phi .
\end{equation}
This proves the Boolean identities. To see
$\mathcal B$-linearity, conjugate the action
of an arbitrary homogeneous array of length $j$
by $\Phi$. Use~\eqref{eq:wordframe} on
$C^{[q_e]}$ before passing to the family.

It says that after conjugation one substitutes
$\Sigma_e^{[j]}$ for $B_e^{[j]}$ and uses divisor
$R_{c^j}$ in place of $R_{h_{\rm in}^j}$,
since the factor $R_{(c')^j}$ cancels. This is
an identity on the full arrays, by linearity
in each tensor at each $e$. Every resulting
operator commutes with $P_A$ by~\eqref{eq:realpair}.
The same follows on external localizations.
Thus~\eqref{eq:conjugateproj} commutes with
the full local action of the algebra. Right
linearity holds at every step. The use of
the entire represented word is important,
since an arbitrary single element acting
on a left module need not give a module
endomorphism.

The constructions are natural for arrows on $W$
since the coefficient operators are natural.
For arrows of compact sheaves on the same piece
they use the same sections before tensoring and
the same external arrow. For arrows between
different pieces factor through the image.
It is annihilated by the sum of the two ideals.
The compatibility of the sections and their
actions with restriction gives the same assertion
when the sheets agree there. When their indices differ,
use~\eqref{eq:wordshift} on each open and closed
part on which the change is constant.

For the rank, identify $\mathcal I^{L+tH}(W)$
with $\mathcal I^L(W)$ by $R_{D_0}^{-1}$.
This isomorphism commutes with $P_A$. Hence
by~\eqref{eq:conjugateproj} and
Theorem~\ref{th:compactcoh} the rank in question
is the normalized limit of the ranks of
\[
                    1_{H^i(P,G_e(L)\otimes U(n))}
                                     \otimes P_A .
\]
Equation~\eqref{eq:twosame} gives
$\operatorname{rk}P_A=\mu(A)\ell(W)$ at every
index. This proves~\eqref{eq:firstcolourrank}.
The assertion for products follows from the
Boolean identities.
\end{proof}

In particular an exact sequence of compact
sheaves with a continuing choice of sheet
gives an exact sequence on the corresponding
colour images. Indeed the underlying tensor
sequence is exact by local flatness and the
maps commute with the projectors. At a boundary
between two pieces this assertion is applied in a
common trivialization on the intersection. On a right
module of the form $\OO_C\otimes\mathcal B$,
left multiplication by $E_{\eta,A}$ always
gives a right module map. The assertion that
it is an idempotent on the represented left
module uses~\eqref{eq:conjugateproj}. No
idempotence in the free word algebra is implied.

\subsection{Other fixed internal denominators}\label{sub:generic79-5}

\sectionopening{In this subsection, we extend the action of
Proposition~\ref{prop:firstwords} to fractions with a fixed internal
denominator.}

At length
$j$ and degree $n$, use a fixed nonzero section
$b$ of $H^a$, $a\ge0$, as denominator, and take
a numerator array on a tail in
\begin{equation}\label{eq:widewords}
      H^0\big(P,H^{q_e n+a-6tj}\big)\otimes_k V_0^{\otimes j}.
\end{equation}
Identify arrays by cross multiplication on a tail.
Use common denominators for sums, products of
denominators for concatenation, and take the
direct sum over lengths and external degrees.
The original array in~\eqref{eq:wordarrays}
is included using denominator $h_{\rm in}^j$.

The inclusion is injective by integrality,
coordinate by coordinate in a tensor basis.
The sheaf of the larger algebra is obtained by
the same central localizations. For each length
its underlying module is a filtered colimit of
the sheaves for~\eqref{eq:widewords} at fixed
$b$, using multiplication of numerator and
denominator by the same internal form. Indeed
any finite list has the common product denominator.

These individual sheaves have the same flatness
near $Y_P$ by Lemma~\ref{lem:uniformframes} for all integral
powers of $H$. The colimit retains flatness
because tensor products commute with filtered
colimits and these are exact. The parameter
resolutions and high bounds of
Corollary~\ref{cor:ambientfamily} also pass to
this colimit by the finite affine cover calculation.
We need no injectivity of a transition after
tensoring with a compact coefficient.

On the represented module substitute $B_e^{[j]}$
and compose with $R_b^{-1}$. The internal degree
of the numerator after substitution is
$q_e n+a$. Clearing any further factor multiplies
both maps by the same invertible internal scalar
map, so this operation is well defined. On
conjugating by $\Phi$ the numerator uses
$(c')^j\Sigma_e^{[j]}$, with denominator still
$b$. Thus the colour projections commute with
the larger action too.

\section{The two normalized Euler operations}\label{sec:twoeuler}

\sectionopening{In this section, we interpolate the Euler contribution of the
first action in Section~\ref{sec:wordalgebra} and the dual contribution from
a further Frobenius family.}

We work with ordinary coherent classes. The normalization uses the dimension
$d$ of the incidence scheme $P$, even for classes supported in smaller
dimension. Put
\[
                  H_e=G_e(0),\qquad H_e^\vee
                         =\mathcal H\!om_P(H_e,\OO_P).
\]
These sheaves are bundles in a neighbourhood of
$Y_P$, and tensoring by either is exact on compact
coefficients. Write $H$ as before for the polarization.

\subsection{Interpolation on coherent classes}\label{sub:generic80-1}

\sectionopening{In this subsection, we interpolate the normalized tensor
operations in~\eqref{eq:interpoperators} as polynomials in $q_e^{-1}$.}

For $0\le i\le d$ define the real polynomials
\begin{equation}\label{eq:eulerpolys}
 b_i(t)=[X^i]\sum_{j=0}^d t^{d-j}
                  \prod_{\substack{0\le l\le d\\l\ne j}}
                       \frac{X-p^l}{p^j-p^l}.
\end{equation}
Here the $b_i(t)$ are unrelated to the scalars of
Section~\ref{sec:markedrow}. Put
\[
       \mathcal J_+(t)=\sum_i b_i(t) H_i,\qquad
       \mathcal J_-(t)=\sum_i b_i(t) H_i^\vee,\qquad
       \mathcal J=\mathcal J_+(0)\mathcal J_-(0) .
\]
In these operators a sheaf denotes tensoring
with its restriction near the relevant support.
Write $\mathcal J_\pm=\mathcal J_\pm(0)$.

\begin{prop}\label{prop:eulerpolys}
On compact coherent classes with real coefficients,
including with a fixed anchor as in~\eqref{eq:symmove},
one has
\begin{equation}\label{eq:interpoperators}
          r_e^{-1} H_e=\mathcal J_+(q_e^{-1}),
                    \qquad r_e^{-1} H_e^\vee=\mathcal J_-(q_e^{-1}).
\end{equation}
The formulas are compatible with the moves of
the anchors, twists and tensor products with
bundles. They hold also on the generic fibre
$B$ with support in $Y_B$ and the same $r_e$.
The two polynomial operations have rank one
for every $t$ and act by the identity on classes
supported on a finite set of closed points.
\end{prop}
\begin{proof}
On $P$ let $V_F$ be the endomorphism on the
ordinary coherent group induced by direct image
under absolute Frobenius, which is exact. Give
this group the filtration by dimensions of
support. We claim that on the part of dimension
at most $j$, $V_F-p^j$ lowers the filtration.

Modulo
classes of dimension less than $j$, a coherent class
of dimension at most $j$ is the sum of the structure
sheaves of its $j$-dimensional components with
coefficients the generic lengths. To see this
choose an affine chart at the generic point of
one component, missing all the others. A nonzero
finite-length module over the local ring there
has a copy of the residue field as a submodule,
by taking the last nonzero power of its maximal
ideal acting on the module.

The corresponding
generic section of the internal Hom from the
structure sheaf of the reduced component extends
over an open by finite presentation. Shrink to a
principal open containing that generic point.
Clear by a power of the defining form using the
finite affine gluing argument of~\eqref{eq:spreadmap},
giving a global map from a negative twist of
the component sheaf. Its kernel vanishes at
the generic point, and the cokernel has generic
length one less there. A nonzero section of the
opposite twist on the integral component identifies
its negative twist with its untwisted class
modulo lower-dimensional terms. Repetition proves
the claim about classes.

On an integral component of dimension $j$ the
direct image of its structure sheaf has generic
rank $p^j$ by the function field calculation
of Lemma~\ref{lem:uniformframes}. It is killed
by the ideal of the component, so the rank
is the generic length as an ambient sheaf.
Direct image preserves supports. This proves
the lowering assertion, and hence
\[
                       \prod_{j=0}^d(V_F-p^j)=0.
\]
The polynomial with coefficients $b_i(q_e^{-1})$
in~\eqref{eq:eulerpolys} has value
$q_e^{j-d}$ at $p^j$, the same as $r_e^{-1} X^e$.
Their difference is divisible over $\mathbb R$
by the displayed product polynomial. Apply the
identity to $[\OO_P]$. We obtain
\begin{equation}\label{eq:interpclasses}
               r_e^{-1}[H_e]=\sum_{i=0}^d b_i(q_e^{-1})[H_i]
                            \qquad\text{in } G_0(P)_\mathbb R .
\end{equation}

For a compact coefficient $U$ we may apply either
of the additive maps of coherent classes in $E$
\begin{equation}\label{eq:interpext}
 [E]\longmapsto
     \sum_a(-1)^a[\mathcal T\!or^P_a(E,U)],\qquad
 [E]\longmapsto
     \sum_a(-1)^a[\mathcal E\!xt_P^a(E,U)] .
\end{equation}
For the second map $E$ is in the contravariant
position. The groups are coherent and killed
by any ideal annihilating $U$ by computing with
local free resolutions in the first argument.
Thus the resulting classes may be taken at the
original anchor, including any specified scheme
structure annihilating $U$.
These groups vanish in degrees $>d$ and
off the support.

At points of the support the
bound follows from regularity of the ambient
local rings. More explicitly a regular system
of parameters in a regular local ring of
dimension $l$ is a regular sequence by
\cite[Lemma 106.3, tag 00NQ, p.~253]{CA}.
Its Koszul complex resolves the residue field
in length $l$. Thus Tor of a finite module with
the residue field vanishes above $l$. In the
other order a minimal free resolution of the
finite module tensored with that field has zero
differentials. Indeed one constructs the resolution
by lifting minimal sets of generators of successive
kernels, so the next relations all have entries in
the maximal ideal. Comparison by the tensor double
complex shows that the free terms above $l$ are
zero.

This proves the local bound. Additivity
in~\eqref{eq:interpext} now follows by the long
exact sequences. On $H_i$ only the terms of
degree zero occur, giving $H_i\otimes U$ and
$H_i^\vee\otimes U$, respectively. This proves
\eqref{eq:interpoperators}. Compatibility follows
since these are bundle operations on the support.

For $B$, one can restrict the ambient
identity~\eqref{eq:interpclasses} by flatness of
localization. The Frobenius direct images restrict
to the corresponding ones on $B$, as localization
at a set and at its $q_e$-th powers give the same
localization. The preceding argument with $U$
now works over $B$, including for sheaves defined
only on $B$. Equivalently, for a field of functions
of transcendence degree $j$ over
$\kappa=k(t_1,\ldots,t_s)$, the degree over the
$p$-th powers is $p^{j+s}$ by the same calculation
over $k$. Here $\dim B=d-s$ by the dominant
projection, so this gives precisely the same
normalization.
On coherent sheaves on $B$ one must in
particular allow for the factor
$[\kappa:\kappa^{q_e}]=q_e^s$ when computing
dimensions of $\kappa$-spaces after direct image
under absolute Frobenius.

Finally,
\[
           \sum_{i=0}^d b_i(t) p^{id}=1
\]
by evaluation at $p^d$. These are exactly the
ranks of both bundle operations. On a sheaf at
finitely many points filter by simple residue-field
quotients. Tensoring with a bundle multiplies each
such class by the rank. This proves the last
assertion even for nonreduced point schemes.
\end{proof}

The equalities here concern classes and need no
topology on a Grothendieck group. For example, if
$\Lambda$ is any fixed real linear functional on
the target group and $\alpha$ a supported class,
then
\begin{equation}\label{eq:eulerboth}
       \lim_{e,f\to\infty}
          \frac{\Lambda(H_e H_f^\vee\alpha)}{r_e r_f}
                    =\Lambda(\mathcal J\alpha).
\end{equation}
Indeed the expression on the left before taking
limits is the evaluation at $q_e^{-1},q_f^{-1}$
of a polynomial of degree at most $d$ in each
variable. Both iterated limits, simultaneous
limits and limits along free ultrafilters in
either index agree. This does not assert the
same interchange on cohomology ranks without
alternating signs or for a functional changing
with the indices.

\subsection{Euler length and twists}\label{sub:generic80-2}

\sectionopening{In this subsection, we apply
Proposition~\ref{prop:eulerpolys} to the alternating sum of cohomology
lengths under external twists.}

For a compact coefficient $U$ and external
line $N$ put
\begin{equation}\label{eq:hplus}
   h(U,N)=\chi(P,\mathcal J_+ U\otimes N)
         =\lim_{e\to\infty}
              r_e^{-1}\chi(P,H_e\otimes U\otimes N).
\end{equation}
Use the same expression on an arbitrary coherent
$U$ if the derived tensor with $H_e$ is intended
and is defined by a bounded vector bundle
resolution of $U$. In particular it applies to
$U=\OO_P$. In that case the equality follows
directly from~\eqref{eq:interpclasses} by the
alternating resolution. We write $\chi_\ell$
for the alternating sum of the lengths of the
cohomology groups when they are in the category
with length.

Thus for the compact coefficient on
a chosen sheet,
\begin{equation}\label{eq:projectoreuler}
 \chi_\ell\big(P,\operatorname{im}(\Pi_{\eta,A})
                           \otimes N\big)
                    =\mu(A)\ell(W) h(U,N)
                        \qquad(L=0).
\end{equation}
Indeed the projection splits, hence its cohomology
image is the cohomology of its image. Take
the alternating sum in~\eqref{eq:firstcolourrank},
absorbing the external twist in $U$. Finitely
many degrees suffice by the affine cover bound,
so the ordinary limit~\eqref{eq:hplus} gives the
ultralimit too. For the whole sheaf
$\mathcal I(W)$ use~\eqref{eq:firstwordrank}
with the identity and~\eqref{eq:ambientfamily}.

Any internal line $L$ gives the same answer:
choose a sufficiently positive
line $L''$ admitting nonzero sections both of
$L''$ and of $L''-L$. The two isomorphisms
\eqref{eq:internaliso} to twist $L''$ commute
with the colour actions, by restriction of
the module isomorphisms.

The Hilbert convention that will be used later
can be checked directly here. On any lattice of
line twists, each of the Euler expressions just
obtained has vanishing products of $d+1$ forward
differences (compare \cite{Sna60}, \cite{Kle66}). For $d+1$ generated directions choose
sections in succession avoiding the generic points
of every component of the preceding intersection.
This is possible over the infinite field. By
dimension the final intersection is empty. The
augmented Koszul complex is locally split exact,
and remains so after tensoring with the sheaf
giving the Euler length. The alternating Euler
relation is the required mixed difference identity.

For the sheaves with length this uses only the
long exact sequences of cohomology in the finite
complex. For example, break the complex from its
surjective end into short exact sequences.
All the intermediate cohomology groups remain
in finite projectives since the kernels, cokernels
and extensions do. Every line is a difference of
generated lines by high generation. With $\tau_M$
denoting translation by $M$, use
\[
  \tau_{M+N}-1=\tau_M(\tau_N-1)+(\tau_M-1),\qquad
  \tau_{-M}-1=-\tau_{-M}(\tau_M-1)
\]
to obtain the general difference identity.

The same functions agree with section lengths
at the high end of each translate of an ample
ray. For the ambient sheaf this is~\eqref{eq:highfam}.
For a compact tensor take the finite resolution
used in Theorem~\ref{th:compactcoh}. On the given
ray the external lines in those finitely many
terms become ample and dimension shifting applies
again. The result passes to projected summands.
These two properties uniquely determine the
functions, since on each translate of a single
ample ray a sufficiently high forward difference
vanishes and the resulting recurrence gives
every earlier value from the later ones.
Thus extrapolation from high ranks is exactly
Euler length at the specified twist, including
zero and negative twists.

For $U=\OO_P$ a more explicit formula is
\begin{equation}\label{eq:hilbertreduce}
          h(\OO_P,N)=[X^d]\chi(P,\OO_P(XN)).
\end{equation}
On the right use the polynomial on integral
$X$, which exists by the difference identity
and Newton interpolation. Indeed
$\chi(P,H_e\otimes N)=\chi(P,\OO_P(q_e N))$
by~\eqref{eq:frobtwist} and perfectness of $k$,
so taking the normalized limit gives the top
coefficient. If $N$ is very ample this number
is positive: take $d+1$ independent
forms in a common positive multiple of $N$
giving a finite projection to $\mathbf P^d$ by
the dimension drop and homogeneous finiteness
argument of Section~\ref{sec:cohfactor}, without
a prescribed point. Their monomials of degree
$m$ give at least $\binom{m+d}{d}$ independent
sections on this subsequence of twists. High
acyclicity proves strict positivity.

Finally, for the full zero fibre let
\begin{equation}\label{eq:standardentry}
         b(U,N)=\sum_{i=0}^s (-1)^i\binom{s}{i}
                                      h(U,N-iT).
\end{equation}
It gives the derived restriction Euler value
in the parameter directions. The Koszul terms
of the resolution on $P$ are the alternating
twists in this expression. On a supported tensor
the terms compute the alternating sum even if
the parameter homology on that tensor is nonzero.
The derived formula has a useful consequence
for the class~\eqref{eq:twistrow}.

If $L$ is any
$\Gamma$-invariant linear functional on the
coefficient module, the rule
\[
                  [a,U,v]\longmapsto b(U,N)L(v)
\]
annihilates $\zeta$ for every $N$. In fact
$h(U,N)L(v)$ respects the move relations by
invariance and is additive at each anchor. The
displayed functional is obtained from it by acting
on classes with
$(1-T^{-1})^s=(-T^{-1})^s(1-T)^s$.
The same assertion holds after twisting or
applying either of the normalized bundle
operations, since these commute with $T$.
For coefficient functions on the probability
space the invariant functional is integration.
On the full sequence quotient use the ultralimit
of the integrals, which is well defined by the
$L^2$ bound on a probability space.

\subsection{An ordinary limit for the scalar dimensions}\label{sub:generic80-3}

\sectionopening{In this subsection, we prove convergence in each degree of
the normalized dimensions and ranks for the fixed external tests of
Proposition~\ref{prop:firstwords}.}

Interpolation on coherent classes gives alternating sums. For the fixed
external morphisms in Proposition~\ref{prop:firstwords}, we can also treat
the individual cohomology groups. The argument requires the morphism to be
independent of the Frobenius exponent.

\begin{prop}\label{prop:rankconvergence}
Let $U$ be a compact coefficient, a line on $P$,
or the structure sheaf of a parameter scheme $P'$
of Corollary~\ref{cor:ambientfamily} tensored with
such a line. For fixed $i$ there is a number
$v_i(U)$ such that for every fixed internal line $L$
\begin{equation}\label{eq:rankconvergence}
   r_e^{-1}h^i(P,G_e(L)\otimes U)=v_i(U)+O_{i,L,U}(q_e^{-1}).
\end{equation}
The same holds for the ranks of the maps on
cohomology induced by a fixed external arrow
$U\to U'$ among these tests, with a limit depending
on the arrow and $i$.
\end{prop}
\begin{proof}
Suppose $d\ge1$. If $Q$ is coherent with
$\dim\operatorname{supp}Q\le d-1$ and $N$ is a fixed line,
then
\[
                   h^i(P,(F_P^e)_*Q\otimes N)
                                      =O_{Q,N,i}(q_e^{d-1}).
\]
Choose $m$ with $N+mH$ very ample and use
the augmented coordinate resolution with power
$m$ as in Corollary~\ref{cor:ambientfamily}.
Its terms after deleting the initial term are
acyclic for large $e$, by high vanishing for
$Q$ in each of the finitely many very ample
directions. Their section counts satisfy the
bound by~\eqref{eq:sectbound}. This proves
the claim in all degrees.

Take a fixed injection $V\to V'$ with cokernel
$Q$ of this kind. Suppose $V_e=(F_P^e)_*V$ and
$V'_e=(F_P^e)_*V'$ have zero higher Tor against
$U$ for every $e$.
We claim that on passing from
$H^i(P,V_e\otimes U)$ to $H^i(P,V'_e\otimes U)$
the kernel and cokernel have dimensions
$O(q_e^{d-1})$.

Resolve $U$ by finite sums of line twists and
truncate to positions $-c-2,\ldots,0$, where $c$
is the number of affine opens in a fixed affine
cover. Tensor the truncated resolution with
the three terms of the short exact sequence
after Frobenius direct image. This gives a short
exact sequence of complexes since the terms of
the resolution are locally free. For each of
the first two complexes the possible extra
homology is only in degree $-c-2$. Its cohomology
on $P$ contributes in total degrees at most
$-3$. Thus in nonnegative degrees hypercohomology
is the ordinary cohomology of the degree-zero
tensor.

For the third complex every term has
cohomology of dimension $O(q_e^{d-1})$ by the
preceding estimate. The finite affine double
complex, taking cohomology in that direction
first, gives the same bound on its total
cohomology. The long exact sequence in degrees
$i-1,i$ proves the claim, including when $i=0$.
No Tor vanishing for the third term is required.

Take the two injections
\[
       \OO_P(-uL')^{p^d}\xrightarrow{v}G_1(0),
            \qquad
       \OO_P(-uL')\xrightarrow{h^u}\OO_P
\]
of Lemma~\ref{lem:uniformframes}, using one fixed
chart. Both are generically isomorphisms, so
are injections by torsion-freeness of the sources.
After direct image their sources and targets are
sums of $G_e$ or $G_{e+1}$ of fixed lines. They
have the Tor vanishing just required, by freeness
on the compact locus, by local freeness of the test
when it is a line, and for a parameter quotient by
the individual Koszul resolutions of
Corollary~\ref{cor:ambientfamily}.
Writing $h_e=h^i(P,H_e\otimes U)$, compare both
targets with the same source, using $p^d$ copies
of the second injection.

We obtain
\[
                |h_{e+1}-p^d h_e|\le C q_e^{d-1}.
\]
Dividing by $r_{e+1}=p^dr_e$,
$|r_{e+1}^{-1}h_{e+1}-r_e^{-1}h_e|\le C/(p^d q_e)$. Summing a geometric
series, as in \cite{Mon83}, gives~\eqref{eq:rankconvergence} with
$L=0$. For general $L$ compare the injections
of $L$ and $\OO_P$ into a common high twist
of $\OO_P$ as in~\eqref{eq:projectoreuler}.
The same error estimate shows that the normalized
limit is unchanged and the rate persists.

For a fixed external arrow the maps above give
commuting squares on the cohomology groups.
If $v f=f' u$ in such a square with horizontal
arrows $f,f'$, then
\[
        \operatorname{rk} f-\dim\ker v
           \le\operatorname{rk} f'
           \le\operatorname{rk} f+\dim\operatorname{coker} u .
\]
This follows by restricting $v$ to the image
of $f$ and using the quotient of the target
of $u$ by its image. Hence the same recurrence
and comparison apply to ranks. For $d=0$ the
integral scheme is a point over $k$ and the
assertions are immediate.
\end{proof}

In particular the scalar limits in
\eqref{eq:firstcolourrank} are ordinary limits.
The functor producing the actions still uses
the ultrafilter. One cannot remove it in this
way on arbitrary families of arrows. For example,
a sequence alternating identity and zero on
families of positive constant normalized dimension
has no ordinary limit of normalized ranks.

\subsection{Negative twists of the first families}\label{sub:generic80-4}

\sectionopening{In this subsection, we deduce the vanishing
in~\eqref{eq:firstnegative} from growth estimates for the cohomology of
negative twists.}

For any ample line $N$ one has
\begin{equation}\label{eq:firstnegative}
               H^i(P,\mathcal I^L(W)\otimes(-N))=0
                                                   \qquad(0\le i<d).
\end{equation}
Indeed, for every coherent $V$,
\[
                 h^i(P,V\otimes(-aN))
                              =O_{V,N,i}\big((1+a)^i\big)
                                                     \quad(a\ge0).
\]
Pass to a very ample multiple and split into
the finitely many residues. In the very ample
case take a section of $N$ which injects on $V$,
as in the proof of~\eqref{eq:sectbound}. The
zeroth cohomology is bounded by $h^0(P,V)$.

For $i>0$ each step from $-(a-1)N$ to $-aN$
increases the $i$-th dimension by at most the
$(i-1)$-st dimension of the corresponding twist
of the fixed hyperplane quotient. Induction and
summation prove the assertion. Apply this with
$a=q_e$ and $V=L$ inside~\eqref{eq:ambientfamily}.
Dividing by $r_e$ gives zero limiting length
for $i<d$, proving~\eqref{eq:firstnegative}.
For $r$ parameter equations as in
Corollary~\ref{cor:ambientfamily} the same
vanishing holds on $P'$ in degrees $i<d-r$.
The terms of the Koszul resolution are in
homological positions $0$ through $r$, with
negative twists by ample lines $N+jT$, since
$T$ is generated.

There is a distinction for the word arrays.
An error of order $q_e^{d-1}$ may survive
in~\eqref{eq:tailfam}. Nevertheless the algebra
with all denominators of~\eqref{eq:widewords}
has the same negative vanishing on $P$ and its
parameter restrictions.

Choose a positive integer $v$ with $vN$ very
ample. Take a finite map $\pi:P\to\mathbf P^d$
from $d+1$ sections of $vN$ with no common
zero as in the proof of~\eqref{eq:hilbertreduce}.
For a fixed length $j$ and fixed denominator
$b$ of degree $a$, write $q_e=vm+r$ with
$0\le r<v$. Before adjoining the tensor factors,
the scalar cohomology of the numerator at external
twist $-N$ is that of
\[
           V_r(-m),\qquad
           V_r=\pi_*\OO_P\big((a-6tj)H-rN\big)
\]
on $\mathbf P^d$, with twists by its hyperplane
line. This uses~\eqref{eq:ambientfamily} and
finite direct image
\cite[Lemma 2.4, tag 089W, p.~3]{COH}.

Each $V_r$ is coherent torsion-free by dominance
and integrality. On a common principal open of
a homogeneous polynomial $h\ne0$ the finitely
many sheaves are free. Indeed choose bases over
the function field and shrink by finite presentation.
Clear the bases and inverses by a common power
$h^w$, obtaining factorizations
\[
          V_r\longrightarrow\OO_{\mathbf P^d}(l)^{n_r}
                     \longrightarrow V_r(2l),
           \qquad l=w\deg h ,
\]
with composite $h^{2w}1$, by the same argument
as in Lemma~\ref{lem:uniformframes}. After twist
by $-m$ the middle term has zero cohomology
in all degrees $i<d$ for $m>l$ by
\cite[Lemma 8.1, tag 01XT, p.~16]{COH}.

Consequently internal multiplication by
$\pi^*h^{2w}$ kills the corresponding lower
groups for all sufficiently large $e$. Multiply
this section by one nonzero section of $a'H-2lvN$
for $a'$ sufficiently large. The result is a
nonzero form $s'$ of degree $a'$ in $H$.
The transition from denominator $b$ to $bs'$
thus kills the lower cohomology in the family
on a tail.

In this argument the fixed map of
internal multiplication acts as indicated in
\eqref{eq:ambientfamily}, by the comparison of
the high section complexes. Filtered colimits
commute with the finite affine cohomology
calculation. This proves negative vanishing
after all denominators are allowed, then after
summing over lengths. The parameter conclusion
follows by the same Koszul argument as before.
No negative vanishing assertion about the
smaller word algebra is needed here.

\section{The distinguished sheet and the finite relations}\label{sec:receiving}

\sectionopening{In this section, we evaluate the Euler operations of
Section~\ref{sec:twoeuler} on the distinguished component and lift the
resulting relations to a free module.}

We regard the complex left $A$-modules of Section~\ref{sec:markedrow} as
$\mathbb R[\Gamma]$-modules by restriction of scalars from $A=\C[\Gamma]$.
Define a right
$\mathbb R[\Gamma]$-module $\mathcal L_{\rm cov}$
on the symbols $\alpha=(a,U)$ with the incidence
anchors of Section~\ref{sec:incidencerow}. The
sheaf $U$ is coherent on the reduced closure of
$a$, viewed on $P$. Use additivity for exact
sequences at a fixed anchor and the relation
\begin{equation}\label{eq:rightmove}
      (b,U)=(a,U)m_P(a,b)\qquad
       (a\le b,\ U\text{ on the closure of }b).
\end{equation}
We take all right translates.

For every complex
left $A$-module $V$ the group of classes with coefficients in $V$ is identified
with
\[
                  \mathcal L_{\rm cov}
                             \otimes_{\mathbb R[\Gamma]} V .
\]
Indeed $(a,U)\otimes v\mapsto [a,U,v]$ respects
the displayed relations by~\eqref{eq:symmove}.
The reverse assignment respects exactness and
the same moves and is complex linear through $V$.
An auxiliary coherent tensor carried on a thickening
of a reduced closure can be evaluated by a finite
filtration killed on the successive factors by
the ideal of the closure. When applied to it, a
functional additive on such sheaves is independent
of the filtration, by refinement with intersections.

\subsection{Comparison of the sheet indices}\label{sub:generic81-1}

\sectionopening{In this subsection, we compute the group element relating two
local trivializations on the intersection in
Proposition~\ref{prop:markintersection}.}

Let $z$ be the generic point of $Z_*$, and use
$\epsilon$ of~\eqref{eq:markedread}. The scheme
$Z_*$ is integral by the choice of smooth
component in Section~\ref{sec:freecover}. When
a closure of $a$ meets it at $y$, we have
\begin{equation}\label{eq:readratio}
        m_P(z,y)m_P(a,y)^{-1}
             =\epsilon(z)^{-1}\epsilon(a)
\end{equation}
by using~\eqref{eq:markedread} on both
specializations. In general, if $\eta_z,\eta_a$ are the initial sheet
indices, the left translation carrying the sheet continued from $a$ to that
continued from $z$ is
\[
                 \gamma=\eta_z\epsilon(z)^{-1}
                                   \epsilon(a)\eta_a^{-1}.
\]

This formula holds over the entire intersection.
It also holds on its nilpotent thickenings since
only the topological sheet change is involved.
We take
\begin{equation}\label{eq:preferredsheet}
       \eta_z=\epsilon(z),\qquad \eta_a=1
\end{equation}
for the evaluation of one symbol at the distinguished component. Thus
$\gamma=\epsilon(a)$. Taking $\eta_z=\eta_a=1$ instead introduces the common
factor $\epsilon(z)^{-1}$ on the left.

For a real linear combination $J$ of products of
bundle operations near $Y_P$ define
\begin{equation}\label{eq:rowfunctional}
         I^J_{(a,U)}=
         \chi\big(Z_*,(J|_{Z_*}) L i_*^* U\big)\,
                                                  \epsilon(a)
                             \in \mathbb R[\Gamma].
\end{equation}
Here $i_*:Z_*\to P$ is the inclusion as in
Proposition~\ref{prop:incidencemark}. The value is
zero for disjoint support. The derived expression
means the alternating Tor class and its product
with the indicated bundles. It is finite by the
local resolution argument of~\eqref{eq:interpext}.
The map extends to a right module homomorphism
$\mathcal L_{\rm cov}\to\mathbb R[\Gamma]$.
Indeed additivity follows from the Tor sequence
and the move relation follows by~\eqref{eq:markedread}.
Since the operations in question are locally
free on the support they can be applied before
or after the derived restriction.

\subsection{The two colours on the derived restriction}\label{sub:generic81-2}

\sectionopening{In this subsection, we combine the projections of
Theorem~\ref{th:firstcolour} on the derived restriction to $Z_*$.}

Denote colours by $A_1,C_1$ in this calculation.
For an anchor $a$ and a sheaf $U$ on its closure
use the image $M$ of $\Pi_{\eta_a,A_1}$ on
$\mathcal I(W)\otimes U$. On the right module
$\OO_{Z_*}\otimes\mathcal B$ use left multiplication
by $E_{\eta_z,C_1}$. Denote the map induced by this
right module endomorphism on
\begin{equation}\label{eq:marktor}
          \mathcal T_l=
       \mathcal T\!or_l^{\mathcal B}
                      (\OO_{Z_*}\otimes\mathcal B,M)
\end{equation}
by $p_{C_1}$. For $N$ an external line on $P$ set
\[
       \mathfrak e_{C_1}(M,N)=
              \sum_l(-1)^l\chi_\ell
                   \big(P,(\operatorname{im}p_{C_1}|_{\mathcal T_l})
                                                        \otimes N\big).
\]
Here the image notation refers to the induced
endomorphism on the indicated Tor sheaf. We will
verify that the maps on these groups are projections
and that the Euler lengths exist.

\begin{prop}\label{prop:markintersection}
For the choice of sheets in~\eqref{eq:preferredsheet} one has
\begin{equation}\label{eq:measureintersection}
       \mathfrak e_{C_1}(M,N)
        =\ell(W)\mu(C_1\cap\epsilon(a) A_1)
              \chi\big(Z_*,(\mathcal J_+|_{Z_*})
                                  L i_*^*(U\otimes N)\big).
\end{equation}
The expression is zero for disjoint supports. For other initial sheet
indices, replace $\epsilon(a)$ by the translation $\gamma$ computed above.
\end{prop}
\begin{proof}
The assertion can be computed on $P$ since a
sheaf on the mark has the same cohomology as its
closed pushforward by the affine cover computation.
Near any point of $Z_*$ take a finite free
resolution of $\OO_{Z_*}$ over $\OO_P$.

It exists by regularity there and the proof
of~\eqref{eq:interpext}. A resolution at the
stalk gives one on an open by finite presentation
and coherence of the finitely many homology
sheaves. Tensoring on the right with $\mathcal B$
gives a resolution by free right $\mathcal B$-modules,
by its flatness on a neighbourhood of the mark.
For any left coefficient module, tensoring that
resolution over $\mathcal B$ with the module
therefore computes the same Tor groups as the
original ordinary resolution with that module.
These identifications are canonical by lifting
identities between free resolutions and lifting
their differences to homotopies, on sufficiently
small affine opens. Away from $Z_*$ both Tor
sheaves are zero.

Apply this first to $\mathcal I(W)\otimes U$.
By ordinary flatness of $\mathcal I(W)$ near
the mark, its groups are
\begin{equation}\label{eq:firstmarkgroups}
              \mathcal I(W)\otimes V_l,\qquad
              V_l=\mathcal T\!or_l^P(\OO_{Z_*},U).
\end{equation}
These coherent $V_l$ are killed by both ideals,
of $Z_*$ and of the closure of $a$. This follows
by resolving either argument, with the equality
of the results given by the tensor double complex.
In particular only finitely many $l$ contribute.
The splitting defining $M$ gives a splitting on
\eqref{eq:firstmarkgroups}. The induced projector
is precisely the action there of $E_{\eta_a,A_1}$.

Indeed take on a small open a lift of that section
to $\mathcal B$. On the ordinary resolution tensored
with $\mathcal I(W)\otimes U$ use its action on
$\mathcal I(W)$. This gives the required map of
ordinary complexes because the original differentials
are scalar matrices. Its action on homology factors
through the quotient on the closure of $a$. The
ordinary calculation agrees with the map induced
by the module projection since the comparison is
natural for left module arrows.

For the map from the right module in the
pairing, take a local lift of $E_{\eta_z,C_1}$
to $\mathcal B$ and act by left multiplication
on the free right factors of the resolution.
This is a right module arrow of complexes
lifting the indicated endomorphism.
After tensoring, it acts on the same left factor
$\mathcal I(W)$ in~\eqref{eq:firstmarkgroups}.
The resulting action is independent of the lift
since $V_l$ is killed by the ideal of the mark.
Both calculations thus agree on overlaps. In
particular the two actions on~\eqref{eq:firstmarkgroups}
are the compact actions of the corresponding
sections on the scheme intersection itself.
The splitting on the left is respected by
the action from the right module, also directly
by functoriality of the module Tor.

On the intersection~\eqref{eq:wordshift} changes
the first section into $E_{\eta_z,\gamma A_1}$
on the sheet continued from $z$. Thus the two
actions are members of one Boolean family on
\eqref{eq:firstmarkgroups}, and their product is
the projection for $C_1\cap\gamma A_1$. This proves
the claim about projections on~\eqref{eq:marktor}.
Apply~\eqref{eq:projectoreuler} with $U=V_l$, then
sum with signs over $l$. Tensoring by the
restricted operations and by $N$ commutes with
the calculation of these groups. The result is
\eqref{eq:measureintersection}.
\end{proof}

In particular the joint colour formula concerns
all the supported coherent tests. It does not
require that their ordinary intersections with
the mark consist of points. If the test and
the scalar twists are taken in the Grothendieck
group, the formula extends by the alternating
sum and the long exact sequences. The same
calculation applies when a bundle multiplying
$U$ is given only near its support, since the
product extends canonically by zero off that
support.

\subsection{The free lift}\label{sub:generic81-3}

\sectionopening{In this subsection, we lift the identity~\eqref{eq:readpoint}
to the free module of Section~\ref{sec:markedrow} and retain the terms in the
relation module.}

Use $I=I^{\mathcal J}$ and $\Delta=(1-T)^s$
on $\mathcal L_{\rm cov}$. By
Proposition~\ref{prop:incidencemark} and the
finite-point assertion of
Proposition~\ref{prop:eulerpolys},
\begin{equation}\label{eq:readpoint}
       (I\otimes 1)\zeta=\lambda_*[q_*]\quad
            \text{in }\mathcal H,\qquad
             \lambda_*=(-1)^{m+1}e_V r_0 b_0\ne0 .
\end{equation}
Indeed the group element $\epsilon(a)$ in~\eqref{eq:rowfunctional},
with the choice~\eqref{eq:preferredsheet}, acts on the
coefficient just as in $\mathscr D_P$. Apply both bundle operations
after the restriction, then take the ordinary
Euler number on $Z_*$. Their ranks are one on the
pulled point class, including all its multiplicities.
The restrictions of the individual terms in a presentation of $\zeta$ need
not be point classes. We therefore use the equality of classes with
coefficients before applying either operation.

Pick a finite expression
\[
   \widetilde\zeta=\sum_i\alpha_i\otimes m_i\in
   \mathcal L_{\rm cov}\otimes_{\mathbb R[\Gamma]}\mathcal F
\]
lifting $\zeta$ with the free module of
Section~\ref{sec:markedrow}. We may take all
$\alpha_i$ to be single symbols and absorb
scalars and right translations in the $m_i$.
Define $a_*=\sum_i I_{\alpha_i}m_i$.
Then for finitely many further symbols $\beta_l$
and elements $r_l'\in\mathcal F$ we have
\begin{equation}\label{eq:freerows}
 \begin{aligned}
   \Delta\widetilde\zeta
        &=\sum_l\beta_l\otimes r_l',
              &\qquad (r_l')_l&=E_0D,\\
           a_*&=\lambda_* q_*+E_1D
 \end{aligned}
\end{equation}
for finite matrices $E_0,E_1$ over $A$, where $D\in A^{s\times d}$ and $E_1\in A^{1\times s}$.

By~\eqref{eq:twistrow}, $\Delta\widetilde\zeta$ maps to zero on passing to
$\mathcal H$. Right exactness of the tensor product therefore expresses it as
a finite sum with coefficients in the relation module $\mathcal R$. Each
coefficient is a left $A$-linear combination of the vectors $D_{l,\bullet}$.
The second identity
follows from~\eqref{eq:readpoint} and the definition
of $\mathcal H$. Fix also one finite verification
of the first equality in the tensor presentation,
using the moves, twists, linear combinations and
exact sequences involved there. Such a verification
exists since a relation in the algebraic presentation
is a finite sum of generating relations. All
symbols and matrices in~\eqref{eq:freerows} and
this finite list of relations are fixed before
choosing any colours or dimensions of step functions.

For approximate solutions we retain both $E_0D$ and $E_1D$ with their fixed
coefficients. Thus the lift need not be fixed by the twist, and the estimate
for $q_*$ includes the error from $E_1D$.

\section{A dimension-independent estimate on step functions}\label{sec:stepnorm}

\sectionopening{In this section, we express the norm
limit~\eqref{eq:markednorm} as an estimate uniform in the dimension of the
values of a step function.}

Fix the data of~\eqref{eq:freerows} and let $d_0$ be the number of columns of
$D$. A step function is a Borel function of finite range on $\Omega_{\rm
ar}$.
Write $f=(f_j)_{1\le j\le d_0}$ for a column of
step functions with values in $\C^b$, $b\ge1$
arbitrary. For $v\in\mathcal F$, put
\[
                \Psi_f(v)=U(v)f .
\]
On values we use the real inner product of
$\C^b=\mathbb R^{2b}$; thus $\Psi_f$ is real linear and equivariant.
Let $\|\cdot\|_{p}$ on functions have its usual
meaning with the pointwise Euclidean norm and the
probability measure $\mu$, including the essential
supremum for $p=\infty$.

Adjoin to $(m_i)$ the $d_0$ standard basis elements of $\mathcal F$ with zero
symbols in $\widetilde\zeta$. Adjoin to $(r_l')$ the vectors $D_{l,\bullet}$
with zero symbols $\beta_l$. For each zero symbol take the zero sheaf at a
fixed anchor. The identities~\eqref{eq:freerows} still hold after adjoining
an identity block below $E_0$.

\begin{theorem}\label{th:stepequivalence}
At any one fixed test of Section~\ref{sec:markedrow},
the limit~\eqref{eq:markednorm} is equivalent to
the following estimate. For every $\delta>0$
there is $K_\delta<\infty$ such that for every
$b$ and $f$ as above,
\begin{equation}\label{eq:steprequired}
 \|\Psi_f(a_*)\|_1\le
       \delta\sum_i\|\Psi_f(m_i)\|_\infty
            + K_\delta\sum_l\|\Psi_f(r_l')\|_\infty .
\end{equation}
For sufficiency the added zero symbols may be
omitted. One can also put any fixed nonnegative
finite weights on the terms on the right for
that implication.
\end{theorem}
\begin{proof}
\emph{Necessity.}
The estimate~\eqref{eq:requiredcolumn} holds by
Section~\ref{sec:markedrow}.

It extends to every
finite $b$ with the same constants, by applying
it separately to each coordinate and taking
Euclidean norms of the resulting lists. With
\eqref{eq:freerows} this gives
\[
 \|\Psi_f(a_*)\|_1\le
   |\lambda_*|\epsilon\|f\|_2+
   \big(|\lambda_*| B_\epsilon+\|U(E_1)\|\big)\|U(D)f\|_2 .
\]
Here and for finite matrices the Hilbert operator
norm is unchanged on repeating the action on a
finite direct sum. On a probability space the two
$L^2$ norms on the right are bounded by the two
corresponding sums of suprema in~\eqref{eq:steprequired},
by the choice of the additional basis elements and coordinate forms. Choose
$\epsilon=\delta/|\lambda_*|$.

\emph{Simultaneous averaging of squared norms.}
Conversely take first a scalar step column $f$
and the fixed finite set $\mathcal E=\{a_*,m_i,r_l'\}\subset\mathcal F$. We may use bounded
everywhere representatives. Let $\mathcal T$ be the
group of measure-preserving Borel automorphisms
commuting with the $\Gamma$-action. In the real
Hilbert direct sum of $|\mathcal E|$ copies of $L^2$
consider the closed convex hull of the simultaneous
translates by $\mathcal T$ of
\[
                      (|U(v)f|^2)_{v\in\mathcal E}.
\]
It has a unique point of minimum norm. Indeed a
minimizing sequence is Cauchy by the parallelogram
identity applied to each pair and the lower
bound for the norm of the midpoint. The same
identity gives uniqueness. The point is fixed
under all the automorphisms and so has constant
coordinates by Proposition~\ref{prop:colour}(2).
Since the integral of each coordinate is fixed
throughout the hull, these constants are
$\|U(v)f\|_2^2$.

Fix $\epsilon>0$ and a positive integer $n$.
Take a finite symmetric $S\subset\Gamma$ containing the identity and the
supports of all the coefficients of all $v\in\mathcal E$. Approximate the
point of minimum
norm above by a finite convex combination with
weights $p_j$ and transformations $\tau_j\in\mathcal T$.
Put
\[
            F(\omega)=\big(\sqrt{p_j}\,
                                  f(\tau_j\omega)\big)_j ,
\]
regrouped into $d_0$ entries. This is a step
column in a possibly larger value dimension. For
every $v\in\mathcal E$ the pointwise squared norm
of $U(v)F$ is exactly the convex combination on
the corresponding coordinate, by commutation
with the group.

Consequently we can arrange
\[
 \left|\ |(U(v)F)(\omega)|-\|U(v)f\|_2\ \right|\le\epsilon
       \quad(v\in\mathcal E,\ \omega\notin B),
       \qquad \mu(S^n B)<\epsilon ,
\]
where $S^n B=\bigcup_{\gamma\in S^n}T_\gamma B$.
Indeed use the threshold $\epsilon^2$ for the
squared norms, Chebyshev's inequality and the
finite union bound, making the approximating error
arbitrarily small after fixing $S,n$.

\emph{A cutoff preserving the group action.}
Let $r$ be the least number of $S$-steps from
$B$ divided by $n$, capped at one and taken
to be one if there is no path. It is a step
function since its sublevel sets below one are
finite unions of translates of $B$. It vanishes
on $B$, equals one off $S^nB$, and changes by
at most $1/n$ on each $S$-step. Use the column
$f'=rF$. Thus the cutoff is placed on each
generator of the free module, so
$\Psi_{f'}$ still intertwines the group actions.
For $v=\sum_{j,\gamma}v_{j,\gamma}\gamma e_j$
write $|v|_1=\sum_{j,\gamma}|v_{j,\gamma}|$,
where $e_j$ denotes the $j$-th standard basis vector of $\mathcal F$.

On our
finite list
\[
        \|U(v)f'-rU(v)F\|_\infty
                  \le n^{-1}|v|_1\max_j\|f_j\|_\infty .
\]
In fact the difference for one monomial carries
the factor $r(T_\gamma^{-1}\omega)-r(\omega)$,
and each entry of $F$ has pointwise norm at
most the maximum shown. Hence for $v$ on the
right of~\eqref{eq:steprequired},
\[
     \|U(v)f'\|_\infty\le
               \|U(v)f\|_2+\epsilon+
                         n^{-1}|v|_1\max_j\|f_j\|_\infty .
\]
For $a_*$ the integral of the pointwise norm
is bounded below by
\[
 (1-\epsilon)(\|U(a_*)f\|_2-\epsilon)
              -n^{-1}|a_*|_1\max_j\|f_j\|_\infty
\]
for $0<\epsilon<1$, by integrating off $S^nB$
when the first term is positive.

Apply~\eqref{eq:steprequired} to these columns.
Let $n\to\infty$ and $\epsilon\to0$ with new
approximants, keeping $\delta,K_\delta$ fixed.
We obtain
\begin{equation}\label{eq:rowl2}
        \|U(a_*)f\|_2\le
           \delta\sum_i\|U(m_i)f\|_2+
                     K_\delta\sum_l\|U(r_l')f\|_2 .
\end{equation}
Truncation and quantization give density of step
columns in $L^2$, and all finitely supported
matrix operators are bounded. This proves
\eqref{eq:rowl2} for all scalar $L^2$ columns.

\emph{Evaluation at the distinguished chamber.}
Substitute~\eqref{eq:freerows} in~\eqref{eq:rowl2}.
Writing $E_{0,l}=(E_0)_{l,\bullet}$ gives
\[
 \begin{aligned}
   |\lambda_*|\|U(q_*)f\|_2
       &\le \delta\sum_i\|U(m_i)\|\ \|f\|_2\\
       &\quad+
       \left(\|U(E_1)\|+
            K_\delta\sum_l\|U(E_{0,l})\|\right)\|U(D)f\|_2 .
 \end{aligned}
\]
As $\lambda_*\ne0$, choosing $\delta$ sufficiently
small gives~\eqref{eq:requiredcolumn} for every
prescribed $\epsilon>0$. This is equivalent to
\eqref{eq:markednorm}. The argument for sufficiency
continues to hold when fixed weights are inserted
in the finite sums. Extra terms with a fixed
multiple of $\sum_j\|\Psi_f(D_{j,\bullet})\|_\infty$
can also be included since these coordinate forms belong to the enlarged list.
\end{proof}

\paperpart{Angular cuts and slicings}\label{part:generic12}

\section{Ordered parameters and vector measures}\label{sec:stepmeasures}

\sectionopening{In this section, we reduce the estimate of
Section~\ref{sec:stepnorm} to a pairing with finitely additive vector
measures after ordering the linear factors.}

We separate the identities for the finitely many classes with coefficients
in~\eqref{eq:freerows} from the estimates on diagrams used to compare them.

\subsection{Ordering the parameters}\label{sub:generic83-1}

\sectionopening{In this subsection, we factor the parameter form into linear
factors and derive the twist identities~\eqref{eq:orderedtwists}.}

Regard a point of $\mathbf P^s$ as the line of a
binary form $\sum_{i=0}^s u_i X^{s-i}Y^i$.
Take the morphism
\begin{equation}\label{eq:orderedmap}
   \rho:(\mathbf P^1)^s\longrightarrow\mathbf P^s,
      \qquad ([x_i:y_i])_{i=1}^s
                  \longmapsto\left[\prod_i(x_i X+y_i Y)\right].
\end{equation}
It is finite locally free of rank $s!$. To verify
this fix $s+1$ distinct rational points on the
binary projective line. The opens where the form
does not vanish at a specified one cover, since
a nonzero degree $s$ form cannot vanish at all
of them. Change coordinates there so that this
point is $[1:0]$.

The form has a unique monic
representative as a polynomial in $X$ at $Y=1$.
All the factors then have invertible leading
coefficient in local trivializations. Ordered factorization
is represented by adjoining a first root by its
monic equation, dividing by the corresponding
monic linear factor and repeating on the quotient.
Indeed polynomial division by each monic factor
is valid over every commutative ring, so this
represents precisely the desired coordinate
identities over the whole chart. The successive
free ranks are $s,s-1,\ldots,1$. This argument
includes repeated roots, also if $p$ divides $s!$.

On the base change to $P$, also after taking any
further product of projective spaces, let $U_i$ be
the line of the $i$-th pencil and denote the map
back to $P$ by $\varpi$. Write the same letters
for the twists. Then
\begin{equation}\label{eq:orderedtwists}
      \varpi^*T=\prod_{i=1}^s U_i,\qquad
       (1-U_i)^2=0,\qquad
       \left(1-\prod_{i=1}^s U_i\right)^s
                               =s!\,\mathfrak D,\qquad
       \mathfrak D=\prod_{i=1}^s (1-U_i).
\end{equation}
The first equality is an identity of lines in
multiplicative notation, from the multidegrees
in~\eqref{eq:orderedmap}.

The remaining equalities
are on additive classes, whenever the projections
give the ordinary twists and the locally split
Koszul complexes give the corresponding additive
relations. Indeed the two sections of each pencil
have no common zero. Their augmented complex with
terms of twists $0,1,2$ gives the second equality.
Expand using the commuting square-zero elements
$1-U_i$. Only products selecting one distinct
linear factor from each of the $s$ copies can
survive. The identity is integral. It introduces
no factor into~\eqref{eq:readpoint}.

Another consequence concerns a choice of parameters
over a Laurent field $K_1=k((z))$. For any finite
number of entries we can choose $a_{ij}\in z k[[z]]$
algebraically independent over $k$. Indeed this
ideal is uncountable even on series with coefficients
zero and one, whereas at each step the elements
algebraic over the countable field generated so
far form a countable set. For each $1\le i\le s$ choose $a_i=a_{i,j(i)}$ and put
\begin{equation}\label{eq:orderedarc}
        1+\sum_{i=1}^s\alpha_i u^i
                              =\prod_{i=1}^s(1+a_i u).
\end{equation}

These $\alpha_i$ lie in $zk[[z]]$ and are
algebraically independent over $k$, since the
$a_i$ are integral over the ring generated by
the $\alpha_i$ by the monic equation with these
elementary symmetric coefficients. Thus
$t_i\mapsto\alpha_i$ embeds $\kappa$ in $K_1$.
The corresponding incidence equations are
$u_i=\alpha_i u_0$, with $u_0$ invertible on
this fibre in a local trivialization. One must distinguish
the ordered entries $a_i$ from the coefficients
$\alpha_i$.

\subsection{The finite pairing criterion}\label{sub:generic83-2}

\sectionopening{In this subsection, we pair the relations of
Section~\ref{sec:receiving} with vector measures to obtain the functional
in~\eqref{eq:chargepair}.}

Fix the finite verification of~\eqref{eq:freerows}.
Use a group of additive classes with commuting
automorphisms $U_i$ satisfying~\eqref{eq:orderedtwists}
and distinguished objects $E$ giving classes $[E]$.
Denote the product automorphism by $U_{\rm all}$.
Write $m(E)\ge0$ for a finite size on objects.
The hypotheses below concern evaluations on all
objects in a specified collection. Expressions
on sums and differences of classes refer to
linear extension of the evaluations. For a
finite-dimensional real Euclidean space $V$,
a $V$-valued charge on the colours means a
finitely additive map $S$ vanishing on null
sets. Write
\[
      |S|=\sup_{\mathcal A}\sum_{A\in\mathcal A}|S(A)|,
\]
using finite Borel partitions.

For a step function
$g$ with values in $V$, its pairing with $S$ is
\[
     \int\langle g,dS\rangle
             =\sum_{v\in g(\Omega_{\rm ar})}
                               \langle v,S(g^{-1}(v))\rangle .
\]
This is linear in each variable, by passing to
a common partition, and
$|\int\langle g,dS\rangle|\le\|g\|_\infty|S|$.

\begin{prop}\label{prop:pairingcriterion}
For a column $f$ of Section~\ref{sec:stepnorm}
use $V=\mathbb R^{2b}$ and choose
\[
       u=\frac{\Psi_f(a_*)}{|\Psi_f(a_*)|}
          \ \text{on its nonzero set},\qquad u=0
          \ \text{elsewhere}.
\]
Suppose for each of the finitely tested symbols
$\alpha$ there are charges $S_E(\alpha)$, additive
in the class of $E$, satisfying the following
conditions.
\begin{enumerate}
\item They respect the exact sequence relations of
the finite verification and satisfy
\begin{equation}\label{eq:chargemove}
 \begin{aligned}
   S_E(\alpha\gamma,A)&=S_E(\alpha,\gamma A),\\
   S_{U_{\rm all}E}(\alpha,A)&=S_E(T\alpha,A).
 \end{aligned}
\end{equation}
Use these identities also on the twists and
moves needed for the verification. Thus a
move in~\eqref{eq:rightmove} acts on colours
by the corresponding left translation.
\item For fixed finite numbers $b_\alpha\ge0$ one has
$|S_E(\alpha)|\le b_\alpha m(E)$ on the objects
in the specified collection.
\item At a designated object $E_*$ the charges
for the $\alpha_i$ have values
\begin{equation}\label{eq:chargeentry}
    S_{E_*}(\alpha_i,A)=
          \sum_{\gamma\in\Gamma} I_{\alpha_i}(\gamma)
                                   \int_{\gamma A} u\,d\mu ,
\end{equation}
where $I_{\alpha_i}(\gamma)$ is the coefficient of $\gamma$ in
$I^{\mathcal J}_{\alpha_i}$ as defined in~\eqref{eq:rowfunctional}.
\end{enumerate}
There is then a real additive functional $\Lambda$
on the group of classes such that, on the indicated
objects,
\begin{equation}\label{eq:chargepair}
 \begin{aligned}
         |\Lambda(E)|&\le A_0 m(E),&
      A_0&=\sum_i b_{\alpha_i}\|\Psi_f(m_i)\|_\infty ,\\
 |\Lambda(\mathfrak D E)|&\le A_1 m(E),&
      A_1&=\frac1{s!}\sum_l b_{\beta_l}\|\Psi_f(r_l')\|_\infty ,\\
         \Lambda(E_*)&=\|\Psi_f(a_*)\|_1 .
 \end{aligned}
\end{equation}
In particular it suffices to construct such data
for each $\epsilon>0$ and each $f$, with a bound
\begin{equation}\label{eq:angularneed}
                |\Lambda(E_*)|\le\epsilon A_0+W_\epsilon A_1
\end{equation}
where the $b_\alpha$ are fixed in advance and
$W_\epsilon$ is finite and independent of $b,f$.
\end{prop}
\begin{proof}
Set
\[
       \Lambda(E)=
          \sum_i\int\langle\Psi_f(m_i),dS_E(\alpha_i)\rangle .
\]

The first bound follows from the definition of
variation. For every tested translation we have
\[
  \int\langle\Psi_f(v),dS_E(\alpha\gamma)\rangle
       =\int\langle\Psi_f(\gamma v),dS_E(\alpha)\rangle .
\]
Indeed a level set $A$ of the first step function
is replaced by $\gamma A$ on applying $U(\gamma)$.
Together with the assumed additivity this means
that the pairing can be applied to both sides of
the first identity in~\eqref{eq:freerows}. The complex coefficients occur in
the elements of $\mathcal F$, so balancing over $\mathbb R[\Gamma]$ suffices.

Using the second identity in
\eqref{eq:chargemove} and~\eqref{eq:orderedtwists}
gives
\[
              s!\Lambda(\mathfrak D E)=
                 \sum_l\int\langle\Psi_f(r_l'),dS_E(\beta_l)\rangle .
\]
The second bound follows, with division by $s!$
in the real numbers. For the last equality,
a value $v$ of $\Psi_f(m_i)$ on $A$ contributes
$\int_{\gamma A}\langle v,u\rangle\,d\mu$ for
the coefficient at $\gamma$. By real linearity
and equivariance the sum is
\[
          \int\langle\Psi_f(\textstyle\sum_i I_{\alpha_i}m_i),u\rangle
                    \,d\mu=\int|\Psi_f(a_*)|\,d\mu .
\]
Now~\eqref{eq:angularneed} gives
\eqref{eq:steprequired} with the fixed weights,
which suffices by Theorem~\ref{th:stepequivalence}.
\end{proof}

In the criterion it suffices that~\eqref{eq:chargeentry} hold up to
charges whose variations are at most
$\epsilon b'_{\alpha_i}$ with $b'_{\alpha_i}$
fixed, since the resulting error adds at most
$\epsilon\sum_i b'_{\alpha_i}\|\Psi_f(m_i)\|_\infty$
to~\eqref{eq:angularneed}. One can also allow
a fixed multiple of $\sum_j\|\Psi_f(D_{j,\bullet})\|_\infty$, as in
Theorem~\ref{th:stepequivalence}. All constants
here can depend on the original chamber test,
including its dilation and the chosen verification
of~\eqref{eq:freerows}. The new value dimension
and step partition must remain free.

\section{Common cuts of finitely many arrows}\label{sec:angularcuts}

\sectionopening{In this section, we estimate the change in cone masses under
simultaneous truncations for the comparison in
Section~\ref{sec:pencilestimate}.}

We follow the truncation argument of \emph{constantterm} \cite{CT}.
For~\eqref{eq:angularneed} we average the weighted sum of the errors and
integrate one majorant for each morphism.
We specify the properties needed from a slicing
(compare Bridgeland \cite{Bri07})
and do not assume any discrete lower bound for
positive lengths. We use the convention that
the translation $[1]$ lowers phase by $\pi$.

\subsection{The slicing assumptions}\label{sub:generic84-1}

\sectionopening{In this subsection, we state the hypotheses on phases and
masses used in Lemma~\ref{lem:angerror}.}

For every real $t$ suppose we have truncation
triangles
\[
                       E_{\le t}\longrightarrow E
                                     \longrightarrow E_{>t}.
\]
We assume the two halves are closed under
extensions, that maps from the first half to the
second are zero, and that the lower halves increase
and the upper halves decrease with $t$. They are
full and closed under isomorphisms. Shifting by $[1]$
takes the two halves at $t$ onto those at $t-\pi$.
Every object belongs to some lower and some upper
half. Write $E\le t$ and $E>t$ for membership, and
$E\in(a,b]$ for both $E>a$ and $E\le b$.

The lower truncation is universal for arrows from
objects $\le t$, by orthogonality also to $E_{>t}[-1]$.
Similarly the upper one is universal for arrows
to objects $>t$. Thus these cuts are functorial
and each determines the other from the triangle.
The two halves are each other's orthogonals.
For example if $E$ is left orthogonal to the upper
half the universal arrow to $E_{>t}$ is zero, so
$1_{E_{>t}}=0$. It follows that both halves are
closed under direct summands. For $a<b$, nesting
and the octahedral axiom give
\[
         E_{\le a}\longrightarrow E_{\le b}
                   \longrightarrow E_{(a,b]},\qquad
         E_{(a,b]}\longrightarrow E_{>a}\longrightarrow E_{>b}.
\]
Indeed the cone of the first arrow belongs to
the lower half at $b$ and by the second triangle
to the upper half at $a$. These are the cuts
of $E_{\le b}$ at $a$ and $E_{>a}$ at $b$.

Suppose $Z(E)\in\C$ is additive on triangles,
and each object has a mass $m(E)\in[0,\infty)$ with
$m(E\oplus F)=m(E)+m(F)$, $m(E[1])=m(E)$ and
$m(E)=m(E_{\le t})+m(E_{>t})$ for all $t$. On $E\in(a,b]$ with
$b-a<1$ suppose its charge $Z(E)$ lies in the
closed sector between $a,b$, with
\begin{equation}\label{eq:sectorbound}
       m(E)\cos((b-a)/2)\le |Z(E)|\le m(E).
\end{equation}
We may use the weak sector bounds including zero.
These assumptions will be referred to as the
slicing assumptions. Write
\[
     p_t(E)=\operatorname{Re}(e^{-\mathrm i t} Z(E)),\qquad
        r_t(E)=p_t(E_{(t-\pi/2,t+\pi/2]}).
\]
All intervals refer to the real line of phases.
In particular $r_t$ uses one interval of length
$\pi$, without periodic repetitions.

For each fixed $E$, the mass of $(a,b]$ is
$m(E_{(a,b]})$. It is finitely additive on
intervals by the nesting identities, and
supported in a bounded interval. Integration of
a continuous function against this mass is
defined by partition sums with mesh tending to
zero. Uniform continuity proves convergence by
comparison with a common refinement. For an
interval first restrict to it and use the same
rule. On a band of width $h<1$, replacing the
charge by its mass times $e^{\mathrm i\theta}$
at any point in the band gives error at most
$2h$ times the mass by~\eqref{eq:sectorbound}.

Hence the integral of $e^{\mathrm i\theta}$
on any interval is exactly the corresponding
charge. In particular $r_t$ is the integral
of the continuous kernel equal to
$\cos(t-\theta)$ when $|t-\theta|\le\pi/2$
and zero elsewhere. Consequently
\begin{equation}\label{eq:rtintegral}
              r_t(E)\ge0,\qquad
              \int_\mathbb R r_t(E)\,dt=2m(E).
\end{equation}
Indeed the partition sums converge uniformly
in $t$ on a bounded domain containing the support,
since the translated kernels are uniformly
Lipschitz. Integrate the kernels first to get
the factor two.

The mass and charge
cumulative functions have bounded variation, the
latter by $|Z|\le m$ on intervals, hence they are
measurable. On any fixed bounded range of $t$
the same partition sums converge in $L^1(dt)$
for a bounded Lipschitz kernel restricted to a
band with endpoints of the form $t+$constant.

In fact an endpoint can split a mesh cell of
width $h$ only for a set of $t$ of length at
most $h$. Its integrated error on that cell
is at most $2h$ times the kernel bound times
the cell mass. Sum over the cells and add the
ordinary Lipschitz error. This justifies all
the ensuing changes of integration order without
a continuity convention for mass at a boundary.

\subsection{The defect of a cut}\label{sub:generic84-2}

\sectionopening{In this subsection, we use~\eqref{eq:angerror} to bound the
mass of each truncated cone by the mass of a shifted truncation of the
original cone and an integrable error.}

For a map $f:A\to B$ put
\[
      C=C_f=\operatorname{cone}(f),\qquad
      P_t=\operatorname{cone}(f_{\le t}),\qquad
      Q_t=\operatorname{cone}(f_{>t}).
\]
There is a triangle
\begin{equation}\label{eq:conecomparison}
                        P_t\longrightarrow C
                                   \longrightarrow Q_t.
\end{equation}
Let $D$ be a cone of $A_{\le t}\to B$.
Factoring the map through $A$ and through $B_{\le t}$
gives triangles $A_{>t}\to D\to C$ and
$P_t\to D\to B_{>t}$ by the octahedral axiom.
The composite $A_{>t}\to D\to B_{>t}$ is $f_{>t}$,
since it has the prescribed composite with
$A\to A_{>t}$ and the upper truncation is universal.
Applying the same axiom to this composite gives
\eqref{eq:conecomparison}. All the estimates
are independent of the choices of cones.

One has $P_t\le t$ since it is an extension
of $A_{\le t}[1]$ by $B_{\le t}$. Likewise
$Q_t>t-\pi$. Factor $P_t\to C$ through $C_{\le t}$
and denote the cone of $P_t\to C_{\le t}$ by $D_t$.
Then $D_t\le t$ by its defining triangle, and
$D_t>t-\pi$ by the triangle
$D_t\to Q_t\to C_{>t}$ and rotation. Thus
\[
            Z(B_{\le t})=Z(A_{\le t})
                                + Z(C_{\le t})-Z(D_t).
\]
Subtract this identity at $t=b-\pi/2$ from
the one at $t=b+\pi/2$, and take the projection
$p_b$. The defect $D_{b+\pi/2}$ has nonnegative
projection by its band, and $D_{b-\pi/2}$ has
nonpositive projection. We obtain
\begin{equation}\label{eq:rsubadd}
                  r_b(B)\le r_b(A)+r_b(C),\qquad
                           m(B)\le m(A)+m(C),
\end{equation}
the second inequality by~\eqref{eq:rtintegral}.
Rotation gives the other mass inequalities.

\begin{lemma}\label{lem:angerror}
For each $f$ there is a nonnegative measurable
function $H_f$ with
$\int_\mathbb R H_f(t)\,dt=\pi m(C_f)$ such that
for $a<b$ one has
\begin{equation}\label{eq:angerror}
 \begin{aligned}
     m(P_t)&\le H_f(t)+m(C_{\le t-\pi}),\\
     m(Q_t)&\le H_f(t)+m(C_{>t-\pi}),\\
     m(\operatorname{cone}(f_{(a,b]}))
            &\le H_f(a)+H_f(b)+m(C_{(a-\pi,b-\pi]}).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
By orthogonality to $Q_t$ and $Q_t[-1]$,
the map $P_t\to C$ induces
$(P_t)_{\le t-\pi}\xrightarrow{\sim}C_{\le t-\pi}$.

Indeed it induces a bijection on
maps from each object in this lower half. Thus
for $K_t=(P_t)_{>t-\pi}$ the octahedral axiom
gives
\[
                 K_t\longrightarrow C_{>t-\pi}
                                    \longrightarrow Q_t,\qquad
                            K_t\in(t-\pi,t].
\]
Moreover
\[
          p_t(K_t)=p_t(B_{\le t})-p_t(A_{\le t})
                               +p_{t-\pi}(C_{\le t-\pi}).
\]
Use the rotated triangle starting with $Q_t[-1]$
and apply~\eqref{eq:rsubadd} to $r_{t-\pi/2-w}$
for $0\le w\le\pi$. The first term has phase
$>t$, hence contributes zero. Integrate in $w$.

At a phase $t-x$ with $0\le x<\pi$ the resulting
kernel has weight
\[
                       \int_0^x\sin(x-w)\,dw=1-\cos x .
\]
Above $t$ the weight is zero. Both of the remaining
objects are above $t-\pi$. Therefore
\[
        m(K_t)-p_t(K_t)
                \le m(C_{(t-\pi,t]})-p_t(C_{(t-\pi,t]}).
\]
Take the following measurable function of the
three original objects,
\begin{equation}\label{eq:angmajorant}
 \begin{aligned}
     H_f(t)={}&p_t(B_{\le t})-p_t(A_{\le t})
                       +p_{t-\pi}(C_{\le t-\pi})\\
             &+m(C_{(t-\pi,t]})-p_t(C_{(t-\pi,t]}).
 \end{aligned}
\end{equation}
It majorizes $m(K_t)$, so is nonnegative. No
measurability of a choice of cone triangles as
$t$ varies is required.

For the integral of the first line of
\eqref{eq:angmajorant}, integrate up to $T_0$
larger than all the phase bounds increased by
$\pi$. For any one of the three objects $E$,
\[
          \int_{-\infty}^{T_0}p_t(E_{\le t})\,dt
                                =p_{T_0-\pi/2}(E).
\]
Indeed at phase $\theta$ the contribution is
$\int_\theta^{T_0}\cos(t-\theta)\,dt
 =\sin(T_0-\theta)$. The shifted third term
has upper endpoint $T_0-\pi$. The three
integrals therefore sum to zero by charge
additivity. Their integrands sum to zero above
$T_0$. The second line has integral $\pi m(C)$
since $\int_0^\pi(1-\cos x)\,dx=\pi$.

The mass of $P_t$ equals $m(C_{\le t-\pi})+m(K_t)$.
Also $m(Q_t)\le m(K_t)+m(C_{>t-\pi})$ by rotation.
These give the first two bounds. For the interval
apply the upper estimate at $a$ to the arrow
$f_{\le b}$, retaining the actual moving part in
place of its majorant. Its lower cone at $a$ is
$P_a$ by nesting, so this moving part is $K_a$.
Its original cone is $P_b$, and
\[
       m((P_b)_{>a-\pi})=
                 m(C_{(a-\pi,b-\pi]})+m(K_b)
\]
by the lower identification at $b-\pi$. This
proves the third bound.
\end{proof}

\begin{cor}\label{cor:anglegrid}
For a finite list of maps $f_j$ with nonnegative
weights $w_j$, put $G=\sum_j w_j m(C_{f_j})$.
There is a common upper cut in any interval of
length $\pi/6$ with sum of weighted cone masses
at most $7G$. Given $h>0$, there is a common
grid of intervals of width $h$, of the form
$(a+nh,a+(n+1)h]$, $n\in\mathbb Z$, with
sum over all intervals of the corresponding
weighted cone masses at most $(1+2\pi/h)G$.
\end{cor}
\begin{proof}
Use the second line of~\eqref{eq:angerror}
and average the sum of the majorants on the
interval. The terms $m(C_{>t-\pi})$ are each
bounded by $m(C)$ and the extra average is
at most $6G$.

For the grid sum use the third line.
The shifted interval masses sum to $m(C)$,
and each moving endpoint occurs twice. Averaging
over $a\in[0,h)$ and using the integral of $H_f$
proves the bound. All objects have bounded
phase support, so only finitely many nonzero
pieces occur. In both assertions one selects
the parameter for the sum of the weighted
majorants. No estimate by the same factor on
each individual arrow is asserted.
\end{proof}

\section{A pencil with two disjoint lists of roots}\label{sec:pencilestimate}

\sectionopening{In this section, we use the common truncations of
Section~\ref{sec:angularcuts} to compare the positive and negative diagrams
of a pencil.}

In the setting of Section~\ref{sec:angularcuts},
assume the category is linear over a field $K_1$
and has a finite list of commuting exact
autoequivalences $U_i$ with commuting natural
multiplications $x_i,y_i:1\to U_i$. They respect
triangles and commute with all the twists,
using the usual identifications for iterates.
In this section a pencil means one of these
pairs. Require for $U=U_i$ or $U_i^{-1}$ a
constant $c\ge1$ such that
\begin{equation}\label{eq:pencilcost}
 \begin{gathered}
       E\le t\ \Longrightarrow\ UE\le t+\pi/6,\qquad
       E>t\ \Longrightarrow\ UE>t-\pi/6,\qquad
       m(UE)\le c\,m(E).
 \end{gathered}
\end{equation}
For a pencil $x,y$ with positive twist $U$ put
\[
                   P_x(E)=\operatorname{cone}(E\xrightarrow{x}UE).
\]
Require $U^{-1}P_x(E)\simeq P_x(E)$.

For ordinary line twists with $x,y$ generating
the line, this last property follows by multiplication
by $y$ on the two-term complex defining $P_x$.
It is an isomorphism on the chart of $y$,
and both cones vanish on the chart of $x$.
The cone of this multiplication is locally
contractible, so the assertion holds in the
derived category also with commuting algebra
actions.

For each $i$ fix disjoint finite sets $T_i^+$ and
$T_i^-$ of scalars in $K_1$. By a diagram in a
list of directions we mean a commuting diagram
on the product of the diagrams
\[
                              +\ \longleftarrow\ 0\
                                            \longrightarrow\ - .
\]
At each vertex of sign $\pm$ in direction $i$,
require that $x_i:E\to U_i E$ be an isomorphism
and
\begin{equation}\label{eq:rootann}
              \prod_{\xi\in T_i^\pm}(x_i^{-1}y_i-\xi)=0
                                            \quad\text{on }E .
\end{equation}
There is no condition from direction $i$ at its
zero position. Products over empty lists are
identities. A vertex with such a signed condition
must therefore be zero. The positive corner of a
diagram is the object in all positive positions.
For an empty list of directions it is just the
one object of the diagram.

\subsection{Polynomial relations under common truncation}\label{sub:generic85-1}

\sectionopening{In this subsection, we show that common truncations preserve
the polynomial relations of Lemma~\ref{lem:rootcuts}.}

We first deduce the following bounds from~\eqref{eq:pencilcost}.
\begin{equation}\label{eq:conephase}
 \begin{aligned}
       E\le t&\ \Longrightarrow\ P_x(E)\le t,\\
       E>t&\ \Longrightarrow\ P_x(E)>t-\pi,\\
       P_x(E),\operatorname{cone}(E\to F)\le t
             &\ \Longrightarrow\ P_x(F)\le t .
 \end{aligned}
\end{equation}
For the first assertion use the triangle for
$U^{-1}P_x(E)$, between $E$ and $(U^{-1}E)[1]$.
For the second use $UE$ and $E[1]$ in the
original triangle. For the last compare the
two factorizations of $U^{-1}E\to F$, through
$E$ and through $U^{-1}F$. The first shows that
the composite has cone $\le t$. In the triangle
from the second, $U^{-1}P_x(F)$ lies between
this cone and $(U^{-1}\operatorname{cone}(E\to F))[1]$.
Both are $\le t$, proving the assertion.

\begin{lemma}\label{lem:rootcuts}
The diagrams retain the stated conditions after
twists in other directions and after any lower,
upper or interval cuts made at the same angles
throughout the diagram. Furthermore, if an
arrow $e:D\to E$ factors through both a positive
and a negative object for the $i$-th pencil,
and $|T_i^+|+|T_i^-|\le R_i$ for an integer $R_i\ge2$, then
\begin{equation}\label{eq:xnil}
                         x_i^{R_i-1} e=0 .
\end{equation}
Here the target after multiplication is
$U_i^{R_i-1} E$.
\end{lemma}
\begin{proof}
For $x$ invertible on $N$ put $A=N_{\le t}$ and
$Q=N_{>t}$.

The cone of $A\to N\xrightarrow{x} UN$
is isomorphic to $Q$. Factor also through $UA$.
The octahedron gives a triangle
\[
                  (UQ)[-1]\longrightarrow P_x(A)
                                                   \longrightarrow Q .
\]
Thus $P_x(A)>t$ by~\eqref{eq:pencilcost}, and
$P_x(A)\le t$ by~\eqref{eq:conephase}. It is
zero. The diagram of the two triangles for $A,N,Q$
under $x$ now gives invertibility also on $Q$,
by applying the exact sequences of Hom from
each object. The degree-zero operator $x^{-1}y$
is intertwined by $A\to N\to Q$. By universality
of the truncations it is the corresponding
truncation of the operator on $N$. Consequently
the very same polynomial kills the induced
operator on each cut. This proves the assertions
about cuts by iteration, and the assertion on
twists follows from commutation.

For~\eqref{eq:xnil} omit $i$ and suppose both
lists nonempty, of sizes $a,b$. Put
\[
                 F_\pm(X,Y)=\prod_{\xi\in T^\pm}(Y-\xi X).
\]
By the two factorizations and naturality both
$F_\pm(x,y)e$ vanish, with their respective
target twists. The linear map on homogeneous
polynomials
\[
 K_1[X,Y]_{b-1}\oplus K_1[X,Y]_{a-1}
     \longrightarrow K_1[X,Y]_{a+b-1},\qquad
               (h,k')\longmapsto hF_++k'F_-
\]
is injective since the distinct linear factors
are prime and divisibility by the opposite
product forces each multiplier to be zero by
degree. Both dimensions are $a+b$, so $X^{a+b-1}$
is in the image. Applying the identity to $e$
proves~\eqref{eq:xnil}. If either list is empty
then $e=0$ already.
\end{proof}

\subsection{Iteration in one direction}\label{sub:generic85-2}

\sectionopening{In this subsection, we iterate the upper truncation of
Corollary~\ref{cor:anglegrid} along one pencil to bound a triangle-additive
functional.}

Fix the $i$-th pencil, denoting it by $x,y,U$.
Call the directions $i+1,\ldots,s$ later directions.
For each diagram $\mathscr D$ in those directions let $G(\mathscr D)$ be a
nonnegative linear combination of the cone masses of specified morphisms,
with the same coefficients for all diagrams. Let $\lambda$ be a real
functional additive
on triangles and suppose for $\alpha,\beta\ge0$
that
\begin{equation}\label{eq:lambdatail}
 \begin{aligned}
          |\lambda(F)|&\le\alpha m(F) &&\text{for all objects }F,\\
        \lambda(E)-\lambda(UE)&\le\beta m(E)+G(\mathscr D)
                     &&\text{for every later diagram with corner }E .
 \end{aligned}
\end{equation}
We will shorten the text of the second condition
in calculations by always taking $E$ to be the
positive corner.

\begin{lemma}\label{lem:tailiter}
Write $p'=p_{\phi-\pi/2}$, $q'=p_{\phi-\pi/3}$,
$r'=r_{\phi-\pi/3}$ for a real $\phi$. Suppose
\[
           E\in(\phi-\pi/2,\phi],\qquad P_x(E)\le\phi-\pi ,
\]
and there is a map $e:D\to E$ with
$x^n e=0$ and $r'(\operatorname{cone} e)\le h'$,
where $n\ge0$ and $h'\ge0$. Then
\begin{equation}\label{eq:tailiter}
 \begin{aligned}
    \lambda(E)&\le 2\alpha(p'(E)+h')
                +2n\beta q'(E)+L_n G(\mathscr D),\\
                 L_n&=\sum_{j=0}^{n-1}(7c)^j.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
If $n=0$, then $e=0$ so that $E$ is a direct
summand of its cone.
Truncations commute with finite direct sums
by universality, so $r'$ is additive on such
sums. All phases in the given band have
projection at least $1/2$ on the $q'$ axis,
and nonnegative projection on the $p'$ axis.
Thus $m(E)\le2q'(E)=2r'(E)\le2h'$ and
$p'(E)\ge0$, proving this case.

For $n>0$, twist the entire later diagram by
$U$. The resulting weighted sum of cone masses is at most $cG(\mathscr D)$.
Use Corollary~\ref{cor:anglegrid} on its arrows
to select a common upper cut at
$\theta\in[\phi-\pi/2,\phi-\pi/3]$ for which this sum is at most
$7cG(\mathscr D)$ after truncation. This gives a
later diagram with the same signed conditions
by Lemma~\ref{lem:rootcuts}. At its corner use
\[
                W=(UE)_{\le\theta},\qquad
                H'=(UE)_{>\theta}.
\]
By the lower displacement bound and the triangle
$E\to UE\to P_x(E)$,
\[
 UE\in(\phi-2\pi/3,\phi],\quad
 W\in(\phi-2\pi/3,\phi-\pi/3],\quad
 H'\in(\phi-\pi/2,\phi].
\]

The cone of the composite $E\to UE\to H'$ is
an extension of $W[1]$ by $P_x(E)$, so is
$\le\phi-\pi$. Its $r'$ vanishes since
$\phi-\pi<\phi-5\pi/6$, the lower endpoint for
that projection. By the octahedron and
\eqref{eq:rsubadd}, the composite map $D\to H'$
has cone of $r'$ at most $h'$. It is killed
by $x^{n-1}$ by naturality, since one of the
$n$ multiplications has already been made.
Also $P_x(UE)\simeq UP_x(E)\simeq P_x(E)$.
Now~\eqref{eq:conephase} applied to $UE\to H'$
gives $P_x(H')\le\phi-\pi$.

Finally $P_x(E)[-1]\in(\phi-\pi/2,\phi]$
by~\eqref{eq:conephase} and the upper bound
on $P_x(E)$. Thus $p',q'$ are nonnegative
on both $P_x(E)[-1]$ and $W$, and $m(W)\le2p'(W)$.
By projecting the charges in the triangles,
\[
         p'(H')\le p'(E)-p'(W),\qquad
         q'(H')\le q'(E),\qquad m(E)\le2q'(E).
\]
Use~\eqref{eq:lambdatail} to bound $\lambda(E)$
by $\lambda(W)+\lambda(H')+\beta m(E)+G(\mathscr D)$.
Apply the induction hypothesis to $H'$ with exponent $n-1$. Its term
$-2\alpha p'(W)$ cancels the
upper bound $2\alpha p'(W)$ for $\lambda(W)$.
The coefficient of $G(\mathscr D)$ becomes
$1+7c L_{n-1}=L_n$, proving~\eqref{eq:tailiter}.
\end{proof}

\subsection{Comparison of the signed diagrams}\label{sub:generic85-3}

\sectionopening{In this subsection, we apply Lemma~\ref{lem:tailiter} to the
two factorizations through the positive and negative diagrams.}

Let $\mathscr O,\mathscr P,\mathscr N$ be the
later diagrams at the zero, positive and negative
positions in direction $i$. Write $O,P_+,P_-$
for their corners, and
$p:O\to P_+$, $n:O\to P_-$ for the corner
arrows in direction $i$. Put
\[
    B_i=m(\operatorname{cone} p)+m(\operatorname{cone} n),
           \qquad n_i=R_i-1,\qquad g(w)=1+2\pi/w .
\]
Thus $B_i$ involves only the two displayed morphisms. Each of $G(\mathscr
O),G(\mathscr P),G(\mathscr N)$ may involve many more.

\begin{prop}\label{prop:pencilbound}
Assume~\eqref{eq:lambdatail} and the root bounds
of Lemma~\ref{lem:rootcuts}. For $0<w\le1$,
\begin{equation}\label{eq:pencilbound}
 \begin{aligned}
  \lambda(P_+)\le {}&(4\alpha w+2n_i\beta)m(P_+)
                    +g(w)(9\alpha+2n_i\beta)B_i\\
         &+7 L_{n_i}g(w)\big(G(\mathscr O)
                               +G(\mathscr P)+G(\mathscr N)\big).
 \end{aligned}
\end{equation}
\end{prop}
\begin{proof}
Suppose first all objects are in $(\phi-w,\phi]$.
We prove the bound with $g(w)$ replaced by one.

\emph{Comparison after an upper cut.}
At each position of the later diagram take a cone
$C$ of the arrow
\[
                   O\xrightarrow{(p,-n)}P_+\oplus P_- ,
\]
temporarily using the corner notation also for
that position. We need a genuine diagram after
cutting the cones. Here is the construction
without a functorial choice of cone. For a later
arrow take the square of the displayed maps,
with vertical maps $a$ on the source and $b$
on the target. Compare the two horizontal cones
through a cone of the common composite. By the
octahedral axiom there is a map from the first
horizontal cone to this intermediate cone with
cone isomorphic to $\operatorname{cone} b$.

There is a map from the intermediate cone to the
second horizontal cone with cone isomorphic to
$(\operatorname{cone} a)[1]$. The maps can use
the same intermediate cone by the isomorphism of
triangles over an identity on the first two terms.
Their composite gives a comparison over $b$,
commuting with the arrows out of the horizontal
targets. A third octahedron gives a bound for
its cone mass by
$m(\operatorname{cone}a)+m(\operatorname{cone}b)$.
For $b$ a direct sum use the sum of the two
cone masses. Make these comparisons on all
needed arrows. At this stage they need only
be a finite list of maps.

By Corollary~\ref{cor:anglegrid} take a common
upper cut at $\theta\in[\phi-\pi/2,\phi-\pi/3]$
with weighted sum at most
\begin{equation}\label{eq:cutcompare}
                     7\big(G(\mathscr O)+G(\mathscr P)+G(\mathscr N)\big).
\end{equation}
The upper pieces $H'=C_{>\theta}$ form a
commuting later diagram. Indeed a map from $H'$
to an object above $\theta$ is determined by
precomposing with $C\to H'$ by universality.
It is then determined by precomposing with
$P_+\oplus P_-\to C$, because $O[1]\le\phi-\pi<\theta$.
The composites along any two paths agree on
these precompositions by their construction,
so agree on $H'$.

At a position with a specified sign in a later
direction, the leading multiplication of that
pencil is invertible on $C$ by the triangle,
and so on $H'$ by the proof of
Lemma~\ref{lem:rootcuts}. Apply the same
precompositions to the endomorphism of $H'$
given by the required polynomial in the ratio
of the two sections of that pencil. They
intertwine the ratios because the leading maps
are invertible and both multiplications are
natural. The polynomial vanishes on $P_+\oplus P_-$,
so vanishes on $H'$. This proves the exact signed
condition for the new diagram, avoiding any
increase in the exponents for later directions.

\emph{At the positive corner.}
Return to the corner notation and put $W=C_{\le\theta}$.
The cone of $P_+\to C$ is isomorphic to
$\operatorname{cone} n$, by applying the
octahedral axiom to $O\to P_+\oplus P_-\to P_-$
and rotating. The two maps from $O$ to $C$
through the positive and negative vertices agree
by the defining sign.
Their common composite has cone of mass at most
$B_i$ by factoring through $p$. Continuing it
to $H'$ adds a cone $W[1]\le\phi-\pi$ with
$r'=0$. Thus the resulting map $e:O\to H'$
has $r'(\operatorname{cone}e)\le B_i$, and
$x^{n_i} e=0$ by Lemma~\ref{lem:rootcuts}.
The defining triangle gives $C\le\phi$, so
$H'\in(\phi-\pi/2,\phi]$. Both $P_+$ and $P_-$
have invertible $x$. Use~\eqref{eq:conephase}
first for $P_+\oplus P_-\to C$ with cone $O[1]$,
then for $C\to H'$ with cone $W[1]$. This gives
$P_x(H')\le\phi-\pi$. Thus all the hypotheses
of Lemma~\ref{lem:tailiter} hold at $H'$.

The phase band gives $p'(H')\le r_{\phi-\pi/2}(C)$. The
triangle from $P_+$ to $C$ and
$\sin u\le u$ for $0\le u\le w$ give
\[
       p'(H')\le w m(P_+)+B_i,\qquad
       q'(H')\le m(C)\le m(P_+)+B_i.
\]
The whole cone $C$ has phase in
$(\phi-w-\pi,\phi]$. The phases of $W$ have
distance from $\phi$ in $[\pi/3,\pi+w]$, where
the cosine is at most $1/2$ since $w\le1$.
Using $1-\cos w\le w$ and the triangle from
$P_+$ again gives
\[
   (1-w)m(P_+)-B_i\le p_\phi(C)
          \le m(C)-\tfrac12 m(W)
          \le m(P_+)+B_i-\tfrac12 m(W).
\]
Thus $m(W)\le2w m(P_+)+4B_i$.

By triangle additivity and~\eqref{eq:lambdatail},
\[
         \lambda(P_+)\le\lambda(H')+
                                      \alpha(m(W)+B_i).
\]
Apply~\eqref{eq:tailiter} with $h'=B_i$ and
the weighted bound~\eqref{eq:cutcompare}. The terms
in $\alpha w m(P_+)$ have coefficients $2+2$,
and those in $\alpha B_i$ have coefficients
$2+2+4+1$. This proves the narrow bound.

\emph{All phases.}
Use the grid in Corollary~\ref{cor:anglegrid}
on the original diagram, with the nonnegative
weights given by the two cone terms of the
narrow bound. Interval cuts preserve the signed
conditions. Apply that bound to each cut diagram,
using its own upper endpoint for $\phi$. Sum the
results. The $\lambda$ values add by the cut
triangles and corner masses add by hypothesis.
The cone terms are bounded in total by $g(w)$
times the original weighted sum. This gives
\eqref{eq:pencilbound}.
\end{proof}

\section{The order of the angular tolerances}\label{sec:angorder}\label{sub:generic86-1}

\sectionopening{In this section, we iterate
Proposition~\ref{prop:pencilbound} with the error in each direction fixed
before the corresponding roots are chosen.}

The estimates below assume the slicing and twist hypotheses. The construction of
diagrams satisfying these bounds is a separate question.

For a diagram $\mathscr A$ on $s$ pencils as in
Section~\ref{sec:pencilestimate} write $\mathcal A_i$
for the arrows in direction $i$ with all later
positions positive and all earlier positions
arbitrary; $|\mathcal A_i|=2\cdot3^{i-1}$.
For each arrow $f$ write $m_f=m(\operatorname{cone} f)$.
Use a real triangle-additive functional with
\begin{equation}\label{eq:angtwo}
             |\Lambda(E)|\le A_0m(E),\qquad
             |\Lambda(\mathfrak D E)|\le A_1m(E)
\end{equation}
on all objects of the category. Here
$\mathfrak D=\prod_i(1-U_i)$ acts on triangle
classes. In the application to
Proposition~\ref{prop:pairingcriterion}, the
estimates are required throughout the category
on which the cuts, cone comparisons and twists
of the preceding section are carried out.

\begin{theorem}\label{th:angleorder}
Fix $s,c$ from the preceding section, a bound
$M\ge1$ and $\epsilon>0$. Put
\[
              \tau=\min\{1,\epsilon/(M+1)\}.
\]
For $i=1,\ldots,s$, define the following quantities
in increasing order,
\begin{equation}\label{eq:angrequest}
 \begin{aligned}
  P_i&=\prod_{j<i}2n_j,
      & w_i&=\frac{\tau}{4s(1+c)^{i-1}P_i},
      & g_i&=1+\frac{2\pi}{w_i},\\
  d_i^*&=g_i\prod_{j<i}k_j,
      & \eta_i&=\frac{\tau}{20s(1+c)^s\,3^{i-1}d_i^*}.
 \end{aligned}
\end{equation}
After fixing $\eta_i$, take any integer bound $R_i\ge2$
on the total size of the two disjoint lists in
direction $i$, and then put
\begin{equation}\label{eq:angreply}
                n_i=R_i-1,\qquad k_i=7L_{n_i}g_i .
\end{equation}

Finally set $P_{s+1}=\prod_{i=1}^s2n_i$.
Suppose the positive corner $E_*$ has $m(E_*)\le M$
and
\begin{equation}\label{eq:angtotal}
     \sum_i d_i^*\sum_{f\in\mathcal A_i}m_f
       \le\sum_i d_i^*\,2\cdot3^{i-1}\eta_i
       =\frac{\tau}{10(1+c)^s}.
\end{equation}
Then
\begin{equation}\label{eq:angfinal}
       |\Lambda(E_*)|\le\epsilon A_0+
                \left(M+\frac{\tau}{10(1+c)^s}\right)P_{s+1} A_1 .
\end{equation}
The bound is simultaneous over all functionals
satisfying~\eqref{eq:angtwo}, with their own
constants $A_0,A_1$.
\end{theorem}
\begin{proof}
After all choices have been made, apply the
estimates in decreasing order of directions. Set
\[
     \Lambda_i=\Lambda\prod_{j=1}^i(1-U_j),
         \qquad
        \alpha_i=(1+c)^i A_0.
\]

The product denotes precomposition on classes
and includes $\Lambda_0=\Lambda$. By the twist
bound $|\Lambda_i(E)|\le\alpha_i m(E)$.
Start at $i=s$ with the further bound
$\Lambda_s(E)\le\beta_s m(E)$, $\beta_s=A_1$.
At stage $i$ suppose for every diagram $\mathscr D$
in directions $i+1,\ldots,s$ we have at its
positive corner $E$
\[
                   \Lambda_i(E)\le\beta_i m(E)+G_i(\mathscr D)
\]
where $G_i$ is a fixed nonnegative linear
combination of arrow cone masses. Initially
$G_s=0$. Now~\eqref{eq:lambdatail} holds
for $\lambda=\Lambda_{i-1}$, $\alpha=\alpha_{i-1}$,
$\beta=\beta_i$ and $G=G_i$ since
$\lambda(E)-\lambda(U_i E)=\Lambda_i(E)$.
Use~\eqref{eq:pencilbound} with $w_i\le1$.

The coefficient on the new corner mass becomes
\[
              \beta_{i-1}=4\alpha_{i-1}w_i+2n_i\beta_i .
\]
The two new arrows each have coefficient
$g_i(9\alpha_{i-1}+2n_i\beta_i)$, and the
previous weighted sums occur on each of the three diagrams with multiplier
$k_i$. This proves the induction, including the asserted formula for the
weights.

Multiplication by $P_i$ in the recurrence gives
\[
        P_i\beta_{i-1}=
           \frac{(s-i+1)\tau}{s}A_0+P_{s+1}A_1 .
\]
Indeed $4P_i\alpha_{i-1}w_i=\tau A_0/s$ and
$2n_iP_i=P_{i+1}$. In particular
$2n_i\beta_i\le\tau A_0+P_{s+1} A_1$.
The two new arrows at $i$ are replicated only by
choosing positions of the earlier directions.
Thus they give exactly the list $\mathcal A_i$
in $G_0$, with coefficient on each bounded by
\[
              d_i^*\big(10(1+c)^s A_0+P_{s+1}A_1\big).
\]
There is no additional sum over later positions.
The coefficient of $A_0$ uses none
of the root bounds $R_j$, $j\ge i$.
The contribution of the corner itself is at
most $M(\tau A_0+P_{s+1} A_1)$. Use
\eqref{eq:angtotal} and $\tau(M+1)\le\epsilon$
to obtain the upper bound in~\eqref{eq:angfinal}.
Apply the same argument to $-\Lambda$ on the
same diagram. No division by either $A_0$ or
$A_1$ is used.
\end{proof}

\proofstep{A single initial cut}
We use a common lower truncation to
deduce~\eqref{eq:angtotal} from bounds on the lower parts of the cones.

Suppose the objects of $\mathscr A$ before an
initial cut satisfy the same signed conditions
and lie in the category with the stated slicing.
Suppose for the selected arrows $f$ we are
given numbers $e(f)\ge0$ and a fixed $C_2>0$
such that
\begin{equation}\label{eq:lowcost}
                   m((C_f)_{\le3/4})\le C_2 e(f).
\end{equation}
For the original positive corner $E^+$ require
$m((E^+)_{\le3/5})\le M$. If
\begin{equation}\label{eq:angularerror}
      e(f)\le\frac{\eta_i}{(1+5\pi)C_2}
                             \qquad(f\in\mathcal A_i),
\end{equation}
one lower cut at a common
$t\in[2/5,3/5]$ gives~\eqref{eq:angtotal}
and the corner mass bound.

Indeed for estimates only replace the target $B$
of $f:A\to B$ by the fibre of the composite
$B\to C_f\to(C_f)_{>3/4}$. The octahedral
axiom gives an arrow $g$ from $A$ to this fibre
with cone $(C_f)_{\le3/4}$ and composite $f$.
The map from the fibre to $B$ induces an
isomorphism on lower cuts at every $t\le3/5$
by orthogonality to its cone and that cone
shifted by $[-1]$. Hence the masses of the lower
arrow cones of $f,g$ agree there.
Use the first inequality of~\eqref{eq:angerror}
on the maps $g$ with weight $d_i^*$ on the
$i$-th list. Average the majorants over the
specified interval of length $1/5$.

The result
is bounded by
\[
           (1+5\pi) C_2
                    \sum_i d_i^*\sum_{f\in\mathcal A_i} e(f).
\]
Thus there is one $t$ giving~\eqref{eq:angtotal}
by~\eqref{eq:angularerror}. The chosen diagram
is the lower cut of the original diagram.
No compatibility of the temporary replacements
is necessary. The root conditions persist by
Lemma~\ref{lem:rootcuts} and the corner mass
is bounded by nesting. One can equally start
from a bound on the displayed weighted sum
instead of the individual estimates
\eqref{eq:angularerror}.

\begin{cor}\label{cor:anglestep}
The following data at the chosen chamber test
suffice for~\eqref{eq:markednorm}.
\begin{enumerate}
\item Fix $c,M,C_2$ and the finitely many
$b_\alpha$ of Proposition~\ref{prop:pairingcriterion}.
For each $\epsilon>0$ take the successive tolerances
and bounds~\eqref{eq:angrequest}--\eqref{eq:angreply},
before the size and entries of the step column.
\item For each step column realize a diagram as
above in a category satisfying the slicing and
twist assumptions, with the indicated corner
bound, root bounds and errors
\eqref{eq:lowcost}--\eqref{eq:angularerror}.
\item Provide the charges of
Proposition~\ref{prop:pairingcriterion} on its
triangle classes, with the indicated bounds on
all objects and~\eqref{eq:chargeentry} at the
positive corner after the common initial cut.
It suffices that the latter identity hold
throughout the indicated interval of cuts, or
at one cut satisfying the aggregate bound.
\end{enumerate}
\end{cor}
\begin{proof}
Apply Theorem~\ref{th:angleorder} to the
functional of~\eqref{eq:chargepair} on that
diagram. This gives~\eqref{eq:angularneed}
with $W_\epsilon$ independent of $b,f$, by
the order of the choices. The pairing criterion
and Theorem~\ref{th:stepequivalence} prove
the result.
\end{proof}

This corollary is a reduction. In particular
the formula on compact cohomology of the first
action does not by itself construct the charges
on this category, and mass control at a corner
does not ensure the identity at the cut corner.

\section{Completing the coefficient category}\label{sec:lcompletion}\label{part:generic13}

\sectionopening{In this section, we construct an exact faithful functor from
the coefficient category to an abelian category where the inverse limits used
in Section~\ref{sec:dtel} admit estimates in terms of cokernel and kernel
lengths.}

Two features of the application require care. The positive lengths of objects
can approach zero, and the acting algebra may have infinitely many
generators. Following
\textit{constantterm} \cite{CT}, we estimate the cokernel lengths of maps annihilating
a given element and make a diagonal choice in an inverse system. We work
directly with representable functors modulo functors of length zero.

\subsection{A length on functors}\label{sub:generic87-1}

\sectionopening{In this subsection, we extend the given real length to
additive functors and prove that the functor of
Lemma~\ref{lem:lengthfunctors} is exact and faithful after passage to the
quotient by objects of length zero.}

Let $\mathscr D$ be a small $k$-linear abelian
category over a field $k$, with a faithful
finite additive real length $\ell$ as in
Section~\ref{sec:lengthlimits}. One may work in
a larger universe throughout. If a field acts
internally on objects of an additive coefficient
category, take objects with this action and
equivariant arrows. For an abelian coefficient
category these again form an abelian category.
The kernels and cokernels inherit the action,
and the given field acts centrally on the
morphisms. The original length still applies.

Fix a free ultrafilter $\mathcal V$ on the positive
integers. In $\mathscr E$ take all sequences
$P=(P_n)$ in $\mathscr D$, without a boundedness
condition, and use sequences of maps modulo
equality on a member of $\mathcal V$. In
particular, one can take arbitrary maps on
the exceptional indices. Kernels, cokernels and
all finite abelian identities are computed on a
common member for the finitely many equations
involved. This makes $\mathscr E$ abelian. Put
\[
 \lambda(P)=\lim_{\mathcal V}\ell(P_n)\in[0,\infty],
 \qquad c(f)=\lambda(\operatorname{coker}f).
\]
The limit is taken in the compact extended
interval, and $\lambda$ adds on exact sequences.
One has $c(fg)\le c(f)+c(g)$, and $c$
does not increase on pullback, by the cokernel
exact sequence and the injection of the new
cokernel into the old one.

Write $\mathscr M$ for the category of $k$-linear
additive functors from $\mathscr E^{\rm op}$ to
$k$-vector spaces. In particular sums, products
and filtered colimits are exact before taking
any quotient. Use the notation $yf=M(f)y$ for
$y\in M(P)$ and $f:Q\to P$. Define
\begin{equation}\label{eq:elementcost}
 v_M(y)=\inf_{yf=0}c(f),\qquad
 L(M)=\sup_{P,\ y\in M(P)} v_M(y).
\end{equation}
The zero source is allowed. If $M'\subset M$ and $y\in M'(P)$, then
$v_{M'}(y)=v_M(y)$. For a quotient $M\to M''$ the image $y''$ satisfies
$v_{M''}(y'')\le v_M(y)$.

\begin{lemma}\label{lem:lengthfunctors}
The extended length $L$ adds on short exact
sequences and commutes with increasing directed
unions. On a representable $h_P=\Hom(-,P)$
it is $\lambda(P)$. After quotienting by the
functors of length zero, constant sequences
followed by Yoneda give an exact faithful
length-preserving functor from $\mathscr D$.
\end{lemma}
\begin{proof}
For $a:Q\to P$, the inclusion of $\ker a$ has cokernel of length
$\lambda(\operatorname{im}a)$. Every $f$ with $af=0$ factors through this
inclusion, so $c(f)\ge\lambda(\operatorname{im}a)$. Thus
$v_{h_P}(a)=\lambda(\operatorname{im}a)$, and equality $L(h_P)=\lambda(P)$
follows by taking $a=1_P$. For a directed union, every element lies in one
stage and has the same value there as in the union.

Consider $0\to M'\to M\to M''\to0$. Given $y\in M(P)$, first choose a
morphism annihilating its image in $M''$. The restriction of $y$ then belongs
to $M'$. Choose a second morphism annihilating this restriction. By
subadditivity of $c$ and approximation of both infima we obtain
$L(M)\le L(M')+L(M'')$. Conversely take
$y'\in M'(P)$ and a lift $z\in M(Q)$ of any
$z''\in M''(Q)$. Suppose $(a,b):D\to P\oplus Q$
kills $(y',z)$. Then $b$ kills $z''$ and the
restriction of $a$ to $\ker b$ kills $y'$.
There is an exact sequence
\[
 0\longrightarrow\operatorname{coker}(a|_{\ker b})
 \longrightarrow\operatorname{coker}(a,b)
 \longrightarrow\operatorname{coker} b\longrightarrow0
\]
by intersection with the first summand and
projection on the second. Therefore
$c((a,b))\ge v_{M'}(y')+v_{M''}(z'')$. Take
the infimum, then the two independent suprema.
This includes the case of infinite lengths.

The null functors, those of length zero, form a
Serre class (see \cite{Gab62}) closed under sums of arbitrary size
and filtered colimits, by the union assertion
and passage to quotients. Form the abelian
quotient $\overline{\mathscr M}$ as in the
proof of Lemma~\ref{lem:lengthquot}. All
arguments with denominators there use only
the Serre property. Length is unchanged on a
denominator by additivity, including at infinity.
Representables preserve kernels. For an epimorphism
$P\to Q$ in $\mathscr E$ any $D\to Q$ lifts
after pullback along the epimorphism
$D\times_Q P\to D$, whose cokernel is zero. Thus the cokernel of the induced
map of representable functors has length zero.
Consequently the composite is exact and preserves
length on constant sequences. Faithfulness follows
by applying this to images.
\end{proof}

In particular a subobject of the resulting category
need not be descended to $\mathscr D$: it can be
represented by an ordinary subfunctor of the
specified target, the image of the numerator of a roof.

\subsection{Compatible sources}\label{sub:generic87-2}

\sectionopening{In this subsection, we use a diagonal argument to
prove~\eqref{eq:decreasinglength}. In particular, a countable product of
functors of length zero still has length zero.}

For a tower in $\mathscr E$
\[
      P_0\longleftarrow P_1\longleftarrow P_2
                     \longleftarrow\cdots
\]
suppose that every composite to $P_0$ has cokernel length at most $C<\infty$.
We claim that there is a compatible family $D\to P_j$ with $c(D\to P_0)\le
C$. Choose representatives of all the arrows. At coordinate $n$ choose the
largest $1\le m\le n$ for which the composite $(P_m)_n\to(P_0)_n$ has
cokernel length at most $C+1/m$. If no such $m$ exists, put $m=0$. For each
fixed $j\ge1$ the composite from $(P_j)_n$ satisfies this bound with $m=j$ on
a member of $\mathcal V$.

Thus $m\ge j$ on a member of $\mathcal V$. Take
$D_n=(P_m)_n$ and use the composites to all
earlier terms and zero to any remaining terms.
Each compatibility is checked on a member of
$\mathcal V$. On the set where $m\ge j$ the cokernel length is at most
$C+1/j$. Letting $j\to\infty$ proves the claim.

\begin{lemma}\label{lem:decreasinglength}
For a descending sequence of subfunctors
$M_i\subset M$ with intersection zero and
$y\in M(P)$ one has
\begin{equation}\label{eq:decreasinglength}
             v_M(y)=\sup_i v_{M/M_i}(y\bmod M_i).
\end{equation}
Consequently a countable product of null
functors is null.
\end{lemma}
\begin{proof}
Only $v_M(y)\le\sup_i a_i$ needs proof, where
$a_i=v_{M/M_i}(y\bmod M_i)$ increase in $i$; we
may suppose $a=\sup_i a_i<\infty$.
Choose a summable sequence $\delta_i>0$ and morphisms $d_i:D_i\to P$
annihilating the indicated classes with $c(d_i)\le a_i+\delta_i$. Form a
tower over $P$
by successive fibre products of these arrows.

If $g_i$ is the arrow to $P$ after the first
$i$ steps, then
\[
 c(g_{i+1})+c([g_i,d_{i+1}])=c(g_i)+c(d_{i+1}).
\]
Indeed, with $I=\operatorname{im}g_i$ and
$J=\operatorname{im}d_{i+1}$, the images on the left
are $I\cap J$ and $I+J$, and $\lambda$ is additive on
\[
 0\to P/(I\cap J)\to P/I\oplus P/J\to P/(I+J)\to0.
\] Since both $g_i$ and $d_{i+1}$ annihilate the class modulo $M_i$, we
have $c([g_i,d_{i+1}])\ge a_i$. It follows inductively that
$c(g_i)\le a_i+\sum_{j\le i}\delta_j$.

Choose a compatible family with common source $D$ as above. The induced
$f:D\to P$ satisfies $c(f)\le a+\sum_i\delta_i$. Since $yf$ belongs to every
$M_i$, it vanishes. Letting $\sum_i\delta_i\to0$
proves~\eqref{eq:decreasinglength}.

The use of the image
in computing codimensions is legitimate even
when the equation on an arrow does not descend
to its image. For the product assertion take
$M_i$ to be the kernels of the first $i$
projections together. Each quotient has length
zero and their joint kernel is zero.
\end{proof}

\subsection{Quantitative convergence}\label{sub:generic87-3}

\sectionopening{In this subsection, we prove the two bounds
in~\eqref{eq:jointdelta} and deduce the estimates for the comparison maps of
direct and inverse limits.}

For $f_i:M_{i+1}\to M_i$ in $\mathscr M$ write
$a_i=L(\ker f_i)$, $b_i=L(\operatorname{coker}f_i)$.
On $V_j=\prod_{i\ge j}M_i$ put
\[
        \Delta_j(y)_i=y_i-f_i y_{i+1},\qquad
        T_j=(\Delta_j,\operatorname{pr}_j):
           V_j\longrightarrow V_j\oplus M_j .
\]

\begin{prop}\label{prop:jointdelta}
We have
\begin{align}
 L(\ker T_j)&\le\sum_{i\ge j}a_i,&
 L(\operatorname{coker}T_j)&\le\sum_{i\ge j}b_i.
 \label{eq:jointdelta}
\end{align}
If $\sum b_i<\infty$ then $\operatorname{coker}\Delta_j$
is null. The comparison $\ker\Delta_j\to M_j$ has
kernel and cokernel bounded in length by the same
two sums, respectively. For a forward sequence
$f_i:M_i\to M_{i+1}$ the same bounds hold on the
comparison $M_j\to\varinjlim M_i$. All assertions
also hold in $\overline{\mathscr M}$.
\end{prop}
\begin{proof}
Consider first the joint homogeneous equations through a finite stage, with
initial value $y_j=0$. Forgetting the last term $y_{i+1}$ of a solution
has kernel $\ker f_i$, so including this term increases the length of the
solution space by at most $a_i$. The images of $\ker T_j$ in all such finite
systems therefore have length at most $\sum_{i\ge j}a_i$. The kernels of the
projections to these systems have zero intersection. Apply
Lemma~\ref{lem:decreasinglength} to each element of $\ker T_j$.

For the cokernel we may suppose
$\sum_{i\ge j}b_i<\infty$. Lift a given element
of the cokernel at $P$ to data $(d,y_j)$.
Choose a summable sequence $\delta_i>0$. Once $y_i$ is defined, restrict
along a morphism $g_i$ annihilating the class of $y_i-d_i$ in
$\operatorname{coker}f_i$, with $c(g_i)\le b_i+\delta_i$
by~\eqref{eq:elementcost}. Pull back all the $d_i$ along the same morphism.
The equation $f_i y_{i+1}=y_i-d_i$ now has a solution. The resulting tower
admits a compatible family with map to $P$ of cokernel length at most
$\sum_{i\ge j}(b_i+\delta_i)$. All equations hold on the common source. Let
$\sum_{i\ge j}\delta_i\to0$.

For $\Delta_j$ alone prescribe $y_m=0$ at an arbitrary $m\ge j$. Solve the
equations from stage $m$ onwards as above and then solve backwards for
$y_{m-1},\ldots,y_j$. This gives
$L(\operatorname{coker}\Delta_j)\le\sum_{i\ge m}b_i$, which tends to zero by
summability. The projection on
$\ker\Delta_j$ has kernel $\ker T_j$ and its
cokernel embeds in $\operatorname{coker}T_j$
using $y\mapsto(0,y)$. For a forward sequence
the kernel of the comparison is the increasing
union $\bigcup_{m\ge j}\ker(M_j\to M_m)$. Its
cokernel is the increasing union of the images
of the later terms modulo the initial image.
The latter are quotients of the cokernels of
the composites. The estimates follow from
Lemma~\ref{lem:lengthfunctors} and the sequence
of kernels and cokernels for a composite.

Sums and countable products descend to
$\overline{\mathscr M}$, since they are exact
and preserve null objects. To spell out the
universal property for a sum, represent maps
out of the summands by left roofs and take
the sum of their incoming denominators. If
a left roof out of the sum vanishes on all
summands, pull the denominator back to each,
then refine to get zero numerators. Summing
gives a denominator to the original source
that factors through the roof and kills its
numerator there.

For products use the dual
argument. Hence the quotient functor preserves
also the kernel of a product difference and
the cokernel of a sum difference. The latter
cokernel gives the direct limit. Finally lift a
backward sequence one arrow at a time using
left roofs and changing only the new source by
an isomorphism. For a forward sequence use
right roofs changing only the new target. This
proves the assertions for the quotient.
\end{proof}

\section{Convergence of complexes of diagrams}\label{sec:dtel}

\sectionopening{In this section, we apply Proposition~\ref{prop:jointdelta}
to complexes of diagrams with common cohomological bounds, finite total
cohomology length at one stage and summable cone lengths. The comparison cone
at stage $j$ has total cohomology length at most the sum of the cone lengths
from stage $j$ onwards.}

\subsection{The localization}\label{sub:generic88-1}

\sectionopening{In this subsection, we describe the derived category in which
Lemma~\ref{lem:derivedsums} will be applied. The localization allows the
cohomology of a representative to be unbounded below before passage to the
quotient.}

We use diagrams of a fixed finite shape with
values in $\mathscr M$, allowing $k$-linear
relations amongst the arrows. Call a diagram
null if each vertex has length zero, and give
the diagram the sum of the vertex lengths.
This is additive on the abelian category of
diagrams. For now, all products will be countable.
Sums and products are taken vertex by vertex.
They are exact and preserve null objects. We
use also the version for quasi-coherent modules
defined in the next section, with local nullity
and sums. We construct a product for these
modules separately in Section~\ref{sec:alglimits}.

For either abelian category $\mathscr H$ take
the homotopy category of bounded-above complexes
and invert arrows inducing isomorphisms on
ordinary cohomology in the abelian quotient by
null objects. Write $\mathsf D(\mathscr H)$ for
this localization. Ordinary cohomology $H^i$
of an object of $\mathsf D(\mathscr H)$ always
means cohomology in the quotient unless
explicitly stated otherwise. A representative
complex can have unbounded cohomology below
even if its image has only finitely many
nonzero $H^i$.

By \cite[Lemmas 10.5 and 11.1, tags 05RQ and 05RS,
pp.~36 and 38]{DC}
the initial homotopy category is triangulated
and ordinary $H^0$ is homological. Compose
with the exact abelian quotient functor. By
\cite[Lemma 6.11, tag 05RM, pp.~25--26, and Proposition
5.6, tag 05R6, p.~16]{DC} the class inverted is a
saturated multiplicative system compatible
with triangles, the localization is triangulated
and the localization functor exact. An object
is zero precisely when all its $H^i$ are zero.
In particular an isomorphism can be tested
by ordinary cohomology using its cone.

One can use roofs with denominator
on either side. Given a denominator $D\to X$
and $U\to X$, use the fibre of the difference
$D\oplus U\to X$ to complete the square. Its
projection to $U$ is a denominator since its
cone is isomorphic to the cone of $D\to X$,
by the octahedral axiom for $D\to D\oplus U\to X$.
If two maps agree after composition with a
denominator then their difference factors
through its fibre. The fibre is acyclic modulo
nulls, so taking the fibre of this factor map
from their source gives a refining denominator
on which they agree. These two rules furnish
the common refinements used in the proof of
Lemma~\ref{lem:lengthquot}.

For example, two
squares for the same composite of roofs can
first be refined over the source denominator,
then equalized on the other map by the second
rule. Thus a numerator represents zero precisely
when it vanishes after a refining denominator
in the homotopy category. Dually use cones
and denominators on the right.

Ordinary cohomological cuts descend. Indeed
the ordinary truncations preserve denominators
and their triangles give the required triangles
here. In a roof from an object concentrated
in degrees $\le n$ modulo nulls to one in
degrees $>n$, truncate the middle source above
$n$ and the target below $n+1$. Both changes
are isomorphisms in the localization, and now
every such chain map vanishes. This proves
orthogonality. In particular a common upper
cohomological bound may be imposed on the terms
of representatives by upper truncation, using
the kernel at the upper index.

\subsection{Sums, products and comparisons}\label{sub:generic88-2}

\sectionopening{In this subsection, we construct both telescopes and
prove~\eqref{eq:telescopeerr} under the hypotheses of
Proposition~\ref{prop:dtel}.}

\begin{lemma}\label{lem:derivedsums}
In $\mathsf D(\mathscr H)$, a family with a
common upper cohomological bound admits a sum
computed term by term on uniformly upper-bounded
representatives. The same holds for a countable
product of diagrams. Both calculations commute
with $H^i$.
\end{lemma}
\begin{proof}
Let $I$ be the discrete indexing set.
Localize $K^-(\mathscr H^I)$ by the arrows
which are cohomology isomorphisms modulo
nulls component by component. Evaluation
identifies this localization with the full
subcategory of
$\prod_{i\in I}\mathsf D(\mathscr H)$ on
families with a common upper cohomological
bound.

Indeed such families have uniformly
bounded representatives by truncation.
For any family of arrows between these
representatives choose roofs with the
denominators pointing to the sources.
Their middle objects have the same upper
cohomological bound as the sources. Precompose
each roof with upper truncation there. The
resulting roofs assemble in the family
category. If a numerator vanishes in each
localization, refine at each index to make it
zero up to homotopy. The refining sources
can again be truncated at the common bound.
The homotopies precompose with these maps
and assemble to a homotopy in the family
category. This proves full faithfulness.

On the original categories the sum is left
adjoint to the diagonal. For diagrams with
$I$ countable the product is right adjoint
to it. All these functors are exact and
preserve the respective null classes.
Hence on complexes they commute with
cohomology and preserve denominators.
The adjunctions descend since the units,
counits and triangular identities descend.
Under the full identification just proved
the adjunctions give precisely the required
universal properties, as every diagonal
family has a common upper bound.
\end{proof}

For a forward sequence $V_i\to V_{i+1}$ with
a common upper bound form a triangle
\[
  \bigoplus_i V_i\xrightarrow{\,1-\mathrm{shift}\,}
       \bigoplus_i V_i\longrightarrow V_\infty
\]
where the shift uses the given arrows. For a
backward sequence $V_{i+1}\to V_i$ use
\[
  V_\infty\longrightarrow\prod_i V_i
        \xrightarrow{\,\Delta\,}\prod_i V_i
\]
in the diagram case, with $\Delta$ as in
Proposition~\ref{prop:jointdelta}. These objects
will be called the forward and backward
telescopes. We do not require functorial cones.
In the first case the maps $V_i\to V_\infty$
are compatible, and any compatible family of
arrows $V_i\to W$ extends along them, by
exactness of the triangle Hom sequence.

The dual assertion holds in the second case
for maps into the tower. Removing finitely many initial terms gives an
isomorphic telescope compatibly with the comparison maps. Indeed on the
initial terms the difference is triangular with identity diagonal, and
invertible left or
right multiplication by elementary matrices clear the block linking
it to the tail, keeping the tail inclusions
in the forward case and projections in the
backward case.

For a complex $V$ of diagrams set
$|V|=\sum_q L(H^q V)$, allowing infinity
and using the sum over vertices. It satisfies
the triangle inequality for each rotation of
a triangle. In particular for any arrow $f$,
\begin{equation}\label{eq:conelength}
 |\operatorname{cone} f|=
 \sum_q \left( L(\ker H^q f)+
             L(\operatorname{coker} H^q f)\right)
\end{equation}
by the long exact sequence. Also
$|\operatorname{cone}(gf)|\le
|\operatorname{cone}g|+|\operatorname{cone}f|$
by the octahedral axiom.

\begin{prop}\label{prop:dtel}
For diagrams in either direction with maps
$f_i$ joining successive terms assume common
upper and lower cohomological bounds,
$|V_j|<\infty$ for one term, and
$\sum_i|\operatorname{cone} f_i|<\infty$.
Then $V_\infty$ satisfies the same cohomological
bounds, $|V_\infty|<\infty$, and the comparison
$g_j$ between $V_j$ and $V_\infty$ in the
corresponding direction satisfies
\begin{equation}\label{eq:telescopeerr}
            |\operatorname{cone}g_j|
                    \le\sum_{i\ge j}|\operatorname{cone}f_i|
\end{equation}
for every $j$.
\end{prop}
\begin{proof}
By Lemma~\ref{lem:derivedsums} the difference
on cohomology is computed from the separate
cohomology arrows. In the forward case it
is monic on the sum, as can be seen before
quotienting by lifting the sequence as in
Proposition~\ref{prop:jointdelta}. Its cokernel
is the direct limit. Thus
$H^q V_\infty=\varinjlim_i H^q V_i$, with its usual comparisons.
In the backward case \eqref{eq:conelength}
and summability imply that $\Delta$ is epic
on each $H^q$, by Proposition~\ref{prop:jointdelta}.
Hence $H^q V_\infty$ is the kernel of that
difference, with comparisons the projections.
Both assertions apply vertex by vertex. This
proves the cohomological bounds. Apply the
kernel and cokernel estimates of the same
proposition and sum~\eqref{eq:conelength}
to obtain~\eqref{eq:telescopeerr}. Finiteness
now follows by the triangle inequality.
\end{proof}

\section{Measuring modules by finitely many twists}\label{sec:measuretwists}

\sectionopening{In this section, we use $r+1$ consecutive twists to measure
complexes of modules on a projective scheme of dimension at most $r$.
Lemma~\ref{lem:sizeX} controls all the other twists.}

Let $X$ be projective over an infinite field $k$,
with a very ample class $h$ and $\dim X\le r$. We include closed subschemes with the
same bound and the restricted polarization.
Let $\mathcal A$ be a quasi-coherent unital
algebra central over $\OO_X$. We use left
modules, allowing $\mathcal A$ to have infinite
multiplicity as an $\OO_X$-module. Write $E(nh)=E\otimes\OO_X(h)^{\otimes n}$
for $n\in\mathbb Z$.

\subsection{Coefficients and local nullity}\label{sub:generic89-1}

\sectionopening{In this subsection, we show that any finite affine cover
suffices to test local nullity in the localization of Section~\ref{sec:dtel}
and to compute derived sections.}

Before localization our quasi-coherent modules
with coefficients are additive $k$-linear
functors on $\mathscr E^{\rm op}$ with values
in quasi-coherent $\mathcal A$-modules. Kernels,
cokernels, sums, and filtered colimits are taken
at each argument. They can be calculated on
affine charts by modules over the section
algebra. For the latter assertion, on
$\Spec R$ the usual localization of a module
sheafifies it and recovers its localizations on
principal opens. Conversely for a quasi-coherent
sheaf, sections over a principal open are the
localization of global sections. This follows by
taking a finite principal trivializing cover for
the module descriptions and localizing its
equalizer for sections. All these identifications
respect the algebra actions. Here a module
description on a chart imposes no local freeness
condition.

Call such a functor locally null when its sections
on each chart in a finite affine cover give a null
object of $\mathscr M$. Localization at one element
is a filtered colimit. Thus the same holds on
principal opens of each chart. Any other affine
open has a finite cover by such opens, and its
sections inject into the sum of their sections.
Hence local nullity is independent of the cover. The
locally null class is Serre and closed under
arbitrary sums and filtered colimits.

Write $\mathsf D(X,\mathcal A)$ for the category
of Section~\ref{sec:dtel} with these coefficients.
In particular $\mathsf D(X)$ uses $\OO_X$.
For any fixed finite affine cover we compute
$R\Gamma$ by the total complex of the alternating
\v{C}ech complex of sections. Intersections are
affine by separatedness, so for sheaves over $k$
this computes ordinary cohomology by
\cite[Lemma 2.6, tag 01XD, p.~3]{COH}.
For complexes the \v{C}ech direction is finite.
Taking ordinary cohomology first on intersections
therefore shows preservation of denominators.

Using the double \v{C}ech complex for two covers
gives the same functor up to natural isomorphism,
since each augmented horizontal or vertical complex for the
other cover is exact on an affine intersection.
Equivalently use the augmented sheaf resolution
by pushforwards from the intersections. This is
exact by contraction locally at a member of the
cover and is quasi-coherent, as can be checked on
each affine chart using localization of sections
on the affine intersection.

These arguments
work with coefficients by evaluation at each
argument. They show also that $R\Gamma$ commutes
with sums on uniformly upper-bounded complexes,
and that replacing an argument by a finite
resolution gives the expected total complex.
The notation $\chi_L$ means the alternating sum
of the lengths of the cohomology objects when
there are finitely many of finite length and all
others vanish.

\subsection{A finite projection}\label{sub:generic89-2}

\sectionopening{In this subsection, we use a finite map to $\mathbf P^r$ to
prove~\eqref{eq:twistsize} with $R=2^{r+1}-1$ and to obtain the corresponding
bound for tensor products with vector bundles.}

Choose $r+1$ linear forms for the embedding by
$h$ with no common zero on $X$. At each stage
avoid the finitely many linear subspaces of forms
vanishing on an irreducible component of the
remaining locus. This uses infinitude of $k$,
decreases the dimension when the locus is
nonempty, and also avoids all points of a finite
locus. The resulting map $\nu:X\to\mathbf P^r$
is finite, as in projective Noether normalization \cite{Eis95}. Indeed in the homogeneous coordinate
ring of the embedding the ideal of the forms
contains all high degrees. On quotienting by
the forms each original coordinate becomes
nilpotent, since otherwise localizing at it has
a nonzero degree-zero ring and would give a
point in the empty common vanishing locus.

By induction on degree the coordinate ring
is finite as a module over the polynomial ring
on the new forms. Localizing and taking degree
zero at each chart coordinate gives the asserted finiteness,
since each homogeneous generator can be divided
by the chart coordinate raised to its degree. This cover of $X$
has $r+1$ affine members. It works also on any
closed subscheme.

Put
\begin{equation}\label{eq:sizeX}
   \|E\|=\sum_{j=0}^r |R\Gamma(E(jh))|,
       \qquad R=2^{r+1}-1 ,
\end{equation}
where the absolute signs denote total cohomology
length as for a one-vertex diagram. Call an
object $E$ finite if its ordinary cohomology is
bounded and its size~\eqref{eq:sizeX} satisfies $\|E\|<\infty$.
The finite objects form a full triangulated
subcategory closed under summands by the long
cohomology sequences.

\begin{lemma}\label{lem:sizeX}
For every integer $n$,
\begin{equation}\label{eq:twistsize}
       |R\Gamma(E(nh))|
        \le R^{\operatorname{dist}(n,[0,r])}\|E\|.
\end{equation}
Moreover $\|E\|=0$ implies $E=0$.
For a vector bundle $V$ on $X$ there is a
finite constant $d(V)$ such that
\begin{equation}\label{eq:bundlesize}
             |R\Gamma(E\otimes V)|\le d(V)\|E\|.
\end{equation}
\end{lemma}
\begin{proof}
The Koszul complex of the new forms is locally
contractible, hence so are its twists tensored
with $E$. Solve for the last term when increasing
the twist above $r$ and the first term when
decreasing below zero.

The other $r+1$ terms
have total multiplicity $R$, with each distance
to $[0,r]$ at most the previous distance.
Filtering by the Koszul position and applying
the triangle inequality proves~\eqref{eq:twistsize}
by induction. When the size vanishes, all these
complexes of sections are zero modulo nulls.
For a chart coordinate $x$ the direct limit under $x$
of the \v{C}ech complexes in successive twists
computes sections over $D(x)$. This follows by
ordinary localization on each intersection
where $h$ is trivial, followed by affine
\v{C}ech exactness on $D(x)$. Filtered colimits
are exact and preserve nulls, so the ordinary
cohomology of $E$ is locally null on every principal open $D(x)$.

Choose surjections from finite sums of negative
twists successively onto $V$ and onto the
kernels, which are vector bundles by local
splitting. Such a surjection onto any coherent
sheaf is obtained by extending finite generators
on a finite cover by principal opens after multiplication by
high powers of the chart coordinates. The extension follows
from the same direct limit computation for
ordinary sections, and one can increase to a
common power while retaining generation on
each principal open. Keep terms
$F^{-i}=\OO_X(-l_i h)^{m_i}$, $0\le i\le r$,
$l_i\ge0$, in the complex $F\to V$.
We claim $V$ is a derived retract of $F$, with
a splitting still valid upon tensoring by $E$.

In fact let $\delta$ denote the \v{C}ech
differential on the cover of size $r+1$ and
$d$ the resolution differential. First take
local splittings $u^0$ into $F^0$ on the
charts. Recursively take \v{C}ech cochains
$u^{p+1}$ of degree $p+1$ with values in
$\mathcal Hom(V,F^{-p-1})$ such that
\[
           d u^{p+1}=(-1)^p\delta u^p,\qquad 0\le p<r.
\]
The right hand side takes values in the
appropriate kernel, initially because the
augmentations of the splittings are identities
and thereafter because $\delta^2=0$. The
lifts exist by projectivity on the affine
intersections. There are no cochains in degree
$r+1$.

With total differential
$\delta+(-1)^p d$ the cochains give a map from
$V$ to the total sheaf \v{C}ech resolution of
$F$ whose augmentation is the canonical map
into the resolution of $V$. The same cochains
tensored with $E$ give the asserted splitting
using the corresponding resolutions of the
tensor products. This construction only uses
the finite \v{C}ech and resolution directions,
so it also works on complexes bounded above.
Now filter by the positions of $F$ and apply
\eqref{eq:twistsize}. This gives
\eqref{eq:bundlesize} with
\[
                     d(V)=\sum_{i=0}^r m_i R^{l_i}.
\]
\end{proof}

The last argument applies without change to
a right $\mathcal A$-module $V$ supplied with
such a resolution by
$\mathcal A(-l_i h)^{m_i}$, exact at the
augmentation and up to the penultimate term,
if $V$ is finite projective on the relevant
affines. Use right module maps for the splittings
and tensor over $\mathcal A$ on the right by
$E$. In particular whenever these data are
available we have
\[
       |R\Gamma(V\otimes_{\mathcal A} E)|
                   \le \Big(\sum_i m_i R^{l_i}\Big)\|E\| .
\]

\section{The section diagram on a product of lines}\label{sec:boxequivalence}\label{sub:generic90-1}

\sectionopening{In this section, we reconstruct complexes on a product of $r$
projective lines from their sections in the $2^r$ multidegrees
of~\eqref{eq:box}. The construction changes the cohomological bounds by at
most $r$.}

Let $D_r=(\mathbf P^1_k)^r$, with $D_0$ a point. Write $\mathbf1$
for the all-ones multidegree, $\mathbf e_i$
for the $i$-th unit multidegree and $x_i,y_i$
for the coordinates in direction $i$. By a
binary diagram we mean data in $\mathscr M$
with vertices $e\in\{0,1\}^r$, two arrows
$x_i,y_i:e\to e+\mathbf e_i$ for $e_i=0$, and
commuting squares in any two distinct directions. A path from $e$
to $f$ up to these commutations exists only for
$e\le f$ and then amounts to a choice of one
coordinate in each differing direction.
Write $\mathsf D_r$ for the category of complexes
of these diagrams localized as in
Section~\ref{sec:dtel}. Thus the commutations
hold on representatives before inverting
denominators.

Define the box of $K\in\mathsf D(D_r)$ by
\begin{equation}\label{eq:box}
          \mathfrak B(K)_e=R\Gamma(D_r,K(e)).
\end{equation}
Use one \v{C}ech cover throughout, with arrows
given by the indicated coordinate multiplications.
One can use either the product affine charts
or an iterated complex using the directions
separately. The latter computes the same functor
by successively resolving in each direction
by the two coordinate opens and using affine
intersections in the final complex. Equivalently,
compare both complexes with the one obtained
by applying both sets of covers, as in
Section~\ref{sec:measuretwists}.

\begin{theorem}[compare Beilinson \cite{Bei78}]\label{th:boxequivalence}
The box is an exact equivalence
$\mathsf D(D_r)\to\mathsf D_r$. If $K$
has cohomology in $[a,b]$, its box has
cohomology in $[a,b+r]$. If the box has
cohomology in $[a,b]$, then $K$ has cohomology
in $[a-r,b]$. These implications hold also
for the individual one-sided bounds and for
the box of any fixed translate $K(l)$ in
place of the box of $K$.
\end{theorem}
\begin{proof}
First, $\mathfrak B(K)=0$ implies
$R\Gamma(K(l))=0$ for all $l\in\Z^r$.
In a single direction use
\[
 \OO(-2\mathbf e_i)\xrightarrow{\,(-y_i,x_i)\,}
 \OO(-\mathbf e_i)^2\xrightarrow{\,(x_i,y_i)\,}\OO
\]
which is locally split exact, including the two
ends.

After tensoring by $K$ in successive twists,
two consecutive vanishing values give all values
along this direction. Repeat through the $r$
directions. For each product chart take the
direct limit along multiplication by the product
of its chart coordinates as in Lemma~\ref{lem:sizeX}.
This gives local nullity on the chart.

For a vertex $e$ and a complex $W$ of coefficients
write $F_e(W)$ for the free diagram with one
copy of $W$ at $f$ per path $e\to f$ modulo
commutations, and with arrows given by
concatenation. An arrow out of $F_e(W)$ is
determined by the map from $W$ at $e$. For
one direction we have a functorial resolution
of the pair $V=(V_0\rightrightarrows V_1)$,
\[
  0\longrightarrow F_1(V_0^{\oplus2})
   \longrightarrow F_0(V_0)\oplus F_1(V_1)
   \longrightarrow V\longrightarrow0.
\]
At vertex zero the augmentation is the identity.
At vertex one it adds the two arrow values
to the last component, and projection of
its kernel to the first two components is
an isomorphism.

Thus the sequence is split at
each vertex, with splittings natural in all
other directions. Iterate and take totals with
the usual alternating signs. We obtain a
natural augmented resolution $P(V)\to V$ with
extra columns $-r,\ldots,0$, each a finite sum
of free diagrams on vertex complexes of $V$.
The augmentation is a quasi-isomorphism at each
vertex by the one-direction calculation.

On these free terms make the substitution
\[
                   F_e(W)\longmapsto\OO(-e)\otimes_k W .
\]
A map to $F_d(W')$ has components indexed by
paths $d\to e$, each a coefficient map
$W\to W'$. Send it to the sum of the maps
obtained by tensoring those coefficient maps
with the corresponding coordinate monomials
$\OO(-e)\to\OO(-d)$. This respects composition
because paths concatenate and distinct directions
commute. The resulting total complex
$\mathfrak R(V)$ is functorial, preserves
homotopies and cones with the totalization sign
convention, and sends denominators to denominators.
Indeed on a trivializing affine the substitution
in each column uses only sums of coefficient
complexes, after choosing a vector space basis
for the ring of the affine. Filter by the finitely
many columns to see the last assertion.

The natural map
\begin{equation}\label{eq:freebox}
             P(V)\longrightarrow \mathfrak B\mathfrak R(V)
\end{equation}
by inclusion of ordinary sections is an
isomorphism in the localization. For a free
term at $e$ and a test at $f$ this is the
calculation of $\OO(f-e)$. In one direction,
the two-chart difference complex is the map
from the two trivialized degree $n$ polynomial
pieces to the Laurent polynomials on the overlap.
With parameter $t$ its images span the monomials
of exponents $\ge0$ and $\le n$ respectively.
Thus for $n\in\{-1,0,1\}$ it is surjective,
with kernel basis $\{t^m:0\le m\le n\}$.

Taking tensor
products over the field gives exactly the
path basis for the kernel in degree zero and
no higher cohomology. This persists after $\otimes_kW$, since
complexes of vector spaces split. The
inclusions commute with coordinate path maps
in both variables. Filtering by the additional
columns proves~\eqref{eq:freebox}, hence
$\mathfrak B\mathfrak R\simeq1$.

For the reverse comparison use the sheaf
\v{C}ech resolution $\mathcal C(K)$ of $K$,
on a fixed product affine cover. Evaluate each
generator
\[
  \OO(-e)\otimes_k\mathfrak B(K)_e\longrightarrow
                                               \mathcal C(K)
\]
by restriction of sections on each intersection.
This defines a map on column zero of
$\mathfrak R\mathfrak B(K)$ killing the
preceding differential, because each relation
compares coordinate multiplication on a path
with that on a section. Thus we get
\[
       \mathfrak R\mathfrak B(K)
             \longrightarrow \mathcal C(K)\longleftarrow K .
\]
Apply $\mathfrak B$ to the first map and
precompose with~\eqref{eq:freebox} for
$V=\mathfrak B(K)$.

The composite is the
augmentation $P(V)\to V$ followed by the
inclusion into the double \v{C}ech complex
adding the \emph{outer} cover. Indeed at each
generator it evaluates the corresponding
monomial on the given cochain, and in negative
resolution columns it is zero. This inclusion
is a quasi-isomorphism by affine exactness on
each inner intersection. Hence $\mathfrak B$
sends the first map to an isomorphism,
and detection of zero applied to its cone
shows it is an isomorphism; so
$\mathfrak R\mathfrak B\simeq1$.

Finally the iterated two-chart calculation has
\v{C}ech positions $0,\ldots,r$, proving the
forward bounds, and the resolution defining
$\mathfrak R$ has positions $-r,\ldots,0$,
proving the reverse ones. Twisting is exact
and reflects ordinary degrees.
\end{proof}

\proofstep{Translation and evaluation}
We estimate the effect of an integral
twist on the total length of the diagram and describe the adjoints of the
face evaluations used in Section~\ref{sec:binarycuts}.

Write
\[
        B_l(K)=|\mathfrak B(K(l\mathbf1))|.
\]
Finite objects of $\mathsf D_r$ are those
cohomologically bounded with finite total
cohomology length. Finiteness of
$\mathfrak B(K)$ is equivalent to that of the
box at any other fixed multidegree. Indeed, by the Koszul complex in the proof,
in each direction a consecutive pair of sizes
$(a,b)$ shifted right has sum $\le b+(2b+a)$
and shifted left has sum $\le3a+b$.
Thus translation by $l\in\Z^r$ multiplies
box size by $\le3^{\sum_i|l_i|}$.
The cohomological assertion follows from
Theorem~\ref{th:boxequivalence}. We can take
telescopes of these diagrams using
Proposition~\ref{prop:dtel}. No commutation of
localization on affine schemes with infinite
products is used.

Evaluation at a face in one direction gives
exact functors $V_0,V_1$ to $\mathsf D_{r-1}$. Their left adjoints
$F_0,F_1$ and right adjoints $G_0,G_1$ are
\[
 \begin{array}{ll}
 F_0(W)=(W\rightrightarrows W^{\oplus2}),&
 F_1(W)=(0\rightrightarrows W),\\
 G_0(W)=(W\rightrightarrows0),&
 G_1(W)=(W^{\oplus2}\rightrightarrows W).
 \end{array}
\]
Use the inclusions for $F_0$ and the projections
for $G_1$. These formulas give the adjunctions
on diagrams by inspection, and the units,
counits and identities pass to complexes,
homotopy and localization since the functors
are exact and preserve null objects.

\section{From a finite projection to the box}\label{sec:orderedroots}\label{sub:generic91-1}

\sectionopening{In this section, we compare the size in~\eqref{eq:sizeX} with
the diagram size on the product of lines. The upper and lower bounds
in~\eqref{eq:orderedsize} differ by a factor of $2^r r!$.}

Regard $\mathbf P^r$
as the space of nonzero binary forms of degree
$r$ up to proportionality. Define
\[
       \pi:D_r\longrightarrow\mathbf P^r
\]
by multiplying the $r$ linear forms, so
$\pi^*\OO(1)=\OO(\mathbf1)$; $\pi=\mathrm{id}$ for $r=0$.

\proofstep{The ordered factors}
We compute the multiplicities
in~\eqref{eq:orderedbox} by ordering the linear factors of a binary form. The
calculation also applies when the characteristic divides $r!$.

The map $\pi$ is finite locally free of rank
$r!$. Indeed choose $r+1$ distinct rational
points of a line. The charts of forms nonzero at one of these
points cover $\mathbf P^r$, since a nonzero
form of degree $r$ has at most $r$ zeros. With this point
at infinity the form becomes a monic polynomial
of degree $r$. Its factors can likewise be
normalized to monic factors of degree one.
Over the coefficient ring adjoin a root by
the monic equation, divide out the linear
factor, and repeat. This gives successive
free ranks $r,r-1,\ldots,1$, and represents
ordered factorizations by the polynomial
division identity over arbitrary commutative
rings. This holds on all charts, including
repeated factors.

Let $\pi^\dagger$ be coinduction. For the
above finite free extensions $B/A$ it is
$\Hom_A(B,-)$ with $B$ acting through
multiplication on the argument. This local
formula commutes with localization by finite
freeness and gives the right adjoint of
$\pi_*$ by evaluation at $1$. With $\nu$ from
Section~\ref{sec:measuretwists} set
\begin{equation}\label{eq:orderedU}
      U=\pi^\dagger\nu_*\operatorname{Forget}:
        \mathsf D(X,\mathcal A)\longrightarrow\mathsf D(D_r).
\end{equation}
The three functors in~\eqref{eq:orderedU}
are exact on sheaves, preserve sums, and
preserve and reflect local nullity.

For direct image check this on inverse images
of affine charts, which are affine by finiteness.
For coinduction the underlying module on such
a chart is a positive finite number of copies
of the original module. Thus $U$ preserves and
reflects ordinary cohomological bounds, and
preserves sums with a common upper bound.
We have $U(E(lh))\simeq(UE)(l\mathbf1)$
compatibly with the forms of the projection,
by local trivialization of the twisting line.

\begin{prop}\label{prop:orderedU}
For $e\in\{0,1\}^r$ write $d_e=\sum_i e_i$
in this proposition and use $0^0=1$. Define
\begin{equation}\label{eq:orderedweights}
       n_e(j)=\sum_{i=0}^j(-1)^i\binom{r+1}{i}
                   (j-i)^{d_e}(j+1-i)^{r-d_e}
                   \quad(0\le j\le r).
\end{equation}
These are nonnegative integers with
$\sum_j n_e(j)=r!$. We have decompositions
\begin{align}
   \pi_*\OO(-e)&\simeq
        \bigoplus_{j=0}^r \OO(-j)^{n_e(j)},\label{eq:orderedsplit}\\
 R\Gamma\big((UE)(l\mathbf1+e)\big)&\simeq
        \bigoplus_{j=0}^r R\Gamma(E((l+j)h))^{n_e(j)}
                                      \label{eq:orderedbox}
\end{align}
for all integral $l$, the latter natural in $E$
after fixing the former. Moreover
\begin{equation}\label{eq:orderedsize}
            \|E\|\le B_0(UE)\le 2^r r!\,\|E\|.
\end{equation}

In particular $E$ is finite if and only if
$\mathfrak B(UE)$ is finite.
\end{prop}
\begin{proof}
The assertions for $r=0$ follow at once.
For $r>0$ let $S=k[t_0,\ldots,t_r]$ with
$t_i$ acting by the coefficient forms of $\pi$
and set
\[
      M=\bigoplus_{m\in\Z}
               H^0(D_r,\OO(m\mathbf1-e)).
\]
Then $M_m=0$ for $m<0$ and
$\dim M_m=m^{d_e}(m+1)^{r-d_e}$ for $m\ge0$, by the
monomial computation in the preceding section.

To prove freeness, resolve by the Koszul
complex of the $t_i$ on $D_r$, twisted to end
in $\OO(m\mathbf1-e)$ at position zero.
The complex contracts locally, since these
forms have no common zero. Take its \v{C}ech
double complex in columns $-r-1,\ldots,0$.
Vertical cohomology lives only in degrees $0,r$.
Indeed on each line the chart computation shows
that $\OO(n)$ has cohomology only in degree one
for $n\le-2$, none for $n=-1$, and only in degree
zero for $n\ge0$. The $r$ entries of each
multidegree differ by at most one. Degree zero
is the ordinary Koszul complex of $M$ in
degree $m$.

After horizontal homology the only possible
further differential goes from $(-r-1,r)$ to
$(0,0)$. This follows directly by lifting
horizontal boundaries successively vertically,
each step moving one column right and one
degree down after the initial horizontal step.
Both filtrations are finite and the total
complex is acyclic, so $H_q$ of the Koszul
complex of $M$ vanishes for $q>0$.
The generator quotient $M/(t_0,\ldots,t_r)M$
also vanishes in degrees $m>r$, since the
supplying column then has multidegrees at
least $-1$ and no cohomology in degree $r$.

Lift a homogeneous basis of the quotient and
map the corresponding graded free module to
$M$. It is surjective by degree induction.
The kernel has zero generator quotient, by
the long exact Koszul homology sequence using
the vanishing in degree one and the isomorphism
on generator quotients. Being bounded below in degree, the kernel
is zero by the same induction.
Multiplying the Hilbert series by $(1-z)^{r+1}$
gives the generator multiplicities
\eqref{eq:orderedweights}. Sheafification gives
\eqref{eq:orderedsplit}, since localizing in
degree zero at each chart coordinate gives exactly the
sections of $\OO(-e)$ over its inverse image
by the localization argument of
Lemma~\ref{lem:sizeX}. This also shows that the
sum of the multiplicities is $r!$ by the rank
on the monic charts.

For a complex $F$ on the base, direct image
of $(\pi^\dagger F)(e)$ identifies with
$\mathcal Hom(\pi_*\OO(-e),F)$.
Indeed for the corresponding invertible
$B$-module $J$ of the negative twist the
identity is
\[
  J^\vee\otimes_B\Hom_A(B,F)
       \simeq\Hom_B(J,\Hom_A(B,F))
       \simeq\Hom_A(J,F)
\]
where $J^\vee=\Hom_B(J,B)$. It holds termwise
and with coefficients. Take
$F=(\nu_*\operatorname{Forget} E)(l)$ and
apply~\eqref{eq:orderedsplit}. For each finite
map use an affine cover pulled back from the
base to compute sections. This proves
\eqref{eq:orderedbox}.

It remains to see that every twist in the
definition of $\|E\|$ occurs. Set
\[
   P_r(z)=\sum_e\sum_{j=0}^r n_e(j)z^j
          =(1-z)^{r+1}\sum_{m\ge0}(2m+1)^r z^m ,
\]
by the binomial theorem. Starting with $P_0=1$,
applying $2z\,d/dz+1$ to the series factor
gives the recurrence
\[
       P_{r+1}=(1+(2r+1)z)P_r+2z(1-z)P'_r.
\]
Writing $P_r=\sum_jc_{r,j}z^j$ (with $c_{r,j}=0$
outside $0\le j\le r$), this reads
$c_{r+1,j}=(2j+1)c_{r,j}+(2r+3-2j)c_{r,j-1}$,
so $c_{r+1,j}>0$ for $0\le j\le r+1$ by induction. This proves the
lower bound in~\eqref{eq:orderedsize} and the
sum of the ranks gives the upper one. The
last assertion now follows from reflection
of ordinary bounds by $U$ and
Theorem~\ref{th:boxequivalence}.
\end{proof}

In particular all tests on these finitely
many consecutive twists can be transferred
simultaneously, with no increase in the number
of twists. For a morphism the same size estimates
apply to its cone. No division by $r!$ in
the field occurs.

\section{Hearts and closed phase bounds}\label{sec:heartbounds}\label{part:generic14}

\sectionopening{In this section, we prove the properties of phase intervals
needed to pass to limits of subobjects in Section~\ref{sec:cutminimum}.}

Following the angular construction of \textit{constantterm} \cite{CT}, we shall
minimize a real additive function on subobjects of a heart. In passing to the
limit we must distinguish a strict inequality at a phase boundary from a
closed inequality.

\subsection{The abelian category of a band}\label{sub:generic92-1}

\sectionopening{In this subsection, we identify the short exact sequences in
the heart with triangles and determine which phase bounds pass to subobjects
and quotients in Lemma~\ref{lem:bandheart}.}

Even for a single orthogonal cut
$\mathcal U,\mathcal V$ we use the universal
properties of Section~\ref{sec:angularcuts}
provided $\mathcal U[1]\subset\mathcal U$
and $\mathcal V[-1]\subset\mathcal V$.
Indeed given $\mathcal U\ni A\to E\to B\in\mathcal V$,
$\Hom(\mathcal U,B)=\Hom(\mathcal U,B[-1])=0$
gives unique factorization through $A$ of maps
from $\mathcal U$ to $E$. The dual argument applies
to maps out to $\mathcal V$. Each class is
the corresponding orthogonal of the other,
so both are extension closed. Write
$\mathcal P=\mathcal V\cap\mathcal U[-1]$
for the heart. For the cut at $a$ in a nested
family with the shift convention used here
this is the band $(a,a+\pi]$.

\begin{lemma}[compare \cite{BBD82}]\label{lem:bandheart}
The heart is abelian. Exact triples in it,
including zeros at both ends, are precisely
the triples occurring in triangles with all
three terms in the heart. For nested cuts,
inside this heart at $a$ and for $a\le t\le a+\pi$,
the objects $\le t$ are closed under quotients,
and the objects $>t$ are closed under subobjects.
\end{lemma}
\begin{proof}
For $X\to Y$ in $\mathcal P$ let $C$ be
its cone and take the cut
$K[1]\to C\to Q$. The triangle
$Y\to C\to X[1]$ gives
$C\in\mathcal V[1]\cap\mathcal U[-1]$,
whence $K,Q\in\mathcal P$:
$Q[-1]\to K[1]\to C$ puts $K[1]$ in
$\mathcal V[1]$, and $C\to Q\to K[2]$ puts
$Q$ in $\mathcal U[-1]$.

The maps $K\to X$ and $Y\to Q$ obtained by
composition are kernel and cokernel. To check
the first with a test $W\in\mathcal P$, use
$\Hom(W,Q[-1])=\Hom(W,Q[-2])=0$ to identify
maps to $K$ with maps to $C[-1]$, and
$\Hom(W,Y[-1])=0$ for injectivity into maps
to $X$. The image consists of maps killed in
$Y$ by the triangle sequence. For the cokernel
use $\Hom(K[1],W)=\Hom(K[2],W)=0$ and
$\Hom(X[1],W)=0$.

By the octahedral axiom on $Y\to C\to Q$,
the fibre $J$ of $Y\to Q$ gives triangles
\[
              K\to X\to J,\qquad J\to Y\to Q
\]
with composite $X\to J\to Y$ the original
arrow, using compatible signs. They give $J\in\mathcal U[-1]$ and
$J\in\mathcal V$ respectively. The first identifies $J$
with the cokernel of $K\to X$ and the second
with the kernel of $Y\to Q$ by the same tests.
Thus coimage equals image. This proves
abelianness and also that a triangle in the
heart gives a short exact sequence. Conversely
a monomorphism has $K=0$, so its cone is
the heart cokernel; this gives the converse.

For the last assertion rotate a short exact
sequence in the heart as a triangle. A kernel
shifted by $[1]$ is $\le a$, so a quotient
of an object $\le t$ is $\le t$; a cokernel
shifted by $[-1]$ is $>a+\pi$, giving the dual
assertion for subobjects.
The cut at $t$ itself gives a subobject and
quotient in the heart by nesting.
\end{proof}

\subsection{The mass determined by the charge}\label{sub:generic92-2}

\sectionopening{In this subsection, we recover the mass from the charge and
show that the inequalities $E\le t$ and $E\ge t$ are closed under the
convergence of Lemma~\ref{lem:closedphase}.}

Assume the nested cuts, shifts and bounded
phase ranges of Section~\ref{sec:angularcuts}.
Assume a triangle-additive $Z$ with the
following stricter sector property. Every
nonzero $E\in(a,b]$ with $b-a\le\pi$
has $Z(E)\ne0$ with an argument in $(a,b]$.
Use
\[
    p_u(E)=\operatorname{Re}(e^{-\mathrm i u}Z(E)),
       \qquad I_u(E)=p_{u+\pi/2}(E).
\]
Write $E\ge a$ for $E>t$ at every $t<a$.
A family of cuts with these properties and
this charge will be called a slicing here (compare \cite{Bri07}).

\begin{lemma}\label{lem:bandmass}
Define $m(E)$ by taking the supremum of the
sums of $|Z|$ on finite interval subdivisions
of the entire phase range of $E$. Then
$m<\infty$, $m(E)>0$ for $E\ne0$, and $m$
satisfies all the slicing assumptions in
Section~\ref{sec:angularcuts}. For $E\in(a,b]$
and $w=b-a\le\pi$ one has
\begin{equation}\label{eq:bandmass}
        \cos(w/2)m(E)\le p_{(a+b)/2}(E)
                      \le |Z(E)|\le m(E).
\end{equation}
The inequalities \eqref{eq:rsubadd} hold.
\end{lemma}
\begin{proof}
Refinement increases the sums by the ordinary
triangle inequality for $Z$.

On a band of
width $<\pi$ projection at its midpoint bounds
every subdivided sum times $\cos(w/2)$.
Subdivide initially into such bands to see
finiteness. Taking common refinements proves
additivity across cuts, and the projection
argument gives~\eqref{eq:bandmass} including
the endpoint width. A nonzero object has a
nonzero piece in such a subdivision, so $m>0$.
Translation invariance follows from the phase
shift and $Z(E[1])=-Z(E)$.

The cuts commute with
finite direct sums by their universal properties.
Hence $m(E\oplus F)\le m(E)+m(F)$ by
the triangle inequality. Conversely
on a mesh of width $h<1$ the projection at
each midpoint for the sum is at least
$\cos(h/2)$ times the sum of the two masses
in that interval. Add and let $h\to0$.
This proves direct sum additivity. Thus the
assumptions of Section~\ref{sec:angularcuts}
hold, and the proof there gives
\eqref{eq:rsubadd}.
\end{proof}

\begin{lemma}\label{lem:closedphase}
If $\operatorname{cone}f_j$ has mass tending
to zero for arrows between $E_j$ and $E$, in
either direction, then a common bound $\le t$
or $\ge t$ for $E_j$ passes to $E$.
Moreover $E\le t$ follows from $E\le t+\delta$
for every $\delta>0$.
\end{lemma}
\begin{proof}
For all $u$ the functions $r_u$ of
Section~\ref{sec:angularcuts} satisfy
\[
             |r_u(E_j)-r_u(E)|\le m(\operatorname{cone} f_j)
\]
by rotation of~\eqref{eq:rsubadd} and
$0\le r_u\le m$. If $E_j\le t$, then
$r_u(E)=0$ for $u>t+\pi/2$. The same vanishing
follows from $E\le t+\delta$ for all $\delta>0$.

Every closed subinterval of
$(t,\infty)$ is covered by finitely many open
intervals on which a corresponding kernel in
\eqref{eq:rtintegral} is strictly positive for
one of these $u$.
 The finite sum of the
kernels has positive minimum on the compact
interval, so its vanishing integral forces
the mass of every half-open subinterval there
to be zero. Thus $E_{>t}$ belongs to
$(t,t+\delta]$ for all $\delta>0$, by
boundedness of the phase range and positivity
of the mass. If $E_{>t}\ne0$, $Z(E_{>t})$ would have an
argument in every $(t,t+\delta]$, which is
impossible.

For the lower bound $\ge t$ the same argument
gives $r_u(E)=0$ for $u<t-\pi/2$, so
$E_{\le w}=0$ for each $w<t$. Here no
vanishing at the single phase $t$ is claimed.
\end{proof}

\section{Attaining the minimum that defines a cut}\label{sec:cutminimum}

\sectionopening{In this section, under the hypotheses of
Proposition~\ref{prop:cutminimum}, we construct the largest subobject
minimizing a real additive function on the heart of
Section~\ref{sec:heartbounds}. The argument allows positive lengths
arbitrarily close to zero.}

The preliminary cuts will first come from the two faces of a diagram in
Section~\ref{sec:binarycuts} and later from forgetting an algebra action in
Section~\ref{sec:alglimits}. We separate the order argument from the
construction of limits, which is different in the two cases.

\subsection{Preliminary data}\label{sub:generic93-1}

\sectionopening{In this subsection, we reduce the minimization to subobjects
satisfying~\eqref{eq:tightcut} and bound the variation of the additive
function along monotone sequences.}

Suppose we have nested orthogonal cuts $\sigma$
on a triangulated category, with triangles,
bounded phase ranges and the shift convention
of Section~\ref{sec:angularcuts}. No charge for
these cuts is needed. Fix a real $u$ and put
\[
      b_-=u-\pi/2,\quad b_+=u+\pi/2,\qquad
            \mathcal P=(b_-,b_+]_\sigma .
\]
This is the heart of Lemma~\ref{lem:bandheart}.
Let $i$ be a real additive function on its
short exact sequences and take $0<\eta<\pi/2$.
Assume that $i$ is strictly positive on nonzero
objects of $(u+\eta,b_+]_\sigma$ and strictly
negative on nonzero objects of
$(b_-,u-\eta]_\sigma$.

For $D\in\mathcal P$
consider subobjects $K\subset D$ satisfying
\begin{equation}\label{eq:tightcut}
          K\le_\sigma u+\eta,\qquad
                        D/K>_\sigma u-\eta .
\end{equation}
For this section call them tight. Suppose also
there is a real additive $h_u$ on the heart
such that on every nonzero object
$J\in(u-\eta,u+\eta]_\sigma$ we have
\begin{equation}\label{eq:cutheight}
        |i(J)|\le h_u(J),\qquad h_u(J)>0 .
\end{equation}

Every $K\subset D$ can be made tight in two
steps. Replace it first by $K_{\le_\sigma u+\eta}$.
Next insert into this new subobject the low part
of its quotient at $u-\eta$, by inverse image
under the quotient map from $D$. The new object
retains the first bound by extension closure.
Each nontrivial change strictly decreases $i$
by the signs on the two strips. Also every tight
object satisfies
\[
       D_{\le_\sigma u-\eta}\subset K\subset
                            D_{\le_\sigma u+\eta}
\]
by orthogonality or the universal property of
the cuts. The two outer objects are themselves
tight.

If $K\subset K'$ are tight then $K'/K$
lies in $(u-\eta,u+\eta]_\sigma$, since it is
a quotient of $K'$ and a subobject of $D/K$.
Consequently
\begin{equation}\label{eq:cutdiff}
       |i(K')-i(K)|\le h_u(K')-h_u(K)
\end{equation}
with the right side strictly positive if the
inclusion is strict. In particular $h_u$ and
$i$ are bounded on the tight objects and along
any monotone sequence of them the total variation
of $i$ is finite.

\begin{prop}\label{prop:cutminimum}
Suppose the following limits exist for each $D$.
\begin{enumerate}
\item For every increasing sequence of tight
subobjects $K_j$ there is a subobject
$K\le_\sigma u+\eta$ with
$i(K)=\lim_j i(K_j)$ containing them all and
contained in every tight upper bound of them.
\item For every decreasing sequence of tight
subobjects there is a subobject with $i$ equal
to the limit of their values.
\end{enumerate}
Then $i$ attains a minimum on all subobjects of
$D$, and there is a largest minimizing subobject
$D_0$.

Every quotient of $D_0$ has $i\le0$,
and each nonzero subobject of $D/D_0$ has $i>0$.
\end{prop}
\begin{proof}
By the two-step modification the infimum $a$ on
all subobjects equals that on tight subobjects,
so is finite. For tight $K,J$ their ordinary
sum $S$ is a quotient of $K\oplus J$ and
already has the upper phase bound. Inserting
$(D/S)_{\le_\sigma u-\eta}$ gives the least
tight upper bound $K\vee J$. Indeed this
inserted part maps to zero in the quotient by
any tight upper bound, by orthogonality. By
additivity and the two-step modification,
\[
   i(K\vee J)\le i(S)=i(K)+i(J)-i(K\cap J).
\]

Since $K\cap J$ is a subobject, $i(K\cap J)\ge a$.
Thus
\begin{equation}\label{eq:joinexcess}
      i(K\vee J)-a\le (i(K)-a)+(i(J)-a).
\end{equation}
For an increasing sequence, the subobject $K$
in the first hypothesis has the upper phase
bound. Inserting the missing low part of $D/K$
now gives the least tight upper bound, by the
same orthogonality. Its $i$ is at most the
limit of the values. Consequently countable
tight joins exist. Form successive finite joins
and take their least tight upper bound. By
\eqref{eq:joinexcess} the excess of $i$ above
$a$ for this join is bounded by the sum of
the separate excesses.

Take tight $K_j$ with $i(K_j)\le a+2^{-j}$
and form
\[
                   U_N=\bigvee_{j\ge N} K_j.
\]
Since $U_N$ is the least tight upper bound of the indicated family,
$U_{N+1}\subset U_N$. By~\eqref{eq:joinexcess} and the increasing limit
argument,

\[
       0\le i(U_N)-a\le\sum_{j\ge N}2^{-j}=2^{1-N}.
\]

The second limit hypothesis gives a subobject attaining $a$. The bound for
the joins tends to zero because the chosen errors are summable.
Every minimizer is tight since otherwise one
of the two changes would strictly lower $i$.
The countable join of minimizers is again a
minimizer. Take such a join of a sequence whose
values of $h_u$ approach the supremum over
minimizers. By~\eqref{eq:cutdiff} this join
$D_0$ attains that supremum. Joining with any
other minimizer cannot strictly increase it as
a subobject, by strict increase of $h_u$ under
strict inclusion of tight objects. Thus every minimizer lies in $D_0$.

For a quotient of $D_0$, its kernel in $D_0$
is also a subobject of $D$, of $i$ at least
$a$. Hence the quotient has $i\le0$. For a
nonzero subobject of $D/D_0$ its inverse image
strictly contains $D_0$, so has $i>a$, proving
the last assertion.
\end{proof}

\subsection{The resulting orthogonal pair}\label{sub:generic93-2}

\sectionopening{In this subsection, we use the signs of the additive function
on quotients and subobjects in Proposition~\ref{prop:cutminimum} to construct
an orthogonal cut at a fixed angle.}

Put
\[
 \begin{aligned}
 \mathcal T_u&=\{D\in\mathcal P:\ 
             i(J)\le0\text{ for every quotient }J\text{ of }D\},\\
 \mathcal F_u&=\{D\in\mathcal P:\ 
             i(J)>0\text{ for every nonzero subobject }J\text{ of }D\}.
 \end{aligned}
\]
No nonzero map goes from $\mathcal T_u$ to
$\mathcal F_u$, by considering its image.
Proposition~\ref{prop:cutminimum} gives a
short exact sequence with first and last terms
in these respective classes for every middle
term in $\mathcal P$.

Define $\le' u$ to consist of extensions, in
that order, of a first term $\le_\sigma b_-$
and a last term in $\mathcal T_u$. Define $>'u$
by first term in $\mathcal F_u$ and last term
$>_\sigma b_+$. Take isomorphism closures.
Any $E$ fits into a cut triangle for these
classes. In fact let $D=E_{(b_-,b_+]_\sigma}$
and use the fibre of
\[
         E_{\le_\sigma b_+}\longrightarrow D
                                \longrightarrow D/D_0
\]
as lower part, with its map to $E$. The two
required extensions follow by successive cones.
All four possible pairs of factors are orthogonal,
so the two classes are orthogonal.

By the signs
on the outside strips,
\begin{equation}\label{eq:roughretain}
  E\le' u\ \Longrightarrow\ E\le_\sigma u+\eta,\qquad
  E>'u\ \Longrightarrow\ E>_\sigma u-\eta .
\end{equation}
Indeed a nonzero upper strip in $\mathcal T_u$
would give a quotient of positive $i$ and a
nonzero lower strip in $\mathcal F_u$ would
give a subobject of negative $i$.
Thus the lower class shifted by $[1]$ lies
below $b_-$ in the preliminary cuts, and the
upper class shifted by $[-1]$ lies above $b_+$.
The universal properties and mutual orthogonality
of a cut follow. On $\mathcal P$ the two classes
restrict exactly to $\mathcal T_u,\mathcal F_u$
by uniqueness of the decomposition. The new
classes themselves do not depend on $\eta$, so
\eqref{eq:roughretain} holds for every $\eta$
for which the outside signs hold, even if the
limits were proved for just one $\eta$.

\subsection{Checking the limits on finite diagrams}\label{sub:generic93-3}

\sectionopening{In this subsection, we apply Proposition~\ref{prop:dtel} to
the monotone sequences of Proposition~\ref{prop:cutminimum}. The height
differences bound the sum of the masses of the successive cones.}

Suppose $\sigma$ is a slicing of the finite
objects of $\mathsf D_r$, with mass $\mu$
comparable to total diagram size. Assume that
on a fixed phase band all the objects have
common upper and lower ordinary cohomological
bounds. Suppose further that for a constant
$C$,
\[
  \mu(J)\le C h_u(J)
         \quad\text{on }(u-\eta,u+\eta]_\sigma,
       \qquad |i(J)|\le C\mu(J)
         \quad\text{on the heart}.
\]
For the latter inequality assume $i$ extends
to a triangle-additive function satisfying the
same bound on the entire finite category.

\begin{lemma}\label{lem:diagramlimits}
Both limit hypotheses of
Proposition~\ref{prop:cutminimum} hold under
these conditions.
\end{lemma}
\begin{proof}
For a monotone sequence $K_j$ the cone of
each transition inclusion is the quotient in
the heart, of mass $\le C|h_u(K_{j+1})-h_u(K_j)|$.
These bounds are summable since $h_u$ is monotone
and bounded on the sequence; hence so are the
ordinary sizes of the cones. Form the appropriate telescope
$K$ of Proposition~\ref{prop:dtel}. In the
increasing case extend the compatible arrows
to $D$ to a map $K\to D$. In the decreasing
case compose $K\to K_j$ with the inclusion
into $D$, independently of $j$.

Write $B$ for
the cone of $K\to D$. The maps between $K_j$
and $K$ over $D$ give comparisons between
$D/K_j$ and $B$ whose cones are translates
of the comparison cones for the first terms,
by the octahedral axiom. All these comparison cones have mass $\to0$,
by~\eqref{eq:telescopeerr} and comparability.
Thus
\[
    K\le_\sigma u+\eta,\qquad B\ge_\sigma u-\eta,
                 \qquad i(K)=\lim_j i(K_j)
\]
by Lemma~\ref{lem:closedphase} and the bound
on the extended $i$.

We obtain $B>_\sigma b_-$ since $\eta<\pi/2$.
The triangle $B[-1]\to K\to D$ gives
$K>_\sigma b_-$ and $D\to B\to K[1]$ gives
$B\le_\sigma b_+$. Hence both are in the
heart, so $K\to D$ is a monomorphism there.
This suffices for the decreasing case. In the
increasing case $K$ contains every stage, and
if $T$ is a tight upper bound, the map
$K\to D/T$ vanishes on each stage. It vanishes
on $K$ by the telescope triangle since
$\Hom(K_j[1],D/T)=0$ for all $j$, by heart
orthogonality. This proves $K\subset T$.
\end{proof}

\section{From the individual cuts to a slicing}\label{sec:improvecuts}

\sectionopening{In this section, we combine the minimization hypotheses of
Section~\ref{sec:cutminimum} at every angle with the sector
estimate~\eqref{eq:prelimsector} to prove nesting and the lower mass bound
with factor $\cos\theta$.}

Let $\sigma$ denote the preliminary cuts of Section~\ref{sec:cutminimum}. Let $Z'$
be triangle-additive with values in $\C$, and
let $0\le\mu<\infty$ with $\mu(E)>0$ for $E\ne0$
and $\mu(B)\le\mu(A)+\mu(C)$ for every triangle
$A\to B\to C$. Write $p'_u,I'_u$ for the
real and imaginary projections of $e^{-\mathrm i u}Z'$.
Fix $0\le\theta<\pi/2$. Assume
\begin{enumerate}
\item At every $u$, for $i=I'_u$ the hypotheses
of Proposition~\ref{prop:cutminimum} are satisfied
with some $\eta\in(\theta,\pi/2)$. The outside
strip signs hold for every such $\eta$.
\item Whenever $E\in(s-w,s]_\sigma$ with
$w>0$ and $w+\theta<\pi/2$,
\begin{equation}\label{eq:prelimsector}
                    p'_s(E)\ge\cos(w+\theta)\,\mu(E).
\end{equation}
\end{enumerate}

\begin{theorem}\label{th:improvecuts}
The individual cuts $\le' u,>'u$ of
Section~\ref{sec:cutminimum} give a slicing
with charge $Z'$ and mass $m'$ satisfying
\begin{equation}\label{eq:slicelower}
                       \cos\theta\,\mu(E)\le m'(E).
\end{equation}
\end{theorem}
\begin{proof}
The construction respects shifts since
$Z'(E[1])=-Z'(E)$ and the preliminary cuts
respect shifts, so the sign classes are shifted
to those at $u-\pi$. The inclusions
\eqref{eq:roughretain} hold at every $u$ and
for every $\theta<\eta<\pi/2$.
By orthogonality the preliminary lower
class at $u-\eta$ is contained in the new lower
class at $u$, and the preliminary upper class
at $u+\eta$ is contained in the new upper class
there. Hence every object has both bounds in the
new system.

\proofstep{Projection from one side}
Suppose $E>'u$ and $E\le_\sigma u+v$ with
$\theta<v<\pi/2$. By~\eqref{eq:roughretain}
$E>_\sigma u-v$, so $E\in\mathcal F_u$ in the
preliminary heart for $u$. We claim
\begin{equation}\label{eq:projfromside}
               p'_{u+v}(E)\ge\cos v\cos\theta\,\mu(E).
\end{equation}
Take a subdivision of $(-v,v]$ of mesh $w$ with
right endpoints $s_1<\cdots<s_N=v$, $s_0=-v$.
Let $E_j$ be the piece for $\sigma$ in
$(u+s_{j-1},u+s_j]$. All partial sums
$\sum_{j\le k}I'_u(E_j)$ are nonnegative
because the corresponding lower cuts are
subobjects of $E$ in that heart.

For sufficiently
small $w$,
\[
 p'_u(E_j)+\tan(s_j)I'_u(E_j)
       =\frac{p'_{u+s_j}(E_j)}{\cos s_j}
       \ge\cos(w+\theta)\,\mu(E_j)
\]
by~\eqref{eq:prelimsector}. Sum the inequalities.
Replacing the tangents on the left by $\tan v$
adds
\[
   \sum_{k<N}\big(\tan s_{k+1}-\tan s_k\big)
                    \sum_{j\le k} I'_u(E_j)\ \ge0.
\]
On the right $\sum_j\mu(E_j)\ge\mu(E)$ by successive
triangles. Multiply by $\cos v$ and let $w\to0$
to prove~\eqref{eq:projfromside}.

\proofstep{Nearby cuts}
Put $g=(\pi/2-\theta)/3$. If a nonzero object
satisfies $E>'u$, $E\le' u'$ with $|u'-u|\le g$,
then \eqref{eq:roughretain} with $\eta=\theta+g$
places it in both preliminary hearts and gives
$E\le_\sigma u+\theta+2g$. Take
$v=\theta+2g=\pi/2-g$ in~\eqref{eq:projfromside}.
The charge is nonzero with an argument relative
to $u$ in $(-g,\pi-g)$. Since
$E\in\mathcal F_u$ and $E\in\mathcal T_{u'}$,
$I'_u(E)>0$ and $I'_{u'}(E)\le0$. The first
inequality puts the relative argument in
$(0,\pi-g)$, and subtracting $u'-u$ from it
leaves an angle in $(-\pi,\pi)$. The second
inequality therefore forces $u'>u$ and the
relative argument to lie in $(0,u'-u]$.

For $u\le u'\le u+g$ take any $E\le' u$ and
its new cut $A\to E\to B$ at $u'$. We have
$A[1]\le_\sigma u'-\pi/2\le u-\theta-2g$.
Hence $A[1]\le' u$, and by extension so is
$B$. Since $B>'u'$, the nearby-cut argument
in reverse order forces $B=0$. This proves
nesting at distance at most $g$, hence at all
distances by finite iteration. The upper halves
are nested by orthogonality. Subdivide any band
of width at most $\pi$ into intervals of width
at most $g$.

Their nonzero pieces have charges
in the prescribed half-open sectors by the same
argument. The sum of those vectors is nonzero
if there is a nonzero piece and has an argument
in the whole band.
 Indeed after rotating the top
endpoint to zero all imaginary parts are
nonpositive, and pieces with zero imaginary
part lie on the positive ray. For width
$<\pi$ convexity also preserves the strict
lower boundary. We have proved the slicing
property.

\proofstep{Mass}
For $E\in(u,u+w]'$ take $v=\theta+g$ and
$0<w<g/2$. The hypotheses for
\eqref{eq:projfromside} hold by
\eqref{eq:roughretain} with $\eta=\theta+g/2$.
By the sector property and the Lipschitz
bound for cosine,
\[
       \cos v\cos\theta\,\mu(E)
           \le p'_{u+v}(E)
           \le(\cos v+w)m'(E).
\]
Sum over a subdivision of the new phase range
of an arbitrary object with mesh at most $w$.
Use subadditivity of $\mu$ and additivity of
$m'$ across the cuts. Let $w\to0$ to obtain
\eqref{eq:slicelower}.
\end{proof}

\begin{lemma}\label{lem:transfermass}
In a slicing, if $A\to B\to C$ is a triangle
with $A\le s+\pi$ and $C>s-\pi$, then
\begin{equation}\label{eq:transfermass}
                       I_s(B_{\le s})\le I_s(A).
\end{equation}
Consequently, if $U$ is an exact functor
between categories with slicings with
$Z'(E)=Z(UE)$, and
$E\le' s\Rightarrow UE\le s+\pi$ and
$E>'s\Rightarrow UE>s-\pi$ for all $s$, then
$m'(E)\le m(UE)$.
\end{lemma}
\begin{proof}
Put $W=\operatorname{cone}(A_{\le s}\to B)$.
The triangle $A_{>s}\to W\to C$ puts $W>s-\pi$.
Take the fibre of $B\to W\to W_{>s}$. It
fits into a triangle with first term $A_{\le s}$
and third term $W_{\le s}$ and is therefore
$\le s$. So it is $B_{\le s}$ by uniqueness
of the cut. Now $I_s(W_{\le s})\le0$ and
$I_s(A_{>s})\ge0$ by the two bands. This
proves~\eqref{eq:transfermass}.

Apply this inequality to the image of the
source cut of $E$ at each of $s=t\pm\pi/2$.
For the plus sign $I_s=-p_t$ and for the minus
sign $I_s=p_t$. Subtracting the resulting
bounds gives $r'_t(E)\le r_t(UE)$. Integrate
using~\eqref{eq:rtintegral}.
\end{proof}

\section{The slicing on binary diagrams}\label{sec:binarycuts}

\sectionopening{In this section, we apply Theorem~\ref{th:improvecuts}
successively to the directions of a binary diagram. At each step the new mass
lies between $\cos\theta$ times the weighted sum of the two face masses and
that sum itself.}

On the finite objects of $\mathsf D_r$ take
parameters $z_i$ in the open upper half-plane.
Define
\begin{equation}\label{eq:boxcharge}
 Z_{\boldsymbol z}(E)=\sum_{e\in\{0,1\}^r}
       \bigg(\prod_{i:e_i=0}(1-z_i)\bigg)
       \bigg(\prod_{i:e_i=1} z_i\bigg)\chi_L(E_e).
\end{equation}
Here $\chi_L(E_e)$ is the alternating cohomology
length of the vertex complex $E_e$; the charge is
triangle-additive by the long exact sequences.

\begin{theorem}\label{th:binarycuts}
There is a slicing with charge~\eqref{eq:boxcharge}
constructed by adjoining the directions one at a
time, in any fixed order. Its mass is comparable
to $|E|$ with constants depending only on the
parameters. For a fixed phase upper bound
there is a uniform upper bound on vertex
cohomological degrees, and conversely. The same
assertions hold for lower bounds.

More precisely, use $V_0,V_1$ for evaluation
in the last direction adjoined. Use unprimed
letters on the previous category and primes
for the new slicing. With $z$ the last parameter
put
\begin{equation}\label{eq:binaryargs}
 \begin{gathered}
   1-z=a_0 e^{\mathrm i\alpha},\quad z=a_1e^{\mathrm i\beta},
   \qquad a_0,a_1>0,\quad -\pi<\alpha<0<\beta<\pi,\\
   l=(\alpha+\beta)/2,\qquad
   \theta=(\beta-\alpha)/2,\qquad
   \mu(E)=a_0m(V_0E)+a_1m(V_1E).
 \end{gathered}
\end{equation}
Then $0<\theta<\pi/2$ and
\begin{equation}\label{eq:binarymass}
                 \cos\theta\,\mu(E)\le m'(E)\le\mu(E).
\end{equation}

For every $u$,
\begin{equation}\label{eq:binaryfaces}
 \begin{aligned}
 V_0E\le u-\alpha,\quad V_1E\le u-\beta
                    &\ \Longrightarrow\ E\le' u,\\
 E\le' u &\ \Longrightarrow\ V_iE\le u-\alpha
                                            \quad(i=0,1),\\
 E>'u &\ \Longrightarrow\ V_iE>u-\beta\quad(i=0,1),\\
 V_0E,V_1E>u-\alpha &\ \Longrightarrow\ E>'u.
 \end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
At $r=0$ give ordinary cohomological degree
$j$ phase $j\pi$, using ordinary truncations.
A band of width at most $\pi$ contains at most
one such phase, so alternating length has the
required strict sector property. The mass
equals ordinary size. Assume the assertion up
to the previous category. Since
\[
       a_0a_1\sin(\beta-\alpha)
               =\operatorname{Im}\big(\overline{1-z}\,z\big)
               =\operatorname{Im}z>0
\]
and $0<\beta-\alpha<2\pi$, we have
$0<\theta<\pi/2$.

\proofstep{Simultaneous face cuts}
We first give $E$ the lower or upper bound
$t$ when both faces have the corresponding
bound $t$ in the previous slicing. To see that
this gives a cut, map
$F_0((V_0E)_{\le t})$ to $E$ by adjunction,
using Section~\ref{sec:boxequivalence}. Its cone $B$ has
$V_0B>t$. Map
$F_1((V_1B)_{\le t})$ to $B$; its cone $C$
has $V_0C,V_1C>t$.
The fibre of $E\to C$ is an extension of the
two free terms, by the octahedral axiom. Both
free terms have lower faces, and by adjunction
are left orthogonal to all objects with upper
faces.

If $E$ already has lower faces, then
$C$ also has lower faces by rotation, hence
vanishes by inspection at the vertices.
Consequently every object with lower faces
has this orthogonality and we have precisely
the desired cut. It respects shifts and is
nested by the face definitions. Evaluation at
either face gives its cut triangle by uniqueness.

Shift all these phases by $l$ and call the
resulting preliminary cuts $\sigma$. Thus
$E\le_\sigma t$ means $V_iE\le t-l$ for $i=0,1$. They give a slicing with charge
\[
         Z^\sigma(E)=e^{\mathrm i l}
                      (a_0 Z(V_0E)+a_1 Z(V_1E)).
\]
The sector property follows from adding charges
in the same half-open sector. The corresponding
mass is $\mu(E)$, by the separate face
subdivisions on a common mesh and the midpoint
bound~\eqref{eq:bandmass} as its width goes to
zero. In particular $\mu$ is comparable to
ordinary size, and phase bands give common
ordinary bounds, by induction.

\proofstep{Changing the charge}
Now use
\[
             Z'(E)=(1-z)Z(V_0E)+z Z(V_1E).
\]
The two preliminary face contributions turn by
$-\theta,+\theta$ respectively. Thus a nonzero
piece in $(u+\eta,u+\pi/2]_\sigma$ has
$I'_u>0$ for any $\theta<\eta<\pi/2$, since
the two rotated sectors are in $(u,u+\pi)$.
Similarly the strip $(u-\pi/2,u-\eta]_\sigma$
has the strict negative sign. For an interval
$(s-w,s]_\sigma$ with $w+\theta<\pi/2$,
projection at $s$ of each rotated contribution
is at least $\cos(w+\theta)$ times its mass
with the corresponding weight.

This follows
by projecting an arbitrary subdivision of that
face's interval, then taking the supremum.
Thus~\eqref{eq:prelimsector} holds. Moreover
$|I'_u|\le |Z'|\le\mu$ everywhere. Set
$h_u=p_u^\sigma/\cos\eta$. On
$(u-\eta,u+\eta]_\sigma$,
\eqref{eq:bandmass} gives $h_u\ge\mu$.
Lemma~\ref{lem:diagramlimits} verifies the limit
hypotheses. Theorem~\ref{th:improvecuts} now
gives the new slicing and the lower mass bound.

For the upper bound use the product category
of two copies of the previous one. On them
shift phases by $\alpha,\beta$ respectively
and give charges the respective multipliers
$1-z,z$. Take componentwise cuts and sum the
two charges. As for $Z^\sigma$, this gives a
slicing with mass the sum of the two weighted
masses. For the exact functor $E\mapsto(V_0E,V_1E)$
the pullback of this charge is precisely $Z'$.
By~\eqref{eq:roughretain}, an object $\le' u$
has both image phases bounded above by
$u+\eta+\theta<u+\pi$. Similarly for $>'u$
the image is $>u-\eta-\theta>u-\pi$.
Lemma~\ref{lem:transfermass} gives the upper
bound in~\eqref{eq:binarymass}. This also
proves comparability with ordinary size.

\proofstep{The face bounds}
Suppose first $V_0E\le u-\alpha$,
$V_1E\le u-\beta$. These give
$E\le_\sigma u+\theta$. Remove its preliminary
lower part at $b_-=u-\pi/2$, leaving $D$ in
the preliminary heart at $b_-$. The faces of
$D$ retain the same bounds as those of $E$,
by rotation, since the removed part shifted
by $[1]$ has both bounds. Every quotient of $D$
in this heart retains them too, since its
kernel shifted by $[1]$ lies below $b_-$
for $\sigma$.
 For either face of such a quotient
the charge after rotation lies in $(u-\pi,u]$
if nonzero. In fact the strict lower bound is
at least $u-\pi/2-\theta>u-\pi$ by membership
in the preliminary heart, and the two upper
bounds give the endpoint $u$. Thus $D\in\mathcal T_u$, proving the first
implication of~\eqref{eq:binaryfaces}.

If $E\le' u$ then $V_iE\le u+\eta-l$ for
every $\theta<\eta<\pi/2$. By
Lemma~\ref{lem:closedphase} this implies
$V_iE\le u-\alpha$. For the third implication,
if $W\le u-\beta$, then both $F_0(W)$ and
$F_1(W)$ are $\le' u$ by the first implication.
Test against $E>'u$ and apply adjunction to
get $V_iE>u-\beta$ by orthogonality. This
retains the strict endpoint. Finally if both
faces of $E$ are $>u-\alpha$, the second
implication and the simultaneous face cut put
$E$ in the right orthogonal of the new lower
half at $u$. This gives the fourth implication.

Applying~\eqref{eq:binaryfaces} inductively
shows, for example, that vertex degrees $\le j$
give phase $\le j\pi+\sum_i\beta_i$, and phase
$\le u$ gives vertex degrees
$\le\lfloor(u-\sum_i\alpha_i)/\pi\rfloor$.
Phase $>u$ gives vertex degrees strictly larger
than $(u-\sum_i\beta_i)/\pi$, and vertex degrees
$\ge j$ give phase $>t$ for every
$t<j\pi+\sum_i\alpha_i$. This proves the
inductive assertions on ordinary bounds.
\end{proof}

\section{Permutations and arbitrary translations}\label{sec:twistangles}

\sectionopening{In this section, we prove that the slicing of
Theorem~\ref{th:binarycuts} is independent of the order of the factors and
that a twist by $l$ changes the cuts by at most $2\sum_i
|l_i|/\operatorname{Im}z_i$.}

For two slicings on
the same category call $b\ge0$ a bound for
their distance if
\[
       E\le_1 t\ \Longrightarrow\ E\le_2 t+b,
      \qquad
       E\le_2 t\ \Longrightarrow\ E\le_1 t+b
\]
for all $t$; equivalently, by orthogonality,
$E>_1t\Rightarrow E>_2t-b$ and
$E>_2t\Rightarrow E>_1t-b$. The distance is
the infimum of such $b$, possibly $\infty$. A finite infimum is itself
a bound by Lemma~\ref{lem:closedphase} for
the lower classes. The triangle inequality
follows by composing inclusions. Zero distance
means that all cuts agree.

\begin{lemma}[compare \cite{Bri07}]\label{lem:cutrigidity}
If the charges agree and the distance is at
most $\pi$, the cuts agree. More quantitatively,
suppose a bound $b<\pi$ is known and
\[
                 |Z_2(E)-Z_1(E)|\le\delta m_1(E)
\]
on all objects. Then the distance is at most
$w$ whenever
\begin{equation}\label{eq:cutrigidity}
       0<w\le\min(1,b),\qquad w+b\le\pi,
         \qquad\delta<\sin w\cos(b/2).
\end{equation}
\end{lemma}
\begin{proof}
For the first assertion take $E>_1 t$ and
let $A\to E\to B$ be its second cut at $t$.
Then $A\le_1 t+\pi$, and $B[-1]>_1 t$, so
$A>_1 t$. Also $E>_2 t-\pi$ gives $A>_2 t-\pi$
by rotation. Thus $A\in(t,t+\pi]_1\cap(t-\pi,t]_2$, and
the two charge sectors are disjoint, so $A=0$. This gives the inclusion of upper halves,
and we can interchange the slicings.

For the quantitative assertion let $E\le_1 t$
and take its second cut at $t+w$. The upper
part $B$ is in
\[
              (t+w-b,t]_1,\qquad (t+w,t+b]_2.
\]
For the first upper bound use the lower part
shifted by $[1]$, which is $\le_1 t+w+b-\pi$.
The remaining bounds follow from the definition
of distance and nesting. Next for $E>_1 t$
take the second cut at $t-w$. Its lower part
$A$ is in
\[
              (t,t-w+b]_1,\qquad (t-b,t-w]_2,
\]
using the second upper part shifted by $[-1]$,
which is $>_1 t-w-b+\pi$. Empty bands already
give zero. In either case, the two sectors have
circular separation at least $w$, since the gap
on the other side is at least $2\pi-2b+w$.

For a nonzero part $J$ the first charge has
modulus at least $\cos(b/2)m_1(J)$ by
\eqref{eq:bandmass}. Its distance to the other
sector is at least $\sin w$ times that modulus,
by perpendicular projection if the nearer ray
makes an acute angle, and otherwise by distance
to zero. This contradicts~\eqref{eq:cutrigidity}.
Thus $B=0$ in the first test and $A=0$ in the
second. The two resulting inclusions, using
orthogonality on the upper one, prove the bound.
\end{proof}

\subsection{Order independence}\label{sub:generic96-1}

\sectionopening{In this subsection, we use the rigidity criterion of
Lemma~\ref{lem:cutrigidity} to compare the slicings obtained by adjoining the
same directions in different orders.}

The cuts of Theorem~\ref{th:binarycuts}, in
any one order, are continuous for this distance
in the upper-half-plane parameters. Induct on
the number of directions. If the old and new
parameters in the last direction have arguments
$\alpha,\beta$ and $\widetilde\alpha,\widetilde\beta$
as in~\eqref{eq:binaryargs}, and the preceding
cuts have distance at most $b_0$, then
\eqref{eq:binaryfaces} gives the bound
\[
        b_0+\max(\widetilde\beta-\alpha,\,
                                  \beta-\widetilde\alpha).
\]
Indeed apply the second implication to bound
both old faces, change parameters on the faces
and use the first implication for the new
parameters.

Then interchange the choices.
Locally this preliminary bound is at most some
fixed $b<\pi$, since $\beta-\alpha<\pi$.
At a fixed tuple $\boldsymbol z$, the charge
change under any sufficiently small perturbation
is bounded by $\delta m_{\boldsymbol z}(E)$
for arbitrarily small $\delta$, uniformly in
$E$. This follows from~\eqref{eq:boxcharge},
$|\chi_L(E_e)|\le|E_e|$ and comparability.
Lemma~\ref{lem:cutrigidity} proves continuity
by taking successively smaller fixed $w>0$.

The distance from ordinary vertex cuts, with
degree $j$ at $j\pi$, is bounded by
$\sum_i\max(-\alpha_i,\beta_i)$ by the two
lower comparisons of~\eqref{eq:binaryfaces}.
Near $z_i=1/2$ approached from above this can
be made arbitrarily small. Any two orders
therefore give the same cuts there by equal
charges and Lemma~\ref{lem:cutrigidity}. The
set of equality is closed by continuity and
open by that same lemma and continuity; since
the product of upper half-planes is connected,
the cuts are independent of the order.
In particular a permutation of directions and
parameters transports the slicing. For equal
parameters every permutation preserves it.

\subsection{The translation identity}\label{sub:generic96-2}

\sectionopening{In this subsection, we relate twisting in a single direction
to horizontal translation of its parameter and deduce the bound in
Proposition~\ref{prop:twistloss}.}

On $\mathsf D(D_r)$ use the finite subcategory
defined by the box and the slicing transported
by Theorem~\ref{th:boxequivalence}. Permutation
of factors is compatible with permutation of
the diagram by computing on the permuted
\v{C}ech cover. In one direction placed last,
let $V_jE$ be the zero face after twisting in
that direction by $j$. Thus $V_1$ agrees with
the previous first-degree face. The line
sequence in the proof of
Theorem~\ref{th:boxequivalence} gives triangles
\begin{equation}\label{eq:threefaces}
            V_{j-1}E\to (V_jE)^{\oplus2}\to V_{j+1}E .
\end{equation}
These hold in the category of diagrams in
the remaining directions, by applying their
section complexes with all the coordinate maps.

For the twist by $-1$ replace the last parameter
$z$ by $z+1$. By~\eqref{eq:threefaces},
\[
       -z Z(V_{-1}E)+(z+1)Z(V_0E)
                    =(1-z)Z(V_0E)+z Z(V_1E).
\]
Here $Z$ uses the preceding parameters. So
the two slicings on the original objects
have equal charges, and their distance is
$\le\pi$. Indeed the new arguments are
$\widetilde\alpha=\beta-\pi<\alpha$ and
$\widetilde\beta=\arg(z+1)<\beta$.
An old bound $\le u$ gives $V_0E,V_1E\le u-\alpha$,
so $V_{-1}E\le u+\pi-\alpha$ by rotation
of~\eqref{eq:threefaces}. The bounds on
$V_{-1},V_0$ give the new lower-class bound
at $u+\pi$ by~\eqref{eq:binaryfaces}, since
$\widetilde\beta-\alpha<\pi$.

Conversely a new bound $\le u$ bounds
$V_{-1},V_0$ by $u+\pi-\beta$, and hence
$V_1$ by the same number using the triangle.
This gives the old bound at $u+\pi$.
Now apply Lemma~\ref{lem:cutrigidity}. Inverting,
iterating and permuting gives, for all
$l\in\Z^r$,
\begin{equation}\label{eq:twistidentity}
       E\le_{\boldsymbol z}t\quad\Longleftrightarrow\quad
       E(l)\le_{\boldsymbol z-l}t ,
       \qquad
       Z_{\boldsymbol z}(E)=Z_{\boldsymbol z-l}(E(l)).
\end{equation}
The same equivalence holds for upper classes.

\begin{prop}\label{prop:twistloss}
At fixed parameters every twist $l\in\Z^r$
changes the cuts by distance at most
\begin{equation}\label{eq:twistloss}
                     2\sum_{i=1}^r\frac{|l_i|}{\operatorname{Im}z_i}.
\end{equation}
\end{prop}
\begin{proof}
Vary the last parameter horizontally at height
$y=\operatorname{Im}z$. At its current value put
$M=m'(E)$, $M_i=m(V_iE)$ and
$D=|Z(V_1E)-Z(V_0E)|$, with unprimed letters
on the preceding category. Subtract the two
individual charges in turn from $Z'(E)$ to get
\[
               a_1D\le M+M_0,\qquad a_0D\le M+M_1.
\]
Multiply by $a_0,a_1$ respectively, add, and
use~\eqref{eq:binarymass}. This gives
\[
 yD\le\frac y2(a_0^{-1}+a_1^{-1})M+
                         \frac{y\mu(E)}{2a_0a_1}\le 2M .
\]
Indeed $y\le a_i$ and
$y/(2a_0a_1)=\sin(2\theta)/2\le\cos\theta$.
Hence a horizontal increment $d$ changes the
charge by modulus $\le(2|d|/y)M$.

On any fixed compact horizontal segment the
distance $b$ of the two slicings a step $d$
apart tends uniformly to zero with $d$, by
continuity. Given $\kappa>0$, put
$w=(1+\kappa)2|d|/y$. For sufficiently small
nonzero $d$, either $b<w$ or the hypotheses of
Lemma~\ref{lem:cutrigidity} hold because
\[
         \frac{\sin w}{w}\cos(b/2)>\frac{1}{1+\kappa}.
\]
Thus the distance is at most $w$. Subdivide
the segment and sum the bounds before letting
$\kappa\to0$. The result for any
horizontal change in the last parameter follows.
Permute directions, add the individual bounds
and apply~\eqref{eq:twistidentity} using the
parameter change from $\boldsymbol z$ to
$\boldsymbol z+l$ to prove~\eqref{eq:twistloss}.
\end{proof}

\section{A fixed interval of ordinary degrees}\label{sec:fixedanglewindow}

\sectionopening{In this section, we choose the parameters of
Theorem~\ref{th:binarycuts} so that twists of magnitude at most $v$ in each
coordinate change the cuts by less than $1/160$. We then relate phase bounds
to ordinary cohomological degrees.}

Fix an integer $v\ge1$. Choose
\begin{equation}\label{eq:angledata}
 \begin{gathered}
   \delta=\frac1{160},\qquad \omega=\frac1{80},
       \qquad h_*=51200r(r+1)+1,\\
   z=(v+1)\big(h_*+640(r+1)\mathrm i\big),\qquad
             c=2(v+1)h_*,\qquad b=c+r.
 \end{gathered}
\end{equation}
Use all $z_i=z$ on $D_r$. Denote the resulting
cuts by $\le_* t,>_*t$, the mass by $m_*$ and
the charge by $Z_*$. In dimension zero use
the ordinary slicing of a point. We keep the
interval through $b$ even in that case. We give
bounds independent of the field, the length
category and the section dimensions.

For a twist $l$ with $|l_i|\le v$ for all $i$, the distance
in~\eqref{eq:twistloss} is at most $2rv/\operatorname{Im}z<1/320<\delta$.
With the
notation of~\eqref{eq:binaryargs} we have
\begin{equation}\label{eq:twistends}
       r\beta<\omega,\qquad
                       r\arg(1+c-z)>-\omega ,
\end{equation}
using $\arctan x\le x$ for $x\ge0$ and
$640r(r+1)/h_*<1/80$.

\begin{prop}\label{prop:anglewindow}
For a finite $W$ on $D_r$ the following tests
and consequences hold.
\begin{enumerate}
\item If the box at $0$ has degrees $\le0$
then $W\le_*\omega$. If the box at $c\mathbf1$
has degrees $\ge0$ then $W>_*-\omega$.
\item If $W\le_*t$ then the ordinary sheaf
degrees are $\le b_+(t)$, and if $W>_*t$ they
are $\ge b_-(t)$, where
\begin{equation}\label{eq:ordinaryphase}
 b_+(t)=\left\lfloor\frac{t-r\alpha}{\pi}\right\rfloor,\qquad
 b_-(t)=\left\lfloor\frac{t-\omega}{\pi}\right\rfloor+1-r .
\end{equation}
For $t\le\pi-\omega$ one can replace $b_+(t)$
by $0$, and for $t\le-\omega$ by $-1$.
\end{enumerate}
\end{prop}
\begin{proof}
The first assertion at zero and the bounds
\eqref{eq:ordinaryphase} follow from the degree
comparisons at the end of the proof of
Theorem~\ref{th:binarycuts}, \eqref{eq:twistends}
and Theorem~\ref{th:boxequivalence}. Apply
the same upper comparison at parameters $z-c$
after twisting by $c\mathbf1$ as permitted by
\eqref{eq:twistidentity}.

For $W\le_*t$ the
degrees of the translated box are at most
\[
                      \frac{t-r\arg(1+c-z)}{\pi}
                              <\frac{t+\omega}{\pi}.
\]
This proves the two improved ordinary upper
bounds. In particular any test object
$\le_*-\omega$ has translated box degrees
$\le-1$. It is left orthogonal to $W$ whenever
the latter has translated box degrees $\ge0$,
by ordinary orthogonality of diagrams and the
translated equivalence. This proves the strict
bound on $W$ in the first part.
\end{proof}

For $X,\mathcal A,U$ as in
Section~\ref{sec:orderedroots}, define
\begin{equation}\label{eq:anglemassconstants}
 \begin{aligned}
 A_*&=(\cos\theta\min(a_0,a_1))^r,\qquad
          B_* = 2^r r!\,(\max(a_0,a_1))^r,\\
 \zeta_j&=\sum_{e\in\{0,1\}^r}
            z^{d_e}(1-z)^{r-d_e} n_e(j)
              \qquad (d_e=\textstyle\sum_i e_i).
 \end{aligned}
\end{equation}
For $r=0$ these constants are all $1$.
Combining~\eqref{eq:binarymass} iteratively
with~\eqref{eq:orderedsize}, and substituting
\eqref{eq:orderedbox} into~\eqref{eq:boxcharge},
gives for every finite $E$
\begin{equation}\label{eq:anglemassformula}
 \begin{gathered}
       A_*\|E\|\le m_*(UE)\le B_*\|E\|,\\
       Z_*(UE)=\sum_{j=0}^r\zeta_j\,\chi_L(R\Gamma(E(jh))).
 \end{gathered}
\end{equation}
For a finite $E$, suppose its section complexes
on $X$ are concentrated in degree zero for all twists
$0\le j\le b$. In fact only the two subintervals
$[0,r]$ and $[c,c+r]$ are needed here. Then
\begin{equation}\label{eq:angletested}
                         -\omega<_* UE\le_*\omega,
\end{equation}
where the left inequality means $UE>_*-\omega$.

Indeed \eqref{eq:orderedbox} gives the two
box conditions of Proposition~\ref{prop:anglewindow}.
These tests and the quantitative formulas
precede any construction of a cut on the
category with the algebra action. In particular
orthogonality of two underlying objects does
not on its own prove orthogonality in a derived
category of modules over the algebra.

\section{Induction with arbitrary multiplicities}\label{sec:freeadjunction}\label{part:generic15}

\sectionopening{In this section, we construct the left adjoint to the functor
$U$ of~\eqref{eq:orderedU}. The resolution in Lemma~\ref{lem:algresolution}
has $r+1$ terms and allows arbitrary vector space multiplicities.}

Retain $X,h,\nu,\mathcal A$ and $U$ of
Sections~\ref{sec:measuretwists}
and~\ref{sec:orderedroots}. Assume for a fixed
integer $t_0\ge0$ that
\begin{equation}\label{eq:algvan}
        H^q(X,\mathcal A(nh))=0\qquad(q>0,\ n\ge t_0).
\end{equation}
This is an ordinary sheaf assertion over $k$.
The algebra may have infinitely many generators.
Write $\mathcal P=\nu_*\mathcal A$ on
$\mathbf P^r$. Quasi-coherent left modules over
$\mathcal A$ on $X$ are identified by $\nu_*$
with quasi-coherent left $\mathcal P$-modules.
Indeed on the affine charts of the finite
projection, the action of the central ring
$\nu_*\OO_X$ recovers the underlying module
on the inverse image, and these descriptions
agree under localization. The identification
holds with coefficients and preserves and
reflects local nullity.

\subsection{A derived adjunction}\label{sub:generic98-1}

\sectionopening{In this subsection, we construct derived extension of scalars
with coefficients and verify the adjunction used in
Proposition~\ref{prop:largeadj} and in the restriction to the fibre in
Section~\ref{sec:paramheart}.}

For a map
of quasi-coherent algebras
$\mathcal R\to\mathcal S$ on a projective
scheme, use
\[
     T_0=\mathcal S\otimes_{\mathcal R}-,
               \qquad D_0=\text{restriction of scalars}.
\]
These are adjoint on left modules with
coefficients. First invert just ordinary
quasi-isomorphisms of bounded-above complexes,
before killing locally null cohomology.

Choose a very ample class on the scheme and
use ordinary integral twists for this paragraph.
An $\mathcal R$-module $M$ has a functorial
surjection
\begin{equation}\label{eq:flatcover}
 \bigoplus_{P\in\mathscr E,\ n\ge0}
     \mathcal R(-n)\otimes_k h_P
                   \otimes_k\Gamma(M(P)(n))
                    \longrightarrow M .
\end{equation}
Here $h_P$ is the representable of
Section~\ref{sec:lcompletion}. At an argument
$Q$ the vector indexed by $a:Q\to P$ and a
section $s$ maps by evaluation of $M(a)s$
and the module action, extended linearly.
Surjectivity can be tested on the principal
charts. Take $P=Q$ and $a=1$ and use extension
of sections after multiplying by a power
of a chart coordinate as in Lemma~\ref{lem:sizeX}. Use of the
whole section space makes the cover construction
additive in $M$.

Repeat on the kernels and apply termwise to a
complex bounded above, taking the total complex
$QX$ with augmentation $q_X:QX\to X$. Since
only finitely many resolution positions
contribute to each total degree, filtering the
double complex shows that $q_X$ is a
quasi-isomorphism.
It is functorial and respects homotopies, shifts
and cones with the usual total signs. Its terms
are flat over $\mathcal R$ at every coefficient
argument.

We use the following elementary
consequences of flatness.
\begin{enumerate}
\item In an acyclic bounded-above complex of
flat left modules, all cycles are flat and the
complex stays acyclic after tensoring by any
right module. Descend from the top in the short
exact sequences with middle term the given flat
term and quotient the next cycle. A flat quotient
keeps each sequence exact after tensor, and a
kernel in such a sequence with middle term flat
is flat by testing injections of right modules in
the resulting two horizontal exact sequences.
\item Apply this observation to the cone of a
quasi-isomorphism between bounded-above flat
complexes. Hence $T_0$ preserves such quasi-isomorphisms. The calculation
applies on stalks at each coefficient argument.
For two bounded-above factors of a tensor
product one may replace either by a flat
resolution to compute the derived tensor.
Indeed compare with the double replacement,
using exactness with flat terms and the two
filtrations, both finite in each total degree.
When one factor is an ordinary sheaf without
coefficients use the same resolution argument
with vector space multiplicities only.
\end{enumerate}

The category of flat complexes localized at
quasi-isomorphisms is equivalent to the
ordinary bounded-above derived category, by
inclusion and $Q$ with natural isomorphism
$q$ on both sides. Here flatness of a complex
means termwise flatness. Thus $T=T_0Q$ is a
well-defined exact functor on derived categories.
It is left adjoint to $D_0$. Indeed for the
ordinary unit $\eta$ and counit $\epsilon$ use
\[
 X\xrightarrow{q_X^{-1}}QX
      \xrightarrow{\eta_{QX}}D_0T_0 QX,\qquad
 T_0 QD_0Y\xrightarrow{T_0(q_{D_0Y})}T_0D_0Y
      \xrightarrow{\epsilon_Y} Y .
\]
These maps are natural on complexes, hence
also for inverted quasi-isomorphisms, by
inverting the outer arrows of each naturality
square.

For the triangle
on $D_0Y$ use naturality of $\eta$ with
$q_{D_0Y}$, followed by the ordinary triangle.
For the triangle on $T_0QX$ use naturality of
$q$ with $\eta_{QX}$, then the ordinary
triangle. The remaining product is
$T_0(q_{QX})T_0(Qq_X)^{-1}$.
The maps $q_{QX}$ and $Qq_X$ agree after
composition with $q_X$, so agree in the
ordinary derived category and hence in the
localized flat category by the equivalence.
We may apply $T_0$ there, proving the identity.

The exact $D_0$ preserves and detects local
nullity on the same scheme. Provided $T$
preserves null comparisons, both adjoints and
the two triangle identities thus descend to
the categories of Section~\ref{sec:dtel}.
This last provision needs a proof: resolving
a null object by~\eqref{eq:flatcover} does
not imply nullity of any single term of its
resolution.

\subsection{Resolving the underlying algebra}\label{sub:generic98-2}

\sectionopening{In this subsection, we resolve the direct image algebra by
twists of degrees $-t_0-r-i$, $0\le i\le r$, using the vanishing
assumption~\eqref{eq:algvan}.}

Use $T_0=\mathcal P\otimes_{\OO_{\mathbf P^r}}-$
on the base. The assumption~\eqref{eq:algvan}
means $H^{>0}(\mathbf P^r,\mathcal P(n))=0$
for $n\ge t_0$, by the affine inverse-image
cover. Put $t_*=t_0+r$.

\begin{lemma}\label{lem:algresolution}
As an ordinary $\OO_{\mathbf P^r}$-module,
$\mathcal P$ has a resolution in positions
$-r,\ldots,0$ with terms
\begin{equation}\label{eq:algresolution}
               \OO(-t_*-i)\otimes_k V_i
               \qquad\text{in degree }-i,
\end{equation}
where the $V_i$ are vector spaces, possibly
infinite-dimensional.
\end{lemma}
\begin{proof}
Write $Q'$ for the quotient of the trivial
bundle with fibre $k^{r+1}$ by the tautological
line on $\mathbf P^r$. On two copies of the
projective space use the map from the second
tautological line into the first quotient $Q'$.
Its zero locus is the diagonal, as in Beilinson \cite{Bei78}.

The Koszul
resolution, in degree $-i$, has terms
\[
        \bigwedge\nolimits^i (Q')^\vee\boxtimes\OO(-i).
\]
It stays exact on tensoring by the first
pullback of $\mathcal P(t_*)$. On matching
affine charts its equations are $y_j-x_j$
in the two sets of affine coordinates. These
are successive monic linear polynomials in new
variables. Multiplication is injective on
polynomials with coefficients in any module
from the first side by the top coefficient,
and quotient substitutes $x_j$ for $y_j$.
This proves Koszul exactness by induction
through the equations. Off the diagonal a
unit locally contracts the complex.

The sheaves
\[
       \mathcal P(t_*)\otimes\bigwedge\nolimits^i (Q')^\vee
\]
have no positive cohomology. For $i=0$ this
is~\eqref{eq:algvan}. For $i>0$ the exterior
factor identifies up to a fixed constant line
with $(\bigwedge^{r-i}Q')(-1)$ by the exterior
pairing and determinant. For $j=0,\ldots,r-i$
the latter has resolution terms
\[
                \OO(-1-j)\otimes_k
                           \bigwedge\nolimits^{r-i-j}k^{r+1}.
\]
The maps wedge with the tautological line.
Splitting the line locally pairs the summands
containing it with the corresponding summands
without it, leaving the exterior quotient.
Thus this resolution is locally split. After
tensoring by $\mathcal P(t_*)$ each twist is
$\ge t_*-r=t_0$, since $i\ge1$.
Taking \v{C}ech cohomology and filtering by
the resolution positions proves the desired
vanishing.

Take sections in the first variable of the
diagonal resolution with this first factor,
using its finite affine cover. Over each
affine in the second variable this can be
computed in two orders. The Koszul calculation
gives the diagonal term, whose first \v{C}ech
complex resolves $\mathcal P(t_*)$ on that
affine. Conversely the columns give just their
ordinary first sections by the vanishing proved
above, since tensoring by a $k$-vector space
from the second affine commutes with the
calculation. These comparisons are natural
under restriction. Thus the ordinary first
sections give the resolution, with
\[
          V_i=H^0\big(\mathbf P^r,
             \mathcal P(t_*)\otimes\bigwedge\nolimits^i (Q')^\vee\big)
\]
after untwisting the second variable by $t_*$.
For $r=0$ this is the single term over the
point.
\end{proof}

\begin{prop}\label{prop:largeadj}
The functor $U$ has an exact left adjoint
$G:\mathsf D(D_r)\to\mathsf D(X,\mathcal A)$,
given under the finite projection by
\[
       GW=\mathcal P\otimes_{\OO_{\mathbf P^r}}^{\mathbf L}
                                                   \pi_*W .
\]
It preserves ordinary upper cohomological bounds
and commutes with sums with such a common bound.
\end{prop}
\begin{proof}
Before the null localization the adjunction
follows from the preceding construction and
the exact adjunction $(\pi_*,\pi^\dagger)$.
When forgetting the left $\mathcal P$-action,
use~\eqref{eq:algresolution} tensored with
$\pi_*W$, by the double replacement comparison.

This computes the underlying complex without
requiring the resolution to carry a strict
left $\mathcal P$-action. Its finitely many
columns preserve local null comparisons since
each consists of a twist, finite pushforward
and a sum of copies. The resolution argument
applies also to an arbitrary object in place of
$\pi_*W$. Thus induction preserves null comparisons
as required, and the adjunction descends.
The same calculation, in nonpositive resolution
positions, proves preservation of ordinary
upper bounds. The sum assertion follows either
by adjunction or directly from the calculation.
\end{proof}

\section{The bound for induction followed by forgetting}\label{sec:freebound}

\sectionopening{In this section, we prove that $UG$ increases the upper phase
bound by at most $\delta$ under~\eqref{eq:algvan} when $v\ge\max(1,t_0+2r)$,
as in Proposition~\ref{prop:freebound}.}

\subsection{Two ordered lists}\label{sub:generic99-1}

\sectionopening{In this subsection, we filter the composite
$\pi^\dagger\pi_*$ by the permutation graphs of~\eqref{eq:permgraph},
including their multiplicities over forms with repeated roots.}

Let $Y_1,Y_2$ be copies of $D_r$. For a
permutation $\sigma$ define
$\tau_\sigma:Y_1\to Y_2$ by sending the
$i$-th coordinate to position $\sigma(i)$.
Let
$l_{\sigma,i}=\#\{(a,b):a<b,\ \sigma(a)>\sigma(b),\ i\in\{a,b\}\}$. In particular
$0\le l_{\sigma,i}\le r-1$ for $r\ge1$.
Write $l_\sigma$ for this multidegree.

\begin{lemma}\label{lem:permutationfiltration}
The functor $\pi^\dagger\pi_*$ from the second
copy to the first has a finite filtration by
exact functors with successive factors
\begin{equation}\label{eq:permgraph}
                 W\longmapsto(\tau_\sigma^*W)(l_\sigma),
\end{equation}
one for each permutation. This gives successive
triangles for complexes with coefficients after
localization.
\end{lemma}
\begin{proof}
For $r=0$ there is nothing to prove. Consider
the structure sheaf of
$Y_1\times_{\mathbf P^r}Y_2$. Over a monic
chart as in Section~\ref{sec:orderedroots}
write $t_i$ for the ordered roots of the first
list, $v_j$ for those of the second. As an
algebra over the second list its ring is obtained
by adjoining the $t_i$ successively, by taking
a root of a monic equation and dividing out
the corresponding linear factor at each step.

Suppose the preceding matches $t_a=v_{\sigma(a)}$,
$a<i$, have been imposed for some injection
on these indices. Let $j_1<\cdots<j_m$ be the
unmatched second indices. Then $t_i$ satisfies
the equation $P_m(t_i)=0$, where
\[
                    P_h(T)=\prod_{d=1}^h(T-v_{j_d}).
\]
Filter by the decreasing ideals of the $P_h(t_i)$,
from the entire ring to zero. Before adjoining
later roots, multiplication by $P_{h-1}$
identifies the quotient for step $h$ with the
ring of the match $t_i=v_{j_h}$ as a module.
Indeed the kernel of the map to
$(P_{h-1})/(P_h)$ is exactly $(T-v_{j_h})$.
In the polynomial ring one cancels the monic
polynomial $P_{h-1}$, and reduction by $P_m$
does not alter the quotient.

This argument
works even when differences of roots are zero
divisors. The later adjunctions are finite free,
so preserve the computation. On imposing the
match the residual monic polynomial is the
product over all remaining indices, by monic
division. Thus each factor of the filtration
can be filtered in turn using the next first
root.

Globally use the two-coordinate determinants
for the equations $t_i=v_j$. The preceding
products are sections of line bundles, each
factor having degree one on each of its two
coordinates. Filtering by the images of the
negative line bundles under these products
gives the indicated ideals on all monic charts.
The multiplication description identifies
each quotient with the restriction of the
preceding negative line bundle to the match,
so also glues.

At the end we have the graphs
of $\tau_\sigma$. On the corresponding graph
the factors used before the successful match
at $i$ correspond to the unmatched indices
$j<\sigma(i)$, that is, to $j=\sigma(b)$ with
$b>i$ and $\sigma(b)<\sigma(i)$. This contributes
one negative unit on each of $i,b$ on the
first list. Thus the resulting graph term is
the graph sheaf with twist $-l_\sigma$.

Each factor is locally free of rank one over
the second list. On the affine inverse images
with algebras $B_1,B_2$ over $A$, apply
$\Hom_{B_2}(-,W)$ to this filtration. It is
exact on the sequences involved and reverses
the order, since the sequences split over
$B_2$. The identity
\[
        \Hom_{B_2}(B_1\otimes_A B_2,W)
                 \simeq \Hom_A(B_1,W)
\]
identifies the result with the asserted functor,
using multiplication in the first variable
for the $B_1$-action. The dual twists are now
positive, as in~\eqref{eq:permgraph}. All
constructions commute with restrictions and
evaluation at the coefficient arguments. The
factors preserve locally null cohomology, so
induction on the filtration gives the same
for the intermediate functors. This proves
the assertion for complexes.
\end{proof}

\subsection{Lower classes allowing infinite size}\label{sub:generic99-2}

\sectionopening{In this subsection, we extend the lower phase classes to
arbitrary sums with a common upper cohomological bound and
prove~\eqref{eq:freebound}.}

In $\mathsf D(D_r)$ let $\mathscr L_t$ be the
class generated by the finite objects $\le_*t$
under isomorphisms, sums, extensions and $[1]$.
All its objects have degrees $\le b_+(t)$
by Proposition~\ref{prop:anglewindow}, since
the operations preserve this upper bound. In
particular the sums in question exist. The
class is closed under cones by rotation and
under retracts as follows. A split summand
$D$ of $E$ has a complement by completing the
split inclusion to a triangle. The
connecting arrow vanishes by the retraction,
so the projection admits a section by the Hom
sequence, and subtracting the component in $D$
gives the splitting.

On the resulting sum the
projector is the identity on $D$ and zero on
its complement.
 The forward telescope of the
repeated projector is therefore isomorphic to
$D$. Indeed the difference for the identity
sequence on $D$ is split injective with
cokernel $D$ by summing the components. In
an additive category this follows by the
change of generators using the first inclusion
and all consecutive differences, with inverse
given by finite telescoping on each summand.
For the zero sequence the difference is the
identity. Thus $D\in\mathscr L_t$ when
$E\in\mathscr L_t$.

Write $\mathscr L_t^\perp$ for the right
orthogonal. Then $T\in\mathscr L_t^\perp$ if and only if
$\Hom(E,T)=0$ for all finite $E\le_*t$. Indeed
these generators are already closed
under $[1]$ and one may test vanishing on each
object and all its nonnegative shifts to see
closure under the other operations. In particular
for finite $E$,
\begin{equation}\label{eq:largelow}
     E\in\mathscr L_t\ \Longleftrightarrow\ E\le_*t,\qquad
     E\in\mathscr L_t^\perp\ \Longleftrightarrow\ E>_*t .
\end{equation}
For the forward implication on the left, test
against all finite $>_*t$. The rest follows
from the finite cuts. We have
$\mathscr L_t[1]=\mathscr L_{t-\pi}$.
Permutation invariance and the translation
bounds of Section~\ref{sec:twistangles} hold
for the $\mathscr L_t$ by generation, since
translations and permutations preserve all
these operations.

\begin{prop}\label{prop:freebound}
Suppose~\eqref{eq:algvan} holds and take
\begin{equation}\label{eq:freev}
                        v\ge\max(1,t_0+2r)
\end{equation}
in~\eqref{eq:angledata}. Then for every real $t$,
\begin{equation}\label{eq:freebound}
                          UG(\mathscr L_t)
                                    \subset\mathscr L_{t+\delta}.
\end{equation}
\end{prop}
\begin{proof}
For $W\in\mathscr L_t$ compute $UGW$ by
the underlying resolution~\eqref{eq:algresolution}
as in Proposition~\ref{prop:largeadj}, and
apply exact coinduction. Filtering by the
resolution terms gives
\[
        \left((\pi^\dagger\pi_*W)
                    (-(t_*+i)\mathbf1)\otimes_k V_i\right)[i]
                 \qquad(0\le i\le r)
\]
as successive pieces. By
Lemma~\ref{lem:permutationfiltration} the net
coordinate shifts after a permutation are
$l_{\sigma,j}-(t_*+i)$, of magnitudes at most
$t_0+2r$ since $t_*=t_0+r$.

Thus the combined twist increases the upper phase bound by at most $\delta$.
The shift $[i]$ lowers it by $i\pi$. Closure under sums permits arbitrary
vector space multiplicities, and closure under extensions proves the
assertion.
\end{proof}

The choice~\eqref{eq:freev} can be increased
to cover fixed extra twists, always before
using~\eqref{eq:angledata}. If the construction
is applied to a second geometry whose degrees
depend on the first interval, one must choose
a new $v$ after fixing that geometry. There is
no assertion of a common $v$ for successive
applications.

\section{Finite factorizations for maps with large sources}\label{sec:finiteapprox}

\sectionopening{In this section, we factor maps from objects of $\mathscr
L_{u+\delta}$ to a finite object through a finite object of the same phase
class. We use the universal property in the second part of
Theorem~\ref{th:finiteapprox} to recover the algebra action.}

All objects of this section lie in
$\mathsf D(D_r)$. Fix $u\in\R$ and put
$L=\mathscr L_u$, $L'=\mathscr L_{u+\delta}$.
In particular $L'[1]\subset L$. Call $f$ a
comparison if $\operatorname{cone}f\in L$.
Composites of comparisons are comparisons
by successive cones. Sums of comparisons
between objects of $L'$ are comparisons,
by taking direct sums of the triangles. To
justify the latter operation, write the maps
as roofs with uniformly upper-truncated
sources and targets, as in
Lemma~\ref{lem:derivedsums}. Sum their
numerators before taking cones and use
exactness of sums on complexes and preservation
of denominators.

\begin{theorem}\label{th:finiteapprox}
Let $B$ be finite.
\begin{enumerate}
\item Every $Y\to B$ with $Y\in L'$ factors as
$Y\to J\to B$ with the first map a comparison,
$J$ finite in $L'$, and the second map having
cone $>_*u$.
\item Let $\mathscr S$ be a class of maps to
$B$ with sources in $L'$. Suppose that maps
in the class assemble to a map in the class
on any sum of their sources, including the
empty sum. Also assume cancellation in the
following sense. Whenever $yf\in\mathscr S$
and $f$ is a comparison between objects of
$L'$, then $y\in\mathscr S$.
There exists $j:J\to B$ in the class with
$J$ finite and $\operatorname{cone}j>_*u$,
through which every member factors uniquely.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The initial class of sources.}
Let $\mathscr B$ consist of objects $B'$ in
triangles $L_0\to B'\to H_0$ where $L_0\in L$
and $H_0$ is finite and $>_*u$. It contains
all finite objects by their cuts. It is closed
under placing another term of $L$ on the left
in an extension. Indeed for a triangle
$L_1\to B''\to B'$ take the fibre of
$B''\to B'\to H_0$, an extension of $L_0$
by $L_1$ by the octahedral axiom. In particular
an extension with left term in $L$ and finite
right term belongs to $\mathscr B$.

Let $\mathscr T$ consist of those $Y$ for which
every arrow $Y\to B'$ to an object of
$\mathscr B$ has cone still in $\mathscr B$.
This is extension closed. For a triangle
$Y_1\to Y\to Y_2$ first take the cone of
$Y_1\to Y\to B'$ and then the cone of the
induced map from $Y_2$ to this cone. The
result is the cone of $Y\to B'$.

Part (1) holds for $Y\in\mathscr T\cap L'$.
Indeed, decompose the cone of
$Y\to B$ as $L_0\to\operatorname{cone}(Y\to B)\to H_0$.
The fibre $J$ of $B\to H_0$ is finite and
fits into a triangle $Y\to J\to L_0$, as
required. Conversely a sufficient criterion
for $Y\in\mathscr T$ is the following weaker
factorization for all finite targets,
\begin{equation}\label{eq:weakfinite}
          Y\longrightarrow J\longrightarrow B
        \quad\text{with $J$ finite and the first arrow a comparison}.
\end{equation}
Indeed given $Y\to B'$ with $B'\in\mathscr B$
apply this property to the composite to $H_0$.
Its cone then lies in $\mathscr B$, being
an extension with left term in $L$ and right
term finite.

The cone of $Y\to B'$ is an
extension with this composite cone on the
right and $L_0$ on the left. This proves the
criterion. It holds for finite $Y$ by the
identity, and for $Y\in L$ since a map to
a finite $B$ factors through $B_{\le_* u}$
by orthogonality and $L$ is closed under cones.

\proofstep{The maximum before arbitrary sums}
Fix $\mathscr S$ as in part (2). Call a member
$j:J\to B$ a candidate if $J$ is finite and
$\operatorname{cone}j>_*u$. Every member with
source in $\mathscr T\cap L'$ factors through
a candidate, by part (1) and cancellation. This applies to the empty sum.
Two candidates have a common successor under
factorization, by applying this to their finite
sum over $B$. Whenever a factorization through
a candidate exists from any $Y\in L'$ it
is unique, since
$\Hom(Y,(\operatorname{cone}j)[-1])=0$ by
$L'[1]\subset L$.

If $j=j'f$ between candidates then
$C_f=\operatorname{cone}f$ satisfies
\begin{equation}\label{eq:capcost}
       C_f\in (u,u+\delta]_* ,\qquad
       m_*(C_f)\cos\delta\le p_u^*(J')-p_u^*(J),
\end{equation}
where $p_u^*$ uses $Z_*$. In fact $C_f$
lies between $J'$ and $J[1]$ for the upper
phase bound and between $(\operatorname{cone}j')[-1]$
and $\operatorname{cone}j$ for the strict
lower bound. Project its interval charge
onto $u$, subdividing as in~\eqref{eq:bandmass}.
This proves the estimate; such an $f$
need not be a comparison.

Each candidate receives a map from $D=B_{\le_*u}$ and
maps to $D'=B_{\le_*u+\delta}$ over $B$ by
orthogonality. Estimate~\eqref{eq:capcost}
holds for both factorizations, since they
have the same bounds on sources and cones,
regardless of membership in $\mathscr S$.
In particular
\[
         p_u^*(D)\le p_u^*(J)\le p_u^*(D'),
         \qquad
         p_u^*(D')-p_u^*(D)\le m_*(B).
\]
Let $a$ be the supremum of $p_u^*(J)$ over
candidates. Take a sequence of candidates
approaching $a$, increasing under factorization
by taking successive common successors. All
the $J_i$ have common ordinary bounds. The
upper bound $b_+(u+\delta)$ comes from
Proposition~\ref{prop:anglewindow}. If $B$ has
degrees $\ge d$, the triangle
$(\operatorname{cone}j_i)[-1]\to J_i\to B$
gives the lower bound $\min(d,b_-(u)+1)$.
Thus the boxes have common bounds as well.

Form the forward telescope $J_\infty$ using
the unique arrows over $B$. It belongs to
$L'$ by closure under sums and cones.
By~\eqref{eq:capcost} the sum of the cone
masses from stage $i$ on is at most
$(a-p_u^*(J_i))/\cos\delta$. Since $m_*$
is comparable to box size, and the box commutes
with these sums, Proposition~\ref{prop:dtel}
makes $J_\infty$ finite. More explicitly, the
total size of the comparison cone in the box
is bounded by the same tail bound divided by
$A_*$ in~\eqref{eq:anglemassconstants}, by
iterating~\eqref{eq:binarymass} on diagrams.
For a fixed translated box with multidegree
$l$ one can multiply this bound by
$3^{\sum_i|l_i|}$ by Section~\ref{sec:boxequivalence}.

Extend the compatible maps to $J_\infty\to B$.
It belongs to $\mathscr S$. Indeed the map
$\bigoplus_i J_i\to J_\infty$ in the telescope
triangle is a comparison since its cone is the
shifted sum in $L'[1]\subset L$. Use assembly
and cancellation. Factor this extended map
through a candidate $j:J\to B$, possible by
the finite case proved above. All $j_i$ factor
through $j$, so~\eqref{eq:capcost} shows
$p_u^*(J)=a$. This candidate receives every
member of $\mathscr S$ whose source is in
$\mathscr T\cap L'$. Indeed sum such a member
with $j$ and factor through a new candidate,
using extension closure for this binary sum.
The arrow from $J$ to the new candidate has
cone of mass zero by~\eqref{eq:capcost}, so
is an isomorphism. We have used no arbitrary
sum closure of $\mathscr T$.

\proofstep{Closure under arbitrary sums}
Take $y:Y=\bigoplus_i Y_i\to B$ with
$Y_i\in\mathscr T\cap L'$. Let $\mathscr S$ consist of the arrows $w:W\to B$
with $W\in L'$ for which there are morphisms $a,v$ satisfying
\begin{equation}\label{eq:sumwitness}
         wa=yv,\qquad
   W\xleftarrow{a} W'\xrightarrow{v}Y,\quad
           W'\in L',\quad \operatorname{cone}a\in L.
\end{equation}
This class satisfies the two closure requirements of part (2). For a family
of diagrams~\eqref{eq:sumwitness}, take the direct sum of the arrows $a$ and
the induced map from the sum of the $W'$ to $Y$. For cancellation compose $a$
with the given comparison.

Each restriction of $y$ to $Y_i$ belongs to $\mathscr S$, with $a$ the
identity and $v$ the inclusion. Thus the restrictions factor through the
universal $j:J\to B$ just obtained, so $y=jf$ for a map $f:Y\to J$. Since
$j\in\mathscr S$, choose $a,v$ with $ja=yv$. Uniqueness
of factorization through $j$ for source $W'$
gives $a=fv$. By successive cones there is a
triangle
\[
                \operatorname{cone}a\to
           \operatorname{cone}f\to(\operatorname{cone}v)[1].
\]
Its endpoints lie in $L$ since
$\operatorname{cone}v\in L'$ and $L'[1]\subset L$,
so $f$ is a comparison. This proves
\eqref{eq:weakfinite} for every finite target,
so $Y\in\mathscr T$.

We have proved $\mathscr T\cap L'$ closed
under sums and extensions. It is closed under
$[1]$ because $L'[1]\subset L\subset\mathscr T$,
and contains the finite generators of $L'$.
It is therefore all of $L'$, proving both parts.
\end{proof}

\section{Lifting the finite factorization to an algebra map}\label{sec:alglift}

\sectionopening{In this section, we lift the universal factorization of
Theorem~\ref{th:finiteapprox} to a triangle of algebra modules and thereby
construct preliminary cuts for finite modules.}

Write
\[
  \mathsf X=\mathsf D(X,\mathcal A),\qquad \mathsf Y=\mathsf D(D_r).
\]
Assume
\eqref{eq:algvan} and~\eqref{eq:freev}. Define
$\mathscr A_u\subset\mathsf X$ to be the class
generated by $G(\mathscr L_u)$ under isomorphisms,
sums, extensions, $[1]$ and retracts. From
\eqref{eq:freebound} and adjunction,
\begin{equation}\label{eq:algsource}
  A\in\mathscr A_u\ \Longrightarrow\
  \begin{cases}
       UA\in\mathscr L_{u+\delta},\\
       \Hom_{\mathsf X}(A,Q)=0
                   &\text{if } UQ\in\mathscr L_u^\perp .
  \end{cases}
\end{equation}
For orthogonality test also the nonnegative
shifts of every generator. For sums, $U$
preserves and reflects ordinary upper bounds
so the common upper bound on the images in
$\mathscr L_{u+\delta}$ ensures existence at
each step. Here and below $Q$ in the second
line may have infinite size. The classes are
nested and $\mathscr A_u[1]=\mathscr A_{u-\pi}$.

\begin{theorem}\label{th:alglift}
Suppose $N\in\mathsf X$ admits an arrow
$b:B\to UN$ with $B$ finite and
$\operatorname{cone}b\in\mathscr L_{u+\delta}^\perp$.
Then there exists a triangle
\begin{equation}\label{eq:alglift}
          A\longrightarrow N\longrightarrow Q,\qquad
     A\in\mathscr A_u\text{ finite},\quad
                                    UQ\in\mathscr L_u^\perp .
\end{equation}
The first arrow after applying $U$ factors as
$UA=J\xrightarrow{j}B\xrightarrow{b} UN$ up to
isomorphism, with $J\le_*u+\delta$ and
$\operatorname{cone}j>_*u$.
\end{theorem}
\begin{proof}
\emph{The class of maps.}
As in Section~\ref{sec:finiteapprox}, put
$L=\mathscr L_u$, $L'=\mathscr L_{u+\delta}$.
Call a map to $UN$ allowed here if it factors
through $Ua$ for some $a:A\to N$ with
$A\in\mathscr A_u$.

Every map $Y\to UN$
from $L$ is allowed, by its adjoint
$GY\to N$ and the unit of adjunction.
This works for every target, and allowed maps
can be assembled on sums of sources with
a common upper degree bound by summing the
intermediate algebra objects.

Suppose $yf$ is allowed and $\operatorname{cone}f\in L$.
Choose $a:A\to N$ with $A\in\mathscr A_u$ such that $yf$ factors through $Ua$. The composite
of $y$ with $UN\to U\operatorname{cone}a$
kills $f$, so factors through $\operatorname{cone}f$
by the triangle Hom sequence. By the preceding
observation this composite factors through
$Ua'$ for some $a':A'\to\operatorname{cone}a$
with $A'\in\mathscr A_u$.
 Hence $y$
lifts to the $U$-image of the fibre of
$N\to\operatorname{cone}a\to\operatorname{cone}a'$.
The fibre is an extension of $A'$ by $A$
and belongs to $\mathscr A_u$, so $y$ is
allowed. This proves cancellation.

Take for $\mathscr S$ in
Theorem~\ref{th:finiteapprox} the maps $y$
from $L'$ to $B$ such that $by$ is allowed.
Let $j:J\to B$ be the member given by part (2)
of that theorem, and put $d=bj$. The cone
of $d$ belongs to $L^\perp$ by the two cone
bounds. Also
\begin{equation}\label{eq:liftsection}
 \begin{aligned}
      d&=(Ua_0)s_0 &&\text{for some }a_0:A_0\to N,\quad
                                      A_0\in\mathscr A_u,\\
      Ua&=dp &&\text{for every }a:A\to N,\quad A\in\mathscr A_u,
                               \text{ with a unique }p:UA\to J.
 \end{aligned}
\end{equation}
Indeed $d$ is allowed, and any $Ua$ in the
second line lifts through $b$ by~\eqref{eq:algsource}
and the cone bound on $b$. That lift belongs
to $\mathscr S$ and factors through $j$.
For uniqueness, $UA\in L'$ is orthogonal to
$(\operatorname{cone}d)[-1]$ since $L'[1]\subset L$.
The same argument proves that every endomorphism
of $J$ fixing $d$ is the identity.

\proofstep{Removing the complementary summands}
Given $a_i:A_i\to N$ with $A_i\in\mathscr A_u$
and $s_i:J\to UA_i$ with $(Ua_i)s_i=d$, let
$Ua_i=dp_i$ as in~\eqref{eq:liftsection}.
Then $p_i s_i=1$, so we have
\[
         UA_i=J\oplus K_i,\qquad K_i\in L'
\]
using the section and retraction. We use this
decomposition only in $\mathsf Y$. Take the
adjoint $g_i:GK_i\to A_i$ of the inclusion
of $K_i$. We have $a_i g_i=0$ by adjunction
since the adjoint composite in $\mathsf Y$
is zero. Take a triangle
\begin{equation}\label{eq:liftcone}
              GK_i\xrightarrow{g_i} A_i
                 \xrightarrow{f_i} A_{i+1}\to (GK_i)[1]
\end{equation}
and extend $a_i$ to $a_{i+1}$ along $f_i$.

Since $K_i[1]\in L$ the new $A_{i+1}$ is
still in $\mathscr A_u$. Put $s_{i+1}=(Uf_i)s_i$;
then $(Ua_{i+1})s_{i+1}=d$. The inclusion
of $K_i$ in $UA_i$ factors through $Ug_i$
by the unit, so is killed by $Uf_i$. Therefore
\[
                Uf_i=s_{i+1}p_i.
\]
This is the identity on the fixed $J$ and zero
on the complements. In particular
\begin{equation}\label{eq:excess}
                 K_i[1]\oplus K_{i+1}\simeq (UGK_i)[1]
\end{equation}
by~\eqref{eq:liftcone}.

Take the forward telescope $A$ of
\eqref{eq:liftcone} along the $f_i$. Its
terms have a common ordinary upper bound
by~\eqref{eq:algsource}, so it exists and
belongs to $\mathscr A_u$. Extend the compatible
maps to $a:A\to N$. Since $U$ preserves this
telescope, $UA$ identifies with $J$ and $Ua$
with $d$. In fact the calculation of the
telescope of the repeated projection in
Section~\ref{sec:freebound} still works for
varying complements with zero transitions.
The inclusion of the first $J$ into this
telescope is an isomorphism, and the prescribed
map on it is $d$. Thus $A$ is finite by
Proposition~\ref{prop:orderedU}, and the
cone gives the required $Q$. No bound on
the lengths of the $K_i$ was used.
\end{proof}

\subsection{Preliminary cuts for finite modules}\label{sub:generic101-1}

\sectionopening{In this subsection, we apply Theorem~\ref{th:alglift} with
the identity map on the underlying finite object and compare the resulting
cuts with the diagram cuts in~\eqref{eq:roughsandwich}.}

Use $\rho$ to denote the following pair on
finite objects,
\begin{equation}\label{eq:roughpair}
             E\le_\rho u\quad\Longleftrightarrow\quad
                                      E\in\mathscr A_u,
       \qquad E>_\rho u\quad\Longleftrightarrow\quad
                                      UE>_*u.
\end{equation}
These are orthogonal by~\eqref{eq:algsource}
and~\eqref{eq:largelow}. For finite $N$ take
$b=1_{UN}$ in Theorem~\ref{th:alglift}. Both
terms of the resulting cut are finite. The
two classes are nested and obey the shift
rule by construction. We have
\begin{equation}\label{eq:roughsandwich}
      UE\le_*u\ \Longrightarrow\ E\le_\rho u
              \ \Longrightarrow\ UE\le_*u+\delta.
\end{equation}

Indeed for the first assertion the upper
remainder in the cut, after applying $U$,
is also $\le_*u$ by rotation, since
$UA[1]\le_*u+\delta-\pi$. Thus it is zero
and $U$ detects zero objects. The second follows
from~\eqref{eq:algsource}. This proves bounded
phase ranges on finite objects. By the same
argument with $b$ arbitrary as in the theorem,
the first term of~\eqref{eq:alglift} is universal
for maps to $N$ from finite $\le_\rho u$ objects,
using also orthogonality to $Q[-1]$.

Write
$D=B_{\le_*u}$, $D'=B_{\le_*u+\delta}$
for any $B$ as in Theorem~\ref{th:alglift}.
In the factorizations $D\to J\to D'$ over $B$
let $C,C'$ be the two successive cones. Then
\begin{equation}\label{eq:roughcost}
 \begin{aligned}
     m_*(C)+m_*(C')&\le(\sec\delta)\,m_*(B_{(u,u+\delta]_*}),\\
     m_*(J)+m_*(\operatorname{cone}j)&\le(\sec\delta)\,m_*(B).
 \end{aligned}
\end{equation}
For the first line add the two estimates
\eqref{eq:capcost}. For the second line use
$D\to J\to C$ and
$C'\to\operatorname{cone}j\to B_{>_*u+\delta}$,
then add across the cuts of $B$. In particular
when $N$ is finite and $b$ the identity,
\[
           \|A\|+\|Q\|\le(B_*/A_*)(\sec\delta)\,\|N\|
\]
by~\eqref{eq:anglemassformula}.

\subsection{An obstruction to using the charge immediately}\label{sub:generic101-2}

\sectionopening{In this subsection, we give a square-zero extension of
$\OO_{\mathbf P^1}$ for which the preliminary cuts in~\eqref{eq:roughpair}
fail the sector condition for the prescribed charge.}

The pair~\eqref{eq:roughpair} need not satisfy
the sector property for $Z_*U$. Here is an
example over the same infinite field, with
ordinary finite-dimensional coefficients of
length equal to dimension, embedded as in
Lemma~\ref{lem:lengthfunctors}. Take
$X=D_1=\mathbf P^1$ with both projections the
identity and
\[
             \mathcal A=\OO\oplus\OO(-1),
                     \qquad \OO(-1)^2=0
\]
where the last equality denotes multiplication
of the ideal in the algebra. This satisfies
\eqref{eq:algvan} with $t_0=0$. Use
$u=\arg(1+z)$, so $\alpha<u<\beta<\alpha+\pi$.

We have $W=\OO\le_*u$. Indeed its box is
$k\rightrightarrows k^2$ with the two
inclusions in degree zero. It is $\le_*\beta$
by the face comparisons. Cut at $u$. The
upper part, in $(u,\beta]$, has vertices
concentrated in ordinary degree zero by
\eqref{eq:binaryfaces}, since $u-\beta>-\pi$
and $\beta-\alpha<\pi$. The lower part has
vertices in degrees $\le0$. Thus the upper
part in degree zero is a quotient of the
displayed diagram. Its two arrows together
generate its second vertex, so the lengths
$a,b'$ of its two vertices satisfy
$0\le b'\le2a$, by additivity in the quotient.
If the part is nonzero then $a>0$ and
\[
                  (1-z)a+zb'
              =(a-b'/2)(1-z)+(b'/2)(1+z)
\]
lies in the closed sector from $\alpha$ to
$u$. This contradicts the prescribed sector
$(u,\beta]$ for any nonzero such part.
Hence $W\le_*u$.

Now $E=GW=\mathcal A$ belongs to $\mathscr A_u$
and is finite. Its underlying box is concentrated
in degree zero, so $UE>_*u-\pi$, since
$u-\pi<\alpha$ and both faces are in degree
zero. Therefore $E\in(u-\pi,u]_\rho$, whereas
\[
                   Z_*(UE)=1+2z,\qquad
                         \arg(1+2z)>\arg(1+z)=u.
\]
Indeed the second summand $\OO(-1)$ contributes
$z$ and $\arg(z+1/2)>\arg(z+1)$ in the upper
half-plane. Both arguments are in $(0,\pi)$.
This proves the obstruction.

\section{Limits for the algebra cuts}\label{sec:alglimits}\label{sub:generic102-1}

\sectionopening{In this section, we construct countable products of algebra
modules with a common upper degree bound and verify the two limit hypotheses
of Proposition~\ref{prop:cutminimum}.}

For the preliminary cuts~\eqref{eq:roughpair} we compute the product using a
finite affine cover. The estimate for the inverse limit will then follow from
the telescope estimate on finite diagrams in Section~\ref{sec:dtel}.

\begin{lemma}\label{lem:algproducts}
In $\mathsf X$ a countable family with a common
ordinary upper bound admits a product, and $U$
preserves it. If $(E_i)$ is a forward or backward
sequence of finite objects with common ordinary
bounds on both sides, and $f_i$ are its arrows
with
\begin{equation}\label{eq:algtail}
                 \sum_i m_*(U\operatorname{cone}f_i)<\infty ,
\end{equation}
the corresponding telescope is finite. For the
comparison $g_j$ to or from stage $j$,
$m_*(U\operatorname{cone}g_j)\to0$.
\end{lemma}
\begin{proof}
\emph{The affine calculation.}
On one affine the coefficient objects are
objects in $\mathscr M$ with a linear action
of the section algebra. Sums and products are
computed on underlying functors, with the
induced action.

The arguments of
Lemma~\ref{lem:derivedsums} apply word for
word, taking all maps and homotopies to respect
the action. The number of elements of the
algebra does not enter the argument. Thus
we have the desired product on each affine,
represented termwise on representatives with
the given upper bound.

For an affine intersection $O_I$ of members
of a fixed finite affine cover let $j_I:O_I\to X$
denote the open immersion. Both restriction
and $j_{I*}$ are exact on quasi-coherent
modules and preserve null comparisons. In fact
$O_I$ intersects each affine open in an affine,
and sections there compute the direct image
on the latter open. Quasi-coherence follows
from principal localization on this intersection.
The adjunction $j_I^*\dashv j_{I*}$ descends
by the unit and counit. Consequently the product
of the $j_{I*}j_I^* E_n$ is
\begin{equation}\label{eq:affprod}
                       j_{I*}\Big(\prod_n j_I^*E_n\Big),
\end{equation}
with the inner product taken on the affine.
This holds both before and after localization.

\proofstep{Assembling the product}
Choose raw representatives truncated at a common
upper bound. In \v{C}ech position $p$ put the
finite sum of~\eqref{eq:affprod} over $|I|=p+1$,
using the raw termwise affine products. For
$I\subset J$ the maps into the column term for
$J$ are given by the individual projections
followed by the restrictions of the individual
resolutions, using the product property in that
target term. All identities of restriction
maps hold by checking on each projection.
Form the total complex with the alternating
\v{C}ech differential. There is no assertion
that restricting a product to a smaller affine
commutes with taking the product.

This total complex maps to each individual
sheaf \v{C}ech resolution. To see the product
property after localization, test these maps by
$\Hom(T,-[i])$ for every object $T$ and every
integer $i$. On each column the resulting map
to the product of the respective Hom groups
is an isomorphism by~\eqref{eq:affprod}. It
is an isomorphism on the totals by induction
through the finite column filtrations. Indeed
their consecutive triangles give long exact
sequences, products of exact sequences of
abelian groups are exact, and the five lemma
applies.
Each individual augmentation is invertible by
local contraction of the sheaf resolution.
This proves the product property in $\mathsf X$.
Since $U$ is a right adjoint it preserves this
product, by testing on the objects $GW$.

\proofstep{Comparison estimates}
We have already proved that $U$ preserves the
sums used for forward telescopes. Thus either
telescope is preserved by $U$ and then by the
box equivalence. On the boxes the vertices
have common ordinary bounds by
Theorem~\ref{th:boxequivalence}, and
\eqref{eq:algtail} implies summability of the
box cone sizes by~\eqref{eq:binarymass}.
Apply Proposition~\ref{prop:dtel}. The resulting
telescope box is finite and the comparison
cones tend to zero in ordinary box size, hence
also in mass. Use Proposition~\ref{prop:orderedU}
to conclude finiteness of the algebra telescope.
This argument does not require cohomology on
$X$ to commute with termwise products of
quasi-coherent sheaves.
\end{proof}

\proofstep{Checking the two limits in the preliminary heart}
We center the preliminary cuts by a shift
of $\delta/2$ and apply Lemma~\ref{lem:algproducts} to monotone sequences of
subobjects in the resulting heart.

Put $\phi=\delta/2$ and shift the preliminary
cuts $\rho$ by $\phi$, so
\begin{equation}\label{eq:centeredrough}
       E\le_\sigma s\ \Longleftrightarrow\
                   E\le_\rho s-\phi,\qquad
       E>_\sigma s\ \Longleftrightarrow\
                   UE>_*s-\phi .
\end{equation}
In particular $E\in(a,b]_\sigma$ implies
$UE\in(a-\phi,b+\phi]_*$. On finite algebra
objects set
\[
           Z'(E)=Z_*(UE),\qquad \mu(E)=m_*(UE),
                  \qquad i(E)=I'_u(E).
\]
The mass $\mu$ is
subadditive on triangles and positive on nonzero
objects.

For $E\in(s-w,s]_\sigma$ with
$w+\phi<\pi/2$, the band inclusion and projection
on subdivisions give
\[
                      p'_s(E)\ge\cos(w+\phi)\,\mu(E).
\]
Thus~\eqref{eq:prelimsector} holds with
$\theta=\phi$. The same inclusion gives the
strict signs on the two outside strips for
every $\phi<\eta<\pi/2$, since the corresponding
image intervals stay strictly above or below $u$
and within distance $<\pi$ of $u$.

Take $\eta=1/5$ for the limit arguments in
the heart $\mathcal P=(u-\pi/2,u+\pi/2]_\sigma$.
Then $h_u=p'_u/\cos(\eta+\phi)$ satisfies
\eqref{eq:cutheight} since
\[
         |i(J)|\le\mu(J)\le h_u(J)
               \qquad (J\in(u-\eta,u+\eta]_\sigma).
\]
Let $K_j$ be an increasing or decreasing sequence
of tight subobjects of $D\in\mathcal P$.
The cone of each transition inclusion
$K_j\subset K_{j+1}$ is a heart quotient in
this last band, so its mass $\mu$ is
$\le|h_u(K_{j+1})-h_u(K_j)|$. These differences have a
finite sum as in~\eqref{eq:cutdiff}. The heart
objects have common ordinary bounds by
\eqref{eq:centeredrough},
\eqref{eq:roughsandwich} and
Proposition~\ref{prop:anglewindow}. Therefore
Lemma~\ref{lem:algproducts} applies.

Form $K\to D$ from the telescope and take its
cone $B$ as in Lemma~\ref{lem:diagramlimits}.
The comparisons with $K_j,D/K_j$ again have
cones of $\mu$ tending to zero. We conclude
\[
      UK\le_*u+\eta+\phi,\qquad
      UB\ge_*u-\eta-\phi,\qquad i(K)=\lim_j i(K_j)
\]
by applying Lemma~\ref{lem:closedphase} on
the diagram side. The first bound gives
$K\le_\sigma u+\pi/2$ by~\eqref{eq:roughsandwich}
since $\eta+2\phi<\pi/2$. The second gives
$B>_\sigma u-\pi/2$. By rotating $K\to D\to B$
both $K$ and $B$ are in $\mathcal P$, making
$K\to D$ a genuine heart subobject.

For an increasing sequence we need the tighter
bound $K\le_\sigma u+\eta$ as well. Test the
telescope triangle against every finite algebra
object $>_\sigma u+\eta$. The maps from each $K_j$ and $K_j[1]$ vanish
by the preliminary cuts, hence so do those
from $K$. This gives the tighter bound by
orthogonality. Each $K_j$ factors through $K$,
and $K$ lies in every tight upper bound $T$
since the composite $K\to D/T$ vanishes on the
stages and $\Hom(K_j[1],D/T)=0$. This verifies
both hypotheses of
Proposition~\ref{prop:cutminimum} without any
assumption of closedness for the preliminary
cuts.

\section{The slicing for the full algebra action}\label{sec:algslicing}\label{sub:generic103-1}

\sectionopening{In this section, we apply Theorem~\ref{th:improvecuts} to
algebra modules and compare their mass with the mass after applying $U$. The
lower comparison factor in~\eqref{eq:algmass} is $\cos(\delta/2)$.}

As in Theorem~\ref{th:alglift}, assume~\eqref{eq:algvan}
and~\eqref{eq:freev}. In the next theorem, phase inequalities without
subscripts on finite algebra objects refer to the new slicing.

\begin{theorem}\label{th:algslicing}
The finite subcategory of $\mathsf X$ has a
slicing with charge and mass satisfying
\begin{equation}\label{eq:algmass}
 \begin{aligned}
      Z(E)&=Z_*(UE)=\sum_{j=0}^r
                \zeta_j\chi_L(R\Gamma(E(jh))),\\
      (\cos\phi)m_*(UE)&\le m(E)\le m_*(UE),
                                   \qquad \phi=\delta/2 .
 \end{aligned}
\end{equation}
Its comparisons with the preliminary cuts are
\begin{equation}\label{eq:algcuts}
 \begin{aligned}
    E\le t &\ \Longrightarrow\ E\le_\rho t
                              \ \Longrightarrow\ UE\le_*t+\delta,\\
    UE\le_*t&\ \Longrightarrow\ E\le_\rho t
                              \ \Longrightarrow\ E\le t+\delta,\\
    E>t &\ \Longrightarrow\ UE>_*t-\delta,\qquad
    UE>_*t\ \Longrightarrow\ E>t .
 \end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
Apply Theorem~\ref{th:improvecuts}, whose
hypotheses were checked in
Section~\ref{sec:alglimits} with $\theta=\phi$.
This gives the slicing with the stated charge
by~\eqref{eq:anglemassformula} and the lower
mass estimate. For the new lower part of an
arbitrary object at $t$, recall the construction
from the preliminary cuts $\sigma$. The first
factor is $\le_\sigma t-\pi/2$ and hence
$\le_\rho t$. The second factor belongs to
$\mathcal T_t$ in the heart
$(t-\pi/2,t+\pi/2]_\sigma$.
 Its quotient
$J$ above the $\rho$-cut at $t$, equivalently
above the $\sigma$-cut at $t+\phi$, has
\[
                  UJ\in(t,t+\pi/2+\phi]_*.
\]
If nonzero it has strictly positive $I'_t$ by
the sector property and detection of zero by $U$.
This contradicts the defining quotient inequality
of $\mathcal T_t$. Thus the second factor is also
$\le_\rho t$. This proves the first implication.

Conversely $E\le_\rho t$ gives $E\le_\sigma t+\phi$.
By~\eqref{eq:roughretain} and orthogonality
this gives $E\le t+\phi+\eta$ for every
$\phi<\eta<\pi/2$. Use Lemma~\ref{lem:closedphase}
on the new slicing to conclude $E\le t+\delta$.
Together with~\eqref{eq:roughsandwich} we obtain
the first two lines of~\eqref{eq:algcuts}. The
last line follows by orthogonality with the
lower classes, using the upper equivalence
\eqref{eq:roughpair}. Lemma~\ref{lem:transfermass}
applied to $U$ now gives the upper mass bound.
\end{proof}

\proofstep{Line twists and their inverses}
We use the resolution in
Lemma~\ref{lem:sizeX} with $v$ chosen to dominate the resolution indices to
bound the increase in the upper phase by $3\delta$ under tensoring with any
one of a fixed finite list of vector bundles.

Fix a finite list of vector bundles $V$ on $X$.
For each choose the resolutions used in
Lemma~\ref{lem:sizeX} with indices $l_i$.
Increase $v$ in~\eqref{eq:freev} to dominate
all these indices, before making the choices
\eqref{eq:angledata}. These additional numbers
depend only on the bundles and the polarized
scheme.

\begin{cor}\label{cor:algtwist}
For a finite algebra object $E$, tensor by $V$
preserves finiteness and satisfies
\begin{align}
    E\le t&\ \Longrightarrow\ E\otimes V\le t+3\delta ,
       \label{eq:algturn}\\
    m(E\otimes V)&\le
       \frac{(r+1)d(V)B_*}{A_*\cos\phi}\,m(E).
       \label{eq:algtwistmass}
\end{align}
In particular for finitely many line bundles
and their inverses the twist assumptions
\eqref{eq:pencilcost} hold with a common $c$
and phase loss at most $3\delta$. For pencils
of sections generating these lines all the
categorical assumptions on the twists in
Section~\ref{sec:pencilestimate} hold.
\end{cor}
\begin{proof}
For every $j\in[0,r]$ the calculation with
the resolution of $V$ has
$\operatorname{dist}(j-l_i,[0,r])\le l_i$.

Thus $\|E\otimes V\|\le(r+1)d(V)\|E\|$ by
the proof of Lemma~\ref{lem:sizeX}. This and
ordinary exactness of a vector bundle twist
give finiteness, and
\eqref{eq:anglemassformula} and~\eqref{eq:algmass}
give~\eqref{eq:algtwistmass}.

If $E\le t$, then $UE\le_*t+\delta$.
The retract in Lemma~\ref{lem:sizeX}, after
applying $U$, uses terms $UE(-l_i\mathbf1)[i]$
with finite multiplicities, by the projection
formula in Section~\ref{sec:orderedroots}.
Each twist increases the upper phase bound by at most $\delta$, and $[i]$
lowers it by $i\pi\ge0$.
Hence $U(E\otimes V)\le_*t+2\delta$ by extension
and retract closure, which gives~\eqref{eq:algturn}
by~\eqref{eq:algcuts}. For a line bundle in a
list closed under inverses, test an upper bound
$E>t$ against objects $\le t-3\delta$ twisted
by the inverse, to obtain $E\otimes V>t-3\delta$.
Take the maximum of the finitely many mass
multipliers and $1$. Now $3\delta<\pi/6$,
and the pencil cone property follows by the
two-chart calculation in
Section~\ref{sec:pencilestimate}.
\end{proof}

The symbol $c$ is a mass multiplier
in~\eqref{eq:pencilcost} and a degree
in~\eqref{eq:angledata}; below it has the latter
meaning in ordinary section tests.

\section{Approximating a sheaf by its lower cuts}\label{sec:largecuts}

\sectionopening{In this section, we construct finite lower cuts at every
$t\le3$ for sheaves satisfying only the degree-zero length conditions
of~\eqref{eq:largesections}.}

For any $Q\in\mathsf X$ write $Q>t$
if $\Hom(E,Q)=0$ for all finite $E\le t$ in
the slicing of Theorem~\ref{th:algslicing}.
By orthogonality this agrees with the notation
for finite objects. The class $\{Q:Q>t\}$ is closed under extensions,
and $Q>t\Rightarrow Q[-1]>t+\pi$. In particular,
$UQ\in\mathscr L_t^\perp$ implies $Q>t$ by
\eqref{eq:algsource} and~\eqref{eq:algcuts}.
If $Q>t$, then $Q(V)>t-3\delta$ for each line bundle $V$ considered together
with its inverse in Corollary~\ref{cor:algtwist}. Indeed
apply~\eqref{eq:algturn} with $V^{-1}$ to a finite source $E\le t-3\delta$.

\subsection{The finite approximation}\label{sub:generic104-1}

\sectionopening{In this subsection, we estimate the mass of the finite
approximation in terms of $S(N)$ and the mass of the part of the cone of the
induced map $B_N\to B_{N'}$ of phase at most $3/4$ in terms
of~\eqref{eq:largeerr}.}

Let $N$ be an ordinary sheaf with the algebra
action and coefficients, or an object of
$\mathsf X$ concentrated in ordinary degree
zero. Suppose only the lengths
\begin{equation}\label{eq:largesections}
        L H^0 R\Gamma(N((c+j)h)),\qquad 0\le j\le r,
\end{equation}
are finite, and let $S(N)$ be their maximum.
No bound on positive cohomology lengths is
assumed. For an arrow $f:N\to N'$ of such
objects define
\begin{equation}\label{eq:largeerr}
 \begin{aligned}
   f_j&=H^0 R\Gamma(f((c+j)h)),\\
   e(f)&=\max_{0\le j\le r}
             \big(L(\ker f_j)+L(\operatorname{coker} f_j)\big),\\
   C'&=2^r r!\,\max(|z-c|,|1+c-z|)^r .
 \end{aligned}
\end{equation}

\begin{theorem}\label{th:largecuts}
Each such $N$ admits a finite approximation
$b_N:B_N\to N$ universal for maps from finite
objects $\le3$. It is functorial and satisfies
\begin{equation}\label{eq:largeapprox}
 \begin{gathered}
    B_N\le3,\qquad Q_N=\operatorname{cone}b_N>3,\qquad
                       UQ_N\in\mathscr L_{3-\delta}^\perp,\\
                   m(B_N)\le(\sec\delta)\,C' S(N).
 \end{gathered}
\end{equation}
For $t\le3$ the lower cut $(B_N)_{\le t}$
is the universal finite lower object at $t$
mapping to $N$, with cone $>t$ whose $U$-image
belongs to $\mathscr L_{t-\delta}^\perp$.

For $C_f=\operatorname{cone}(B_N\to B_{N'})$
on the induced arrow one has
\begin{equation}\label{eq:largelowcone}
         m\big((C_f)_{\le3/4}\big)
        \le \frac{2 C'}{1-\cos(9/4-2\delta)}\,e(f).
\end{equation}
\end{theorem}
\begin{proof}
Take the translated box functor
$\mathfrak B_c(W)=\mathfrak B(W(c\mathbf1))$.
Let $F_N\to UN$ be the arrow corresponding
under this equivalence to the ordinary lower
truncation through degree zero of the translated
box of $UN$. This box is concentrated in
nonnegative degrees by~\eqref{eq:orderedbox},
since $N$ is an ordinary sheaf and the
\v{C}ech complex has nonnegative positions.

If cohomology of $N$ outside degree zero is
only locally null, first replace $N$ by its
ordinary degree-zero cohomology sheaf using
both truncations. Thus the box of $F_N$ at
$c\mathbf1$ is concentrated in degree zero,
with finite vertex lengths by~\eqref{eq:largesections},
so $F_N$ is finite. Moreover
\begin{equation}\label{eq:largeF}
        m_*(F_N)\le C'S(N),\qquad
        m_*(\operatorname{cone}F_f)\le C'e(f)
\end{equation}
where $F_f:F_N\to F_{N'}$ is induced by $f$.
Indeed the mass is preserved when the object
is translated by $c\mathbf1$ and each parameter
changed to $z-c$, by~\eqref{eq:twistidentity}
and the subdivision definition of mass.
Apply~\eqref{eq:binarymass} in all directions
at these parameters, using the sum of
multiplicities $2^r r!$ in~\eqref{eq:orderedbox}.
For the cone use~\eqref{eq:conelength} on
the maps in degree zero.

The cone of $F_N\to UN$ has translated box
degrees $\ge1$. Every finite object $\le_*\pi-\omega$
has translated box degrees $\le0$ by the proof
of Proposition~\ref{prop:anglewindow}. Thus
the cone is in $\mathscr L_{\pi-\omega}^\perp$,
by testing on the finite generators.
Since $3+\delta<\pi-\omega$, use
Theorem~\ref{th:alglift} with $u=3$ and $B=F_N$.
It gives
\[
       A\longrightarrow N\longrightarrow Q,\qquad
       A\le_\rho3,\quad UQ\in\mathscr L_3^\perp,
       \qquad UA\xrightarrow{j} F_N\to UN .
\]
Set $B_N=A_{\le3}$ using the refined cuts on
finite algebra objects. In the cone $Q_N$
of $B_N\to N$ the first term is $A_{>3}$ and
the last is $Q$.

Both are $>3$ and both images
under $U$ belong to $\mathscr L_{3-\delta}^\perp$
by~\eqref{eq:algcuts} and~\eqref{eq:largelow}.
For $t\le3$ cut $B_N$ further. The same
argument for the additional upper piece proves
both cone assertions at $t$. They give
universality by orthogonality to the cone
and its shift by $[-1]$. Universality also
gives unique functorial maps, respecting
composition and $k$-linear combinations. The
mass bound is
\[
   m(B_N)\le m(A)\le m_*(UA)
              \le(\sec\delta)\,m_*(F_N)
              \le(\sec\delta)\,C'S(N)
\]
by~\eqref{eq:algmass}, \eqref{eq:roughcost}
and~\eqref{eq:largeF}.

\proofstep{Comparing cones}
There is a unique map $k_N:UB_N\to F_N$
over $UN$ by orthogonality to the cone of
$F_N\to UN$ and its shift by $[-1]$, since
$UB_N\le_*3+\delta$. Thus $k_N$ is natural
in $N$. Its cone is finite and $>_*3-\delta$.
Indeed the latter bound follows by rotation
from the triangle of cones for
$UB_N\to F_N\to UN$, using~\eqref{eq:largeapprox}
and the still stronger bound on the cone of
$F_N\to UN$.

Let $W$ be a cone of the common composite
$UB_N\to F_{N'}$. Taking the $U$-image of
the cut of $C_f$ at $3/4$ and applying successive
cones to the two factorizations gives triangles
\[
 \begin{gathered}
      U((C_f)_{>3/4})[-1]\longrightarrow
             U((C_f)_{\le3/4})\longrightarrow UC_f,\\
      (\operatorname{cone}k_{N'})[-1]\longrightarrow
                                  UC_f\longrightarrow W,\\
      \operatorname{cone}k_N\longrightarrow W
                               \longrightarrow\operatorname{cone}F_f .
 \end{gathered}
\]
Every first term is $>_*3-\delta$, since
$3/4-\delta+\pi>3-\delta$ for the first line.
Write $r_s^*$ for the quantity in
\eqref{eq:rtintegral} on the diagram side.
It vanishes on these first terms for
$s\le d=3-\delta-\pi/2$. By~\eqref{eq:rsubadd},
\[
      r_s^*(U((C_f)_{\le3/4}))
          \le r_s^*(\operatorname{cone}F_f)
                                   \qquad(s\le d).
\]

Integrate over that half-line. On the right
the integral is bounded by $2C'e(f)$ by
\eqref{eq:rtintegral} and~\eqref{eq:largeF}.
On the left the phases are $\le3/4+\delta$ by
\eqref{eq:algcuts}. For any such phase $\lambda$
the integral to $d$ of the truncated cosine
kernel centered at $\lambda$ is at least
\[
       \int_{-\pi/2}^{9/4-2\delta-\pi/2}
              \cos x\,dx=1-\cos(9/4-2\delta).
\]
The integration convention of
Section~\ref{sec:angularcuts} thus bounds the
left integral below by this factor times
$m_*(U((C_f)_{\le3/4}))$, hence by the same
factor times $m((C_f)_{\le3/4})$. This proves
\eqref{eq:largelowcone}.
\end{proof}

This is precisely the form of~\eqref{eq:lowcost},
with a constant depending only on the dimension
bound and the twist choices. We do not assert
a bound for the full cone of the finite comparison
by these section errors.

\subsection{Pencils on the finite approximation}\label{sub:generic104-2}

\sectionopening{In this subsection, we show that if one of two sections
generating an allowed line bundle acts invertibly on the sheaf, it also acts
invertibly on the approximation of Theorem~\ref{th:largecuts}.}

Suppose $x,y$ generate a line $V$ included,
with its inverse, among the twists of
Corollary~\ref{cor:algtwist}. Suppose $x$
acts invertibly on $N$ as a map to $N(V)$.
Then $x$ also acts invertibly on $B_N$. In
fact let $P_x$ be its cone on $B_N$. By
\eqref{eq:conephase} we have $P_x\le3$.
The factorizations of $B_N\to N\to N(V)$
through $N$ and $B_N(V)$ give a triangle
\[
                 Q_N(V)[-1]\longrightarrow P_x
                                     \longrightarrow Q_N .
\]
Both outside terms are $>3$ in the large
category by~\eqref{eq:largeapprox} and the
twist loss $3\delta<\pi$. Thus $P_x=0$.
By uniqueness, $x^{-1}y$ on $B_N$ is the
endomorphism induced from that on $N$.
The assignment of induced endomorphisms is
unital and multiplicative, so polynomial
identities of this ratio persist. This gives
\eqref{eq:rootann} for the finite approximations
whenever the original objects have it.
Lemma~\ref{lem:rootcuts} applies thereafter.

Here the field $K_1$ of the polynomial identities
can be $k$ or a common central field acting on
the coefficient category compatibly with $k$.
For example if $K_1$ acts by natural scalars on
$\mathscr D$, it acts on every coefficient
functor $M$ at $P$ by $M(a\,1_P)$ for
$a\in K_1$, using the constant scalar on the
sequence $P$. This commutes with all arrows by
naturality, is additive and multiplicative
by commutativity of $K_1$, and agrees with
the prescribed action on representables.
The action persists on complexes and in the
localization. The cuts and universal arrows
respect these scalars by uniqueness.

\paperpart{The numerical operation on sections}\label{part:generic16}

\section{Parameter charts and the zero fibre}\label{sec:paramheart}

\sectionopening{In this section, we identify the objects in a specified heart
annihilated by the parameters with objects on the zero fibre. This
identification is needed for the positive operation of
Section~\ref{sec:positiveoperation}.}

In the setup of Theorem~\ref{th:algslicing},
fix a line $T$ on $X$ generated by $u_0,\ldots,u_s$.
In forming~\eqref{eq:angledata} take $v$ large
enough also for $T,T^{-1}$ as in
Corollary~\ref{cor:algtwist}. Let $X_0$ be the
scheme cut out by $u_1,\ldots,u_s$ and write
$\mathcal A_0$ for the restriction of the
algebra.

\subsection{The chart as a category}\label{sub:generic105-1}

\sectionopening{In this subsection, we prove that the cuts of
Theorem~\ref{th:algslicing} preserve the locus where multiplication by $u_0$
is invertible. The heart for the interval $(-\pi/4,3\pi/4]$ has ordinary
degrees in $[-r,0]$.}

In the full triangulated subcategory of finite
objects $E$ such that $u_0:E\to E(T)$ is an
isomorphism, put $\tau_i=u_0^{-1}u_i$ for $i>0$.
We call this the chart category. It is
triangulated because multiplication commutes
with shifts and maps of triangles. The $\tau_i$
are commuting natural endomorphisms of the
identity. In particular any finite object killed
by a positive power of each $u_i$, $i>0$, lies
in this chart. Indeed it vanishes on each open
$D(u_i)$ with $i>0$, by invertibility there,
and the cone of $u_0$ vanishes also on $D(u_0)$.
Use the local nullity criterion on this cover.

\begin{lemma}\label{lem:chartclosed}
The chart is preserved by both cuts at every
angle. On them $\tau_i$ is the induced
endomorphism. The resulting heart
\[
                  \mathcal H=(-\pi/4,3\pi/4]
                        \quad\text{in the chart}
\]
is abelian and all its objects have ordinary
degrees in $[-r,0]$.
\end{lemma}
\begin{proof}
Let $A\to E\to B$ be the cut at $t$ of an
object of the chart. Let $t_i$ on $A$ be
induced by $\tau_i$ on $E$. We have
\begin{equation}\label{eq:chartmult}
              (u_i)_A=(u_0)_A t_i=t_i(T)(u_0)_A.
\end{equation}
Indeed composing the first difference with
$A(T)\to E(T)$ gives zero by functoriality.
The twist and shift bounds give
\[
                     \Hom(A,B(T)[-1])=0
\]
since $3\delta<\pi$. Thus the first difference
vanishes, and the second equality follows
by naturality.

In the triangle
\[
        A\xrightarrow{u_0}A(T)\xrightarrow{b}C
                                  \xrightarrow{d}A[1]
\]
we have $(u_i)_C b=0$ since
$b(T)(u_0)_A(T)t_i(T)=0$. Also
$d(T)(u_i)_C=0$ by the last factorization
in~\eqref{eq:chartmult} and $(u_0)_A[1]d=0$.
The first vanishing factors $(u_i)_C$ through
$d$, and the second then gives
$(u_i)_C(T)(u_i)_C=0$. Thus $C$ vanishes on
each $D(u_i)$, $i>0$, and also on $D(u_0)$
by its definition. Hence $A$ lies in the chart,
and so does $B$. Naturality and the universal
properties give the endomorphism assertions.

Apply Lemma~\ref{lem:bandheart}. For $E$ in
the resulting heart,~\eqref{eq:algcuts} gives
\[
                   -\pi/4-\delta<_* UE\le_*3\pi/4+\delta.
\]
By Proposition~\ref{prop:anglewindow} the
ordinary degrees of $UE$ are in $[-r,0]$.
Indeed $3\pi/4+\delta<\pi-\omega$ and
$-\pi/4-\delta-\omega>-\pi$. The functor $U$
reflects ordinary bounds.
\end{proof}

Let $\mathcal H_{\rm nil}$ be the full
subcategory of $\mathcal H$ where the $\tau_i$
are individually nilpotent, and let
\begin{equation}\label{eq:nearheart}
            \mathcal N=\{E\in\mathcal H_{\rm nil}: E\le\pi/4\}.
\end{equation}
Naturality on monomorphisms and epimorphisms
gives inheritance of nilpotence by subobjects
and quotients. In an extension the respective
exponents add since a power killing the quotient
factors through the subobject. Thus
$\mathcal H_{\rm nil}$ is Serre. The subcategory
$\mathcal N$ is closed under extensions, finite
sums and quotients by Lemma~\ref{lem:bandheart}.
For a finite nilpotent chart object, ordinary
concentration of $R\Gamma(E(jh))$ in degree
zero for $0\le j\le b$ implies membership in
$\mathcal N$ by~\eqref{eq:angletested} and
\eqref{eq:algcuts}. Its phases are in fact
in $(-\omega,\omega+\delta]$.

We call an object \emph{killed} if every
$\tau_i$ is zero as an endomorphism of the
object itself. In the heart this is a test
on the arrow in the localized category, since
the heart is full.

\subsection{The fibre adjunction}\label{sub:generic105-2}

\sectionopening{In this subsection, we assume that the Koszul complex
resolves $\mathcal A_0$ over $\mathcal A$ and prove
Theorem~\ref{th:fibrelift}, including the lifting of short exact sequences to
triangles on the zero fibre.}

For the rest of the construction assume the
Koszul complex on $u_1,\ldots,u_s$ tensored
with $\mathcal A$ resolves $\mathcal A_0$
on $X$, with no higher homology. Write
$\mathsf X_0=\mathsf D(X_0,\mathcal A_0)$ and
use $h|_{X_0}$ with the same $r$ to measure
size there. Direct image under the closed
immersion and derived induction give
\[
          I:\mathsf X_0\longrightarrow\mathsf X,
           \qquad
          L_0=\mathcal A_0\otimes^{\mathbf L}_{\mathcal A}-:
                        \mathsf X\longrightarrow\mathsf X_0 .
\]

Here $I$ is exact on modules, detects and
preserves null comparisons, commutes with both
ordinary truncations and preserves size by
affine restriction and the section formula.
Use the description on $X$ as modules over
the direct image algebra for the construction
of $L_0$ in Section~\ref{sec:freeadjunction}.
Then $L_0$ is left adjoint to $I$. Indeed
after $I$ its value is computed by tensoring
the ambient Koszul resolution with the argument.

The terms of that resolution are twists of
$\mathcal A$ with both left and right actions,
the differentials being central. Comparing with
the double replacement gives this computation
as an object of $\mathsf X$ and proves
preservation of null comparisons by $L_0$.
The unit $E\to IL_0E$ is the map into the
degree-zero Koszul term, since that inclusion
followed by augmentation on a flat left
replacement is the ordinary unit. The Koszul
terms used in this computation need no
$\mathcal A_0$-action.

\begin{theorem}\label{th:fibrelift}
Direct image $I$ induces an equivalence from the full subcategory of $\mathsf
X_0$ consisting of objects $V$ with $IV\in\mathcal H$ to the full subcategory
of $\mathcal H$ annihilated by all the parameters $\tau_i$. The lift $V$ of
each such $E$ is finite with $\|V\|=\|E\|$. Every short exact sequence in
$\mathcal H$ whose three terms are annihilated by the parameters lifts to a
triangle on the fibre.
\end{theorem}
\begin{proof}
Let $E$ be killed in $\mathcal H$. Use $u_0$
to identify its twists on the chart. The
Koszul computation of $IL_0E$ consists of
successive cones for the $\tau_i$.

Since $\tau_1=0$ on $E$, the first
cone splits as $E\oplus E[1]$, with the
canonical map from $E$ the first inclusion. At each succeeding
step the next parameter kills every shift of
$E$, and hence kills the preceding cone by
naturality for the chosen splitting. Therefore
\begin{equation}\label{eq:fibresplit}
               IL_0E\simeq E\oplus R_s([1])E,\qquad
                                R_s(t)=(1+t)^s-1,
\end{equation}
with the unit corresponding to the first
inclusion. Here a polynomial with nonnegative
integer coefficients denotes the sum of the
indicated shifts with multiplicities. No
canonical splitting has been chosen. The
same formula holds on finite direct sums of
shifts of $E$.

Start with $V_0=L_0E$. Suppose
$IV_i=E\oplus W_i$ under a chosen identification
with $W_i$ a sum of positive shifts of $E$.
Take the adjoint $L_0W_i\to V_i$ of the
inclusion of $W_i$ and let $V_{i+1}$ be its
cone. After applying $I$, the arrow from
$W_i\oplus R_s([1])W_i$ to $E\oplus W_i$
is the given inclusion on the first summand
by the unit assertion. No summand has a
nonzero map to $E$ by heart orthogonality.
A triangular change of coordinates in the
source thus eliminates the remaining component
into $W_i$. We obtain
\[
        IV_{i+1}\simeq E\oplus W_{i+1},\qquad
        W_{i+1}\simeq R_s([1])W_i[1],
\]
with the transition carrying $E$ identically
and killing $W_i$.

Thus $W_i\simeq R_s([1])^{i+1}E[i]$, whose
smallest shift, if present, is $2i+1$. Thus for
$n=\lceil r/2\rceil$ we can take
\begin{equation}\label{eq:fibrelift}
                 V=\tau_{\rm ord}^{\ge-r}V_n,
                    \qquad IV\simeq E.
\end{equation}
Indeed $E$ has ordinary degrees in $[-r,0]$
by Lemma~\ref{lem:chartclosed} and all terms
of $W_n$ have degrees $<-r$. Ordinary
truncation commutes with $I$. This gives also
the size equality, and for $s=0$ one may take
$n=0$.

Let $V'$ be any object pushed to the heart.
We have
\begin{equation}\label{eq:fibreHom}
          \Hom_{\mathsf X_0}(V,V')\simeq
                      \Hom_{\mathsf X}(E,IV').
\end{equation}
In fact $V'$ has ordinary degrees $\ge-r$,
so the truncation in~\eqref{eq:fibrelift}
leaves this Hom unchanged by ordinary
orthogonality to $V'$ from the discarded
part and its $[1]$.
 Each transition from
$V_i$ to $V_{i+1}$ also leaves it unchanged
because for $j=0,1$
\[
 \Hom_{\mathsf X_0}((L_0W_i)[j],V')
       \simeq\Hom_{\mathsf X}(W_i[j],IV')=0
\]
by heart orthogonality. At $V_0$ use the
adjunction. The composite identification is
induced by $I$ and~\eqref{eq:fibrelift} since
the unit inclusion of $E$ survives every
transition and the final truncation.

Conversely $IV'$ is killed, since the parameters
are zero on $X_0$ and $u_0$ generates there.
For $E=IV'$ lift the identity via
\eqref{eq:fibreHom}. The resulting $V\to V'$
is an isomorphism since $I$ detects zero cones.
This proves the equivalence including freedom
from the choices of splittings. To lift a short
exact sequence of killed objects lift the first
arrow and take its cone in $\mathsf X_0$. The
cone pushes to the third heart object, so is
its lift.
\end{proof}

In particular a triangle-additive test on
finite objects of $\mathsf X_0$ can be used
on killed objects of $\mathcal H$. Its value
is calculated on~\eqref{eq:fibrelift}. For
$s>0$ a test pulled back from an ambient
triangle-additive function would give zero on
$L_0E$ by~\eqref{eq:fibresplit}, since the sum
of the signed binomial coefficients is zero.

\section{Making a signed test into a length}\label{sec:positiveoperation}

\sectionopening{In this section, we construct an additive functor whose
length retains the signed term of~\eqref{eq:fibreprice} and which preserves
the required short exact sequences.}

Assume the hypotheses of
Section~\ref{sec:paramheart}. Let $\alpha_0$
be a real triangle-additive function on finite
objects of $\mathsf X_0$ satisfying
\begin{equation}\label{eq:fibreprice}
                     |\alpha_0(V)|\le D_*\|V\|,
                       \qquad D_*>0.
\end{equation}
We impose no sign condition on $\alpha_0$.

\subsection{Extending the test to nilpotent objects}\label{sub:generic106-1}

\sectionopening{In this subsection, we use the fibre lifts of
Theorem~\ref{th:fibrelift} to extend $\alpha_0$ by a finite filtration and
bound the resulting additive function.}

For $E\in\mathcal H$ annihilated by all the $\tau_i$, use the value of
$\alpha_0$ on its lift. This is additive on
short exact sequences of such objects by
Theorem~\ref{th:fibrelift}. For
$E\in\mathcal H_{\rm nil}$ put
\[
       J^j E=\sum_{a_1+\cdots+a_s=j}
            \operatorname{im}\big(\tau_1^{a_1}\cdots
                                   \tau_s^{a_s}:E\to E\big)
\]
using nonnegative integral indices, $J^0E=E$
and empty sums zero. These subobjects in the heart form a decreasing
filtration terminating at zero by
nilpotence and commutation. Each
$E_j=J^j E/J^{j+1}E$ is annihilated by all the $\tau_i$. Define
$\alpha(E)$ by summing the values on these
factors.

The same sum results from any filtration whose successive quotients are
annihilated by all the $\tau_i$. Indeed, given two increasing
filtrations $A_i,B_j$ refine the first by
$A_{i-1}+(A_i\cap B_j)$ and the second in the
same way interchanging their roles. The factors
for each pair $i,j$ are both isomorphic to
\begin{equation}\label{eq:filtrationrefine}
       \frac{A_i\cap B_j}
       {(A_{i-1}\cap B_j)+(A_i\cap B_{j-1})}.
\end{equation}
Indeed map the numerator onto each factor. For
the first the kernel is its intersection with
$A_{i-1}+(A_i\cap B_{j-1})$, equal to the
displayed sum by taking the quotient by
$A_i\cap B_{j-1}$. The same calculation applies to the second filtration. By
naturality of the $\tau_i$, they also vanish on all subquotients of these
factors. Additivity on the refinements thus proves independence of the
filtration. Concatenating
filtrations in a short exact sequence then proves
additivity of $\alpha$ on $\mathcal H_{\rm nil}$.

\begin{lemma}\label{lem:positiveoperation}
Put
\begin{equation}\label{eq:positiveconstants}
       D_1=\frac{\sqrt2D_*}{A_*\cos\phi},\qquad
       Z_j=2D_1\operatorname{Re}\zeta_j,\qquad
       \lambda\ge0.
\end{equation}
The real additive function
\begin{equation}\label{eq:positivetest}
    \Lambda(E)=\lambda\big(2D_1\operatorname{Re}Z(E)+\alpha(E)\big)
                   \qquad (E\in\mathcal H_{\rm nil})
\end{equation}
satisfies on $\mathcal N$ the bounds
\begin{equation}\label{eq:positivebounds}
            \lambda D_*\|E\|\le\Lambda(E)
                           \le3\lambda D_1B_*\|E\|.
\end{equation}

In particular every quotient in the heart of
an object of $\mathcal N$ has nonnegative value.
\end{lemma}
\begin{proof}
Each $E_j$ above is a quotient of a finite
sum of copies of $E$, indexed by the monomials
of degree $j$; so $E\in\mathcal N$ implies
$E_j\in\mathcal N$. On this sector,
\eqref{eq:bandmass}, \eqref{eq:algmass} and
\eqref{eq:anglemassformula} give
\[
          (A_*\cos\phi)\|V\|\le m(V)
                \le\sqrt2\operatorname{Re}Z(V)
                \le\sqrt2 B_*\|V\|.
\]
Summing over the factors gives
\[
       |\alpha(E)|\le D_*\sum_j\|E_j\|
                   \le D_1\operatorname{Re}Z(E),
\]
since the actual fibre lifts have sizes
$\|E_j\|$ and $Z$ is additive. The same
sector estimate applied to $E$ proves
\eqref{eq:positivebounds}. The assertion on
quotients follows by their membership in
$\mathcal N$.
\end{proof}

In particular the number of nilpotent layers
does not occur in the constants. The individual
$Z_j$ need not be nonnegative.

\subsection{Realization in an abelian coefficient category}\label{sub:generic106-2}

\sectionopening{In this subsection, we realize the function of
Lemma~\ref{lem:positiveoperation} as a length while keeping the morphisms
between the given objects.}

\begin{theorem}\label{th:abop}
There is a $k$-linear additive functor
$\Psi$ on $\mathcal N$ to an abelian category
with a faithful finite additive real length,
with
\begin{equation}\label{eq:abop}
          \ell(\Psi E)=\Lambda(E)\qquad(E\in\mathcal N).
\end{equation}
It takes short exact sequences in the heart
with all terms in $\mathcal N$ to short exact
sequences. The construction is simultaneous
on any given set of objects with all their
arrows, using fixed universes.
\end{theorem}
\begin{proof}
On heart subobjects $D$ of objects of
$\mathcal N$ define
\[
                     p(D)=\sup_{A\subset D}\Lambda(A).
\]

The supremum uses every subobject in the
ambient heart, also when we later restrict
the category of test objects. It is
nonnegative by the zero subobject.
If $A\subset D\subset E\in\mathcal N$, then
$\Lambda(A)=\Lambda(E)-\Lambda(E/A)\le\Lambda(E)$
by Lemma~\ref{lem:positiveoperation}; hence
$p$ is finite and $p=\Lambda$ on $\mathcal N$. It is monotone under inclusion,
and subadditive on short exact sequences of
these objects. For the latter assertion intersect
a test subobject of the middle term with the
first term and project to the last. Additivity
of $\Lambda$ gives the upper bound on its
value. On direct sums the reverse bound follows
by summing independently chosen approximating
subobjects.

Let $\mathscr J$ be the full category of these
subobjects. It is additive and closed under
kernels, hence has pullbacks, computed in the
heart. One can take a small full category
containing the objects of interest and closed
under finite sums and kernels by iteration,
or take the entire category in a larger universe.
Write $h_D$ in this paragraph for its contravariant
representable functor.

The category of finitely presented $k$-linear
functors on $\mathscr J^{\rm op}$ is abelian.
Indeed present $M$ by
$h_A\xrightarrow{h_f}h_B\to M\to0$ and
$M'$ similarly with $A',B'$. Given a map
$M\to M'$, lift it on generators to $g:B\to B'$.
Here evaluation at $B$ represents maps from
$h_B$, by applying a natural transformation
to $1_B$ and conversely using precomposition,
so $h_B$ is projective for pointwise surjections.
The pointwise cokernel is presented by
$h_{A'\oplus B}\to h_{B'}$ via $[f',g]$.
For the pointwise kernel put $P=B\times_{B'}A'$.
Then a presentation is
\[
                   h_{P\times_B A}\to h_P\to\ker(M\to M')\to0.
\]
In fact a generator in $B$ maps to zero in
the second functor precisely when its $g$-image
lifts to $A'$, and the relations say its
projection to $B$ lifts to $A$. This proves
the assertion since the ambient category is
abelian pointwise.

For the presentation via $f$ put
\[
                    L'(M)=p(B)-p(A)+p(\ker f).
\]
It is nonnegative by subadditivity on
$\ker f\to A\to\operatorname{im}f$ and
monotonicity inside $B$. To see independence
of presentation, prepend $h_{\ker f}$ to
get a finite projective resolution. Idempotents
split in $\mathscr J$ by taking the kernels
of the projector and its complement, so
summands of representables are representable.
Any two such resolutions admit a comparison
lifting the identity by successive projective
lifting onto the kernels. Its bounded acyclic
cone splits, starting at the last nonzero term
and proceeding by splitting surjections onto
the successive projective kernels.
 The alternating
$p$-value of the cone is zero by direct sum
additivity. This proves the required independence.

For a short exact sequence combine the resolutions
of the ends. Lift the generators of the quotient
to the middle term and add the generators of
the subobject. Their sum surjects onto the
middle term and its kernel is an extension of
the two corresponding kernels, by taking the
kernel and cokernel sequence of the map of
short exact sequences. Repeat with these
kernels, stopping when both end kernels are
zero. This gives a resolution with termwise
sums, so $L'$ is additive.

Quotient by the Serre class of objects of
$L'=0$, using Lemma~\ref{lem:lengthquot} as
in Section~\ref{sec:lcompletion}. The quotient
has the asserted length. The Yoneda functor
followed by this quotient gives $\Psi$, since
$L'(h_E)=p(E)=\Lambda(E)$ on $\mathcal N$.
For an exact triple in $\mathcal N$ it already
preserves the kernel. The terminal cokernel
has zero length by additivity of $\Lambda$ on
that triple, hence vanishes in the quotient.
This proves exactness, including the degenerate
case $\lambda=0$.
\end{proof}

\begin{remark}\label{rem:prescriptionrank}
For $f:E\to F$ in $\mathcal N$ this
construction gives the precise formula
\[
 \ell(\operatorname{im}\Psi f)
       =\Lambda(E)-p(\ker f)
       =\inf_{A\subset\ker f}\Lambda(E/A).
\]
Indeed the kernel of the map of
representables is $h_{\ker f}$, and the
quotient functor is exact. When $\ker f$
belongs to $\mathcal N$ the infimum is
attained at $\ker f$. In general this
formula gives concavity of the rank in
an affine family of prescriptions with
the same domain.

For example apply the subobject construction
to the full subcategory of surjections in
the abelian category of diagrams $V_1\to V_2$
of finite-dimensional $k$-spaces. Surjections
are closed under extensions and quotients.
For $|t|\le1/2$ take
$\Lambda_t(V)=\dim V_1+t\dim V_2$,
nonnegative on this subcategory. The map
$(k\xrightarrow{1}k)\to(k\to0)$ given
by the identity at the first vertex has
kernel $(0\to k)$. On this kernel the
supremum is $\max(0,t)$, so the resulting
rank is $1+\min(0,t)$. At $t=0$ it exceeds
the average of the two endpoint ranks.
For this reason we combine the signed
tests before constructing the functor.
\end{remark}

\section{Exact sequences detected on graded pieces}\label{sec:testgraded}

\sectionopening{In this section, we give criteria on sections for applying
the functor of Theorem~\ref{th:abop} to graded presentations.}

We apply Theorem~\ref{th:abop} before passing to the limits in the arithmetic
argument. Fix the geometric and
numerical data of Sections~\ref{sec:paramheart}
and~\ref{sec:positiveoperation}. In particular
$k$ is infinite. Use the coefficient category
$\mathscr D$ of Section~\ref{sec:lcompletion}
and its length $\ell$. If an exact change of
coefficients has already been made, take the
resulting category with its given length and
the specified internal action of $k$. This
includes changes which were only additive
before taking objects with the internal action.

\subsection{The finite interval}\label{sub:generic107-1}

\sectionopening{In this subsection, we prove that exactness in finitely many
degrees suffices for exactness after application of the functor
in~\eqref{eq:abop}.}

For a finite nilpotent object $E$ of $\mathsf X$
suppose that $R\Gamma(E(jh))$ is concentrated
in degree zero for $0\le j\le b=c+r$. Denote
the resulting section objects by $E_j$. It
suffices that they belong to
$\overline{\mathscr M}$, with their lengths
there. By~\eqref{eq:nearheart} and the test
following it we can apply $\Psi$ to $E$,
and
\begin{equation}\label{eq:sectionoperation}
 \begin{aligned}
   \ell(\Psi E)&=
       \lambda\left(\sum_{j=0}^r Z_j\ell(E_j)+\alpha(E)\right),\\
   \ell(\Psi E)&\le 3\lambda D_1 B_*
                                    \sum_{j=0}^r\ell(E_j).
 \end{aligned}
\end{equation}
Indeed use~\eqref{eq:anglemassformula} for
the function $Z$ of~\eqref{eq:algmass} and
Lemma~\ref{lem:positiveoperation}. Here and
below we also denote the length on a target
category by $\ell$. For an object $IV$ annihilated by the parameters,
the signed term is exactly $\alpha_0(V)$.

\begin{prop}\label{prop:testprefix}
Consider a complex
\[
       0\longrightarrow E^0\longrightarrow E^1
                   \longrightarrow\cdots\longrightarrow E^l
                  \longrightarrow E^{l+1}
\]
of such objects, with zero composites in
$\mathsf X$. If in each degree $0\le j\le b$
the resulting complex of sections is exact
through $E^l_j$, the complex obtained by
applying $\Psi$ is exact through $\Psi E^l$.
One may put $E^{l+1}=0$.
\end{prop}
\begin{proof}
Let $f:E^0\to E^1$ be the first arrow. Its
cone is finite and belongs to the chart. It
is nilpotent, since in a triangle the nilpotence exponent of the middle term
is at most the sum of those of the two outer terms.
Indeed if a power annihilates the third
object, that power on the middle object
factors through the first by exactness of
$\Hom$. In each degree under consideration the map on sections is injective.
The derived sections of the cone are therefore concentrated in degree zero
and equal to the corresponding cokernel.
Hence the cone belongs to $\mathcal N$. The
triangle is a short exact sequence in the
heart by Lemma~\ref{lem:bandheart}, and its
image under $\Psi$ is short exact by
Theorem~\ref{th:abop}.

If $l\ge1$, the next
arrow factors in the heart through that
cokernel, and on sections the resulting
arrow is the induced map since the quotient
map on sections is epic. Its composite with
any following differential is still zero.
Apply induction to the resulting shorter
complex and splice the short exact sequence.
\end{proof}

This argument needs the injection at the left
end. For a presentation with a relation map
having kernel, one may include that kernel and
apply the proposition to the longer sequence
if the tests hold. We will make no inference from exactness at
an isolated intermediate position.

\subsection{From one grading to sections}\label{sub:generic107-2}

\sectionopening{In this subsection, we identify the graded components with
derived sections under the regularity condition
in~\eqref{eq:sectionregular}.}

Let $x_1,\ldots,x_g$ be coordinates of degree
one for a projective embedding by $h$. Start
with a nonnegatively graded system
$M=(M_j)_{j\ge0}$ in $\mathscr D$ over the
homogeneous coordinate ring. We allow a
compatible action of a graded algebra, central
over this ring, with degree-zero localizations
on these charts giving $\mathcal A$. This last
condition includes compatibility on
intersections. The action then consists
of linear assignments of arrows in each degree
satisfying the product laws.

Use the representables of the constant
sequences in $\mathscr E$, as in
Section~\ref{sec:lcompletion}, and sheafify
by homogeneous localization before passing
to the quotient. Explicitly, on $D_+(x_i)$
take the direct limit of representables
in degrees $0,1,\ldots$ by multiplication
by $x_i$. After twisting by $jh$, start
instead in degree $j$ for $j\ge0$. Localization
at $x_k/x_i$ gives the same functor as using
both denominators, so these descriptions glue.
The module action is obtained by multiplying
fractions. Write $\widetilde M$ for the resulting
object. An exact sequence in each degree remains
exact after sheafification modulo the locally null objects,
by exactness of the coefficient embedding
and the filtered-colimit assertion of
Lemma~\ref{lem:lengthfunctors}.

Call $M$ regular here if for every $j\ge0$ the
following cochain complex is exact, including
its two ends,
\begin{equation}\label{eq:sectionregular}
    K^p_j(M)=\bigoplus_{\substack{I\subset\{1,\ldots,g\}\\ |I|=p}}
                 M_{j+p}\quad (0\le p\le g),\qquad
    d_{I\cup\{i\},I}=(-1)^{|\{l\in I:l<i\}|}x_i
                    \quad (i\notin I).
\end{equation}
In a short exact sequence on the nonnegative
degrees, any two regular terms imply the third
by the long cohomology sequence. Regularity
is preserved by every exact coefficient change.

\begin{lemma}\label{lem:sectionregular}
Regularity is equivalent to the natural
comparison
\[
               M_j\longrightarrow
                  R\Gamma(\widetilde M(jh))
\]
being an isomorphism in the localized category
for every $j\ge0$, using the coefficient
embedding on the left. In this case $\widetilde M$
is finite and $\|\widetilde M\|=\sum_{j=0}^r\ell(M_j)$.
\end{lemma}
\begin{proof}
Replace $x_i$ by $x_i^{n_i}$ in
\eqref{eq:sectionregular}, using degree
$j+\sum_{i\in I}n_i$ in the corresponding
summand. If $M$ is regular these complexes
are exact for every list of positive integers.

For one direction factor multiplication by
$x_i^{m+1}$ as that by $x_i^m$ followed by
that by $x_i$. With the other directions
held fixed these are maps of the remaining
cochain complexes. Their cones up to a shift
are the full complexes with exponents $m$
and $1$, the second starting at $j+m$.
If both maps are quasi-isomorphisms so is
the composite. This proves the assertion by
induction.

Take all $n_i=n$. From $n$ to $n+1$ use
multiplication by $\prod_{i\in I}x_i$ on
summand $I$. The filtered colimit on the
representables is the augmented \v{C}ech
complex on the above charts. Indeed the
empty subset has constant term $M_j$ and
for a nonempty subset the equal denominator
powers are cofinal among all choices. Homology
of each finite complex is null by exactness
of the coefficient embedding into
$\overline{\mathscr M}$. Thus the colimit
has null homology, proving the comparison.

Conversely sheafify the degree-one Koszul
construction as a complex of twists of
$\widetilde M$. On each intersection a
generating coordinate is invertible. Removing
that index from subsets with the Koszul sign
and dividing by that coordinate contracts the
complex there. In its \v{C}ech double complex
the total is therefore zero in the derived
category. Computing first in the \v{C}ech
direction, the assumed comparisons leave
only the complex~\eqref{eq:sectionregular} in
the quotient. The filtrations are finite,
so this complex is exact in the quotient and
hence in $\mathscr D$ by faithful exactness.
Finiteness and the size formula follow
from~\eqref{eq:sizeX}, since the given sheaf
has ordinary degree zero.
\end{proof}

\subsection{Testing the parameters}\label{sub:generic107-3}

\sectionopening{In this subsection, we test nilpotence of the parameter
action on products and identify the fibre term
in~\eqref{eq:sectionoperation}.}

For a diagonal of two graded systems on a
product, use $h=(H,1)$ with $H$ very ample
on the first factor and the usual coordinates
$z_j$ on the second, a projective space. The
products of embedding coordinates on the two
factors give the Segre embedding.

On each product of standard
affine charts, division by the product of the two nonvanishing coordinates
recovers the affine coordinates on both factors and the usual product
relations.
The resulting localizations agree with
those of the multigrading. For two
denominators of unequal degrees multiply by suitable powers of the chosen
coordinates to reach a common degree. Vanishing after further localization
is detected in the same way, by dominating
any finite pair of further degrees. This
argument applies equally to graded actions,
and to filtered unions of such actions.

Suppose $T$ comes from the first factor.
Choose $m\ge1$ and finitely many generators
$a_\nu$ of $mH-T$ on that factor. Suppose
the graded action includes the scalar sections
\begin{equation}\label{eq:chartwitness}
         (a_\nu u_i)\boxtimes z_j^m,\qquad
                1\le i\le s,\quad\text{all }\nu,j,
\end{equation}
in degree $m$, with their indicated action
after localization. For instance these are
available in the section ring. In
Section~\ref{sec:frobframe} we can take
$m=1$. If the actions of these elements on
the graded module are nilpotent with a fixed
exponent, the sheaf has the same bound on
the powers of $u_i$. On the open sets where
$a_\nu$ and $z_j$ generate we can cancel their
powers, and these opens cover. This argument
works for actual sheaf maps before taking
the quotient. It also works modulo null objects
for maps of sheaves, by testing the image
locally. It makes no assertion of this type
for arbitrary arrows of a derived category.

If the tests give zero already at exponent
one, the action on the localized sheaf factors
through $\mathcal A_0$, since the local ideal
is generated by the parameters. This gives the
fibre object for~\eqref{eq:sectionoperation}
directly for strict vanishing. In the case of
vanishing only modulo null objects first divide out
the image of the parameter ideal. That image
is locally null as a finite sum of such
images on each trivialization.

Consequently on regular systems satisfying
the nilpotence tests we may use the additive
operation
\[
                       M\longmapsto\Psi\widetilde M .
\]
The length formula~\eqref{eq:sectionoperation}
uses the original graded pieces $M_j$, and
Proposition~\ref{prop:testprefix} applies to
complexes of graded maps. The finite list of
power identities is preserved on graded
subquotients and under exact coefficient
changes. All the constructions can be made
anew in the target category. No compatibility
of choices of maximizing subobjects across
categories is needed.

\section{Finitely additive functions from endomorphisms}\label{sec:colourcharge}

\sectionopening{In this section, we extend the ranks of the event projections
of Section~\ref{sec:wordalgebra} to finitely additive functions for arbitrary
endomorphisms.}

The operators indexed by events act as projections on the arithmetic objects,
but can be arbitrary endomorphisms on other objects of the category. We
therefore extend the formula for a Boolean family by taking ranks of
polynomial expressions in these endomorphisms. The result can differ from the
supremum obtained by counting Boolean subquotients, as
Remark~\ref{rem:colourcharge} shows.
The polynomial construction gives exact scaling under
changes of coefficients without transporting a
maximizing filtration. We use only finite additivity on events.

\subsection{Approximating ranks simultaneously}\label{sub:generic108-1}

\sectionopening{In this subsection, we give the simultaneous approximation of
ranks needed to prove additivity in Proposition~\ref{prop:colourcharge}.}

Work in a $k$-linear abelian category, $k$
infinite, on objects of finite additive real
length. Write $\operatorname{rk} f=\ell(\operatorname{im} f)$.
For parallel arrows $f,g$ one has
$\operatorname{rk}(f+g)\le\operatorname{rk}f+\operatorname{rk}g$,
since $\operatorname{im}(f+g)\subset\operatorname{im}f+\operatorname{im}g$.

\begin{lemma}\label{lem:rankinterpolation}
Let $B(x):L\to N$ be a polynomial in one
scalar variable with arrow coefficients of
degree at most $d$. For $m$ distinct $u_i\in k$
and arbitrary $u_0\in k$,
\begin{equation}\label{eq:rankinterpolation}
    \sum_{i=1}^m\operatorname{rk} B(u_i)
             \ge m\operatorname{rk} B(u_0)-d\ell(L).
\end{equation}
For finitely many arrow polynomials in a
common finite tuple of scalars the suprema
of their respective ranks can be approximated
simultaneously. One may impose finitely many
additional nonvanishing conditions for nonzero
scalar polynomials.
\end{lemma}
\begin{proof}
Multiply a vector of $m$ coefficients by
$B(x)$, reducing modulo $(x-u_0)^m$, using
the basis $1,x-u_0,\ldots,(x-u_0)^{m-1}$.

This is a triangular arrow $L^m\to N^m$
with diagonal blocks $B(u_0)$. Its rank is
at least $m\operatorname{rk} B(u_0)$. Indeed
projection off the last target coordinate
gives the shorter triangular image, and the
kernel on the image contains the image from
the last source coordinate. Induct on $m$.
Reducing instead modulo $\prod_i(x-u_i)$
changes the arrow only on the last $\min(d,m)$
source summands. By polynomial evaluation at
the $u_i$ this second matrix becomes the
direct sum of the $B(u_i)$. The scalar changes
of basis are invertible by interpolation.
The rank bound for the difference gives
\eqref{eq:rankinterpolation}.

For any $\epsilon>0$,
$\#\{u\in k:\operatorname{rk}B(u)<\operatorname{rk} B(u_0)-\epsilon\}
\le d\ell(L)/\epsilon$.
For each multivariable arrow polynomial
choose a tuple within $\epsilon$ of its
supremum, and for each scalar condition
choose a tuple with nonzero value. The latter
exists by induction in the variables over
the infinite field. Interpolate all these
tuples at distinct points by a polynomial
map from the affine line. On this line the
one-variable result gives all the desired
ranks within $2\epsilon$ of their respective
suprema off a finite set. Each scalar
exceptional set is also finite.
\end{proof}

\subsection{A formula using finite Boolean algebras}\label{sub:generic108-2}

\sectionopening{In this subsection, we construct a finitely additive function
on events by applying Lemma~\ref{lem:rankinterpolation} to finite systems of
endomorphisms.}

Let $\mathfrak B$ be a Boolean algebra
of events with unit $\Omega$, $D$ an object of finite length, and
$P_C\in\operatorname{End}(D)$ for each $C\in\mathfrak B$. We impose no
relations initially. For a finite Boolean subalgebra
$\mathfrak b$ and scalar tuple $t\in k^{\mathfrak b}$
put
\[
    T(t)=\sum_{C\in\mathfrak b}t_C P_C,\qquad
    z_a(t)=\sum_{\substack{C\in\mathfrak b\\ C\supset a}}t_C ,
\]
where $a$ runs over atoms of $\mathfrak b$
and inclusion here and below allows equality.

Every finite list of events belongs to a
finite subalgebra, by taking all unions of
the intersections obtained by choosing each
event or its complement. Define
\begin{equation}\label{eq:colourcharge}
 \begin{aligned}
   d_{a,n}^{\mathfrak b}(D)
        &=\inf_t \ell\ker\big((T(t)-z_a(t)1)^n\big),
                    &d_a^{\mathfrak b}(D)
        &=\lim_{n\to\infty} d_{a,n}^{\mathfrak b}(D),\\
   \nu_D^{\mathfrak b}(C)&=
        \sum_{a\subset C}d_a^{\mathfrak b}(D),
                    &\nu_D(C)&=
        \inf_{\mathfrak b\ni C}\nu_D^{\mathfrak b}(C).
 \end{aligned}
\end{equation}
The first limit exists by monotonicity and
the bound $\ell(D)$.

\begin{prop}\label{prop:colourcharge}
The function $\nu_D$ is nonnegative, finitely
additive on events and additive in equivariant
short exact sequences. It satisfies
\begin{equation}\label{eq:colourrankbound}
        \nu_D(C)\le\operatorname{rk}P_C\le\ell(D).
\end{equation}
The first inequality is an equality when the
family is Boolean, that is, when
\[
 P_\Omega=1,\quad P_C P_B=P_{C\cap B},\quad
 P_{C\cup B}=P_C+P_B\quad(C\cap B=\varnothing).
\]
The function $\nu_D$ is compatible with transport of events by any Boolean isomorphism.

Under an exact
functor transporting the scalar and letter
actions and scaling length by $c_F\ge0$, it
is scaled by $c_F$.
\end{prop}
\begin{proof}
Fix a finite subalgebra and one atom. On an
equivariant short exact sequence
$0\to D'\to D\to D''\to0$ put $B=T(t)-z_a(t)1$
on the three terms. For fixed $t$ put $k_n(L)=\ell\ker(B_L^n)$
for $L=D',D,D''$. Then
\[
       k_n(D)\le k_n(D')+k_n(D'')\le k_{2n}(D).
\]
The first inequality follows by mapping the
kernel to the last term. For the second,
the preimage in $D$ of $\ker(B_{D''}^n)$
has length $\ell(D')+k_n(D'')$, and its
image by $B_D^{2n}$ is contained in the image
of $B_{D'}^n$ of length $\ell(D')-k_n(D')$.

The same inequalities hold for the infima
defining $d_{a,n}^{\mathfrak b}$, since the
two infima in the middle can be approached
simultaneously by
Lemma~\ref{lem:rankinterpolation} and
rank-nullity. Passage to the limit gives
additivity at every finite stage.

For a nonempty set $J$ of atoms suppose
$z_a(t_0)=z$ for all $a\in J$.
We claim
\begin{equation}\label{eq:colourcollision}
        \ell\ker\big((T(t_0)-z1)^{n|J|}\big)
              \ge\sum_{a\in J}d_{a,n}^{\mathfrak b}(D).
\end{equation}
The factors of the polynomial arrow
\[
                         \prod_{a\in J}(T(t)-z_a(t)1)^n
\]
commute, being polynomials in $T(t)$. When the $z_a(t)$
are distinct, the kernel is the direct sum of
the kernels of the individual factors. Indeed
the relatively prime polynomials $(X-z_a(t))^n$
give scalar polynomials equal to one modulo a
specified factor and zero modulo the others,
by the Euclidean algorithm.

On the product
kernel these give complementary projections
onto the respective kernels. This kernel thus
has length at least the right hand side of
\eqref{eq:colourcollision}. All the differences
of the indicated linear forms are nonzero
polynomials, since the atoms themselves occur
as letters. By Lemma~\ref{lem:rankinterpolation}
one can impose distinctness and obtain rank
at least that at $t_0$ minus any positive error.
This gives~\eqref{eq:colourcollision}.

Take $J$ to be the atoms under $C$, specializing
to $T=P_C$, $z=1$. The kernel of any power of
$P_C-1$ is contained in the image of $P_C$,
because $P_C$ is invertible on that kernel
by a finite geometric sum. Thus the finite
values already satisfy~\eqref{eq:colourrankbound},
also for an empty atom sum. Next, given a
refinement $\mathfrak b'\supset\mathfrak b$,
take $J$ to be all refined atoms under a single
atom $a$ of $\mathfrak b$, and set the coefficients
of the new events to zero; then all refined linear
forms on $J$ equal $z_a$.
Taking the infimum over old coefficients
in~\eqref{eq:colourcollision} and then letting
$n$ grow gives
\[
      d_a^{\mathfrak b}(D)
                       \ge\sum_{a'\subset a} d_{a'}^{\mathfrak b'}(D).
\]
The last infimum of~\eqref{eq:colourcharge}
is therefore a decreasing directed limit.
Any finite number of those infima can be
approached at once by taking a common
refinement. This proves both additivities.

For Boolean operators
$D=\bigoplus_a\operatorname{im}P_a$ and
$T(t)|_{\operatorname{im}P_a}=z_a(t)$. At distinct scalars the kernels in the
definition give precisely these summands, which
they always contain. This proves equality.
Renaming just permutes the tests. An exact
change transports every polynomial arrow
and its kernel, so the infima and increasing
limits all scale as asserted.
\end{proof}

In particular if $D$ has a finite invariant
filtration with Boolean factors we can sum
the actual projection ranks on those factors.
If the relations hold only in the quotient by objects of length zero, apply
the proposition in that quotient. If a larger compatible
scalar field is used, the same infima result.
Indeed start at an approximately minimizing
tuple over the larger field, then replace
each coordinate successively by an element
of $k$. By~\eqref{eq:rankinterpolation} over
the larger field with the other coordinates
held fixed each replacement can be made
with arbitrarily small rank loss since $k$
is infinite.

For a Boolean homomorphism
$\sigma:\mathfrak C\to\mathfrak B$ the same
construction on the family $P_{\sigma C}$
gives at $C$ at least $\nu_D(\sigma C)$.
In fact in a finite test on $\mathfrak C$
the atoms with nonzero image correspond to
the atoms of the image subalgebra. Collecting
the scalar coefficients of all events with
the same image gives every scalar tuple on
that subalgebra, and on the indicated atoms
also gives exactly its linear forms. The
other contributions are nonnegative. Take
infima to obtain the assertion.

\begin{remark}\label{rem:colourcharge}
A simple object for the letters, with no nonzero
Boolean subquotient, can give its whole length to a
single atom. In $k^3$ with matrix units put
\[
             R=E_{12}+E_{23},\qquad S=E_{21}-E_{32}.
\]
Use $1+R,S,-R-S$ on three atoms, extending by
addition. These generate the full matrix algebra.
Indeed $R^2=E_{13}$ and $S^2=-E_{31}$ give by
products the first and third diagonal units up to
sign, hence also the second since the atom sum is
one. Cutting $R$ and $S$ by these units gives all
the neighbouring matrix units. Yet $1+R$ is
invertible and different from one, so cannot be an
idempotent.

On the full algebra of these three atoms
\[
                 T-z_1\,1=(z_1-z_3)R+(z_2-z_3)S .
\]
Every $aR+bS$ has cube zero, since its square has
the form
\[
 \begin{pmatrix}ab&0&a^2\\0&0&0\\-b^2&0&-ab\end{pmatrix}.
\]
The calculation holds in characteristic two as well.
The value on the first atom is therefore three. Refinement shows that this
remains true after taking the infimum over finite subalgebras. For arbitrary
objects we use the additivity, bounds and functoriality of $\nu_D$. We
identify its value with the rank of a projection on Boolean objects and sum
these ranks when a filtration has Boolean successive quotients.
\end{remark}

\subsection{The two cohomological evaluations}\label{sub:generic108-3}

\sectionopening{In this subsection, we pass from
Proposition~\ref{prop:colourcharge} to alternating sums on cohomology and
their absolute bounds.}

For a complex $K$ with bounded finite-length
cohomology carrying the operators on each
group, put
\begin{equation}\label{eq:rankchi}
     q_C(K)=\sum_i(-1)^i \nu_{H^i K}(C),\qquad
     p_C(K)=\sum_i\nu_{H^i K}(C).
\end{equation}
For a triangle $K'\to K\to K''$ with intertwining
cohomology sequence, $q_C(K)=q_C(K')+q_C(K'')$
and $p_C(K)\le p_C(K')+p_C(K'')$. Indeed
split the long sequence into short ones by
taking images. They inherit the endomorphisms
even for unrelated letters. This gives the
alternating sum and the middle term bound
by nonnegativity. A retract by maps commuting
with the operators cannot increase $p_C$.

For any finite disjoint list of events
\begin{equation}\label{eq:rankdisjoint}
          \sum_i |q_{C_i}(K)|\le
          \sum_i p_{C_i}(K)\le \sum_j\ell(H^j K).
\end{equation}
Thus these evaluations descend to the
measure algebra whenever all operators are
indexed by that algebra, or when the values
on null events vanish by~\eqref{eq:colourrankbound}.
We will use~\eqref{eq:rankdisjoint} with a
common complex for all events \emph{before}
estimating terms depending on a separate
auxiliary test.

\section{A simultaneous signed test on the fibre}\label{sec:signedtest}

\sectionopening{In this section, we construct a signed additive function
satisfying~\eqref{eq:fibreprice} with a bound independent of the number of
pairwise disjoint events.}

Allow an auxiliary projective space of fixed dimension $a\ge0$. To each of
finitely many pairwise disjoint events we associate a family of matrices.
In~\eqref{eq:fibreprice} the bound will depend only on the uniform bounds
in~\eqref{eq:testcost} for each event.

\subsection{The marked right module}\label{sub:generic109-1}

\sectionopening{In this subsection, we describe the derived restriction to
$Z$ used to evaluate the functions of Section~\ref{sec:colourcharge} on the
fibre.}

Use
\begin{equation}\label{eq:productgeom}
 \begin{aligned}
      X&=P\times\mathbf P^a,& X_0&=P_0\times\mathbf P^a,&
             h&=(H,1),\\
      \mathcal A&=\mathcal B\boxtimes\mathcal L,&
      \mathcal A_0&=\mathcal B^{(0)}\boxtimes\mathcal L,&
      \mathcal B^{(0)}&=\mathcal B|_{P_0}.
 \end{aligned}
\end{equation}
Here $P$ is projective with very ample $H$,
the parameters come from $P$, and $P_0$ is
their zero fibre as in
Section~\ref{sec:paramheart}. The two algebras
are quasi-coherent with central scalar actions
over the respective structure sheaves.
The superscript $(0)$ keeps all word lengths
if $\mathcal B$ is a word algebra. We assume
the hypotheses for the operation of that
section and $r\ge\dim P+a$.

Let $Z\subset P_0$ be closed, write $D_Z$
for its structure sheaf on $P_0$, and assume
\begin{equation}\label{eq:torZ}
    \mathscr R\longrightarrow D_Z
        \text{ is a finite vector bundle resolution},\qquad
    \operatorname{Tor}^{P_0}_{>0}(D_Z,\mathcal B^{(0)})=0.
\end{equation}
In particular a perfect $D_Z$ admits such a
resolution. Take finite sums of negative
twists successively surjecting onto the sheaf
and its kernels as in Lemma~\ref{lem:sizeX}.
On a finite affine cover a local finite free
resolution gives a common upper bound for
the projective dimension. At that depth the
kernel of the partial resolution is locally
projective.

Indeed compare the two resolutions
one step at a time. For two projectives
surjecting onto the same module the pullback
splits over each, so their kernels agree
after adding the opposite projectives.
Induction gives projectivity at the last
step. A finite projective module is locally
free, by choosing a basis on a residue field,
lifting to local generators and splitting the
surjection locally, whose kernel then vanishes
nearby by finite generation.

For every event $C$ choose a section $E_C$
of $\mathcal B^{(0)}|_Z$. Use the right
$\mathcal B^{(0)}$-module
\[
                   B_Z=D_Z\otimes_{\OO_{P_0}}\mathcal B^{(0)}
\]
with endomorphisms given by \emph{left} multiplication by $E_C$. These
commute with the right module action even when $E_C$ is not central.

For a finite left module $M$ on $P_0$ define
\begin{equation}\label{eq:markedright}
 K_Z(M)=R\Gamma(B_Z\otimes_{\mathcal B^{(0)}}^{\mathbf L}M),
              \qquad Q_C(M)=q_C(K_Z(M)).
\end{equation}
The operators in~\eqref{eq:rankchi} come from
$B_Z$. To see this calculation is legitimate,
resolve the left module by~\eqref{eq:flatcover}
and use the given endomorphisms of the right
term. For the underlying calculation one
can instead use the right resolution
$\mathscr R\otimes\mathcal B^{(0)}$ by
\eqref{eq:torZ}, with the double replacement
of Section~\ref{sec:freeadjunction} comparing
the results. Thus the underlying object is
$R\Gamma(\mathscr R\otimes M)$. This preserves
the null comparisons by the finite resolution,
and has finite total cohomology length by
\eqref{eq:bundlesize}. The operators descend
by naturality on the first calculation.

For a finite module $V$ on $X_0$ and a right
$\mathcal L$-module $S$ on $\mathbf P^a$ put
\[
       K_S(V)=R\Gamma\big((B_Z\boxtimes S)
                     \otimes_{\mathcal A_0}^{\mathbf L}V\big).
\]
First take $S=\mathcal L(m)$ and write
$P_{C,m}(V)=p_C(K_{\mathcal L(m)}(V))$.
As above, after forgetting the operators
the calculation uses $\mathscr R\boxtimes\OO(m)$
tensored with $V$ over the structure sheaf.
For disjoint $C_i$, apply
\eqref{eq:rankdisjoint} to this one complex
before using the bundle estimates. This gives
\begin{equation}\label{eq:markeddisjoint}
     \sum_i P_{C_i,m}(V)\le d_m\|V\|,\qquad
      d_m=\sum_j d\big(\mathscr R^j\boxtimes\OO(m)\big),
\end{equation}
using the constants for $X_0$, with $r$
unchanged.

\subsection{The auxiliary matrices}\label{sub:generic109-2}

\sectionopening{In this subsection, we construct a resolution of the
auxiliary right module and bound the number of terms needed in
Theorem~\ref{th:signedtest}.}

On $\mathbf P^a$ use coordinates $z_0,\ldots,z_a$.
A test $\rho$ of width $d_\rho$, degree $c_\rho$
and shift $t_\rho$, all nonnegative integers,
consists of right module maps
\[
       M_i:G_0(-c_\rho)\longrightarrow G_0,\qquad
       G_0=\mathcal L(t_\rho)^{d_\rho},\qquad
       M_i M_j=z_i^{c_\rho}M_j \quad(0\le i,j\le a).
\]
Appropriate shifts on the second maps in
products are understood. These are matrices
acting from the left on columns in the free
right module with its indicated twist.
Let $S_\rho$ be the sum of their images.
On the standard open $z_i\ne0$ it is the image of
the idempotent $z_i^{-c_\rho}M_i$. Indeed
this idempotent fixes each image $M_jG_0(-c_\rho)$.
Thus $S_\rho$ is locally a finite projective
right module, and is described equally by
the simultaneous equations $M_i y=z_i^{c_\rho}y$.

\begin{lemma}\label{lem:testresolution}
There is a resolution of $S_\rho$, split on each standard open $z_i\ne0$, with terms
\begin{equation}\label{eq:testresolution}
     G_l=\mathcal L(t_\rho-lc_\rho)^{d_\rho(a+1)^l},
                         \qquad l\ge1 ,
\end{equation}
ending in $G_1\to S_\rho$. The complex
$G_{a+1}\to\cdots\to G_1$ in degrees $-a$
through zero has $S_\rho$ as a retract
in the derived category of right modules.
The retraction gives a retraction after
taking $K_{(-)}(V)$, intertwining all the
operators from $B_Z$.
\end{lemma}
\begin{proof}
Put $c=c_\rho$, let $u:S_\rho\to G_0$ be
the inclusion and use the $M_i$ for the
surjection $v:G_1=\bigoplus_i G_0(-c)\to S_\rho$.

With $\iota_i$ the $i$th inclusion into
$G_1$, on $z_i\ne0$ the map
$y\mapsto\iota_i(z_i^{-c}u y)$ splits $v$.
The maps
\[
         z_i^c1-\iota_i(uv)(-c):G_1(-c)\longrightarrow G_1
\]
have image in $\ker v$, since $M_i$ on
$S_\rho$ acts as $z_i^c$. On the shifted
kernel they act as $z_i^c$. Thus they satisfy
the same product rule, and their images
sum to the whole kernel by testing on the standard opens.
Applying this argument recursively proves
\eqref{eq:testresolution}.

Use the \v{C}ech lifting in the proof of
Lemma~\ref{lem:sizeX} with the $a+1$ standard opens,
lifting from $S_\rho$ by right module maps
on the intersections. Indeed the initial
splittings have just been given and every
subsequent kernel is a direct summand on each standard open,
so every required lifting exists. After the
$a$th step there are no more intersections
in the alternating complex.

For the final
claim take the exterior product with $B_Z$.
On product charts it is a tensor over $k$
and is exact. The retraction still commutes
with the left multiplications on $B_Z$. Now
use a flat replacement of the left module
and take derived sections. Tensor products
preserve the indicated quasi-isomorphisms
by the flatness calculation in
Section~\ref{sec:freeadjunction}. These
operations therefore give the claimed
equivariant retraction.
\end{proof}

It follows that $K_{S_\rho}$ preserves null
comparisons and has bounded finite-length
cohomology on finite modules, by the same
facts for $K_{\mathcal L(m)}$, finite cones
and the natural retraction. Put
$Q_C(\rho;V)=q_C(K_{S_\rho}(V))$. The unsigned
estimate of Section~\ref{sec:colourcharge}
applied to the retraction and to the filtration
by the terms of the complex gives
\begin{equation}\label{eq:markedindividual}
        |Q_C(\rho;V)|\le
        d_\rho\sum_{l=1}^{a+1}(a+1)^l
                          P_{C,t_\rho-lc_\rho}(V).
\end{equation}

\subsection{The estimate for disjoint events}\label{sub:generic109-3}

\sectionopening{In this subsection, we combine the estimates for disjoint
events using the resolution of Lemma~\ref{lem:testresolution}.}

Fix an integer $D\ge1$. For each event of
a finite disjoint list $C_i$ prescribe a
finite real linear combination of auxiliary
tests $w_i=\sum_\rho w_i(\rho)\rho$ with
\begin{equation}\label{eq:testcost}
        0\le c_\rho,t_\rho\le D,\qquad
              \sum_\rho|w_i(\rho)|d_\rho\le D
                   \quad\text{for each }i.
\end{equation}

\begin{theorem}\label{th:signedtest}
The function
\begin{equation}\label{eq:signedfibre}
              \alpha_0(V)=
                 \sum_{i,\rho}w_i(\rho)Q_{C_i}(\rho;V)
\end{equation}
is triangle-additive on the finite fibre
category and satisfies~\eqref{eq:fibreprice}
with
\begin{equation}\label{eq:uniformtest}
     D_*=\max\left\{1,\,
        D \sum_{l=1}^{a+1}(a+1)^l
                   \sum_{m=-(a+1)D}^D d_m\right\}.
\end{equation}
Consequently Theorem~\ref{th:abop} and
Proposition~\ref{prop:testprefix} apply with
the same $Z_j$ and length bounds for all
such lists, coefficients and matrix entries,
at any chosen scale $\lambda\ge0$.
\end{theorem}
\begin{proof}
Additivity follows by~\eqref{eq:rankchi}.

For fixed $i,l$ group the terms in the sum
of absolute bounds~\eqref{eq:markedindividual}
according to $m=t_\rho-lc_\rho$. The coefficient
of $P_{C_i,m}$ is at most $D(a+1)^l$ for
each group by~\eqref{eq:testcost}. All these
$m$ are in the interval of~\eqref{eq:uniformtest}.
Now sum in $i$ using~\eqref{eq:markeddisjoint}
for each fixed $m$. The claimed bound follows.
The last assertion is the construction of
Sections~\ref{sec:positiveoperation}
and~\ref{sec:testgraded}.
\end{proof}

The functor may depend on the list and the
target category. The upper bound uses no
restriction on the individual widths apart
from~\eqref{eq:testcost}, nor on the number
of events. Without the auxiliary factor we may apply a bounded linear
functional to the signed finitely additive function $C\mapsto Q_C(M)$. The
resulting bound is the operator norm for total variation multiplied by the
sum of the bounds in~\eqref{eq:bundlesize} for the terms of $\mathscr R$ on
$P_0$.

\section{The signed term on exterior products}\label{sec:readproduct}

\sectionopening{In this section, we evaluate the signed term of
Theorem~\ref{th:signedtest} on exterior products by separating the two
factors in cohomology.}

Keep the notation of Section~\ref{sec:signedtest}.
Let $N$ be a quasi-coherent left $\mathcal L$-module with
ordinary vector space coefficients, with
\begin{equation}\label{eq:auxtail}
              N_j=H^0(\mathbf P^a,N(j))
                    \text{ finite dimensional},\qquad
        H^{>0}(\mathbf P^a,N(j))=0
                    \qquad (j\ge0).
\end{equation}
For an auxiliary test $\rho$ define its value
\[
           e_N(\rho)=
                  \chi(\mathbf P^a,S_\rho\otimes_{\mathcal L}N).
\]
Since $S_\rho$ is locally projective, the higher Tor sheaves vanish.
Extend $e_N$ linearly to real combinations of tests.

\begin{lemma}\label{lem:extrapolaux}
Set
\[
  m_0=\max(1,aD),\qquad b'=\max(b,(a+1)m_0+2D).
\] For every test in
\eqref{eq:testcost} the cohomology defining
$e_N$ is finite and, writing $t=t_\rho$,
$c=c_\rho$ and $d=d_\rho$,
\begin{equation}\label{eq:extrapolaux}
 \begin{aligned}
   e_N(\rho)&=
     \sum_{j=1}^{a+1}(-1)^{j-1}\binom{a+1}{j}
                                      \dim_k W_\rho(jm_0),\\
   W_\rho(l)&=
    \ker\left(
          N_{l+t}^{\,d}
             \xrightarrow{(M_i-z_i^c1)_i}
          \bigoplus_{i=0}^a N_{l+t+c}^{\,d}\right).
 \end{aligned}
\end{equation}
In particular
\begin{equation}\label{eq:extrapolauxbound}
       |e_N(w_i)|\le
             (2^{a+1}-1)D\sum_{j=0}^{b'}\dim_k N_j.
\end{equation}
\end{lemma}
\begin{proof}
The sheaf $Y=S_\rho\otimes_{\mathcal L}N$
is locally a direct summand of $N(t)^d$
and is the simultaneous solution sheaf of
the displayed equations at $l=0$. This
follows by tensoring the splitting on each standard open
and using the product rule. Taking sections
after twisting by $l\ge0$ gives $W_\rho(l)$.

At $l\ge ac$ the first $a$ free terms of
\eqref{eq:testresolution} tensored with $N$
and twisted by $l$ are acyclic in positive
degrees by~\eqref{eq:auxtail}, each having
nonnegative auxiliary twist. All exact sequences
in that resolution survive tensoring by local
splitting. For $j>0$, dimension shifting takes
$H^j(Y(l))$ to the cohomology in degree $j+a$
of the last kernel. This is zero on the cover
by $a+1$ standard affine charts. For $a=0$ the same
vanishing holds directly on the single chart.

The Koszul complex for the sections $z_i^{m_0}$
starting with $Y$ is locally contractible.
Its other terms are sums of $Y(jm_0)$,
$1\le j\le a+1$, which have just been shown
to have finite cohomology in degree zero
only. This proves finiteness for $Y$ and the
first formula by Euler additivity; any higher
power gives the same value. Since
$\dim_k W_\rho(l)\le d\dim_k N_{l+t}$, summing first in the tests of one event using
\eqref{eq:testcost}, then in the binomial
coefficients gives~\eqref{eq:extrapolauxbound}.
The allowance $2D$ in $b'$ includes the target
degrees of the equations as well as the source
degrees. For the bound by dimensions alone
$D$ in its place suffices.
\end{proof}

\begin{prop}\label{prop:readproduct}
For finite $M$ on $P_0$ the product $M\boxtimes N$
is finite on $X_0$, and
\begin{equation}\label{eq:readproduct}
   \begin{aligned}
       Q_C(\rho;M\boxtimes N)&=e_N(\rho) Q_C(M),\\
       \alpha_0(M\boxtimes N)
                            &=\sum_i e_N(w_i) Q_{C_i}(M).
   \end{aligned}
\end{equation}
Suppose in addition that $H^i(M(jH))=0$ for $i\ne0$ and
$0\le j\le b$, and put $M_j=H^0(M(jH))$.
Then
\begin{equation}\label{eq:readkilled}
 \ell\big(\Psi I(M\boxtimes N)\big)=
   \lambda\left(
       \sum_{j=0}^r Z_j\ell(M_j)\dim N_j
          +\sum_i e_N(w_i) Q_{C_i}(M)
              \right).
\end{equation}
\end{prop}
\begin{proof}
Use the two finite affine covers and take
their successive \v{C}ech resolutions. The
product calculation on every intersection
is the tensor over $k$ of the two calculations,
as can be checked by exterior products on
affines. The resolutions compute sections
by the local contractions and affineness of
all the final intersections.

The second
complex is over $k$, so it is the sum
of its cohomology
and a contractible complex: take
complements to the boundaries in
the cycles and to the cycles in each
term; the latter map isomorphically
onto the next boundaries. Applying this
to $N(j)$ and~\eqref{eq:auxtail} gives
\[
     R\Gamma\big((M\boxtimes N)(jh)\big)
                   \simeq R\Gamma(M(jH))\otimes_k N_j
                              \qquad(j\ge0).
\]
In ordinary local degrees the product with
$N$ is exact over the field and preserves
null objects by closure under direct sums on product charts.
This proves boundedness in those degrees,
and hence finiteness by~\eqref{eq:sizeX}.

For $K_{S_\rho}$ use the exterior product
of flat resolutions of $M,N$. It resolves
their product by exactness over $k$, with
flat terms since extension to each product
affine and tensoring by the two flat modules
over the respective factors are exact in
succession. On the second factor one can
remove the left resolution after tensoring
by the locally projective $S_\rho$. We get
an equivariant identification with
\[
             K_Z(M)\otimes_k R\Gamma(\mathbf P^a,
                                  S_\rho\otimes_{\mathcal L}N).
\]
Split the second complex over $k$ as before
(finite by Lemma~\ref{lem:extrapolaux}).
The operators act on the first
factor, so~\eqref{eq:rankchi} gives exactly
the first identity of~\eqref{eq:readproduct}.
The others follow by substitution into
\eqref{eq:signedfibre} and~\eqref{eq:sectionoperation},
using Theorem~\ref{th:fibrelift} for the
object annihilated by the parameters.
\end{proof}

In particular, when the systems of
nonnegative sections of both factors
are supplied with regularity and the indicated
actions, one can form their diagonal tensor
system. At each degree a tensor with a
finite-dimensional $k$-space is just a finite
copower in the coefficient category, with
maps given by scalar matrices. On localizing,
the equal powers of the two chosen coordinates are
cofinal, so this system has the product
sheaf just used. The section calculation
proves regularity of the diagonal by
Lemma~\ref{lem:sectionregular}. This reasoning
persists under an exact change on the first
graded system, since all the original
regularity tests are finite complexes in
each degree.

\section{Compact calculations after a change of coefficients}\label{sec:compactchange}\label{part:generic17}

\sectionopening{In this section, we show that the cohomology calculations of
Section~\ref{sec:readproduct} are compatible with the passage from projective
modules to abelian coefficients.}

We apply the preceding construction to the
word algebra of Section~\ref{sec:wordalgebra}.
The first family is initially a sheaf of right modules over a regular ring.
Its sections in sufficiently high degrees are finite projectives, although
its sections on an affine open need not have finite length. We apply the
change of coefficients to these high degrees before using the length functor.

\subsection{Extension on the represented objects}\label{sub:generic111-1}

\sectionopening{In this subsection, we extend the change of coefficients
in~\eqref{eq:compactchange} from finite projective modules to quasi-coherent
sheaves.}

Write $R_1=\mathscr Q^+$ and let
\begin{equation}\label{eq:compactchange}
           F:\mathcal P(R_1)\longrightarrow\mathscr D,\qquad
            \ell(FD)=c_F\ell(D),\quad c_F\ge0 ,
\end{equation}
be an additive change of coefficients,
transporting the external $k$-action. Take
the target category with this internal
action if necessary. In particular $F$
could be the restriction of an exact change
on objects with an additional nilpotent
endomorphism, along the embedding giving
that endomorphism the value zero. In this
section we only need~\eqref{eq:compactchange}
on the indicated finite projectives.

Let $J$ be the composite of $F$ with the
constant-sequence representables, landing
in the functor category $\mathscr M$ of
Section~\ref{sec:lcompletion} before the
quotient by null objects; $J$ is additive and $k$-linear.
The functor $Y=J(R_1)$ has a left $R_1$-action
by the images of left multiplications on
the right regular module.

\begin{lemma}\label{lem:compactchange}
There is an exact extension
\[
              \widehat J(L)=L\otimes_{R_1}Y
\]
on all right $R_1$-modules, agreeing with
$J$ on finite projectives. On quasi-coherent sheaves of
such modules with a commuting left action
of a quasi-coherent algebra this extension
is exact and commutes with taking ordinary
cohomology, homogeneous localization and
the left action, including its restriction
to closed subschemes. On an ordinary finite
projective cohomology group the resulting
length in the quotient by null objects is $c_F$
times its original length. The same holds
for ranks of maps between such groups.
\end{lemma}
\begin{proof}
For $L$ finite projective send $l\otimes y$
to $J(r\mapsto lr)y$. These natural arrows
give the required isomorphism on finite
free modules by additivity and thus on
summands by the splitting maps.

Every
finitely generated right submodule of $R_1^n$
is a summand (see \cite{Goo79}). Indeed,
a principal right ideal $aR_1$ equals
$abR_1$ for an idempotent $ab$ with $aba=a$.
Starting with a summand $eR_1$ the next
generator $x$ adds the summand generated by
$(1-e)x$ inside $(1-e)R_1$. Its idempotent
projection restricts to this complement,
so induction proves the assertion on right
ideals.

Projecting a finitely generated
submodule to the first coordinate now gives
a summand there. Split the surjection onto it
and subtract the remaining coordinates of
the splitting by a shear on the free module,
using the first-coordinate projection onto
that summand. The resulting kernel in
the last $n-1$ coordinates is finitely
generated as a summand of the original
submodule. Induction on $n$ proves the claim.

For a left $R_1$-module $Y'$ and right
modules $L'\subset L$, suppose a finite
sum from $L'\otimes_{R_1}Y'$ maps to zero
in $L\otimes_{R_1}Y'$. Lift the entries in
$L'$ to a free cover of $L$. By right
exactness the lifted tensor equals a finite
sum with first entries in the kernel of the
free cover. The lifts and these kernel entries
span a summand of a finite coordinate
submodule by what we just proved. Thus
the equality holds already in its tensor
product by retraction. Its map to $L$
lands in $L'$, so mapping there proves
the original sum zero. This gives exactness
for $Y'$ arbitrary, in particular for each
value of $Y$ before passage to the quotient by null objects.

Tensor commutes with sums and cokernels,
hence with filtered colimits. On an affine open
apply the tensor to the section module; this
commutes with localization, so these modules
glue, and the same construction works for
homogeneous localization. The commuting
left action is carried by the same maps,
and tensoring with scalar sheaves commutes
with the construction by associativity on
affines, in particular for the
quotient by an ideal. On intersections the
calculations give the same finite \v{C}ech
complex after applying $\widehat J$ termwise.
Thus exactness gives the ordinary cohomology
assertion. Finally an image of a map between
finite projectives is finite projective by
the summand property. Apply
\eqref{eq:compactchange} and the length of
representables on constant sequences.
\end{proof}

Thus a changed system obtained by applying
$F$ to high homogeneous sections with all
their arrows, and using the representables,
gives precisely the sheaf of
Lemma~\ref{lem:compactchange}, whenever those
sections and arrows present the original
sheaf. In fact passage to high degrees
leaves the localization unchanged by
cofinality, and on those degrees the tensor
gives $J$ itself. This assertion is also
valid on a compact quotient for the action
of the letters.

On each standard open lift a local
section to the algebra, represent it on a
smaller principal open by a homogeneous
fraction and apply the same action. Two
lifts differ by the ideal times the algebra,
which acts by zero on the compact tensor.
Thus we use the full arrow comparison. An
equality of lengths alone would not determine
which operators appear in a test.

\subsection{The data on the first incidence}\label{sub:generic111-2}

\sectionopening{In this subsection, we verify the hypotheses of
Section~\ref{sec:signedtest} for the two word algebras on the first incidence
variety.}

Take $P,H,P_0,Z=Z_*$ from
Sections~\ref{sec:incidencerow} and~\ref{sec:frobframe}.
Use either the algebra $\mathcal B$ of
\eqref{eq:wordarrays} or its enlargement
\eqref{eq:widewords}. In the second case
transport the compact letters by the inclusion
of the first algebra before restricting.
For the marked letters take
\[
                       E_C=E_{\eta_z,C},\qquad
                    \eta_z=\epsilon(z),\quad z=z_* ,
\]
as in~\eqref{eq:wordcolour} and
\eqref{eq:preferredsheet}. This is a family
indexed by the measure algebra of events since the operators vanish on null
sets and are additive on disjoint events. It belongs to the
restriction to $Z_*$ of $\mathcal B^{(0)}$
by transitivity of ordinary restriction.

Both choices of algebra satisfy the following.
\begin{enumerate}
\item The Koszul resolution on the parameters
is exact for $\mathcal B$, and
$H^{>0}(P,\mathcal B(n))=0$ for $n\ge1$.
Indeed by~\eqref{eq:wordsheaf} these assertions
hold on each word length by
Corollary~\ref{cor:ambientfamily} and
\eqref{eq:highfam}. Both assertions pass to
direct sums and to the filtered colimit for
fixed denominators as in
Section~\ref{sec:wordalgebra}. In particular
with any auxiliary $\mathcal L$ such that
$H^{>0}(\mathbf P^a,\mathcal L(n))=0$ for
$n\ge t_{\mathcal L}$,
\eqref{eq:productgeom} has the required
resolution and satisfies~\eqref{eq:algvan}
for $t_0=\max(1,t_{\mathcal L})$, by the
product calculation over $k$.
\item We have~\eqref{eq:torZ}. Indeed by
Lemma~\ref{lem:parametersrow} the structure
sheaf of $Z_*$ is perfect on $P_0$. The
algebra is flat over $\OO_P$ near $Y_P$
by Section~\ref{sec:wordalgebra}, hence
$\mathcal B^{(0)}$ is flat over $\OO_{P_0}$
near $Z_*$. Elsewhere $D_Z$ vanishes.
\item On an ordinary compact coefficient
$U$ supported on $Y_P$, with a choice $\eta$
of sheet on its support, the sheaf
\[
   M_{\eta,A}(W,U)=
      \operatorname{im}\big(\Pi_{\eta,A}\text{ on }
                                    \mathcal I(W)\otimes U\big)
\]
is a left module over the chosen algebra
and a right $R_1$-module. This follows
from Theorem~\ref{th:firstcolour} and, for
the enlargement, the last conjugation in
Section~\ref{sec:wordalgebra}. On a compact
quotient use the internal sections modulo the
actual Frobenius ideals of~\eqref{eq:compactwords}.
The product with a longer word is the original
action with the extra factor $(c')^j$ on a
word of length $j$ in the conjugated numerator.
The external scalar $z'$ acts as $(z')^{q_e}$
internally at index $e$, so every internal
scalar $w$ uses $\iota_{\rm ext}(w^{1/q_e})$
on the coefficient factor by
\eqref{eq:internalscalar}. The division by a
fixed nonzero internal form is by
\eqref{eq:internaliso}, which is a sheaf
isomorphism in the divided family. All these
actions and isomorphisms pass to
$\widehat J$ by Lemma~\ref{lem:compactchange}.
\end{enumerate}

If $U$ is on $P_0$, view it also on $P$ by
closed direct image. The module just defined
is then on $P_0$ with the restricted algebra
action. Its changed version, denoted by
$M_{\eta,A}^F(W,U)$, is finite in the sense
of~\eqref{eq:sizeX} for $P_0$: every
ordinary twisted cohomology group of the
original tensor is in finite projectives by
Theorem~\ref{th:compactcoh}, and the image is
a direct summand. Affine calculation identifies
the groups with those of the closed direct
image. The same holds on $P$ for
the original compact tensors there. Thus for
every external line $N$,
\begin{equation}\label{eq:compactchangedvalue}
   \chi_L\big(R\Gamma(M_{\eta,A}^F(W,U)\otimes N)\big)
                =c_F\ell(W)\mu(A)h(U,N)
\end{equation}
by~\eqref{eq:projectoreuler}, with $h$ as in~\eqref{eq:hplus} on $P$,
also when $U$ lives on $P_0$.

\section{Two colour tests on a specialized layer}\label{sec:specialcolour}

\sectionopening{In this section, we compare the derived restriction and the
specialized coefficient on the first incidence variety of
Section~\ref{sec:compactchange} and compute the intersection of the two
events.}

We distinguish the derived restriction of an ambient object from a successive
quotient of a family already specialized to the parameter fibre. In both
cases we use the intrinsic Tor operation on $P_0$. This distinction
determines the signs in the comparison.

Let $\xi$ be an anchor of $Y_P$, let $C_\xi$
be its closed support with a fixed scheme
structure, and choose $\eta_\xi$ compatibly over this support. At $Z=Z_*$ take
$\eta_z=\epsilon(z)$ as above. For a nonempty
intersection put
\[
             \gamma=\eta_z\epsilon(z)^{-1}
                               \epsilon(\xi)\eta_\xi^{-1}
\]
as in~\eqref{eq:readratio}. We use a separate
letter $\xi$ here to avoid conflict with
the dimension $a$ in~\eqref{eq:productgeom}.
Write $S=P_0$. For $R=P$ or $S$ and a
coherent $U'$ on $C_\xi\times_P R$, let
\begin{equation}\label{eq:intrinsicmark}
     b_R^![U']=\sum_{l\ge0}(-1)^l
               [\mathcal T\!or_l^R(\OO_Z,U')]
                     \quad\text{in }G_0(C_\xi\times_P Z).
\end{equation}

Here $G_0$ uses short exact sequences of
coherent sheaves. The Tor sheaves are killed
by both ideals (resolve
either argument) and vanish for $l\gg0$ by
Lemma~\ref{lem:parametersrow}, so $b_R^!$
is additive. Also write
\[
     i^![U]=\sum_{j\ge0}(-1)^j
                [\mathcal T\!or_j^P(\OO_S,U)]
                        \quad\text{in }G_0(C_\xi\times_P S)
\]
for coherent $U$ on $C_\xi$. Use~\eqref{eq:hplus}
on all these classes by closed pushforward
to $P$, retaining the normalization $r_e^{-1}$
of that formula.

\begin{prop}\label{prop:specialcolour}
For events $A,C$, a coherent $U'$ on
$C_\xi\times_P S$ and an external line $N$
on $P$, the calculation~\eqref{eq:markedright}
on $S$ gives
\begin{equation}\label{eq:specialcolour}
 Q_C\big(M_{\eta_\xi,A}^F(W,U')\otimes N\big)
     = c_F\ell(W)\mu(C\cap\gamma A)\,
                                   h(b_S^![U'],N).
\end{equation}
Use zero for disjoint support. Moreover
\begin{equation}\label{eq:marktransitive}
                  b_S^! i^!=b_P^!.
\end{equation}

In particular if $[U']=i^![U]$, the right
side of~\eqref{eq:specialcolour} uses the
ambient scalar class $b_P^![U]$, exactly
as in~\eqref{eq:measureintersection}. The
same evaluation results from the total derived
restriction to $S$ of the original projected
module with $U$ on $P$.
\end{prop}
\begin{proof}
First form the tensor in~\eqref{eq:markedright}
before derived sections. Its sheaf cohomology
in degree $-l$ is the $l$th Tor sheaf, computed by the scalar
resolution in~\eqref{eq:torZ}. On the full unprojected
object it is
\[
        \widehat J\left(\mathcal I(W)\otimes
                \mathcal T\!or_l^S(\OO_Z,U')\otimes N\right).
\]

Indeed $\mathcal I(W)|_S$ is flat over $S$
near this intersection by base change in
Proposition~\ref{prop:famflat}. The calculation
then commutes with the exact extension of
Lemma~\ref{lem:compactchange}. Off $Z$ the
scalar resolution splits locally. These
computations identify the cohomology as a
sheaf on the intersection itself.

We verify the two actions in
this comparison. Near a point of the
intersection lift $E_C$ to $\mathcal B^{(0)}$
and multiply the free right factors of
$\mathscr R\otimes\mathcal B^{(0)}$ from the
left. This lifts the right-module map and
commutes with the scalar differentials. It
gives the operator on the homology of the
tensor by comparison with a double replacement.

After tensoring it acts on the first module,
and on the displayed cohomology the ambiguity
vanishes since the ideal of $Z$ acts by zero. Likewise on
the scalar complex tensored with the full
object, we compute the projection onto the source summand using a local
representative of $E_{\eta_\xi,A}$. Two such representatives act identically
on homology because the ideal of $C_\xi$ acts by zero there. The sheaf
identifications agree on overlaps for exactly
these reasons. They use the sum of the two
ideals, including the equality of Frobenius
ideals on the intersection in
Section~\ref{sec:wordalgebra}.

On the intersection the source operator becomes
$E_{\eta_z,\gamma A}$ by~\eqref{eq:wordshift}.
Both act in the Boolean family of
Theorem~\ref{th:firstcolour}. The action at $Z$ restricted to the image of
the source projection is Boolean, and the image of its $C$-projection is the
image of the joint projection for $C\cap\gamma A$.

Take ordinary truncations of the tensor
before derived sections. The resulting
triangles intertwine every letter by
functoriality. Their terms have finite
cohomology lengths after taking sections, by
the calculation of the Tor sheaves and
induction along this finite filtration.
Here the tensor can be truncated to a finite
interval before passage to the quotient by null objects
by the finite scalar resolution. By
\eqref{eq:rankchi} its value is the sum of
the evaluations on these sheaves with signs
$(-1)^l$. On each such sheaf the Boolean
calculation applies on every cohomology
group. Proposition~\ref{prop:colourcharge}
and~\eqref{eq:compactchangedvalue} therefore
give~\eqref{eq:specialcolour}. This step
requires neither a splitting of the tensor
complex nor Boolean identities on an arbitrary
extension of its cohomology objects.

For~\eqref{eq:marktransitive} take a
bounded-above resolution of $U$ on $P$
by finite sums of negative twists. Restrict
it termwise to $S$ and tensor with
$\mathscr R$ there. Computing in the latter
direction first gives the resolution of $U$
tensored directly with $\OO_Z$. Computing in
the other direction first gives on the
second page
\[
      \mathcal T\!or_l^S
                   (\OO_Z,\mathcal T\!or_j^P(\OO_S,U)).
\]
The first filtration is finite in each
total degree and this page is supported in
a finite rectangle. From this page on all
terms, differentials and the final filtration
of the abutment are over $C_\xi\times_P Z$,
since its ideal kills the displayed terms
and the abutment and all arrows are scalar
linear. Passing to alternating classes on
each page preserves the sum by exactness
on cycles and boundaries. This proves
\eqref{eq:marktransitive} on the indicated
support.

For the final assertion there is also a direct
equivariant identification. Write
$B_Z^P=\OO_Z\otimes_P\mathcal B$. For the
ambient datum $M=M_{\eta_\xi,A}^F(W,U)\otimes N$
one has, after closed direct image,
\begin{equation}\label{eq:markassociation}
   B_Z\otimes_{\mathcal B^{(0)}}^{\mathbf L}
          (\mathcal B^{(0)}\otimes_{\mathcal B}^{\mathbf L} M)
                  \simeq B_Z^P\otimes_{\mathcal B}^{\mathbf L} M .
\end{equation}
Use one left flat resolution of $M$ by
\eqref{eq:flatcover}. Extending the free terms
to $\mathcal B^{(0)}$ gives flat terms there,
so the formula is termwise associativity
with exactly the same module multiplications.

The restricted object is finite by the
Koszul resolution of the algebra, the compact
cohomology calculation for $M$ and its twists,
and equality of sizes after closed direct image.
On the right the preceding Tor and truncation
argument over $P$ gives
\eqref{eq:measureintersection} scaled by $c_F$,
as required.
\end{proof}

It matters here whether the initial module
is on $P$ or already on $S$. For a module
$U'$ on $S$, resolving $\OO_S$ over $P$
and applying it to $U'$ gives zero
differentials and terms $U'(-jT)^{\binom{s}{j}}$.
Since $u_0$ trivializes $T$ on $S$, their
alternating class is zero for $s>0$.
Thus a second application of the ambient Tor operation to a specialized
module can give zero even when its intrinsic class is nonzero.

\section{Integral models for a moving parameter}\label{sec:integralarc}\label{sub:generic113-1}

\sectionopening{In this section, we construct flat models over the power
series ring whose special fibres give the classes required by
Proposition~\ref{prop:specialcolour}.}

Let $\Lambda=k[[x]]$ and $K_1=k((x))$. We
use $x$ in place of the Laurent variable $z$
of Section~\ref{sec:stepmeasures}. Put
$\Lambda_m=\Lambda/(x^m)$ for $m\ge1$.
Choose $\alpha_1,\ldots,\alpha_s\in x\Lambda$
algebraically independent over $k$. In
particular one may use~\eqref{eq:orderedarc}.
We will require bounds valid before selecting
these entries. Use the closed scheme in
$P_\Lambda$ given by
\begin{equation}\label{eq:movingparameter}
                    u_i-\alpha_i u_0=0
                               \qquad (1\le i\le s).
\end{equation}
It lies entirely on the leading chart since
the $u_i$ generate $T$.

For a coherent $U$
on $P$ denote restriction of $U_\Lambda$
to this scheme by $G_\alpha(U)$, viewed also
as a sheaf on $P_\Lambda$. Put
\[
      D_\alpha(U)=G_\alpha(U)/G_\alpha(U)[x^\infty],
             \qquad U_{\alpha,m}=D_\alpha(U)/x^m D_\alpha(U).
\]
Here $G[x^\infty]=\bigcup_n\ker(x^n:G\to G)$. The schemes
are noetherian, so the torsion subsheaf is
coherent and annihilated by a fixed power for
each such $U,\alpha$. We view $U_{\alpha,m}$
also as a coherent sheaf on $P$ with
$\Lambda_m$-action by the finite projection.
All annihilators of $U$ on $P$ are retained.
The construction is functorial because maps
preserve torsion. We do not assume that
removal of torsion preserves short exact
sequences.

\begin{lemma}\label{lem:movingclass}
The model $D_\alpha(U)$ is flat over $\Lambda$,
with successive $x$-layers of $U_{\alpha,m}$
identified with $U_{\alpha,1}$ by multiplication
by powers of $x$. For $U=\OO_P$ the original
cut is already flat. For $U$ on $C_\xi$
as in Section~\ref{sec:specialcolour} one has
\begin{equation}\label{eq:movingclass}
    [U_{\alpha,1}]=i^![U],\qquad
        b_S^![U_{\alpha,1}]=b_P^![U].
\end{equation}
The two equalities are on $C_\xi\times_P S$
and $C_\xi\times_P Z$ respectively.
\end{lemma}
\begin{proof}
A torsion-free $\Lambda$-module is flat, being
the directed union of its finitely generated
submodules, which are free: lift
a basis modulo $x$ of such a submodule.
The lifts generate, since a finite module $M'$ with $M'=xM'$
is zero \cite[Lemma 20.1(2), tag 00DV, p.~40]{CA}, as its finite generating
column is annihilated by a matrix $1-xB$ with
invertible determinant. Any nonzero relation
on the lifts can be divided through by a
maximal common power of $x$ by torsion-freeness,
contradicting independence modulo $x$. This
proves flatness, and cancellation also gives
the layer statement.

On the leading chart the ambient cut has
equation
\[
                      S_0+\sum_{i=1}^s \alpha_i S_i=0
\]
on $(Q_1)_\Lambda$ using~\eqref{eq:incidencerow}.
On a trivializing affine chart the equation
is regular modulo $x$ since $S_0$ is nonzero
on the integral $Q_1$. If $x f$ is a multiple
of the equation, the multiplier is
divisible by $x$ by reduction; cancelling $x$ in
the ambient scalar ring gives the
torsion-freeness of the cut.

Use the Koszul complex of~\eqref{eq:movingparameter}
on $U_\Lambda$ in homological degrees
$0,\ldots,s$. Its higher homology sheaves are annihilated
by powers of $x$: replace the
$\alpha_i$ first by indeterminates $t_i$.
On $u_0\ne0$ each equation eliminates one
variable in the polynomial extension of
the coefficient module. Multiplication by
$t_i-u_i/u_0$ is injective by the leading
coefficient, and substitution identifies the
quotient with the extension in the remaining
variables. This proves Koszul exactness in
positive degree on that chart. Elsewhere off
the common zero set the complex contracts
locally. Localizing to $k(t_1,\ldots,t_s)$
and then extending by $t_i\mapsto\alpha_i$
to $K_1$ proves the desired vanishing on
inverting $x$. Use coherence on a finite cover
for the assertion about powers.

Let $G_j$ be these integral homology sheaves
including $G_0=G_\alpha(U)$. Multiplication
by $x$ on the complex is termwise injective
and the reduced complex computes
$\mathcal T\!or_j^P(\OO_S,U)$ by
Lemma~\ref{lem:parametersrow}. The long exact
sequence gives, with $G_{-1}=0$,
\[
  0\longrightarrow G_j/xG_j
     \longrightarrow\mathcal T\!or_j^P(\OO_S,U)
     \longrightarrow G_{j-1}[x]\longrightarrow 0.
\]
Here $G[x]=\ker(x:G\to G)$. All terms are over $C_\xi\times_P S$.
Indeed the ideal of $C_\xi$ acts by zero on
the original terms, and multiplication by
each defining parameter of the cut is locally
homotopic to zero on the Koszul complex by
exterior multiplication.

On coherent modules on the moving cut over
$C_\xi$ the difference
\[
                  [G/xG]-[G[x]]
\]
is additive by the kernel and cokernel
sequence for multiplication by $x$. It
vanishes on modules annihilated by $x$ and hence, by the finite filtration,
on all modules annihilated by a power of $x$. Taking the alternating sum of
the preceding short sequences eliminates
all $G_j$ for $j>0$ and the torsion in $G_0$.
The difference on $D_\alpha(U)$ is just
$[U_{\alpha,1}]$ by flatness. This proves
the first equality of~\eqref{eq:movingclass}.
The second follows from
\eqref{eq:marktransitive}.
\end{proof}

Thus the specialization is independent of
the arc at the level of these supported
classes, although the actual
special module may depend on the arc.

\proofstep{A normalization check}
We verify the Frobenius multiplicity on
the zero fibre directly from the bundles of Section~\ref{sec:frobframe}.

One can retain the ambient bundles $H_e$
throughout. On the zero fibre there is
also a direct check of the power of $q_e$.
Put $q=q_e$ and $t_i=u_i/u_0$ on the leading
chart containing $S$. Restriction of $H_e$
to $S$ is the additive pushforward by
Frobenius of the quotient by $t_1^q,\ldots,t_s^q$,
with the external action through $q$th powers.
It has a filtration with $q^s$ quotients equal
to $(F_S^e)_*\OO_S$. Indeed filter in the
first variable by powers of $t_1$ and repeat
successively in each remaining variable on
the factors. The regularity of one variable
modulo any prescribed positive powers of the
others follows from Lemma~\ref{lem:parametersrow}.
Thus multiplication by each successive power
identifies the corresponding quotients until
the indicated exponent. The construction
uses global functions on this chart.

Near $Z$ these quotients are locally free,
by the argument at regular points in
Lemma~\ref{lem:uniformframes} applied on
the smooth open in $S$. One can apply it on
each smooth component, where the local
dimension at a closed point is $d-s$ by the
regular equations on $P$. The filtration
therefore splits locally there, so taking
duals or tensoring by a coherent coefficient
on the mark preserves the calculation. On
such classes the ambient normalization
$q^{-d}$ with the $q^s$ copies gives exactly
$q^{-(d-s)}$ with the intrinsic Frobenius
bundle of $S$. This uses the trivialization
by $u_0$ for the parameter directions. No
similar triviality is assumed for the
conormal bundle of $Z$ inside $S$.

\section{Uniform positive twists for a fixed coefficient}\label{sec:uniformarc}

\sectionopening{In this section, we prove a uniform vanishing theorem for the
integral models of Section~\ref{sec:integralarc} as both the arc and the
order of truncation vary.}

The lower bound on the twist may depend on the coherent sheaf $U$ and a fixed
line bundle $g$. We treat the compact and ambient coefficients of
Section~\ref{sec:integralarc} separately.

\subsection{A uniform finite presentation bound}\label{sub:generic114-1}

\sectionopening{In this subsection, we bound the shifts and multiplicities in
partial resolutions of the flat models of Lemma~\ref{lem:movingclass}.}

Use the embedding of $P$ by the complete
linear system of $H$ and write $R$ for its
homogeneous coordinate ring. Fix a coherent
$U$ on $P$. In the next lemma $g$ can first
be absorbed into $U$, since the operations
$D_\alpha$ and $U\mapsto U_{\alpha,m}$
commute with twisting by a line from $P$, as
one sees by local trivializations.

\begin{lemma}\label{lem:uniformarc}
For every fixed number of terms the
$U_{\alpha,1}$ admit partial resolutions on
$P$ by finite sums of twists of $\OO_P$ with
the lists of shifts and multiplicities in a
finite set independent of $\alpha$. This holds
also over $\Lambda$ for $D_\alpha(U)$ on
$P_\Lambda$ with resolutions remaining exact
up to the same positions on reduction modulo
every $x^m$.
\end{lemma}
\begin{proof}
Represent $U$ by a finitely presented graded
$R$-module $M$: take a surjection
by a finite sum of negative twists and a
similar one onto the kernel.

Choose the
relation twists sufficiently negative that
the scalar entries lift to polynomials. This
is possible by positive-degree vanishing
on the projective embedding ideal for all
sufficiently large degrees
\cite[Lemma 14.1, tag 01YS, p.~35]{COH}.
Take the graded cokernel of those entries.
Sheafification recovers $U$ by exactness of
localization. Choose finitely many generators
$a_\nu$ of $H-T$ as in~\eqref{eq:chartwitness}.
The degree-one elements $a_\nu u_i$ belong
to $R$ by use of the complete embedding.

In $M\otimes_k\Lambda$ impose all the
relations $a_\nu(u_i-\alpha_i u_0)$ for
$i>0$, and then divide out $x$-power torsion.
Denote the resulting graded module by
$L_\alpha$. Its sheaf is $D_\alpha(U)$ since
the $a_\nu$ generate and localization and
taking a graded piece commute with removal
of torsion, the torsion being the
kernel of localization in $x$. Each
graded piece of $L_\alpha$ is finite free
over $\Lambda$ by Lemma~\ref{lem:movingclass}
and its proof. Its rank is the dimension
after extending from the same construction
over $k(t_1,\ldots,t_s)$ to $K_1$ via
$t_i\mapsto\alpha_i$, because the torsion
disappears upon inverting $x$. Consequently
the entire Hilbert function of
$L_\alpha/xL_\alpha$, including low degrees,
is independent of $\alpha$.

Take a fixed finite free graded cover from
the original generators of $M$ and reduce
modulo $x$. The inverse image of the kernel
in the corresponding graded free module
over the polynomial ring has a quotient with
this fixed Hilbert function. We detail why
there is a uniform finite list of possibilities
for generator degrees and counts.

Order the module monomials first by shifted
total degree, then with any fixed multiplicative
tie-breaking order, for instance component
index and then lexicographic order. The order
is bounded below and each bounded range
contains finitely many monomials. The submodule
of leading monomials has the same quotient
Hilbert function by Gaussian elimination separately
in each degree (compare \cite{Eis95}).

There are only finitely many
such monomial submodules with a fixed quotient
function. If there were infinitely many, choose
a sequence of distinct ones and a subsequence
eventually stationary in every bounded range,
by successive subselection and a diagonal.
The limiting monomials give a submodule,
with the prescribed quotient function, having
a finite generating set by noetherianity.
Every sufficiently late submodule contains
this set, forcing equality by equality of
all the finite graded dimensions, a contradiction.

Lift the leading generators to homogeneous
elements. Subtracting a monomial multiple
of one of them cancels the leading monomial
of any nonzero homogeneous element of the
kernel under consideration. The order decreases
within one finite degree, so the lifts generate.
On projection to the free module over $R$
these give generators of the required kernel.
The possible free covers now have only finitely
many lists of shifts. The Hilbert functions
of the kernels are determined by the functions
of the preceding free modules and their
quotients. Thus the same argument applies
to the next cover and repeats to any prescribed
finite depth.

Finally, start with the free cover over
$R\otimes_k\Lambda$. Its kernel reduces to
the one just used since the quotient is flat
over $\Lambda$. Lift the homogeneous generators
of the special kernel in the stated degrees.
They generate the integral kernel by the
finite module argument of
Lemma~\ref{lem:movingclass} applied to the
cokernel in each degree separately. The same
argument repeats, since each next kernel is
torsion-free over $\Lambda$. Thus the free
resolution so obtained remains exact through
the required positions after every reduction.
Sheafify to conclude.
\end{proof}

\subsection{The represented twists}\label{sub:generic114-2}

\sectionopening{In this subsection, we apply Lemma~\ref{lem:uniformarc} to
the sheaves representing the compact and ambient coefficients and prove
flatness of their spaces of sections.}

For the rest of this section $U$ is a fixed
coherent sheaf supported on $Y_P$, or the
ambient sheaf $\OO_P$. Allow a fixed twist
$g$ on $P$. Consider the two types of sheaf
$G_e(L)$ and $\mathcal I^L(W)$ of
Sections~\ref{sec:frobframe} and~\ref{sec:wordalgebra},
writing either one as $\mathcal G$.

\begin{prop}\label{prop:uniformarc}
There is an integer $n_0=n_0(U,g)$ such that
for all $\alpha$, $m\ge1$ and $n\ge n_0$,
\begin{equation}\label{eq:uniformarc}
          H^{>0}(P,\mathcal G\otimes
                       U_{\alpha,m}(g+nH))=0 .
\end{equation}
For $\mathcal I^L(W)$ this holds for all
$W,L$. For $G_e(L)$ take $e$ sufficiently
large for the fixed $L$, independently of
$\alpha,m,n$. In the ambient case with
$g=0$ one can take $n_0=s+1$.

The sheaf in~\eqref{eq:uniformarc} and its
sections are flat over $\Lambda_m$, and
its sections commute with tensoring over
$\Lambda_m$ by any module. The special
reduction of both is the corresponding
calculation with $U_{\alpha,1}$. For
$\mathcal I^L(W)$ the sections are finite
projective over $R_1$ as right modules, with
length bounded by $m$ times the special
length. In fact equality holds.
\end{prop}
\begin{proof}
For compact $U$ absorb $g$ into $U$ and
first take $m=1$. Resolve as in
Lemma~\ref{lem:uniformarc}, going beyond
the cohomological dimension given by a
fixed finite affine cover. Tensor with
$\mathcal G$; this retains exactness in the
needed positions by flatness near $Y_P$
and local splitting off the support. For
$G_e(L)$ the flatness follows from the
regular-point argument of
Lemma~\ref{lem:uniformframes}, and for
$\mathcal I^L(W)$ use
Proposition~\ref{prop:famflat}. For all the
finitely many shifts $-l$ arising, take
$n_0$ large enough that $(n-l)H$ is ample
for $n\ge n_0$. For $G_e(L)$ the corresponding
terms have the cohomology of
$L+q_e(n-l)H$, up to scalar action, hence
are acyclic in positive degrees for all
large $e$ by high vanishing \cite{Ser55} for the fixed
$L$ along $H$. For the family use
\eqref{eq:highfam} directly. Dimension
shifting through the retained terms gives
\eqref{eq:uniformarc} on the special layer.

The compact sheaf $U_{\alpha,m}$ is flat
over $\Lambda_m$ by Lemma~\ref{lem:movingclass}.
Tensoring with $\mathcal G$ preserves this
property by flatness over the geometric
scalars on the support. Indeed any injection
of $\Lambda_m$-modules first gives an injection
after tensoring with the model and then
after tensoring with $\mathcal G$. Reduction
modulo $x$ gives the asserted special input.

For $\OO_P$ one has the ordinary moving
cut over $\Lambda_m$ by the ambient part
of Lemma~\ref{lem:movingclass}. Tensor its
Koszul complex by $\mathcal G$ and also,
over $\Lambda_m$, by any module $D$. Filter
$D$ by images of powers of $x$. The terms
of the complex are exact functors of $D$,
and on each factor the complex is a sum
of copies of the unpowered special Koszul
complex on $\mathcal G$. This has zero
positive homology by
Corollary~\ref{cor:ambientfamily}. Hence
the same is true for $D$ and the zeroth
homology is exact in $D$ by the long exact
sequence. This proves the required flatness
of the quotient including on the boundary.

For special-layer vanishing use the same
corollary, choosing $n_0$ with $g+nH-jT$
ample for $0\le j\le s$ and $n\ge n_0$.
For $G_e(L)$ we choose a single lower bound on $e$ valid for every such $n$. Indeed
\[
       L+q_e(g+nH-jT)
        = L+q_e(g+n_0H-jT)+q_e(n-n_0)H .
\]
Take a fixed list of $d+1$ sections of $H$
without common zeros. For the first two terms
on the right taken together, high vanishing
holds also with each of the additional twists
$-dH,\ldots,-H$ for all sufficiently large $e$, since only finitely many
ample rays with fixed initial twists occur. The
locally contractible Koszul complex on the
list propagates positive vanishing from
$d+1$ consecutive twists to the next:
resolve the final term by the earlier terms
and shift positive degrees to the left. Thus
the last summand on the right causes no
further condition. For $g=0$ the lines
$(s+1)H-jT$ are very ample as in
Corollary~\ref{cor:ambientfamily}.

Write $V$ for the resulting twisted sheaf
over $\Lambda_m$ in either case. For any
$\Lambda_m$-module $D$ again filter by the
images of powers of $x$. Flatness gives
short exact sequences on tensoring with
$V$. On the factors the sheaves are sums
of copies of $V/xV$. Positive vanishing
on them holds also for infinite sums by
the affine cover calculation. Thus
$V\otimes_{\Lambda_m}D$ is acyclic in
positive degrees, and its sections are
exact in $D$. The natural map
\[
   H^0(P,V)\otimes_{\Lambda_m} D
                     \longrightarrow H^0(P,V\otimes_{\Lambda_m}D)
\]
is an isomorphism on free modules and hence
on all modules by free presentations.
This proves the assertion for sections
including their flatness.

Finally, for $\mathcal I^L(W)$ the special
groups are finite projective over $R_1$ by
Theorem~\ref{th:compactcoh} and
Corollary~\ref{cor:ambientfamily}. The $m$
layers of $V$ are identified with $V/xV$
by the powers of $x$, using flatness.
Their sections therefore give a filtration
by $m$ copies of the same finite projective.
The short sequences split on underlying
right modules, proving the last assertions.
\end{proof}

For compact $U$ the argument commutes with each source projection indexed by
an event. The ideal of the chosen compact scheme still annihilates the module
on the thickening, and
the projection commutes with $x$, the
layer maps and the section comparisons by
Theorem~\ref{th:firstcolour}. A change
of $W$ by a map commuting with an additional
endomorphism also commutes with all these
arrows. The bounds on the twists are for fixed $U$. We do not assert a common
threshold over an unbounded family of coherent sheaves.

\section{Balancing by a nilpotent endomorphism}\label{sec:nilbalance}

\sectionopening{In this section, we replace the scalar parameter of
Section~\ref{sec:integralarc} by a nilpotent endomorphism of a projective
module.}

Continue with the actual first action, with
source $\mathcal P(\mathscr Q)$ and target
right modules over $R_1=\mathscr Q^+$. We
give a construction simultaneously for the
abelian category of pairs $(W,X)$, with
$W\in\mathcal P(\mathscr Q)$ and $X$ a
nilpotent endomorphism of $W$. In this section
$X$ denotes the endomorphism, and the ambient
scheme of the positive operation will be
written in full. Morphisms of pairs intertwine
the endomorphisms. Kernels and cokernels
inherit them, and in extensions exponents
add, so this category uses the original
length $\ell(W)$.

\subsection{A tensor calculation}\label{sub:generic115-1}

\sectionopening{In this subsection, we use flatness from
Proposition~\ref{prop:uniformarc} to prove exactness of the tensor
construction in~\eqref{eq:nilbalance}.}

When $X^m=0$, regard $W$ as a right module
over
\[
                   A_m=\mathscr Q[x]/(x^m)
\]
with central variable $x$ acting by $X$.
Take $U,\alpha$ as in
Proposition~\ref{prop:uniformarc}. On $P$
consider the sheaf
\begin{equation}\label{eq:nilinput}
     \mathcal V_m^L(U)=
                      \mathcal I^L(\mathscr Q)\otimes U_{\alpha,m}.
\end{equation}
We keep $\alpha$ implicit. It is a left
$A_m$-module, with the $\mathscr Q$-action
by functoriality on left multiplications
and $x$ acting on the second factor.

The two actions agree on $k$. In fact
left multiplication by $\iota_{\rm ext}(a)$
on $\mathscr Q$ is sent by $J$ and then
by the realization in~\eqref{eq:divfam}
to the same external scalar, by $K$-linearity.
In the Frobenius pushforward that scalar uses
$a^{q_e}$ on the geometric factor. Its
transport to the coefficient factor is
$\iota_e(a^{q_e})=\iota_{\rm ext}(a)$.
These are the actions used in the tensor
over the structure sheaf.
Both actions commute with the left word
action and the right $R_1$-action. They
also commute with any source projection
in the compact case.

These statements
follow from Proposition~\ref{prop:firstwords}
and Theorem~\ref{th:firstcolour}. Define
\begin{equation}\label{eq:nilbalance}
    \mathcal M_\alpha^L(U;W,X)=
                         W\otimes_{A_m}\mathcal V_m^L(U).
\end{equation}
In the compact case we also consider the image of a source projection,
denoted by an additional subscript $\eta,A$. All assertions about the maps
of pairs below apply to these images.

\begin{lemma}\label{lem:nilbalance}
The sheaf~\eqref{eq:nilbalance} is independent
of the choice of $m$ with $X^m=0$, by
canonical identifications. It is exact and
additive in the pair, with the same word
and right module actions and an induced
nilpotent endomorphism given either by $X$
or by $x$. For $X=0$ it is
$\mathcal I^L(W)\otimes U_{\alpha,1}$.
\end{lemma}
\begin{proof}
For $m'\ge m$,
$\mathcal V_{m'}^L(U)/x^m\mathcal V_{m'}^L(U)=\mathcal V_m^L(U)$,
compatibly with all the specified actions
and projections by reduction. This proves
the first claim.

For any $W$ in the source,
there is a natural identification
\[
       W\otimes_{\mathscr Q}\mathcal I^L(\mathscr Q)
                                   \simeq\mathcal I^L(W)
\]
by the same free and summand argument as in
Lemma~\ref{lem:compactchange}. Thus~\eqref{eq:nilbalance}
also has the presentation by the cokernel
of the difference between $\mathcal I^L(X)$
and multiplication by $x$ on
$\mathcal I^L(W)\otimes U_{\alpha,m}$.
This proves the claim at $X=0$ and the
description of the endomorphism.

For exactness take a common $m$ for the three
pairs in a short exact sequence. At every
stalk $\mathcal V_m^L(U)$ is flat over
$\Lambda_m$ by the sheaf part of
Proposition~\ref{prop:uniformarc}. Resolve
the right $A_m$-module $\mathscr Q=A_m/(x)$
by the free resolution
\[
     \cdots\xrightarrow{x} A_m
        \xrightarrow{x^{m-1}} A_m
              \xrightarrow{x} A_m\longrightarrow\mathscr Q
                                     \longrightarrow 0 .
\]
Indeed the kernels are the ideals generated
by the complementary powers, also when
$m=1$.

This resolution remains exact in
positive degrees after tensoring with the
given stalk, since the resulting complex
is also obtained by tensoring the same
power resolution over $\Lambda_m$ with that
flat stalk. By sums and summands
$\operatorname{Tor}^{A_m}_{j}(-,\mathcal V_m^L(U))$
therefore vanishes for $j>0$ on every pair with $X=0$. The factors
\[
                W_i=X^iW/X^{i+1}W,\qquad 0\le i<m
\]
are finite projectives over $\mathscr Q$ by
regularity, with zero endomorphism. The long
Tor sequences on this filtration give the
vanishing for the whole pair, so the tensor is
exact on the given sequence, and so is an
equivariant direct summand.
\end{proof}

In particular the same filtration gives
\begin{equation}\label{eq:nilgraded}
     \operatorname{gr}_i\mathcal M_\alpha^L(U;W,X)
                     \simeq\mathcal I^L(W_i)\otimes U_{\alpha,1},
        \qquad \sum_i\ell(W_i)=\ell(W),
\end{equation}
where we use the image filtration of $x$.

\subsection{Consequences on sections}\label{sub:generic115-2}

\sectionopening{In this subsection, we apply the filtration
in~\eqref{eq:nilgraded} to compare tensor products of sections with sections
of the balanced tensor product.}

Write $\mathcal M$ for the balanced module
or the image of a specified source projection in the compact case, and
$\mathcal M_i$ for the corresponding quotient
of~\eqref{eq:nilgraded}. For any fixed external
line $N$ and $j\ge0$ the cohomology is finite
projective over $R_1$ and
\begin{equation}\label{eq:nilbounds}
       \ell H^j(P,\mathcal M\otimes N)
                   \le\sum_{i=0}^{m-1}
                          \ell H^j(P,\mathcal M_i\otimes N).
\end{equation}
Indeed this is true for the quotients by
Theorem~\ref{th:compactcoh} and
Corollary~\ref{cor:ambientfamily} with one
of the allowed projections. For each short
sequence the middle cohomology is an extension
of a kernel by a cokernel from the long exact
sequence. These are again finite projectives
by regularity, so the extension is split on
underlying modules and the bound follows.

For $N=g+nH$ with $n\ge n_0(U,g)$, all
positive cohomology vanishes and sections
are exact in the pair, by~\eqref{eq:nilgraded},
Proposition~\ref{prop:uniformarc} and the
long sequences. Thus~\eqref{eq:nilbounds}
is an equality at $j=0$. On these twists
one can also take the cokernel presentation
of Lemma~\ref{lem:nilbalance} on the section
groups themselves: apply the
stalk tensor argument to
$H^0(P,\mathcal V_m^L(U)\otimes N)$, flat
over $\Lambda_m$ by
Proposition~\ref{prop:uniformarc}. This
gives exactness in the pair for the tensor
with that section module.
The tensor product maps naturally to the sections of the balanced sheaf. For
a pair with $X=0$ this comparison is
an isomorphism by reduction of sections and
finite summands. Use exactness on both sides
and the filtration of the pair to conclude
for all pairs.

For the ambient datum with no projection
we record in particular the two bounds
\begin{equation}\label{eq:nilambient}
 \begin{aligned}
   H^j(P,\mathcal M(nH))&=0 &&(n\ge s+1,\ j>0),\\
   H^j(P,\mathcal M(-nH))&=0 &&(n\ge1,\ 0\le j<d-s).
 \end{aligned}
\end{equation}
The second follows from~\eqref{eq:firstnegative}
on $P_0$ and~\eqref{eq:nilbounds}. At every
fixed twist the right hand side of
\eqref{eq:nilbounds} in this ambient case is
\begin{equation}\label{eq:nilambientbound}
        \ell(W)\lim_{\mathcal U} r_e^{-1}
          h^j\big(P_0,G_e(L)|_{P_0}\otimes N\big)
\end{equation}
by Proposition~\ref{prop:firstwords}, since
the special layer is the unaltered $P_0$.
In particular this bound is independent
of $m$ and the arc. It applies also when the
dimension of the parameter fibre is zero,
in which case the second range of
\eqref{eq:nilambient} is empty.

\subsection{Frobenius on the geometric scalars}\label{sub:generic115-3}

\sectionopening{In this subsection, we distinguish the Frobenius action on
geometric scalars from the action of the nilpotent endomorphism
in~\eqref{eq:powerednil}.}

For the ambient case the presentation can
equivalently be made before taking the
quotient of families. On the sheaf
$\mathcal I^L(W)$ impose
\begin{equation}\label{eq:powerednil}
            u_i-\alpha_i(\mathcal I^L(X))u_0 ,
                              \qquad 1\le i\le s ,
\end{equation}
with the power series evaluated at the
nilpotent operator. Indeed
$U_{\alpha,m}$ is the quotient by the
moving equations over $\Lambda_m$ for
$U=\OO_P$, and the balanced presentation
identifies $x$ with $\mathcal I^L(X)$.
The parameter Koszul complex is exact in
positive homological degrees by the pair
filtration and the special case of
Corollary~\ref{cor:ambientfamily}, as its
terms are exact in the pair. On the high
twists used in the ambient proof of
Proposition~\ref{prop:uniformarc} all those
terms are acyclic, so their section complex
computes this same quotient.

If $\alpha_i=\sum_l\alpha_{il}x^l$, then at
index $e$ the inside action on the geometric
sections and the coefficient factor $J(W)$
uses
\begin{equation}\label{eq:powerednilinside}
       u_i^{q_e}-u_0^{q_e}
                  \sum_{l<m}\alpha_{il}^{q_e} J(X)^l .
\end{equation}
Here $J$ denotes the insertion of
Section~\ref{sec:incsymbols}, keeping the
geometric scalar on the geometric side.
In fact external multiplication uses the
$q_e$th powers on that side, and
\eqref{eq:internalscalar} transports a scalar
to the coefficient factor by the inverse
power. The endomorphism $X$ acts on the
coefficient side from the outset, so its
exponent is $l$.

For a factor on which $X=0$ this
is just the high Koszul comparison of
Corollary~\ref{cor:ambientfamily} tensored
with the coefficient object. The same
filtration gives the assertion for the whole pair at all sufficiently large indices. At
each fixed requested high degree the
finite section complex has the bounds
of~\eqref{eq:divfam} by the bounds for
its individual terms. Thus the exact
operation on those families agrees on
the cokernel.

For example, if $s>0$ take $W=\mathscr Q^2$ with basis $v_1,v_2$
and $Xv_1=v_2$, $Xv_2=0$. One may take
$\alpha_1=x$ and complete it to an
algebraically independent tuple in $x\Lambda$
since $k$ is countable. Modulo $x^2$ the
coefficient of $u_0^{q_e}$ in the subtracted
term of~\eqref{eq:powerednilinside} is then
$J(X)$, of rank one at every index. Raising
$J(X)$ itself to the power $q_e$ would give
zero for all $e>0$.

For compact $U$, apply
Theorem~\ref{th:compactcoh} with the
coherent coefficient $U_{\alpha,m}\otimes N$,
which is fixed for this comparison. The
same cokernel description on sections uses
its endomorphism $x$ and $J(X)$ on the
coefficient object. The comparison respects
both by naturality. The source projection
is applied using the maps of
Section~\ref{sec:wordalgebra} on this
coefficient, with division by internal forms
on the family sheaves as in
\eqref{eq:internaliso}. This proves the
same scalar convention on these compact
presentations without requiring an inverse
to an internal form on each individual
geometric fibre.

\section{The first numerical operation on the incidence}\label{sec:incoperation}

\sectionopening{In this section, we evaluate the length of the functor of
Theorem~\ref{th:abop} on the incidence modules constructed in
Section~\ref{sec:nilbalance}.}

Fix the two geometric factors and
\eqref{eq:productgeom} as in
Section~\ref{sec:compactchange}, with the
stated high positive vanishing for the
auxiliary algebra. Use an algebra of
homogeneous sections on the auxiliary side
giving that sheaf on localization. One can
always take all its nonnegative section
spaces, by extending sections after
multiplication by powers of the chosen coordinate. Fix $D\ge1$,
and take $b,Z_j,D_*,D_1$ of
Sections~\ref{sec:positiveoperation}--\ref{sec:signedtest}
and $b'$ of Lemma~\ref{lem:extrapolaux}.
In particular we choose the angle parameters
on this product using $T$ and its inverse
and the bound for this algebra. Call this the
first choice, and write $v_L,b_L$ for its $v,b$. The
parameters on a subsequent graph will be
chosen separately.

Take any finite disjoint list $C_i$ with
combinations $w_i$ as in~\eqref{eq:testcost},
any scale $\lambda\ge0$, and any exact
$k$-linear change $\mathcal F$ on the
category of nilpotent pairs over $R_1$,
with values in $\mathscr D$ and with length
multiplier $c_{\mathcal F}\ge0$. In particular
the restriction to zero endomorphisms is an
$F$ as in~\eqref{eq:compactchange}.
We give each changed pair the endomorphism
$\mathcal F(x)$ obtained from the original
nilpotent map $x$. Its $\Lambda$-action is
defined by evaluating power series there,
using the $k$-action. This new action agrees
with a preexisting $\Lambda$-action in the
target category when $\mathcal F$ is
$\Lambda$-linear for that action. Mere
$k$-linearity suffices for the transported
action throughout this section.

\subsection{The tested arrows}\label{sub:generic116-1}

\sectionopening{In this subsection, we construct the morphisms
in~\eqref{eq:incop} from graded maps and specify the exact sequences they
preserve.}

Let $U$ be coherent on $C_\xi$ with source projection indexed by $\eta_\xi$
and the event $A$, or let $U=\OO_P$ without a source projection. We also use
the unprojected compact version described
after the proof of Theorem~\ref{th:incop}.
Fix a twist $g$
sufficiently positive in the sense of
Proposition~\ref{prop:uniformarc}, meaning
that $g$ already includes the high multiple
of $H$ there. Take $N$ as in
\eqref{eq:auxtail}. For an arc $\alpha$
and pair $(W,X)$ let $\mathcal M$ denote
\eqref{eq:nilbalance} with $L=0$ and with
the specified projection in the compact
case. Form the system
\begin{equation}\label{eq:incopinput}
      D_j=\mathcal F\left(H^0(P,\mathcal M(g+jH)),x\right)
                   \otimes_k N_j,\qquad j\ge0 ,
\end{equation}
where $x$ denotes the induced nilpotent map.
The system includes the diagonal actions on
both factors. On the first factor one uses
the whole nonnegative part of the external
grading of Section~\ref{sec:wordalgebra}.

It is regular and satisfies the nilpotence
tests of Section~\ref{sec:testgraded}.
Indeed before applying $\mathcal F$, the
section groups are finite projective on the
first side by~\eqref{eq:nilbounds}, with
no higher cohomology by Section~\ref{sec:nilbalance}. Tensor with the auxiliary
factor and apply the product calculation of
Section~\ref{sec:readproduct}. The complex
\eqref{eq:sectionregular} is exact in each
nonnegative degree by local contraction and
the finite \v{C}ech calculation on the
product. This is exactness on finite
projectives with their nilpotent maps, since
it holds on underlying modules, and it is
preserved by $\mathcal F$, which also
commutes with tensoring by finite-dimensional
$k$-spaces and scalar matrices. The
parameter $u_i$ acts as $\alpha_i(x)u_0$
on the balanced sheaf for $i>0$, by the
defining quotient on $U_{\alpha,m}$.
Thus the $m$th powers in~\eqref{eq:chartwitness}
vanish if $X^m=0$, since $\alpha_i\in x\Lambda$.
These elements are external scalar sections
in the length-zero word part, so they still
vanish after the functor.

The resulting operation is
\begin{equation}\label{eq:incop}
          \mathcal P_{\alpha,U,g,N}(W,X)
                         =\Psi\widetilde D ,
\end{equation}
where we suppress the notation for the source projection and the other choices. We use one
$\Psi$ for the whole set of data. For fixed
geometry and tests it only needs the target
category $\mathscr D$ and the scale. Every
intertwining graded map gives an arrow on
\eqref{eq:incop}. The endomorphism $x$ gives
a nilpotent endomorphism of the output since
all powers and zero maps are respected. Thus
one can take the target category to be pairs
in the category of Theorem~\ref{th:abop},
with the same length. This gives a
$\Lambda$-linear operation on pairs. For an
arrow between any two pairs, reduce scalar
power series modulo a power of $x$ annihilating both pairs
and use $k$-linearity and commutation with
$x$.

In particular~\eqref{eq:incop} is exact in
the pair, by Section~\ref{sec:nilbalance},
exactness of $\mathcal F$ and
Proposition~\ref{prop:testprefix}. More
generally for a complex of the graded systems
with zero composites it preserves exactness
of any initial segment detected in all the
$0\le j\le b_L$, starting with the injection.
This applies also to sums and regular
subquotients with the nilpotence tests.
A presentation with a noninjective relation
map can be used when its kernel is included
and satisfies the same tests.

For maps of
original coherent sheaves one uses the
functorial maps of the models and takes the
specified projections. A sufficient condition
for the projections to commute with a given
map is that the continued events agree on
its coherent image. Indeed factor the map
through that image before applying $D_\alpha$.
Use the restriction identity
\eqref{eq:wordshift} with the local translation
on each common part and naturality for the two
maps. Only a finite subdivision is required
on a quasi-compact support. This argument
concerns composites and commuting squares.
Exactness after forming the integral models
needs its own check.

\subsection{The common length}\label{sub:generic116-2}

\sectionopening{In this subsection, we combine the product formula of
Proposition~\ref{prop:readproduct} with the specialization formula of
Proposition~\ref{prop:specialcolour} to calculate the length.}

For the compact datum define
\begin{equation}\label{eq:incopweight}
 \begin{aligned}
   B(U,g,N)&=\sum_{j=0}^r Z_j\dim N_j\, b(U,g+jH),\\
   I^+(U,g)&=h(b_P^![U],g),\\
   w(U,A,g,N)&=\lambda\left(
       \mu(A) B(U,g,N)
       + I^+(U,g)\sum_i e_N(w_i)\mu(C_i\cap\gamma A)\right).
 \end{aligned}
\end{equation}
Here $b(U,-)$ is~\eqref{eq:standardentry}
and the translation $\gamma$ is as in
Proposition~\ref{prop:specialcolour}. Use
zero for the entire second term on disjoint
support. With the preferred choices of sheets,
$\gamma=\epsilon(\xi)$ and
$I^+(U,g)\epsilon(\xi)$ is
$I^{\mathcal J_+}_{(\xi,U(g))}$ of
\eqref{eq:rowfunctional}. For the ambient
datum use
\begin{equation}\label{eq:incopambient}
     w(\OO_P,g,N)=\lambda\left(
       B(\OO_P,g,N)+h(\OO_Z,g)
                             \sum_i e_N(w_i)\mu(C_i)\right).
\end{equation}

\begin{theorem}\label{th:incop}
On the high data above one has
\begin{equation}\label{eq:incoplen}
         \ell\big(\mathcal P_{\alpha,U,g,N}(W,X)\big)
                          = c_{\mathcal F}\ell(W)\, w(U,A,g,N)
\end{equation}
with~\eqref{eq:incopambient} used in the
ambient case. With the signed prescription
fixed on the whole diagram the weights are
nonnegative and the same for all arcs and
changes of coefficients. The scale
$\lambda$ occurs in the weight, while the multiplier
$c_{\mathcal F}$ of the change of
coefficients appears outside it. Moreover
\begin{equation}\label{eq:incopcost}
 \begin{aligned}
  0\le w(U,A,g,N)&\le \lambda\mu(A)
                  D(U,g)\sum_{j=0}^{b'}\dim N_j,\\
  D(U,g)&=\sum_{j=0}^r |Z_j|\,|b(U,g+jH)|
                   +(2^{a+1}-1)D|I^+(U,g)|.
 \end{aligned}
\end{equation}
For the ambient case take $\mu(A)=1$ and
$I^+(\OO_P,g)=h(\OO_Z,g)$. The constants
and interval in this estimate precede the
choice of the list, the scale, the arc,
the auxiliary module $N$, the coefficient
category and the nilpotent pair.
\end{theorem}
\begin{proof}
By exactness in the pair and
\eqref{eq:nilgraded}, it suffices to take
$X=0$.

For a compact datum the first factor
on this layer is $M_{\eta_\xi,A}(W,U_{\alpha,1})$
with the given twist. Its high sections after
the coefficient change sheafify to
$M_{\eta_\xi,A}^F(W,U_{\alpha,1})$ with that
twist, by Lemma~\ref{lem:compactchange}:
one can start with all nonnegative
twists from $g$ on. The natural localization
map to the sheaf is an isomorphism on the
standard opens by the direct limit calculation in
Lemma~\ref{lem:sizeX}. All word actions agree
there by the same localizations. Thus
\eqref{eq:readkilled} applies to this actual
product, using the sheaf already on the
zero fibre.

By~\eqref{eq:compactchangedvalue} its first
length at $j$ is
\[
   c_{\mathcal F}\ell(W)\mu(A)
       h(U_{\alpha,1},g+jH)
            =c_{\mathcal F}\ell(W)\mu(A)b(U,g+jH).
\]
Here the higher cohomology vanishes. To see
the equality use~\eqref{eq:movingclass}
and push the first class to $P$. Its
alternating Koszul terms are precisely
the twists in~\eqref{eq:standardentry}, and
$h$ is additive on the compact classes.
For each $C_i$,~\eqref{eq:specialcolour}
and the second equality of~\eqref{eq:movingclass}
give the other evaluation
\[
             c_{\mathcal F}\ell(W)
                          \mu(C_i\cap\gamma A) I^+(U,g).
\]
Substitution proves~\eqref{eq:incoplen}.

For the ambient case $U_{\alpha,1}=\OO_S$.
The parameter resolution in
Corollary~\ref{cor:ambientfamily} gives the
alternating sum $b(\OO_P,g+jH)$, multiplied
by $\ell(W)$, for the original high section
length, by applying the ambient Euler
calculation of Section~\ref{sec:twoeuler}
to each term. The cohomology groups are
finite projectives, so the change of
coefficients multiplies the result by
$c_{\mathcal F}$ and computes the corresponding
fibre module by the same localization argument.
The marked right tensor now has only ordinary
degree zero before sections, since
$\mathcal I(W)|_S$ is flat over $S$ near
$Z$. It is the compact tensor with $\OO_Z$,
with the single module action, and the
argument of Proposition~\ref{prop:specialcolour}
gives $c_{\mathcal F}\ell(W)\mu(C_i)h(\OO_Z,g)$.
This proves~\eqref{eq:incopambient}.

Apply the formula at $W=\mathscr Q$, $X=0$,
with the identity coefficient change to
deduce nonnegativity, including the case
where a separate change under consideration
has multiplier zero. For the bound observe
that
\[
          \sum_i\mu(C_i\cap\gamma A)\le\mu(A)
\]
by disjointness and invariance of the
probability. Apply~\eqref{eq:extrapolauxbound}
to each $e_N(w_i)$ with this sum, and the
triangle inequality on the first term.
This proves~\eqref{eq:incopcost}.
\end{proof}

\proofstep{Unprojected compact data}
Without a source projection allow any compact
coefficient $U$ of Section~\ref{sec:compactcoh}.
In~\eqref{eq:incopweight} and~\eqref{eq:incopcost}
then use $\mu(A)=1$ and replace every
$\mu(C_i\cap\gamma A)$ by $\mu(C_i)$.
A single choice of sheet over the whole support of $U$ is unnecessary. Indeed
the ideal of a closed thickening of $Y_P$ annihilates $U$ by coherence. Use
this thickening
in~\eqref{eq:intrinsicmark} and~\eqref{eq:movingclass},
which only require the scalar equations.
The calculation of~\eqref{eq:standardentry}
uses the whole compact section space.

On each Tor sheaf of the proof of
Proposition~\ref{prop:specialcolour} use just
the action at $Z$. The ideal of $Z$ annihilates the Tor sheaf, so the single
choice $\eta_z$ there suffices. By Theorem~\ref{th:firstcolour} the
projection of $C_i$ on each cohomology group
has rank $\mu(C_i)$ times its length.
Additivity on the truncation triangles gives
the claimed formula. The high tests, including
their uniformity in the pair, are unchanged.
This argument does not give a source projection when the choice of sheet
fails to extend across the support.

The right sides defining $B$ and $I^+$
make sense also at lower twists by Euler
additivity. In particular they are determined
by their high values by the difference
calculation of Section~\ref{sec:twoeuler}.
Nonnegativity above was deduced at the high
data. We do not use the alternating
expression as a length on arbitrary lower
twists.

\section{Presentations on all high degrees}\label{sec:highpresentation}\label{sub:generic117-1}\label{part:generic18}

\sectionopening{In this section, we obtain presentations of the functor
in~\eqref{eq:incop} for compact coefficients in terms of its values on
ambient twists.}

For the operation of Section~\ref{sec:incoperation} we need exactness at the
first two terms of a presentation, including the relations among the chosen
generators of the kernel.

Fix a compact coefficient $U$ and an
auxiliary left module $N$ as there. In
this section use the whole compact datum
before applying any projection. Write
$\mathcal S_U(g)$ for its system as a
functor of the pair, before $\mathcal F$,
including all nonnegative degrees and
their actions. Thus in degree $j$ it is
\[
               \left(H^0(P,\mathcal M_\alpha^0(U;W,X)
                              (g+jH)),x\right)\otimes_k N_j .
\]
Write $\mathcal S_P(g)$ for the corresponding
ambient system.

\begin{prop}\label{prop:highpresentation}
Choose the first two terms of a partial
resolution on $P_\Lambda$ from
Lemma~\ref{lem:uniformarc}, with sufficiently
many further terms to apply dimension
shifting. Write the first terms as
\[
  \bigoplus_v\OO(-d_vH)\longrightarrow
  \bigoplus_u\OO(-e_uH)\longrightarrow D_\alpha(U)
                                      \longrightarrow0 .
\]
For $g$ sufficiently far along any fixed
positive $H$-ray this gives a presentation
\begin{equation}\label{eq:highpresentation}
 \begin{gathered}
     R'=\bigoplus_v\mathcal S_P(g-d_vH),\qquad
     R''=\bigoplus_u\mathcal S_P(g-e_uH),\\
          R'\xrightarrow{a}R''\xrightarrow{b}
                              \mathcal S_U(g)\longrightarrow0 .
 \end{gathered}
\end{equation}
This is exact in all nonnegative degrees
of the systems, uniformly over the arcs and
the pairs.

Both $\ker b$ and $\ker a$ are
regular systems satisfying the nilpotence
conditions and exact in the pair. In
particular the same presentation holds
after applying any one of the operations
of~\eqref{eq:incop} to the terms and maps.
\end{prop}
\begin{proof}
For a pair with $X^m=0$ reduce the
resolution modulo $x^m$. First tensor the
terms over $P$ with $\mathcal I(W)$, with
the $x$-action of the reduced model still
separate. This preserves the required
exactness. On the compact support use
flatness of $\mathcal I(W)$ and off that
support use the local splitting of the
resolution of zero, working to the stated
finite depth.

The free terms after twisting
sufficiently far are acyclic in positive
degrees by~\eqref{eq:highfam} and finite
scalar extension from $k$ to $\Lambda_m$.
Use more free positions than the cover bound
by at least three. Breaking the complex into
short sequences then shows that sections
give the required presentation, since the
obstructions to surjectivity on the two
successive kernels shift past the cover bound.
All positions used have only finitely many
possible shift lists by
Lemma~\ref{lem:uniformarc}. Thus the threshold
is independent of $\alpha,m,W$ and works
on every higher degree.

Take the quotient by the difference of
the two endomorphisms $x$ and $\mathcal I(X)$
on these section groups. This preserves the
cokernel. Explicitly, to compute either order
of quotients in the generator term, divide
out the sum of the relation image and the
image of that difference. On the compact
term the result is the balanced section group
by Section~\ref{sec:nilbalance}. On the free
terms it simply evaluates $x$ at $\mathcal I(X)$.
In particular the matrices in this new
presentation are the given homogeneous
matrices with their power series coefficients
acting through the pair.

The compact quotient already satisfies
\eqref{eq:powerednil}, so the images of
these equations in the generator term are
in the relation image. Their images in the
relation term map into those in the generator
term, since the entries commute with the
equations. Hence dividing the two free terms
by these images preserves the cokernel, by
the same sum-of-images computation. Here in
a term of twist $h'$ the image for an equation
comes from the sections at $h'-T$.
Section~\ref{sec:nilbalance} on the ambient
high range identifies the resulting groups
with the ambient balanced groups. Enlarge
the threshold to account for the finitely many twists
there.

Finally tensor each degree by the
corresponding $N_j$. This proves
\eqref{eq:highpresentation} degree by degree.
All maps commute with the word and auxiliary
actions since the presentations use scalar
sections, functorial maps on $U$ and the
natural endomorphism of the pair. This also
proves compatibility across the grading.

Write $K_0=\ker b$, $K_1'=\ker a$. Retain
the two short exact sequences
\begin{equation}\label{eq:presker}
        0\to K_0\to R''\to\mathcal S_U(g)\to0,\qquad
             0\to K_1'\to R'\to K_0\to0 .
\end{equation}
Each successive kernel is exact in the
pair: in a short sequence of pairs
apply the kernel and cokernel sequence to
the pointwise surjections between the
corresponding two horizontal exact sequences. Regularity of
the kernels follows in the same order by
\eqref{eq:sectionregular}, and the power tests
are inherited on subobjects. Each coefficient
change preserves both sequences and their
tests, so Proposition~\ref{prop:testprefix}
applies twice. This proves the last assertion.
\end{proof}

\proofstep{Maps on the presentations}
We lift morphisms of coherent sheaves to
the presentations of Proposition~\ref{prop:highpresentation} and compare the
induced maps.

The following details allow the use of
\eqref{eq:highpresentation} with ordinary
coherent presentations on a generic fibre.
For a fixed finite list of compact sheaves
and maps between them, with the twists in
the source and target understood, lifts to
maps of presentations can be obtained by
choosing the source generators sufficiently
negative relative to the target presentation.
For example, for a target cover
$F_0\to D_\alpha(U)$ the obstruction to lifting
a map from $\OO(-lH)$ is the first cohomology
of its kernel at $lH$. This vanishes uniformly
in $\alpha$ for large $l$.

Indeed resolve the
kernel by the subsequent free terms of
Lemma~\ref{lem:uniformarc}, with the depth
enlarged as necessary. Their high cohomology
vanishes by extension from $k$ to $\Lambda$
on the finite affine cover and the ordinary
high vanishing for powers of $H$ \cite[Lemma 14.1, tag 01YS, p.~35]{COH}. Dimension
shifting gives the assertion. Lift maps from
the source relations to the target relations
in the same way. One may require any fixed
lower bound on the generator degrees. Truncate
the original graded module in the proof of
Lemma~\ref{lem:uniformarc} in those degrees,
without changing its sheaf.

To raise the
relation degrees use a truncated cover of
the first kernel. In the proof of that lemma
a generator in a lower degree can be replaced
by all its multiples by monomials reaching
the chosen bound. This does not change
generation after sheafification and gives
only finitely many exceptional low degrees
with their dimensions bounded by those of
the free terms. In the integral construction
one can perform the next step on the kernel
of that cover, since the truncated image is
still torsion-free over $\Lambda$. The
Hilbert functions used in the induction still
range over a finite list.

There is no need to impose these relative
bounds cyclically for a diagram with a cycle.
Choose fixed target presentations first,
then for each source a further presentation
mapping both to its fixed one over the
identity and to the target presentations
over all outgoing arrows. Choosing all
differences sufficiently large also permits
polynomial entries as in the proof of
Lemma~\ref{lem:uniformarc}, now by flat
scalar extension to $\Lambda$.

After a
common increase of the final twist, the
cokernels are the required objects and the
induced arrows are independent of the lifts,
by the surjectivity in
\eqref{eq:highpresentation}. This proves
all relations on the induced arrows without
a choice of compatible lifts on the free
terms. The source projections and the inclusions
of their images are used on the resulting
compact objects. The argument requires no
lift of a source projection to a scalar
projector of free ambient modules.

Finally suppose a map is given only on
inverting $x$, between two of the models
over the same arc, with any indicated line
twists. Some power of $x$ times the map
extends integrally. Indeed on a finite affine
cover use finite presentations of the source
to compute Hom by kernels of finite matrices,
which commute with localization. Take a
common power clearing all denominators.
The lifts agree on overlaps since the target
is $x$-torsion-free. This also proves
uniqueness for a fixed power.

Consequently
relations between such maps may be cleared
of denominators on any fixed finite diagram
and hold there before applying the functors.
In a sum of composites, add the clearing
exponents along each path and bring all
summands to a common power. Uniqueness into
the torsion-free target proves the resulting
identity. We divide by the common power
only after Laurent localization.
The exponents in this argument may
depend on the particular maps and arcs;
Proposition~\ref{prop:highpresentation} gives
no uniform estimate of their size.

\section{Using the operations in several arguments}\label{sec:severalarguments}\label{sub:generic118-1}

\sectionopening{In this section, we iterate the operation of
Theorem~\ref{th:incop} and prove exactness in each argument separately.}

To realize the morphisms simultaneously, we need the length calculation in
several arguments. Exactness in each argument separately will imply the
independence formula used below.

\proofstep{The coefficient categories at successive levels}
We choose the successive coefficient
categories so that the length formula in~\eqref{eq:incoplen} can be applied
at every step.

Starting with an operator ring $Q_0$ with the
required central scalars, repeat the construction
of Sections~\ref{sec:incsymbols}--\ref{sec:wordalgebra}
with source $\mathcal P(Q_i)$ at step $i$.
For $Q_{i+1}$ use the resulting $R_1=\mathscr Q^+$
of that step. This is possible inductively by
Corollary~\ref{cor:centraladmissible} and
Proposition~\ref{prop:lengthrealize}, keeping
the common external field $k$. The word
algebra on $P$ is the same at every step.
Its coefficients and product in
\eqref{eq:wordarrays} use the generators and their
geometric degrees, independently of the
representations of its letters on these rings.
Use the same geometric choices and the same
list, auxiliary algebra and scale for the
whole diagram.

Write $\mathscr T_i$ for the category of
nilpotent pairs over $Q_i$. It is
$\Lambda$-linear by evaluation at the
endomorphism. Write $M$ for a specification
of one of the systems of
Section~\ref{sec:incoperation}, including the
arc, auxiliary module and twist. It gives at
each level a functor
\[
            M_i:\mathscr T_i\longrightarrow
             \{\text{graded systems in }\mathscr T_{i+1}\}.
\]
It is exact in every nonnegative degree
and is $\Lambda$-linear by the balancing
identity of Section~\ref{sec:nilbalance}.
It has a weight $w(M)$ given by
\eqref{eq:incopweight} or~\eqref{eq:incopambient},
independent of $i$. Include the identity
arrows, compositions, sums and scalar
multiples of the indicated maps between
systems. The maps in use are natural in
the pair at each level.

Fix a set of systems and arrows, allowing
all those required later. One can use larger
universes for the categories, choosing small
representative categories and sets of functors
at each step, and take all finite additive
closures. Each stage will use one operation
for every diagram in a given target
category.

\begin{prop}\label{prop:multioperation}
There are abelian $\Lambda$-linear categories
$\mathscr D_{m,i}$ with faithful finite
additive length, $m,i\ge0$, an additive
$\Lambda$-linear category $\mathscr V$ of
the operations with their arrows, and
functors
\[
     T_{m,i}:\mathscr V^m\times\mathscr T_i
                               \longrightarrow\mathscr D_{m,i}
\]
with the following properties.
\begin{enumerate}
\item $\mathscr D_{0,i}=\mathscr T_i$,
$T_{0,i}$ is the identity, and for every number of arguments
the functors are separately additive and
$\Lambda$-linear. They are exact in the pair.
\item The objects of $\mathscr V$ have
nonnegative weights extending $w$, additive
on sums, and
\begin{equation}\label{eq:multioperation}
    \ell T_{m,i}(M_1,\ldots,M_m;W,X)
                 = \ell(W)\prod_{j=1}^m w(M_j).
\end{equation}
\item In any one argument from $\mathscr V$
we can use the exact sequences of systems
tested on $0,\ldots,b_L$ at every level
and input pair as in
Proposition~\ref{prop:testprefix}. More
precisely we can include successive cokernels
starting from the initial injection and
the two successive kernels of~\eqref{eq:presker}.
We distinguish the short triples in $\mathscr V$
factoring these sequences. In each one
argument $T_{m,i}$ preserves all the indicated
short exact sequences, with the other
arguments fixed.
\end{enumerate}
\end{prop}
\begin{proof}
Starting with $\mathscr D_{0,i}$ as stated,
suppose $\mathscr D_{m,i}$ are constructed
for all $i$.

Let $\mathscr E_{m,i+1}$ denote
the category of exact additive $\Lambda$-linear
functors
\[
                 F:\mathscr T_{i+1}
                              \longrightarrow\mathscr D_{m,i+1}
\]
with length multiplier $c_F\ge0$. Use natural
transformations and the pointwise short
exact sequences. Inside the category of
additive $\Lambda$-linear functors, this
class is closed under extensions by
the homology sequence on a short exact
sequence of pairs and additivity of lengths.

For each $M$ use
\begin{equation}\label{eq:opfamily}
       O_{m,i}(M)(F,Y)=
          \Psi\big(\widetilde{F M_i(Y)}\big),
                \qquad Y\in\mathscr T_i.
\end{equation}
The functor $F$ is applied degreewise.
Take $\mathscr D_{m+1,i}$ to be the resulting
target category with nilpotent endomorphisms
as at~\eqref{eq:incop}. The construction uses
one $\Psi$ for all $F,Y,M$ with these indices.
It thus acts on the natural transformations
also, preserving all arrow identities.
A scalar in $\Lambda$ multiplying an arrow
in any argument acts on the resulting graded
map by the same scalar endomorphism, by
naturality, $\Lambda$-linearity of $F$ and
the balance on $Y$. Its image after $\Psi$
is multiplication by that scalar for the
transported action.

Indeed on the finite
list of objects in such an identity the
series can be reduced to a polynomial modulo
a single power of $x$. In particular this
identification of the action with the one
from a target category uses $\Lambda$-linear
changes in the induction.

The operation~\eqref{eq:opfamily} is exact
in $Y$ and on the short sequences in $F$.
In either case one has a short sequence at
every nonnegative degree, so this follows
from the test on initial segments. By Theorem~\ref{th:incop}
its length is $w(M)c_F\ell(Y)$.
A tested sequence of operations in $M$
gives an initial exact sequence pointwise
in $F,Y$ by the same proposition, using
exactness of $F$ to preserve all the degree
tests and the zero composites.

Take as objects of $\mathscr V$ the resulting
families of functors $O_{m,i}$, with the
natural maps just described, closed under
finite sums and with successive pointwise
cokernels added for the prescribed initial
exact sequences. Here the arrows can be
taken to be families of natural transformations.
A pointwise monomorphism between two such
families has a cokernel with both exactness
properties. Indeed apply the kernel and
cokernel sequence to the three vertical
monomorphisms over either short triple of
arguments. Its weight is the difference
of the two weights, since lengths subtract
at every $m,i,F,Y$. This difference is
nonnegative, as is seen at $m=0$, $F$ the
identity and $Y=(Q_i,0)$. The same test
also shows that every weight is well defined
on the resulting families up to isomorphism.

Include also the pointwise kernels of the
two successive epimorphisms
in~\eqref{eq:presker}, with their induced
arrows. To see the assertion about these
families, write $D=\mathcal S_U(g)$.
At every level $i$ the two sequences of
systems in~\eqref{eq:presker} are exact in
all nonnegative degrees. Each kernel is
regular and nilpotent in the required sense
by Proposition~\ref{prop:highpresentation}.
After applying $F$ degree by degree, the
two sequences still pass the tests of
Proposition~\ref{prop:testprefix}.

Thus for
each $m,i$ the operations of~\eqref{eq:opfamily}
on $K_0$ and $K_1'$ give the pointwise
kernels in the short exact sequences
\begin{equation}\label{eq:twokernelmarks}
 \begin{gathered}
  0\longrightarrow O(K_0)\longrightarrow O(R'')
                     \longrightarrow O(D)\longrightarrow0,\\
  0\longrightarrow O(K_1')\longrightarrow O(R')
                     \longrightarrow O(K_0)\longrightarrow0 ,
 \end{gathered}
\end{equation}
where $O=O_{m,i}$. Both kernels preserve
the short sequences in $Y$ and in $F$.
Indeed in either variable compare the short exact sequences for the source
and target of the first epimorphism.

All three vertical maps are epimorphisms, so their kernels form a short exact sequence.
Repeat for the second epimorphism. This
also gives constant multipliers since
subtracting the lengths gives weights
\[
           w(K_0)=w(R'')-w(D),\qquad
           w(K_1')=w(R')-w(K_0).
\]
Both are nonnegative by evaluating with the
identity $F$ as above.

Mark both triples in~\eqref{eq:twokernelmarks}
for every compact presentation used. The
second gives the surjection onto the kernel
in the first, so preservation of the two
triples preserves the presentation. This
explains the use of relations amongst
relations in Section~\ref{sec:highpresentation}.
Mark also the triples constructed by the
successive cokernels above and the original
short sequences. All these constructions
of functor families are made after choosing
the target categories. They do not
require new choices of $\Psi$.

For $m\ge0$ now define
\begin{equation}\label{eq:multirecursion}
 \begin{aligned}
   &T_{m+1,i}(M_0,\ldots,M_m;Y)\\
   &\qquad =
      O_{m,i}(M_0)\big(T_{m,i+1}(M_1,\ldots,M_m;-),Y\big).
 \end{aligned}
\end{equation}
This is well defined by induction. The
inserted functor is exact on pairs and has
the product multiplier from~\eqref{eq:multioperation}.
This proves that formula at the next stage
as well as exactness on pairs. A marked
triple in the first argument gives a short
sequence by the construction of $\mathscr V$.
In a later argument it gives a pointwise
short sequence of inserted functors by
induction, hence again a short sequence.
Separate additivity and scalar linearity
follow in the same order.
\end{proof}

In particular we may insert the same operation
many times. No implication that a short
sequence in several arguments varied
simultaneously gives a short sequence is
used. Also, only one prescription of the
signed test is needed on the connected
diagram of arrows. Taking unrelated choices
for different arguments of a relation would
not provide its required naturality.

\section{One Laurent field for every number of arguments}\label{sec:oneLaurent}

\sectionopening{In this section, we pass from the functors of
Proposition~\ref{prop:multioperation} to a common Laurent series field by
taking nilpotent operators of increasing order.}

Write $Q=Q_0$, $C=Z(Q)$, a field by
Section~\ref{sec:centralfield}, and
\[
                \Lambda=k[[x]],\qquad K_1=k((x)),
                         \qquad L=C((x)).
\]
Use one free ultrafilter on the positive
integers. In $\mathscr T_0$ take the pairs
\[
     Y_l=(Q^l,J_l),\qquad
       J_l(v_1,\ldots,v_l)=(0,v_1,\ldots,v_{l-1}).
\]
For each $m$ let $\mathscr C_m$ be the
length quotient of Lemma~\ref{lem:lengthquot}
using $\mathscr D_{m,0}$ at every $l$ and
divisors $l$. All the following evaluations
use the same $Y_l$, including for $m=0$.

\begin{prop}\label{prop:oneLaurent}
There are functors
\[
       H_m(M_1,\ldots,M_m)
               =\big[T_{m,0}(M_1,\ldots,M_m;Y_l)\big]_l
                         \quad\text{into }\mathscr C_m
\]
of length $\prod_jw(M_j)$, separately
additive and exact on the marked triples
in each argument. They carry natural commuting
actions of $Q$ and $L$ agreeing on $C$. The
$\Lambda$-action in each argument is the restriction
of the action of $L$. For the following assertion
use the full subcategory where $x$ acts
invertibly. It is abelian with kernels and
cokernels computed in $\mathscr C_m$, since
the inverse of $x$ respects maps there.

The central $\Lambda$-action extends on
that subcategory by localization. Thus the
functors extend
to separately $K_1$-linear functors on the
category with the same objects and maps
\begin{equation}\label{eq:oneLaurentmaps}
                  K_1\otimes_\Lambda\Hom_{\mathscr V}(M,M').
\end{equation}
\end{prop}
\begin{proof}
Formula~\eqref{eq:multioperation} gives
length $l\prod_jw(M_j)$ at the $l$th
pair, so all families used are bounded
after division.
The specialized weight has already been
computed in each target category.
The limits from here on use lengths and
ranks of fixed expressions in the arrows.
They require no interchange of a finitely additive function on events with a
limit over varying objects.

The quotient is exact,
giving the stated length and preservation
of the marked triples. Left multiplication
on all $l$ coordinates gives the $Q$-action.
For $b\ge0$ both the kernel and the cokernel
of $J_l^b$ have length $\min(l,b)$ in
$\mathscr T_0$. By exactness in the pair
their lengths after applying $T_{m,0}$ with
fixed arguments become
\[
                    \min(l,b)\prod_j w(M_j)
\]
before division. Thus $x$ acts by an
isomorphism after the quotient. This uses
exactness on pairs even for extensions
which do not split as pairs.

For $f=\sum_{n\ge0}c_nx^n\in C[[x]]$ take
the images of the pair arrows
$\sum_{0\le n<l}c_nJ_l^n$. These give a
unital action by truncated multiplication,
commuting with $Q$ and agreeing with its
action on $C$. They are natural in the
other arguments by the functoriality of
$T_{m,0}$. Since $x$ acts invertibly, this
gives the $L$-action. On $\Lambda$ the
action agrees with scalar multiplication in
each argument by the separate linearity of
Proposition~\ref{prop:multioperation}. This
proves extension to~\eqref{eq:oneLaurentmaps}
by localization, including well-definedness
on composites. No intermediate functor on
a changed coefficient category had to be
$C$-linear.
\end{proof}

\begin{remark}\label{rem:valuethendivide}
The order of evaluation and passage to the length quotient matters. In $k^l$
with normalized length
$\dim/l$ take two atoms with letters
$1+J_l,-J_l$ and extend by addition. In
\eqref{eq:colourcharge} the difference for the
first atom is $(z_1-z_2)J_l$, so its value is
one. Replace $J_l$ by the cyclic shift, changing
only the image of the last basis vector.
The value becomes zero since the shift is
invertible. All letters have changed by rank at
most $1/l$, so the two sequences define the
same letters in the quotient. Indeed
\[
  \lim_{\mathcal U,l}\sup_{b\ge1}
            \frac{\dim\ker J_l^b}{l}=1,\qquad
  \sup_{b\ge1}\lim_{\mathcal U,l}
            \frac{\dim\ker J_l^b}{l}=0 .
\]
This example involves varying data and divisors
of length. The scaling in
Proposition~\ref{prop:colourcharge} holds for a
single exact functor of fixed length multiplier.
\end{remark}

By Proposition~\ref{prop:oneLaurent} the
parameter acts as a new scalar even when
$C$ is large and imperfect. In fact
multiplication induces an injection
\begin{equation}\label{eq:freshLaurent}
                        C\otimes_k K_1\longrightarrow L.
\end{equation}
Write any finite tensor using $k$-independent
coefficients from $C$, and compare Laurent
coefficients at every power of $x$. Thus
a family of entries of $xk[[x]]$ algebraically
independent over $k$ stays algebraically
independent over $C$ by applying the
injection to the monomials of any finite
subfamily. Such a family may be chosen
countably infinite by the countability
argument in Section~\ref{sec:stepmeasures}.
This choice uses no length or weight.

In particular fix an array $a_{ij}$ with
algebraically independent entries, one for each root index
in~\eqref{eq:orderedarc}. Use the same entry whenever an index occurs again.
For a choice of one entry for each $i$, mapping $w_i$ to the
selected entry gives embeddings
\[
       \kappa=k(t_1,\ldots,t_s)
         \ \longrightarrow\ k(w_1,\ldots,w_s)
         \ \longrightarrow\ K_1
         \ \longrightarrow\ L ,
       \qquad t_i\longmapsto \sigma_i(w_1,\ldots,w_s)
\]
where $\sigma_i$ is the elementary symmetric
function. This uses algebraic independence
of the elementary symmetric functions as
in~\eqref{eq:orderedarc}. Two choices differing
only at index $i$ agree on the full subfield
$k(w_j:j\ne i)$. The values of $w_i$ for
different entries have invertible difference
in $L$. A map commuting with this field
and intertwining these two distinct scalar
values must therefore vanish. Agreement on
the transverse subfield alone does not
imply this intertwining.

\section{Preserving short sequences in a regular ring}\label{sec:ringtests}

\sectionopening{In this section, we state the realization theorem for the
functors of Proposition~\ref{prop:oneLaurent}. We express exactness of
the prescribed sequences by a rank condition.}

We give a common realization theorem in the
form needed here. It uses the independent
copy argument of \textit{constantterm} \cite{CT}.
We present the maximization with explicit
tests for exactness, since the given short
sequences in the index categories may be
nonsplit. We work with the category
$\mathscr V$ of Section~\ref{sec:severalarguments}
with maps extended by~\eqref{eq:oneLaurentmaps}.
A marked triple is one specified in that
construction.

\begin{theorem}\label{th:Laurentrealization}
There exist an extension $Q\to\widehat Q$
of operator rings, a central embedding
$L\to Z(\widehat Q)$ agreeing on $C$ with
this extension, and an additive $K_1$-linear
functor
\[
                   \mathscr V\longrightarrow
                               \mathcal P(\widehat Q)
\]
taking marked triples to short exact sequences
and giving length $w(M)$ on every object $M$.
In particular this gives one category and
one realization for every tuple of arc
entries and all the indicated maps, once
the prescription of
Section~\ref{sec:incoperation} has been fixed.
\end{theorem}

We prove the theorem in this and the next
two sections.

\subsection{Endomorphisms of a finite direct sum}\label{sub:generic120-1}

\sectionopening{In this subsection, we represent the weights and the marked
triples of Theorem~\ref{th:Laurentrealization} by pairs of endomorphisms of a
finite direct sum.}

First take a finite list of objects, arrows
and marked triples. Let $V$ be the sum of
the objects, including separate copies of
the three positions of every tested triple.
Use one additional fixed object of positive
weight if necessary. If all weights on the
whole category are zero, the zero functor
and Theorem~\ref{th:centralfield} already
give the conclusion. Put
\[
                     a=w(V)>0,\qquad A=\operatorname{End}(V).
\]

This is a unital $K_1$-algebra. Include in
a finite list the following pairs of
endomorphisms $d,\bar d$ with assigned
fractions $p_d,p_{\bar d}$.
\begin{enumerate}
\item Take the projector onto a specified
summand and its complement, with fractions
the respective weights divided by $a$.
\item For each marked triple
$V'\xrightarrow f V''\xrightarrow g V'''$
let $D$ be the endomorphism of the three
positions with entries $f,g$ in their
respective arrow positions and zero
elsewhere. Take $d$ equal to $D$ there
and zero on the remaining summands,
$\bar d$ equal to $D$ there and identity
on the remaining summands. Use
$p_d=w(V'')/a$ and $p_{\bar d}=1-p_d$.
\end{enumerate}
For every such pair
\begin{equation}\label{eq:ringtest}
        d\bar d=\bar d d=0,\qquad
                     p_d+p_{\bar d}=1 .
\end{equation}
In the second case $gf=0$ and
$w(V'')=w(V')+w(V''')$ by exactness
of the tested triple upon evaluation.

Take one copy of $V$ in each argument of
$H_n$ and divide lengths by $a^n$. There
are $n$ commuting actions of $A$, with
central scalars $K_1$ agreeing. For a list
$d_j$ of tests, choosing either member of
each pair in \emph{distinct} positions,
let $M$ temporarily denote this length-one
object. We have
\begin{equation}\label{eq:testindep}
              \ell\left(M\big/\sum_j d_jM\right)
                                  =\prod_j(1-p_{d_j}).
\end{equation}
Indeed after one such quotient a projector
leaves the complementary sum. The cokernel
of $D$ on the three terms is naturally the
sum of the first and third terms.

It has
the first term from the missing incoming
arrow there, the third from the cokernel of
$f$ via $g$, and zero from surjectivity of
$g$ into the last term. These identifications
use exactness in that argument and are
natural in all the other arguments. Include
the remaining summands for $d$ and omit
them for $\bar d$. Thus the quotient amounts
to replacing the chosen argument by an
object of weight $a(1-p_{d_j})$. Successive
quotients give~\eqref{eq:testindep} by
\eqref{eq:multioperation}. The reasoning
does not require any of the triples to
split in the category of operations.

The upper bounds in~\eqref{eq:testindep} alone imply equality for all such
lists. Suppose the first several tests give a quotient $N$ of length $h$
equal to the corresponding product. The next pair $d,\bar d$ acts on $N$
since both operators commute with the preceding tests. Applying the bounds
separately to the two extended lists gives
\[
 h\le\ell(N/dN)+\ell(N/\bar d N)
       \le h(1-p_d)+hp_d=h ,
\]
where the first inequality uses
$\bar d N\subset\ker d$. Thus both bounds are attained. The induction starts
with the empty list. Only one of the zero products
in~\eqref{eq:ringtest} is needed for this
deduction.

\subsection{The algebra of expressions}\label{sub:generic120-2}

\sectionopening{In this subsection, we use the commuting actions of
Proposition~\ref{prop:oneLaurent} to construct a permutation-invariant rank
satisfying~\eqref{eq:testindep}.}

Use the same uncountable set $\Xi$ as for
$Q$. Take the $L$-algebra generated by
$Q$ and a copy $A_s$ of $A$ at each
$s\in\Xi$, agreeing on $C$ and $K_1$
respectively with $L$. The copies commute
for distinct sites and each commutes with
$Q$. Adjoin units $u_\pi$ for finitary
permutations, with their group law, commuting
with $Q$ and permuting the copies by
conjugation; denote the resulting algebra
by $\mathfrak A$.

Explicitly take the
tensor over $L$ of $Q\otimes_C L$ with
the factors $L\otimes_{K_1} A_s$ using
units outside finite sets, and form its
group algebra with multiplication
$(a u_\pi)(b u_\rho)=a\pi(b)u_{\pi\rho}$
for the permutation of these new factors
alone. The analogous algebras on finite
sets of new sites are subalgebras by the
injections on tensor products over a field
and the direct sum over group elements.

On the whole algebra use simultaneous
relabeling by any permutation of $\Xi$.
This acts on $Q$ by the given action,
on the copies by changing sites, on $u_\pi$
by conjugating its index and trivially on
$L$. It is well defined since the centre
of $Q$ is fixed by~\eqref{eq:centralfixed}.
A displayed support of an expression consists of the indices of the new
copies that occur in it, including those moved by its permutation symbols,
together with a countable union of supports of coefficients in $Q$.
Disjoint displayed supports give commuting
expressions. An injection of sites acts
on expressions by extending to a permutation
on the displayed support, just as for $Q$.

\begin{lemma}\label{lem:testranks}
There is a normalized matrix rank (compare \cite{Mal80}, \cite{Sch85}) on
$\mathfrak A$ invariant under simultaneous
relabeling and satisfying~\eqref{eq:testindep}
for all finite lists on distinct new sites.
Here the left side of~\eqref{eq:testindep}
means one minus the rank of the horizontal concatenation of the matrices for the given tests.

We require nonnegativity, zero at
zero, rank one on the unit, monotonicity
under multiplication on either side,
additivity on direct sums and the lower
bound on block triangular matrices by the
sum on their diagonal. Among all such ranks
one may maximize the kernel dimensions
\[
          k_B=\#\{\text{columns of }B\}
                                   -\operatorname{rk}B
\]
successively for a fixed well order of all
finite matrices $B$.
\end{lemma}
\begin{proof}
For a finite set of new sites $S$ take
the sum, over bijections from the positions
$1,\ldots,|S|$ to $S$, of copies of
$H_{|S|}(V,\ldots,V)$. In each summand let
the copies of $A$ act according to the
bijection and let $Q,L$ act by
Proposition~\ref{prop:oneLaurent}. Permuting
bijections by composition on the left,
using identity maps between the copies,
gives the required units. Normalize the
length of the sum to one.

Matrix image
lengths satisfy the rank axioms. For
triangularity project off the last block
and include in the kernel on the image the
image of that last diagonal block. All
requirements for~\eqref{eq:testindep} on
the included sites hold on each summand,
hence after summing and dividing length by
the real factor $|S|!\,a^{|S|}$. The
characteristic imposes no restriction on
this division.

Given a matrix and a relabeling, take $S$
containing all the new sites displayed before
and after. On these sites the change is
implemented by a permutation of $S$, since
a bijection between subsets of equal size
extends to one. The relabeling of the old
entries of the matrix is simultaneously
implemented by an old unit of $Q$, by the
operator axioms in
Section~\ref{sec:operatorrings}. Each
implementation commutes with the other
part of the expression, hence the ranks
agree. Take the ultralimit along a filter
containing the tails on finite sets $S$,
extended to an ultrafilter. Every matrix is
eventually included and every finite identity
is eventually an identity in these subalgebras.
This gives a rank with all the asserted
properties.

The rank on a matrix lies between zero and
the smaller of its two dimensions by
factorization through the two identities.
The conditions just imposed are closed in
the product of the resulting compact intervals,
so the admissible families of ranks form a nonempty
compact set. At each step retain the closed
subset maximizing the next $k_B$, taking
intersections at limit stages. Compactness
leaves a nonempty set at every stage including
the final one.
\end{proof}

Fix such a maximizing rank. It is realized
on an actual $L$-linear space $M$ with
specified subspaces and dimension, with
$\mathfrak A$ acting on the left. Indeed
apply Lemma~\ref{lem:rankrealize} in its
first case. The proof preceding that lemma
from~\eqref{eq:lineardim} used only the rank
axioms just imposed, and works for a
noncommutative algebra over the central
field. The formal linear terms here allow
left coefficients in $\mathfrak A$ in their
displayed order. The solution spaces are
linear over the central $L$. A specified subspace, which we
also call a system, is an image under
coordinate projection of a matrix kernel.

Write $\ell$ for its dimension, so $\ell M=1$. In particular dimensions detect inclusions,
and relabeling preserves all equalities and
dimensions of the systems. In formulas such
as~\eqref{eq:testindep}, quotient dimension
can equally be computed on this space
since the sum of the images is the image of the block matrix formed by
horizontal concatenation.
No claim of a faithful representation of
the entire algebra of expressions is
needed.

\section{Independence for projected kernels}\label{sec:ringindep}

\sectionopening{In this section, we prove that the dimensions of projected
kernels multiply on disjoint supports for the rank chosen in
Lemma~\ref{lem:testranks}.}

A point of a projected kernel is obtained by solving for auxiliary variables.
After restriction to a subspace the solutions for those variables might no
longer lie in the subspace. We use maximality of the kernel dimensions to
prove the necessary exactness and show that the rank identities for the
marked triples persist.

\subsection{A criterion for restriction}\label{sub:generic121-1}

\sectionopening{In this subsection, we use the maximality in
Lemma~\ref{lem:testranks} to prove exactness of restriction to a subspace and
passage to its quotient.}

For $U\subset M^n$ a specified subspace
write $t=\ell(U)$. Choose an injection of
$\Xi$ into the complement of the countable
displayed support of $U$. It can fix any
further countable list disjoint from that
support, by uncountability. Use the copied
expressions by this injection on $M^n$,
acting in each coordinate. Every one preserves
$U$, since it commutes with every coefficient in the defining matrix and can
be applied simultaneously to the auxiliary variables before projection. Thus
it acts on $U$ and on $M^n/U$.

Each of the two nonzero spaces gives matrix
ranks for $\mathfrak A$ after normalizing by
its dimension. On $U$ compute dimensions by
restriction and on the quotient by taking
full inverse images and subtracting the
appropriate number of copies of $t$. All
systems have such descriptions in $M$. For
restriction impose membership in $U$ on
each free and auxiliary variable. For a
quotient require the defining equations
to take values in $U$ and quantify over
all representatives of the auxiliary variables.
Consequently the matrix ranks have the
ordinary product, sum and triangular
inequalities by dimensions of images on
these spaces.

For instance dimensions of
kernel and image add in the quotient by
lifting the kernel as the preimage of the
powers of $U$ in the target and applying
rank-nullity before the quotient. The
normalized ranks are invariant under
relabeling. On any given list of matrix
entries one can implement the relabeling
on their copied supports by a permutation
of $\Xi$ fixing the support of $U$, since
the copied supports and their images are
countable and disjoint from it. Apply
invariance in the original space to these
descriptions.

\begin{lemma}\label{lem:ringrestriction}
Suppose~\eqref{eq:testindep} holds on both
nonzero parts for the normalized ranks.
Then both normalized families of kernel dimensions agree with the maximizing
family. For any system $P'$ in $l$ free
variables defined using the copied expressions,
evaluation of this system gives an exact
sequence of spaces
\begin{equation}\label{eq:ringrestriction}
        0\to P'(U)\longrightarrow P'(M^n)
                     \longrightarrow P'(M^n/U)\to0 .
\end{equation}
\end{lemma}
\begin{proof}
For any matrix $B$ write $k_B^+,k_B^-$
for the normalized kernel dimensions on
the two parts. Then
\begin{equation}\label{eq:ringmaximal}
                n k_B\le t k_B^+ +(n-t)k_B^- ,
\end{equation}
omitting zero parts.

Indeed the kernel on
$M^n$ maps to the kernel on the quotient
with kernel equal to the restricted one.
Its length is $n k_B$ by relabeling, using
a permutation agreeing with the injection
on the supports of $B$. By the hypothesis
the normalized ranks satisfy every constraint
of Lemma~\ref{lem:testranks}. At the first
matrix in the well order each normalized
kernel dimension is at most the maximum.
Thus~\eqref{eq:ringmaximal} forces equality
for each nonzero part. At any later matrix
the same argument applies since all earlier
values agree, also at limit stages. This
proves the first assertion.

Equality in~\eqref{eq:ringmaximal} gives
surjectivity of the map of kernels, since
the image has full dimension in the quotient
kernel. For $P'$ given by projecting one
such kernel, this gives surjectivity on
$P'$ by first lifting the whole solution.
The restricted $P'(U)$ injects into the
middle space and maps to zero on the right.
Its dimension is exactly the difference of
the other two. Indeed subtract from the
three kernel dimensions those with the
retained free variables set to zero, again
using equality in~\eqref{eq:ringmaximal}.
Thus the image equals the kernel and
\eqref{eq:ringrestriction} follows.
\end{proof}

\subsection{Restriction to the image of a single endomorphism}\label{sub:generic121-2}

\sectionopening{In this subsection, we verify the hypotheses of
Lemma~\ref{lem:ringrestriction} first for the image of one of the
endomorphisms in~\eqref{eq:ringtest}.}

Take $U=dM$ in one new site, moving the
expressions into the remaining sites. For
this paragraph $d,\bar d$ are the two
operators at that site. By~\eqref{eq:ringtest}
and~\eqref{eq:testindep} for one site,
\[
                dM=\ker\bar d,\qquad
                       \bar d M=\ker d .
\]
For the copied action the two parts are
therefore isomorphic to $M/\bar d M$
and $M/dM$. Each satisfies the normalized
test condition whenever it is nonzero.
Indeed in a quotient by $dM$ simply add
$d$ as a further test on its own site,
giving the extra factor $1-p_d$ which
is precisely the normalization divisor.
The argument for $\bar d$ is identical.

Thus Lemma~\ref{lem:ringrestriction} applies
to both of these choices of subspace.
In particular
\begin{equation}\label{eq:ringonerestrict}
        P'(M)\cap(dM)^l=P'(dM)=dP'(M)
\end{equation}
for a system disjointly supported from that
site. The first equality is exactness at
the middle in~\eqref{eq:ringrestriction}.
For the second use surjectivity onto
$P'(M/\bar d M)$ and then the isomorphism
to $P'(dM)$ induced by $d$. One may fix
the displayed support of $P'$ under the
injection used in this calculation.

Now take tests $d_1,\ldots,d_j$ at distinct
sites outside the support of the same $P'$,
and put
\[
             J=\sum_i d_i M,\qquad
                          h=\prod_i(1-p_{d_i}).
\]
Then
\begin{equation}\label{eq:ringmanyrestrict}
  \begin{aligned}
       P'(M)\cap J^l &=\sum_i d_i P'(M),\\
       \ell\left(P'(M)\big/\sum_i d_i P'(M)\right)
                            &=h\,\ell(P'(M)).
  \end{aligned}
\end{equation}
Indeed quotient successively by the test
images, keeping the remaining test sites
and the support of $P'$ fixed. At each step
precompose the preceding injection with
one omitting the next test site and fixing
these remaining sites and this support.

For each nonzero quotient the criterion has
given the same maximizing family of kernel dimensions. This
determines dimensions of projected systems
by subtraction of two kernel dimensions.
Thus the preceding one-site argument applies
again. The maps on $P'$ are surjective.
All subspaces
and quotient tests at a later step are still
represented by systems in the original $M$
using the inverse-image descriptions, so
dimension still detects inclusion. By
\eqref{eq:ringonerestrict} the new kernel
is the next test image on the preceding
$P'$-space.

Lifting generators through the
preceding surjection adds exactly the next
test image to the kernel on $P'(M)$. This
proves the first formula. At every step
the dimension is multiplied by $1-p_{d_i}$
since the normalized kernel dimensions are unchanged.
If a quotient is zero the first formula
has already exhausted $P'(M)$ and $h=0$.
This proves the second formula including
that case.

\subsection{Arbitrary systems}\label{sub:generic121-3}

\sectionopening{In this subsection, we extend the restriction calculation to
arbitrary projected kernels and deduce the dimension formula
in~\eqref{eq:systemindep}.}

In the criterion for restriction now let
$U\subset M^n$ be arbitrary among the
systems. The moved tests have sites disjoint
from its support. Apply~\eqref{eq:ringmanyrestrict}
with $P'(M)=U$, $l=n$. Thus after dividing
by $t>0$ the tests on $U$ satisfy
\eqref{eq:testindep}. For the quotient use
\[
      \ell\left(M^n/(U+J^n)\right)
                      =nh-\ell(U/(U\cap J^n))=(n-t)h .
\]
Indeed $\ell(M/J)=h$ by the original tests
and the second subtracted dimension is
$th$ by~\eqref{eq:ringmanyrestrict}.
This is the required test on
the other nonzero part, so
Lemma~\ref{lem:ringrestriction} applies
without any additional assumption on $U$.

\begin{cor}\label{cor:systemindep}
For systems $U\subset M^n$ and $V'\subset M^l$
with disjoint displayed supports,
\begin{equation}\label{eq:systemindep}
                        \ell(U\boxtimes V')
                                 =\ell(U)\ell(V').
\end{equation}
Here the arrays have columns in $U$ and
horizontal vectors in $V'$.
\end{cor}
\begin{proof}
Choose the injection in the restriction
argument fixing the displayed support of $V'$,
and take $P'$ defining $V'$. Evaluation on
$M^n$ gives arrays with horizontal vectors in $V'$.
By~\eqref{eq:ringrestriction} the additional
condition of columns in $U$ gives exactly
$P'(U)$, since the auxiliary variables can also be chosen in $U$. Its
dimension is $\ell(U)\ell(V')$ since the normalized kernel dimensions on $U$
are unchanged, and the dimensions of projected kernels are differences of
kernel
dimensions. If $\ell(U)=0$ both sides vanish.
\end{proof}

\section{The extension and its projective modules}\label{sec:Laurentextension}

\sectionopening{In this section, we complete the proof of
Theorem~\ref{th:Laurentrealization} by passing from finite collections of
morphisms to a single functor into projective modules.}

\subsection{Implementing the permutations}\label{sub:generic122-1}

\sectionopening{In this subsection, we use Corollary~\ref{cor:systemindep} to
extend the operator ring while preserving the action of permutations on
countable families.}

We apply the construction of Section~\ref{sec:flagoperators} in the presence
of the original operator ring $Q$. Take the systems of
Section~\ref{sec:ringindep} as the specified subspaces of finite powers of
$M$. By invariance of the matrix rank and
\eqref{eq:lineardim}, simultaneous relabeling
preserves the dimensions, all inclusions
and all the linear subspace operations.
Each system has a countable displayed
support.

Before completing, any given permutation
$\sigma$ fixing a countable $D\subset\Xi$
pointwise is implemented on any finite
list of systems by one invertible graph
supported off $D$. Indeed represent each system as the projection of the
kernel of a finite matrix. For the
new sites used including supports of the
permutation symbols take a finitary permutation
$\pi$ fixing $D$ and agreeing with $\sigma$
on that finite set. This is possible by
closing the partial bijection off $D$.
For all coefficients in $Q$ occurring in the matrices
use an implementing unit $v$ in $Q$ with
support disjoint from $D$.

Then $v u_\pi$
conjugates the matrix entries to the relabeled
entries, since the new permutation acts
only on the new factors and commutes with
the whole original ring. This applies also to
permutation symbols, whose indices are
conjugated by $\pi$. The graph of $v u_\pi$
has the required support. Acting by this
operator on every variable, including the auxiliary variables before
projection, implements the simultaneous permutation of the systems.

Complete the specified spaces for the distance
\[
    \partial(U,V')=\ell(U)+\ell(V')-2\ell(U\cap V')
\]
and take the countable rank ultrapower as
in Section~\ref{sec:flagoperators}. Finite sums, intersections
and projections are continuous by the
dimension-gap inequalities of the proof of
Lemma~\ref{lem:rankrealize}, first for nested
subspaces and then using intersections.
Formula~\eqref{eq:systemindep} applies to
approximants with disjoint displayed supports,
hence to completed subspaces with disjoint
stabilizer supports. Indeed, keeping the prescribed supports fixed, first
move the other indices of the first countable family away from the second
support.

Then move the other indices of the second family away from the entire first
family after this permutation.
The same argument applies to the countable
unions in the ultrapower. This uses only
countability of the supports in $Q$.
For exact implementation there, at index
$n$ approximate the first $n$ representatives
of the requested list to within $1/n$ by
systems. The preceding implementation sends
these systems to their exact relabelings,
so the error for those representatives is
at most $2/n$. The implementing graphs and
inverse graphs give inverse maps in the
ultrapower, with support contained in the
countable union disjoint from $D$. The
resulting space is complete by the subsequence
calculation in Section~\ref{sec:flagoperators}.

Full systems of $b$ by $b$ matrix units for
each $b$ are supplied by $Q$ as in
Section~\ref{sec:operatorrings}. Their images
again split the unit into $b$ equal dimensions.
One can move all these graphs off any
given countable set by injection of sites.
These are precisely the hypotheses of
the complement argument starting with
\eqref{eq:simplecompress}. In particular
for rational $0\le c\le1-\ell(U)$ that argument reduces the dimension of the
intersection of a candidate complement of length $c$ with $U$ from $t$ to at
most $t-t^2/2$. Then the successive
improvements with summable errors there
produce exact complements, also in every
finite power. None of these steps uses any
flag estimate.

By the endomorphism construction of
Section~\ref{sec:flagoperators}, maps with
specified graphs now give an operator ring
$R_V$. Indeed complements give inner inverses,
graph distance is twice rank distance,
\eqref{eq:systemindep} on graphs gives
commutation and multiplicativity of rank on
disjoint supports, and the units just
constructed implement permutations even
on countable lists. The action on graphs
contains the original action of $Q$ by
the constant systems, equivariantly.

This
is a unital map and retains all matrix
ranks by the rational comparison in
Section~\ref{sec:centralfield}. In particular
it is an extension. The field $L$ acts
centrally, since its graphs have empty
support, with the prescribed agreement on
$C$. The lengths of images of matrices
over $\mathfrak A$ on the unit agree with
their original dimensions by the identification
of specified subspaces with projectives at
the end of Section~\ref{sec:flagoperators}.

\subsection{Returning to the prescribed lengths}\label{sub:generic122-2}

\sectionopening{In this subsection, we recover the prescribed short exact
sequences from the ranks in~\eqref{eq:testindep} and remove the normalization
of the lengths.}

\begin{lemma}\label{lem:Laurentfiniteexact}
Let $P',P'',P'''$ be finite projective right modules over
an operator ring with its faithful additive length $\ell$.
Suppose that
\[
     P'\xrightarrow{f}P''\xrightarrow{g}P''',\qquad
     gf=0,\qquad \ell(P'')=\ell(P')+\ell(P''').
\]
On $P'\oplus P''\oplus P'''$ put $d(u,v,w)=(0,fu,gv)$.
Then the sequence
\[
       0\longrightarrow P'\xrightarrow{f}P''
          \xrightarrow{g}P'''\longrightarrow0
\]
is exact if and only if $\operatorname{rk}d=\ell(P'')$.
\end{lemma}
\begin{proof}
The image of $d$ is the direct sum of the images of $f$
and $g$ in their respective summands. Hence
\[
  \operatorname{rk}d=\operatorname{rk}f+\operatorname{rk}g
       \le \ell(P')+\ell(P''')=\ell(P'').
\]
Exactness gives equality.

Conversely, equality implies
$\operatorname{rk}f=\ell(P')$ and
$\operatorname{rk}g=\ell(P''')$. Thus $\ker f$ and
$\operatorname{coker}g$ have length zero and vanish.
Moreover $\operatorname{im}f\subset\ker g$, and
the quotient has length
$\ell(P'')-\operatorname{rk}g-\operatorname{rk}f=0$.
Faithfulness gives equality of these two submodules.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:Laurentrealization}]
At a single unused site take the copy of $A=\operatorname{End}(V)$.
By~\eqref{eq:testindep} the projectors onto the specified
summands give projective modules of lengths $w(M)/a$.
Use the corresponding corners for morphisms and the
inclusion and projection identities to identify repeated
copies. For a marked triple, the second test gives
\[
    \operatorname{rk}d=\frac{w(V'')}{a}
                     =\frac{w(V')+w(V''')}{a}.
\]
Here $d$ is zero on the other summands and $gf=0$.
Lemma~\ref{lem:Laurentfiniteexact} therefore gives exactness.

All the ring identities hold, so the corresponding identities
for morphisms and scalars hold as well. Apply the scaling functor
of Section~\ref{sec:operatorrings} with
multiplier $a$. It preserves every split
sequence, hence the sequences now obtained
in projectives. It also preserves the
central scalar action. This realizes the
whole finite list at the specified lengths.

Take the directed set of finite lists,
including the objects and maps needed for
each requested identity or marked triple,
and an ultrafilter containing every set of indices above a fixed finite list.
At each index embed every object on the
list as a summand of a free module of size
$\lceil w(M)\rceil$, possible by
Lemma~\ref{lem:operatorlength}. Use one
inclusion and retraction there for every
occurrence of this object. In particular
each arrow, composed with the source
retraction and target inclusion, now has
fixed matrix size. Use zero matrices at indices where the required data have
not yet been specified.

Take the full rank quotient of the $R_V$
and use Lemma~\ref{lem:keepentries} with
the old ring $Q$. We obtain an operator
ring $\widehat Q$ with an extension from
$Q$ and a rank-preserving embedding of
the quotient. Use the latter embedding on
the matrices. The central copies of $L$
give a central copy in $\widehat Q$ agreeing
on $C$ with the former extension.

Every
given object has its prescribed length by
the matrix rank formula for the quotient,
and every given equation holds since it
holds on a final segment. This includes the equations
for identities, composition, addition and
$K_1$-linearity, and the corner conditions
for every arrow. Thus the matrices give the
claimed additive functor into projectives.
Each specified short sequence remains exact
by the zero composite and the two ranks
just proved.
\end{proof}

The two embeddings in the last paragraph
serve different purposes. The new functor
is constructed with central scalars, and the
equivariant extension retains $Q$
for later uses of the operator axioms. We
assert agreement of the two embeddings on
central constants. For a fixed countable
list of additional old matrix entries
Lemma~\ref{lem:keepentries} allows agreement
on their common countable support, when
they occur as the corresponding constant
arrays. The proof does not identify every
constant array with its retained version
after arbitrary changes of scale and
presentations.

\section{Two cohomology ranges on the generic fibre}\label{sec:realizedranges}\label{part:generic19}

\sectionopening{In this section, we prove uniform vanishing for large
positive and negative twists on $B$ and deduce the factorization in
Corollary~\ref{cor:realizedfactors}.}

We apply Theorem~\ref{th:cohfactor} to the sheaves associated with
the common projective modules. The same bounds must hold after
each permitted change of realization.

\subsection{The endpoint of the negative range}\label{sub:generic123-1}

\sectionopening{In this subsection, we extend the estimate
in~\eqref{eq:nilambient} to the endpoint $n=0$ by allowing a globally
generated line bundle.}

Write $D_B=d-s=\dim B$ by
Lemma~\ref{lem:dominantrow}. For the balanced
ambient system the second line of
\eqref{eq:nilambient} holds also for $n=0$.
Indeed the estimate in the proof of
\eqref{eq:firstnegative} works with an
arbitrary generated line $T'$ in place of
the very ample line there: for
every coherent $V$ on $P$ one has
\[
      h^i(P,V(-lT'))=O_{V,T',i}((1+l)^i)
                                 \qquad(l\ge0).
\]
Choose a section injecting on $V$ as in
the proof of~\eqref{eq:sectbound}, possible
since $T'$ is generated. The zeroth cohomology
is bounded by injection. For $i>0$ bound each
increment by the $(i-1)$st cohomology of
the corresponding twist of the fixed
quotient by this section. Summation and
induction on $i$ give the bound without
a dimension-drop assumption.

For an internal line $L'$ take $T'=jT$, $0\le j\le s$, and $l=q_e$.
By~\eqref{eq:frobtwist} the bound on
$H^i(P,G_e(L')(-jT))$, divided by $q_e^d$,
tends to zero for $i<d$. Thus
$H^i(P,\mathcal I^{L'}(W)(-jT))=0$ in those
degrees by~\eqref{eq:ambientfamily}.
The
parameter resolution puts this term in
degree $-j$, giving vanishing below $d-s$
on the special layer. Now apply
\eqref{eq:nilbounds} to the pair filtration.

\subsection{The high graded module}\label{sub:generic123-2}

\sectionopening{In this subsection, we construct $E_\alpha(N)$ from the
projectives of Theorem~\ref{th:Laurentrealization} and compute its cohomology
by finite complexes.}

Fix an arc $\alpha$ and an auxiliary module
$N$ as in~\eqref{eq:auxtail}. For $n\ge c_+=s+1$
take, in the functor of
Theorem~\ref{th:Laurentrealization}, the
objects for the ambient systems
$\mathcal S_P(nH)$ of
Section~\ref{sec:highpresentation}. Denote
the resulting finite projectives by $L_n(N)$,
suppressing the arc. They are in one category
of right $\widehat Q$-modules with central $K_1$.
Include all scalar multiplications between
these twists. For a further ordinary realization
we allow any additive functor on \emph{all}
finite projectives of $\widehat Q$ into
modules with compatible action of $K_1$,
carrying those scalar arrows by the specified
field action. We use the same notation in
such a realization. It preserves all the
split exact sequences in the projectives.

Let $y_1,\ldots,y_g$ be embedding coordinates
of $H$. Consider the high graded module
\begin{equation}\label{eq:realizedhigh}
                       \bigoplus_{n\ge c_+} L_n(N).
\end{equation}
It is a module over the homogeneous coordinate
ring of $P_{K_1}$, with the given further
coefficients commuting. Indeed every scalar
equation, its products and the relations
of the homogeneous ideal hold as arrow
identities at each level and input pair,
hence in the common realization.

Let $F^+$ be the sheaf of this module. For
the chosen generators $a_\nu$ of $H-T$
we have as maps
\[
                  a_\nu u_i=\alpha_i\,a_\nu u_0
                                   \qquad(i>0)
\]
by the parameter relations on the systems
and the identification of $x$ in
Proposition~\ref{prop:oneLaurent}. After
sheafification cancel a generating $a_\nu$
locally. Thus the ideal of~\eqref{eq:movingparameter}
annihilates the sheaf. On the leading chart
these are exactly the equations defining
\[
         B_\alpha=B\times_{\Spec\kappa}\Spec K_1 ,
                          \qquad t_i\longmapsto\alpha_i ,
\]
as a closed subscheme of $P_{K_1}$.

All their
common zeros are on that chart. Hence
$F^+$ is the closed direct image of a sheaf
on $B_\alpha$. Denote by $E_\alpha(N)$ its
pushforward to $B$. Both maps out of
$B_\alpha$ are affine and a twist from $P$
has the same cohomology by either calculation,
using the affine cover comparison. This
construction on $B$ makes no assertion that
ordinary stalks of the pushforward to $P$
vanish at all points over special parameters.

\begin{theorem}\label{th:realizedranges}
With these conventions one has naturally
\begin{equation}\label{eq:realizedranges}
 \begin{aligned}
      L_n(N)&=H^0(B,E_\alpha(N)(nH))
                                      &&(n\ge c_+),\\
      H^j(B,E_\alpha(N)(nH))&=0
                                      &&(n\ge c_+,\ j>0),\\
      H^j(B,E_\alpha(N)(-tH))&=0
                                      &&(t\ge b_L,\ 0\le j<D_B).
 \end{aligned}
\end{equation}
Thus the two estimates~\eqref{eq:pairvanish}
hold with $c_*=\max(c_+,b_L)$ independently
of the tuple, $N$, the list of events,
the scale and the ordinary realization.

All cohomology groups at each integer twist
are finite projectives before the further
ordinary realization, and are computed by
finite complexes of the given high terms
also after that change.
\end{theorem}
\begin{proof}
For every positive integer $l$ use the
Koszul cochain construction in the $y_i^l$,
starting at external twist $nH$. On a subset
$I$ take the ambient system at $(n+l|I|)H$
with auxiliary module $N$. The differential
to a larger subset by an index $i$ is
multiplication by $y_i^l$ with its Koszul
sign, acting on the first factor. For
$n\ge c_+$ the full augmented complex is
exact at every nonnegative inner degree
$\nu$ before applying the operation. Indeed
its terms there, before tensoring by $N_\nu$,
are
\[
           H^0(P,\mathcal M_\alpha^0(\OO_P;W,X)
                                   ((n+l|I|+\nu)H)).
\]

The omitted multiplicity of copies is one
per subset. All the sheaves here are acyclic
in positive degrees by~\eqref{eq:nilambient},
and the sheaf complex contracts locally.
The finite \v{C}ech double complex proves
exactness on sections, which persists after
tensoring by $N_\nu$.

By Proposition~\ref{prop:multioperation}
we can and do mark the triples from each
such complex, for all $n\ge c_+$ and $l$.
Apply Theorem~\ref{th:Laurentrealization}.
Thus the complex with terms $L_{n+l|I|}(N)$
is exact. It stays exact in the further
ordinary realization by splitting in the
category of projectives. Now let $l$ increase
by one, multiplying the summand at $I$ by
$\prod_{i\in I}y_i$. These are maps of
complexes. Take the direct limit in ordinary
modules, after the indicated change if one
is used. As in Lemma~\ref{lem:sectionregular},
on nonempty subsets this localizes at the
corresponding products, taking the piece
of degree $n$. At the empty set we have
the constant module $L_n(N)$. The exactness
of the limit gives the first two lines of
\eqref{eq:realizedranges} by the augmented
\v{C}ech calculation.

For $n$ now arbitrary take
$l\ge\max(1,c_+-n)$ and set
\begin{equation}\label{eq:realizedcomplex}
 C^p_{n,l}(N)=
     \bigoplus_{|I|=p+1}L_{n+l|I|}(N),\qquad
          0\le p<g ,
\end{equation}
with the same cochain differential.
This computes $R\Gamma(B,E_\alpha(N)(nH))$.
Indeed the sheaf resolution by the nonempty
subsets is exact locally by the same
contraction, and these terms are acyclic
by the first part. The maps for increasing
$l$ extend the identity at the omitted
position. Hence a common sufficiently
large $l$ computes the maps on cohomology
for any finite diagram of twists and
homogeneous maps commuting with the
coordinates. Kernels, images and quotients
of the finite projective terms are still
finite projectives by regularity, and all
the short exact sequences they give split
there. This explains in particular the
assertion about a further ordinary realization.

Suppose $n=-t$, $t\ge b_L$. Before the first
operation, in an inner degree $0\le\nu\le b_L$
the complex with the same nonempty subsets
has cohomology
\[
       H^p(P,\mathcal M_\alpha^0(\OO_P;W,X)
                            ((-t+\nu)H))\otimes_k N_\nu .
\]
This uses the very same acyclic resolution
argument, now by~\eqref{eq:nilambient} since
$-t+l|I|+\nu\ge c_+$. These groups vanish
for $p<D_B$, including when $t=\nu$, by the
endpoint proved above. If $D_B>0$ this is
exactness starting with an injection at the
singleton term and continuing through degree
$D_B-1$. Thus
Propositions~\ref{prop:testprefix}
and~\ref{prop:multioperation} apply. Mark
the resulting triples simultaneously for
all these $t,l$. After realization and any
further change as above we obtain the same
initial exactness in~\eqref{eq:realizedcomplex}.
For $D_B=0$ there is no test to make. This
proves the last line of~\eqref{eq:realizedranges}.
\end{proof}

\begin{cor}\label{cor:realizedfactors}
For any prescribed lower bound on the
$d_l$, a single list of scalar sections
and degrees in~\eqref{eq:uniformfactors}
works for the $E_\alpha(N)$ in every one
of the indicated ordinary realizations.
These sheaves are flat near $Y_B$.
\end{cor}
\begin{proof}
Apply Theorem~\ref{th:cohfactor} with the
constant just obtained. The factorizations
are made over $B$, forgetting the additional
coefficients. In particular we do not
transport a choice of splitting through
the functor on projectives.
\end{proof}

\section{Compact coefficients and arbitrary twists on the fibre}\label{sec:realizedcompact}

\sectionopening{In this section, we extend the construction of
Section~\ref{sec:realizedranges} to coherent coefficients with compact
support and identify the resulting sheaves as tensor products.}

Keep the same first realization. Write
$U_B$ for the restriction to $B$ of a
coherent $U$ on $P$. We first use $U$
on $C_\xi$, allowing all coherent modules
on any one such closed scheme, and also
the ambient sheaf $\OO_P$. Denote the
sheaf obtained by the procedure of
Section~\ref{sec:realizedranges} on a high
ray for $U$ by $E_\alpha(U,N)$, with no
projection, and the one with a sending
event $A$ by $E_\alpha(U,A,N)$. The latter
notation is used only for compact coefficients.

We include the projection, inclusion and
retraction and the identities relating them,
as well as all the scalar maps and tests
used below, in the common diagram. In
particular the notation gives a direct
summand of $E_\alpha(U,N)$. The projection
for the empty event has image zero and on the full
event this gives the whole sheaf.

More generally, $E_\alpha(U,N)$ is available for
all compact coefficients by the unprojected
calculation at the end of
Section~\ref{sec:incoperation} and the
presentations of Section~\ref{sec:highpresentation}.
In particular one may use a coherent sheaf
annihilated by a thickening of $Y_P$ without
choosing a sheet on the whole support.

\subsection{Changing the starting line}\label{sub:generic124-1}

\sectionopening{In this subsection, we show that changing the initial twist
in the construction of Theorem~\ref{th:realizedranges} has the expected
effect on the associated sheaf.}

One can start with twists $G+nH$ for any
line $G$ on $P$. Choose $n$ from a sufficiently
high ray by Section~\ref{sec:uniformarc}.
The proof of the positive assertion of
Theorem~\ref{th:realizedranges} works on
this ray, also for a compact coefficient.
Indeed the same coordinate powers at
nonnegative internal degrees use only
acyclic terms, and passing to compatible
direct summands preserves exactness. The
parameter equations are still the ones
used there. We show that the resulting
sheaf is the twist by $G$ of the one
obtained for $G=0$.

Choose $c$ sufficiently large that $cH+G$
and $cH-G$ are generated and the products
of their sections are represented by
polynomials of degree $2c$ in the embedding
coordinates. For the latter use high
vanishing on the homogeneous ideal sheaf,
as in Lemma~\ref{lem:uniformarc}. For
generating sections $f$ of $cH+G$ and $f'$
of $cH-G$, multiplication gives a forward
and a reverse arrow between the two rays,
each of shift $c$. Starting later on either
ray does not change a homogeneous localization.
Both composites are multiplication by $ff'$
by the scalar identities. On the open where
$ff'$ generates, divide the two maps by $f$
and $f'$ in the corresponding line twists.

The resulting maps are mutually inverse and
independent of the choices on overlaps,
since composing either forward arrow with
the same reverse arrow gives the indicated
product, also for a different forward
section. This proves the assertion. The
same argument with cross products proves
compatibility with all multiplications,
since they commute on the given systems.

For any fixed twist $G$ take $l$ large
enough to use $G+l|I|H$ on every nonempty
subset $I$. Then~\eqref{eq:realizedcomplex}
with these twists computes the cohomology
of the twist by $G$ in the three cases
above. In particular it computes all the
cohomology maps for the chosen compact
morphisms. This includes the arrows to and
from any of the given summands. For a fixed
finite list of coefficients and twists
one $l$ works independently of the arcs,
events, scale and auxiliary modules. This
only asserts uniformity for the high terms
used to compute cohomology. Denominator
clearing in an individual matrix may
require further choices.

\subsection{The tensor comparison}\label{sub:generic124-2}

\sectionopening{In this subsection, we identify the scalar maps and the event
projections under the isomorphism of Proposition~\ref{prop:realizedcompact}.}

\begin{prop}\label{prop:realizedcompact}
For compact coefficients there are natural
isomorphisms
\begin{equation}\label{eq:realizedcompact}
      E_\alpha(U,N)\simeq
                   E_\alpha(N)\otimes_{\OO_B} U_B
\end{equation}
on $B$ with their commuting coefficient
actions, also after any of the ordinary
changes above. Scalar maps, restrictions
and the indicated compact arrows give
the corresponding maps of this formula.
The sending projections are
idempotents on these tensors. They are
natural under maps with the same continued
choice of sheet and satisfy the translation rule
\eqref{eq:wordshift} on common parts.
\end{prop}
\begin{proof}
Use the two successive kernels of
Proposition~\ref{prop:highpresentation}.

All maps in that presentation commute
with multiplication in the outside degree.
Include its short sequences at all the
high twists. The resulting sequence of
graded tails is a presentation after
realization, also after changing ordinary
coefficients. Sheafify it over $P_{K_1}$;
this is right exact since homogeneous
localization is exact. The ambient terms
are sums of the corresponding twists of
$F^+$ from Section~\ref{sec:realizedranges}.
The matrix is the same scalar matrix, now
over $K_1$. Indeed its polynomial coordinates
were multiplied as scalar sections, and
the series coefficients were evaluated at
the pair endomorphism. The latter action
is the Laurent scalar action by
Section~\ref{sec:oneLaurent}.

Over $K_1$ the scalar matrix presents the
pullback of $U_B$ on $B_\alpha$, viewed on
$P_{K_1}$, since inverting $x$ removes the
discarded torsion in $G_\alpha(U)$. By right
exactness of tensor product, the cokernel
after realization is precisely the tensor
of this sheaf with $F^+$. These two factors
are killed by the ideal of $B_\alpha$, so
one may compute over $B_\alpha$. On pushing
to $B$ this gives~\eqref{eq:realizedcompact}.
For example on a scalar affine ring $R$ of
$B$ the isomorphism uses
\[
 e\otimes(c\otimes u)\longmapsto ce\otimes u,
 \qquad e\otimes u\longmapsto e\otimes(1\otimes u)
\]
between tensor over $K_1\otimes_\kappa R$
with the extended module and tensor over
$R$ with the original module.

By the refinements in
Section~\ref{sec:highpresentation}, two
presentations are compared on a common
one by maps over the identity, and every
map of models can be verified in this
way on the generator terms. In particular
the comparison on the cokernel is
independent of presentation and natural.
For a map from a line on $P$ to a compact
coefficient use generators for that line
in sufficiently negative degrees to lift
the map to the target cover. These generators
cover after restriction to $B_\alpha$.

On the ambient objects the maps given by
these generators are known scalar actions,
hence still cover after tensoring with
$F^+$. Thus such maps also give the stated
comparison. This includes the restriction
from the ambient datum to each chosen
closed subscheme. For maps defined only
after inverting $x$, lift after multiplying
by a common power of $x$ as at the end of
Section~\ref{sec:highpresentation}, then
divide by that Laurent scalar.

The finite equations of the sending
idempotents, their naturality and the
translation equations hold before
realization by Section~\ref{sec:incoperation}.
All therefore hold on the resulting tensors.
Here a restriction to a common closed
part is a map of compact coefficients,
so the argument applies also to the arrows
comparing the two choices of sheet there. Equivalently,
one may replace the source by the image of
a scalar map on the indicated common part
for this verification, including both
arrows through it.
\end{proof}

\subsection{Spreading supports and equations}\label{sub:generic124-3}

\sectionopening{In this subsection, we extend finite diagrams of sheaves on
the generic fibre to compact supports on $P$, preserving the projection
identities of Proposition~\ref{prop:realizedcompact}.}

Every coherent sheaf on $B$ supported on
$Y_B$ used here may be obtained from a
compact coefficient. In fact its annihilator
contains a power of the ideal of $Y_B$ by
noetherianity. Work on that same thickening
of $Y_P$ and then on the leading chart.
Choose a presentation on $B$ there by finite
sums of twists of the structure sheaf of
the thickening. Such a presentation is
obtained by taking generators and generators
of relations on the finitely many coordinate
charts and extending them after multiplying
by powers of the respective coordinates.
For each extension, lift section fractions
on a finite affine cover and kill their
differences on overlaps by a further common
power, as in~\eqref{eq:spreadmap}.

Now use~\eqref{eq:spreadmap} on the matrix.
The cokernel of the resulting matrix between
twisted sums on $P$ is compact and has the
prescribed restriction, since $u_0$ trivializes
$T$ on $B$ and the clearing polynomials are
units there. The argument also works with
a specified closed support in place of the
thickening. For closed subschemes one can
instead contract the ideal on the leading
chart from the parameter localization and
take schematic closure on $P$.

Contraction
commutes with restriction to principal
affine opens by clearing denominators.
The ideal obtained is coherent by
noetherianity. Adding a sufficiently high
power of the ideal of $Y_P$ does not change
its generic restriction. Thus one can keep
the restriction maps of a nested finite
diagram of such subschemes, using a single
sufficiently high power.

Maps between compact spreads and equations
of such maps are handled by
\eqref{eq:spreadmap} as well. The denominators
are invertible on the realized sheaves, by
the generic equations in
Section~\ref{sec:realizedranges}. For maps
using projections from a specified support,
work on this support throughout, or factor
through the relevant common closed part and
then use its two maps separately. In detail,
a coherent image on the generic intersection
is killed by the sum of the two ideals.
Spread it on that closed intersection and
spread the maps to and from it.

The equations
with both projections hold on the spread by
the common-part comparison in
Proposition~\ref{prop:realizedcompact}, and
clearing and dividing scalar denominators
preserves them. The same procedure applied
to two spreads of one sheaf and the identity
between their restrictions gives mutually
inverse comparisons respecting the indicated
sheets. For an equation on the generic fibre one needs only
the spreads required for that particular
finite diagram.

In particular all the jets and finite
thickenings of Section~\ref{sec:uniformjets}
on $B$ with $D=Y_B$ are available without
a single choice of sheet on their union.
A choice at a single point, when needed,
is on the corresponding compact part.
All the preceding sheaf constructions were
in ordinary modules, so the localizations
did not require a functor defined on
infinite-dimensional sheaf sections.

\section{Lengths on the generic fibre}\label{sec:fibrelengths}

\sectionopening{In this section, we express the Euler characteristic of the
sheaves in Section~\ref{sec:realizedcompact} in terms of $w$ and bound the
sum of the cohomology lengths.}

Use the finite projectives over $\widehat Q$,
before a further ordinary change. For any
of the coefficients of
Section~\ref{sec:realizedcompact} let
$\mathcal E$ denote the corresponding
sheaf on $B$. Write
\[
   \chi_\ell(\mathcal E(G))
       =\sum_{p\ge0}(-1)^p\ell H^p(B,\mathcal E(G)).
\]
Use the conventions there also for weights
on unprojected data and the conventions of
Theorem~\ref{th:incop} for the ambient datum.
The weight at a low degree is hereafter
the expression on the right of
\eqref{eq:incopweight} or~\eqref{eq:incopambient},
without any positivity claim.

\begin{prop}\label{prop:fibrelengths}
For every line $G$ on $P$ one has
\begin{equation}\label{eq:fibrelengths}
            \chi_\ell(\mathcal E(G))=w(U,A,G,N).
\end{equation}
There is a constant $D'(U,G)$ independent
of the arc, events, auxiliary module and
scale such that
\begin{equation}\label{eq:fibrelengthbound}
 \sum_{p\ge0}\ell H^p(B,\mathcal E(G))
         \le \lambda\mu(A)D'(U,G)
                    \sum_{\nu=0}^{b'}\dim N_\nu .
\end{equation}
The estimates refer to one fixed first
choice of the numerical parameters. For a further ordinary
change on projectives with length multiplier
$c$, both these estimates and~\eqref{eq:fibrelengths}
are multiplied by $c$.
\end{prop}
\begin{proof}
Use the $g$ coordinates of $H$ and a common
power $l$ from Section~\ref{sec:realizedcompact}.
Every group on the left of~\eqref{eq:fibrelengthbound}
is a subquotient of the corresponding term
in the complex of nonempty subsets. Thus by
Theorems~\ref{th:incop} and~\ref{th:Laurentrealization}
one may take
\[
          D'(U,G)=\sum_{j=1}^g
                        \binom gj D(U,G+jlH).
\]
The alternating sum in the same complex gives
\[
 \chi_\ell(\mathcal E(G))
     =\sum_{j=1}^g (-1)^{j-1}\binom gj w(U,A,G+jlH,N).
\]

Each scalar term of the weight is an Euler
value on $P$ with external twist $G+jlH$
up to an offset independent of $j$. This
includes the marked term by pushforward
from the intersection. In the ambient case
use the Euler calculation on the individual
$H_e$ in~\eqref{eq:hplus}. For each such
value the alternating sum including the
initial twist is zero, by tensoring with
the augmented complex of the $y_i^l$, which
contracts locally. The same identity on
the finite linear combinations and limits
gives~\eqref{eq:fibrelengths}. Finally all
short sequences of the finite computation
split in the projectives before changing
coefficients, so the assertion about the
multiplier follows.
\end{proof}

\subsection{Supported exact sequences}\label{sub:generic125-1}

\sectionopening{In this subsection, we prove additivity
of~\eqref{eq:fibrelengths} for sequences which become exact on the generic
fibre.}

Let \emph{compatible} projections on a
diagram mean that the arrows commute with
the projections, allowing different choices of sheet
on the different terms. One can verify this
on the respective common parts by the
translation rule. The alternating sum
\eqref{eq:fibrelengths} respects short exact
sequences of compact coefficients with
compatible projections, even if only the
generic restrictions form an exact sequence.
Indeed on $B$ tensoring by $E_\alpha(N)$
is exact on these coefficients by
Corollary~\ref{cor:realizedfactors}, and the
projected sequence is a direct summand.
The long cohomology sequence consists of
finite projectives and their maps by the
preceding constructions, so its alternating
length vanishes. In particular when $U_B=0$
all the corresponding weights vanish, with
or without a sending projection. At
sufficiently positive twists one actually
has a short exact sequence of realized
sections, by the positive vanishing.
This argument on $B$ avoids passing to a
long cohomology sequence on a possibly
nonexact triple of integral models.

If $0\to N'\to N\to N''\to0$ is a sequence
of auxiliary modules satisfying
\eqref{eq:auxtail}, exact on sections in
$0\le\nu\le b_L$, the corresponding sheaf
sequence on $B$ is short exact as well.
Here the displayed sequence can even be
taken to be a complex with the indicated
short exact tests. At each high external
twist tensor the tests by the common
first-factor section objects. They are
short exact in pairs, since the auxiliary
sequence consists of ordinary vector
spaces. Mark their triples by
Proposition~\ref{prop:multioperation}.
Exactness thus holds in the realized high
degrees and hence after homogeneous
localization. The same reasoning applies to
initial exact sequences starting with a
monomorphism.

\subsection{Exactness before inversion}\label{sub:generic125-2}

\sectionopening{In this subsection, we estimate the defect of exactness for
the integral models of Section~\ref{sec:integralarc} before inverting $x$.}

Take a short exact sequence
$0\to U'\to U\to U''\to0$ on a common
compact support. Use the same compatible choice of sheet
and event throughout, or omit the projection.
Write $D',D,D''$ for the three integral
models of Section~\ref{sec:integralarc}.
There are maps
\begin{equation}\label{eq:integralrepair}
 \begin{gathered}
      0\longrightarrow K\longrightarrow D
                   \longrightarrow D''\longrightarrow0,\qquad
           D'\xrightarrow{i}K\xrightarrow{p}D',\\
                  pi=x^h1_{D'},\qquad ip=x^h1_K
 \end{gathered}
\end{equation}
for some integer $h\ge0$.

The first sequence is exact,
and the composite of $i$ with the inclusion into $D$
is the given map. Indeed $D\to D''$ is surjective since the original cuts
before removing torsion are right exact. After
inverting $x$ the whole triple is exact
by parameter localization and field
extension. Hence $D'\to D$ is injective
by torsion-freeness. Its image is contained
in $K$ and the quotient is killed by a power
of $x$ by coherence. The inverse image of
$x^h K$ under this injection defines $p$
with the stated identities. More explicitly
one may use any $h$ killing the torsion of
$G_\alpha(U'')$. A local lift from $K$ to
$G_\alpha(U)$ maps to torsion in
$G_\alpha(U'')$, so after multiplying it
comes from $G_\alpha(U')$.

Here $K$ is a coherent $\Lambda$-flat
lattice killed by the moving equations and
by the chosen compact ideal. The short exact sequence
stays exact after reduction modulo $x^m$
by flatness of $D''$. It also stays exact
under the balancing of
Section~\ref{sec:nilbalance}. First tensor
over $P$ with $\mathcal I(\mathscr Q)$,
using flatness near the compact support.
The periodic resolution in that section
gives vanishing of higher Tor against each
input pair for the last term. The same
argument applies to $K$, since its successive
layers modulo $x^m$ are copies of $K/xK$.
Now use the compatible projections.

Choose high twists for these three terms
and $D'$ at the fixed arc. For $K$ choose
a threshold on the single compact special
layer by Theorem~\ref{th:compactcoh} and
the high vanishing argument in
Section~\ref{sec:uniformarc}. This works
over all pairs by their filtration. Thus
the first sequence in~\eqref{eq:integralrepair}
gives short sequences of the systems in
all nonnegative degrees for every pair.
Regularity for its first term follows also
by the short sequence. The weight for that
term in the operations of
Section~\ref{sec:severalarguments} is
$w_K=w_D-w_{D''}$ by this exactness and
Proposition~\ref{prop:testprefix}. Here
the subscripts indicate the term with
all other choices fixed. Thus the operations
for $K$ and both arrows $i,p$ may be
included in the same diagram with the indicated
short exact sequence.

The two composites in~\eqref{eq:integralrepair}
remain multiplication by $x^h$. In one
argument at the pair $Y_l$, divide lengths
by $l$. The kernel of the realized $i$ has
normalized length at most
$w_{D'}\min(1,h/l)$ by the kernel of $x^h$.
The cokernel has normalized length at most
$w_K\min(1,h/l)$ by the cokernel of $x^h$.
These are the calculations in
Proposition~\ref{prop:oneLaurent} before
the limit. Other fixed arguments multiply
both bounds by the product of their weights.
Consequently $w_K=w_{D'}$ by taking the
one-argument limit.

The original sequence
becomes short exact after inverting $x$,
since $x^{-h}p$ is then the inverse of $i$.
We have proved this without imposing
exactness of the original sequence at an
individual finite depth. The integer $h$
and the additional twist chosen for this
verification depend on the arc, but neither
enters the uniform bound of
\eqref{eq:fibrelengthbound}.

\section{Ordinary changes and the spaces of germs}\label{sec:realizedgerms}

\sectionopening{In this section, we show that the finite restrictions of
Section~\ref{sec:uniformjets} compute the same spaces of germs after a change
of coefficients.}

Consider a change of the realization
\[
            J:\mathcal P(\widehat Q)\longrightarrow
                                                  \mathrm{Mod}\text{-}R
\]
to ordinary right modules, as in
Section~\ref{sec:realizedranges}. We
transport scalar actions, allowing these
to be internal endomorphisms of the result.
Write $J E$ for the corresponding sheaf
on $B$ obtained by the construction there.

\subsection{The extension and its transformations}\label{sub:generic126-1}

\sectionopening{In this subsection, we extend the functor on finite
projectives by tensor product and compare its effect on the sheaves of
Section~\ref{sec:realizedcompact}.}

There is a canonical comparison
\begin{equation}\label{eq:realizedchange}
       J E=\widehat J(E),\qquad
       \widehat J(V)=V\otimes_{\widehat Q}J(\widehat Q)
\end{equation}
on the three types of sheaves above,
where the right expression is used on
affine charts. Indeed use the proof of
Lemma~\ref{lem:compactchange} with ordinary
modules in place of raw functors. The left
action on $J(\widehat Q)$ is defined by
applying $J$ to all the left multiplications.
This gives an exact extension, with the
claimed comparison on projectives. It
commutes with homogeneous localizations
by direct limits, proving the formula
on the high rays, and with the tensor
by an arbitrary scalar module by its
presentation. Thus the formula holds
also after any fixed restriction, with
all the specified maps.

The same extension commutes with ordinary
sections and their cohomology over any
open of $B$ by a finite affine cover with
affine intersections. Such covers exist
since $B$ is separated and noetherian.
Thus it commutes with germs along any
closed part by the filtered limit over
open neighbourhoods. A natural transformation
of two such $J$ is a bimodule map on
$\widehat Q$ by naturality for all the
left multiplications, hence extends by
tensoring, agreeing with the transformation
on all projectives by direct sums and
summands. This argument places no bound
on the lengths of sections on individual
affine charts. It will apply also to the
composite functor given by inserting one
object in a fixed position of a finite
product and zero in the others. One then
sums over positions to obtain the action on
the whole product by additivity.

\subsection{One calculation on all ordinary realizations}\label{sub:generic126-2}

\sectionopening{In this subsection, we choose the two orders in
Theorem~\ref{th:realizedgerms} uniformly over the permitted changes of
coefficients.}

Write $Y=Y_B$. For a closed point $z\in Y$
write $J_z[n]$ for the jet of
Section~\ref{sec:uniformjets} and take
$Y[n]$ with respect to a fixed defining
ideal on $B$. Use a finite list of
integer twists $t$ by $H$. Put
\[
         F=E_\alpha(N),\qquad
         G_t(F)=\Gamma_{(Y)}(B,F(tH)).
\]
The statements below include finite direct
sums of such objects. A fixed list of line
offsets from $P$ is allowed as well, by
tensoring the ordinary factorizations.

\begin{theorem}\label{th:realizedgerms}
For every prescribed order $n_0$ take
$n\ge n_0$ sufficiently large and then
$m\ge n$ sufficiently large depending on $n$.
They can be chosen independently of the
arc, the auxiliary module, the tests of
the first operation, the scale and the
ordinary coefficient change, for fixed
geometry and first numerical choice.

Then the diagram of finite projectives
\begin{equation}\label{eq:realizedgerms}
 \begin{aligned}
 H^0(Y[m],F(tH)|_{Y[m]})
                       &\longrightarrow H^0(Y[n],F(tH)|_{Y[n]})\\
                       &\longrightarrow H^0(J_z[n],F(tH)|_{J_z[n]})
 \end{aligned}
\end{equation}
has the following properties.
\begin{enumerate}
\item The image of the first map and the
image of the composite are naturally both
$G_t(F)$. In particular restriction gives
an isomorphism of the two images. These
same assertions hold after $J$ with $JF$
on the right.
\item Germs at the indicated twists agree
with formal sections along $Y$, including
after $J$. The isomorphisms commute with
ordinary scalar arrows, arrows between
the represented systems, and the maps of
changes just described.
\item For a fixed twist there is a constant
$D_t$ with
\begin{equation}\label{eq:germbound}
            \ell G_t(F)\le
                    \lambda D_t \sum_{\nu=0}^{b'}\dim N_\nu .
\end{equation}
The constant is per summand and independent
of the choices above. For a change with a
length multiplier include that factor.
\end{enumerate}
\end{theorem}
\begin{proof}
First work in ordinary modules. By
Corollary~\ref{cor:realizedfactors} we may
use Theorem~\ref{th:uniformfactors} with
the same lists of scalar degrees on every
datum, also in a changed realization.

The direct sum uses the sums of the ordinary
maps for the same multipliers. For an
offset line tensor these maps with that
line. In the proof of
Theorem~\ref{th:uniformfactors} the scalar
calculation on the middle terms now uses
the corresponding line bundles, still a
fixed finite list of torsion-free coherent
sheaves, so that Corollary~\ref{cor:scalarjets}
applies unchanged. Choose $n$ to detect the
germs, and then $m$ to give the stable image
at order $n$. This proves the two image
assertions on ordinary modules, as well as
the isomorphism with formal sections.
Naturality follows by restricting sections.

For the three terms of~\eqref{eq:realizedgerms}
take the compact spreads of the structure
sheaves in
Section~\ref{sec:realizedcompact}. Their
restrictions are the prescribed tensors
by~\eqref{eq:realizedcompact}. Thus all are
finite projective in the first realization,
and the restrictions are the maps
of that calculation. Both images are
therefore finite projective. The same
restriction maps and both images survive
under $J$ by~\eqref{eq:realizedchange} and
exactness. In particular the identification
of formal sections after change does not
move $J$ past an inverse limit.

For the bound choose just a fixed detecting
jet, independently of any further requested
order, and apply~\eqref{eq:fibrelengthbound}
to its fixed compact spread with no
projection. The germ embeds in its sections.
This proves~\eqref{eq:germbound}.
\end{proof}

For a finite diagram of section equations
among such sheaves one may impose the
equations on the jet in
\eqref{eq:realizedgerms}, choosing the
orders also for the targets. This gives
the kernel on germs by
Section~\ref{sec:uniformjets}. It gives a
finite projective and the kernel comparison
persists under $J$. For quotients with the
local lifts of that section, realized
equations~\eqref{eq:uniformquotient} and
the indicated division where $c_l(z)\ne0$
determine the result by taking a kernel and an image
as well. In the kernel case the rule after
\eqref{eq:uniformquotient} recovers the
germ from the stable image before applying
the quotient and restricting to its target
jet.

A sufficient
condition for the lifts on $B$ is the first
bound of~\eqref{eq:pairvanish} for the kernel
of the surjection onto the given object, by
Theorem~\ref{th:cohfactor}. This applies
in particular to a short sequence of the
ambient sheaves from an exact triple of
the auxiliary modules as in
Section~\ref{sec:fibrelengths}. It is the
equations and their images which are
transported. A chosen ordinary lift need
not be linear over the extra coefficients.

The order of these tests is essential.
Take $R=k[x,y]_{(x,y)}$. The sequence
\[
    0\longrightarrow R\xrightarrow{(-y,x)^t}R^2
                                \xrightarrow{(x,y)} R
\]
is exact through the middle by relative
primality of $x,y$. On the residue field
both maps become zero, although all
three modules were free. Thus for a test
of initial exactness first take the
germ subspaces given by the stable
restriction images. Check the equations
there using jets detecting the \emph{target}
germs. Exactness asserted before restriction
need not hold on arbitrary jet values.

A jet of a single point is used only for
the germ comparison under the factorization
hypothesis. For instance the structure
sheaf of a different closed point of $Y$
has a nonzero germ along $Y$ which maps to
zero on every jet of the first point, when
two such points exist. For arbitrary
compact coefficients we retain their
own tensors and maps.

\subsection{The field above the generic fibre}\label{sub:generic126-3}

\sectionopening{In this subsection, we compare germs under affine direct
image and construct the separability idempotent used in
Section~\ref{sec:orderedmean}.}

Let $p:X\to B$ be affine and $M$ a
quasi-coherent module on $X$ such that
$p_*M$ admits the factorizations
\eqref{eq:uniformfactors} near $Y$. Then
there are canonical isomorphisms
\begin{equation}\label{eq:affinegerms}
 \Gamma_{(Y)}(B,p_*M)
     \xrightarrow{\ \sim\ }
 \Gamma_{(p^{-1}Y)}(X,M)
     \xrightarrow{\ \sim\ }
 \varprojlim_n \Gamma(p^{-1}Y[n],M|_{p^{-1}Y[n]}).
\end{equation}
In particular take $X=B_\alpha$ with the
module giving $F$ by direct image. This
allows even an infinite field extension.
It does not assert cofinality of inverse
images of open neighbourhoods among all
neighbourhoods upstairs.

Indeed the composite is an isomorphism by
the ordinary formal comparison downstairs.
Affine direct image of a restriction here
uses the ordinary quotient by the powers
of the extended ideal, by the module
description on each chart. It suffices
to prove injectivity of the second map.
Cover a neighbourhood of $Y$ by finitely
many affine opens $\Spec A$ trivializing
the lines and with one of the factorizations
split after dividing by its scalar. Thus
on each, writing $p^{-1}\Spec A=\Spec A'$,
the module $M(A')$ is an $A$-summand of a
free $A$-module. Let $I\subset A$ define $Y$.

Given a germ zero formally, restrict a
representative to this chart. Its domain
contains $D(1-g)$ for some $g\in IA'$.
Indeed the ideal of the closed complement
and $IA'$ sum to $A'$. Write the restriction
as $v/(1-g)^l$. The denominator is a
unit modulo each $I^n A'$, so
$v\in\bigcap_n I^n M(A')$. On charts meeting
$Y$ this intersection is zero. In fact $A$
is a noetherian domain and $I$ proper.
If $0\ne a\in\bigcap_n I^n$, then
Artin--Rees for $(a)\subset A$ with ideal
$I$ gives $a\in I(a)$
\cite[Lemma 51.2, tag 00IN, p.~121]{CA},
and cancellation gives $1\in I$. Apply
this to the coordinates in the free module.
Thus the germ is zero on a neighbourhood of
the whole inverse image, as required.

Finally, for the ordered action of
\eqref{eq:orderedarc} the intermediate field
$L_o=k(w_1,\ldots,w_s)$ acts by $w_i\mapsto a_i$,
with $\kappa$ given by the elementary symmetric
functions. A lift $r_l$ through an $L_o$-linear
quotient as in~\eqref{eq:uniformquotient} can
be made $L_o$-linear if desired. Use
\[
   \sum_j p_j\otimes p'_j=
       \prod_i\prod_{h\ne i}
        \frac{1\otimes w_i-w_h\otimes1}
             {(w_i-w_h)\otimes1}
          \quad\text{in } L_o\otimes_\kappa L_o .
\]
Its image by multiplication is one, and
it is killed by $1\otimes w_i-w_i\otimes1$
by the monic equation with roots $w_h$.

The latter property holds for the difference
on every scalar of $L_o$ by additivity,
products and inverses. Hence
$\sum_j p_j r_l(p'_j\,\cdot\,)$ is an
$L_o$-linear lift with the same composite.
The divisions only use differences of
distinct generic roots. Neither division
by $s!$ nor a splitting over the possibly
inseparable residue fields of individual
jets is required.

\section{A finite system for prescribed restrictions}\label{sec:realizedmatrix}

\sectionopening{In this section, we express prescribed evaluations of germs
in terms of a finite system of linear equations and control the lengths of
the terms by Proposition~\ref{prop:fibrelengths}.}

Keep the ordinary realization of the preceding sections. Fix a
twist $G$ on $P$ and let $F=E_\alpha(N)$.
Write
\[
           H_i=H^0(Y[i],F(G)|_{Y[i]}),\qquad
           H_*= \Gamma_{(Y)}(B,F(G)),
                       \qquad Y=Y_B .
\]
Take the ideals defining the $Y[i]$ to
be restrictions of powers of a defining
ideal of $Y_P$. We write $r_i:H_*\to H_i$
and $u_{li}:H_l\to H_i$ for restriction,
$l\ge i$.

\subsection{One retraction}\label{sub:generic127-1}

\sectionopening{In this subsection, we use Theorem~\ref{th:realizedgerms} to
recover the restriction of a germ at any prescribed finite order.}

Given a positive lower order $a$, take
$n\ge a$ and $m\ge n$ as in
Theorem~\ref{th:realizedgerms}. Then $r_n$
is injective and
$\operatorname{im}u_{mn}=\operatorname{im}r_n$.
Consequently
\begin{equation}\label{eq:germretract}
    q_m=r_n^{-1}u_{mn}:H_m\longrightarrow H_*,
     \qquad q_m r_m=1,\qquad
                 r_i q_m=u_{mi}\quad(1\le i\le n).
\end{equation}
The inverse is taken on the indicated image.
All these are maps of finite projectives.
The map $r_m$ also admits a finite presentation.
Choose $m'\ge m$ giving the stable image
at $m$. Restriction from this image to the
one at $n$ is an isomorphism by detection
at $n$. Use its inverse followed by
inclusion. This construction commutes with
the further changes of
Section~\ref{sec:realizedgerms}.

The same retraction works for every
prescribed morphism
$j:\OO_P\to U$ with $U$ compact and the
section $j(1)$ killed by the $a$th ideal
power. Indeed the map factors through the
lower thickening. Thus evaluation of the
germ $q_m(v)$ by $j$ agrees with evaluation
of $v$ itself. In this assertion one may
allow a list of such sections with fixed
line twists, absorbed into $U$. Also for
an initial kernel computed as in
Section~\ref{sec:realizedgerms} one may use
the solution spaces at each finite order,
raising the upper order for the equations
and their targets. Their restriction image
then equals the solution germs at the lower
detecting order, by the section-kernel
argument in Section~\ref{sec:uniformjets}.

For example take a finite list of sections
$t_i$ of lines $L_i$ whose nonvanishing opens
cover $Y$, and germs $v_i$ of $F(G+L_i)$.
Suppose the crosses $t_i v_j-t_j v_i$
vanish on $Y[m]$. Divide where possible and
glue on this finite thickening to get
$v\in H_m$. Then $t_i q_m(v)$ agrees
with $v_i$ on $Y[a]$ by~\eqref{eq:germretract}.
Thus this lower-order assertion requires
a threshold only for $G$ and $a$, even if
the degrees of denominators are unbounded.
It gives no such uniform detection of the
crosses as germs.

\subsection{An initial presentation on irreducible supports}\label{sub:generic127-2}

\sectionopening{In this subsection, we reduce the presentation of a compact
coefficient to irreducible supports and determine the group elements
in~\eqref{eq:translatedarrow}.}

For a compact coefficient $U$ on $P$ with
reducible support take a homogeneous section
$f$ vanishing on one component and nonzero
at the generic point of another. Such a
section exists since the two homogeneous
prime ideals are incomparable. For $l$
sufficiently large let $K$ be the stable
kernel of powers of $f$ on $U$, using
line twists in these multiplications.
Then
\[
         U\longrightarrow U/K\oplus
                     U/f^l U(-l\deg f)
\]
is injective, using $H$ for the degree
twists. Indeed locally $f^l u\in K$ implies
$f^{2l}u=0$ and hence $f^l u=0$.
The first target has smaller support,
since the stalk of $U$ at the generic
point of the first component is killed
by some power of $f$, by
the radical of its annihilator at that
point. The second target misses the
generic point of the other component.
Noetherian induction gives an embedding
into a finite sum of sheaves on irreducible
supports. Each is killed by a power of the
ideal of that reduced support, and hence
has an anchor with the scheme structure
allowed in Section~\ref{sec:specialcolour}.
Choose a sheet at the generic point and extend it by
the transition maps under specialization.

Apply this also to the cokernel of the
embedding, obtaining
\begin{equation}\label{eq:irreduciblepresentation}
      0\longrightarrow U\xrightarrow{\iota}
              \bigoplus_i A_i\xrightarrow{\partial}\bigoplus_j B_j
\end{equation}
exact through the middle. In making the
first embedding one may append arbitrary
given maps to additional terms with chosen sheets,
presenting the new cokernel in the second
step. This argument includes nonreduced
structure and imposes no bound on the
order of an ideal required to annihilate a
fixed coefficient.

A matrix entry between terms with chosen sheets
factors through its coherent image, on which
both choices are defined. Their ratio on
the left is constant under specialization
by the right move law. On the finite set of
irreducible components it can therefore take
only finitely many values and it is constant
on intersecting components. The image splits
over the open and closed pieces of constant
ratio, keeping all their scheme structure.
By~\eqref{eq:wordshift}, if the second choice of sheet
is $\gamma$ times the first on one piece,
the corresponding realized arrow $d_\gamma$
intertwines the projections there by
\begin{equation}\label{eq:translatedarrow}
                   d_\gamma P_A=P_{\gamma A}d_\gamma .
\end{equation}

Indeed use the two maps through that
piece and the common-part comparison in
Proposition~\ref{prop:realizedcompact}.
The identity refers to the resulting map
on the full terms and also holds on
sections. There is no assertion of a
single ratio working on all the pieces.

\subsection{The measured arrows}\label{sub:generic127-3}

\sectionopening{In this subsection, we represent the restrictions by maps
between finite projectives and give the density bound in
Theorem~\ref{th:realizedmatrix}.}

For $U$ with one of the chosen sheets, write
\[
      V(U)=H^0(B,F(G)\otimes U_B)
\]
with its projections $P_A$. A bound $L$
for the density of a projective with these
projections means $\ell(P_A V)\le L\mu(A)$
for every event $A$, including null events;
in particular $P_A V=0$ for a null event $A$.
By~\eqref{eq:fibrelengthbound},
$V(U)$ has density bounded by
$\lambda D'(U,G)\sum_{\nu=0}^{b'}\dim N_\nu$.

\begin{theorem}\label{th:realizedmatrix}
Fix finitely many morphisms
$j_\rho:\OO_P\to J_\rho$ as above with
a choice of sheet for each target. There are a finite set
$\Delta_0\subset\Gamma$ of translations,
two finite lists $(A_i),(B_j)$ of compact
coefficients with chosen sheets and a constant $L_G$
independent of the events, scale, arc and
auxiliary module, with the following properties.
Put
\[
             V=\bigoplus_i V(A_i),
               \qquad V'=\bigoplus_j V(B_j).
\]

There are arrows of finite projectives
\begin{equation}\label{eq:realizedmatrix}
 \begin{aligned}
    &d=\sum_{\gamma\in\Delta_0}d_\gamma:V\to V',
               &&d_\gamma P_A=P_{\gamma A}d_\gamma,\\
    &Q_m:\ker d\twoheadrightarrow H_*,
               &&R_\rho:V\to V(J_\rho),\\
    &(j_\rho)_*Q_m=R_\rho|_{\ker d},
               &&R_\rho P_A=P_A R_\rho .
 \end{aligned}
\end{equation}
Here $(j_\rho)_*$ is evaluation of a germ.
The sum of density bounds on $V,V'$ can be
taken to be
\begin{equation}\label{eq:realizeddensity}
       \lambda L_G\sum_{\nu=0}^{b'}\dim N_\nu .
\end{equation}

The diagram is preserved by the ordinary
changes above, with the corresponding
multiplier in~\eqref{eq:realizeddensity}
for a change scaling lengths. No projection
on $\ker d$ or $H_*$ is required.
\end{theorem}
\begin{proof}
Apply~\eqref{eq:irreduciblepresentation}
to $U=\OO_P/\mathcal I_{Y_P}^m$ with
$m$ chosen for~\eqref{eq:germretract}.
Append all the $j_\rho$ factored through
this quotient as additional coordinates
of $\iota$, with their specified sheets.
Use for $\Delta_0$ the identity and all
ratios obtained on the pieces of the
entries of $\partial$.

These choices are
made on $P$ with only scalar data. Restrict
to $B$ by localization and tensor with
$F(G)$. Exactness through the middle holds
by Corollary~\ref{cor:realizedfactors}
near $Y$ and all terms are zero off $Y$.
Taking sections preserves this initial
exactness. In particular $\iota$ identifies
$H_m$ with $\ker d$, where $d$ is induced
by $\partial$. Every arrow in this
calculation is represented by
Proposition~\ref{prop:realizedcompact}
and its all-twist comparison.

Group the matrix pieces by their ratios
to obtain $d_\gamma$ from~\eqref{eq:translatedarrow}.
Take the inverse of the identification by
$\iota$ followed by $q_m$ for $Q_m$, and
each added coordinate projection for
$R_\rho$. Formula~\eqref{eq:germretract}
gives all the asserted identities. For
$L_G$ sum the constants $D'(A_i,G)$ and
$D'(B_j,G)$. Finally, all the computations
use morphisms between projectives
and the finite images of
Theorem~\ref{th:realizedgerms}, which commute
with the specified changes.
\end{proof}

One can include the restriction to a detecting jet among
the given morphisms. Use the schematic closure of the jet
of $z$ in $P$ with its chosen order and add
a sufficiently high power of the ideal of
$Y_P$ as in Section~\ref{sec:realizedcompact}.
The underlying support is irreducible, the
closure of $z$, since the jet is supported
there on the generic fibre. The quotient
by the resulting ideal is a compact coefficient with a
chosen sheet. Increase $a$ before choosing
the two upper orders. On $\ker d$ its
coordinate has image $H_*$ identified
with the germs on this jet, and all other
evaluations factor through that image. Thus
even the epimorphism in~\eqref{eq:realizedmatrix}
can be obtained from the coordinates with chosen sheets
by an ordinary image calculation.

\section{Gluing compact restrictions with compatible choices of sheets}\label{sec:namedgluing}

\sectionopening{In this section, we construct closed subschemes on which the
local choices of sheets are compatible with restriction.
Lemma~\ref{lem:compactclosedcover} gives the exact sequence used for gluing.}

The sheets on the incidence locus determine a compatible
system of compact restrictions. On a reducible closed locus,
pairwise agreement on the intersections of components need
not suffice for gluing. For example, near the origin of $xy(x-y)=0$
prescribe $0$ on the axes and $t$ on the
diagonal $\{(t,t)\}$: all pairwise restrictions
are $0$, but a local function vanishing on both
axes lies in $(xy)$, hence restricts to a
multiple of $t^2$ on the diagonal.

\subsection{Extending a choice of sheet to a closed neighbourhood}\label{sub:generic128-1}

\sectionopening{In this subsection, we extend a choice of sheet at a point to
the union of components through it and apply the length estimates of
Section~\ref{sec:fibrelengths}.}

Fix $y\in Y_P$ and let $W_y=\bigcup_{C\ni y}C$,
with $C$ running over the irreducible
components of $Y_P$; it is closed and
contains the relative open neighbourhood
$Y_P\setminus\bigcup_{C\not\ni y}C$. Choose the sheet $\eta_y$ at $y$. For
$z\in W_y$ put
\begin{equation}\label{eq:closedname}
      \eta(z)=\eta_y\,m_P(p,y)^{-1}m_P(p,z)
\end{equation}
with $p$ the generic point of any component
containing both. This is independent of
$p$ by Lemma~\ref{lem:graphnames}. For a
specialization of $z$ one can use that same
component, so composition of moves proves
continuation. In a local trivialization the ratio
is locally constant by the finite-component
argument in Section~\ref{sec:realizedmatrix}.
The same assertions hold after restriction
to $B$, with the induced choices of sheets.

For $U$ supported in such a closed set,
form~\eqref{eq:irreduciblepresentation}
without extra coordinates, using the
induced sheet on every term. Their
supports remain in that set (both steps use
subquotients and finite sums).
After generic localization and tensoring by
$F$ of Section~\ref{sec:realizedmatrix} the
kernel of the second arrow is $F\otimes U_B$
by flatness along $Y$. Every matrix entry
commutes with the projections by
\eqref{eq:translatedarrow} with $\gamma=1$.
The kernel thus inherits the projections
for every event, with all Boolean identities.
These are projections of sheaves since the
construction of the projections for a chosen sheet in
Section~\ref{sec:realizedcompact} was on
the sheaves.

This construction is independent of the
embedding chosen. Take two embeddings
together in one sum and apply the second
step to the resulting cokernel. On the
kernel, projection to either list recovers
its embedding and intertwines the event
actions. Monicity proves independence. For
maps between two coefficients in the same
named set include the composite to the
target sum in the source embedding. The
same argument proves naturality, including
on the original single-anchor objects.
Changing the sheet by left multiplication by $\gamma$
replaces $A$ by $\gamma A$ on every term
and therefore on the kernel.

For different
named sets apply this rule to the open
and closed pieces of the coherent image
as in Section~\ref{sec:realizedmatrix}.
For a sheet chosen only on the generic fibre
the place of the presentation matters: the
sections $x=0$ and $x=t$ of
$\mathbf P^1\times\mathbf P^1$ over its
second factor are generically disjoint but
meet at $t=0$. With identity moves, different
sheets at their generic points cannot be
continued together across that intersection.

In this case make
\eqref{eq:irreduciblepresentation} on $B$
itself, by the same argument with the
restricted very ample line. Spread each
irreducible-support term on its own closure
in $P$. More precisely, use a power of the
ideal of that closure sufficient to
annihilate the generic term and the
construction of
Section~\ref{sec:realizedcompact} on that
power. The sheet at the generic point extends
along this one closure by the moves.
For each matrix entry factor through its
coherent image on $B$. Work on the closure
in $P$ of this image support, using a
sufficient power of its ideal.

The continued
sheets agree there if they agree on the
generic image, since the ratio is locally
constant and that image support is dense
in its closure. If there are different
ratios, separate the pieces on $B$ first
and use their own closures. The two maps
through each image can now be spread with
the denominators of~\eqref{eq:spreadmap}
and compared as in
Proposition~\ref{prop:realizedcompact}.
The kernel and the independence argument
are on $B$. No common extension of all
the choices of sheets over exceptional parameters is
used.

The cohomology of a projected sheaf here
is still a summand of finite projectives and
obeys a bound of the form
\eqref{eq:fibrelengthbound}. Indeed, take
the ideals of the finitely many components
of the support in $P$. A power of their
product kills $U$, giving a finite
filtration by multiplying successively by
the individual ideals. Each quotient is
on one component with its induced sheet.
After restriction and tensor the filtration
is exact at each step, and it remains so
on the corresponding projection images
by naturality and splitting. Sum the
bounds of Section~\ref{sec:fibrelengths}
on these fixed quotients using the long
exact sequences.

This also proves Euler
additivity. In degree zero alone the
embedding into the sum with chosen sheets already
gives the bound, by left exactness.
For a sheet on the generic fibre alone use the component
filtration on $B$ and spread its individual
quotients as above. In the signed Euler
formula the probabilities involving
$\gamma A$ are evaluated with the respective
translation of each quotient. In general one
cannot extract a common such probability
from that sum.

\subsection{A closed cover at every order}\label{sub:generic128-2}

\sectionopening{In this subsection, we use schematic closures to pass from
sections on individual closed subschemes to the germ spaces of
Theorem~\ref{th:realizedgerms}.}

Choose finitely many of the relative
neighbourhoods above covering $Y_P$, opens
of $P$ inducing them, and let $O_i$ be the
corresponding opens of $B$. Let $Z_{i,n}$ be the schematic
closure of $Y[n]\cap O_i$ in $Y[n]$.
Its support is contained in the corresponding
closed subset with its chosen sheet. The same holds on
taking the closure on $P$ in spreading
this coefficient. By contraction of the defining ideals,
$Z_{i,n}$ increases with $n$, and
$Z_{i,n}\cap O_i=Y[n]\cap O_i$.

\begin{lemma}\label{lem:compactclosedcover}
For the closed subschemes $Z_{i,n}$ just constructed and every
quasi-coherent $M$ on $Y[n]$, the sequence
\begin{equation}\label{eq:closedgluing}
    0\longrightarrow M\longrightarrow
       \bigoplus_i M|_{Z_{i,n}}
             \xrightarrow{\text{difference}}
       \bigoplus_{i,j}M|_{Z_{i,n}\cap Z_{j,n}}
\end{equation}
is exact through the middle, with closed direct images and
scheme-theoretic intersections. This remains true after tensoring
by any $\OO_{Y[n]}$-module or restricting to a closed subscheme
of $Y[n]$.
\end{lemma}
\begin{proof}
At a point of $O_i$ the
$i$th restriction is the full stalk, and
its intersection with any other term gives
that term on stalks; thus projection to the
$i$th coordinate recovers the unique
preimage of a compatible tuple. The same argument on stalks
applies after tensoring or restricting to a closed subscheme.
\end{proof}
Split the intersections into the pieces
of constant ratio, with their nilpotent
structure. Then the maps to the intersection
from the two sides have the specified
translations.

Apply Lemma~\ref{lem:compactclosedcover} to the restriction
of $F$ in the required twist and take sections. Exactness
through the middle shows that compatible
values on the pieces with chosen sheets determine
exactly one section on $Y[n]$. Compatibility
means both agreement on the intersection
pieces after translating the sheets and
agreement under restriction between
orders on the nested closed subschemes.
As $n$ varies the resulting sections
therefore restrict to one another by
uniqueness, so by
Theorem~\ref{th:realizedgerms} they are
the restrictions of a unique germ.
On a further closed test in $Y[n]$,
apply~\eqref{eq:closedgluing} on that test.
Its value is forced by the intersections
with the $Z_{i,n}$. Conversely all these
values are supplied by the germ.

In particular suppose given operators on
each of these compact tests with chosen sheets, possibly
between two indicated twists of the systems.
Suppose they agree under restriction in
$n$ and on the intersection pieces with
the prescribed change of sheet. Applying them componentwise in
\eqref{eq:closedgluing} at each order gives
the induced map at that order. The preceding
argument gives the map of germs by their
compatible restrictions, preserving sums,
composition and identities. For the
realization of such a map by projectives
it suffices to use a detecting order for
the target and the finite calculation of
the restriction of the source germs there,
as in~\eqref{eq:germretract}.

If the maps
on the finite tests are measured arrows, so
is this map on the images, since the relevant
restrictions are represented and the target
image is the germ space itself. One may increase all
the orders together for a finite list of
maps and equations. This reasoning works
also after an ordinary coefficient change
as in~\eqref{eq:realizedchange}, constructing
the formal comparison in the changed
realization. It uses no inverse limit
inside the finite projectives.

\section{Maps out of the Frobenius module}\label{sec:secondkernel}\label{part:generic20}

\sectionopening{In this section, we describe homomorphisms from $D_{e,G}$ by
a finite system of equations and prepare the calculation of their Euler
characteristic in Section~\ref{sec:dualfibreeuler}.}

For a fixed line $G$ on $P$ put
\[
       D_{e,G}=G_e(-G)=(F_P^e)_*\OO_P(-G),
       \qquad q=q_e=p^e,\qquad r'=r_e=q^d .
\]
Write $D_{e,G}$ also for its restriction
to $B$; the ambient Frobenius is always taken
before restricting, and no inverse Frobenius
on $\kappa$ is chosen.

Let $M=E_\alpha(N)$, or any compact
tensor or projected tensor of the preceding
sections. We use $\Gamma_\dagger$ for germs
along $Y$ in the ambient case and sections
for a module supported on $Y$. The compact
case includes sections on fixed thickenings
and their further closed tests. In both
cases this section operation is left exact.
Write $M_b=\Gamma_\dagger M(b)$ for a line
offset $b$ pulled from $P$. Use the same
notation with extra lines on the compact
term absorbed there. We work first with
finite projectives over $\widehat Q$.

\subsection{The transposed equations}\label{sub:generic129-1}

\sectionopening{In this subsection, we use the pairs of maps
in~\eqref{eq:uniformframes} to express the Hom functor as a kernel on
sections.}

Take a finite list of the pairs of maps
$v_i,l_i$ of~\eqref{eq:uniformframes}
for $D_{e,G}$, with shift $A$, cover
forms $s_i$, and $i\in\mathcal I$.
For $G=0$ one can take $A=A_f$, so
$2A=H$. Use columns $v_{i,\sigma}$ and
covectors $l_{i,\sigma}$. Define
\begin{equation}\label{eq:transposedframes}
 \begin{aligned}
          C_{ij}&=(l_i v_j)^t,\qquad
          (C_{ij})_{\rho\sigma}
                         =l_{i,\sigma}(v_{j,\rho}),\\
          C_{ii}&=s_i 1,\qquad
          C_{jk}C_{ij}=s_j C_{ik}.
 \end{aligned}
\end{equation}
Each entry is an external section with
shift $2A$; the last relation is insertion
of $v_j l_j$.

\begin{prop}\label{prop:secondkernel}
Define
\begin{equation}\label{eq:secondkernel}
 \begin{gathered}
  K^G_{e,b}(M)=\ker\left(
       \bigoplus_{i\in\mathcal I} M_{b+A}^{r'}
          \xrightarrow{d_{e,b}}
       \bigoplus_{i,j\in\mathcal I} M_{b+3A}^{r'}\right),\\
               (d_{e,b}m)_{ij}= C_{ij}m_i-s_i m_j .
 \end{gathered}
\end{equation}
Then naturally
\begin{equation}\label{eq:secondhom}
          K^G_{e,b}(M)\simeq
             \Gamma_\dagger\mathcal H\!om_B(D_{e,G},M(b)).
\end{equation}
The kernel is finite projective in the given coefficient
category.

The comparison holds on every fixed compact
order including nonreduced ones, and after a further
ordinary change of coefficients. Projectivity is asserted
before that change. On each open set $D(s_i)$ the sheaf
identification commutes with tensoring by any scalar module.
\end{prop}
\begin{proof}
Evaluate a map $h$ on the columns of the $v_i$.
Expanding $s_i v_{j,\rho}$ by the columns
of $v_i$ gives exactly the equations in
\eqref{eq:secondkernel}. Conversely, on
the open where $s_i$ generates, send a
local section $z$ to
\[
              h(z)=s_i^{-1}
                         \sum_\sigma l_{i,\sigma}(z)m_{i,\sigma}.
\]

By the equations this gives the specified
values on every column of every $v_i$.
Since the columns of $v_i$ generate there by
the identity for $v_i,l_i$, these local maps
agree on overlaps and define the required
map near $Y$. For a compact tensor extend
by zero off the support. For a germ one
can first shrink to a common open for the
finitely many sections and equalities.

On $D(s_i)$ the kernel is identified
with the $i$th coordinate via
$m_j=s_i^{-1}C_{ij}m_i$.
These satisfy all the equations by
\eqref{eq:transposedframes}. Thus the same
description works after any scalar tensor
on the open. Taking sections or germs gives
the claimed comparison. It computes a
kernel of finite projectives with realized
entries, hence a finite projective. The
argument after changing coefficients uses
\eqref{eq:realizedchange} and the same
finite kernel. It does not exchange a
scalar quotient with global sections.
\end{proof}

Let $R_i:K\to M^{r'}$, $m\mapsto m_i$, and $T_i:M^{r'}\to K$,
$z\mapsto(C_{ij}z)_j$; both have shift $A$. By~\eqref{eq:transposedframes}
and~\eqref{eq:secondkernel},
\begin{equation}\label{eq:secondframes}
        T_i(A) R_i=s_i 1,\qquad R_i(A) T_i=s_i 1.
\end{equation}
The notation $(A)$ on a map means its
version at offset increased by $A$.
We may use different lists of pairs $v_i,l_i$,
even with different shifts. Use their
union, now giving the equations of
\eqref{eq:secondkernel} at the offset
$b+2A_i+A_j$ for the pair $i,j$ and
unknown at $b+A_i$. Projection to either
full list is an isomorphism by the
identification with the same Hom. A third
list proves transitivity of these identifications.

For arrows on $M$ commuting with the
scalar sections the maps on kernels act
on all the unknowns. A sequence exact
from the initial injection through the
middle of three consecutive objects at
the two tested shifts gives the same
initial exactness on the kernels. Indeed
an element vanishing in the last kernel
lifts uniquely on the unknowns to the
first object, and its equation image is
zero by the injection on the equations.

In particular this works for germs of an
exact sequence of sheaves and for sections
of an exact sequence on a closed test.
In restricting an ambient sequence to
such a test, flatness of the quotient along
the test suffices to preserve the injection.
Surjectivity on section kernels is not
part of this assertion.

\subsection{Evaluations and precomposition}\label{sub:generic129-2}

\sectionopening{In this subsection, we identify precomposition in
Proposition~\ref{prop:secondkernel} with a map of the systems of equations,
keeping track of the Frobenius action on scalars.}

An equivalent description of this kernel
uses additive maps for all line offsets $a$
from $P$,
\begin{equation}\label{eq:rootmap}
 \begin{gathered}
     h_a:H^0(P,\OO_P(qa-G))\longrightarrow M_{b+a},\\
        h_{a+c}(y^q z)=y h_a(z),
                 \qquad y\in H^0(P,\OO_P(c)).
 \end{gathered}
\end{equation}
Here the source uses external scalars
through $q$th powers. The forward map
is evaluation after restriction. For the
reverse direction set
$m_{i,\sigma}=h_A(v_{i,\sigma})$, viewing
the columns as sections by~\eqref{eq:frobtwist}.
For $z\in H^0(P,\OO_P(qa-G))$ the
identity for $v_i,l_i$ on $P$ reads
\[
            s_i^q z=\sum_\sigma
                         l_{i,\sigma}(z)^q v_{i,\sigma} .
\]

Consequently
\begin{equation}\label{eq:rootevaluation}
      s_i h_a(z)=\sum_\sigma l_{i,\sigma}(z)m_{i,\sigma}.
\end{equation}
On the columns $v_{i,\sigma}$ these are the kernel
equations; as the $s_i$ cover, this proves
the equivalence, including uniqueness for
all offsets. It suffices here to use a free
lattice indexing the chosen lines, containing
the internal offsets and the shifts $A_i$, with all
the indicated section spaces. In the
corresponding direct sum one may put the
evaluation zero in degrees outside
$q$ times the lattice minus $G$, since
multiplication by $q$th powers preserves
this coset and its complement. The root
identity for sums then follows by additivity
of Frobenius.

The evaluations in~\eqref{eq:rootevaluation}
are measured maps: the column
of multiplications by the $s_i$ out of
$M_{b+a}$ is injective. The right sides
in~\eqref{eq:rootevaluation} factor through
this injection by the ordinary calculation,
and all its terms are finite projectives.
The unique factorization survives under
the subsequent changes, since they preserve
that injection and the formula.

A scalar map of source bundles
$T:D_{e,G'}\to D_{e,G}(a)$ gives
\begin{equation}\label{eq:precompose}
   K^G_{e,b}(M)\longrightarrow K^{G'}_{e,b+a}(M),
                   \qquad h\longmapsto h(a)T .
\end{equation}
For instance an internal multiplier of
degree $qa+G'-G$ gives such a map by
\eqref{eq:frobtwist}. For the
target coordinates $m'_{j,\rho}$ use
the identity for $v_i,l_i$ on $D_{e,G}(a)$:
\[
             s_i m'_{j,\rho}
                 =\sum_\sigma(l_{i,\sigma}T v'_{j,\rho})m_{i,\sigma}.
\]
Indeed apply $h$ after $v_i l_i=s_i1$
with all shifts.

For global columns this
is~\eqref{eq:rootevaluation}. A column
defined only on $B$ or on a compact test
need have no global extension. For the
scalar entries use~\eqref{eq:spreadmap}
with the parameter multipliers invertible
over $B$, or the compact arrows of
Section~\ref{sec:realizedcompact} on
the test. The same joint injection by
the $s_i$ realizes the target coordinates.
Precomposition reverses the order of
source maps and commutes with compatible
maps on targets.

\subsection{Uniform orders for the equations}\label{sub:generic129-3}

\sectionopening{In this subsection, we apply Theorem~\ref{th:realizedgerms}
to compute the kernel on germs with restriction orders independent of $e$.}

When $M=E_\alpha(N)$ and $b$ is fixed,
the orders for computing the solution
germs in~\eqref{eq:secondkernel} are
uniform in $e$ for the fixed shifts of the pairs $v_i,l_i$.
Indeed use
Theorem~\ref{th:realizedgerms} at the
unknowns and equations, including their
line offsets. The same orders work for
any finite number of copies. The kernel
argument after that theorem applies to
matrices of any size.

The restrictions
of solution germs are exactly the stable
images of solutions at finite orders.
In particular on compatible tests with chosen sheets
one may use Section~\ref{sec:namedgluing}
on both the unknowns and equations. A
formal system of precompositions defined
compatibly on all these tests acts on germs
by a measured arrow, with compositions
and precomposition order verified on
finite tests.

There is also an explicit factorization
on the kernel sheaf. Obtain $c_l$ and the
ordinary factorizations
\eqref{eq:uniformfactors} on the unframed
sheaf $M$. Place the latter between $R_i$
and $T_i$ on sheaves, applying them on
each copy. This factors $s_i c_l$ on the
kernel through a sum of lines of twist
$(a_l-d_l)H+A$, with total shift
$a_lH+2A$, by~\eqref{eq:secondframes}.
These sections cover $Y$. The argument
may be used near $Y$ alone. A lift of
$c_l$ through a map onto $M$ gives a
lift of $s_i c_l$ through the induced
map on kernels in the same way, since
the latter commutes with $T_i$. We use
no global negative cohomology estimate
on a Hom sheaf away from the opens $D(s_i)$.

\section{The dual Euler calculation on compact supports}\label{sec:dualfibreeuler}

\sectionopening{In this section, we compute the limit of the Euler
characteristic of the Hom sheaf in Proposition~\ref{prop:secondkernel} after
division by the Frobenius rank.}

Take first a compact coefficient $U$
at a single anchor with its compatible choice of sheet.
For this fixed $U$ and event $A_0$
use $M=E_\alpha(U,A_0,N)$ in
Section~\ref{sec:secondkernel}. One may
also take the whole compact tensor,
with the corresponding weight convention.
In this section write
\[
           \mathcal K^G_e(M)
                =\mathcal H\!om_B(D_{e,G},M).
\]
Since $D_{e,G}$ is locally free near the
compact support, $\mathcal K^G_e(M)\simeq
D_{e,G}^\vee\otimes M$ there; both sheaves
vanish off the support of $M$.

\subsection{A common finite list of twists}\label{sub:generic130-1}

\sectionopening{In this subsection, we reduce the cohomology calculation in
Theorem~\ref{th:dualweight} to a fixed finite set of twists independent of
$e$.}

Let $c_B+1$ be the number of
members of a fixed finite affine cover
of $B$ with affine intersections, and put
$a_0=|\mathcal I|$, the number of pairs $(v_i,l_i)$.
Near the compact support start with
$V_0=D_{e,G}^\vee$. The duals of the $l_i$
give a surjection
\[
             \pi_0:P_0'\longrightarrow V_0,\qquad
             P_0'=\OO_B(-A)^{a_0r'} .
\]
For each $i$ there is a return
$u_{0,i}:V_0\to P_0'(2A)$ in the $i$th block
by the dual of $v_i$, with
$\pi_0(2A)u_{0,i}=s_i1$. Given such data
at $j$, set $V_{j+1}=\ker\pi_j$.

The maps
\[
        s_i1-u_{j,i}\pi_j:
                       P_j'\longrightarrow P_j'(2A)
\]
land in $V_{j+1}(2A)$ and restrict on
$V_{j+1}$ to multiplication by $s_i$.
Their shifted sum gives $\pi_{j+1}$ from
$\bigoplus_i P_j'(-2A)$, and inclusion
into block $i$ gives $u_{j+1,i}$.
Consequently at every step
\begin{equation}\label{eq:dualresolution}
 \begin{gathered}
   0\longrightarrow V_{j+1}\longrightarrow P_j'
          \xrightarrow{\pi_j} V_j\longrightarrow 0,\qquad
        P_j'=\OO_B(-(2j+1)A)^{a_0^{j+1}r'} .
 \end{gathered}
\end{equation}
All the sequences split locally on $D(s_i)$ by inverting
$s_i$. The coherent modules and maps may
be taken on all of $B$ by the same kernel
construction starting with the global
coherent dual. Indeed the identities for $v_i,l_i$
are global, and the inclusion of each
kernel in its defining term is global.
Surjectivity is needed only near the support.

Tensoring by $M$ gives exact sequences
on $B$, also after twists, all of whose
cohomology groups are finite projectives:
the sheaves
$M\otimes V_j$ are summands of the full
tensor of $E_\alpha(N)$ with the coherent
compact coefficient $U_B\otimes V_j$.
Use the spreading and the all-twist
calculation in
Section~\ref{sec:realizedcompact}.

For an arbitrary $b$ and $0\le i\le c_B$
the resulting long exact sequences give
\begin{equation}\label{eq:dualbound}
 \frac{\ell H^i(B,\mathcal K^G_e(M)(b))}{r'}
 \le\sum_{j=0}^{c_B-i} a_0^{j+1}
             \ell H^{i+j}\big(B,M(b-(2j+1)A)\big).
\end{equation}
Indeed at each step the free term contributes
its indicated cohomology, and what remains
injects into the next cohomology for
$V_{j+1}$. The cover bound terminates the
estimate. In particular summing over $i$
and using~\eqref{eq:fibrelengthbound} bounds
the total divided length by
\begin{equation}\label{eq:dualboundtotal}
 \lambda\mu(A_0)
       \left(\sum_{j=0}^{c_B}a_0^{j+1}D'(U,b-(2j+1)A)\right)
                                    \sum_{\nu=0}^{b'}\dim N_\nu .
\end{equation}

There is $n_0$ depending only on the fixed
coefficient, offsets and geometry such that
\begin{equation}\label{eq:dualhigh}
 H^{>0}\big(B,\mathcal K^G_e(M)(b+nH)\big)=0
                       \qquad(n\ge n_0,\ e\ge0).
\end{equation}
Indeed it suffices to choose the positive
range of Section~\ref{sec:realizedcompact}
for the finitely many twists
$b-(2j+1)A$, $0\le j\le c_B$, of $M$.
Thus we need no uniform first-operation
threshold for the varying compact coefficients
$U\otimes D_{e,G}^\vee$.

\subsection{The two factors and the event}\label{sub:generic130-2}

\sectionopening{In this subsection, we determine the effect of duality on the
two factors in~\eqref{eq:incopweight} and track the probability of the
prescribed event.}

Extend the expression $w$ in
\eqref{eq:incopweight} by real linearity
in supported classes at the given name.
This is well defined by additivity of $h$,
the derived intersection and the parameter
restriction. Write
\begin{equation}\label{eq:dualweight}
           w^\vee(U,A_0,b,N)
                =w(\mathcal J_- U,A_0,b,N).
\end{equation}
Thus the class evaluated at the mark
in the second term of this expression is
$\mathcal J b_P^![U]$, twisted by $b$,
since multiplication by the bundles near
the mark commutes with restriction. The
probability in that term is still
$\mu(C_i\cap\gamma A_0)$ for each test $i$.

\begin{theorem}\label{th:dualweight}
For every $b$ and fixed $G$ one has
\begin{equation}\label{eq:dualweightlimit}
        \lim_{e\to\infty}
        \frac{\chi_\ell(\mathcal K^G_e(M)(b))}{r_e}
                    = w^\vee(U,A_0,b,N).
\end{equation}
For $G=0$ the expression before the limit
is exactly $w(\mathcal J_-(q_e^{-1})U,A_0,b,N)$.
For each $G$ the error in the limit is
$O(q_e^{-1})$ with the data fixed. On
the high twists in~\eqref{eq:dualhigh} this
is a formula for the limit of the divided
length of~\eqref{eq:secondkernel}.
\end{theorem}
\begin{proof}
For any coherent $V$ on $P$ locally free
near the compact support, the projector for
$U\otimes V$ acts by the projector on the
$U$ tensor, with identity on $V$.
Indeed, use a surjection onto $V$ by a sum
of negative twists on $P$. Tensor with $U$,
restrict to $B$ and tensor with $E_\alpha(N)$.
The result is still surjective, and both
asserted projectors intertwine this map
with the direct sum projector by naturality
and twist compatibility, so they agree.
In particular with $V=D_{e,G}^\vee$, taken
first on $P$, its restriction is the desired
dual near $Y$. Proposition~\ref{prop:fibrelengths}
now gives
\begin{equation}\label{eq:dualweightfinite}
    \chi_\ell(\mathcal K^G_e(M)(b))
                 =w(U\otimes D_{e,G}^\vee,A_0,b,N).
\end{equation}
The only projection used on the Hom here
is postcomposition on the target; in
particular there is no further
probability factor.

For $G=0$ apply~\eqref{eq:interpoperators}.
In general apply the polynomial identity in
the proof of Proposition~\ref{prop:eulerpolys}
to $[\OO_P(-G)]$ in place of $[\OO_P]$.
It gives
\[
       r_e^{-1}[D_{e,G}]=
                    \sum_{i=0}^d b_i(q_e^{-1})[D_{i,G}].
\]
At zero the interpolation polynomial in
the operator $V_F$ is the projector for
$p^d$. It kills the subgroup generated in
support dimension at most $d-1$ by the
same support calculation.

The difference $[\OO_P(-G)]-[\OO_P]$
belongs to that subgroup. Indeed a common
sufficiently negative twist maps generically
isomorphically into each of the two lines
using nonzero sections, with cokernels of
smaller support dimension. Thus the value
at zero is independent of $G$. Apply the
second map of~\eqref{eq:interpext} with
argument $U$. Only degree zero occurs on
each $D_{i,G}$ by local freeness near the
support. Hence the obtained polynomial of
classes at zero is $\mathcal J_- U$.
Evaluating $w$ proves~\eqref{eq:dualweightlimit}
with the stated error since the other
powers of $q_e^{-1}$ have positive degree.
The vanishing~\eqref{eq:dualhigh} proves
the last claim.
\end{proof}

For a larger support with a chosen sheet take the
component filtration of
Section~\ref{sec:namedgluing} and sum
the formulas for its successive quotients,
using their individual translations in
$\mu(C_i\cap\gamma A_0)$. Indeed on a
neighbourhood of the support tensoring
with $D_{e,G}^\vee$ preserves the filtration
and quotients by local freeness. The
compact tensor and the projections respect
the sequences, so additivity of Euler
length proves the finite-index assertion.
It is independent of the filtration,
hence so is the limit. For the high
threshold take the maximum for this
finite list. In the limit the tuple,
auxiliary module, twists and compact
coefficient are all fixed.

All the bounds and the identity for a
projected datum transport to changes on
projectives which multiply length by a
constant, including zero, with that factor
outside the formulas. For a finite weighted
sum over tuples the same conclusion follows
by summing the separate values. If the
weights vary with $e$ but are probabilities
on a fixed finite list, the error in the
weighted limit comparison is at most the
maximum of the individual errors. This
last observation would require a new
uniform bound for a growing list of varying
coefficients.

\section{Internal denominators in the Hom calculation}\label{sec:dualdenominators}

\sectionopening{In this section, we estimate the kernel and cokernel of
scalar precomposition and prove convergence in each cohomological degree,
refining Theorem~\ref{th:dualweight}.}

We work with the kernels on sections in
Section~\ref{sec:secondkernel}, including
germs and nilpotent thickenings. The same
argument works for a target kernel of
section equations with compatible scalar
maps, since the evaluations and detection
by the covering forms hold on that kernel
as well.

Fix a nonzero scalar section $t$ of a line
$T'$ on $P$ and use it internally. The
map $D_{e,G+T'}\to D_{e,G}$ induces by
precomposition
\begin{equation}\label{eq:prect}
          u_e:K^G_{e,b}(M)\longrightarrow
                         K^{G+T'}_{e,b}(M).
\end{equation}
Choose a common shift $A$ as in
Lemma~\ref{lem:uniformframes} for these
two internal lines (possibly $A\ne A_f$). Write
\[
   V_{e,G}(a)=H^0(P,\OO_P(qa-G)),\qquad
   w_e=\dim_k\operatorname{coker}
      \big(t:V_{e,G+T'}(A)\longrightarrow V_{e,G}(A)\big)
\]
with the external scalar law of
\eqref{eq:rootmap}.

\begin{prop}\label{prop:dualdenominators}
For every indicated offset $b$,
\begin{equation}\label{eq:dualdenominators}
 \begin{aligned}
     \ell\ker u_e&\le w_e\,\ell M_{b+A},\\
     \ell\operatorname{coker}u_e&\le
                       w_e\,h^0(P,2A)\,\ell M_{b+3A}.
 \end{aligned}
\end{equation}
Here $w_e=O(q^{d-1})$ if $d>0$ and
$w_e=0$ for $d=0$. Thus when the indicated
target lengths are bounded, the two defects
divided by $r_e$ tend to zero.
\end{prop}
\begin{proof}
The scalar map is injective since $P$ is
integral, and its cokernel has dimension at
most $h^0((t=0),\OO_P(qA-G)|_{(t=0)})$
by the divisor sequence. The ordinary
dimension agrees with the external one
since $k$ is perfect. The bound now follows
from~\eqref{eq:sectbound} in support
dimension at most $d-1$ or directly in
dimension zero.

Choose a $k$-linear complement $W_e$ to
$tV_{e,G+T'}(A)$ in $V_{e,G}(A)$. For
$h\in\ker u_e$ the evaluations on
$t$-multiples vanish, so the values of $h$ on
a basis of $W_e$ determine its values on all
columns $v_{i,\sigma}$; this measured
injection gives the first bound.

For the other direction form the scalar
spaces
\[
 \begin{aligned}
      B_e'&=\operatorname{im}\big(
               H^0(P,2A)\otimes_k W_e\longrightarrow V_{e,G}(3A),
                         \quad y\otimes w\longmapsto y^q w\big),\\
      V_e'&=\{z\in V_{e,G+T'}(3A):tz\in B_e'\}.
 \end{aligned}
\]
Then $\dim V_e'\le h^0(P,2A)w_e$ by
injectivity of $t$. We claim that every
solution $h'$ in the target vanishing on
$V_e'$ lies in the image of $u_e$.

For the columns of the maps $v_i$ for $D_{e,G}$ write
\[
               v_{i,\sigma}=t z_{i,\sigma}+w_{i,\sigma},
                \quad z_{i,\sigma}\in V_{e,G+T'}(A),
                       \quad w_{i,\sigma}\in W_e .
\]
Put $m_{i,\sigma}=h'_A(z_{i,\sigma})$.
For any $z\in V_{e,G+T'}(A)$ and $y=tz+w$
with $w\in W_e$ we have
\[
       \sum_\sigma l_{i,\sigma}(y)^q z_{i,\sigma}
                             -s_i^q z\in V_e' .
\]
Indeed its product by $t$ is
$s_i^q w-\sum_\sigma l_{i,\sigma}(y)^q w_{i,\sigma}$
by the identity for $v_i,l_i$. Apply $h'_{3A}$ to
obtain
\[
                 \sum_\sigma l_{i,\sigma}(y)m_{i,\sigma}
                                      =s_i h'_A(z).
\]

For $y=v_{j,\rho}$ with its chosen
decomposition these are exactly the
equations~\eqref{eq:secondkernel} on $m$,
giving a solution $h$. For $y=tz$,
\eqref{eq:rootevaluation} gives
$s_i h_A(tz)=s_i h'_A(z)$ for all $i$, so
$h_A(tz)=h'_A(z)$ by the cover. Taking for
$z$ the chosen generating columns of
$D_{e,G+T'}$ gives $u_e(h)=h'$.

These operations factor the inclusion of
the common kernel of the evaluations on
$V_e'$ through $u_e$ by measured arrows,
using the indicated evaluations at the
$z_{i,\sigma}$. Therefore the cokernel is
a quotient of the image of the evaluation
map on a basis of $V_e'$. This proves
the second estimate. Division by $q^d$
gives the remaining assertion.
\end{proof}

The argument applies even when $t$ vanishes
identically on the compact support. It is
essential here that the sections used in
$V_{e,G}(a)$ are on $P$. The degree loss
also matters. For the map on the Frobenius
fibre of Example~\ref{ex:internalfibre},
dualizing leaves the same two defect
dimensions. After division by $q$, precomposition
by the fixed coordinate has vanishing defects
in the limit, while precomposition by its
$q$th power still has kernel and cokernel
of length one.

\subsection{Restriction images}\label{sub:generic131-1}

\sectionopening{In this subsection, we transfer the bounds in
Proposition~\ref{prop:dualdenominators} to the images of the restriction maps
used in Theorem~\ref{th:realizedgerms}.}

Let
$f:A_1\to A_2$ and $f':A'_1\to A'_2$ be a
commuting square with vertical arrows
$u_i:A_i\to A'_i$ in an abelian category
with length. For $u:\operatorname{im} f
\to\operatorname{im} f'$ one has
\begin{equation}\label{eq:dualimagebound}
      \ell\ker u\le\ell\ker u_2,\qquad
      \ell\operatorname{coker}u
                            \le\ell\operatorname{coker}u_1 .
\end{equation}
Indeed $\ker u\subseteq\ker u_2$, and the
composite $A'_1\to\operatorname{coker}u$ is
epic and kills $\operatorname{im}u_1$.

Thus for the image of
restriction from a higher to a lower order
one uses only the kernel at the lower and
the cokernel at the higher. This estimate
and~\eqref{eq:kernelerror} apply after the
same coefficient change on the entire
diagram. In particular the comparison for
germs in Section~\ref{sec:secondkernel}
also follows from the estimates on two
fixed compact orders.

\subsection{Cohomology in every fixed twist}\label{sub:generic131-2}

\sectionopening{In this subsection, we use finite complexes to extend the
estimates of Proposition~\ref{prop:dualdenominators} to cohomology in
arbitrary fixed twists.}

For a map $f:X^\bullet\to Y^\bullet$ of
bounded complexes write
$k_j=\ell\ker f^j$ and
$c_j=\ell\operatorname{coker}f^j$,
zero outside the range. Filtering its
cone by retaining the terms of both
complexes of index at least $j$ gives
successive quotients $X^j\to Y^j$ in
degrees $j-1,j$. The filtration sequences
and then the cone sequence give
\begin{equation}\label{eq:cohdenominators}
\begin{aligned}
 \ell H^i(\operatorname{cone}f)&\le c_i+k_{i+1},\\
 \ell\ker H^i(f)&\le c_{i-1}+k_i,&
 \ell\operatorname{coker} H^i(f)&\le c_i+k_{i+1}.
\end{aligned}
\end{equation}

For the precomposition in~\eqref{eq:prect}
take one power $l$ large enough to use
the complex of nonempty subsets
\eqref{eq:realizedcomplex} at the fixed
offset $b$ for both Hom sheaves. This
is possible uniformly in $e$ by
\eqref{eq:dualhigh}. The arrows commute
with the differentials by external scalar
linearity. If there are $g$ covering
sections, set $b_j=b+(j+1)lH$ for
$0\le j<g$. Then
\eqref{eq:dualdenominators} gives
\[
 k_j\le\binom g{j+1}w_e\,\ell M_{b_j+A},
 \qquad
 c_j\le\binom g{j+1}w_e\,h^0(P,2A)\,
                                 \ell M_{b_j+3A}.
\]
For fixed data all the defects in
\eqref{eq:cohdenominators} are therefore
$O(q^{d-1})$ by~\eqref{eq:fibrelengthbound},
and zero in dimension zero.

In particular the dependence on the fixed
internal twist in~\eqref{eq:dualweightlimit}
can be removed one cohomology group at
a time. Choose a line $L$ with
$H^0(P,L)\ne0\ne H^0(P,L-G)$, by high
twisting. Use the precompositions with
internal twists $0\to L\leftarrow G$.
The differences of the lengths at the two
ends, divided by $q^d$, are $O(1/q)$
in every degree. This argument only
uses the high vanishing and the fixed
denominator bounds.

\subsection{An ordinary limit in each degree}\label{sub:generic131-3}

\sectionopening{In this subsection, we show that the normalized lengths in
each degree have limits independent of $G$ and recover the alternating sum
in~\eqref{eq:dualweightlimit}.}

For fixed compact coefficients convergence holds in each
degree before taking the alternating sum
in~\eqref{eq:dualweightlimit}. Retain the notation of
Section~\ref{sec:dualfibreeuler},
including the convention $\mu(A_0)=1$ for
an unprojected compact coefficient. Put
\[
 V^i_{e,G}(M,b)=H^i(B,\mathcal K_e^G(M)(b)),
 \qquad
 Z(M)=\lambda\mu(A_0)\sum_{\nu=0}^{b'}\dim N_\nu .
\]

\begin{prop}\label{prop:ordinarycompact}
There exist real numbers $h_i(M,b)$ independent
of the internal line $G$ such that
\begin{equation}\label{eq:ordinarycompact}
 \left|r_e^{-1}\ell V^i_{e,G}(M,b)-h_i(M,b)\right|
          \le C_{U,b,G,i}\,q_e^{-1} Z(M).
\end{equation}
For the map on $V^i_{e,G}$ induced by a fixed
external morphism $M(b)\to M'(c)$ of realized
sheaves respecting the right coefficients,
the divided rank likewise has an ordinary
limit independent of $G$, with error bounded by
the sum of the two endpoint bounds, enlarging
the constants if necessary.

The constants have the uniformity of
\eqref{eq:fibrelengthbound}. Moreover
\[
       \sum_i(-1)^i h_i(M,b)=w^\vee(U,A_0,b,N).
\]
\end{prop}
\begin{proof}
For each fixed nonzero internal section and
pair of lines in~\eqref{eq:prect} the two
defects in degree $i$ are
$O(q_e^{d-1}Z(M))$. Indeed the common high
range in~\eqref{eq:dualhigh} fixes the
power $l$ in the preceding calculation,
and~\eqref{eq:fibrelengthbound} supplies
the factor $Z(M)$ at every offset there.

Choose one nonzero $s=s_i$ and the two
maps $v,l$ of~\eqref{eq:uniformframes} at
index one. Write $A=A_f$ and $a=p^d$.
Pushing forward $l(-2A),v,l$ by $F_P^e$
and restricting to $B$ gives
\begin{equation}\label{eq:ordinaryframe}
 D_{e+1,2pA}\xrightarrow{g'_e}D_{e,A}^{\oplus a}
   \xrightarrow{f_e}D_{e+1,0}\xrightarrow{g_e}D_{e,-A}^{\oplus a}.
\end{equation}
Here $g_e f_e$ is internal
multiplication by $s$ on $a$ copies at
index $e$, and $f_e g'_e$ is
internal multiplication by $s^p$ at index
$e+1$. Indeed $G_1(0)(-2A)=G_1(-2pA)$
by the projection formula, and the scalar
action on $G_1(0)$ takes a $p$th power.
Both internal sections are fixed as $e$
varies.

On cohomology of Hom the arrows reverse:
$\ker f_e^*\subseteq\ker\big((g'_e)^* f_e^*\big)$
and $\operatorname{coker}f_e^*$ is a quotient of
$\operatorname{coker}(f_e^*g_e^*)$. Thus
both defects are $O(q_e^{d-1}Z(M))$.
Comparing internal lines $0,A$ by a
nonzero section of $A$ gives
\[
 \big|\ell V^i_{e+1,0}(M,b)
             -a\,\ell V^i_{e,0}(M,b)\big|
                    \le C q_e^{d-1}Z(M).
\]
Dividing by $r_{e+1}=a q_e^d$ and summing the
geometric tail proves
\eqref{eq:ordinarycompact} for zero.
The common positive twist comparison above
proves it for $G$. For external morphisms all
the precompositions give commuting squares.
By~\eqref{eq:dualimagebound} the change of
image length is bounded by the sum of the
indicated defects at the two ends. The same
tail argument applies. Finally the cover
bounds the cohomological range, so the
alternating sum follows from
Theorem~\ref{th:dualweight}.
\end{proof}

In particular sums of the absolute errors
over disjoint events for a common coefficient
and auxiliary module use only their total
measure. Further exact changes on projectives
with a common length multiplier scale the
estimates by that multiplier. This controls
numerical limits for fixed external diagrams.

\subsection{Dividing by the Frobenius rank}\label{sub:generic131-4}

\sectionopening{In this subsection, we apply the quotient construction
of~\eqref{eq:divfam} to make the scalar maps of
Proposition~\ref{prop:dualdenominators} invertible.}

Use the same quotient and realization as
in~\eqref{eq:divfam}, now over the coefficient
ring following the first realization or a
subsequent change. In this operation the
objects before division must be finite
projectives with length $O(r_e)$. Denote the
result of taking the family of kernels by
\[
             \Theta^G_b(M)=\mathfrak F_e K^G_{e,b}(M).
\]
Here and in using~\eqref{eq:divfam} we
allow a datum already depending on $e$
provided it has all the indicated uniform
bounds and identities. In particular at
fixed offsets $b+A,b+3A$ take the target
section lengths bounded. This holds for the
fixed data by
\eqref{eq:fibrelengthbound} and~\eqref{eq:germbound}.
The equations and unknowns of
\eqref{eq:secondkernel} then have the required
bounds, since the number of pairs $(v_i,l_i)$
is fixed. The arrow $\mathfrak F_e u_e$ is
an isomorphism by~\eqref{eq:dualdenominators}.

When changing the pairs of maps use their union as in
Section~\ref{sec:secondkernel}. Its
additional fixed offsets are allowed by
the same bounds. Thus using the larger
shift in~\eqref{eq:dualdenominators} does
not change the map computed on the initial
pairs. The inverse is natural in the
arrows intertwining~\eqref{eq:prect}. The
relations between fixed denominators hold
after division, by using their products
and the composition law. This gives the
inverses in one and the same category.
We do not divide by $t$ at an individual
finite Frobenius index.

For compact coefficients the positive
range~\eqref{eq:dualhigh} and the full
Euler conclusion of
Theorem~\ref{th:dualweight} pass to this
operation as follows. Use the section kernels
at the external twists $b+nH$ to form a
graded module, with all scalar actions
transported. The augmented coordinate
complex of any fixed positive power is
exact at every high starting degree by
\eqref{eq:dualhigh} before division, hence
also after it by the length bound and
exactness. Its filtered limit on the
ordinary realized modules gives the
augmented \v{C}ech calculation. At any
fixed lower degree use a single sufficiently
large power and the nonempty subsets.

Thus each cohomology group of the resulting
sheaf is the divided image of its family
of cohomology groups. This uses
\eqref{eq:dualbound} for the length bound
and the same finite comparison as in
\eqref{eq:realizedcomplex}. The calculation
includes the maps, in particular the
comparison to the lower-degree
section kernel by restriction of the
augmentation.
For a fixed compact coefficient the length in
each degree is precisely $h_i(M,b)$, by
\eqref{eq:divfam} and
Proposition~\ref{prop:ordinarycompact}.
The same identification with an ordinary limit
holds for the ranks of induced maps between
fixed compact coefficients.

For a fixed datum its Euler length is
therefore $w^\vee(U,A_0,b,N)$, with the
same multiplier convention after a change.
More explicitly, in the ordinary sheaf
calculation one can first localize on
$P$ and use the parameter equations as in
Section~\ref{sec:realizedranges}. For a
fixed tuple all the required field
actions, including the inverses of nonzero
parameter polynomials, are induced by
their action before division. The support
on any prescribed compact order of the
datum is preserved by its scalar ideal
equations. The cohomology comparison
above concerns the sheaf over the same
generic fibre. It does not interchange
the divided realization with taking
sections on arbitrary affine opens.

\section{The second substitution on compact supports}\label{sec:secondsubstitution}

\sectionopening{In this section, we construct the action on the normalized
Hom spaces and prove the multiplication law in
Lemma~\ref{lem:normalizedwordaction}.}

We apply the second part of
Theorem~\ref{th:colouraction} to the projections
already on the realized compact section
objects, keeping the geometric scalars
external; the other scalar action needed
for substitution depends on $e$.

\subsection{The two scalar actions}\label{sub:generic132-1}

\sectionopening{In this subsection, we distinguish the fixed scalar action
from the action depending on the Frobenius power in the second construction
of Theorem~\ref{th:colouraction}.}

Start with $\mathcal P(\widehat Q)$ and
a central field $K$ containing $k$ through
the external embedding. Take for example
$K=K_1$ in Theorem~\ref{th:Laurentrealization}.
We have kept the extension of the operator
ring $\mathscr T$, so this category is
admissible as in Theorem~\ref{th:colouraction}.
We can likewise work after an exact change
into an admissible category, provided the
specified diagrams are carried along and
the event bounds hold there. All actions
on maps below are in a single such diagram.
One may take the length-preserving realization
of the resulting admissible category in
projectives as part of the change.

For a compact test on $U$ with a chosen sheet use the
whole section object
\[
        V(U,b)=H^0(B,E_\alpha(N)(b)\otimes U_B)
\]
with the first family $P_A$ from that
sheet. For every fixed such $U,b$ there is
a finite bound on its density for the
events by Sections~\ref{sec:fibrelengths}
and~\ref{sec:namedgluing}. This assertion
uses the estimate with the factor $\mu(A)$,
including for low twists. These ranks need
not be proportional to $\mu(A)$.

Take the one underlying $K$-linear exact
functor of the second construction in
Theorem~\ref{th:colouraction} and denote it
by $J_\sigma$. At index $e$ take the action
$\rho_{e,V}$ of $B_\sigma$ relative to
$z\mapsto\iota_{\rm ext}(z^{1/q})$, with
$q=p^e$ as above. Suppress earlier changes
of coefficients. For $f:V\to V'$ with
$fP_A=P'_{\gamma A}f$ we have
\begin{equation}\label{eq:secondsigma}
 \begin{aligned}
  \rho_{e,V}(z)&=J_\sigma(z^{1/q}1_V)
                                    &&(z\in k),\\
  \rho_{e,V}(\operatorname{col}(A))
                &=J_\sigma(P_A),\\
  J_\sigma(f)\rho_{e,V}(v)
                &=\rho_{e,V'}(m_\gamma v)J_\sigma(f)
                                    &&(v\in B_\sigma).
 \end{aligned}
\end{equation}
This is one functor for all $e$, with the
choice of the embedding in the action only.

Taking $f=P_A$ and $\gamma=1$ shows that
$J_\sigma(P_A)$ commutes with the whole
represented algebra. The underlying
change can be used on the whole category,
even on objects with no given family of
events. We use the additional action only
on objects for which the family has been
specified.

On the same test with the chosen sheet the scalar entries
in~\eqref{eq:secondkernel} intertwine the
projections with $\gamma=1$. Acting on
each coordinate by the representations
in~\eqref{eq:secondsigma} thus gives a
representation on $J_\sigma K^G_{e,b}$
for that compact coefficient. It is compatible
with the scalar precompositions, since in
the formulas for the target columns
all maps have translation one.

\subsection{Substitution at a finite order}\label{sub:generic132-2}

\sectionopening{In this subsection, we evaluate each word on the Frobenius
thickening of a closed subscheme and verify the scalar relation required
by~\eqref{eq:precompose}.}

For this calculation use the transported
$\Sigma$ of~\eqref{eq:colourletters} and
\eqref{eq:linepull}, still with coefficients
in $B_\sigma$. Denote it by $\Sigma^0$ to
distinguish it from its first representation
in Section~\ref{sec:incsymbols}. Recall
$c=D_0^6$, $c'=D_0^2$ and $h_{\rm in}=cc'$.
Writing the chosen sheet as a subscript, we have
\begin{equation}\label{eq:secondraw}
 \begin{aligned}
     \mathscr E_{\gamma\eta,\gamma A}
                          &=\mathscr E_{\eta,A},\\
     \Sigma^0_{\gamma\eta}(v)&=m_\gamma\Sigma^0_\eta(v),\\
     \Sigma^0_\eta[\mathscr E_{\eta,A}]
                          &=c\,\operatorname{col}(A).
 \end{aligned}
\end{equation}
In fact the two section degrees in $H$
are $2t,4t$ and the last scalar is the
image of $c_0^2 b_{\rm lab}^2$ under
\eqref{eq:linepull}, with $b_{\rm lab}$
the form there denoted by $b$. These
identities are before choosing an action of
$B_\sigma$ on the new coefficients. In
particular we have not substituted the
first conjugated product $B_e$ of
\eqref{eq:singleletter}.

Let $C\subset P$ be a closed test equipped with a choice of sheet,
with ideal $I$ annihilating $U$. For a
word array of length $j$ and external
degree $n$ restrict the numerator to
$C^{[q]}$ as in~\eqref{eq:compactwords}.
One may also start with an array on that
bracket power. These computations use the
whole bracket power, even on reduced $C$.
For example on a chart with $l$ generators
of $I$ and $\mathcal I_{Y_P}^m\subset I$,
\[
   \mathcal I_{Y_P}^{m(l(q-1)+1)}
          \subset I^{l(q-1)+1}\subset I^{[q]}
\]
by counting exponents. This makes every
formal restriction used here a finite-order
calculation for fixed $e$.

Substitute $\Sigma^0_\eta$ in the array
$\beta_e$, multiplying the $j$ resulting
factors in their written order. By
algebraic tensor products at that order
the result is a finite sum
\begin{equation}\label{eq:secondnumerator}
 \begin{gathered}
        \sum_\xi a_\xi\otimes v_\xi,\qquad
          v_\xi\in B_\sigma,\qquad \Delta=6tjH ,\\
    a_\xi\in H^0\big(C^{[q]},
              \OO_P(qnH+\Delta)|_{C^{[q]}}\big).
 \end{gathered}
\end{equation}
One may compute on a finite set of charts,
taking a basis in the finite-dimensional
span of the coefficients used on those charts
and then gluing the scalar components.
The number of terms is allowed to depend
on $e$. The degree is $qn+2tj+4tj$.

By~\eqref{eq:froborder} each scalar factor
gives the internal multiplication map
\[
 T_{a_\xi}:D_{e,G+\Delta}|_C
                       \longrightarrow D_{e,G}|_C(nH).
\]
Indeed the internal twist after multiplication
is $-G-\Delta+qnH+\Delta$. Restrict this
map to the generic test. Write $L_{\beta,e,G}$
for the sum of the following maps on the
compact kernels, still before division by
$r_e$,
\begin{equation}\label{eq:secondpost}
 \begin{split}
      J_\sigma K^G_{e,b}&\longrightarrow
                    J_\sigma K^{G+\Delta}_{e,b+nH},\\
        h&\longmapsto
            \rho_e(v_\xi)\,h(nH)\,T_{a_\xi}.
 \end{split}
\end{equation}
Here the formula on $h$ denotes the arrow of
\eqref{eq:precompose} carried by $J_\sigma$,
followed by the representation on its target.

Explicitly, the columns $m'_j$ obtained by
precomposition with respect to the $v'_j$ are
determined by
\[
              s_i m'_j=(l_i T_{a_\xi} v'_j)^t m_i
                                     \qquad\text{for all }i,j .
\]
Both sides have external offset
$b+nH+2A_i+A'_j$. The entries apply to
$U$ as scalar sections on $C$, so the
whole equation is represented. Existence
follows by precomposition of the
local Hom maps on the test, as in
\eqref{eq:precompose}. Uniqueness follows
from joint injectivity of the $s_i$ on the
shifted sections.

We do not need to lift
the columns $T_{a_\xi}v'_j$ from $C$ to
global columns of the same degree. By
\eqref{eq:secondsigma} the action of
$v_\xi$ is compatible with these equations.
Moving a scalar $z\in k$ onto $a_\xi$
gives external multiplication by $z^{1/q}$
on the precomposition since the internal
action uses $q$th powers. Moving it to
$v_\xi$ instead gives exactly that same
scalar. Thus~\eqref{eq:secondpost} is
balanced over $k$ and the sum is independent
of the displayed expansion. The external
scalar law follows in particular by using
$z^q$ internally for $z$ externally.

The rank of the whole arrow is bounded
by the length of its source, which is
$O(r_e)$ by~\eqref{eq:secondkernel} for
the fixed coefficient. No sum of bounds over
the varying list of coefficients is needed.
Any two arrays agreeing on a tail induce
the same map after division.

\subsection{The divided action}\label{sub:generic132-3}

\sectionopening{In this subsection, we use
Proposition~\ref{prop:dualdenominators} to cancel the factors introduced by
substitution and check independence of the chosen denominators.}

Apply the divided realization of
Section~\ref{sec:dualdenominators} after
the same $J_\sigma$. Use brackets for the
resulting arrows and continue to write
$\Theta$ for the objects. Denote internal
precomposition by a fixed scalar $a$ by
$R_a$ with the corresponding shifts.

\begin{lemma}\label{lem:normalizedwordaction}
For a word array $\beta$ of length $j$ and external degree $n$
on the fixed compact test with chosen sheet, the map
\begin{equation}\label{eq:secondaction}
      \mathcal A_{\beta,G}=
          [R_{c^j}]^{-1}[L_{\beta,e,G}]:
                   \Theta_b^G\longrightarrow\Theta_{b+nH}^G
\end{equation}
is well defined. As $b$ varies, these maps give a unital graded
action on the family $(\Theta_b^G)_b$. An external scalar section
$y$ represented by $y^q$ acts by $y$.

The action extends to~\eqref{eq:widewords} and is independent
of the choice of denominator there.
\end{lemma}
\begin{proof}
The precomposition inverted in~\eqref{eq:secondaction} starts
at $G$ at external offset $b+nH$. Its inverse exists by
Proposition~\ref{prop:dualdenominators}.
Internal scalar multiplications commute,
and their precompositions commute with
the coefficient actions with the indicated
shifts. Thus the numerator maps for a
product give the composite with the
rightmost word acting first. Indeed the
reversal of precomposition only affects
the scalar factors, and the order of the
$v_\xi$ is unchanged. Move each inverse
in~\eqref{eq:secondaction} across the other
numerator by the same commuting square
and use $R_{c^j} R_{c^{j'}}=R_{c^{j+j'}}$.

This proves the product rule; additivity
at fixed length and summation over lengths
give an action. The
empty word with coefficient one gives the
identity. An external scalar section $y$
represented by $y^q$ acts by $y$ by
\eqref{eq:rootmap}.

For the enlargement~\eqref{eq:widewords}
with fixed denominator $a$ of degree $lH$,
the numerator starts in degree $qn+l-6tj$.
Substitute $\Sigma^0$ as above and multiply
also by $(c')^j$. The degree is now $qn+l$.
Use the inverse of $[R_a]$. Replacing both
the numerator and the denominator by a
common multiple composes both maps with
the same scalar precomposition, invertible
after division. Thus cross multiplication
proves independence of representation.
For the original words use $a=(cc')^j$.
Cancelling $[R_{(c')^j}]$ gives precisely
\eqref{eq:secondaction}. The same reasoning
applies on the compact scheme using the
sections of the enlarged algebra there.
Indeed at each fixed denominator the
compact calculation~\eqref{eq:compactwords}
uses that offset in place of $2tj$.
Sections on the compact scheme commute
with the filtered colimit of these
denominators by the finite affine cover
calculation.
\end{proof}

\section{The event and the restriction of the action}\label{sec:secondevent}

\sectionopening{In this section, we identify the projection associated with
an event on a compact test in Lemma~\ref{lem:compacteventimage}. We construct
the action of ambient word arrays on germs by passage to stabilized
restriction images.}

We use the whole space of compact sections in the numerator
construction of Section~\ref{sec:secondsubstitution} before
passing to the summand in the dual Euler formula.

\subsection{The operator associated with an event}\label{sub:generic133-1}

\sectionopening{In this subsection, we apply the last identity
in~\eqref{eq:secondraw} to determine the image of the operator associated
with $A$.}

At a closed test $C$ with a chosen sheet take the compact
letter~\eqref{eq:wordcolour}.

\begin{lemma}\label{lem:compacteventimage}
For the action of Lemma~\ref{lem:normalizedwordaction},
the compact letter $E_{\eta,A}$ acts by the image of the
event projection $J_\sigma(P_A)$ under the divided realization.
These projections commute with the word action on this test.
For the compact coefficient $U$ the image is naturally
$\Theta_b^G(E_\alpha(U,A,N))$, with $J_\sigma$ understood.
\end{lemma}
\begin{proof}
The last line of~\eqref{eq:secondraw} gives the numerator
$c\,\operatorname{col}(A)$ on $C^{[q]}$.
Hence in~\eqref{eq:secondpost} one has
the equality of measured arrows
\[
        L_{E_{\eta,A},e,G}=
                   J_\sigma(P_A)R_c=R_c J_\sigma(P_A).
\]

Here the projections on the two kernels
are induced by postcomposition. This
identity holds at the finite index, prior
to division, by~\eqref{eq:secondsigma}.
Cancelling $[R_c]$ proves
\begin{equation}\label{eq:secondevent}
                   \mathcal A_{E_{\eta,A},G}=[J_\sigma(P_A)] .
\end{equation}
In particular the letters in this action
give Boolean projections, and products of
letters correspond to intersections. The projections
commute with the action of all the other
words on the object with this sheet, by the
commutation in~\eqref{eq:secondsigma} and
the scalar compatibility of each target
projection. It does not require that a
letter be idempotent in the word algebra
itself.

On a tensor with coefficient $U$ the image
of~\eqref{eq:secondevent} is precisely
$\Theta_b^G(E_\alpha(U,A,N))$, with
$J_\sigma$ included as above. Indeed the
inclusion and retraction of the old summand
induce such maps on the section kernel by
the commuting squares, and these still
split after $J_\sigma$ and the divided
realization. Thus the alternating sum of lengths
on this image is~\eqref{eq:dualweight} for
an anchor coefficient. It includes the
single probability $\mu(C_i\cap\gamma A)$
in the marked contribution. Use the component
calculation of Section~\ref{sec:namedgluing}
for more general supports.
\end{proof}

\subsection{Intertwining on restrictions}\label{sub:generic133-2}

\sectionopening{In this subsection, we use the translation rule
in~\eqref{eq:translatedarrow} to compare the operators on different closed
subschemes.}

For a map of two compact coefficients
with chosen sheets, factor through its image and
split the map into pieces as in
\eqref{eq:translatedarrow}. For annihilating
ideals $I,I'$ on source and target,
\[
                  (I+I')^{[q]}=I^{[q]}+(I')^{[q]}
\]
by additivity of $q$th powers. Hence the
two restrictions of an ambient array agree
on $(I+I')^{[q]}$.
On a piece where the target sheet is $\gamma\eta$
and the source sheet is $\eta$,
the new numerator on that common part
differs exactly by $m_\gamma$ on its
coefficients, by~\eqref{eq:secondraw}.
The scalar entries of $v_i,l_i$ restrict by the
usual quotient arrows, and the target map
intertwines those coefficients with exactly
this translation by~\eqref{eq:secondsigma}.

Term by term, first compare each end
with the intermediate image using the same sheet
as at that end, restricting the scalar
multipliers in~\eqref{eq:secondpost}.
On the intermediate image change the sheet.
There the identity map has translation
$\gamma$ for the two systems of events, so
\eqref{eq:secondsigma} identifies the
substitutions. The scalar denominators
commute with these arrows. This proves
naturality of the action of the ambient
words on the sum of the pieces, also for
maps having no single translation.

A letter
with its event transforms as in
\eqref{eq:wordshift}. These arguments concern
composites of arrows, without requiring
a surjection onto the intermediate image
after taking sections. Generic maps with
scalar denominators are compared by
\eqref{eq:spreadmap} and inversion of those
external scalars on the generic fibre,
using the component prescription of
Section~\ref{sec:namedgluing}.

For a coefficient with no chosen sheet,
use~\eqref{eq:irreduciblepresentation}.
It remains exact through the middle for the section
kernels of Section~\ref{sec:secondkernel} by
flatness near $Y$ before taking those
kernels. The numerator maps of an ambient
array therefore act on this initial
kernel. This is independent of presentation
and natural by the common embedding and
additional coordinates argument of
Section~\ref{sec:namedgluing}. It agrees
with the preceding description wherever
a sheet has been chosen. Thus the numerator maps
are available at every fixed compact
order, prior to the inversion in
\eqref{eq:secondaction}.

\subsection{From orders to the whole germ}\label{sub:generic133-3}

\sectionopening{In this subsection, we pass from the finite equations of
Section~\ref{sec:secondkernel} to their stabilized images and verify
independence of the orders.}

Fix an ambient array and its external
degree. Use upper and lower orders for
the source and target solution germs as
at the end of Section~\ref{sec:secondkernel}.
Choose them also for all offsets in the
two systems of generating maps. These orders are fixed before
$e$. The numerator on the two orders
commutes with the restriction arrow by
the preceding argument.

Applying $J_\sigma$
to the original image presentation of
the solution germs gives an image
presentation. The two numerator
maps give a map of these images,
independent of the orders: increase
them simultaneously and compare by the
restriction maps. On the stabilized images
these maps are isomorphisms, since they
identified the same solution germs before
$J_\sigma$. Any finite number of choices
can be compared on such a refinement.

All the source and target lengths of the
full maps are $O(r_e)$ for fixed data by
\eqref{eq:secondkernel}, the compact bounds
and~\eqref{eq:germbound}. We may now divide
and cancel the denominator as in
\eqref{eq:secondaction}. Its invertibility
on the image follows from
\eqref{eq:dualdenominators} on germs, or
from~\eqref{eq:dualimagebound}. This defines
the action of the ambient word arrays on
the graded spaces of divided germs. For a
sum, product or scalar identity, include
every intermediate offset and choose the
orders also for those terms. The identities
hold on the finite orders, hence on the
images. Restriction to any prescribed
compact test intertwines these actions
by taking the lower order large enough
to contain the test. We do not need one
finite order for every word.

All the indicated untwisted auxiliary
maps are also intertwined, with their
own shifts in the auxiliary factor. In
fact they commute with every first colour
on the high systems and this equality of
maps persists through their common
realization and the finite complexes of
lower terms. Apply~\eqref{eq:secondsigma}
with translation one, then take the
section kernels, restriction images and
the divided realization. The same assertion
holds for scalar germ maps evaluated by
their restrictions. It concerns the listed
arrows with the specified compatibility
and gives no action of the event algebra
on germs without a specified choice of sheet.

It remains to
identify the sheaf obtained from the
graded germs on restriction to a compact
scheme. In particular the equality on a
compact test in~\eqref{eq:secondevent}
by itself says nothing about surjectivity
of the restriction of germs at a prescribed
twist.

\section{The ordinary sheaf of the divided equations}\label{sec:dividedsheaf}\label{part:generic21}

\sectionopening{In this section, we prove that sheafifying the graded spaces
of germs gives the required derived tensor products on compact supports. The
local comparison is given in Lemma~\ref{lem:compactdividedstalk}.}

We first use the grading on $B$ without the additional graph
coordinates. We distinguish the change of coefficients on the
direct sums from the operators of Sections~\ref{sec:secondsubstitution}
and~\ref{sec:secondevent} on tests with chosen sheets.

\subsection{Arrays as natural transformations}\label{sub:generic134-1}

\sectionopening{In this subsection, we interpret the coefficient matrices of
Proposition~\ref{prop:secondkernel} as natural transformations after division
by $r_e$.}

For all $V\in\mathcal P(\widehat Q)$ set
\[
                 J_c(V)=\mathfrak F_e
                             \big(J_\sigma(V)^{r_e}\big).
\]
This is defined on the whole category.
For any fixed object its length before
division grows at most as $r_e$ by the
length formula for $J_\sigma$, and the
arrow formulas use the same copies. Thus
this is an additive functor with the
external field action and with length
multiplier one, or the corresponding
multiplier if an earlier fixed change on
these projectives was included. Work in
the resulting ordinary realization, also
allowing a subsequent ordinary change
defined on all projectives. Use
\eqref{eq:realizedchange} to define the
exact extension $\widehat J_c$.

Each family of $r_e\times r_e$ matrices
over the external $k$ gives a natural
endomorphism of $J_c$. Indeed at each
index it commutes with the indicated
copies of every arrow. Thus it extends
to $\widehat J_c$ by the bimodule rule
of Section~\ref{sec:realizedgerms}. For
any family of matrices of scalar forms
in a fixed line, expand in one basis of
that finite-dimensional space on $P$.

We obtain a finite sum of these natural
endomorphisms multiplied by the basis
sections, giving a sheaf map with the
required twist. This is independent of
basis since $J_c$ transports the same
external scalars. Products with shifts
are preserved: expand each
product of two basis sections in the
chosen basis of the product space. The
matrix equality uses only multiplication
of scalar matrices and these fixed linear
relations. In particular an identity of
the matrix sections at each index gives
the same identity on the sheaves.

Write $\mathcal W=\widehat J_c(E_\alpha(N))$
on $B$. It satisfies Theorem~\ref{th:realizedranges}
and is flat near $Y$ by
Corollary~\ref{cor:realizedfactors}. Let
$\mathcal M_G$ be the sheaf kernel on
$\mathcal W$ given by transporting the
equations of~\eqref{eq:secondkernel} at
$b=0$. Explicitly, each block of unknowns
is $\mathcal W(A)$, each block of equations
$\mathcal W(3A)$, and the matrix sections
$C_{ij}$ are transported by the preceding
rule. Thus~\eqref{eq:transposedframes}
holds as sheaf identities. This step uses
a bounded number of blocks of copies
while $r_e$ can grow.

On each open $D(s_i)$, projection to
one block is an isomorphism by the proof
of Proposition~\ref{prop:secondkernel}.
Hence $\mathcal M_G$ is flat near $Y$,
and there the kernel construction commutes
with any scalar tensor. We deduce, in the
ordinary realization, the two identities
\begin{equation}\label{eq:dividedmodules}
 \begin{aligned}
       \Theta^G_b(E_\alpha(N))
           &=\Gamma_{(Y)}(B,\mathcal M_G(b)),\\
       \Theta^G_b(E_\alpha(U,N))
           &=H^0(B,\mathcal M_G(b)\otimes U_B).
 \end{aligned}
\end{equation}
The first identity uses germs in defining the kernel and
the second uses sections on the compact support. Indeed,
in the first identity exactness of the
divided operation computes the kernel on
the changed blocks of sections of germs.
By~\eqref{eq:realizedchange} they are the
germs of the corresponding twists of
$\mathcal W$, with exactly the transported
matrix maps above. A germ solving the
finitely many equations solves them on a
common neighbourhood. In the second identity
these same changes on the blocks compute
the sections of $\mathcal W\otimes U_B$
with twists. The sheaf kernel is exactly
the indicated tensor by its local description
near $Y$, and both sides vanish off the
support before taking sections.

Both identifications commute with
restrictions, by their construction on
the two lists of coordinates. In particular
the maps between the two systems given by a
section $j:\OO_P\to U$ are the ordinary
maps evaluating a germ on $j$. On the
finite diagrams they can be computed by
Section~\ref{sec:realizedmatrix}, using
both shifts in the equations. This verification uses
the whole tensor in the second identity.
A projector on the old compact system is
carried on those blocks of copies. Its
action on the transported kernel is the
one in~\eqref{eq:secondevent}.

\subsection{Localizing germs}\label{sub:generic134-2}

\sectionopening{In this subsection, we compare stalks along $Y$ and deduce
the vanishing of higher Tor in the tensor calculation
of~\eqref{eq:dividedcompact}.}

Sheafify the first system of
\eqref{eq:dividedmodules} in the offsets
$b=nH$ on $B$, and denote the result by
$\mathcal G_G$. A high tail suffices.
The scalar action is over $\kappa$ by the
given parameter action.

\begin{lemma}\label{lem:compactdividedstalk}
For every $y\in Y$, evaluation gives an isomorphism
\begin{equation}\label{eq:dividedstalk}
                     (\mathcal G_G)_y\simeq(\mathcal M_G)_y .
\end{equation}
For every compact coherent coefficient $U$ on $P$, the derived
tensor $\mathcal G_G\otimes^{\mathbf L}_{\OO_B}U_B$ is concentrated
in degree zero and is naturally isomorphic to $\mathcal M_G\otimes U_B$.
\end{lemma}
\begin{proof}
Evaluation of a fraction uses a representative of the germ and an
invertible denominator near $y$. A local
section at $y$ is represented on a principal
homogeneous open through $y$. After
multiplying by a power of its defining
form it extends to a global section of a
twist, by clearing denominators on a finite
affine cover and multiplying again to kill
the overlap differences. Restrict this
global section to a germ along $Y$ to
obtain surjectivity.

Conversely a representative on a
neighbourhood of $Y$ vanishing near $y$
is killed there on that whole neighbourhood
by a power of some homogeneous form nonzero
at $y$. Take a form with principal open
inside the vanishing open and use a finite
affine cover trivializing its line on the
representative neighbourhood. On each
piece the localized section is zero and
one can take the largest of the finitely
many killing exponents. This proves
injectivity. Both arguments hold for
quasi-coherent sheaves of arbitrary rank.

For $C$ a closed compact scheme on $P$
write $C_B$ for its generic restriction.
The second system with $U=\OO_C$ sheafifies
to $\mathcal M_G|_{C_B}$ by homogeneous
localization of sections. Restriction
from the first system induces an isomorphism
\[
               \mathcal G_G|_{C_B}
                                  \simeq\mathcal M_G|_{C_B},
\]
since on each stalk of $C_B$ it is exactly
the quotient of~\eqref{eq:dividedstalk}.
Consequently for $I_C U=0$ we have natural
isomorphisms
\begin{equation}\label{eq:dividedcompact}
  \mathcal G_G\otimes U_B
       \xrightarrow{\ \sim\ }
      (\mathcal M_G|_{C_B})\otimes_{\OO_{C_B}} U_B
       \xleftarrow{\ \sim\ } \mathcal M_G\otimes U_B ,
\end{equation}
using closed direct image in the middle.

For the first isomorphism one may present
$U$ on $C$ by sums of negative twists.
The generator maps in~\eqref{eq:dividedmodules}
are the evaluated sections by the restriction
comparison. Thus right exactness of tensor
and the presentation give exactly the map
in~\eqref{eq:dividedcompact}, with all these
maps induced by measured arrows of the
graded systems.

The derived restriction from the first
term computes this same tensor: indeed
$\mathcal G_G$ is flat at every point of
$Y$ by~\eqref{eq:dividedstalk}. Off the
support a resolution of $U_B$ by sums of
negative twists is locally a split resolution
of zero, by splitting successively from the
augmentation. Hence
\[
           \mathcal G_G\otimes^{\mathbf L}_{\OO_B}U_B
                              \simeq \mathcal G_G\otimes U_B .
\]
The middle expression of~\eqref{eq:dividedcompact}
is an ordinary tensor over the indicated
closed scheme. No new derived restriction
over $B$ of a sheaf already reduced to
that scheme has been introduced.
\end{proof}

\subsection{The action on this tensor}\label{sub:generic134-3}

\sectionopening{In this subsection, we lift the local sections
in~\eqref{eq:wordlift} to compare the action on the tensor product with the
projection in~\eqref{eq:secondevent}.}

The isomorphism~\eqref{eq:dividedcompact}
intertwines the ambient word action, since
the restriction maps and all the compact
generator arrows commute with that action
by Section~\ref{sec:secondevent}.
We claim that for any compact letter
the induced map on the tensor
is precisely~\eqref{eq:secondevent};
note that a section
of the word sheaf over $C$ need not be
the restriction of a global array of the
same degree.

On an external coordinate open $D(f)$
use~\eqref{eq:wordlift}. Multiply the array
of the letter $E_{\eta,A}$ by $f^{mq_e}$
at the internal index $e$ for a single
large $m$, and lift to a global array.
On the compact quotient the numerator of
that lifted action is exactly
\[
                       f^m J_\sigma(P_A) R_c .
\]
Indeed its restriction to $C^{[q_e]}$
is the prescribed array times $f^{mq_e}$,
and~\eqref{eq:secondraw} and the external
scalar rule give this formula. It is
independent of the lift since the difference
vanishes on the bracket power. Equivalently
it is a sum of multiples of the finitely
many external ideal generators by
\eqref{eq:wordlift}.

After division by
$r_e$ use the inverse of $[R_c]$ from
Proposition~\ref{prop:dualdenominators}.
Then divide on $D(f)$ by $f^m$ by ordinary
homogeneous localization. This gives
precisely the projector in~\eqref{eq:secondevent}.
The first cancellation allows a denominator
meeting the compact test, while the second
uses an external unit on the chart.

This also proves the assertion for a
product of letters or for a compact word
with an arbitrary array as in
\eqref{eq:compactwords}, using the
corresponding numerator and action in
\eqref{eq:secondaction}. For a fixed
denominator in~\eqref{eq:widewords} one
uses the same lifting proof with the fixed
offset at the given word length. These
comparisons are of maps on the
quotient sheaf in~\eqref{eq:dividedcompact}.

\section{Means and the ordered scalar action}\label{sec:orderedmean}

\sectionopening{In this section, we construct an exact functor with
prescribed length multipliers in Lemma~\ref{lem:weightedprojectives} and
determine the scalar action on the ordered cover.}

We work with a fixed finite set of tuples. The order of the
roots is chosen separately for each tuple, and its scalar action
must be retained when the corresponding diagrams are combined.

\subsection{A weighted sum on whole diagrams}\label{sub:generic135-1}

\sectionopening{In this subsection, we combine the diagrams for finitely many
tuples while preserving the projection identities of
Section~\ref{sec:secondevent}.}

Let $\mathcal T$ be a finite set of tuples
as in~\eqref{eq:orderedarc}. Use their
simultaneously realized modules over one
operator ring $S$, initially $\widehat Q$.
Let $\omega_\tau\ge0$ with $\sum_\tau\omega_\tau=1$.

\begin{lemma}\label{lem:weightedprojectives}
For this operator ring $S$ and these weights there is an
exact additive functor
\begin{equation}\label{eq:projectivemean}
      J_{\omega}:\prod_{\tau\in\mathcal T}
                     \mathcal P(S)\longrightarrow\mathcal P(S),
      \qquad
      \ell J_{\omega}((V_\tau)_\tau)
                   =\sum_\tau \omega_\tau\ell V_\tau ,
\end{equation}
linear over the common central field. For a family of maps
$(f_\tau)_\tau$ the rank of $J_\omega((f_\tau)_\tau)$ is
$\sum_\tau\omega_\tau\operatorname{rk}f_\tau$.
\end{lemma}
\begin{proof}
Take orthogonal idempotents $p_\tau$
of ranks $\omega_\tau$ with $\sum_\tau p_\tau=1$.
Take projectives of these lengths by
Lemma~\ref{lem:operatorlength} and use
an isomorphism of their sum with the
regular module. By one site injection
move these idempotents into a fresh block.
By a second injection with disjoint image
copy the matrices of the idempotent presentations and their
morphisms, using the same injection throughout.
For a presentation idempotent $e_\tau$ take
the image of $p_\tau e_\tau'$ with prime
denoting this second injection and $p_\tau$
acting on all coordinates. Use the analogous
products on arrows and take direct sums.
The factors commute. This proves functoriality
on idempotent presentations, hence exactness
since short exact sequences of projectives split.

The site injections fix central elements
by the implementing-unit property.
For the length identity first split each
projective into cyclic summands, copying
also the decomposition maps. On a cyclic
summand use multiplicativity of ranks on
disjoint supports. The same argument for
the split image of any matrix gives
\[
        \operatorname{rk} J_\omega((f_\tau)_\tau)
                  =\sum_\tau\omega_\tau\operatorname{rk}f_\tau .
\]
Changes of presentation give the natural
isomorphisms from their change matrices.
One uses the same projections and injection
for all arrows of the diagram.
\end{proof}

Compositions of such means have the weights
given by sums of products along the finite
tree of choices. We may also vary the
means on this fixed list over an ultrafilter.
Every fixed family of objects has length bounded by
the maximum of the lengths of the finitely
many entries. Thus the bounded quotient
of Lemma~\ref{lem:lengthquot} and the
realization of
Proposition~\ref{prop:lengthrealize} apply
to the whole functor, giving the limiting
weights. This is a pointwise bound over
the fixed list.

In either case the change on one position
is obtained by inserting zero in the other
positions. It is additive on all projectives
with multiplier $\omega_\tau$ using the
resulting weights. In particular if the
mean precedes $J_\sigma$ in the construction
of Section~\ref{sec:dividedsheaf}, the
resulting $J_c$ on each position still has
that multiplier. Thus the ordinary changes
and their tensor extensions are available
on all entries of the weighted system.

Put the tuple projections for an event
in the corresponding direct sum. A common
density bound before the mean is a bound
after it by~\eqref{eq:projectivemean}. The
inclusions and projections of the summands
intertwine these event families, so
\eqref{eq:secondsigma} also intertwines the
additional actions there. It follows that
the marked calculation of
Section~\ref{sec:secondevent} gives the sum
of the separate values with weights
$\omega_\tau$. For fixed $U,A_0,b,N$ and
the same event data in all positions,
\eqref{eq:dualweight} is independent of
the tuple, and the sum is exactly that
same value. These are comparisons inside
each mean. A comparison arrow between two
different means has to satisfy its own
intertwining conditions.

\subsection{Ordering the roots}\label{sub:generic135-2}

\sectionopening{In this subsection, we use the ordering map of
Section~\ref{sec:stepmeasures} to interpret a compatible field action as a
sheaf on $B_o$.}

Use $\rho$ and $U_i$ from
Section~\ref{sec:stepmeasures}. At the
generic parameter its algebra is the field
\[
      L_o=k(w_1,\ldots,w_s),\qquad
      \kappa\longrightarrow L_o,\qquad
        t_i\longmapsto \sigma_i(w_1,\ldots,w_s),
\]
where $\sigma_i$ is elementary symmetric.
Indeed on the leading chart use
$w_i=y_i/x_i$. Localization of the polynomial
ring by the nonzero polynomials in the
$\sigma_i$ is a domain finite free over
$\kappa$ of rank $s!$ by the calculation
of~\eqref{eq:orderedmap}, hence a field.
The extension is separable because the
root polynomial has distinct roots there.
Set
\[
           B_o=B\times_{\Spec\kappa}\Spec L_o,\qquad
                       p_o:B_o\to B,\qquad
                         Y_o=p_o^{-1}Y .
\]
We do not need $B_o$ to be integral.

Each tuple gives a specified action of
$L_o$ by the embedding $w_i\mapsto a_i$
in~\eqref{eq:orderedarc}. On every object
before the mean this extends the geometric
$\kappa$-action and commutes with the
coefficient and event operations. After
the mean take those actions in the
corresponding positions. This uses their
matrices, which can have different
values on different positions. In a
bounded quotient every fixed nonzero
polynomial in the $w_i$ is still invertible
since its inverses on the entries are
arrows between the same bounded objects.
This argument is internal to the tuple
diagram and does not identify the action
of a moved root across different tuples.

For a quasi-coherent sheaf $M$ on $B$
with such an $L_o$-action let $M_o$ be
the corresponding sheaf on $B_o$. On an
affine $\Spec R$ the module with the
compatible action is already an
$R\otimes_\kappa L_o$-module. In particular
for every scalar module $V$ on $B$ one has
\begin{equation}\label{eq:orderedbalance}
             p_{o*}M_o=M,\qquad
       p_{o*}(M_o\otimes p_o^*V)\simeq M\otimes V
\end{equation}
by the affine balance map in
Proposition~\ref{prop:realizedcompact}.
We have not extended the underlying module
a second time. For instance if $B=\Spec\kappa$
and $M=L_o$ with its multiplication action,
then $\dim_{L_o}M_o=1$, whereas
$\dim_{L_o}(M\otimes_\kappa L_o)=s!$.

If $M$ is flat near $Y$, then $M_o$ is
flat near $Y_o$. Indeed use the element
$\sum_j p_j\otimes p'_j$ at the end of
Section~\ref{sec:realizedgerms}. The map
\[
       (R\otimes_\kappa L_o)\otimes_R M
                    \longrightarrow M_o
\]
given by the action has a linear section
$u\mapsto\sum_j(1\otimes p_j)\otimes p'_j u$
over $R\otimes_\kappa L_o$. Thus on the
indicated opens $M_o$ is a summand of
a flat module. This applies in particular
to the means of the ambient unframed
systems and to the divided kernel
$\mathcal M_G$ of Section~\ref{sec:dividedsheaf}.
Indeed finite sums have the same two
cohomology bounds on $B$, and the kernel
on each $D(s_i)$ is identified with one
block as proved there.

The inverse images of neighbourhoods of
$Y$ are cofinal among neighbourhoods of
$Y_o$. For an open $W\supseteq Y_o$ take
$B\setminus p_o(B_o\setminus W)$, which is
open as $p_o$ is finite. Hence the compact
and germ calculations agree by pushforward,
also with pullback twists, and the
cohomologies on compact tensors agree
degree by degree by affine direct image.
A scalar germ of a pulled line upstairs
is a finite sum of germs downstairs times
elements of $L_o$, by using a basis of the
finite extension on a common neighbourhood.

\section{An ordered graph and its compact tensors}\label{sec:orderedgraph}

\sectionopening{In this section, we extend the construction in
Section~\ref{sec:orderedmean} to the graph of a family of scalar germs and
compute its derived restriction to compact supports.}

Let $\xi_0,\ldots,\xi_{g_0}$ be scalar
germs of $\lambda_g H$ on $B$, with
$\lambda_g\ge1$, generating that line on
a neighbourhood $O$ of $Y$ where they
are defined. Here and below use $H$ with
$H-T$ very ample, increasing the initial
twist $A_f$ in~\eqref{eq:uniformframes} if necessary. We give the
comparison for an arbitrary such list.

Write
\begin{equation}\label{eq:orderedgraph}
 \begin{aligned}
 P'&=P\times\mathbf P^{g_0},
 & X&=P'\times_{\mathbf P^s}(\mathbf P^1)^s,
 &\quad \pi&:X\to P', \qquad \varpi:X\to P,\\
 h'&=(H,1),& h_X&=\pi^*h',&
                  \theta&=\ell_0 h_X,\qquad \ell_0\ge1 .
 \end{aligned}
\end{equation}
Here $X$ denotes this new stage. The
coordinates on the graph factor are $Z_j$,
and on pencil $i$ they are $x_i,y_i$ of
degree $U_i$. Thus $T=\sum_i U_i$ in
additive notation on $X$ and $u_0=\prod_i x_i$.
The map $\pi$ is finite locally free by
\eqref{eq:orderedmap}, so $\varpi$ is
flat. The line $h_X$ is very ample by
restricting the product embedding with
$H-T$ on $P$, degree one on the graph
factor and degree one on each pencil.

Write $j_X:X_\eta=B_o\times\mathbf P^{g_0}
\to X$ for the change to the generic
parameter. It is affine and flat by base
change from the generic point of parameter
space. On the leading chart this simply
inverts all nonzero polynomials in the
$u_i/u_0$. Put $O_o=p_o^{-1}O$ and let
$\iota$ denote the graph on $O_o$ of
the indicated sections.

\subsection{Using scalar germs in measured diagrams}\label{sub:generic136-1}

\sectionopening{In this subsection, we represent multiplication by scalar
germs on the finite diagrams of Section~\ref{sec:realizedmatrix} by clearing
denominators on a neighbourhood of $Y$.}

Take homogeneous forms $\beta_h$ of
degrees $b_h H$ on $B$ such that
$Y\subset\bigcup_h D(\beta_h)\subset O$.
By taking powers we may arrange that
\begin{equation}\label{eq:graphfractions}
            \beta_h\xi_j=V_{hj}\quad\text{on }O,
     \qquad V_{hj}\in H^0(B,(b_h+\lambda_g)H).
\end{equation}
Indeed clear denominators on the principal
opens and then on overlaps as in
Section~\ref{sec:dividedsheaf}. The
identities hold throughout $O$ by integrality
of $B$, discarding empty principal opens.
If scalar polynomials are needed take
sufficiently high powers so that the forms
lift in the embedding, by vanishing in
degree one for its ideal \cite{Ser55}. To use maps on
$P$ one can instead use~\eqref{eq:spreadmap}
on this finite list with a common parameter
multiplier and the same extra $T$-degree
throughout. This multiplier is invertible
over $B$.

For one of the systems
in~\eqref{eq:dividedmodules}, the scalar
arrow $v\mapsto v'$ of multiplication by
$\xi_j$ is determined by
\begin{equation}\label{eq:graphrelation}
                       \beta_h v'=V_{hj}v\qquad\text{for all }h .
\end{equation}
In the ordinary realization there is a
solution by multiplication on $O$ and
the cover gives uniqueness. Thus projection
of the kernel of the equations in the two
variables onto the first is an isomorphism
also in the measured diagram, by faithfulness
and exactness. The inverse followed by the
second projection gives the desired arrow
in that diagram. For finite images of
restrictions from germs to compact tests
use the same equations. Existence comes
by restricting a product, and uniqueness
holds on the compact target. All needed
offsets and maps can be included before
forming a finite diagram.

An arrow commuting with the scalar
maps at those offsets commutes with this
one. Indeed after multiplication by
$\beta_h$ both composites have the same
value, for every $h$. This applies to the
restriction maps and to the coefficient
actions, including compact projections
on compact terms. The use of these equations
requires no inverse for a form with zeros
on $Y$. We use them before evaluating a
tuple, with the same scalar data for the
whole finite list.

\subsection{Spreading to the ordered scheme}\label{sub:generic136-2}

\sectionopening{In this subsection, we construct the sheaf on the ordered
scheme and identify the twists entering Proposition~\ref{prop:orderedgraph}.}

Let $M$ be $\mathcal M_G$ with the ordered
action of Section~\ref{sec:orderedmean}.
The argument applies equally to $\mathcal W$.
We allow the means and ordinary changes of
that section. Set
\[
                   S(M,b)=\Gamma_{(Y)}(B,M(b)).
\]
In degrees given by a line $b$ from $P$,
degree $n$ from the graph and degrees $m_i$
from the ordered pencils use
\begin{equation}\label{eq:orderedcomponents}
       S(M,b+n\lambda_g H+m_1T),
       \qquad Z_j\mapsto\xi_j,\qquad
    (x_i,y_i)\mapsto
       \begin{cases}
       (u_0,u_0 w_i)&i=1,\\
       (1,w_i)&i>1 .
       \end{cases}
\end{equation}
Recall $s\ge1$ by Section~\ref{sec:incidencerow}.
A compact term uses the second identity
of~\eqref{eq:dividedmodules} in this same
twist.

The convention on the first pencil
accounts for $T$. The binary coefficient
equalities hold by the ordered scalar action.
The formulas are ordinary evaluation on the
graph over $O_o$ with the leading pencil
trivializations, so every scalar relation
holds. Changing the designated first pencil
uses just the isomorphism given by $u_0$
with its shift. All the actions here are
on a single tuple diagram. Moving between
two such diagrams only gives commutation
for a root whose action is respected by
that move.

Set $H^\#=(\lambda_g+1)H$ on $B$. The ray
for $h_X$ has components $F_n=S(M,nH^\#)$,
and for $\theta$ one takes $F_{\ell_0 n}$.
On $P'$ sheafify this first ray with its
usual homogeneous scalar action from the
product. This also gives a sheaf $\mathcal N$
on $X$ with that direct image, as follows.
Write $\mathscr R_o=\pi_*\OO_X$. On each
parameter chart $D(u_i)$ the ordered algebra
before pullback embeds in $L_o$ by restriction
to the generic point, since the ordered
product is integral. Use this action, which respects
the base algebra, on
the components of $F_\bullet$.

For example the ratio
$u_j/u_i$ is represented locally by
\[
                         \frac{g u_j Z_l}{g u_i Z_l}
\]
for $g$ a section of $H-T$ and with
denominator a product chart coordinate nonzero at the point.
The action of this fraction on homogeneous
localization is exactly the action of the
same parameter scalar by cross multiplication.
Such opens cover using the full $H$ system.
Thus the action extends to $\mathscr R_o$
and agrees on overlaps. On affines this
module description is exactly the description
of sheaves on the inverse images under $\pi$.
It works equally for graded submodules
stable under $L_o$. In particular we have
made no reducedness assumption on any
special fibre of $\pi$.

Here and below one may localize with positive
powers of each chart coordinate divisible by $\ell_0$,
since those powers are cofinal. A system
shifted by a fixed line as in
\eqref{eq:orderedcomponents} gives the
corresponding twist of $\mathcal N$.
For precision, scalar sections of that
line plus a sufficiently high multiple of
$h_X$ act by restriction to the graph.
This is an available arrow since the
restricted section uses the corresponding
line on $B_o$ in the leading trivializations.
Expand it as a finite sum of scalar germs
with coefficients in $L_o$ as proved in
Section~\ref{sec:orderedmean} and use
\eqref{eq:graphfractions} with the new
offset.

For a section of a multiple of
$h_X$ alone, this rule agrees with the
algebra description. On a principal open of a product
chart coordinate divide by that power of it
to obtain a section of $\mathscr R_o$.
Locally write it as a sum of products
of base functions and elements of the
ordered algebra from parameter space.
After clearing the base fractions, the
two actions agree by evaluation. For
cancellation in the
localization: two global expressions
agreeing on a principal open agree globally
after multiplication by a further power
of its chart coordinate, by the finite cover argument
of Section~\ref{sec:dividedsheaf}.

Now use also the negative of the shift
plus a high multiple. Products of the
two sets of generators act by the rule
just checked. On the covering opens where
such a product is invertible in a local
trivialization the two shifts are inverse up to
that product, giving the claimed local
identifications. The products with all
other generators give the prescribed
transition functions.

We have for every integer $n$
\begin{equation}\label{eq:orderedfullsections}
                   \Gamma(X,\mathcal N(nh_X))=F_n .
\end{equation}
In fact for product chart coordinates $a_i$ covering
$P'$ the sequence
\[
 0\longrightarrow F_n\longrightarrow
          \bigoplus_i F_{n+v}\longrightarrow
          \bigoplus_{i<j} F_{n+2v}
\]
with the powers $a_i^v$ and the corresponding
cross differences is exact at the first
two objects for every $v\ge1$. Representatives
of a compatible list and all its cross
equalities exist on one neighbourhood of
$Y$. On a possibly smaller such neighbourhood
the evaluated chart coordinates generate the line.
Divide and glue there.

The same cover
proves injectivity. Passing to the filtered
colimit in $v$ with the chart coordinate and pair
product transitions gives the section
equalizer on $P'$. This gives
\eqref{eq:orderedfullsections} by finite
direct image, also with the fixed shifts
above. This argument is for the full
system of germs. A submodule generated
by one of its components may have fewer
elements in a given degree than the
sections of its sheaf.

\subsection{Every compact order}\label{sub:generic136-3}

\sectionopening{In this subsection, we compute the derived tensor product
in~\eqref{eq:orderedderived} on a thickening that annihilates the compact
coefficient.}

\begin{prop}\label{prop:orderedgraph}
For any coherent compact $U$ on $P$ we
have a natural isomorphism concentrated
in degree zero
\begin{equation}\label{eq:orderedderived}
         \mathcal N\otimes_{\OO_X}^{\mathbf L}
                      \varpi^*U
            \simeq j_{X*}\iota_*
                     (M_o\otimes_{\OO_{B_o}}p_o^*U_B).
\end{equation}
On the right take the closed immersion
of the graph on any compact order killing
$U_B$, pulled to $B_o$. The isomorphism
is compatible with the germ restrictions,
with twists as in~\eqref{eq:orderedcomponents}
and with the compact word actions on the
tensor.
\end{prop}

\begin{proof}
First
\[
                   \mathcal N\simeq j_{X*}j_X^*\mathcal N.
\]
Indeed multiplication by $u_0$ and every
nonzero homogeneous parameter form acts
invertibly with the appropriate shift on
the components, by the corresponding
inverses on $B$. We just checked the
line identifications. Thus on affine
trivializations the map to the module
after inverting these elements is an
isomorphism. This describes direct image
and need not imply vanishing of all stalks
over special parameters.

Shrink $O$ to the union of the opens of
\eqref{eq:graphfractions}. Over $O_o$ the
relations
\[
                    V_{hj} Z_i-V_{hi} Z_j
\]
annihilate $j_X^*\mathcal N$. Indeed
they give the zero scalar germ, using also
the parameter denominators in
\eqref{eq:spreadmap}. Where $\beta_h$
is invertible the $V_{hi}$ generate the
required line, so these are the equations
of the graph with its full scheme structure
there. Locally where $V_{hi}$ is invertible
the equations force $Z_i$ to be invertible
on the graph, so it is a chart coordinate there, and prescribe all $Z_j/Z_i$.

On the graph at any $y\in Y_o$, evaluation
identifies the stalk as a module over the
graph with $(M_o)_y$. Indeed choose a
product chart coordinate $a=z Z_i$ there. A numerator
in degree $n$ is a germ along $Y_o$ by
\eqref{eq:orderedbalance}. Divide its
value by $(z\xi_i)^n$ on the open where
$z\xi_i$ is invertible. The ordered algebra
action is the required one by the
construction on the parameter charts.
For surjectivity, represent a local
section of $M_o$ on a principal homogeneous
open through $y$ of the $H$ embedding
over $L_o$.

Multiply by a sufficiently
high power of its defining section to
extend to $B_o$ by the finite cover
argument. Take that power so the degree
is a multiple of $\ell_0(\lambda_g+1)$.
The resulting global section is an available
numerator. After division by the product
chart coordinate it gives the required local value
up to a scalar unit in the local ring
of the graph, as desired.

For injectivity take a germ numerator
with zero stalk. On a representative
neighbourhood of $Y_o$ a power of a
homogeneous form $b$ of degree $rH$
nonzero at $y$ kills it, by choosing
$D(b)$ within its vanishing open and
clearing on a finite cover. The ratio
$b/z^r$ is a local unit, using the ordered
coefficients. It kills the original fraction
after taking the same power. To see this
on the diagonal ray take $b$ expressed
by an embedding polynomial, and represent
the ratio by $b Z_i^r/a^r$. The extra
graph factors preserve zero. This proves
injectivity, also when there are further
local denominators since these are units
at the point. The evaluation maps coincide
on overlaps.

Resolve $U$ by sums of negative twists.
The pullback along $\varpi$ is exact.
On each affine, tensor with a localized
module can be computed after localization
of the resolution, followed by restriction
of scalars. Thus one may work first on
$X_\eta$. Over $Y_o$ the stalk calculation
reduces the tensor on the graph to the
resolution pulled to $B_o$ tensored
with $M_o$. Pullback to $B_o$ is flat
and $M_o$ is flat there at these points
by Section~\ref{sec:orderedmean}. Off
the graph over those points the module
vanishes. Away from the support of the
scalar test the resolution is locally a
split resolution of zero. This proves
the vanishing of all higher terms.

For the degree-zero arrow, restricting the
germ numerators to the chosen compact
order gives a sheaf map
into the graph direct image of the
restriction, by homogeneous localization.
The graph on that order is closed in
$X_\eta$, since the order is closed on
$B_o$. Tensor on the order with $p_o^*U_B$
as in~\eqref{eq:dividedcompact}. The stalk
calculation gives exactly this isomorphism
on the quotient at all points. This proves
\eqref{eq:orderedderived}, and also proves
its compatibility with change of order,
since we used the same restrictions and
scalar fractions. The same argument with
shift gives the stated twisting rule.

The arrows on compact generators and on
germ numerators agree with the ones of
Section~\ref{sec:dividedsheaf}. They
commute with the graph action by
\eqref{eq:graphrelation} and with the
ordered scalars of their tuple diagram.
Hence they induce the compact word
action there. This last check uses local
generation on the quotient, which follows
from surjectivity at the stalk before
tensoring and right exactness. It requires
no surjectivity on global sections at a
fixed low twist.
\end{proof}

\subsection{Transferring the calculation}\label{sub:generic136-4}

\sectionopening{In this subsection, we transport
Proposition~\ref{prop:orderedgraph} to the category of coefficients using the
length comparison of Lemma~\ref{lem:lengthfunctors}.}

For the application take the final operator ring
$S_{\rm f}$ of the divided realization and the
\emph{whole} category $\mathscr D=\mathcal P(S_{\rm f})$
in Section~\ref{sec:lcompletion}. Choose it before
forming any cuts. This is legitimate even when
the functor into these projectives is not full.
We use the realized objects and all their
arrows for the construction of the cuts. We make
no assertion that cutting commutes with an earlier
embedding. In the ordered application $K_1$
is central in $S_{\rm f}$ by
Theorem~\ref{th:Laurentrealization},
the field linearity of the means and $J_\sigma$,
and Proposition~\ref{prop:lengthrealize}.

Use Lemma~\ref{lem:compactchange} again, this
time with $R_1=S_{\rm f}$, with $F$ the identity
and with its length multiplier one. Explicitly,
in the category of functors before the null
quotient put
\begin{equation}\label{eq:lasttensor}
  \mathscr T_{\rm f}(D)
     =D\otimes_{S_{\rm f}}h_{\operatorname{const}S_{\rm f}}
           \qquad(D\text{ a right }S_{\rm f}\text{-module}).
\end{equation}
This follows the earlier tensor extension on
the arguments in Section~\ref{sec:dividedsheaf}.
The earlier extension gives ordinary sheaves of
right $S_{\rm f}$-modules. The present one takes
such sheaves to the coefficient functors.
On a finite projective it is precisely the
constant-sequence representable, naturally for
every arrow. Exactness on arbitrary modules and
commutation with filtered colimits show that
the homogeneous localizations give the same
object whether we apply~\eqref{eq:lasttensor}
to the terms or to the localized modules.

In particular apply this functor to the
augmentation in~\eqref{eq:orderedderived} on
each chart. The resolution by scalar twists,
its tensor with the given module and the map given by
restriction of the numerators all commute with
the functor. For a balanced tensor this follows
also by writing it as a cokernel of the two
actions taken in difference. Thus the cone has
zero cohomology even before the null quotient.
This applies to the compact arrows as well,
since the arrows are right $S_{\rm f}$-linear.

A finite affine cover and its intersections give
the same comparison on cohomology. In a fixed
total degree only finitely many positions of the
resolution occur. Lengths of finite projectives
are computed after passage to the null quotient by
Lemma~\ref{lem:lengthfunctors}. No finiteness
of the length of an arbitrary affine section
module has been assumed.

A generated submodule is the image of the action
on the algebra tensored with the given generators. A colon
by a given scalar is the kernel of multiplication
into the corresponding twisted quotient. Thus both
constructions commute with~\eqref{eq:lasttensor},
as do increasing unions of such colons. Direct
image by an affine morphism commutes with it
by restriction of scalars on modules.

Finally,
for a fixed right test and a bounded above left
complex take a bounded above flat resolution of
the right test. In each position associativity
and passage to the balancing quotient give the
comparison. There are finitely many positions
per total degree when both complexes are bounded
above. These identifications are natural in the
test by the same construction on maps of resolutions.

All these assertions concern the ordinary modules
\emph{after} division in the family. For example,
at index $e>0$ take $k[t]/(t^e)$ with the operator
of multiplication by $t$, and normalize dimension
by $e$. Localization at $t$ gives zero at each
index. After first taking the quotient by zero
limiting length the module has length one and the
operator is already invertible, since its kernel
and cokernel each have normalized length $1/e$.
The direct limit of its repeated applications is
therefore still of length one.

For comparison, in a filtered system
of complexes of finite terms with faithful
exact verification in finite projectives,
suppose the colimit of the verified
cohomologies in a given degree is zero.
The cohomology at a fixed stage is finitely
generated in that realization. Thus there
is one successor killing the images of its
finitely many generators and the corresponding
cohomology map is already zero by
faithfulness. This suffices at each stage,
with successor depending on the stage.
After passing to representables and then
modulo nulls, finite stage cohomology
is preserved by Lemma~\ref{lem:lengthfunctors}.

At the raw functor level the image of each
of the indicated cohomology maps is
therefore null. The filtered colimit of
the raw cohomologies is a quotient of the
sum of those images, hence null. Filtered
colimits are exact on the raw functors.
For the ordered calculation we have used the
more direct comparison~\eqref{eq:lasttensor}.
Neither argument transports a choice of ordinary
scalar splitting as a coefficient arrow or
interchanges an arbitrary inverse limit with
the change of coefficients.

\section{A fixed graph with a prescribed pole bound}\label{sec:scalarpole}

\sectionopening{In this section, we choose the scalar germs of
Section~\ref{sec:orderedgraph} so that the pole bound has a prescribed slope
and the number of coordinates is independent of that slope.}

We keep the pairs of maps in~\eqref{eq:uniformframes},
including the lines $A_f,H=2A_f$ and
the $D_f$ sections $s_i$ of $H$. The
following argument controls the number
of coordinates in~\eqref{eq:orderedgraph}
before we choose the slope of the pole
bound. Write $D_B=\dim B=d-s$ and take
\begin{equation}\label{eq:graphsize}
              g_0+1=D_B+1+D_f,\qquad
     \mathcal Y=X\times\mathbf P^5,\qquad
                r=\dim\mathcal Y=d+g_0+5 .
\end{equation}
The dimension formula uses the finite
flat surjection $\pi$.

Fix
$\ell_0$ and the very ample line
$H'=(\theta,1)$ on $\mathcal Y$. There
is a finite map $\nu:\mathcal Y\to\mathbf P^r$
with $H'=\nu^*\OO(1)$. Indeed choose
$r+1$ forms successively avoiding the
components of the residual intersection,
over the infinite $k$. The final common
zero locus is empty. In the homogeneous
coordinate ring the quotient by these
forms vanishes in high degrees, since
each embedding coordinate has a power
in the ideal. Degree induction gives
module finiteness over the ring they
generate, proving the assertion by
localization. Neither the schemes here
nor this projection depend on the
choice of scalar graph sections.

\subsection{An estimate using absolute Frobenius}\label{sub:generic137-1}

\sectionopening{In this subsection, we use the Frobenius identities
in~\eqref{eq:uniformframes} to bound the powers needed to clear denominators
of scalar germs.}

For any line $g$ from $P$ put
\[
         A_g=\Gamma_{(Y)}(B,\OO_B(g)),
       \qquad A[b]=A_{bH}.
\]
These spaces are finite-dimensional over
$\kappa$ by Theorem~\ref{th:scalargraph}
with $M=B$. They embed into rational
sections because $B$ is integral and $Y$
nonempty. Products of spaces mean $\kappa$-linear
spans of products; $V^{\cdot n}$ has $n$
factors $V$, and $V^{\cdot0}=\kappa$.

Fix a power $Q_0$ of $p$ such that the
restriction of polynomials in the
$A_f$ embedding is onto in every degree
$\ge Q_0$ (high vanishing
for the embedding ideal \cite[Lemma 14.1, tag 01YS, p.~35]{COH}). For $Q=1$ or
$Q=p^e\ge Q_0$ one has
\begin{equation}\label{eq:polepower}
                   s_i^Q A_{Qg}\subset A_{g+H}^{\cdot Q}.
\end{equation}
The case $Q=1$ is immediate. Restrict
\eqref{eq:uniformframes} to the generic
scheme, using that inverting any parameter
also inverts its $Q$-th power. Frobenius
induces the identity on the underlying
opens.

The product $v_{i,e}l_{i,e}$ on a
germ $F$ in the internal twist $Qg$ gives
\[
                 s_i^Q F=\sum_\alpha V_\alpha L_\alpha^Q
\]
in internal sections, with $L_\alpha$
the components of $l_{i,e}(F)$ in $A_{g+A_f}$ and
$V_\alpha$ the columns of internal degree
$Q A_f$ on $P$. Expand each column into
a sum of products of $Q$ sections of $A_f$.
Pairing these factors with $Q$ copies of
$L_\alpha$ gives~\eqref{eq:polepower}.
We use no extraction of roots in $\kappa$.

Choose
\begin{equation}\label{eq:graphdegree}
       0<\varepsilon_p\le1,\qquad
       M_p=\lceil5/\varepsilon_p\rceil,\qquad
       (pM_p Q_0+1)!\mid\lambda_g,\qquad
                                  \lambda_g\ge M_p .
\end{equation}
For nonnegative integers $a,b_0,k'$ we
claim
\begin{equation}\label{eq:poleblocks}
 \left.
 \begin{aligned}
          a+b_0&=k'\lambda_g,\\
                    a&\ge2(\lfloor b_0/M_p\rfloor+1)
 \end{aligned}
 \right\}
        \quad\Longrightarrow\quad
         s_i^a A[b_0]\subset A[\lambda_g]^{\cdot k'} .
\end{equation}

If $b_0\ge M_p Q_0$ let $Q$ be the largest
power of $p$ with $Q\le b_0/M_p$;
otherwise $Q=1$. Put
\[
                   m_0=\lfloor b_0/Q\rfloor+1,
                       \qquad v_0=Qm_0-b_0 .
\]
Then
\[
  1\le v_0\le Q,\qquad a\ge Q+v_0,\qquad m_0\le pM_pQ_0.
\] For the last inequality
use $b_0<pM_p Q$ in the first case and
$b_0<M_p Q_0$ in the second. First
multiply by $s_i^{v_0}$ and then apply
\eqref{eq:polepower} with $g=m_0H$.
This gives $Q$ factors of degree $m_0+1$
in $H$-units. The remaining exponent
\[
            a-Q-v_0=k'\lambda_g-Q(m_0+1)
\]
is a nonnegative multiple of $m_0+1$
by~\eqref{eq:graphdegree}. Divide the
remaining copies of $s_i$ likewise and
group the factors in blocks of degree
$\lambda_g$. This proves~\eqref{eq:poleblocks}.

\subsection{Keeping the number of coordinates fixed}\label{sub:generic137-2}

\sectionopening{In this subsection, we reduce the number of generating
sections to the bound in~\eqref{eq:graphsize} before choosing the slope.}

For $V=A[\lambda_g]$ there are a subspace
$W\subset V$ of dimension at most $D_B+1$
and an integer $e_0\ge0$ such that
\begin{equation}\label{eq:graphreduction}
           V^{\cdot(e_0+l)}=W^{\cdot l}V^{\cdot e_0}
                                  \qquad(l\ge0).
\end{equation}
Indeed, trivializing rationally and using
one indeterminate to keep degree, the
graded algebra generated by $V$ has
transcendence degree at most $D_B+1$
over $\kappa$. Whenever the list of
linear generators is longer there is a
nonzero homogeneous polynomial relation.
Change generators linearly so a pure
power of the last one occurs with nonzero
coefficient, by evaluating the polynomial
on a suitable vector over the infinite
field $\kappa$.

Thus that generator is
integral over the remaining algebra, and
its powers below the degree suffice as
module generators. Repeat. Take $W$ the
span of the final list and $e_0$ at
least the largest degree of a homogeneous
module generating list over its algebra.
In every summand in degree $e_0+l$ split
off $l$ linear factors to obtain the
inclusion from left to right. The reverse
inclusion is immediate.

Take the graph list of
Section~\ref{sec:orderedgraph} to be a
basis of $W$, padded with zeros to $D_B+1$,
followed by all the $s_i^{\lambda_g}$.
This list has the required size and
generates on a neighbourhood of $Y$.
Let $S'$ be the homogeneous coordinate
ring of $P'$ for the product embedding
with $h'$, and put
\[
           B_b=\operatorname{span}_\kappa
                         \operatorname{ev}(S'_b)\subset A_{bH^\#}.
\]
Here evaluation substitutes $\xi_j$ for
$Z_j$ and takes ordinary germs in the
base factor. By splitting monomials $B_b$
contains the products of $b$ graph entries
with any degree $b$ polynomial from the
$H$ embedding.

Write $j:B\to P$ for the localization.
A rational section regular at $z\in Y$
is regular at $j(z)$ in $P$, since the
local rings agree there. Indeed on the
leading chart the affine ring was just
localized at the nonzero parameter
polynomials. The function fields agree
as well. Consequently for finitely many
such sections of multiples of $H$, one
can choose a homogeneous $k$-polynomial
nonzero at $j(z)$ clearing them all into
homogeneous $k$-polynomials of the shifted
degrees. On the principal open of an embedding chart coordinate trivialize
the lines, write the functions as ratios
regular there, use a common denominator
and homogenize with a sufficiently high
extra power of that chart coordinate. In particular
the graph list makes sense on an open
of $P$ containing $j(Y)$.

Take $s'=s_i$ nonzero at $z$. Choose
$d_z$ by this clearing procedure for a
basis of $A[e_0\lambda_g]$, and put
\[
                       t_z=d_z(s')^{e_0\lambda_g}.
\]
Under the hypotheses of~\eqref{eq:poleblocks},
\begin{equation}\label{eq:polevalue}
      t_z(s')^a A[b_0]\subset
             \mathscr P_{\deg_H t_z}\, W^{\cdot k'},
\end{equation}
where $\mathscr P_l$ is the $\kappa$-span
of degree $l$ ordinary $H$-polynomials.
Indeed after~\eqref{eq:poleblocks} multiply
by $(s')^{e_0\lambda_g}$, a product of
$e_0$ elements of $V$. Apply
\eqref{eq:graphreduction} and clear the
last factor using $d_z$.

\subsection{Twists by the auxiliary line bundle}\label{sub:generic137-3}

\sectionopening{In this subsection, we prove Lemma~\ref{lem:scalarpole} for
twists by multiples of $A_f$, including those which are not multiples of
$H$.}

Let $D'\ge0$ be a fixed integer and
$c_1\in H^0(P,L_1)$ a scalar section nonzero
at $j(z)$, where $L_1$ is a multiple of $A_f$,
possibly odd.

\begin{lemma}\label{lem:scalarpole}
At every point of $P'$ over $j(z)$ there
are a form $\sigma\in S'_{m'}$ of degree
$m'>0$ nonzero at the point and a constant
$C_{\rm pole}>D'$ with the following
property for $b,l\ge0$ integral and $F$
a rational section of $(b-D')H^\#$ on $B$.
One has
\begin{equation}\label{eq:scalarpole}
 \left.
 \begin{aligned}
                 lm'&\ge\varepsilon_p b+C_{\rm pole},\\
               c_1F&\in A_{L_1+(b-D')H^\#}
 \end{aligned}
 \right\}
    \quad\Longrightarrow\quad
               \operatorname{ev}(\sigma)^l F\in B_{b+lm'-D'} .
\end{equation}
Off the graph $\sigma$ may be chosen with
zero evaluation.
\end{lemma}

\begin{proof}
Take $\nu$ with $\xi_\nu=(s')^{\lambda_g}$.
Off the graph, write $\xi_j=b_j/d_j$
by the preceding homogeneous clearing at
$z$ with $d_j(j(z))\ne0$. At least one of
\[
                   d_j(s')^{\lambda_g}Z_j-b_j Z_\nu
\]
is nonzero at the given point. Otherwise
$Z_\nu$ could not vanish there and the
ratios would prescribe exactly the graph.
Filling the two degrees to a common positive
one by base and graph chart coordinates nonzero at
the point gives a form of zero
evaluation, sufficient with $C_{\rm pole}=D'+1$.

On the graph choose $a_0,a_1>0$ large
and sections $u,v$ nonvanishing at $j(z)$
of degrees
\[
            (a_0+D'(\lambda_g+1))H-L_1,\qquad
                          (a_1-\deg_H t_z)H .
\]
Use generation of positive multiples of
$A_f$, and take $v$ to be a power of the chosen nonvanishing coordinate.
For $a_0$ large the product $c_1u$ lifts
to an $H$-polynomial by high vanishing
for the embedding ideal. This step allows
for the possible odd multiple in $L_1$.
Put
\[
 \begin{aligned}
         m'&=a_0+a_1+D'(\lambda_g+1),&
        \sigma&=(c_1u\, t_zv)Z_\nu^{m'},&
       C_{\rm pole}&=D'+3a_0+2 .
 \end{aligned}
\]
The two degrees agree and the form is
nonzero at the point.

Suppose the two conditions in
\eqref{eq:scalarpole} hold. Then $l\ge1$.
Take
\[
  k'=b+lm'-D',\qquad b_0=b(\lambda_g+1)+a_0,\qquad
             a=lm'\lambda_g-D'\lambda_g-b-a_0 .
\]
We have
\[
  k'\ge0,\qquad a+b_0=k'\lambda_g,\qquad a\ge2(b_0/M_p+1).
\] Indeed
\[
 \varepsilon_p\lambda_g-1\ge
            2(\lambda_g+1)/M_p,\qquad
        (3a_0+2)\lambda_g-a_0\ge2(a_0/M_p+1)
\]
by~\eqref{eq:graphdegree}. Thus apply
\eqref{eq:polevalue} to $uc_1 F\in A[b_0]$.
Use the identity
\[
 \operatorname{ev}(\sigma)^l F
     =(c_1u\,t_zv)^{l-1}v(s')^{D'\lambda_g+b+a_0}
                         \big(t_z(s')^a uc_1 F\big).
\]
After~\eqref{eq:polevalue} the polynomial
degree outside the $k'$ graph factors is
\[
           (l-1)m'+a_1+D'\lambda_g+b+a_0=k'.
\]
This proves membership in $B_{k'}$, even
for $b<D'$.
\end{proof}

\section{Generation and higher cohomology on the ordered stage}\label{sec:generatedray}

\sectionopening{In this section, we derive uniform bounds for generation and
for the annihilator of higher cohomology from Lemma~\ref{lem:scalarpole}.}

Let $\mathcal M=\mathcal M_0$ be the kernel of
Section~\ref{sec:dividedsheaf}. We apply Lemma~\ref{lem:scalarpole} with
$A=A_f$ and the $D_f$ pairs of maps associated with the sections $s_i$.
We allow all the ordinary changes and
means there with the same bounds
\eqref{eq:pairvanish} for $\mathcal W$.
Write $F_b=F_b(\mathcal M)$ for the degree $b$ term of the full graded system
in Section~\ref{sec:orderedgraph}.
We also consider short exact sequences of
the sheaves $\mathcal W$, with all
three satisfying these bounds and with
maps respecting the ordered scalars and
the matrices $C_{ij}$, in the sense of
commuting diagrams for these matrices.
By left exactness, the corresponding sequences of kernels and of graded
systems are exact at the first two terms. We do not require surjectivity at
the last term.

\subsection{A factorization on scalar coordinates}\label{sub:generic138-1}

\sectionopening{In this subsection, we use the factorization of
Theorem~\ref{th:cohfactor} to prove injectivity of scalar multiplication on
germs and to lift scalar multiples through a quotient.}

Take the common data $c_l,a_l,d_l$ in
Theorem~\ref{th:cohfactor}, with
$d_l\ge c_*$. We may take the $c_l$ to be
$k$-polynomials of degrees $a_lH$ on $P$,
refining and increasing
the $a_l$ if necessary. Indeed, use
\eqref{eq:spreadmap} to clear each generic
section with a common parameter factor.
For an additional $T$-degree $u$ multiply
further by generators of $vH-uT$ with
$v\ge u$ large. These exist by generation
of $H$ and $H-T$. Use high vanishing
of the embedding ideal in the resulting
degree. Over $B$ this multiplies the
forward map and each prescribed lift by
the same factors, including the clearing
factor. This keeps the $d_l$ and the
cover of $Y$.

Use the sheaf maps
\[
 R_i:\mathcal M\to\mathcal W(A_f),\quad y\mapsto y_i,\qquad
 T_i:\mathcal W\to\mathcal M(A_f),\quad
                           u\mapsto(C_{ij}u)_j .
\]
Both products are $s_i$ with shifts by
\eqref{eq:transposedframes} and the kernel
equations. Write $p_{l,\nu}$ for the
coordinates of $b_l$ and $w_{l,\nu}$
for the columns of $w_l$ in
\eqref{eq:uniformfactors}, for $\mathcal W$.
For $y\in S(\mathcal M,g)$ we have
\begin{equation}\label{eq:raycolumns}
 \begin{aligned}
       \sum_\nu p_{l,\nu}(R_i y)\,T_i w_{l,\nu}
                                        &=s_i c_l y,\\
             p_{l,\nu}(R_i y)&\in A_{g+A_f+(a_l-d_l)H},\\
                   T_iw_{l,\nu}&\in S(\mathcal M,d_lH+A_f).
 \end{aligned}
\end{equation}
Indeed this is the composite through
the direct sum in the factorization.
Each germ gives a finite sum since
its representative neighbourhood is
quasi-compact. These coordinate maps are defined on the underlying modules.

It follows that every nonzero scalar
germ of a line acts injectively on
$S(\mathcal M,g)$ with the indicated
shift: if it kills $y$, all the scalar
coordinates in~\eqref{eq:raycolumns}
vanish by integrality of $B$, so
$s_i c_l y=0$ for all $i,l$. On a common
neighbourhood, $y$ vanishes on the union
of the opens of these products, which
contains $Y$.

For one of the short sequences let
$h_l$ lift $c_l$ on the last term
$\mathcal W''$ through the middle one.
We may take $h_l$ commuting with $L_o$.
Indeed replace it by
$\sum_j p_j h_l p'_j$ using the splitting
element of Section~\ref{sec:orderedmean}.
The lift identity is preserved by
$\sum_j p_jp'_j=1$ and the balancing
identity gives the required linearity.
The composite $T_i h_l R_i$ now lifts
$s_i c_l$ on the kernel $\mathcal M''$
through the middle kernel. Indeed the quotient map commutes with $T_i$, so
the assertion follows from the two product identities.
Here $h_l$ itself
need not respect $C_{ij}$. On germs this
gives a homogeneous lift, commuting with
multiplication by the scalar graph
sections as these are defined on an
ordinary neighbourhood.

\subsection{Generating in a common degree}\label{sub:generic138-2}

\sectionopening{In this subsection, we use the coordinates
in~\eqref{eq:raycolumns} to express sections, after multiplication by a power
of a form, in terms of sections of one fixed degree.}

Choose an integer $D_{\rm gen}>0$ and put
$D'=\ell_0 D_{\rm gen}$, sufficiently
large that $D'H^\#-d_l H-A_f$ is a
positive multiple of $A_f$ for every $l$.
For each pair $i,l$ multiply the sections $T_iw_{l,\nu}$ and the product $s_i c_l$ in
\eqref{eq:raycolumns} by the same member
$f$ of a generating list of this
difference line. With $c_1=f s_i c_l$
now denoting the product in
Lemma~\ref{lem:scalarpole}, of line $L_1$ and $w'_\nu=f T_iw_{l,\nu}$
we obtain, for every $y\in F_b$,
\begin{equation}\label{eq:raygeneration}
 \begin{aligned}
          \sum_\nu p_\nu(y)w'_\nu&=c_1 y,\qquad w'_\nu\in F_{D'},\\
     p_\nu(y)=p_{l,\nu}(R_i y)&\in A_{L_1+(b-D')H^\#}.
 \end{aligned}
\end{equation}
The finitely many choices of the product
cover $Y$. They are independent of the
index sets of the direct sums.

Let $V_\bullet\subset F_\bullet$ be the
graded $S'$-module generated by the
entire component $F_{D'}$, with zero terms in lower degrees. The ordered
field and the right coefficients act on this submodule, and each morphism of
systems restricts to it.
Hence Section~\ref{sec:orderedgraph}
gives a subsheaf $\mathcal G\subset\mathcal N$
on $X$. This only needs the indicated
geometric and right coefficient actions.

At a point over $j(z)$ choose $c_1$
nonzero there. On a graph chart take
$\sigma,m',C_{\rm pole}$ from
Lemma~\ref{lem:scalarpole}. For
$lm'\ge\varepsilon_p b+C_{\rm pole}$
and $y\in F_b$ with $b,l\ge0$ use that
lemma on $p_\nu(y)/c_1$. It gives
\begin{equation}\label{eq:prepole}
 \sigma^l y=\sum_\nu
       \frac{\operatorname{ev}(\sigma)^l p_\nu(y)}{c_1}
                           w'_\nu\in V_{b+lm'} .
\end{equation}
Indeed each coefficient belongs to
$B_{b+lm'-D'}$, and the $\kappa$-constants
in that span can be absorbed in $F_{D'}$.
After multiplication by $c_1$ the identity
is~\eqref{eq:raygeneration}. Cancel by
injectivity on germs. Away from the graph the chosen form acts by zero. Thus
in both cases multiplication by $\sigma^l$ gives the asserted inclusion and
is linear over the coefficient ring.

\subsection{Annihilation of higher cohomology by a common power}\label{sub:generic138-3}

\sectionopening{In this subsection, we factor a power of a chart equation
through twists of the algebra of evaluations to prove the higher cohomology
assertion of Proposition~\ref{prop:generatedray}.}

Let $\mathcal A_{\rm ev}=\bigoplus_{b\ge0}B_b$ with the grading induced by
evaluation. As a quotient of $\kappa\otimes_k S'$ it defines a coherent sheaf
on $P'_\kappa$. Fix
$R_{\rm ev}\ge0$ with
\[
 H^i(P'_\kappa,\widetilde{\mathcal A}_{\rm ev}(bh'))=0
                         \qquad(i>0,\ b\ge R_{\rm ev})
\]
by projective high vanishing \cite[Lemma 14.1, tag 01YS, p.~35]{COH}. After
forgetting the extension to $\kappa$ the
same calculation applies on $P'$ by
affine direct image.

For the graph chart choose $C''\ge1$
such that
\[
      C''m'\ge\varepsilon_p D'+C_{\rm pole},
     \qquad C''m'-D'\ge R_{\rm ev} .
\]
The two formulas
\[
       y\longmapsto\left(
          \frac{\operatorname{ev}(\sigma)^{C''}p_\nu(y)}{c_1}
                              \right)_\nu,\qquad
           (b_\nu)_\nu\longmapsto\sum_\nu b_\nu w'_\nu
\]
give graded $S'$-linear maps
\begin{equation}\label{eq:rayfactor}
       V_\bullet\longrightarrow
      \bigoplus_\nu\mathcal A_{\rm ev}(C''m'-D')
           \longrightarrow V_\bullet(C''m').
\end{equation}
For the first map the image is in the
required space on generators by
\eqref{eq:prepole} and its coefficient
calculation, hence on every element by
scalar linearity.

It respects relations
since it is defined on the germs themselves
with values initially in rational sections.
The second is well defined by the same
absorption of constants and because an
evaluation zero as a rational section is
the zero germ. The composite is multiplication
by $\sigma^{C''}$, as one checks on generators.

After sheafification the middle term has vanishing $H^i$ for every $i>0$ and
every nonnegative twist. Indeed, the finite affine \v Cech complex computes
cohomology \cite[Lemma 2.6, tag 01XD, p.~3]{COH} and commutes with arbitrary direct sums. The finite morphism $X\to
P'$ computes the cohomology of $\mathcal G$ by direct image. Thus the map on
cohomology induced by $\sigma^{C''}$ in these degrees factors through zero.
The maps
of~\eqref{eq:rayfactor} need only be
ordinary maps there, as their composite
is the required scalar map. Off the
graph take $C''=1$.

\begin{prop}\label{prop:generatedray}
There are positive integers $m,C_3,n_0$
and a finite list of pairs of forms
$\sigma,\sigma_0$ of degrees $m\theta$
and $n_0m\theta$ respectively whose
simultaneous nonvanishing opens cover
$\varpi^{-1}(j(Y))$. Write $F_{b\theta}=F_{\ell_0 b}$
and likewise for $V$. For every pair and
all integers $b,l\ge0$ one has
\begin{equation}\label{eq:raypole}
 \begin{aligned}
    lm\ge\varepsilon_p b+C_3
      &\quad\Longrightarrow\quad
             \sigma^l F_{b\theta}\subset V_{(b+lm)\theta},\\
       \sigma^{C_3} H^i(X,\mathcal G(b\theta))&=0
                                                 \qquad (i>0).
 \end{aligned}
\end{equation}
Moreover, for every short exact sequence specified at the start of this
section, multiplication by $\sigma_0$ on the last full graded system lifts
through the middle one. The lift is linear over the geometric scalars and
respects the ordered action. The same constants and forms work for all these
sequences.
\end{prop}

\begin{proof}
The required subset of $P'$ is
quasi-compact as a subspace of a
noetherian space. Take a finite subcover
of the opens constructed above. Choose
$m\ge1$ so that $\ell_0 m$ is divisible
by all the $m'$. Raise each form to the
power $\ell_0 m/m'$ and take $C_3\ge1$
an integer at least all the $C_{\rm pole}$
and $C''$. Now
$\ell_0 lm\ge\varepsilon_p\ell_0 b+C_{\rm pole}$
under the first hypothesis in
\eqref{eq:raypole}, so~\eqref{eq:prepole}
gives that inclusion. Increasing the power
preserves annihilation, giving the second
assertion.

Refine each open by the nonvanishing sets
of $s_i c_l$ used for the quotient maps. Multiply each product by sections
from finite generating lists of monomials in the base and graph coordinates,
so that the resulting forms have degree $n_0m\ell_0 h'$ and their
nonvanishing loci still cover the required set. Here $n_0$ is sufficiently
large and common to all products. Use the resulting forms as $\sigma_0$ and
multiply each lift by the evaluation of the corresponding monomial. This
gives the required
lift over every pair, including the
off-graph pairs. Pulling the opens to $X$
finishes the proof.
\end{proof}

\section{A product calculation with all auxiliary powers}\label{sec:generatedproduct}\label{part:generic22}

\sectionopening{In this section, we extend the section formula of
Section~\ref{sec:orderedgraph} to the product with $\mathbf P^5$ and obtain
an annihilator independent of the auxiliary twist.}

In~\eqref{eq:graphsize} take an auxiliary module $N_*$
satisfying~\eqref{eq:auxtail} with $a=5$. Allow also a commuting
left action of the algebra used for
the right tests, with the same scalar
coordinates $z_0,\ldots,z_5$. Throughout
this argument the first operation uses
its fixed left parameters. Write $F_b(N)$,
$V_b(N)$ and $\mathcal G(N)$ as in
Section~\ref{sec:generatedray} to exhibit
the dependence on the auxiliary module.
Use the same means, changes of coefficients and induced morphisms throughout
the auxiliary tests.

We take the bigraded system and the
indicated submodule
\[
     \mathcal F_{b,j}=F_b(N_*(j)),\qquad
          \mathcal V_{b,j}=V_b(N_*(j))\qquad (j\ge0)
\]
with respect to $h_X$ and the auxiliary hyperplane bundle. The maps in the
$j$ direction are induced by scalar multiplication on $N_*$. Here and
below $N_*(j)$ uses the pieces of degrees
$n+j$ for $n\ge0$. In particular it does
not shift the base degree used with the
$n$th piece in~\eqref{eq:incopinput}.
The submodule is exactly the one generated
over $S'$ and the auxiliary coordinates
by the entire components $(D',j)$ for all
$j\ge0$.

Indeed the auxiliary coordinates
already take each such component into
the next generating space. Write $N^+$
and $\mathcal V^{\rm sh}\subset N^+$
for the corresponding sheaves on
$\mathcal Y$. The full $N^+$ carries
the word action of Section~\ref{sec:orderedgraph}
and the commuting left auxiliary action.
Both sheaves carry the right coefficient
action. The auxiliary action preserves
the generated system by naturality in
the auxiliary module, with the corresponding
auxiliary shifts. For that system and its
colons only the scalar and
right coefficient actions are needed; no stability
under arbitrary words is required.

\subsection{Exact sequences tested on the auxiliary side}\label{sub:generic139-1}

\sectionopening{In this subsection, we use the Koszul complexes of powers of
the six coordinates to recover the sections of the full system
in~\eqref{eq:productfullsections}.}

For every $j\ge0$ and $a\ge1$ form the
augmented Koszul cochain complex of
$z_0^a,\ldots,z_5^a$ starting at $N_*(j)$.
On each coordinate open one of the entries is a unit after trivializing the
corresponding line bundle, so the complex is locally contractible. We claim
that every successive image, with its graded module of nonnegative sections,
satisfies~\eqref{eq:auxtail}.

The first image is isomorphic to the initial sheaf. Induct along the short
exact sequences of successive images and terms.
At any fixed nonnegative twist, write such a sequence as $0\to I\to K\to
I'\to0$. Since $H^1(I)=0$, the map $H^0(K)\to H^0(I')$ is surjective and the
target is finite-dimensional. For every $i>0$ we have $H^i(K)=H^{i+1}(I)=0$,
hence $H^i(I')=0$. This proves the claim for every nonnegative twist.

Each resulting short test is exact on
all the pieces in~\eqref{eq:incopinput}
for a fixed high ambient datum. Such
tests are preserved in the first
operation by Proposition~\ref{prop:testprefix}
as applied after~\eqref{eq:incop}.
More explicitly the test for each
operation in~\eqref{eq:opfamily} is
exact since tensoring the given module at a
fixed inner degree with the corresponding
short sequence of vector spaces is exact.
Thus it is a marked triple throughout
Proposition~\ref{prop:multioperation}
and Theorem~\ref{th:Laurentrealization}.
The high systems are exact, and localization,
finite means and the ordinary changes on
copies give short exact sequences of
$\mathcal W$'s, all with the two ranges
of Theorem~\ref{th:realizedranges}.
The matrix equations commute with the
maps by their naturality on copies.
These are therefore short tests in
Proposition~\ref{prop:generatedray}.

For fixed $b$ the augmented complex of the full $F_b$ terms is therefore
exact at the initial object and the next term. Indeed the outgoing
differential from the second term factors through the term associated with
its original image sheaf. The second map in this factorization remains
injective, and the kernel of the first is the image of the initial object by
left exactness. Pass to the
filtered limit as $a$ increases, multiplying
on a subset of coordinates by their product
for each unit increase. The noninitial
terms become the corresponding homogeneous
localizations in the auxiliary coordinates.

The first two exactness assertions give the equalizer computing sections in
the auxiliary coordinates. Finite limits commute with each other and with
filtered colimits of modules. Thus this equalizer commutes with the base
equalizers of~\eqref{eq:orderedfullsections} and with localization in the
base coordinates. Consequently
\begin{equation}\label{eq:productfullsections}
        \Gamma(\mathcal Y,N^+(b h_X,j))
                   =F_b(N_*(j))\qquad (j\ge0,\ b\in\mathbf Z).
\end{equation}
For example, on a product of a base
principal open and an auxiliary coordinate
open the section module in this calculation
is the double homogeneous localization,
using finite direct image in the ordered
factor. Gluing first in auxiliary coordinates
and then in base coordinates gives exactly
the two equalizers above.

\subsection{A homotopy on the generated systems}\label{sub:generic139-2}

\sectionopening{In this subsection, we construct a homotopy for a scalar
multiple of the identity and use it to prove
Proposition~\ref{prop:productann}.}

Fix a pair $\sigma,\sigma_0$ of
Proposition~\ref{prop:generatedray} and set
\begin{equation}\label{eq:productmultiplier}
     l_{\rm p}=\max\left(1,\left\lceil
       \frac{\varepsilon_p(D_{\rm gen}+n_0m)+C_3}{m}
                           \right\rceil\right),\qquad
       h_{\rm p}=\sigma^{l_{\rm p}}\sigma_0 .
\end{equation}
\begin{prop}\label{prop:productann}
Let $N_*$ satisfy~\eqref{eq:auxtail} for $a=5$, with the common ordered
realization and generated subsheaf $\mathcal V^{\rm sh}$ fixed above. For
each pair of Proposition~\ref{prop:generatedray}, the multiplier
in~\eqref{eq:productmultiplier} satisfies
\begin{equation}\label{eq:productann}
   \sigma^{C_3} h_{\rm p}^2
      H^i(\mathcal Y,\mathcal V^{\rm sh}(b\theta,j))=0
                    \qquad(i>0,\ b,j\ge0).
\end{equation}
Here multiplication takes values in the cohomology of the twist with $b$
replaced by $b+m(C_3+2l_{\rm p}+2n_0)$ and $j$ unchanged.
\end{prop}

\begin{proof}
For one augmented complex of coordinate powers, write the maps induced by the
short exact sequences on the full graded systems as
\[
         K_i\xrightarrow{u_i}B_i\xrightarrow{v_i}K_{i+1},
                  \qquad d_i=u_{i+1}v_i
\]
with zero endpoints. We have $u_i$ injective and $\ker
v_i=\operatorname{im}u_i$. Let $t_i$ lift $\sigma_0$ times the identity
through $v_i$. Since $v_i(\sigma_0\,1-t_i v_i)=0$,
there is a unique $r_i$ with
\[
           u_i r_i=\sigma_0\,1-t_i v_i,\qquad
                      r_i u_i=v_i t_i=\sigma_0\,1 .
\]
Indeed factor through the kernel using
initial exactness, then precompose by
$u_i$ and use injectivity. All identities
include the line shifts. At the ends
the same formulas use the zero maps.

Multiply $t_i,r_i$ by $\sigma^{l_{\rm p}}$.
Their values on the degree $D'$ generators
now belong to the generated targets, by
\eqref{eq:raypole} at
$b=D_{\rm gen}+n_0m$. Hence the maps
restrict to the generated submodules
by scalar linearity. Keeping the same names
for these restrictions, they satisfy
the displayed identities with $h_{\rm p}$
in place of $\sigma_0$. Thus $H_i=t_{i-1}r_i$
satisfies
\begin{equation}\label{eq:producthomotopy}
      d_{i-1}H_i+H_{i+1}d_i
         =h_{\rm p}(u_i r_i+t_i v_i)
         =h_{\rm p}^2\,1 .
\end{equation}

Take the finite base \v{C}ech complex on
$P'$ after sheafifying these graded maps.
In total degree use $(-1)^e H_i$ in
base cochain degree $e$, with the same
sign convention on the auxiliary
differential. The mixed terms cancel
since the maps commute with base
restrictions. Thus multiplication by $h_{\rm p}^2$ induces the zero map on
the cohomology of the augmented total complex for every $a\ge1$. The
homotopies may depend on $a$. The scalar multiplications commute with the
transition maps, so exactness of filtered colimits gives the same conclusion
in the limit.

Up to an initial shift this last complex
is the cone of the map from the base
\v{C}ech complex of
$\mathcal G(N_*(j))(b\theta)$ to the
product \v{C}ech complex of
$\mathcal V^{\rm sh}(b\theta,j)$.
Indeed the initial auxiliary term is
constant and all the other terms are
exactly the corresponding auxiliary
homogeneous localizations of the generated
submodule. Taking the finite base cover
commutes with this colimit. The double
complex for the two covers computes
cohomology on the product by the two
augmented sheaf resolutions, exact on
stalks by the usual contraction and
with affine intersections.

The long exact sequence of the cone shows that the image of multiplication by
$h_{\rm p}^2$ on product cohomology comes from base cohomology with twist
$(b+2m(l_{\rm p}+n_0))\theta$. For $b\ge0$ this twist is nonnegative. In each
degree $i>0$, multiplication by $\sigma^{C_3}$ on that base group is zero
by~\eqref{eq:raypole}. This proves~\eqref{eq:productann}.

Only the final scalar map needs the
coefficient action, and its vanishing is
checked after forgetting that action in
the ordinary realization; thus it is zero
on cohomology as an $S_{\rm f}$-linear map.
Exactness of~\eqref{eq:lasttensor} and its
commutation with the finite cover complexes
and the filtered colimit give the vanishing
in the enlarged category. The homotopies need neither commute with all
coefficient operators nor be compatible for different auxiliary powers.
\end{proof}

\section{The chart subsheaves and the two ranges of twists}\label{sec:chartsubs}

\sectionopening{In this section, we construct subsheaves with the same
sections as $N^+$ in the two ranges of twists needed in
Section~\ref{sec:horizontalopens}.}

Use the ordinary polarization $H'$ of
Section~\ref{sec:scalarpole} in the
construction of
Sections~\ref{sec:fixedanglewindow}--\ref{sec:largecuts}.
We choose the constants uniformly for right auxiliary algebras satisfying a
common bound on the twists in the following vanishing assertion.

\subsection{The scalar vanishing bound}\label{sub:generic140-1}

\sectionopening{In this subsection, we bound the twists for which the algebra
on the ordered product has no higher cohomology, as required
in~\eqref{eq:algvan}.}

Let $\mathcal D$ on $\mathcal Y$ be the
external product of $\varpi^*\mathcal B$
and the auxiliary algebra $\mathcal R$
on $\mathbf P^5$. We allow also the
enlarged word algebra of~\eqref{eq:widewords}
in place of $\mathcal B$. Assume that
\[
             H^i(\mathbf P^5,\mathcal R(b))=0
                          \qquad(i>0,\ b\ge t_R)
\]
for some $t_R\ge0$. The projection for
\eqref{eq:algvan} will be $\nu$ of
Section~\ref{sec:scalarpole}.

Indeed on $P$ we have
$H^{>0}(P,\mathcal B(aH))=0$ for $a\ge1$.
For each word length $j$ use the entire
family $W_e=(V_0^{\otimes j})_{(e)}$ of
\eqref{eq:wordsheaf}. With that family
take the internal line $2tjH$ there,
or $(a'-6tj)H$ at a fixed denominator
of degree $a'$ in~\eqref{eq:widewords}.
The identification~\eqref{eq:alphabalance}
uses the external action by $q_e$-th
powers. Now~\eqref{eq:highfam} applies
to each positive external twist, since
\eqref{eq:tailfam} allows arbitrary
coefficient spaces. There need be no
fixed finite list of word coordinates
valid on the whole tail. The finite affine
cover commutes with the direct sum over
lengths and also the filtered colimit
over common denominators.

On $P$ put $W_o=\tau_P^*\rho_*\OO_{(\mathbf P^1)^s}$,
a vector bundle by~\eqref{eq:orderedmap}.
Then $\pi_*\OO_X$ is its pullback to
$P'$ by finite base change. Choose $d+1$
successive surjections from finite sums
of lines $-a_j H$ onto $W_o$ and the
ensuing kernels by high generation. They
have locally free kernels and remain
exact upon tensoring by the word algebra
because the sequences split locally.
Thus
\[
     H^i(P,W_o\otimes\mathcal B(b\ell_0 H))=0
               \qquad (i>0,\ b\ell_0>\max_j a_j).
\]
In fact all the free terms with their
twists have zero higher groups. Dimension
shifting suffices since a finite projection
of $P$ to $\mathbf P^d$, constructed as in
Section~\ref{sec:scalarpole}, gives a cover
by $d+1$ affine opens with affine intersections.
This bounds the cohomology also for
quasi-coherent sheaves of arbitrary rank.

By finite direct image and the tensor product over $k$ of the two affine
cover complexes, we have $H^i(\mathcal Y,\mathcal D(bH'))=0$ for $i>0$ when
$b\ge t_R$, $b\ell_0>\max_j a_j$ and the graph projective space has
nonnegative twist. In particular take
\begin{equation}\label{eq:chartmin}
  t_0=\max\left(1,t_R,t_{\OO},
                 1+\left\lfloor\max_j a_j/\ell_0\right\rfloor\right),
   \qquad v_{\min}=\max(1,t_0+2r,\max_i l_i),
\end{equation}
where $t_{\OO}$ is a high-vanishing
bound for the structure sheaf of
$\mathcal Y$ and $l_i$ range over the
fixed resolution indices of
Corollary~\ref{cor:algtwist} for the
ordered pencils $U_i$ and their inverses.
Then~\eqref{eq:algvan} holds for
$\mathcal D$ and $v\ge v_{\min}$ meets
the hypotheses there. An upper bound
for $t_R$ common to a family makes these
choices common as well.

\subsection{The parameters}\label{sub:generic140-2}

\sectionopening{In this subsection, we choose the exponents
in~\eqref{eq:chartwindows} so that the estimates for the two ranges of twists
hold simultaneously.}

With $h_*=51200r(r+1)+1$ as in
\eqref{eq:angledata} put
\[
       R=2h_*+r,\qquad
       \varepsilon_p=\frac{1}{2r(R+1)} .
\]
This is the choice made in
\eqref{eq:graphdegree}, permissible since
$r$ is fixed before $\lambda_g$. After
Proposition~\ref{prop:generatedray} and
\eqref{eq:productmultiplier} set
\begin{equation}\label{eq:chartwindows}
 \begin{aligned}
     d_0&=C_3+2(n_0+l_{\rm p})+1,
      &v&=2rm(v_{\min}+2d_0+1),\\
      j_*&=v_{\min}+3d_0+2,&
                     n&=(d_0+j_*)m,\\
       c&=2h_*(v+1),& b_1&=R(v+1).
 \end{aligned}
\end{equation}
Here $v$ is the second choice $v_R$.

We have
\begin{equation}\label{eq:chartinequalities}
     rn\le v,\qquad \varepsilon_p b_1+d_0\le j_* m,
     \qquad c+r\le b_1,\qquad rn+r\le b_1 .
\end{equation}
Indeed $d_0+j_*=v_{\min}+4d_0+2\le
2(v_{\min}+2d_0+1)$, while
\[
          \varepsilon_p b_1\le
           m(v_{\min}+2d_0+1)+1/(2r).
\]
Adding $d_0$ gives the asserted inequality since $m\ge1$. The
last two bounds follow from $R=2h_*+r$
and $rn\le v$.

\subsection{A subsheaf defined by a colon submodule}\label{sub:generic140-3}

\sectionopening{In this subsection, we use the annihilator of
Proposition~\ref{prop:productann} to control higher cohomology after passing
to a colon submodule.}

Fix a pair $\sigma,\sigma_0$ of
Proposition~\ref{prop:generatedray}.
In the bigraded system of Section~\ref{sec:generatedproduct}, the colon
submodule is the inverse image of the shifted submodule $\mathcal V$ under
multiplication by $\sigma^{j_*}$ on $\mathcal F$. Put
\begin{equation}\label{eq:chartsubs}
 \begin{aligned}
          L&=\widetilde{(\mathcal V:_{\mathcal F}\sigma^{j_*})}
                                       \subset N^+,\\
           y_l&=z_l^n
             \sigma^{d_0-2(n_0+l_{\rm p})}h_{\rm p}^2
                         \sigma^{j_*},\qquad 0\le l\le5 .
 \end{aligned}
\end{equation}
Thus $y_l$ has degree $nH'$ and the
nonvanishing opens for all these forms
cover the inverse image of $j(Y)$ on
$\mathcal Y$. The colon commutes with
the localizations since it is a kernel.
The sheaf $L$ has the underlying
geometric and right coefficient actions.
We will use no additional word action
on this subsheaf.

\begin{prop}\label{prop:chartsubs}
The inclusion $L\to N^+$ is an isomorphism
on each $D(y_l)$ of this chart. It induces
isomorphisms
\begin{equation}\label{eq:chartsections}
 H^0(\mathcal Y,L(bH'))\simeq
 H^0(\mathcal Y,N^+(bH'))=
                      F_{\ell_0 b}(N_*(b))
                      \qquad(0\le b\le b_1).
\end{equation}
For $a\ge0$ and $i>0$ one has
\begin{equation}\label{eq:chartann}
 y_l:H^i(\mathcal Y,L(aH'))\longrightarrow
            H^i(\mathcal Y,L((a+n)H'))\quad\text{zero}.
\end{equation}
\end{prop}

\begin{proof}
A local fraction may be taken with
nonnegative numerator degrees and with
base degree a multiple of $\ell_0$, by
increasing the powers of the chart coordinates. On the base
use the product chart coordinates to describe the
ordered direct image. Each numerator in
the full system is sent into $\mathcal V$
by a sufficiently high power of $\sigma$,
by~\eqref{eq:raypole} at its own base
degree and auxiliary module. On $D(y_l)$
one may invert $\sigma$ with its shift.
This proves the local isomorphism, also
when multiplication by $\sigma$ is zero
and both restrictions vanish.

For~\eqref{eq:chartsections} use
\eqref{eq:productfullsections}. At the
indicated degrees we may already use
$j_*$ in~\eqref{eq:raypole}, by
\eqref{eq:chartinequalities} and $d_0\ge C_3$.
Thus every such numerator gives a section
of $L$, proving surjectivity; injectivity
follows from $L\subset N^+$.

Finally $\sigma^{j_*}$ takes $L$ into
the shifted $\mathcal V^{\rm sh}$. By Proposition~\ref{prop:productann},
multiplication by $\sigma^{C_3}h_{\rm p}^2$ on its higher cohomology is zero
as in~\eqref{eq:productann}, applied in the
nonnegative bidegree $(a+j_*m,a)$ in
$\theta$ and the auxiliary line. Since
$d_0-2(n_0+l_{\rm p})=C_3+1$ and
$\mathcal V^{\rm sh}\subset L$, the
remaining factors give the map into
the stated target. This proves
\eqref{eq:chartann}.
\end{proof}

In particular the cohomology maps with
$i=r-e$ and $a=en+j$ vanish for
$0\le e<r$ and $0\le j\le r$. The target
groups themselves need not vanish.
We need the lengths of the spaces of sections for $c\le b\le c+r$ and $rn\le
b\le rn+r$. In both ranges,~\eqref{eq:chartsections} identifies these spaces
with the corresponding terms of the full system. The spaces of germs before
forming the kernel are finite projectives by the version of
Theorem~\ref{th:realizedgerms} allowing fixed line twists. The kernel is
computed using only the two twists
\[
                \ell_0 b H^\#+A_f,\qquad
                \ell_0 b H^\#+3A_f
\]
of those spaces in~\eqref{eq:dividedmodules}.
There are $D_f$ unknown blocks and
$D_f^2$ equation blocks, which proves
finiteness for each fixed datum. We choose both ranges of twists before
applying the comparison estimates that bound these lengths in terms of the
arithmetic scale.

\section{The comparison on horizontal opens}\label{sec:horizontalopens}

\sectionopening{In this section, we prove that the map $A_t\to N^+$
in~\eqref{eq:horiztriangle} is an isomorphism modulo locally null cohomology
on a common family of open sets.}

On $\mathcal Y$ take the algebra
$\mathcal D$ and constants of
Section~\ref{sec:chartsubs} and suppose
$N^+$ carries its action. Use the
category and local nullity of
Sections~\ref{sec:freeadjunction}--\ref{sec:largecuts}.
For the full system of
Section~\ref{sec:generatedproduct} this
action uses the second substitution on
germs and the commuting auxiliary action.
Indeed, the operators attached to words commute with the geometric scalar
action by~\eqref{eq:graphrelation} and with the ordered scalars on this
object. The maps for
auxiliary sections are induced by the
maps of auxiliary modules and commute
with the equations and substitutions.
Product identities survive the actions
on each of the graded components.
Localizing gives the sheaf action, using
the corresponding line offsets as in
Section~\ref{sec:orderedgraph}. This
requires no extension of the word action
to the chart subsheaves.

By~\eqref{eq:chartsections} the hypothesis
\eqref{eq:largesections} holds. For
$t\le3$ use Theorem~\ref{th:largecuts}
and put
\begin{equation}\label{eq:horiztriangle}
    A_t=(B_{N^+})_{\le t},\qquad
       A_t\xrightarrow{\alpha} N^+\longrightarrow Q_t
                                      \longrightarrow A_t[1] .
\end{equation}
Write $U$ for~\eqref{eq:orderedU} using
the projection $\nu:\mathcal Y\to\mathbf P^r$.
Its factor ordering the $r$ roots of a
binary form is separate from the ordering
of the $s$ parameters of the incidence.
We also use $U$ on geometric objects
without the algebra action, omitting
the initial forgetting.

\begin{theorem}\label{th:horizontalopens}
For every $1/40\le t\le3$ and every
$y_l$ of~\eqref{eq:chartsubs} one has
\[
                          Q_t|_{D(y_l)}=0
\]
modulo locally null cohomology. The same
opens cover the inverse image of $j(Y)$
for all these $t$.
\end{theorem}

\begin{proof}
We have
\begin{equation}\label{eq:horizangles}
                  UA_t\le_* t+\delta,\qquad
                      UQ_t\in\mathscr L_{t-\delta}^{\perp}
\end{equation}
by~\eqref{eq:algcuts} and
Theorem~\ref{th:largecuts}. In particular
there are no maps to $UQ_t$ from a finite
object of phases at most $t-\delta$.
For a geometric object $E$ write $E(a)$
for twist by $aH'$ and after $U$ for
twist by $a\mathbf1$. The identification
of these twists under $U$ is natural in
$E$. We use $\alpha'=U\alpha$ and
$\iota=U(L\hookrightarrow N^+)$ for the
specified chart. For a given $y=y_l$
write $U(y^r_E)$ for the image of the
actual multiplication $E\to E(rn)$
before applying $U$. Note that
$y$ need not come from $\mathbf P^r$.

\emph{First factorization.}
Use the degrees given by the box
equivalence~\eqref{eq:box} at $c\mathbf1$.
For any such transported degree structure
a map from degrees $\le a$ into degrees
$\ge a$ is determined freely by its map
on degree $a$. This follows by truncating
both arguments, since the adjoining
orthogonality groups vanish on both sides.

By the proof of
Proposition~\ref{prop:anglewindow}, $UA_t$
has degrees $\le0$ in this box since
$t+\delta\le3+\delta<\pi-\omega$.
Both $UL$ and $U N^+$ have degrees
$\ge0$, and $\iota$ induces an isomorphism
in degree zero by~\eqref{eq:orderedbox}
and~\eqref{eq:chartsections} in twists
$c,\ldots,c+r$. Here an isomorphism on
all vertices is an isomorphism of the
cohomology diagrams. Hence there is a
unique factorization
\begin{equation}\label{eq:horizfirst}
          UA_t\xrightarrow{\alpha_0}UL
              \xrightarrow{\iota}U N^+,\qquad
                              \iota\alpha_0=\alpha'.
\end{equation}

\emph{Second factorization.}
Now take box degrees at zero. The objects
$U(L(in))$ for $0\le i\le r$ have such
degrees in $[0,r]$, by~\eqref{eq:orderedbox}
and the cover from $\nu$ by $r+1$ affine
opens with affine intersections. At
step $i<r$ the map induced by $y$ to the
next object kills degree $r-i$ by
\eqref{eq:chartann} in twists $in+j$,
$0\le j\le r$, again using
\eqref{eq:orderedbox}. Suppose that the
composite to this step already factors
through the truncation in degrees $\le r-i$.

From this truncation the map to the next
object truncated in degrees $\ge r-i$
is zero by the degree test above. Thus
the composite to the next step factors
through degrees $\le r-i-1$. Starting
at $i=0$ this gives a factorization
\[
        U(y_L^r): UL\longrightarrow
           P_L=\tau_{\le0}^{\,\mathrm{box}\,0} U(L(rn))
                                 \longrightarrow U(L(rn)).
\]
The middle term has just its degree
zero in this box. That diagram has
finite vertex lengths by
\eqref{eq:orderedbox} and the second
range $rn,\ldots,rn+r$ of
\eqref{eq:chartsections}. Thus $P_L$ is
finite and $P_L\le_*\omega$ by
Proposition~\ref{prop:anglewindow}.

The map $P_L\to U(L(rn))\xrightarrow{\iota(rn)}
U(N^+(rn))$ lifts to $U(A_t(rn))$.
Indeed move the twist back to $P_L$ in
the obstruction group with target
$U(Q_t(rn))$. By~\eqref{eq:twistloss}
and $rn\le v$, its phase bound after
this translation is at most
$\omega+\delta\le t-\delta$ since
$\omega+2\delta=1/40$. Apply
\eqref{eq:horizangles}. Precomposing a
lift with $UL\to P_L$ gives $b:UL\to U(A_t(rn))$
satisfying
\begin{equation}\label{eq:horizsecond}
       \alpha'(rn)b=U(y^r_{N^+})\iota,\qquad
                          b\alpha_0=U(y^r_{A_t}).
\end{equation}

For the second identity, after postcomposition
with $\alpha'(rn)$ both sides coincide
by the first identity,~\eqref{eq:horizfirst}
and naturality of the actual multiplication
with respect to $\alpha$.
The difference therefore factors through
$U(Q_t(rn))[-1]$. The group of maps
from $UA_t$ to this object is zero, as
$U(A_t(-rn))[1]$ has upper bound
$t+2\delta-\pi<t-\delta$ by
\eqref{eq:horizangles} and the same twist
estimate. This proves~\eqref{eq:horizsecond}.

\emph{Returning to ordinary sheaves.}
The two factorizations were made after
forgetting. In particular one cannot
simply restrict $b$ or $\alpha_0$ as
geometric maps on $D(y)$. Take ordinary
sheaf cohomology in any degree $j$.
Since $H^j(\iota)$ is monic,
$H^j(\alpha_0)$ kills the kernel of
$H^j(\alpha')$. Thus the second equality
of~\eqref{eq:horizsecond} says that
$H^j(U(y^r_{A_t}))$ kills this kernel.
The first says that the composite of
$H^j(\iota)$ with $H^j(U(y^r_{N^+}))$
has image in the image of
$H^j(\alpha'(rn))$.

These are vanishing statements on two
maps of ordinary sheaves after $U$.
Before $U$ they are the multiplication
on the kernel followed by its inclusion
in the twisted source, and the composite
from $H^j(L)$ through multiplication
in the target to the shifted cokernel.
The underlying functor is exact there
and reflects null images by
Section~\ref{sec:orderedroots}. Thus
both vanish before $U$ modulo local
nullity. As $y^r$ and $L\hookrightarrow N^+$ are
isomorphisms on $D(y)$, the kernel and cokernel
of $H^j(\alpha)$ vanish there.
The long exact sequence proves the claim.
\end{proof}

\section{Comparison for complexes supported on the prescribed locus}\label{sec:allcompactcuts}

\sectionopening{In this section, we extend Theorem~\ref{th:horizontalopens}
over $k$, modulo locally null cohomology, to derived tensor products with all
bounded-above complexes of quasi-coherent right modules whose cohomology is
supported over $Y_P$.}

The passage from Theorem~\ref{th:horizontalopens} to the entire scheme uses
the invertibility of the parameter denominators on $A_t$.

\subsection{All parameter denominators}\label{sub:generic142-1}

\sectionopening{In this subsection, we show that the action of each nonzero
homogeneous parameter polynomial over $k$ on $N^+$ induces an isomorphism
with the corresponding twist of $A_t$ in~\eqref{eq:horiztriangle}.}

The full sheaf $N^+$ has the properties
of Section~\ref{sec:orderedgraph} for
every auxiliary module in its construction.
In particular $u_0$ and each nonzero
homogeneous polynomial over $k$ in the
$u_j$ act invertibly with their shifts.
Indeed the inverses on the full components
are compatible with all auxiliary
multiplications and the identifications
with shifts in~\eqref{eq:orderedcomponents}.
The inverse of $u_0=\prod_i x_i$ combined
with the product of the other factors
also inverts $x_i$. The inverses respect
the algebra action since the original
multiplications do. This uses polynomials
over $k$; one over an extended
coefficient field could vanish on a
specified tuple.

The leading sections $x_i$ act invertibly
with their shifts on $A_t$ by the pencil
argument of Section~\ref{sec:largecuts}
and Lemma~\ref{lem:rootcuts}. Alternatively
one can use that argument directly with
$t$ in place of $3$. For a cone $P_x$
of $x_i$ on $A_t$ one has $P_x\le t$
by~\eqref{eq:conephase}, while the
other triangle for the cone has outside
terms $Q_t(U_i)[-1]$ and $Q_t$, both
$>t$ since $3\delta<\pi$ and the inverse
twist can be tested on finite objects.
Thus $P_x=0$.

Postcomposition with $\alpha$ gives an
isomorphism
\[
             \operatorname{End}(A_t)
                    \longrightarrow\operatorname{Hom}(A_t,N^+)
\]
by orthogonality to $Q_t$ and $Q_t[-1]$.
Thus each endomorphism of $N^+$ induces
a unique endomorphism of $A_t$ commuting
with $\alpha$, compatibly with
addition, composition and units. For
the endomorphism $x_i^{-1}y_i$ the
induced one is the actual geometric
ratio on $A_t$, by naturality of $x_i,y_i$
and inversion. For a nonzero homogeneous
parameter polynomial $f$ of degree $a$
the ratio $f/u_0^a$ is a polynomial in
these geometric ratios. Lifting this ratio
and its inverse shows that $f$ is invertible
with shift on $A_t$, and therefore on
$Q_t$ by~\eqref{eq:horiztriangle}.
This argument requires no bound on the change in phase under twisting by $aT$.

\subsection{Localization modulo locally null cohomology}\label{sub:generic142-2}

\sectionopening{In this subsection, we use Lemma~\ref{lem:lengthfunctors} to
pass to the generic parameter fibre and test the comparison on its support.}

Write $j_\eta:\mathcal Y_\eta\to\mathcal Y$
for the generic parameter map. Suppose all
the parameter forms just considered act
invertibly with shift on a complex $E$
modulo local nullity. Then
\begin{equation}\label{eq:parameterlocal}
                    E\longrightarrow j_{\eta*} j_\eta^* E
\end{equation}
is an isomorphism in that category.
Indeed, use affine opens over $D(u_i)$
and localize at all nonzero polynomials
$S$ over $k$ in the ratios $u_j/u_i$
for $j\ne i$. As $j_\eta$ is flat
and affine, on an ordinary cohomology
module $M$ the map is $M\to S^{-1}M$.

Every $s\in S$ is a homogeneous form
divided by a power of $u_i$. Its
multiplication on $M$ has null kernel
and cokernel in the coefficient category.
The kernel of the localization is the
directed union of these kernels. In
the cokernel the subobject represented
by fractions of denominator $s$ is a
quotient of $M/sM$. Their directed union
is the whole cokernel. Both are therefore
null by Lemma~\ref{lem:lengthfunctors}.
The same proof shows localization preserves
nullity, so this calculation is valid on
representatives before the quotient. This
establishes~\eqref{eq:parameterlocal}.

\begin{theorem}\label{th:allcompactcuts}
Suppose $D$ is a bounded-above complex
of quasi-coherent right $\mathcal D$-modules
over $k$ whose cohomology is supported
over $Y_P$ on $\mathcal Y$. For every
$1/40\le t\le3$, the map of
\eqref{eq:horiztriangle} gives an
isomorphism
\begin{equation}\label{eq:allcompactcuts}
       D\otimes_{\mathcal D}^{\mathbf L} A_t
            \xrightarrow{\ \sim\ }
       D\otimes_{\mathcal D}^{\mathbf L} N^+
\end{equation}
modulo locally null cohomology. The
comparison holds also after derived
sections. It is natural for right test
maps, including endomorphisms and maps
between different supported orders, and
commutes with the transition maps between
these lower cuts.
\end{theorem}

\begin{proof}
Resolve
the right complex by sums of twists of
the free right module, using the
construction of~\eqref{eq:flatcover}
on the right without the coefficient
argument. For a single module use the
whole spaces of global sections of all
nonnegative twists as generators with
the opposite twists on the free terms.
Surjectivity follows by extension after
multiplying by powers of the chart coordinates.

Iterate on
kernels and totalize the functorial
construction for the complex. This gives
a bounded-above flat resolution, with
only finitely many positions in each
total degree. The usual double replacement
argument of Section~\ref{sec:freeadjunction}
applies. In particular, an acyclic bounded-above
complex of flat right modules stays acyclic
after tensoring with any left module, by
descending induction on its cycles. The
construction respects the right maps and
quasi-isomorphisms.

For a cone on the left with locally null cohomology, first take cohomology in
the left variable after tensoring with each direct sum of free right twists.
Closure under direct sums gives locally null groups at this step. Since both
complexes are bounded above, the filtration in each total degree is finite.
Thus the tensor is defined after
the localization on the left. We have
also shown that it can be computed on
open restrictions, or after flat scalar
localization, since the restricted free
twists are still flat and give resolutions
there.

Apply this to $E=D\otimes_{\mathcal D}^{\mathbf L}Q_t$.
On $\mathcal Y_\eta$ it is zero over
the opens of Theorem~\ref{th:horizontalopens},
which contain the entire inverse image
of $Y$ there. On the complement of
that inverse image the right factor is
acyclic, so the tensor is zero there
too. Thus $j_\eta^*E$ is locally null
in cohomology. Each nonzero homogeneous
parameter polynomial acts invertibly on
$E$ with its shift, since it acts centrally
and can be applied on $Q_t$. Now
\eqref{eq:parameterlocal} proves $E=0$
modulo local nullity and gives
\eqref{eq:allcompactcuts}.

The finite \v{C}ech calculation of
Section~\ref{sec:measuretwists} preserves
this isomorphism on derived sections.
Since every comparison used the actual arrow
$\alpha$, naturality follows by
applying the tensor functors, including
compatibility with the transitions from
$A_t$ to $A_{t'}$ for $t\le t'$, whose
composites to $N^+$ agree.
\end{proof}

For instance take a coherent compact
$U'$ on $P$, twist by any line, pull
it to $\mathcal Y$ and induce the
corresponding right module over the
word factor. Allow a right auxiliary
factor locally a summand of finite free
modules. The derived tensor in
\eqref{eq:allcompactcuts} computes the
scalar derived restriction followed by
this auxiliary operation. Indeed pull
back a resolution of $U'$ by sums of
negative twists, along the flat map to
$P$. The word algebra is flat near the
support by Section~\ref{sec:wordalgebra}.
Off the support the resolution splits
locally as a resolution of zero. Thus after
inducing the right module we have a
resolution there as well, by free right
twists up to local summands. Tensoring
gives the assertion.

In particular if a right endomorphism on
a supported test is specified only on
that support, its induced action is
intertwined by~\eqref{eq:allcompactcuts}.
Taking any finite list of such arrows,
one obtains the same cohomology diagrams
and hence the same kernel, image and
cokernel lengths whenever defined. The
choice of $t$ within the given interval
is unrestricted by the list.

\section{Auxiliary solutions and relative sections}\label{sec:auxsolution}

\sectionopening{In this section, we identify the sheaf attached to an
auxiliary matrix solution and compute its relative cohomology with the
compact coefficients of Proposition~\ref{prop:orderedgraph}.}

Write $\mathcal B_X=\varpi^*\mathcal B$
on the ordered graph stage, allowing
the same enlargement of the word algebra
as in Section~\ref{sec:chartsubs}. Let
$\mathcal R$ denote the right auxiliary
algebra there, so
$\mathcal D=\mathcal B_X\boxtimes\mathcal R$.
Besides~\eqref{eq:auxtail} we assume that $N_*$ has a left $\mathcal
R$-action commuting with its first left action. The two actions of the scalar
coordinates on $\mathbf P^5$ agree. The right modules in the tests are
modules over $\mathcal R$, so their matrices act on columns with entries in
$N_*$.

\subsection{The shifted equation system}\label{sub:generic143-1}

\sectionopening{In this subsection, we use the locally split resolution of
Lemma~\ref{lem:testresolution} to bound the twist needed for the matrix
solution to satisfy~\eqref{eq:auxtail}.}

Use an individual matrix test $\rho$ as
in Section~\ref{sec:signedtest}, now over
$\mathcal R$, of width $d_\rho$, degree
$c_\rho$ and shift $t_\rho$. For an
integer $l\ge0$ set
\[
           N_{\rho,l}=S_\rho(l)\otimes_{\mathcal R}N_* .
\]
In this definition the tensor is taken
on the auxiliary scheme. The idempotent
description in Section~\ref{sec:signedtest}
makes $S_\rho(l)$ locally projective on
the right over $\mathcal R$. Thus this
tensor computes the derived one without
requiring $N_*$ to be flat over $\mathcal R$.
This argument applies to the matrix tests
specified here.

We use the nonnegative
sections as the graded module and
assume~\eqref{eq:auxtail} for this
new module; a sufficient condition is
\begin{equation}\label{eq:auxsolutionhigh}
                              l+t_\rho\ge 5c_\rho .
\end{equation}
Indeed, tensor the locally split resolution~\eqref{eq:testresolution} with
$N_*$ and twist by $l+j$, where $j\ge0$. The first five terms ending at
$G_1(l+j)$ have nonnegative twists of $N_*$ by~\eqref{eq:auxsolutionhigh} and
hence have no higher cohomology. Dimension shifting identifies $H^i(\mathbf
P^5,N_{\rho,l}(j))$ for $i>0$ with a cohomology group in degree $i+5$ of the
remaining kernel.

This group vanishes on the cover by the six standard affine opens. Finiteness
of sections follows from the injection in
\begin{equation}\label{eq:auxsolutionkernel}
   0\longrightarrow N_{\rho,l}
     \longrightarrow N_*(l+t_\rho)^{d_\rho}
       \xrightarrow{(M_i-z_i^{c_\rho}1)_i}
                  N_*(l+t_\rho+c_\rho)^{6d_\rho}.
\end{equation}
This is exact at the first two positions
by the local idempotents of
Section~\ref{sec:signedtest}, hence so are
its sections in every
nonnegative degree, by left exactness.

For each $F_b$ the resulting sequence remains exact at the first two terms,
also after replacing $l$ by $l+j$ for every $j\ge0$. Indeed the
sections in~\eqref{eq:auxsolutionkernel}
give an initially exact sequence on the
high systems of~\eqref{eq:incopinput}.
Apply Proposition~\ref{prop:testprefix}
as in Section~\ref{sec:incoperation}.
To specify only short triples one can
insert the image of the last map as a
quotient of the middle term. The image
with its nonnegative sections also
satisfies~\eqref{eq:auxtail}, by the
short exact sequence starting at
$N_{\rho,l}$ and the long cohomology
sequence.

The inclusion of the image
in the last displayed term remains
injective by the same initial test.
Thus the high systems have the required
kernel and injection. These pass to
the Laurent realization by the marked
tests of Proposition~\ref{prop:multioperation}
and Theorem~\ref{th:Laurentrealization},
and then to the sheaves by localization.
The coefficient changes on copies are exact. Intersecting the kernels of the
matrix equations with the initial kernel gives the kernel on the solution
spaces by naturality. Taking germs of sections is left exact, proving the
assertion for $F_b$.

Use $N^+(N)$ to denote the construction
of Section~\ref{sec:generatedproduct}
on the nonnegative translates of $N$,
so $N^+(N_*)=N^+$. Localizing the initial
kernel just proved gives
\begin{equation}\label{eq:auxsolutionproduct}
       S_\rho(l)\otimes_{\mathcal R}N^+
                     \simeq N^+(N_{\rho,l})
\end{equation}
where we use pullbacks in the auxiliary
factor. Indeed the colimits giving those
localizations are exact and on a principal open
the solution operation is the image of
the indicated idempotent on copies of
the shifted module. All unknown and
equation terms are the actual translates
on the product by the grading in $j$.

The maps are linear for the first
auxiliary action before the operation,
and the displayed comparison commutes
with the word action by naturality of
the second substitution. It also respects
the scalar and right coefficient actions.
The tensor need not retain a left
$\mathcal R$-action. For instance take
$\mathcal R=\operatorname{Mat}_2(\OO)$,
$N_*=\OO^2$ on $\mathbf P^5$, with first
action by scalars. Use $c_\rho=t_\rho=l=0$
and the width-one matrices $M_i=e_{11}$
for all $i$. The solution $\OO$
admits no unital $\mathcal R$-action
over $\OO$, since on a fibre this would
give a unital map from a simple matrix
algebra to the ground field.

\subsection{Relative cohomology with compact coefficients}\label{sub:generic143-2}

\sectionopening{In this subsection, we prove that the augmentation at
auxiliary degree zero gives the relative direct image in
Proposition~\ref{prop:auxrelative}.}

Write $q:\mathcal Y\to X$ for the
projection and $\mathcal N(N)$ for the
ordered sheaf of Section~\ref{sec:orderedgraph}
on the divided kernel at the given
auxiliary module.

\begin{prop}\label{prop:auxrelative}
For every coherent compact coefficient $U'$ on $P$ and every module $N$ of
Section~\ref{sec:generatedproduct} satisfying~\eqref{eq:auxtail}, there is a
natural isomorphism
\begin{equation}\label{eq:auxrelative}
 \varpi^*U'\otimes^{\mathbf L}\mathcal N(N)
       \xrightarrow{\ \sim\ }
 Rq_*\big(q^*\varpi^*U'\otimes^{\mathbf L}N^+(N)\big).
\end{equation}
The tensors in this formula are over the structure sheaves. Both complexes on
$X$ have cohomology sheaves only in degree zero. If the chosen compact order
annihilates $U'_B$, the isomorphism
intertwines the actions induced by compact letters defined on
that order, as in Proposition~\ref{prop:orderedgraph}.
\end{prop}

\begin{proof}
Use the full graded systems on the base associated with the modules $N(j)$ for $j\ge0$.
The augmentation is the natural map
of the slice at zero into the complex
of auxiliary localizations. Resolving
$U'$ by negative twists, the terms of
that resolution commute with these
localizations and with the finite
relative \v{C}ech complex on the auxiliary
coordinates. Thus on the right we may
use the noninitial terms of the filtered
limit of the power complexes from
Section~\ref{sec:generatedproduct},
taking first the indicated scalar derived
tensor on each slice. The same description
includes the augmentation if we keep the
initial term.

In each
fixed degree of the total complex there
are finitely many resolution positions
since the auxiliary direction is bounded.
All assertions can first be made over
an affine in the base, where taking the
colimit of multiplications on each
nonempty subset is exactly homogeneous
localization on its intersection.

Proposition~\ref{prop:orderedgraph} identifies each scalar derived tensor on
a slice with the ordered direct image of the corresponding compact tensor of
the kernel. Its cohomology sheaves vanish outside degree zero. For these
degree-zero sheaves the maps induced by the short exact sequences of
Section~\ref{sec:generatedproduct} are also surjective at the last term.
Indeed, before forming the kernels
they are short exact sequences of
$\mathcal W$'s.

On each open $D(s_i)$ the kernel $\mathcal M$ is naturally
isomorphic to a single block with the corresponding line twist. We therefore
obtain short exact sequences of the $\mathcal M$'s on these opens, with last
term flat along $Y$.
Tensoring with $U'_B$ preserves exactness
at every point of its support. Off
the support the tensors vanish. The
ordered balance, closed graph direct
image on the order and generic affine
direct image preserve these sequences.

Consequently the augmented complex of these degree-zero tensors is exact for
every positive power and remains exact in the filtered colimit. The auxiliary
complex is bounded, so its filtration gives~\eqref{eq:auxrelative}. The left
side is concentrated in degree zero by Proposition~\ref{prop:orderedgraph}.
For the coefficient category apply~\eqref{eq:lasttensor} to the individual
slices and use exactness and commutation with filtered colimits.

This is exactness of the localized complex of sheaves. It need not give
exactness on global sections of compact coefficients at a fixed twist.

The comparison is compatible with
multiplication by a compact letter on
a prescribed order. First, on the product, consider an intersection
of auxiliary principal opens. Over each
base affine the derived scalar tensor
there is the filtered colimit of the
derived slice tensors, since the fixed
scalar resolution commutes with that
localization. By~\eqref{eq:orderedderived}
all the slice tensors have only degree
zero, so this holds also on that
intersection. Its degree-zero tensor is
the filtered colimit of the actual compact
slice tensors. Thus the canonical map
from the derived balanced tensor for
the induced word test to its ordinary
tensor is already an isomorphism on
the product.

The underlying calculation
uses the scalar resolution by flatness
near the support. Naturality for every
right endomorphism follows instead by
resolving the left factor and taking the
augmentation. In the ordinary tensor
the action of the letter is given by
balancing on the order, precisely
\eqref{eq:secondevent} on each slice
by Proposition~\ref{prop:orderedgraph}.
All the auxiliary restrictions and
the augmentation commute with it by
Section~\ref{sec:dividedsheaf}. This
requires no action of compact letters on the unrestricted germs.
\end{proof}

Apply Proposition~\ref{prop:auxrelative} with $N=N_{\rho,l}$
in~\eqref{eq:auxrelative}. By~\eqref{eq:auxsolutionproduct} this gives the
comparison for an individual right solution,
valid for all further line twists from
$X$. The tests used for the new module
are its own augmented power tests, with
no matching of a new set of arithmetic
vertices.

\section{Right tests of finite objects on the ordered product}\label{sec:orderedtests}

\sectionopening{In this section, we use the cohomology of right module tests
to construct the vector charges of Proposition~\ref{prop:orderedcharge}.}

Let $\alpha=(\xi,U(g))$ be as in Section~\ref{sec:receiving}, where $U$ is
coherent on the closure of $\xi$, $g$ is an external line bundle and a
compatible choice of sheet at the source is given. We use the same notation
for a coherent module on a prescribed compact thickening with a specified
sheet on its support. Use the construction of
Section~\ref{sec:auxsolution} and put
\begin{equation}\label{eq:orderedtest}
 \begin{aligned}
      T_{\alpha,\rho,l}
         &=(\varpi^*U(g)\otimes\mathcal B_X)
                                  \boxtimes S_\rho(l),\\
      K_{\alpha,\rho,l}(E)
         &=R\Gamma\big(\mathcal Y,
              T_{\alpha,\rho,l}\otimes_{\mathcal D}^{\mathbf L} E\big).
 \end{aligned}
\end{equation}
Here $E$ is any finite object of the category of
Theorem~\ref{th:algslicing}, with algebra $\mathcal D$ on $\mathcal Y$.

The test is a right module. For each
event $A$, left multiplication by the
letter $E_{\eta,A}$ on the word factor on
the compact order is a right module
map by associativity. The letter is defined
on the actual support scheme by
Section~\ref{sec:wordalgebra}, with
compatible restrictions to smaller orders.
For events identified up to null sets
one uses the same letter by additivity
and vanishing for null colours in
Section~\ref{sec:wordalgebra}.

\subsection{Uniform estimates from free tests}\label{sub:generic144-1}

\sectionopening{In this subsection, we reduce the estimate for a matrix
solution to estimates for free modules by the retraction in
Lemma~\ref{lem:testresolution}.}

Let $K_{\alpha,m}^{\rm fr}(E)$ be the free test, with
$S_\rho(l)$ replaced by $\mathcal R(m)$.
Take a finite vector bundle resolution
$B^\bullet$ of $U(g)$ on $P$ by
successive surjections from sums of negative
twists. Near the support the regular local
dimension bound of Section~\ref{sec:twoeuler}
gives locally free syzygies after $d$
steps. Elsewhere the resolution of zero
splits locally by induction. This gives
the required finite resolution by truncating
at the locally free kernel. Its pullback
to $X$ resolves the pulled coefficient
since $\varpi$ is flat. Tensoring by
$\mathcal B_X$ still gives a resolution
by flatness near the support and local
splitting elsewhere.

By Lemma~\ref{lem:sizeX} (forgetting the
event operators for this bound only),
\begin{equation}\label{eq:orderedfreecost}
 \begin{aligned}
          |K_{\alpha,m}^{\rm fr}(E)|&\le D_{\alpha,m}\|E\|,\\
   D_{\alpha,m}&=\sum_i d\big(\varpi^* B^i\boxtimes\OO(m)\big).
 \end{aligned}
\end{equation}
Indeed the calculation is
by the finite scalar complex of those
bundles tensored with $E$, filtered by
its positions; so the groups
vanish outside a bounded range and
have finite length. To retain the letter
itself one can resolve instead on the
left and use the actual right endomorphism,
by the double replacement comparison
of Theorem~\ref{th:allcompactcuts}.

For $S_\rho(l)$ use the six-term
retraction of Lemma~\ref{lem:testresolution}.
Take its exterior product with the first
factor of~\eqref{eq:orderedtest}. All
maps used in this retraction are on the
auxiliary factor alone, hence respect
the right endomorphisms from the letters.
The retraction proves bounded finite-length
cohomology for~\eqref{eq:orderedtest} as
well. Use~\eqref{eq:rankchi} to set
\[
       Q_E(\alpha,\rho,l,A)=q_A(K_{\alpha,\rho,l}(E)),
       \qquad P_E(\alpha,m,A)=p_A(K_{\alpha,m}^{\rm fr}(E)).
\]

By subadditivity for the unsigned evaluation,
applied to the retraction and the successive
positions, and by~\eqref{eq:rankdisjoint},
\begin{equation}\label{eq:orderedtestcost}
 \begin{aligned}
     |Q_E(\alpha,\rho,l,A)|
        &\le d_\rho\sum_{j=1}^{6}6^j
                    P_E(\alpha,l+t_\rho-jc_\rho,A),\\
       \sum_i P_E(\alpha,m,A_i)&\le D_{\alpha,m}\|E\|
                 \qquad (A_i\text{ disjoint}).
 \end{aligned}
\end{equation}
No relation among the letter endomorphisms
on an arbitrary $E$ beyond those defining
the tests is required here.

\subsection{Relations and directions}\label{sub:generic144-2}

\sectionopening{In this subsection, we prove additivity in the coefficient
classes and use~\eqref{eq:orderedtestcost} to bound the variation of the
resulting vector charges.}

By \eqref{eq:rankchi}, $Q_E$ is
additive on triangles in $E$. A short exact sequence of coefficients with the
same sheet at a fixed anchor gives an equivariant triangle, since
the word algebra is flat along the support and the letters agree under
restriction, so that one obtains a short exact sequence of right modules.
For $a\le b$ in~\eqref{eq:rightmove}
the name $1$ at $a$ restricts at $b$ to
$m_P(a,b)$, so~\eqref{eq:wordshift}
identifies its letter at $m_P(a,b)A$
with the letter at $A$ for the name $1$
at $b$.

The renaming property of
Proposition~\ref{prop:colourcharge}
therefore gives the required move. We
extend the symbol action by
\[
        Q_E(\alpha\gamma,\rho,l,A)
                         =Q_E(\alpha,\rho,l,\gamma A).
\]
This respects all translates of the same
relations by associativity. Transferring
the common line twist $T$ between the
factors of a balanced tensor and using
$T=\sum_i U_i$ gives the other formula
of~\eqref{eq:chargemove} for $Q_E$.

The evaluation is defined
for every quasi-coherent
right module $S$ locally a summand of a
finite free right $\mathcal R$-module.
Choose a finite cover of $\mathbf P^5$
by principal affine opens with such
splittings. Extend the finite lists of
generators by multiplying by powers of the chart coordinates
as in~\eqref{eq:flatcover} to get
a surjection from a finite sum of free
right twists onto $S$; it splits on each of these
affines since $S$ is projective there, and its
kernel is again locally a summand of a
finite free module. Iterate using the
same cover, on which the twists are
trivial after refining initially by the
coordinate opens.

With $h$ opens the first $h$ terms suffice
for a derived retraction. As in
Lemma~\ref{lem:sizeX} lift $1_S$ locally
through the first surjection. On double
intersections the alternating differences
take values in its kernel. Lift these
through the next term and continue on
the higher intersections with the total
complex signs. At each step the
\v{C}ech differential squares to zero,
giving values in the next kernel, and
the lifts exist by the splittings.
There are no increasing $(h+1)$-tuples.
This gives a map from $S$ to the total
\v{C}ech resolution of the truncation,
with composite the identity under the
augmentation in the derived category.
Exterior product over $k$ with the
compact word term preserves this retraction
and commutes with its letters. Applying
the derived test and using the free
bounds therefore gives bounded finite-length
cohomology for each such $S$ (no
uniform estimate is needed;
for the matrix
tests we retain~\eqref{eq:orderedtestcost}).

For tests in the auxiliary factor we
also have additivity along short exact
sequences of locally finite projective
right modules, since these give short
sequences of the right modules on the
product. Write $[S]$ for the class in the
real group with these additive relations.
In particular for fixed $l$ the assignment
$[S_\rho]\mapsto Q_E(\alpha,\rho,l,A)$
extends linearly on their span. It is
the class before the common twist $l$
that we use for this notation.

Let $V$ be a real Euclidean space with
orthonormal basis $v_1,\ldots,v_m$.
Suppose a linear map $\vartheta$ into
this group has for each $|v|\le1$ a
representative
\begin{equation}\label{eq:directionrepresentative}
       \vartheta(v)=\sum_\rho a_{v,\rho}[S_\rho],
       \qquad \sum_\rho |a_{v,\rho}|d_\rho\le\Omega_R,
       \qquad (t_\rho,c_\rho)\in\mathcal T_R
\end{equation}
with finite support and a fixed finite
set $\mathcal T_R$ of pairs. Tests defined
on an idempotent summand of the free
module extend by zero on the
complement, using the shifted splitting
throughout; the identities for the
matrices and their image sheaf
persist. Define
\begin{equation}\label{eq:orderedcharge}
     \langle S_E(\alpha,A),v_h\rangle
         =\sum_\rho a_{v_h,\rho}\,Q_E(\alpha,\rho,l,A)
                              \qquad(1\le h\le m).
\end{equation}

\begin{prop}\label{prop:orderedcharge}
These vector charges satisfy the first two
conditions of Proposition~\ref{prop:pairingcriterion}
on the finite category, with
\begin{equation}\label{eq:orderedchargecost}
       b_\alpha=\frac{\Omega_R}{A_*\cos\phi}
             \sum_{(t',c')\in\mathcal T_R}\sum_{j=1}^6
                              6^j D_{\alpha,l+t'-jc'} .
\end{equation}
Here the angle constants are for the
second choice; $b_\alpha$ is bounded uniformly whenever the right side is,
independently of $\dim V$.
\end{prop}
\begin{proof}
The preceding additivity and translation
checks apply after linear combination.

Finite additivity and vanishing on null sets hold since we work with
the Boolean algebra modulo null sets.
For a disjoint list $A_i$, choose a unit
norming direction for each $S_E(\alpha,A_i)$,
using zero if the vector vanishes. By
linearity of $\vartheta$ and of the
evaluation on classes the scalar pairing
can use the representative of that direction
in~\eqref{eq:directionrepresentative}.
Apply the first inequality in~\eqref{eq:orderedtestcost}. For each fixed pair
$(t',c')$ and each $j$, the sum of the widths weighted by the absolute values
of the coefficients at that event is $\le\Omega_R$, and the free test at
$l+t'-jc'$ is the same for every event.
Sum over the events by the
second line of~\eqref{eq:orderedtestcost}.
Finally
\[
                  (A_*\cos\phi)\|E\|\le m(E)
\]
by~\eqref{eq:anglemassformula} and
\eqref{eq:algmass}, which gives the
bound on total variation.
\end{proof}

The linear relation between the auxiliary
classes is used on arbitrary finite $E$;
a numerical identity for one
datum would not justify the
change of representative.

\section{The exact charge at the retained positive object}\label{sec:retainedcharge}\label{sub:generic145-1}

\sectionopening{In this section, we use Theorem~\ref{th:allcompactcuts} and
Proposition~\ref{prop:auxrelative} to compute the alternating evaluation on
$A_t$ throughout the allowed interval.}

Use $\lambda$, the disjoint list of events
$C_i$, and the first combinations $w_i$
in~\eqref{eq:incopweight}, the same for all
auxiliary shifts.
Assume the numerical operations have their
stated normalizations, with no further
length multiplier, and allow arbitrary
probability means over a fixed finite
list of tuples with these data.
Put $r_L=d+5$ and let $Z_j$, $0\le j\le r_L$,
denote the first numerical coefficients in
that equation (unrelated to the homogeneous
graph coordinates).

\begin{theorem}\label{th:retainedcharge}
Let $\alpha=(\xi,U(g))$ have the preferred
names~\eqref{eq:preferredsheet}. For every
$1/40\le t\le3$ and every $\rho,l$ as in
Section~\ref{sec:auxsolution} one has
\begin{equation}\label{eq:retainedcharge}
 \begin{aligned}
 Q_{A_t}(\alpha,\rho,l,A)
     ={}&\lambda\mu(A)\sum_{j=0}^{r_L}
         Z_j\, b(\mathcal J_-U,g+jH)\,\dim (N_{\rho,l})_j\\
       &+\lambda\sum_{\gamma\in\Gamma}
            I_\alpha(\gamma)\sum_i
              e_{N_{\rho,l}}(w_i)\,\mu(C_i\cap\gamma A).
 \end{aligned}
\end{equation}
Here $I=I^{\mathcal J}$, $\mathcal J=\mathcal J_+\mathcal J_-$,
and the event actions on these cohomology
groups are Boolean. For general named
supports sum the component
formulas.
\end{theorem}

\begin{proof}
By Theorem~\ref{th:allcompactcuts} the
entire complex of~\eqref{eq:orderedtest}
with its event operators may be computed
on $N^+$. Use~\eqref{eq:auxsolutionproduct} and then apply
Proposition~\ref{prop:auxrelative} in the form~\eqref{eq:auxrelative}. The
result is the compact test on $\mathcal N(N_{\rho,l})$ over $X$: use the pulled scalar
resolution for $U(g)$ and balance the
free right word factors, using local
projectivity of the auxiliary solution.
This gives the scalar resolution tensored
with the auxiliary solution on $N^+$.

The local letter acts by left multiplication
on the word entry of the test, so after
balancing it acts on the compact tensor
in the orientation
\[
                b\,m\longmapsto E_{\eta,A}\,b\,m .
\]
There is no assertion here that the
letter can be taken through an arbitrary
choice of scalar resolution as an
endomorphism of its free terms. Its
action on the actual tensor is given by
the comparison of
Section~\ref{sec:auxsolution}.

Apply~\eqref{eq:orderedderived}. Direct
image by the graph on the compact order
and by the affine generic localization
computes the same cohomology. The
ordered balance~\eqref{eq:orderedbalance}
then gives on $B$ exactly the cohomology
of
\[
                  \mathcal M_0(N_{\rho,l})(g)\otimes U_B
\]
with the indicated compact action, one copy for each tuple with its mean
weight. The action of the event is
postcomposition by the old projector
on the kernel terms by
\eqref{eq:secondevent} and the comparison
in Section~\ref{sec:dividedsheaf}, compatibly on all scalar
localizations; this is the asserted
Boolean action.

The sheaf of each
projected graded kernel used at the end
of Section~\ref{sec:dualdenominators}
is indeed the image just specified.
By the second line of
\eqref{eq:dividedmodules} the whole graded
system consists of sections of the
displayed sheaf with the twists, and its
localizations recover that sheaf. The
projection maps on its components are
the actions of the corresponding
projectors on those very section kernels,
by~\eqref{eq:secondevent}, and taking
images commutes with localization.

Hence before the final division the
datum for an individual tuple on this
image is
\[
               M_\tau=E_\tau(U,A,N_{\rho,l}),
          \qquad \mathcal H\!om_B(D_{e,0},M_\tau)(g),
\]
where the tuple subscript denotes the
arc it determines. Equations
\eqref{eq:dualbound}--\eqref{eq:dualhigh}
give the bound on length divided by $r'$ and a common threshold for vanishing
of higher cohomology, including the finitely many shifts $-(2j+1)A_f$ for
$0\le j\le c_B$. The complex indexed by nonempty coordinate subsets in
Section~\ref{sec:dualdenominators} thus
computes in each degree the image of the cohomology of these terms under the
division functor. The differentials are the measured morphisms on the kernels in the indicated high twists.
The comparison~\eqref{eq:lasttensor} identifies
the same cohomology maps before taking the
null quotient and retains their ranks after
it, since the cohomology objects of this finite
calculation are finite projectives; so the
calculation applies also in the category of
Theorem~\ref{th:allcompactcuts}.

The alternating charge on a Boolean
family is the Euler length on the
projection image by
Proposition~\ref{prop:colourcharge}.
Theorem~\ref{th:dualweight} and the
mean of Section~\ref{sec:orderedmean}
give
\[
               Q_{A_t}(\alpha,\rho,l,A)
                       =w(\mathcal J_- U,A,g,N_{\rho,l}).
\]
All coefficient data and the finite
tuple list are fixed for this limit.
The two divisions are distinct: the first
gives the operation involving
$\mathcal J_+$ at the mark in
\eqref{eq:incopweight}, the second uses
the dual and gives $\mathcal J_-$;
both use the rank $p^{ed}$ at their
respective Frobenius indices, including
the parameter directions.

Expand~\eqref{eq:incopweight}. Since
the bundle operations commute with
derived restriction to the mark, the
marked coefficient with translation
$\epsilon(\xi)$ is exactly the group
ring element of~\eqref{eq:rowfunctional}
for $\mathcal J$, proving
\eqref{eq:retainedcharge}. The component
assertion follows from the filtration of
Section~\ref{sec:namedgluing} and the
additivity in Section~\ref{sec:dualfibreeuler}.
\end{proof}

\proofstep{The two required auxiliary identities}
We separate the cancellation of the
dimension term from the prescribed pairings in
Theorem~\ref{th:retainedcharge}.

For a column $f$ use the direction function
$u$ of Proposition~\ref{prop:pairingcriterion},
using \emph{all} coefficients of $a_*$ simultaneously.
Take a finite partition $\{C_i\}$ with $u|_{C_i}\equiv u_i$
(a zero value may be omitted if
its test is zero). Suppose for each basis
vector $v_h$ of that proposition we have
representatives of~\eqref{eq:directionrepresentative}
whose individual solutions satisfy
\eqref{eq:auxtail} after the common shift
$l$. Suppose further that
\begin{equation}\label{eq:twonumerical}
 \begin{aligned}
          \sum_\rho a_{v_h,\rho}\dim (N_{\rho,l})_j
                        &=0 &&(0\le j\le r_L),\\
          \lambda\sum_\rho a_{v_h,\rho}e_{N_{\rho,l}}(w_i)
                        &=\langle v_h,u_i\rangle &&(\text{all }i).
 \end{aligned}
\end{equation}

\begin{cor}\label{cor:chargereading}
Under these hypotheses every $A_t$ in
the interval of Theorem~\ref{th:retainedcharge}
satisfies~\eqref{eq:chargeentry} with the
same charges~\eqref{eq:orderedcharge} and
bounds~\eqref{eq:orderedchargecost}.
\end{cor}
\begin{proof}
Take the indicated basis combination of
\eqref{eq:retainedcharge}. The first line
of~\eqref{eq:twonumerical} kills the
unmarked sum degree by degree, and by the second line the
remaining coordinate is
\[
     \sum_\gamma I_\alpha(\gamma)
         \sum_i\langle v_h,u_i\rangle
                              \mu(C_i\cap\gamma A)
       =\left\langle v_h,\sum_\gamma I_\alpha(\gamma)
                           \int_{\gamma A}u\,d\mu\right\rangle .
\]
Use all coordinates
and apply Proposition~\ref{prop:orderedcharge}.
\end{proof}

Thus the common angle need not be chosen anew for
any charge. We prove
\eqref{eq:twonumerical} in Section~\ref{sec:auxidentities}.

\paperpart{The auxiliary curve and the matching of diagrams}\label{part:generic23}

\section{A triangular system of formal branches}\label{sec:triangularbranches}

\sectionopening{In this section, we construct formal solutions whose
translation symmetries give the finite systems used in
Section~\ref{sec:triangulartrunc}.}

For~\eqref{eq:directionrepresentative} and~\eqref{eq:twonumerical} we follow
the construction of \emph{constantterm} \cite{CT}. We glue formal expansions on a
surface, take a thickening of a curve on it and construct morphisms from the
reduced curve to a Hermitian curve. We need explicit equations because the
number of translations affecting each branch in the finite systems must be
bounded independently of the dimension of the space of directions.

In this construction let $k=\overline{\mathbf F}_p$
as before and use the local notation
\begin{equation}\label{eq:triangularconstants}
      q=p^3,\qquad L=q^2,\qquad d_H=q+1,
      \qquad P(X)=X-X^L .
\end{equation}
Thus $q\ge8$; $q$
is independent of the residue field
size in Problem~\ref{prob} and of the
Frobenius indices of the
two Euler operations. Fix a requested
dimension $n\ge1$, put $m=3^n$, and
define
\[
    \epsilon_0=\begin{cases}1&p\ne2,\\2&p=2,\end{cases}
                    \qquad h=\epsilon_0 m+1 .
\]
Let $J_b$ be the $b\times b$ matrix sending each standard basis vector to the
next and the last to zero. Take the commuting
matrices over the prime field
\[
      A_0=(1+J_h)^{-1},\qquad
      A=A_0\oplus 1_3,\qquad C=(-A_0^2)\oplus J_3.
\]
The first $h$ coordinates form the
principal block, the last three the
additional block; $v^{[r]}$ denotes the entrywise power.

\subsection{The centre and the sides}\label{sub:generic146-1}

\sectionopening{In this subsection, we solve~\eqref{eq:triangularbranches} in
two power series rings and compare the solutions at their common point.}

Put $B=P(X)$, and take two columns $F_e$
of length $h+3$ with equations
\begin{equation}\label{eq:triangularbranches}
  F_e=A F_{1-e}^{[q]}
         - B^p T^e C(TF_1^{[q]}-F_0^{[q]})
                                      \qquad (e=0,1).
\end{equation}
The index set $G$ consists of pairs of
constant columns $g=(g_0,g_1)$ with
\[
         g_e=A g_{1-e}^{[q]},\qquad
       (g_0)_1\ne0,\qquad (g_0)_{h+1}=1 .
\]
It is finite and nonempty: 
$g_0=A^2 g_0^{[L]}$ is triangular
with diagonal one; choose the first entry of each block
in $\mathbf F_L$ as required, each remaining entry by
$x-x^L=b$, and then $g_1$ is forced.

At the centre, in $k[T][[X]]$, for
each $g$ there is a unique solution with
residue $g$ at $X=0$: iterate the right side starting from $g$; if two
successive iterates agree modulo $X^i$, $i>0$, the next two agree modulo
$X^{qi}$, which gives existence by completeness and uniqueness. The coefficient
of $X^i$ in each entry has $T$-degree $\le i$, since the $q$-power preserves this inequality. In each remaining term the
increase in $T$-degree is $\le2$, while the factor $B^p$ increases the
$X$-order by $p\ge2$.

Take one side for each of the $d_H$ distinct $z$ with $z^{d_H}=1$, so
$z^q=z^{-1}$, with $X=U$, $T=z+Y$ in
$k[U][[Y]]$. Put
\[
          V=U^p,\qquad b=C(zg_1^{[q]}-g_0^{[q]}).
\]
The solution at $Y=0$ we use is
\begin{equation}\label{eq:triangularside}
                 F_e^0=g_e+z^e b(z^{-2}V^q-V).
\end{equation}
Indeed, commutation of the matrices
and the constant equations give
$A b^{[q]}=-z^{-1}b$, and the corrections
cancel in $z(F_1^0)^{[q]}-(F_0^0)^{[q]}$.
The first term of~\eqref{eq:triangularbranches}
evaluates to
\[
                 g_e+z^e b(z^{-2}V^q-V^L)
\]
and the second subtracts $z^e b(V-V^L)$, proving~\eqref{eq:triangularside}.

Iteration again gives a unique solution
on the side with this initial value,
whose $U$-degree at $Y^j$, $j>0$, is $\le L(qj-1)$. Indeed
the first iterate minus the initial
value has positive-degree coefficients
of $U$-degree $\le2pL\le L(q-1)$,
by the degrees of $P(U)^p$ and
$(F_e^0)^{[q]}$. For a difference with
zero constant term satisfying the bound,
the contribution from $Y^j$ after the
$q$-power and the possible extra
$P(U)^p$ has degree at most
\[
                    qL(qj-1)+pL\le L(q^2j-1)
\]
and occurs at $Y$-exponents $\ge qj$;
induct on successive
differences. At the common point the
centre and side expressions coincide in $k[[U,Y]]$: they solve
the same equations with residue $g$, and such a solution is unique by
the same order argument in $(U,Y)$.

\subsection{Permutations induced by translations}\label{sub:generic146-2}

\sectionopening{In this subsection, we prove that translations by $\mathbf
F_L$ permute the solutions with initial values~\eqref{eq:triangularside},
giving Lemma~\ref{lem:branchaction}.}

\begin{lemma}\label{lem:branchaction}
For every $z^{d_H}=1$, translations $U\mapsto U+c$, $c\in\mathbf F_L$, act on
the side solutions of~\eqref{eq:triangularbranches} by permutations
$\pi_{z,c}$ of $G$. At each $g$ there are at most $d_H L$ possible images as
$z,c$ vary, independently of $n$.
\end{lemma}
\begin{proof}
Translation preserves the equations since $P(U+c)=P(U)$.
At the node the translated residue
satisfies the constant equations. The
first additional entry of each column
is $\equiv1$ by its equations
and uniqueness. The first principal pair
cannot vanish at the node: otherwise
the translated equations on that pair,
which involve only the pair and have the solution zero,
would force both series to vanish. The injection
$k[U][[Y]]\hookrightarrow k[[U,Y]]$
and inverse translation then contradict
the original nonzero residue.

Thus the new residue lies in $G$, and
by uniqueness at the node and the same injection the translated
series is the side solution for it. This defines
$\pi_{z,c}\colon G\to G$, and composing translations gives
\[
         \pi_{z,c+c'}=\pi_{z,c}\pi_{z,c'},\qquad
                       \pi_{z,0}=1 .
\]
In particular $\pi_{z,-c}=\pi_{z,c}^{-1}$. Since there are
$d_H$ choices of $z$ and $L$ of $c$, $|\{\pi_{z,c}g\}_{z,c}|\le d_HL$ for each
$g\in G$. The estimate does not bound $|G|$.
\end{proof}

\subsection{A filtered algebra}\label{sub:generic146-3}

\sectionopening{In this subsection, we impose the compatibility conditions of
Lemma~\ref{lem:branchaction} on series of bounded degree and define their
finite truncations.}

For $j\ge0$ let $D^0_j$ consist of lists
with a centre for each $g$ and a side
for each $g,z$,
\[
 \begin{aligned}
         A_g&=\sum_{i\ge0} X^i a_{g,i}(T),&
                              \deg a_{g,i}&\le i,\\
         B_{g,z}&=\sum_{l\ge0}Y^l b_{g,z,l}(U),&
                        \deg b_{g,z,l}&\le L(j+ql).
 \end{aligned}
\]
Require the equalities
\begin{equation}\label{eq:triangularlists}
  A_g(U,z+Y)=B_{g,z}(Y,U),\qquad
       B_{\pi_{z,c}g,z}(Y,U)=B_{g,z}(Y,U+c)
                                      \quad(c\in\mathbf F_L).
\end{equation}
The first equality holds in $k[[U,Y]]$ at the common point, and the second
holds in $k[U][[Y]]$.

Put $D^0_j=0$ for $j<0$.
Since $D^0_j\subseteq D^0_{j+1}$ and $D^0_iD^0_j\subseteq D^0_{i+j}$, we get the
filtered algebra
\[
                 S=\bigcup_{j\ge0}D^0_j .
\]
At precision $M\ge1$ retain only $i<d_H M$ and $l<M$. Impose the first
equality modulo $(U^{d_H M},Y^M)$ and the second modulo $Y^M$: a
finite linear system with the same coefficient degree bounds, on which products are
well defined and filtration degrees add as upper
bounds.

In this notation
\[
                 B=P(X),\qquad a=BT,\qquad W=a^{d_H}-B^{d_H}
\]
define elements of $D^0_1$ identical at
each $g$, using the given substitutions
on the sides: $B$ and $a$ have
the required degrees and are invariant
under side translations. For $W$ use
the factor $Y$ in $(z+Y)^{d_H}-1$, so
the degree $Ld_H$ is permitted for
every nonzero side coefficient. By the bounds and permutation
identities above, the
coordinates of the solutions of
\eqref{eq:triangularbranches} lie in $S$, with zero-degree side
coefficient of degree $\le pq\le L$.

\section{Exactness of the finite truncations}\label{sec:triangulartrunc}

\sectionopening{In this section, we prove that a linear increase in precision
with a fixed additive constant suffices to recover the filtered pieces of
Section~\ref{sec:triangularbranches}.}

For several indices, the additional precision
depends on a fixed finite separating
family.

\subsection{One index}\label{sub:generic147-1}

\sectionopening{In this subsection, we identify the solutions
of~\eqref{eq:triangularlists} for a single index with polynomials in $a$ and
$B$ of bounded filtration degree.}

Take just one index in
\eqref{eq:triangularlists} with each
permutation the identity. Give $a,B,W$
weight one and use the filtration by
polynomials of weight $\le j$ in these
three elements, inside $k[a,B]$ (expressions are not unique, as $W=a^{d_H}-B^{d_H}$).
The map $k[a,B]\to k[T][[X]]$ is injective: in
$\sum_i B^i h_i(T)$ with $\deg h_i\le i$,
the first nonzero $h_i$ is the first
nonzero coefficient in $X$. Thus $a,B$
are algebraically independent.

\begin{lemma}\label{lem:oneindex}
For $M>j\ge0$, truncation identifies the elements of $k[a,B]$ of weight at
most $j$ with the truncated solutions for a single index. The full solutions
of weight at most $j$ give the same space. The weight bound is necessary
since $W^M$ has zero truncation. If
each of the centre coefficients
through degree $d_H j$ is divisible by
$T^u$ for some $u\ge0$, the corresponding
polynomial is divisible by $a^u$.
\end{lemma}
\begin{proof}
Any such polynomial gives an allowed
list by Section~\ref{sec:triangularbranches}, of total degree
$\le d_H j$ in $a,B$; injectivity at
this precision follows from the initial coefficient
calculation.

To prove surjectivity, remove the centre
terms in increasing order. Suppose the
lower terms below $i<d_H M$ vanish.
The node equations imply divisibility
of each retained side coefficient by
$U^i$. By invariance it is divisible
also by $(U-c)^i$ for every $c\in\mathbf F_L$,
hence by $P(U)^i$ (distinct roots), so the coefficient at $Y^l$
vanishes if $i>j+ql$. Let $v\ge0$ be
least such that $i\le j+qv$. The current
centre coefficient at $X^i$ is divisible
by $(T-z)^{\min(v,M)}$ for each $z$, by
taking the coefficient of $U^i$ at the
node; hence by
$(T^{d_H}-1)^{\min(v,M)}$.
If $v\ge M$ it is zero since
$i<d_H M$. Otherwise a nonzero term
requires
\[
                     d_H v\le i\le j+qv ,
                     \qquad v\le j,\qquad i\le d_H j .
\]
Write the coefficient as
$T^u(T^{d_H}-1)^v g(T)$, using $u=0$
in the unrestricted case (the prescribed $u$ is kept since the two factors are coprime), and subtract
\[
                    a^u W^v B^{i-u-d_Hv}g(a/B).
\]
It is polynomial since $\deg g\le i-u-d_Hv$,
has weight $\le i-qv\le j$,
has first centre term the one
being removed, and preserves the
divisibility through degree $d_Hj$.

Once the retained centre coefficients
are zero, the sides are divisible by
$P(U)^{d_H M}$ by the same argument.
All vanish by $d_H M>j+q(M-1)$.
The polynomial recovered from an exact
list is independent of $M>j$ by injectivity
at the smaller precision; taking all
$M$ recovers the exact list.
\end{proof}

\subsection{A finite separation identity}\label{sub:generic147-2}

\sectionopening{In this subsection, we construct a finite family separating
the branches and use~\eqref{eq:triangularreconstruct} to prove projectivity
over $k[a,B]$.}

Return to the full index set $G$; $S$ is a $k[a,B]$-algebra via the
constant lists. We claim
there are finitely many lists
$u_\lambda,v_\lambda\in D^0_{c_0}$ for
a common $c_0\ge1$ satisfying
\begin{equation}\label{eq:triangularsep}
        \sum_\lambda u_\lambda(g)v_\lambda(g')
                         =\mathbf 1_{g=g'}
\end{equation}
in each centre and on each side, using
the same side $z$ on both arguments.

Indeed, in $S\otimes_{k[a,B]} S$ take
the differences of the two copies of
all the solution coordinates in
\eqref{eq:triangularbranches}, and
write them as a column $w$. Since
$B^pT^i=a^i B^{p-i}$ for $0\le i\le2$,
all coefficients of the equations belong
to the base algebra, also for $p=2$. By subtraction each
difference is a linear combination of
$q$-th powers of the differences, so
$w=M'w$ with entries of $M'$ in the
ideal of the differences.

The determinant
$\det(1-M')$ annihilates the column by
the adjugate identity and is one modulo
that ideal.
Evaluate the two factors at $g,g'$
in one series domain: for $g=g'$
all differences vanish, and for $g\ne g'$ one has nonzero residue
at the node, so the determinant
has the values required in
\eqref{eq:triangularsep}. Express it
as a finite sum of simple tensors and
bound the weights of both factors.

For $f\in D^0_j$ the sums
\[
              \Lambda_\lambda(f)=
                          \sum_{g\in G} f(g)u_\lambda(g)
\]
are one-index lists of weight $\le
j+c_0$ (the side moves permute the summands), hence lie in $k[a,B]$, and
\begin{equation}\label{eq:triangularreconstruct}
                   f=\sum_\lambda\Lambda_\lambda(f)v_\lambda .
\end{equation}
The maps $f\mapsto\Lambda_\lambda(f)$
are $k[a,B]$-linear, so $S$
is a finite projective $k[a,B]$-module, of rank $|G|$. To check the rank extend to
$K=k(T)((X))$ by the injection of
Lemma~\ref{lem:oneindex}. The map of
$S\otimes_{k[a,B]}K$ into $K^G$ given
by the centre values is onto by
\eqref{eq:triangularsep}. It is injective
by~\eqref{eq:triangularreconstruct}, since
the extended scalar coordinates in that
identity are calculated from those values.

We also obtain a divisibility criterion. If every centre coefficient of $f\in
D^0_j$ through degree $d_H(j+c_0)$ is divisible by $T^u$, then $f\in a^uS$:
the same holds for the coefficients of
$\Lambda_\lambda(f)$, so apply Lemma~\ref{lem:oneindex} and
\eqref{eq:triangularreconstruct}.

\subsection{The extra precision}\label{sub:generic147-3}

\sectionopening{In this subsection, we use Frobenius powers to recover the
original filtration degree in the surjectivity assertion of
Proposition~\ref{prop:triangulartrunc}.}

\begin{prop}\label{prop:triangulartrunc}
Truncation of $D^0_j$ for $j\ge0$ is
injective at $M>j+c_0$ and is onto the
finite system of~\eqref{eq:triangularlists}
at $M>j+3c_0$, hence an
isomorphism for $M>j+3c_0$.
\end{prop}
\begin{proof}
For injectivity truncate the one-index
coefficients in~\eqref{eq:triangularreconstruct}
and use Lemma~\ref{lem:oneindex}. Conversely
given a truncated solution $f_M$, compute
the same sums against the truncated
$u_\lambda$. The one-index result gives
exact polynomial lifts at weight $j+c_0$, and
\eqref{eq:triangularreconstruct} with
these lifts gives, by
\eqref{eq:triangularsep}, an exact
solution $f$ of weight $\le j+2c_0$
with prescribed truncation.

To recover weight $j$, take a $p$-power $R_0>2c_0L$.
Raising $f_M$ to this power gives a
well-defined truncated solution of
weight $R_0j$ at precision $R_0 M$,
since Frobenius multiplies the exponents
of both discarded ideals and all degree bounds by $R_0$.
The construction above gives a lift
of weight $\le R_0j+2c_0$; $f^{R_0}$ is also a
lift, of weight $\le R_0(j+2c_0)$.
Since $R_0M>R_0(j+2c_0)+c_0$, injectivity
at the latter weight identifies them.
Thus the side coefficient of $f$ at $Y^l$
has degree at most
\[
          L(j+ql)+2c_0 L/R_0<L(j+ql)+1
\]
by considering exponent $R_0l$ in the
power; by integrality $f\in D^0_j$.
\end{proof}

\subsection{Two consequences}\label{sub:generic147-4}

\sectionopening{In this subsection, we deduce finiteness of the graded
algebra and the cancellation identity~\eqref{eq:triangularcancel} needed for
the quotient by $a$.}

For a filtration $D$ use $[D]=\bigoplus_{j\ge0}D_j t^j$,
with $t$ a degree variable. By Lemma~\ref{lem:oneindex} the one-index
graded algebra is generated by $t,at,Bt,Wt$, finite
over $k[t,at,Wt]$ by
\[
                    (Bt)^{d_H}=(at)^{d_H}-(Wt)t^{d_H-1}.
\]
The map with coordinates $\Lambda_\lambda$
embeds $[D^0]$ into a finite sum of shifts
of this one-index algebra, by
\eqref{eq:triangularreconstruct} and the
bound for these coordinates; as
$k[t,at,Wt]$ is noetherian, $[D^0]$
is finite over it.

Also $a$ acts injectively on $S$ since
it is nonzero in every series domain, and
\begin{equation}\label{eq:triangularcancel}
                aS\cap D^0_{j+1}=a D^0_j
                                    \qquad(j\ge-1).
\end{equation}
Indeed if $af\in D^0_{j+1}$ for $j\ge0$,
the coefficient on each side at index $l$
is
\[
                   P(U)\big(zb_{g,z,l}+b_{g,z,l-1}\big)
\]
with preceding coefficient zero for
$l=0$. Divide out $P(U)$ of degree $L$
and induct on $l$, using $z\ne0$, to get the weight $j$ bound. For
$j=-1$: $D^0_0$ is a finite-dimensional
algebra by Proposition~\ref{prop:triangulartrunc}, so
in each series domain its image consists
of constants ($k=\bar k$), and a multiple of $a$
in it vanishes at every centre
origin and every node, hence is
zero, proving~\eqref{eq:triangularcancel}.

\section{Cutting the filtered algebra}\label{sec:filteredcut}

\sectionopening{In this section, we construct a retraction of Frobenius with
a filtration bound independent of the number of branches, which will give the
cohomology estimate of Proposition~\ref{prop:cutregular}.}

Keep the notation of Section~\ref{sec:triangularbranches}. Here we treat
$S/aS$; Section~\ref{sec:cutthickening} treats higher powers of $a$.

\subsection{Saturation on the cut}\label{sub:generic148-1}

\sectionopening{In this subsection, we use~\eqref{eq:triangularcancel} to
identify the graded quotient and determine the degrees in which saturation
leaves it unchanged.}

Put
\[
          O^\circ=S/aS,\qquad
          C_j=\operatorname{im}(D^0_j\to O^\circ).
\]
Since $S$ is finite projective of rank
$|G|$ over $k[a,B]$, the quotient is
finite free of rank $|G|$ over the
principal ideal domain $k[B]$. The joint centre evaluations
at $T=0$ embed it into $\prod_{g\in G}k[[X]]$:
a representative evaluating to
zero has every centre coefficient
divisible by $T$, hence lies in $aS$
by Section~\ref{sec:triangulartrunc}.
Thus $O^\circ$ is reduced and each
nonzero polynomial in $W=-B^{d_H}$
acts injectively.

By~\eqref{eq:triangularcancel},
$[C]=[D^0]/(at)$, finite over $k[t,Wt]$.
There is $c_1\ge1$ such that for every
$j\ge c_1$ the map
\begin{equation}\label{eq:cutgrade}
             W:C_j/C_{j-1}\longrightarrow C_{j+1}/C_j
\end{equation}
is an isomorphism: reduction modulo
$t$ gives a finite graded $k[Wt]$-module, so
the maps are eventually surjective, and
the dimensions then decrease weakly and stabilize.

For any integer $j$ set
\[
        F_j=\{f\in O^\circ: W^v f\in C_{j+v}
                                     \text{ for some }v\ge0\}.
\]
They form an increasing multiplicative
filtration (clear to a common power
for sums; add powers for products), with
$W f\in F_{j+1}\iff f\in F_j$, and
\[
                   F_j=C_j\qquad(j\ge c_1).
\]
Indeed if the least $i$ with $f\in C_i$
is larger than $j\ge c_1$, then the
least index for $W^v f$ is $i+v$
by~\eqref{eq:cutgrade}, so
$f\notin F_j$. Hence all $F_j$
are finite-dimensional and $[F]$ is
finite over $k[t,Wt]$.

Moreover $F_{-1}=0$. For $f\in F_{-1}$,
$W^{l+c_1}f^l\in F_{c_1}$ ($l\ge1$), and these
vanish to increasing order on all
centre branches at $T=0$ since $B$ has
order one. A finite jet on the branches
detects $F_{c_1}$ (a descending chain of subspaces with
zero intersection in a finite-dimensional
space). Thus $W^{l+c_1}f^l=0$ for large
$l$, so $f=0$.

\subsection{An additive retraction}\label{sub:generic148-2}

\sectionopening{In this subsection, we isolate a coefficient in the
expansion~\eqref{eq:cutexpansion} and control its filtration degree uniformly
under iteration.}

\begin{lemma}\label{lem:cutretraction}
Each $f\in O^\circ$ has a unique expression $\sum_{h=0}^{p-1}B^h u_h^p$ with
$u_h\in O^\circ$. The additive map $\tau:O^\circ\to O^\circ$ taking $f$ to
$u_0$ satisfies, for $u,f\in O^\circ$,
\begin{equation}\label{eq:cutretraction}
 \begin{aligned}
       \tau(u^p f)&=u\tau(f),&\tau(1)&=1,\\
       \tau(F_{pj})&\subset F_{j+d_H},&
       \tau^v(F_{p^v j})&\subset F_{j+2d_H}
                             \qquad(j,v\ge0).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Raising both factors in
\eqref{eq:triangularsep} to the $p$-th
power gives again a separating
identity; the reconstruction with these
factors expresses every $f\in S$ as
a sum of $p$-th powers of lists times
polynomials in $a,B$. Grouping the
monomials modulo $p$ and using perfection
of $k$ gives
\begin{equation}\label{eq:cutexpansion}
                  f=\sum_{0\le i,h<p} a^i B^h f_{ih}^p ,
                            \qquad f_{ih}\in S .
\end{equation}
Modulo $a$ only $i=0$
occurs, and the
$\overline f_{0h}\in O^\circ$ are unique:
on each centre branch the nonzero
terms have orders $\equiv h\pmod p$, so a zero sum forces
each entry zero on every branch; apply
joint injectivity. The unique coefficient $\overline f_{00}$ defines $\tau$.
Additivity and the identities $\tau(u^p f)=u\tau(f)$ and $\tau(1)=1$
in~\eqref{eq:cutretraction} follow from uniqueness.

For the filtration bound (independent of $c_0$), work on each
side before taking the quotient. The
commuting derivations
\[
          D_1=(z+Y)\partial_Y,\qquad
                     D_2=P(U)\partial_U
\]
act on a summand of~\eqref{eq:cutexpansion}
by the eigenvalues $i,i+h$ respectively.
Indeed $a=P(U)(z+Y)$ there,
$P'(U)=1$ and the derivatives kill
$p$-th powers. Hence on the side
\[
               (1-D_1^{p-1})(1-D_2^{p-1})f=f_{00}^p .
\]
On coefficients of $Y^l$, $D_1$ uses only indices $l,l+1$, hence
raises the weight bound by $\le q$; $D_2$ raises
the $U$-degree by $\le L-1$, hence
the weight bound by $\le1$. If
$f\in D^0_{pj}$, the extracted power
therefore satisfies the side bound at
weight $pj+(p-1)d_H$. Reading off the
coefficient at $Y^{pl}$ gives for
$f_{00}$ at index $l$ a bound
\[
             L\big(j+ql+(1-1/p)d_H\big)
\]
on its $U$-degree. As $f_{00}\in S$,
$f_{00}\in D^0_{j+d_H}$.

For $b\in F_{pj}$ choose $v$ with
$W^{pv}b\in C_{p(j+v)}$; the
estimate applied to a lift gives
$W^v\tau(b)\in C_{j+v+d_H}$, so $\tau(F_{pj})\subset F_{j+d_H}$. For
the iterates, $v=0$ follows by monotonicity. Given the bound for
$v$, apply it with $pj$ in place of $j$, then use $F_{pj+2d_H}\subset
F_{p(j+d_H)}$. A final application of $\tau$ gives the bound for $v+1$.
\end{proof}

\subsection{The affine components}\label{sub:generic148-3}

\sectionopening{In this subsection, we use the uniqueness of the expansion
modulo $a$ in Lemma~\ref{lem:cutretraction} to decompose the affine algebra
into a product of domains.}

Let $J$ be the kernel of evaluation at a single centre branch at $T=0$. For
$f\in J$ the terms of the expansion of Lemma~\ref{lem:cutretraction} have
distinct orders modulo $p$ whenever they are nonzero on this branch. Hence
every $u_h$ lies in $J$, giving $J\subseteq J^p\subseteq J^2\subseteq J$.
As $O^\circ$ is finite over $k[B]$, $J$ is finitely generated; write a column of generators as $N$ times that column with $N$
over $J$. As in the
separation argument $\det(1-N)$ annihilates
$J$ and is $\equiv1$ modulo $J$, hence
is an idempotent $e_J$ with
$J=(1-e_J)O^\circ$ and
$e_JO^\circ\simeq O^\circ/J$ a domain.

If two of these idempotents have nonzero
product, it equals both by
the domain property in each factor;
so distinct ones are orthogonal.
Their sum is $1$ by joint detection,
as on each branch its own idempotent
is $1$. Thus $O^\circ$ is
a finite product of domains, each finite
over $k[B]$ and containing that ring
since $B$ has positive order one in the
corresponding series domain; so
each factor dominates the $W$-line.

\section{The pencil on the reduced curve}\label{sec:reducedpencil}

\sectionopening{In this section, we pass from the saturated filtration of
Section~\ref{sec:filteredcut} to a projective curve with a uniform bound for
the vanishing of $H^1$.}

Choose a $p$-power
\begin{equation}\label{eq:triangularpower}
                       r_0>\max(3c_0,c_1,1).
\end{equation}
For each fixed construction we may increase $r_0$ through powers of $p$.
Write $O$ for $O^\circ$ with the scalar
structure $k\to O^\circ$ given by
$c\mapsto c^{1/r_0}$, used
on $F$ in the
construction of the curve; dimensions and formulas over
$\mathbf F_p$ are unchanged.

\subsection{Charts and degrees}\label{sub:generic149-1}

\sectionopening{In this subsection, we compute the degrees of the components
over the pencil and obtain the identity~\eqref{eq:triangulardegree}.}

Let
\[
      C'=\operatorname{Proj}[F],\qquad
      \pi_C:C'\to\mathbf P^1_k,\qquad
      A_C=\pi_C^*\mathcal O(1),
\]
using $t,Wt$ as pencil coordinates;
as $[F]$ is finite over $k[t,Wt]$,
$[F]/(t,Wt)$ vanishes in large degrees, so these coordinates
have no common zero on $C'$. The map
is finite by degree-zero localization
of finite homogeneous generating lists,
dividing each generator by the appropriate
power of the chart coordinate. The two
chart rings are
\[
            O,\qquad O_\infty=
                    \bigcup_{j\ge0} W^{-j} F_j
                    \quad\text{inside }O[1/W].
\]
The overlap is $O[1/W]$, as $F$ is exhaustive.
Both charts are reduced and torsion-free over the respective affine
polynomial rings; on the second chart
this follows from the injection into
$O[1/W]$ and regularity there of every
nonzero polynomial in $1/W$.

Hence all components dominate
the pencil: otherwise a nonzero polynomial
vanishing on a vertical component would
annihilate a nonzero element supported
there (a product of elements
vanishing on the other components but
not on that one). Thus $C'$ is a reduced
projective curve. For projectivity
one can also present a sufficiently
high Veronese by generators of degree
one. Take the Veronese index at least
one and at least the maximum degree of
a homogeneous generating list over the
pencil. In degree a positive multiple
of the index, pair a given generator
with a scalar monomial to reach the
index and split the remaining monomial
into blocks of that degree.

Let $\coprod_\alpha C_\alpha\to C'$ be the
normalization. The $C_\alpha$ are smooth
integral projective curves and the map
is finite birational on components, by
\cite[Lemmas 27.1--2, tags 0BXR and 0GK4,
pp.~49--50, and 43.8, tag 0B8Y, p.~93]{Var}
over the perfect field $k$. We have
\begin{equation}\label{eq:triangulardegree}
 d_\alpha=\deg(A_C|_{C_\alpha})>0,\qquad
             \sum_\alpha d_\alpha=d_H|G| .
\end{equation}
Each $d_\alpha$ is the
function field degree over $k(W)$:
the map to the pencil is finite, and
the direct image of the structure sheaf
is torsion-free, hence free, over each affine line, of rank the length
of the pullback of a point. The sum
of the generic ranks is the rank of
$O$ over $k[W]$ by birationality, giving
the formula since $k[B]$ is free of rank
$d_H$ over $k[W]$.

\subsection{A uniform cohomology bound}\label{sub:generic149-2}

\sectionopening{In this subsection, we turn the retraction in
Lemma~\ref{lem:cutretraction} into a sheaf map and deduce a vanishing
criterion for vector bundles on the reduced curve.}

Let $M$ be a graded module over a polynomial coordinate ring. We say that $M$
is \emph{good from $b$} if the natural map $M_l\to H^0(\mathbf P^a,\widetilde
M(l))$ is an isomorphism and $H^i(\mathbf P^a,\widetilde M(l))=0$ for every
$i>0$ and $l\ge b$, where $\mathbf P^a$ is the corresponding projective
space. Equivalently, the coordinate \v Cech complex augmented by $M$ is exact
in those graded degrees.
For these facts and for passage
along finite maps see
\cite[Lemmas 2.4 and 2.6, tags 089W and
01XD, p.~3]{COH}. All the sheaves used
here are quasi-coherent and the intersections
of the coordinate opens and their finite
inverse images are affine.

\begin{prop}\label{prop:cutregular}
The module $[F]$ is good from $2q+3$ over the pencil ring. More precisely,
$H^1(C',lA_C)=0$ for $l\ge 2q+3$,
\[
          H^0(C',lA_C)=F_l\qquad(l\in\mathbf Z),
\]
and for any vector bundle $V$ on $C'$
and $v\ge1$, with $\psi$ the absolute
$p^v$-power map of $C'$,
\begin{equation}\label{eq:cuttransfer}
     H^1(C',\psi^*V)=0
                 \quad\Longrightarrow\quad
     H^1(C',V(2d_H A_C))=0 .
\end{equation}
\end{prop}
\begin{proof}
Trivialize on the overlap by the first pencil section; the
two section spaces for $lA_C$ are
\[
             O,\qquad \bigcup_{j\ge\max(0,-l)}
                                W^{-j}F_{j+l}.
\]
Their intersection is $F_l$ by
saturation and injectivity of localization.

The map $\psi$ is finite: in
each affine algebra over the perfect
field $k$, the monomials with exponents $<p^v$ in a finite
generating list generate over the $p^v$-th powers.
Define
\[
           \psi_*\mathcal O_{C'}
                   \longrightarrow\mathcal O_{C'}(2d_H A_C)
\]
by $\tau^v$ on the first chart and
on the overlap by
\[
                    f/W^{p^v j}\longmapsto\tau^v(f)/W^j .
\]
By Lemma~\ref{lem:cutretraction}, the identities in~\eqref{eq:cutretraction}
make this map well defined and linear for the indicated module structures.
For a member
of $O_\infty$ take the denominator
exponent in $p^v\mathbf Z$ (multiply numerator and
denominator by a power of $W$); the numerator then lies in $F_{p^v j}$, and
by~\eqref{eq:cutretraction} its image
lies in the second section
space for $l=2d_H$. This gives a
sheaf map whose composite with the
Frobenius unit is multiplication by
$t^{2d_H}$, by
$\tau^v(f^{p^v})=f$ on the first chart
and injectivity into the overlap.

Tensor this composite by $V$. Its cokernel is supported on the zero scheme of
$t^{2d_H}$, a finite effective Cartier divisor since every component
dominates the pencil. The resulting short exact sequence induces a surjection
$H^1(C',V)\to H^1(C',V(2d_H A_C))$ because the cokernel has no higher
cohomology. The map factors through the cohomology of $\psi^*V$ by
finite direct image and the projection
formula \cite{Har77}, checked on local trivializations
of $V$. This proves~\eqref{eq:cuttransfer}
(no flatness of the
absolute Frobenius is used).

For $V=\mathcal O_{C'}(jA_C)$ with
$j\ge1$ its indicated pullback has
twist $p^v j$. The coherent direct
image of $\mathcal O_{C'}$ on the
projective line has vanishing $H^1$
at all sufficiently high twists by
\cite[Lemma 14.1(4), tag 01YS, p.~35]{COH};
choose $v$ large for the given $C'$.
Then~\eqref{eq:cuttransfer} gives $H^1(C',lA_C)=0$ for $l\ge
2d_H+1=2q+3$, with a threshold independent of $v$ and $C'$. The two affine
charts and their affine intersection give $H^i(C',lA_C)=0$ for every $l$ and
$i>1$.
\end{proof}

\section{A compatible thickening}\label{sec:cutthickening}

\sectionopening{In this section, we construct a thickening of the affine
curve of Section~\ref{sec:filteredcut} on which the two scalar actions agree
along the pencil.}

Return to $S$ with its original scalar
structure. Use the $p$-power $r_0$ of
\eqref{eq:triangularpower} and set
\[
     D'_j=D^0_{r_0 j},\qquad
     \mathfrak a=a^{r_0},\qquad W'=W^{r_0},
     \qquad N_0=S/\mathfrak a S,
     \qquad E'_j=\operatorname{im}(D'_j\to N_0).
\]
The actions of $S$ and $O$ on $N_0$ are to agree on the pencil;
in particular $W'\in S$ is to act as $W\in O$.

\subsection{Successive quotients}\label{sub:generic150-1}

\sectionopening{In this subsection, we filter the thickening by powers of $a$
and use the successive quotients to derive the
recurrence~\eqref{eq:thickrecurrence}.}

First use the filtration
$U_j=\operatorname{im}(D^0_j\to N_0)$
in steps of one. The filtration of $N_0$ by powers of $a$ has $r_0$ successive quotients
\[
           a^iN_0/a^{i+1}N_0\simeq O^\circ
                    \qquad (0\le i<r_0),
\]
as $a$ is injective on $S$. Under these isomorphisms
the induced filtration on the $i$-th
layer is $C_{j-i}$ at index $j$
($C_{<0}=0$): a representative in $D^0_j$
of an element of $a^iN_0$ lies in
$a^iS$, so divide $i$ times by
\eqref{eq:triangularcancel} (giving zero if $i>j$); conversely
multiply a lift by $a^i$.

This is compatible with
the inclusions between filtration
steps, so the layers of
$U_j/U_{j-1}$ are $C_{j-i}/C_{j-1-i}$: both are
$(U_j\cap a^iN_0)/(U_j\cap a^{i+1}N_0+U_{j-1}\cap a^iN_0)$.
$W$ is regular on
$N_0$, being regular on each $a$-layer, and
by~\eqref{eq:cutgrade} gives
isomorphisms
\[
            U_j/U_{j-1}\longrightarrow U_{j+1}/U_j
                         \qquad(j\ge c_1+r_0)
\]
(check on the finitely many layers). Since $r_0>c_1$, grouping
$r_0$ consecutive steps gives
\begin{equation}\label{eq:thickgrade}
           W':E'_j/E'_{j-1}\xrightarrow{\ \sim\ }
                          E'_{j+1}/E'_j\qquad(j\ge3).
\end{equation}
Here the first single index involved
is $r_0(j-1)+1\ge 2r_0+1$.

In nonnegative degrees put
\[
              E_j=\{f\in N_0:(W')^v f\in E'_{j+v}
                                          \text{ for some } v\ge0\}.
\]
As before, this is a multiplicative filtration. By~\eqref{eq:thickgrade},
$E_j=E'_j$ for $j\ge3$, and
\begin{equation}\label{eq:thickrecurrence}
                     E_{j+1}=E_j+W'E_j
                                    \qquad(j\ge3).
\end{equation}

\subsection{The two actions}\label{sub:generic150-2}

\sectionopening{In this subsection, we use the $r_0$-power map to define the
action of the reduced algebra and identify the kernel of the quotient map
in~\eqref{eq:thicksequence}.}

There are filtered $k$-algebra maps
\begin{equation}\label{eq:thickactions}
         S\xrightarrow{\pi}N_0\xleftarrow{\phi}O,\qquad
          \pi(s)=s\bmod\mathfrak a,\qquad
          \phi(f)=\widehat f^{\,r_0}\bmod\mathfrak a ,
\end{equation}
with filtrations $D',E,F$,
respectively, and $\widehat f\in S$
any lift of $f$; $\phi$ is independent of it, since
$(\widehat f+as)^{r_0}=\widehat f^{\,r_0}+\mathfrak a s^{r_0}$.
It is a $k$-map by the inverse scalar
twist on $O$, and $\phi(W)=\pi(W')$.
For $f\in F_j$ choose $v$ with
$W^v f\in C_{j+v}$ and a lift
in $D^0_{j+v}$; its $r_0$-th power lies in
$D'_{j+v}$. Thus $(W')^v\phi(f)\in E'_{j+v}$ and $\phi(F_j)\subseteq E_j$ for $j\ge0$.

On graded rings $\pi$ has image $[E']\subset[E]$ and, by repeated use of~\eqref{eq:triangularcancel}, kernel
$(\mathfrak a t)$; so there is an exact sequence
\begin{equation}\label{eq:thicksequence}
          0\to[D'](-1)\xrightarrow{\mathfrak a t}
                [D']\longrightarrow [E']\to0
\end{equation}
with $M(u)_j=M_{j+u}$ and graded pieces
of the unshifted rings taken zero in
negative degrees.

\subsection{Uniformity on the left}\label{sub:generic150-3}

\sectionopening{In this subsection, we prove the section and cohomology
assertions of Proposition~\ref{prop:thickgood} by comparing augmented
coordinate complexes in consecutive degrees.}

\begin{prop}\label{prop:thickgood}
The graded modules $[E']$ and $[E]$ are finite over the pencil ring
$k[t,W't]$. The modules $[D']$ and $\ker([D']\to[E])$ are finite over the
polynomial coordinate ring acting through $t,W't,\mathfrak a t$. All four
modules are good from $3$ in the sense of Section~\ref{sec:reducedpencil}.
\end{prop}
\begin{proof}
Finiteness of $[E'],[E]$
follows from the recurrence and
finite-dimensionality in bounded degrees.

For $[E]$, on the pencil cover in degree
$j\ge3$ the two chart spaces are
\[
               N_0,\qquad
                    \bigcup_{v\ge0}(W')^{-v} E_{j+v}
                         \quad\text{in }N_0[1/W'].
\]
Their intersection is $E_j$ by
regularity and saturation, and their sum
is the whole overlap: for
$f/(W')^v$ choose $b\ge j$ with $f\in E_b$.
Iterating~\eqref{eq:thickrecurrence}
down to $j$ gives
\[
             f=\sum_{i=0}^{b-j}(W')^i f_i,\qquad f_i\in E_j .
\]
After division the terms with $i\ge v$
lie in $N_0$, and for $i<v$,
$(W')^i f_i\in E_{j+v}$. Thus the augmented
complex is exact. The same holds for $[E']$, since the two modules agree in
degrees $\ge3$ and on every chart obtained by inverting a
positive-degree coordinate.

Lifting the recurrence using
\eqref{eq:thicksequence} gives
\[
                D'_{j+1}=D'_j+W'D'_j+\mathfrak a D'_j
                                     \qquad (j\ge3).
\]
Hence $[D']$ is finite, and so is its submodule by
noetherianity. Apply the augmented
three-coordinate complex to
\eqref{eq:thicksequence}. On $[E']$
the third coordinate acts by zero,
so the new terms involving it vanish
and the augmented complex is exact in graded degrees $\ge3$. Thus
multiplication by $\mathfrak a t$ induces isomorphisms on all cohomology
groups of the augmented complex of $[D']$ from graded degree $j-1$ to $j$ for
every $j\ge3$.

The direct limit in this sequence
is zero: it is the graded part of the localization at
$\mathfrak a t$, whose augmented
complex contracts by insertion of the
invertible coordinate, and filtered
direct limits are exact. Hence the augmented complex for $[D']$ is exact
already in graded degrees $j\ge2$, since the first isomorphism is from degree
two to degree three. By~\eqref{eq:thicksequence} the kernel is $[D'](-1)$, so
its augmented complex is exact in graded degrees $j\ge3$.
\end{proof}

\section{The two auxiliary algebras}\label{sec:auxalgebras}

\sectionopening{In this section, we combine the graded algebras of
Sections~\ref{sec:reducedpencil} and~\ref{sec:cutthickening} with the
coordinate ring of a Hermitian curve to obtain two commuting actions.}

\subsection{The second curve}\label{sub:generic151-1}

\sectionopening{In this subsection, we compute the sections of the hyperplane
twists and the canonical bundle of the Hermitian curve used in
Section~\ref{sec:auxmanymaps}.}

Use the plane Hermitian curve
\[
   H_{\rm a}:\quad U_H^{d_H}=Y_H^q Z_H+Y_H Z_H^q,
       \qquad o=[0:1:0],\qquad
       B_H=\mathcal O_{H_{\rm a}}(1).
\]
The affine polynomial at $Z_H=1$ is
Eisenstein in $U_H$ at $Y_H$, there
is no component at $Z_H=0$, and the
three partial derivatives have no
common projective zero; so $H_{\rm a}$ is a smooth integral curve. On $Y_H=1$
near $o$ the coordinate $U_H/Y_H$ is
a local parameter and $\operatorname{ord}_o(Z_H/Y_H)=d_H$, since
$Z_H/Y_H+(Z_H/Y_H)^q=(U_H/Y_H)^{d_H}$. Thus $B_H=d_H o$ and $U_H/Z_H$ has
pole divisor $q o$.

The pencil $Z_H,Y_H$ makes the
homogeneous coordinate ring $K_H$ free
on $1,U_H,\ldots,U_H^q$ by monic division; the
corresponding map to $\mathbf P^1$ is finite, with direct image of the
structure sheaf $\bigoplus_{i=0}^{q}\mathcal O_{\mathbf P^1}(-i)$. Thus
$(K_H)_l$ gives all sections for every $l$, and $H^1(H_{\rm a},lB_H)=0$ for
$l\ge q$ by
\cite[Lemma 8.1, tag 01XT, p.~16]{COH}.
Also
\begin{equation}\label{eq:hermcanonical}
             \Omega^1_{H_{\rm a}/k}\simeq
                        \mathcal O_{H_{\rm a}}((q-2)B_H).
\end{equation}

Indeed the sequence of the three
homogeneous coordinates
$\mathcal O_{\mathbf P^2}(-1)^3\to\mathcal O_{\mathbf P^2}$
has kernel $\Omega^1_{\mathbf P^2/k}$
(differentiate the
ratios on each chart), of determinant $\mathcal O(-3)$.
On the curve the differentials of its
local defining equations give the conormal subbundle $\mathcal O_{H_{\rm
a}}(-d_H B_H)$ of this restricted kernel, with quotient $\Omega^1_{H_{\rm
a}/k}$ (also from the chart presentations, as a partial
derivative is locally a unit). Taking
determinants gives~\eqref{eq:hermcanonical} (compare the adjunction formula in \cite{Har77}).

\subsection{Diagonal products}\label{sub:generic151-2}

\sectionopening{In this subsection, we compute the cohomology of the diagonal
products by the two affine covers and establish Lemma~\ref{lem:diagonalcoh}.}

Use $M\mathbin{\#}K$ for the graded
object with terms $M_j\otimes_k K_j$.
Set
\[
       D_*=[D']\mathbin{\#}K_H,\qquad
       E_*=[E]\mathbin{\#}K_H,\qquad
       \mathcal R_n=[F]\mathbin{\#}K_H,
                   \qquad I_*=\ker(D_*\to E_*).
\]
Use the six scalar coordinates on
$\mathbf P^5$ given on the first ring by
\begin{equation}\label{eq:auxsix}
          (t,W't,\mathfrak a t)\otimes(Z_H,Y_H),
                       \qquad z_0=t\otimes Z_H .
\end{equation}
On the second use $(t,W't,0)$ and on
the third $(t,Wt,0)$ in the first
factor. These assignments may have
relations. Regard the modules as
modules over the same polynomial
ring $k[z_0,\ldots,z_5]$ by these maps.

\begin{lemma}\label{lem:diagonalcoh}
The graded modules $D_*,I_*,E_*$ and $\mathcal R_n$ are finite over
$k[z_0,\ldots,z_5]$. The first three are good from $q$ and $\mathcal R_n$ is
good from $2q+3$ in the sense of Section~\ref{sec:reducedpencil}. The map
$D_*\to E_*$ is surjective in every degree at least $3$, and the induced map
of sheaves is surjective.
\end{lemma}
\begin{proof}
For a pair of elements of finite
homogeneous generating lists of the
two factors, raise the lower
degree to the higher by scalar
monomials; further scalar monomials
pair off, so the resulting finite lists generate.

On an open set where a product coordinate is invertible, degree-zero
localization of the diagonal product is the tensor product of the two chart
modules: the two denominators
can be made equal powers, and for injectivity
apply this to the relations (or use the cofinal
diagonal in the two direct limits).
On intersections argue likewise with
the product of the chosen coordinates.
For a twist $j$, this gives the exterior
product with both factors twisted by $j$,
pushed along the Segre closed immersion
of the product of the two projective
spaces (on charts: after pivot
normalization each remaining matrix entry is
the product of the corresponding
entries of the two factors).

The two finite \v Cech complexes on
the factors give a tensor complex
computing cohomology of that exterior
product: use the augmented
sheaf resolutions in both variables
(exact by inserting a chart at a point);
all product intersections are affine
and $\otimes_k$ is
exact. Splitting complexes of vector spaces gives the direct sum of the
tensor products of cohomology groups in the corresponding total degree.

Thus in any twist where both factors give all sections and have no higher
cohomology, the same holds for their diagonal product. For
$I_*$ use the kernel in
Proposition~\ref{prop:thickgood} in the
first factor, since tensor over $k$
is exact. Apply Proposition~\ref{prop:thickgood} to the first three modules
and Proposition~\ref{prop:cutregular} to $\mathcal R_n$. Since $q\ge8$, the
thresholds after taking the diagonal product with $K_H$ are $q$ and $2q+3$,
respectively. Finally $E'_j=E_j$ for $j\ge3$, so $D_*\to E_*$ is onto in
these degrees and hence on sheaves.
\end{proof}

\subsection{The commuting actions}\label{sub:generic151-3}

\sectionopening{In this subsection, we use the compatible actions
in~\eqref{eq:thickactions} to construct the two module structures with the
same six scalar coordinates.}

Use the graded algebra and graded
module
\begin{equation}\label{eq:auxorder}
       \mathcal L_n=
       \begin{pmatrix}D_*&D_*\\ I_*&D_*\end{pmatrix},
       \qquad N_*=E_*(q),\qquad e_*=r_0^2|G|,
\end{equation}
truncating $N_*$ below zero
for graded modules. The first
action is via the upper left entry
modulo $I_*$, an algebra map since
the cross term of a matrix product
lies in $I_*$. The second action, of
$\mathcal R_n$, uses $\phi$ of
\eqref{eq:thickactions} on the first
factor and the identity on $K_H$.
They commute, both acting through the commutative algebra
$E_*$, and all six scalar coordinates
act identically. Thus by Lemma~\ref{lem:diagonalcoh} the hypotheses of
Section~\ref{sec:auxsolution} hold. The algebra $\mathcal L_n$ is good from
$q$, and $N_*$ is good from zero with finite-dimensional spaces of sections
as in~\eqref{eq:auxtail}.

To use fixed auxiliary algebras before
choosing $n$, fix the list for all $n$
with the corresponding choices of $r_0$,
or take the list of all allowed pairs
if $r_0$ must still be enlarged.
On either side take tuples consisting
of a scalar polynomial and one element
of each algebra, equal to the image of
that polynomial off a finite set. Use
componentwise operations and homogeneous
degrees. Subtracting
the scalar tuple, this is, as a scalar module, the
polynomial ring plus the direct sum of
the individual modules.

The same bounds on twists for the section isomorphisms and the vanishing of
higher cohomology follow by commutation of the coordinate complexes with
direct sums and the projective space formula
\cite[Lemma 8.1, tag 01XT, p.~16]{COH}.
Use these fixed algebras for
$\mathcal L,\mathcal R$, with each
$N_*$ acted on through its own pair.
A matrix test on one component extends
by zero using the central idempotent
of that component; all product identities
persist, and on a principal open the solution
module has zero complementary factor, as its chart coordinate acts invertibly there.

\subsection{The rank on each component}\label{sub:generic151-4}

\sectionopening{In this subsection, we compute the generic rank on each
component from the degree of the power map and derive the normalization
in~\eqref{eq:auxrank}.}

Let
\[
          X_{\rm a}=C'\times H_{\rm a},\qquad
          H_X=A_C+B_H ,
\]
with pullbacks in the sum understood.
Let $\iota:X_{\rm a}\to\mathbf P^5$
be the finite map using the two pencils
and the Segre immersion as above (the
third coordinate of the first pencil
triple vanishes). On the product charts, the sheaf of
$\mathcal R_n$ is $\iota_*\mathcal O_{X_{\rm a}}$, with
the finite algebra
on each chart of the image. By~\eqref{eq:thickactions} the $[F]$-module
$[E]$, finite over the pencil, gives a coherent sheaf
on $C'$; let $M_C$ be its twist by $qA_C$.
As a right module, $N_*$
realizes the direct image of
\begin{equation}\label{eq:auxexterior}
       M_X=M_C\boxtimes\mathcal O_{H_{\rm a}}(qB_H),
       \qquad
       H^1(C',M_C(vA_C))=0\quad(v\ge3-q),
\end{equation}
where the vanishing follows by the
finite pencil pushforward and
Proposition~\ref{prop:thickgood}.

On the first affine chart of $C'$, each of the $r_0$ successive quotients of
$N_0$ has action $f\mapsto f^{r_0}$ under the untwisted ring identification
with $O^\circ$.
For a component function field $K$
we have
\[
       [K:K^{r_0}]=r_0 ,
\]
since $[K:k(B)]=[K^{r_0}:k(B^{r_0})]$ under
the power isomorphism and
$[k(B):k(B^{r_0})]=r_0$. On the layer,
localizing at the $r_0$-th powers of nonzero
elements of a component inverts all
its nonzero elements, and the idempotents
of that component are fixed by the
power. Thus the generic rank of each
layer over the corresponding component
of $O$ is $r_0$. Summing gives
\begin{equation}\label{eq:auxrank}
        \operatorname{rk}_\alpha M_C
              =\operatorname{rk}_\alpha M_X=r_0^2,
          \qquad
        \sum_\alpha d_\alpha\operatorname{rk}_\alpha M_C
                           =d_H e_*
\end{equation}
by~\eqref{eq:triangulardegree} (local freeness of $M_C$
at infinity is not used).

\subsection{The affine basis and a section lower bound}\label{sub:generic151-5}

\sectionopening{In this subsection, we give an explicit basis on the affine
chart and use the separating family in~\eqref{eq:triangularsep} to bound the
dimensions of the graded pieces from below.}

On the affine chart we have the
stronger statement that $N_0$ is
free over $O$ via $\phi$, with basis
\begin{equation}\label{eq:auxaffinebasis}
                  a^i B^h \qquad(0\le i,h<r_0).
\end{equation}
Indeed, raising both factors of the separating identity to the $r_0$-th power
as in~\eqref{eq:cutexpansion} gives a unique expression $\sum_{h<r_0}B^h
u_h^{r_0}$ for each element of $O^\circ$, by comparing orders on each branch.
Thus $a^iN_0/a^{i+1}N_0$ has basis $a^iB^h$, $h<r_0$; lifting
layer by layer gives spanning,
and the first nonzero layer of a
relation gives independence.

For $j\ge0$ and $l\ge3$ we also have
\begin{equation}\label{eq:auxsectionlower}
                         \dim_k E_{j+l}\ge e_* j .
\end{equation}
For $j>0$ put $b=r_0j$. The joint
centre jets on the cut map $C_{b-1+c_0}$
onto $\bigoplus_{g\in G} k[[B]]/(B^b)$:
$B=X+\cdots$ is a parameter, and for a jet $J(B)$ at
$g$ use
\[
           \sum_\lambda
             \big[J(B)u_\lambda(g)|_{T=0}\big]_{<b}\ v_\lambda ,
\]
with $[\cdot]_{<b}$ the truncation in $B$,
of weight $\le b-1+c_0$; by
\eqref{eq:triangularsep} it has jet $J$
at $g$ and zero at all $g'\ne g$.
Add over $g$. Each successive quotient in the filtration of
$E_{j+l}=E'_{j+l}$ by powers of $a$ corresponds to the index $r_0(j+l)-i\ge
b-1+c_0$ by
\eqref{eq:triangularpower}, hence
contributes $\ge|G|b$.
Summing over the $r_0$ layers gives
\eqref{eq:auxsectionlower} ($j=0$ is trivial).

\section{Many maps of the same degree}\label{sec:auxmanymaps}\label{part:generic24}

\sectionopening{In this section, we use the triangular equations of
Section~\ref{sec:triangularbranches} to construct morphisms to the Hermitian
curve with prescribed constant restrictions on the other components.}

The maps for one component must contribute zero to the pairing on
every other component; the curve may be singular at infinity.

\begin{prop}\label{prop:auxmanymaps}
For every $\alpha$ there are $m=3^n$
maps
\[
                f_{\alpha i}:C'\longrightarrow H_{\rm a},
                          \qquad 1\le i\le m ,
\]
whose restrictions to $C_\alpha$ are
distinct of one common degree
$\delta_\alpha>0$ (including inseparable degree), and $f_{\alpha i}|_{C_\beta}\equiv o$
for $\beta\ne\alpha$.
\end{prop}

\subsection{The starting point}\label{sub:generic152-1}

\sectionopening{In this subsection, we extract an affine point of the
Hermitian curve and an element with the iterated vanishing
property~\eqref{eq:auxnilpoint}.}

Work in the domain factor of $O$ for
$\alpha$, using its injection at any
one of the associated centre branches.
The list coordinates of $F_e$ lie in
$S$, and $T=0$ on the cut; writing
$F_0$ also for its image in this factor,
\[
                F_0=A^2 F_0^{[L]}+B^p C F_0^{[q]} .
\]
Indeed all the terms containing
positive powers of $T$ in the
polynomial coefficients carry a factor
of $a$. The first entry $w$ of the additional
block satisfies $w=w^L$ with residue
one on the branch, so $w=1$. Call
the next two $u,y_0$. With
$x(u)=u-u^L$ we obtain
\[
                       x(u)=B^p,\qquad
                     y_0-y_0^L=x(u)u^q .
\]

In particular $x(u)$ is nonconstant, and the second equality gives
\[
                (y_0^q+y_0-u^{q+1})^q=y_0^q+y_0-u^{q+1}.
\]
So $y_0^q+y_0-u^{q+1}=c'\in\mathbf F_q$ in this domain; subtracting from $y_0$ a constant $c''$ with
$c''^q+c''=c'$ gives $y$ with
$y^q+y=u^{q+1}$.

For the principal block $f$ introduce
the additive operator
\[
                 D_u(w)=w^L-x(u)w^q-w .
\]
Multiplying its block equation by
$(1+J_h)^2$ gives
\[
                     D_u f=(2J_h+J_h^2) f .
\]
Since $D_u$ (entrywise) commutes
with this polynomial in $J_h$ over the
prime field, the last entry $v$
of $f$ satisfies
\begin{equation}\label{eq:auxnilpoint}
                    D_u^m v\ne0,\qquad D_u^{m+1}v=0.
\end{equation}
Indeed the first nonzero term of
$(2J_h+J_h^2)^m$ has exponent $\epsilon_0m$,
hence sends the first coordinate
(nonzero residue) to a
nonzero multiple of the last basis
vector, and all higher terms vanish since
$h=\epsilon_0m+1$ (this uses the
longer block for $p=2$).

\subsection{One move}\label{sub:generic152-2}

\sectionopening{In this subsection, we factor the additive operator $D_u$ to
produce successive points with the same zero divisor for the function
in~\eqref{eq:auxmove}.}

Suppose $z=D_u^b v\ne0$, $D_u z=0$
and $b\ge1$, starting with~\eqref{eq:auxnilpoint}.
Set $t_0=z^{q-1}$ (a function
on the component, not the
degree variable). Dividing $D_uz=0$ by $z$ gives
\[
                   t_0(t_0^q-x(u))=1 ,
\]
so $t_0$ is an affine unit.
Choose $c\in k$ with $c^q+c=1$ and put
\[
             u'=u^q+t_0,\qquad y'=uu'-y+c .
\]
Then
\begin{equation}\label{eq:auxmove}
 \begin{aligned}
          u'^q&=u+t_0^{-1},&
          (u'-u^q)(u'^q-u)&=1,\\
          x(u')&=t_0-t_0^{-q},&
          t_0 x(u)&=t_0^q x(u'),\\
          y'^q+y'&=u'^{q+1}.&&
 \end{aligned}
\end{equation}
For the identities with $x(u)$ and $u'$ substitute
$x(u)=t_0^q-t_0^{-1}$; for the curve equation, the left side expands to
$uu'+u^q/t_0+1=u'(u+t_0^{-1})$.

The two additive operators
\[
                P_0(w)=w^q-t_0 w,\qquad
                Q_0(w)=w^q+t_0^{-1}w
\]
satisfy
\[
             Q_0P_0=D_u,\qquad P_0Q_0=D_{u'}
\]
by the two formulas for $x$.
For $v'=P_0v$ and $z'=D_{u'}^{b-1}v'$,
\[
  Q_0z'=z\ne0,\qquad D_{u'}z'=P_0z=0.
\] Thus replacing $(u,v,z)$ by $(u',v',z')$ decreases $b$ by
one and preserves regularity on the affine component since $t_0$ is a unit
there.

To distinguish the maps, take
a pole of the initial $t_0$ on $C_\alpha$; it exists since $x(u)$ is nonconstant
and regular functions on an integral
projective curve are constant (the ring of global
functions is a finite-dimensional
domain over $k$ by finite pushforward
to the pencil and
\cite[Lemma 14.1(3), tag 01YS, p.~35]{COH}).
Let $|\cdot|$ be the absolute value at this pole,
trivial on constants. From $Q_0z'=z$
we have for $t'_0=(z')^{q-1}$
\[
                  t_0=(t'_0+t_0^{-1})^{q-1}t'_0 .
\]
If $|t_0|>1$ then $|t'_0|>1$ and
$|t'_0|^q=|t_0|$, so
\[
          |x(u')|=|t_0|<|t_0|^q=|x(u)|
\]
at every move by induction. This gives
$m$ distinct affine pairs
$(u_i,y_i)$, each $x(u_i)$ nonconstant, and the identity $t_0x(u)=t_0^q x(u')$ in~\eqref{eq:auxmove} shows that the $x(u_i)$ have the
same zero divisor on the normalization
of the affine part, including all
multiplicities.

\subsection{Degree and descent}\label{sub:generic152-3}

\sectionopening{In this subsection, we compute the degrees on the
normalization and use a common coordinate power to descend the maps of
Proposition~\ref{prop:auxmanymaps} to the original curve.}

The equation $(u'-u^q)(u'^q-u)=1$ in~\eqref{eq:auxmove} is monic of degree
$q+1$ in $u$, so $u$ is integral over $k[u']$. Since
initially
$B^p=u-u^L$ and $W=-B^{d_H}$, 
$W$ is integral over each
$k[u_i]$. At every point above the
missing pencil point $W$ has a pole,
hence so does $u_i$, the local ring being a
DVR, thus integrally closed. The pairs extend to
maps $C_\alpha\to H_{\rm a}$ by
scaling the homogeneous coordinates
at each such ring until they are
integral with one unit entry; these give morphisms on
neighbourhoods agreeing at the
generic point, which glue as the
target is separated and the source
integral. All new values are $o$.

For any nonconstant map between the
smooth integral projective curves here,
finiteness and flatness follow from
\cite[Lemmas 2.3--4, tags 0CCK and 0CCL,
p.~2]{Cur} (the source is proper, the
target separated and normal, the
map nonconstant on the sole component),
so each point pullback has length
the generic degree. Applied to maps to
$\mathbf P^1$: zero and pole divisors of a nonconstant
function on $C_\alpha$ have equal
degree. On $H_{\rm a}$
the function $x(U_H/Z_H)$ has pole
divisor $qL o=q^3o$; its composites
with our maps have identical zero
divisors (affine comparison and
values at infinity), hence pole
divisors of equal degree.
So the maps on $C_\alpha$
have one common positive degree, which before the modification below
is
\[
                 \frac{p\,d_\alpha}{qL d_H}.
\]
Indeed, as $W=-B^{d_H}$, the pole degrees of $W$, $B$,
$x(u)=B^p$ are
$d_\alpha$, $d_\alpha/d_H$,
$p d_\alpha/d_H$; divide the last by $qL$.

On every other component use the
constant map to $o$. The resulting maps
on the normalization come
from morphisms on the first affine
chart of $C'$ by the domain factor
description. At infinity, equality of
values alone does not suffice
for descent, so we modify as follows.

At one of the finitely many missing
points let $A'$ be the local ring,
$\mathfrak m$ its maximal ideal and
$B'$ the semilocal algebra over it
from the normalization. We have
$A'\subset B'$, and $B'/A'$ is finite and supported at the closed
point by birationality, so
$\mathfrak m^eB'\subset A'$ for
some $e$. The two coordinates on
$Y_H=1$ (a chart containing $o$) of each map lie in
$B'$ and vanish at every point over the
given point, hence lie in
$\sqrt{\mathfrak m B'}$; a
high common $q$-power puts both into
$\mathfrak m^eB'$. Apply one such power, valid for all maps and all missing
points, to all target coordinates.

This is a $k$-morphism of the target, whose
equation is over the prime field.
The resulting coordinates satisfy the
chart equation in $A'$ by
injectivity. Shrinking to neighbourhoods
gives morphisms there, which glue to
the modified affine maps since equality
after normalization detects equality
on the reduced curve.

The coordinate power map on $H_{\rm a}$ has degree equal to its exponent
(pull back a local parameter at the unique preimage of $o$),
so the nonconstant restrictions keep a common degree, and stay distinct by injectivity
of the power map on the function field.
This proves Proposition~\ref{prop:auxmanymaps}.
\hfill$\square$

\section{The graph lines and the two power maps}\label{sec:auxgraphline}

\sectionopening{In this section, we associate line bundles to the maps of
Section~\ref{sec:auxmanymaps} and compute the action of both partial
Frobenius maps on their classes.}

We use the Hermitian graph and partial
Frobenius construction of \emph{constantterm} \cite{CT}.
We normalize the fibre classes at $o$.
On $X_{\rm a}=C'\times H_{\rm a}$ we write line bundles
additively and omit pullback symbols for the projections
to the factors. For a morphism $f:C'\to H_{\rm a}$
put
\begin{equation}\label{eq:auxcompensate}
           D_f=\Gamma_f-f^*\mathcal O_{H_{\rm a}}(o)
                              -\mathcal O_{H_{\rm a}}(o),
              \qquad L_{\alpha i}=q D_{f_{\alpha i}} .
\end{equation}
Here $\Gamma_f$ is the line bundle of the graph divisor;
using $f^*\mathcal O_{H_{\rm a}}(o)$
allows constant $f$, and $D_f=0$ if $f\equiv o$.
Thus $L_{\alpha i}|_{C_\beta\times H_{\rm a}}$ is trivial for $\beta\ne\alpha$.

\subsection{Graph divisors}\label{sub:generic153-1}

\sectionopening{In this subsection, we compute the normal bundle of a graph
for the intersection calculation in Section~\ref{sec:auxpair} and describe
the pullbacks of its normalized class.}

The graph is an effective Cartier
divisor. For example where $f$ takes
values in $Z_H=1$ write its coordinates
as $u,y$ and the second variable as
$U,Y$. Along the graph
\[
           (Y-y)(1+(Y-y)^{q-1})=U^{q+1}-u^{q+1}.
\]
The second factor on the left is a
unit near the graph, so the ideal
there is generated by $U-u$, regular
since the coordinate algebra is free
over the polynomial algebra in $U$
by monic division in $Y$. Interchanging
$Y_H$ and $Z_H$ gives the other chart.
Taking the differential in the second
variable identifies the conormal
line along the graph with
$f^*\Omega^1_{H_{\rm a}/k}$ (the differential of the local generator
is a basis, compatibly with
changes of generator), so
$\mathcal O(\Gamma_f)|_{\Gamma_f}=f^*T_{H_{\rm a}}$.
The equations also show that the
graph line comes from the diagonal
on $H_{\rm a}\times H_{\rm a}$ by
pullback with $(f,1)$.

Write $\Phi$ for the $k$-map of $H_{\rm a}$
raising the homogeneous coordinates
to power $L=q^2$. On the surface, $F_1$ acts by
absolute $L$-power on the first curve
and fixes the prime-field coordinates
on the second (in chart rings: base coefficients
to power $L$, second
variables unchanged, compatibly with the
equations over the prime field), and
$F_2=1\times\Phi$ fixes base
coefficients. They commute,
$F_1F_2$ is the absolute $L$-power, and
\begin{equation}\label{eq:auxpowergraph}
             F_1^*D_f=D_{\Phi f},\qquad
             F_2^*D_{\Phi f}=L D_f .
\end{equation}
For the first use the graph equations,
$\Phi^*\mathcal O(o)=\mathcal O(Lo)$
and invariance of $o$ under the
coefficient operation. For the second
use the product map, whose pullback on
any line takes transition functions
to power $L$.

\subsection{The tangent equation}\label{sub:generic153-2}

\sectionopening{In this subsection, we use the tangent divisor of the
Hermitian curve to relate the two classes on the right
of~\eqref{eq:auxpowergraph}.}

\begin{lemma}\label{lem:auxgraphpowers}
For every morphism $f:C'\to H_{\rm a}$ one has
$qD_f+D_{\Phi f}=0$ in $\operatorname{Pic}(X_{\rm a})$.
In particular both $F_1^*$ and $F_2^*$ act on each
$L_{\alpha i}$ by multiplication by $-q$.
\end{lemma}
\begin{proof}
On $H_{\rm a}\times H_{\rm a}$ the
tangent equation with first point
$[u:y:z]$ and variable second point
$[U:Y:Z]$ is
\[
                    z^q Y+y^q Z-u^q U=0 ,
\]
a section of $qB_H\boxtimes B_H$.
For $z=1$ a zero has $Z\ne0$, and
substitution of $Y=u^q U-y^q$ with
$Z=1$ in the curve equation yields
\[
       U^{q+1}-(u^q U-y^q)^q-(u^q U-y^q)
                         =(U-u)^q(U-u^L).
\]

This equality holds using
$y^{q^2}+y^q=u^{q^2+q}$. The same
calculation with $y,z$ interchanged
covers the other chart. It gives the
Cartier divisor $q\Gamma_{\rm id}+\Gamma_\Phi$.
To check multiplicities directly, set
$\Delta=Y-u^q U+y^q$. Then
$\Delta^q+\Delta=(U-u)^q(U-u^L)$ on
the product. Near $\Delta=0$ we can
divide by the unit $1+\Delta^{q-1}$.
Where $U=u$ on this zero set we have
$Y=y$, and where $U=u^L$ we have
$Y=y^L$, in each case by the equation
for $y$. So the factors are the
respective graph equations near their
zeros, even at points of coincidence, also after
pullback by $f$ in the first variable.

Subtracting the compensating terms
($B_H=d_H o$ and $q+L=qd_H$
on the first factor) gives
\[
                        qD_f+D_{\Phi f}=0 .
\]
Combining with~\eqref{eq:auxpowergraph}
gives the integral identities
\begin{equation}\label{eq:auxlineeigen}
        F_1^*L_{\alpha i}=F_2^*L_{\alpha i}=-qL_{\alpha i}.
\end{equation}
For the second identity, the factor $q$
in~\eqref{eq:auxcompensate} matters: we apply $F_2^*$ to $qD_f=-D_{\Phi f}$
without cancelling any integer in
the Picard group.
\end{proof}

\subsection{Restrictions}\label{sub:generic153-3}

\sectionopening{In this subsection, we prove that the classes
in~\eqref{eq:auxcompensate} restrict to torsion classes on closed fibres over
$k$, as required in Section~\ref{sec:auxodd}.}

For any point $b\in H_{\rm a}(k)$,
the tangent section at $b$ gives
\[
                \Phi(b)-o\ \sim\ -q(b-o).
\]
Since $k=\overline{\mathbf F}_p$, the point
$b$ is $\Phi$-periodic; iterating the last relation
shows that $b-o$ gives a torsion line.
The restrictions of $D_f$ to the two
types of closed fibres over $k$ are
therefore torsion. Indeed on
$\{x\}\times H_{\rm a}$ for $x\in C'(k)$ we get
$\mathcal O(f(x)-o)$, and on
$C'\times\{b\}$ we get
$f^*\mathcal O(b-o)$ by restriction
of the diagonal line before pulling
it back, also on any component where the graph
contains the whole horizontal fibre.
This is over the original
$k$, before extending any classes
to larger fields; the orders may
depend on the closed points.

\section{An additive class and its cancellation}\label{sec:auxodd}

\sectionopening{In this section, we construct an additive class from the line
bundles of Section~\ref{sec:auxgraphline} whose Euler pairing with exterior
products vanishes.}

Let $K^0(X_{\rm a})$ denote the group
of vector bundles with the relations
of short exact sequences of vector
bundles, with multiplication by tensor
product; likewise with $C_\alpha$ in place
of $C'$. It acts by tensor on
the Grothendieck group of coherent sheaves, since
short exact sequences of bundles are locally
split. We pass to real coefficients for real linear combinations or
division by nonzero integers. Write
$[J]$ for the class of a line and put
$\Delta_J=[J]-1$.

\subsection{Two nilpotence calculations}\label{sub:generic154-1}

\sectionopening{In this subsection, we use the dimension of the surface to
deduce the additivity of $\partial$ in~\eqref{eq:auxodd}.}

For lines $I,J,K$ we have
\begin{equation}\label{eq:auxnilclasses}
        \Delta_I\Delta_J\Delta_K=0,\qquad
        \Delta_I\Delta_J[T]=0
                \quad(\dim\operatorname{Supp}T\le1)
\end{equation}
in the respective groups. It suffices
to use generated lines, since every
line is a difference of two generated
ones by high twisting, and
\[
                      \Delta_{I-J}=[-J](\Delta_I-\Delta_J).
\]
For high twisting one may use any
projective embedding and apply
\cite[Lemma 14.1(1), tag 01YS, p.~35]{COH}
to the coherent closed pushforward.
In the first case choose sections of
the three generated lines successively,
each nonvanishing at every
generic point of the preceding common
zero set (possible as $k$ is infinite). The dimension drops
at each nonempty step, so the final
common zero set is empty, and
the Koszul complex of the three
sections is locally contractible (invert one entry). Hence its cycles
are locally free, its alternating
class is zero, and multiplying by line
classes gives the claim. For the second case use two
sections starting with the support
of $T$; the complex tensored
with $T$ is again locally contractible,
so its alternating coherent class
vanishes.

Set
\[
                \partial J=[J]-[-J]
                             =2\Delta_J-\Delta_J^2 .
\]
By~\eqref{eq:auxnilclasses} this satisfies
\begin{equation}\label{eq:auxodd}
       \partial(I+J)=\partial I+\partial J,\qquad
             \partial I\,\partial J=4\Delta_I\Delta_J
\end{equation}
(expand $\Delta_{I+J}=\Delta_I+\Delta_J+\Delta_I\Delta_J$).
For integral arrays $z=(z_{\alpha i})$
let $L(z)=\sum_{\alpha,i}z_{\alpha i}L_{\alpha i}$.
Use the linear extension of
$\partial L(z)$ for real arrays, and
put
\begin{equation}\label{eq:auxtheta}
                         \Theta(z)=\frac{\partial L(z)}{2d_H}.
\end{equation}
For real $z$, $\Theta(z)$ is a real class, not a line bundle.

\subsection{Twists from either factor}\label{sub:generic154-2}

\sectionopening{In this subsection, we use the restrictions computed in
Section~\ref{sec:auxgraphline} to prove that twists pulled back from the
curves fix the class~\eqref{eq:auxtheta}.}

For every line $P$ from either curve,
or tensor product of two such lines,
we have in the real group
\begin{equation}\label{eq:auxinvariance}
                       ([P]-1)\Theta(z)=0 .
\end{equation}
Take integral $z$
and an effective Cartier divisor $T$
pulled back from either factor; $T_{\rm red}$ is a disjoint
union of finitely many closed fibres, as
the curves are reduced and $k=\bar k$. By the torsion
property of Section~\ref{sec:auxgraphline},
some common positive power of $L(z)$
is trivial there. Choose local generators on
$T$ lifting this trivialization (sections lift locally,
and units modulo a
nilpotent ideal are units); the
transition functions are $\equiv1$ modulo
the nilradical, so a
high common $p$-power makes them $1$, $T$ being noetherian and
quasi-compact. Hence there is $b>0$
such that $J=bL(z)$ is trivial on $T$.

Use the chosen identification to form
the fibre product of $J$ and the
structure sheaf over $\mathcal O_T$.
The projections onto $J$ and onto the
structure sheaf are surjective and
locally split, with kernels
$\mathcal O(-T)$ and $J(-T)$; so the fibre product is a vector
bundle and its two expressions in $K^0$ give
\[
                    ([J]-1)(1-[-T])=0 .
\]
Since $\sum_{i=0}^{b-1}[iL(z)]$ is the
nonzero scalar $b$ plus a nilpotent by
\eqref{eq:auxnilclasses}, it is invertible
over $\mathbf R$, so we may replace
$J$ by $L(z)$ and then by $-L(z)$; hence
$[\pm T]\,\partial L(z)=\partial L(z)$.

Any line on either factor is a
difference of generated lines as above.
A generated line there has a section
nonvanishing at all generic points, hence
regular as the curve is reduced, giving an effective
Cartier divisor. We obtain
\eqref{eq:auxinvariance} by products
and linearity. Also, a vector bundle
from $H_{\rm a}$ acts on $\Theta(z)$ by
its rank: on this smooth
curve a generic line in a nonzero
bundle extends to a line subbundle
with vector bundle quotient (intersect it with the bundle in
the generic vector space: on each
affine this is a submodule of a finite
module over a noetherian ring with torsion-free quotient; these
intersections localize and give
bundles by the DVR
description at every closed point); induct on the rank.

\subsection{Cancellation on exterior products}\label{sub:generic154-3}

\sectionopening{In this subsection, we use the $F_2$ identity of
Lemma~\ref{lem:auxgraphpowers} to compute the Euler pairing
of~\eqref{eq:auxtheta} with an exterior product.}

\begin{prop}\label{prop:auxzero}
For coherent sheaves $M,J$ on $C'$
and $H_{\rm a}$ respectively one has
\begin{equation}\label{eq:auxzero}
                  \chi_{X_{\rm a}}\big((M\boxtimes J)\Theta(z)\big)=0.
\end{equation}
In particular the conclusion holds
with $M_X(lH_X)$, $l\in\mathbf Z$, in place of $M\boxtimes J$.
\end{prop}
\begin{proof}
Fix $M,z$ and let $\omega(J)$ be
the left side, additive in $J$ since $M\boxtimes-$
is exact over $k$. The finite flat map $\Phi$ has degree
$L$ as in Section~\ref{sec:auxmanymaps}.

The base change $F_2$ satisfies
\[
               (F_2)_*(M\boxtimes J)=M\boxtimes\Phi_*J
\]
on product
charts, where the projection formula with vector
bundles also holds
by restriction of scalars. Thus by
finite pushforward,~\eqref{eq:auxlineeigen}
and~\eqref{eq:auxodd},
\[
                        \omega(\Phi_*J)=-q\,\omega(J).
\]
Each point class is $\Phi_*$-periodic, so $\omega$ vanishes on it. Modulo
point classes any coherent sheaf on
the smooth curve has class equal to
its generic rank times the structure
class. Indeed take generic basis
sections after high twisting to get
a map from the sum of that many
copies of a common negative twist
to $J$.

Both errors have finite
support, hence are sums of point
classes, and the twist
has no effect modulo point classes
by the divisor sequence. Since
$\Phi_*$ multiplies the generic rank
by $L$, $(L+q)\omega(J)=0$. The last assertion follows
from~\eqref{eq:auxexterior}.
\end{proof}

The exterior structure is used in
this calculation: a single line
difference need not kill coherent
classes supported on curves.

\section{The graph pairing on each component}\label{sec:auxpair}

\sectionopening{In this section, we show that the graph classes of
Section~\ref{sec:auxgraphline} contain a common orthonormal system for the
forms on all components.}

Let $X_\alpha=C_\alpha\times H_{\rm a}$
and write $A=A_C$ also for its
pullback on $C_\alpha$ and on the
products. Vertical fibres are copies
of $H_{\rm a}$. We prove positivity on the span of
the $L_{\alpha i}$ by direct cohomology.

\subsection{A relative calculation}\label{sub:generic155-1}

\sectionopening{In this subsection, we give the fibrewise vanishing and
generation bounds used here and in Section~\ref{sec:auxgeneration}.}

\begin{lemma}\label{lem:auxrelative}
Let $Y$ be $C'$ or $C_\alpha$, let
$\pi_1:Y\times H_{\rm a}\to Y$ be
projection and let $J$ be a line on
the product of degree $b d_H$ on
every closed vertical fibre, $b\ge q-1$.
Then $V=\pi_{1*}J$ is a vector bundle.
Its formation commutes with arbitrary
base change, and for every coherent
$T$ on $Y$
\begin{equation}\label{eq:auxcurvepush}
          H^i(Y\times H_{\rm a},J\otimes\pi_1^*T)
                      =H^i(Y,V\otimes T).
\end{equation}
If $b\ge q$, the natural map
$\pi_1^*V\to J$ is onto.
\end{lemma}
\begin{proof}
For a line $J_y$ on a closed vertical
fibre, $H^1(J_y)=0$: on
$H_{\rm a}$ use duality
\cite[Lemma 4.1(5)--(6), tag 0BS2, p.~7]{Cur}
and~\eqref{eq:hermcanonical}; the
dual is $H^0$ of a line of
degree $(q-2-b)d_H<0$, which is zero.
For $b\ge q$ the same holds
after subtracting any point, so
$J_y$ is generated by its sections
(evaluation sequence).

Over an affine open of $Y$ with ring
$R$ take the two-chart complex for
the $H_{\rm a}$ coordinate of the
product. Its two terms are $R$-flat, since the sections on each affine
product are projective over its ring, which is $R$-flat; they commute
with arbitrary base change and
tensor with $R$-modules. Both cohomology
modules are finite
over $R$ by the finite pencil of
$H_{\rm a}$ and
\cite[Lemma 14.1(3), tag 01YS, p.~35]{COH}
on the relative projective line over
the noetherian affine base.

The cokernel
vanishes on closed fibres by the above and right exactness, hence
is zero by Nakayama's lemma. So
the kernel is flat (exact
sequence with flat middle and last
terms), commutes with arbitrary
tensor over $R$, and, being finite flat,
is locally free: over a local
ring, a lift of a residue field basis generates, and the kernel of this
presentation is finite and reduces to
zero by flatness, hence is zero.

This gives base change
and, with an affine cover of $Y$,~\eqref{eq:auxcurvepush}.
Generation on each closed vertical
fibre gives the last assertion by
Nakayama's lemma, the schemes being of finite type over $k$.
\end{proof}

\subsection{The quadratic coefficient}\label{sub:generic155-2}

\sectionopening{In this subsection, we extract a bilinear form from the Euler
characteristic and use Lemma~\ref{lem:auxrelative} to determine its sign on
the graph classes.}

On $X_\alpha$ set
\[
         B_\alpha(I,J)=\chi(I+J)-\chi(I)-\chi(J)+\chi(0)
\]
for lines $I,J$; it is $\chi(\Delta_I\Delta_J)$, hence symmetric
and bilinear by~\eqref{eq:auxnilclasses}, and
unchanged by a
common twist of all four terms. Hence
\begin{equation}\label{eq:auxquadratic}
        \chi(T+I)=\chi(T)+\lambda_T(I)+\tfrac12 B_\alpha(I,I)
\end{equation}
for each fixed line $T$, with
$\lambda_T$ additive (subtract the
quadratic term and take second differences).

For a smooth integral divisor $D$,
$B_\alpha(D,J)=\deg J|_D$:
the two divisor exact sequences
give
\[
   B_\alpha(D,J)=\chi(\mathcal O_D(D)\otimes J|_D)-\chi(\mathcal O_D(D)),
\]
and on the
smooth integral curve $D$ a line is $\mathcal O(\text{divisor})$, while adding or removing a closed point
changes $\chi$ by $\pm1$. With additivity over fibres with
multiplicities this
also computes the pairing with a line
pulled back from either curve. Thus
\[
          B_\alpha(A,A)=B_\alpha(B_H,B_H)=0,\qquad
                      B_\alpha(A,B_H)=d_\alpha d_H .
\]
Each $L_{\beta i}$ has degree zero on
the fibres in both directions, hence
pairs to zero against either pulled
back line.

In this section $L(x)$ denotes the
formal linear combination of the
lines also for real $x$, used in the
bilinear form extended by linearity.
Set
\begin{equation}\label{eq:auxgram}
          G_\alpha(x,y)=
             -\frac{B_\alpha(L(x),L(y))}{d_\alpha d_H}.
\end{equation}
$G_\alpha$ is positive semidefinite
(compare the Hodge index theorem and Weil's method in \cite{Har77}).
For integral $x$ and
$j\ge1$ consider
\[
                       jL(x)-A+qB_H .
\]
Its degree on every horizontal fibre
is $-d_\alpha<0$, so $H^0=0$ (the
restrictions vanish and the product
is reduced, $k=\bar k$). Its vertical degree is
$q d_H$, so $H^2=0$ by Lemma~\ref{lem:auxrelative}, as $C_\alpha$
has an affine two-chart cover via
the finite pencil. Thus $\chi\le0$; dividing
by $j^2$ in~\eqref{eq:auxquadratic}
and letting $j\to\infty$ gives
$B_\alpha(L(x),L(x))\le0$, and scaling
and continuity extend this to real
$x$.

\subsection{The number of independent directions}\label{sub:generic155-3}

\sectionopening{In this subsection, we bound the inner products of distinct
normalized graphs and deduce a lower bound for the rank
of~\eqref{eq:auxgram}.}

Let $f,g$ be distinct maps from the
block indexed by $\alpha$, restricted
to $C_\alpha$, both of degree
$\delta_\alpha$. The normal line
calculation in Section~\ref{sec:auxgraphline}
and~\eqref{eq:hermcanonical} give
\[
            B_\alpha(\Gamma_f,\Gamma_f)=
                                -(q-2)d_H\delta_\alpha .
\]
$\Gamma_f$ pairs to $\delta_\alpha$ with each
compensating line of $D_f$ or $D_g$; a first-factor
compensation pairs to $\delta_\alpha$ with a second-factor
one and to $0$ with a first-factor one;
and $B_\alpha(\Gamma_f,\Gamma_g)\ge0$, since the
canonical section of $\Gamma_f$ restricts to a nonzero section
on $\Gamma_g$. Hence
\begin{equation}\label{eq:auxgraphbound}
 \begin{aligned}
           B_\alpha(D_f,D_f)
                    &=-((q-2)d_H+2)\delta_\alpha
                              =-q(q-1)\delta_\alpha,\\
           B_\alpha(D_f,D_g)&\ge-2\delta_\alpha .
 \end{aligned}
\end{equation}

\begin{remark}\label{rm:auxgenerictorsion}
The closed fibre qualification
in Section~\ref{sec:auxgraphline} is necessary:
on the generic vertical fibre over $C_\alpha$
the line $D_f$ for an active map has infinite
order. Suppose $bD_f$, $b>0$,
were trivial there. A nonzero generic section
extends after twisting by a divisor from
$C_\alpha$: cover the product
over an affine open of $C_\alpha$ by finitely
many affine charts and clear the denominators
of the section from the base. The sections
agree on overlaps by integrality. At each of
the finitely many missing points the same
argument with a local parameter gives a
finite pole bound, hence the twist.

If the resulting section vanishes on a whole
closed vertical fibre, divide by its Cartier
equation, subtracting that fibre from the
twist. This terminates, since on
a closed horizontal fibre where the initial
section is nonzero (one exists, as the nonvanishing
open has a closed point) the degree drops by one
at each step and stays nonnegative. The final
section restricts to a nonzero section of
a degree zero line on every closed vertical
fibre, so is invertible. Thus
$bD_f$ is pulled back from the first factor and
pairs to zero with $D_f$, contrary
to~\eqref{eq:auxgraphbound}.
\end{remark}

Pass to the Euclidean quotient by
the radical of $G_\alpha$. The
$m$ coordinate vectors in the
block of $\alpha$ have nonzero images whose normalizations have pairwise
inner products $\le$
$2/(q(q-1))<1/2$, by~\eqref{eq:auxgraphbound}
and the common multiplier $q$ in
\eqref{eq:auxcompensate}, hence mutual
distances $>1$. So the open balls of radius $1/2$ about
these $m$ unit vectors are disjoint
inside the ball of radius $3/2$ about
$0$, and if the quotient has dimension
$r$, comparing volumes
gives $3^n=m\le 3^r$, i.e.\ $r\ge n$.

All other blocks map to zero in this
quotient by~\eqref{eq:auxcompensate}.
Choose representatives of $n$ orthonormal
vectors in the block of $\alpha$, for
each $\alpha$, and add the representatives
of the same index over $\alpha$, to get $a_1,\ldots,a_n$ with
\begin{equation}\label{eq:auxdirections}
        G_\alpha(a_i,a_j)=\mathbf1_{i=j}
                        \quad\text{for every }\alpha .
\end{equation}
Put $a(v)=\sum_i v_i a_i$ ($v\in\mathbf R^n$). Then
\[
 \sup_{\|v\|\le1}\max_{\alpha,i}|a(v)_{\alpha i}|
      \le\max_{\alpha,i}
        \Big(\sum_{j=1}^n |(a_j)_{\alpha i}|^2\Big)^{1/2}
      <\infty ,
\]
a bound that may depend on the construction.

\section{Mixed Euler values and integral representatives}\label{sec:auxmixed}

\sectionopening{In this section, we express the Euclidean inner product using
the classes of Section~\ref{sec:auxodd} and then represent those classes by
real linear combinations of classes of line bundles.}

\subsection{The component formula}\label{sub:generic156-1}

\sectionopening{In this subsection, we compute the mixed Euler characteristic
component by component in the coordinates of~\eqref{eq:auxdirections}.}

\begin{prop}\label{prop:auxmixed}
For any coherent sheaf $T$ on $X_{\rm a}$
of generic ranks $s_\alpha$ and real
arrays $x,y$ we have
\begin{equation}\label{eq:auxmixed}
 \begin{aligned}
   \chi_{X_{\rm a}}\big(T\Theta(x)\Theta(y)\big)
        &=\frac1{d_H^2}\sum_\alpha s_\alpha
                                 B_\alpha(L(x),L(y))\\
        &=-\frac1{d_H}\sum_\alpha s_\alpha d_\alpha G_\alpha(x,y).
 \end{aligned}
\end{equation}
In particular for all $v,w\in\mathbf R^n$
and every integer $l$,
\begin{equation}\label{eq:auxsignedpair}
     \chi_{X_{\rm a}}\big(M_X(lH_X)\Theta(a(v))\Theta(-a(w))\big)
                         =e_*\langle v,w\rangle .
\end{equation}
\end{prop}
\begin{proof}
It suffices to prove~\eqref{eq:auxmixed}
for integral arrays. Let $\nu$ be
the finite map from the disjoint union
of the $X_\alpha$ induced by normalization
on the first factor, an isomorphism
on a dense open of each component; so
the kernel and cokernel of
$T\to\nu_*\nu^*T$ have support
of dimension $\le1$. By
\eqref{eq:auxnilclasses}--\eqref{eq:auxodd}
they are killed by the two differences,
so we can compute on the disjoint
union by finite projection (no exactness of $\nu^*$ is used).

On each $X_\alpha$ select a generic
basis of the pulled back sheaf from
high generating sections in a projective
embedding, giving a generic isomorphism from a
sum of $s_\alpha$ copies of a line. Both
errors drop out as before, and the
common twist of the copies has no
effect by~\eqref{eq:auxnilclasses}.
Now $\partial L(x)\partial L(y)$
evaluates on one copy to
$4 B_\alpha(L(x),L(y))$ by~\eqref{eq:auxodd}.
Using the two factors $1/(2d_H)$
gives~\eqref{eq:auxmixed}.
Apply~\eqref{eq:auxdirections} and
\eqref{eq:auxrank} to obtain
\eqref{eq:auxsignedpair}; the sign of
$-a(w)$ compensates
the sign in the component formula.
\end{proof}

\subsection{Rounding in the additive group}\label{sub:generic156-2}

\sectionopening{In this subsection, we use the Frobenius action
in~\eqref{eq:auxlineeigen} to express a real direction as a weighted sum over
nearby lattice points.}

The arrays $a(v)$ need not be integral;
we need representatives of
$\Theta(a(v))$ of weighted
width bounded independently of $n$. Fix $n$, all auxiliary curves
and the $a_i$. Choose
a positive even integer $u$ and put
\begin{equation}\label{eq:auxroundconstants}
        \sigma=q^u,\qquad R=\sigma^2,\qquad
             \Psi_H=\Phi^u,\qquad F=1\times\Psi_H.
\end{equation}
The use of $F$ as a map is local to
the surface calculation. It is finite
flat of rank $R$ by base change from
$H_{\rm a}$, so $F_*$ is
exact and preserves vector bundles.
Over an affine base the latter follows
by taking a direct summand of a finite
free module over the finite locally
free algebra.

Since $u$ is even,~\eqref{eq:auxlineeigen}
and~\eqref{eq:auxodd} give
$F^*\partial L(x)=\sigma\partial L(x)$.
By the projection formula,
\[
       \sigma F_*\partial L(x)=F_* F^*\partial L(x)
                      =[F_*\mathcal O_{X_{\rm a}}]\partial L(x)
                      =R\partial L(x).
\]
The last equality holds by
Section~\ref{sec:auxodd}, as this
bundle is pulled back from $\Psi_{H*}\mathcal O_{H_{\rm a}}$
(tensor on affine
product charts).

For a real array $x$ round each
coordinate $b+t$ ($b\in\mathbf Z$,
$0\le t<1$) of $\sigma x$ to $b,b+1$ with probabilities
$1-t,t$, independently; let $z$ be the outcome of this finite product
distribution. Thus
\[
          \|z-\sigma x\|_\infty\le1,\qquad
                           \mathbf E_x z=\sigma x .
\]
With $U(M)=F_*\mathcal O_{X_{\rm a}}(M)$,
additivity before the pushforward
gives
\begin{equation}\label{eq:auxround}
               \Theta(x)=\frac1{2d_H R}\,
                 \mathbf E_x\big([U(L(z))]-[U(-L(z))]\big).
\end{equation}

Indeed the numerator on the right
is $F_*\partial L(\sigma x)=R\partial L(x)$, in $K^0(X_{\rm a})\otimes\mathbf R$.
So \eqref{eq:auxround} applies to
any additive evaluation of
bundles; for a unit linear
combination of the directions we
round the combined array directly, and
for a product of two such classes
we use independent roundings (no correlation
of the two integral arrays is needed).

\section{Uniform generation after rounding}\label{sec:auxgeneration}\label{part:generic25}

\sectionopening{In this section, we establish uniform generation and
vanishing for the integral line bundles occurring in~\eqref{eq:auxround} and
their multiples by two and three.}

We give quantitative bounds for
presenting the bundles in
\eqref{eq:auxround}. The twist and
exponent of the matrix tests must
be fixed before $n$; the power in
\eqref{eq:auxroundconstants} may be
chosen after the surface and directions, but must work for every
rounding needed for the unit ball.

\begin{prop}\label{prop:auxgeneration}
Use the constants
\[
           m_1=d_H-2,\qquad m_2=3d_H-1,\qquad m_3=5d_H-1 .
\]
For every sufficiently large even $u$
the following holds simultaneously.
Suppose $\|v\|\le1$, $z$ is integral
with $\|z-\sigma a(v)\|_\infty\le1$,
$1\le j\le3$, and $M=\pm jL(z)$.
Then
\begin{equation}\label{eq:auxgeneration}
     \mathcal O_{X_{\rm a}}(M+m_j R A+q B_H)
                            \quad\text{is generated by sections},
\end{equation}
and
\begin{equation}\label{eq:auxroundedvanish}
 \begin{aligned}
           H^{>0}(X_{\rm a},M+xA+yB_H)&=0\\
        \text{for}\qquad x&\ge m_j+1+2d_H,\qquad y\ge(3q+1)R .
 \end{aligned}
\end{equation}
\end{prop}

\subsection{Generation through the normalization}\label{sub:generic157-1}

\sectionopening{In this subsection, we use the conductor to pass from
sections on the normalization to sections on the surface in
Proposition~\ref{prop:auxgeneration}.}

Let $\nu_\alpha:C_\alpha\to C'$ be
the component maps. Choose effective
divisors $T_\alpha$ on the smooth
curves with
\begin{equation}\label{eq:auxconductor}
       \bigoplus_\alpha\nu_{\alpha *}\mathcal O_{C_\alpha}(-T_\alpha)
                               \ \subset\ \mathcal O_{C'}
\end{equation}
and finite-support quotient. Indeed
the normalization
algebra modulo $\mathcal O_{C'}$ has finite
length; take a divisor on the pencil
containing the images of its support; the ideal of a high multiple of
its pullback, which is Cartier on
$C'$ and on all components (they dominate the pencil), annihilates that
quotient and pulls back to suitable
$T_\alpha$.

On $X_\alpha$ take
\[
                      J_\alpha=M-A-T_\alpha+qB_H
\]
and let $V_\alpha$ be its direct image
on $C_\alpha$, a vector bundle
with the same cohomology by
Lemma~\ref{lem:auxrelative}, with no sections by horizontal negativity
as before. Therefore
\[
                   h^1(C_\alpha,V_\alpha)
                             =-\chi_{X_\alpha}(J_\alpha).
\]
Put $T=-A-T_\alpha+qB_H$ on this component.

Let $\Lambda_T$ be the linear extension to
real arrays of $x\mapsto\lambda_T(L(x))$
in~\eqref{eq:auxquadratic}. Put
\[
 \begin{aligned}
 E_\alpha&=\max_{\|\xi\|_\infty\le1}
                      \sqrt{G_\alpha(\xi,\xi)},&
 H_\alpha&=\max_{\|v\|\le1}
                      |\Lambda_T(a(v))|,&
 H'_\alpha&=\max_{\|\xi\|_\infty\le1}
                      |\Lambda_T(\xi)|.
 \end{aligned}
\]
These are finite for the fixed
curves and directions. For
$z=\sigma a(v)+\xi$ as in the proposition,
\eqref{eq:auxdirections} and the triangle
inequality on the Euclidean quotient give
$\sqrt{G_\alpha(z,z)}\le\sigma+E_\alpha$.
Thus~\eqref{eq:auxquadratic} and
\eqref{eq:auxgram} give
\begin{equation}\label{eq:auxquadraticbound}
 h^1(C_\alpha,V_\alpha)
 \le|\chi(T)|+j(\sigma H_\alpha+H'_\alpha)
     +\tfrac{j^2}2 d_\alpha d_H(\sigma+E_\alpha)^2.
\end{equation}

We choose $u$ even with $R\ge2q+3$ and
the right side strictly smaller than
$m_j R d_\alpha+\chi(\mathcal O_{C_\alpha})$
for all $\alpha$ and $j\le3$; every sufficiently large even
$u$ works, since $m_j>j^2d_H/2$, $d_\alpha>0$
and $R=\sigma^2$.

Suppose $H^1(C_\alpha,V_\alpha(m_j R A))$
is nonzero. By
\cite[Lemma 4.1(5)--(6), tag 0BS2, p.~7]{Cur}
on this smooth projective curve
there is a nonzero map
\[
       \mathcal O_{C_\alpha}(m_jR A)
                  \longrightarrow V_\alpha^\vee
                                    \otimes\Omega^1_{C_\alpha/k}.
\]
It is injective (a line into a bundle on
an integral curve). The source has
$\ge m_j R d_\alpha+\chi(\mathcal O_{C_\alpha})$
sections ($\chi$ computed by
adding points), the target
$h^1(C_\alpha,V_\alpha)$ by
the same duality, contradicting
\eqref{eq:auxquadraticbound} and the
choice of $u$. So $H^1(C_\alpha,V_\alpha(m_jRA))=0$ on all components for every
rounding in the proposition.

Let
\[
           V_y=\pi_{1*}\mathcal O_{X_{\rm a}}(M+yB_H)
                              \qquad(y\ge q-1)
\]
on $C'$. Tensor~\eqref{eq:auxconductor}
by $V_q((m_jR-1)A)$. By the base change in
Lemma~\ref{lem:auxrelative} and
the projection formula its left side
is $\bigoplus_\alpha\nu_{\alpha*}V_\alpha(m_jR A)$, and the quotient
has finite support. Therefore
\[
                H^1(C',V_q((m_jR-1)A))=0 .
\]
Hence $V_q(m_jR A)$ is
generated by sections: restriction to any pencil fibre is
onto on sections (exact sequence of that Cartier fibre), the
fibre is finite affine, so the
restriction is generated, and apply Nakayama's
lemma at each closed point.
Pull back and use the evaluation part
of Lemma~\ref{lem:auxrelative} to get
\eqref{eq:auxgeneration}.

\subsection{Descent to a fixed first twist}\label{sub:generic157-2}

\sectionopening{In this subsection, we apply Frobenius pullback
and~\eqref{eq:cuttransfer} to obtain the vanishing
in~\eqref{eq:auxroundedvanish} with a lower bound for $x$ independent of
$u$.}

Pull the generated line of
\eqref{eq:auxgeneration} back by
$F=F_2^u$. The resulting generated
line is
\[
                    J=\sigma M+m_j R A+qR B_H
\]
by~\eqref{eq:auxlineeigen}. We claim
that for $b\ge(2q+1)R$ the vector
bundle
\[
                         W_b=\pi_{1*}\mathcal O(J+bB_H)
\]
is generated. On a given closed
vertical fibre choose two combinations
of the generating sections of $J$
with no common zero there (a nonzero restriction,
and a second section avoiding its finitely many zeros).
The corresponding two-section
sequence there, twisted to end in
$J+b B_H$, is
\[
              0\longrightarrow\mathcal O(-J+bB_H)
                 \longrightarrow\mathcal O(bB_H)^2
                 \longrightarrow\mathcal O(J+bB_H)
                 \longrightarrow0 ,
\]
with all terms restricted to the
fibre. The first degree is
$(b-qR)d_H>(q-2)d_H$, so its
$H^1$ vanishes by the same duality.
Every section of $bB_H$ on the fibre
comes from the second factor. Thus
global product sections span the
sections there. Base change and
Nakayama's lemma prove the claim.

If $a'\ge R$ and $u$ is sufficiently
large, then
\[
                        H^1(C',W_b(a'A))=0 .
\]
Indeed twist a finite free generating
sum for $W_b$ by $a'A$ and use
Proposition~\ref{prop:cutregular} ($a'\ge2q+3$) and
$H^2=0$ on the curve for the kernel.

Now take $x,y$ in~\eqref{eq:auxroundedvanish}
and put
\[
                    a'=(x-2d_H-m_j)R,\qquad b=y-qR ,
\]
which satisfy the bounds just used. The line
\[
             J+a'A+bB_H=\sigma M+(x-2d_H)R A+yB_H
\]
is the pullback of $M+(x-2d_H)A+yB_H$
by $F_1^u$, using the other identity
of~\eqref{eq:auxlineeigen}; $F_1^u$ is
base change by absolute $R$-power
on $C'$, using the prime-field model
of $H_{\rm a}$ (on affine charts: absolute power
on the base ring, the
prime-field presentation of the
other factor unchanged), which gives
the pullback square for $\pi_1$.

Lemma~\ref{lem:auxrelative} therefore
identifies $W_b(a'A)$ with the absolute
$R$-power pullback of $V_y((x-2d_H)A)$.
Using~\eqref{eq:cuttransfer} for this
bundle gives
\[
                       H^1(C',V_y(xA))=0 .
\]
Lemma~\ref{lem:auxrelative} and the
two-chart cover of $C'$ give
\eqref{eq:auxroundedvanish}, proving Proposition~\ref{prop:auxgeneration}.
\hfill$\square$

\section{Bounded matrices for the right tests}\label{sec:auxright}

\sectionopening{In this section, we realize the integral representatives of
Section~\ref{sec:auxmixed} by matrices whose total weighted width is
independent of the dimension.}

Choose the even integer $u$ as in
Proposition~\ref{prop:auxgeneration}
(enlarged below), allowing every
$z$ there. For each of the six coordinates
in~\eqref{eq:auxsix} we construct a map $r_j$ below; on the right the two involving
$\mathfrak a t$ are zero. Write
\[
             H_R=F^*H_X=A+RB_H,\qquad
                   U'=F_*\mathcal O_{X_{\rm a}} .
\]
All twists on the surface in this
section are multiples of $H_X$ unless
the divisor is shown.

\subsection{Embeddings with prescribed compositions}\label{sub:generic158-1}

\sectionopening{In this subsection, we explain how maps whose composites are
powers of the coordinates in~\eqref{eq:auxsix} give equations for the image
of a bundle.}

Suppose $P,Q$ are bundles on the
surface and
\[
          i:P\longrightarrow Q(t),\qquad
          r_j:Q(t)\longrightarrow P(c),\qquad
                           r_j i=z_j^c\,1_P
\]
are bundle maps (the scalar coordinate $z_j$ is unrelated
to the array $z$). Such
$i$ is locally split, as at every
point some $z_j$ is invertible.
If $i':Q\to Q'(t')$ and $r'_j:Q'(t')\to Q(c')$
satisfy the same conditions with exponent $c'$, use
$i'(t)i$ and $r_j(c')r'_j(t)$, with composite $z_j^{c+c'}$ on $P$:
twist $t+t'$ and exponent $c+c'$.

For $Q=\mathcal O^{w}$ this gives
the matrices $E_j=i(c)r_j$ viewed
as maps from $Q(t)$ to $Q(t+c)$.
Then $E_j E_k=z_j^c E_k$ (twists
understood), and $z_j^{-c}E_j$ on
$D_+(z_j)$ is the projector onto $i(P)$. We will
have $c,2c\ge 2q+3$, so these matrices
and the relations are defined over
the graded right algebra
$\mathcal R_n$ by Section~\ref{sec:auxalgebras}.

Their solution on the right algebra
of $\mathbf P^5$ is the finite direct
image of $P$, with the extension by
zero already described: on a
coordinate affine the module is
the module on its finite inverse image, with the
projector just
computed. So finite direct image
takes vector bundles to locally
finite projective right modules,
respects short exact sequences, and
induces a linear map
on the groups of
Section~\ref{sec:orderedtests}.

\subsection{The line embedding}\label{sub:generic158-2}

\sectionopening{In this subsection, we apply
Proposition~\ref{prop:auxgeneration} to embed the direct image of each
rounded line bundle into three copies of a fixed twist of $U'$.}

Set
\[
                   b=3d_H,\qquad c'=16d_H,\qquad c''=2d_H .
\]
For $M=\pm L(z)$ the line $-M+bH_R$
is generated: apply
\eqref{eq:auxroundedvanish} to
$-M+(b-1)A+bR B_H$ ($b-1=m_1+1+2d_H$, $b\ge3q+1$);
then the direct image of the required
line is generated by
the pencil fibre argument of
Section~\ref{sec:auxgeneration},
and Lemma~\ref{lem:auxrelative} gives
generation on the vertical fibres.

Choose three sections with no common
zero as in Section~\ref{sec:auxodd}.
They embed $\mathcal O(M)$ into
$\mathcal O(bH_R)^3$. The multiplication
map of these three sections onto
$\mathcal O(c'H_R)$ has the Koszul
resolution with preceding terms,
starting with the nearest one,
\[
 \begin{gathered}
              \mathcal O(M+13d_H H_R)^3,\qquad
              \mathcal O(2M+10d_H H_R)^3,\qquad
              \mathcal O(3M+7d_H H_R).
 \end{gathered}
\]
The second has vanishing $H^1$ and
the third vanishing $H^2$ by
\eqref{eq:auxroundedvanish} since
$m_2+1+2d_H=5d_H$ and
$m_3+1+2d_H=7d_H$.

Hence the map
from the first displayed term is
surjective on sections (two
short exact sequences). Lift each
$(F^*z_j)^{c'}$ to a triple of sections, defining
$\mathcal O(bH_R)^3\to\mathcal O(M+c'H_R)$
whose composite with the embedding
is multiplication by $(F^*z_j)^{c'}$.
Finite pushforward by $F$ and
the projection formula give
an embedding
\[
                    U(M)\ \lhook\joinrel\longrightarrow\
                                   U'(b)^3
\]
with maps $r_j$ of exponent $c'$.

\subsection{The second embedding}\label{sub:generic158-3}

\sectionopening{In this subsection, we bound the number of line summands
needed to embed $U'$ and lift the coordinate powers needed
for~\eqref{eq:auxrightcost}.}

Let $U_0=\Psi_{H*}\mathcal O_{H_{\rm a}}$,
a rank $R$ bundle with pullback $U'$, and $V=U_0^\vee(qB_H)$. Then
\begin{equation}\label{eq:auxdualbound}
     H^1(H_{\rm a},U_0^\vee(lB_H))=0\qquad(l\ge q-1).
\end{equation}
Indeed by duality
\cite[Lemma 4.1(5)--(6), tag 0BS2, p.~7]{Cur},
\eqref{eq:hermcanonical} and finite
projection, its dual is
$H^0(H_{\rm a},\Psi_H^*((q-2-l)B_H))$,
zero by negative degree. Since $H^1(V(-B_H))=0$, $V$
is generated (restriction to pencil
fibres).

By the same duality
for $U_0(-2B_H)$ and the finite
projection formula, $N'=h^0(V)$ satisfies
\begin{equation}\label{eq:auxwidthbound}
\begin{aligned}
 N'&=h^1(H_{\rm a},U_0(-2B_H))
    =h^1(H_{\rm a},\mathcal O(-2R B_H))\\
   &=\sum_{i=0}^{q}(2R+i-1)
    =d_H\left(2R+\frac{q-2}{2}\right)
    \le R d_H^2 .
\end{aligned}
\end{equation}
Here the monic pencil basis gives the
twists $-2R-i$ on $\mathbf P^1$, and we use
\cite[Lemma 8.1, tag 01XT, p.~16]{COH}.
Choose a basis and let $J_0$ be the
kernel in
\[
                 0\to J_0\to\mathcal O^{N'}\to V\to0 .
\]

We claim $H^1(J_0((q-1)B_H))=0$.
For $l\ge1$, $(Z_H,Y_H)$ maps
$H^0(V((l-1)B_H))^2$ onto
$H^0(V(lB_H))$, since the pencil exact
sequence has left term $V((l-2)B_H)$
with $H^1=0$ by~\eqref{eq:auxdualbound}.
Iterating, the
evaluation is onto on sections in
twist $(q-1)B_H$; as the middle
term has $H^1=0$, the claim follows.

Thus $J_0(qB_H)$ is generated by
the pencil fibre argument, and
\[
                  H^1(J_0\otimes U_0((c''-q)B_H))=0
\]
by tensoring a generating sum with
$U_0((c''-2q)B_H)$: here
$c''-2q=2$, $H^1(U_0(2B_H))=H^1(\mathcal O(2R B_H))$ by
finite projection, zero for large $u$, and $H^2=0$ on the
curve.

Dualizing the evaluation and twisting
gives $U_0\hookrightarrow\mathcal O(qB_H)^{N'}$.
Tensoring the original evaluation
with $U_0((c''-q)B_H)$ shows that
maps from this free sum of twists
to $U_0(c'' B_H)$ restrict onto all
maps $U_0\to U_0(c'' B_H)$ by the
just proved vanishing. Lift the
multiplications by $Z_H^{c''}$ and
$Y_H^{c''}$. On $C'$ use the embedding
by the $q$-th powers of the two pencil
sections into $\mathcal O(qA)^2$,
and for each $r_j$ project onto the corresponding entry
and multiply by the corresponding
$(c''-q)$-th power. Take the exterior
product of these embeddings and the
corresponding products of the maps $r_j$, taking
$r_j=0$ for each zero coordinate. This embeds $U'$ into
$\mathcal O(qH_X)^{2N'}$ with exponent
$c''$ for the six coordinates.

\subsection{Uniform bounds for the right matrices}\label{sub:generic158-4}

\sectionopening{In this subsection, we combine the two embeddings and sum
their widths with the coefficients in~\eqref{eq:auxround}.}

\begin{lemma}\label{lem:auxrightmatrices}
Fix $n$. For every sufficiently large even $u$, every
$\|v\|\le1$ and every integral $z$ with
$\|z-\sigma a(v)\|_\infty\le1$, the finite direct image of
$U(M)$, $M=\pm L(z)$, extended by zero as above, is the
solution of a matrix test $\rho$ with
\begin{equation}\label{eq:auxrightcost}
    t_R=4d_H-1,\qquad C_R=18d_H,\qquad
                    w_R=6N'\le 6R d_H^2
\end{equation}
as twist, exponent and width, respectively.
\end{lemma}
\begin{proof}
Compose the embedding into $U'(b)^3$ with the twist
by $b$ of three copies of the embedding of $U'$.

The twist is $b+q=4d_H-1$, the exponent of the reverse composites
$c'+c''=18d_H$ for each coordinate, and the target has
$6N'$ summands, so~\eqref{eq:auxwidthbound} gives the
width bound. Proposition~\ref{prop:auxgeneration} and the
bounds for $U'$ allow a common choice of $u$ for both
signs and all such $v,z$.
\end{proof}
By Lemma~\ref{lem:auxrightmatrices} we may use these
tests to represent $\vartheta(v)$, defined as the image of
$\Theta(a(v))$ under finite direct image and extension by
zero.

Both functors are exact, so $\vartheta$ is linear, and
by~\eqref{eq:auxround} the unit ball
satisfies~\eqref{eq:directionrepresentative}
with
\begin{equation}\label{eq:auxomegar}
        \mathcal T_R=\{(t_R,C_R)\},\qquad
                               \Omega_R=6d_H .
\end{equation}
Indeed by~\eqref{eq:auxwidthbound} the
absolute weighted width is at most
\[
 \frac{2w_R}{2d_H R}
       =12+\frac{3(q-2)}{R}<13<6d_H ,
\]
since the probabilities sum to one and
$R=q^{2u}$, $u>0$ even.
So the constants in
Proposition~\ref{prop:orderedcharge}
are independent of $n$
at this step.

\section{The matrix lift to the left algebra}\label{sec:auxleft}

\sectionopening{In this section, we lift the tests of
Section~\ref{sec:auxright} to the matrix order and compute the correction to
the class of each solution.}

The lifted matrices must satisfy their identities over the
order itself and recover the prescribed classes on the common
module. We work on the chosen finite
component. Denote the sheaves on
$\mathbf P^5$ of $D_*,I_*,E_*,\mathcal L_n,
\mathcal R_n$ by
$\mathscr D,\mathscr I,\mathscr E,\mathscr L,
\mathscr R$ in this section.
In particular $\mathscr E=\mathscr D/\mathscr I$.

\subsection{Homogeneous lifts}\label{sub:generic159-1}

\sectionopening{In this subsection, we use the blocks
in~\eqref{eq:auxliftpair} to construct matrices over the order whose products
satisfy the required identities before reduction.}

Take the right matrices $E_i$ of
Section~\ref{sec:auxright}, of common
twist $t=t_R$, exponent $c=C_R$
and width $w=w_R$. Write $\phi$ also
for the map $\mathcal R_n\to E_*$
given by~\eqref{eq:thickactions}.
We may lift the entries of $\phi(E_i)$
in degree $c$ directly to matrices
$f_i$ over $D_*$, since $c\ge3$ and
the map onto $E_*$ is surjective in
this degree. Use
\begin{equation}\label{eq:auxliftpair}
        A_i=\begin{pmatrix}z_i^c 1\\z_i^c 1-f_i\end{pmatrix},
                 \qquad B_i=(f_i,\ z_i^c 1).
\end{equation}
Here $1$ is the width $w$ identity and the $z_i$ are those of $D_*$. Then
\[
         B_i A_i=z_i^{2c}1,\qquad
             (z_i^c 1-f_i) f_j\equiv0\pmod{I_*}.
\]
The second identity follows by reducing
and using the right test relation;
hence $A_i B_j$ has entries
in $\mathcal L_n$ after grouping into
two-by-two blocks. Define the lifted
matrix $\widehat E_j$ of size $6w$
over this algebra by
\[
             (\widehat E_j)_{ik}=
                 \begin{cases} A_i B_j&k=j,\\0&k\ne j,\end{cases}
                   \qquad 0\le i,k\le5 ,
\]
in blocks of size $w$. In
$\widehat E_i\widehat E_j$ only column
$j$ survives, with block $A_l B_i A_i B_j$
in position $l$, so
$\widehat E_i\widehat E_j=z_i^{2c}\widehat E_j$.
Use the parameters
\begin{equation}\label{eq:auxleftcost}
               t_L=t_R+C_R,\qquad C_L=2C_R,\qquad
                          w_L=6w_R .
\end{equation}
The lifted systems again extend by zero to the common
algebra.

\subsection{The image as a right module}\label{sub:generic159-2}

\sectionopening{In this subsection, we use~\eqref{eq:auxliftpair} to recover
a solution from its blocks and identify the kernel of reduction to the upper
left entry.}

Let $P_i=e_{ii}\mathscr L$ for the
two matrix units, so the two right ideals
are
\[
                    P_1=(\mathscr D,\mathscr D),
                    \qquad P_2=(\mathscr I,\mathscr D).
\]
Left multiplication
by $e_{12}$ identifies $P_2$ with a
submodule of $P_1$, with quotient
$\mathscr E$ acted on through the
upper left entry.

Write $\Pi$ for the right solution
of $(E_i)$ and
$\Pi_E=\Pi\otimes_{\mathscr R}\mathscr E$
via $\phi$, a submodule of
$\mathscr E(t)^w$ with the same test
equations modulo $\mathscr I$, as
the original embedding splits on each coordinate chart, also after tensoring.
Write $\widehat\Pi$ for the solution of $(\widehat E_j)$.

\begin{lemma}\label{lem:auxliftmodule}
For the homogeneous lift of $(E_i)$ constructed above,
the solution admits the following description as a right
$\mathscr L$-module. Reduction of $Y_1$ modulo $\mathscr I$
gives the surjection in the exact sequence below, where
$\Pi_E$ has the upper left action.
\begin{equation}\label{eq:auxliftimage}
 \begin{aligned}
      \widehat\Pi
        &\simeq\{Y=(Y_1,Y_2)\in P_1(t)^w:
                              \overline Y_1\in\Pi_E\},\\
      0\longrightarrow P_2(t)^w&\longrightarrow \widehat\Pi
                        \longrightarrow \Pi_E\longrightarrow0
                     \qquad\text{is exact}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
On $z_j\ne0$ the
equations for the six blocks $X_i$
give $X_i=A_iY$ with
$Y=z_j^{-2c}B_j X_j$, whose components
have entries in $\mathscr D$ and twist $t+c+c-2c=t$.
Conversely, given $Y$, the blocks
$A_iY$ solve the equations by
$B_jA_j=z_j^{2c}1$, provided that
they are in the order. That condition
is exactly
\[
                 (z_i^c1-\phi(E_i))\overline Y_1=0
                            \qquad(0\le i\le5)
\]
from the lower left entries; as $Y$ is
unique on every coordinate chart, this gives
the first description, which is right linear
since all matrix operations are
on the left. Reduction of $Y_1$
is onto $\Pi_E$ as $\mathscr D\to\mathscr E$ is onto, with kernel
$P_2(t)^w$.
\end{proof}

\subsection{Additivity for the lifted pairs}\label{sub:generic159-3}

\sectionopening{In this subsection, we prove that the correction in
Lemma~\ref{lem:auxliftmodule} cancels when we take the signed difference of
the two lifts.}

There is an additive map on the
group of locally finite projective
right $\mathscr R$-modules which,
on the classes of the indicated
columns, is given by
\begin{equation}\label{eq:auxleftadd}
             [\Pi]\longmapsto
                     [\widehat\Pi]-w[P_2(t)] .
\end{equation}
Its target is the group of locally finite
projective right $\mathscr L$-modules; this tracks
the terms outside the upper left
action.

For a locally finite projective
$\Pi$, the sheaf $\Pi_E$ is locally
a summand of a finite free
$\mathscr E$-module. It has a
resolution
\[
                      0\to Q_1\to Q_0\to\Pi_E\to0
\]
by locally finite projective right
$\mathscr L$-modules. First
surject onto it from a finite sum of
twists of $\mathscr L$, by coherence
over the scalar base on this finite
component and generation in high
twist by
\cite[Lemma 14.1(1), tag 01YS, p.~35]{COH},
then extend the generators by the
algebra action. To prove local
projectivity of the kernel, add
locally a presentation of the
complement of $\Pi_E$ to present
a free $\mathscr E$-module.

For the
complement use a finite free
$\mathscr L$-module, reduce to the free
$\mathscr E$-module and project.
Compare the enlarged presentation
with a direct sum of copies of
$P_2\to P_1\to\mathscr E$: the
fibre product of the surjections
has two locally split projections onto locally
projective modules, so the enlarged kernel, plus one locally projective
summand, is locally projective, hence so
is the original kernel. The
same comparison of two resolutions shows that $[Q_0]-[Q_1]$ is independent
of the resolution.

For a short exact sequence of the
$\Pi$'s, base change to $\mathscr E$
preserves exactness by local splitting.
In a resolution of the middle term
the preimage in $Q_0$ of the
first term is locally projective
by the same comparison, being the
kernel of the induced surjection onto
the last term; the resulting resolutions
of the two ends give additivity of
the alternating class. This construction
commutes with twist and gives precisely
\eqref{eq:auxleftadd} by~\eqref{eq:auxliftimage}.

Apply this lift to the two signs
in~\eqref{eq:auxround}, using $x=-a(v)$
for the left module. Since the widths
and twists agree within each pair,
the two contributions $w[P_2(t)]$ in~\eqref{eq:auxleftadd}
cancel.
Let $\mathcal W(v)$, $\|v\|\le1$, be the resulting real
combination of lifted tests. Its class in the group
of right modules over the left algebra
is linear in $v$ and, by~\eqref{eq:auxinvariance},
invariant under common scalar twists
(the individual solutions may change). By
\eqref{eq:auxomegar}--\eqref{eq:auxleftcost},
\begin{equation}\label{eq:auxomegal}
       \sum_\rho |\mathcal W(v)(\rho)|d_\rho\le36d_H,\qquad
          t_L=22d_H-1,\qquad C_L=36d_H .
\end{equation}
The sharper right width bound gives
$6\cdot13=78$ as an upper bound on
the left weighted width as well.
The exponent $C_L$ still enters
\eqref{eq:testcost}. We take $D=36d_H$
for every list of such combinations.

\section{The Euler pairing for the two columns}\label{sec:auxcolumns}

\sectionopening{In this section, we calculate the Euler pairing of the lifted
tests of Section~\ref{sec:auxleft} with a left module, first for the upper
left action and then in general.}

We retain the notation of Section~\ref{sec:auxleft}.

\subsection{The upper left action}\label{sub:generic160-1}

\sectionopening{In this subsection, we show that the solution for the upper
left action recovers the original tensor product with no additional twist, as
required in Section~\ref{sec:auxidentities}.}

If a left $\mathscr L$-module $N$
is acted on through the upper left
quotient $\mathscr E$, then
$P_2\otimes_{\mathscr L}N=e_{22}N=0$, and
right exactness in~\eqref{eq:auxliftimage}
gives canonically
\begin{equation}\label{eq:auxcornersolution}
     \widehat\Pi\otimes_{\mathscr L}N
        \simeq \Pi_E\otimes_{\mathscr E} N
        \simeq \Pi\otimes_{\mathscr R} N .
\end{equation}

On the right $N$ uses $\phi$. In
particular this applies both to $N_*$
and to any solution
$N_{\rho,l}=S_\rho(l)\otimes_{\mathscr R}N_*$
with $\mathscr E$ acting
on the second factor (well defined, as the
$\mathscr R$-action on $N_*$ factors
through $\phi$ into the commutative
$\mathscr E$). On
$\mathbf P^5$ such a right solution is
the finite direct image of
\begin{equation}\label{eq:auxcolumnbundle}
                        U(M_\rho)\otimes M_X(lH_X)
\end{equation}
for a test of Section~\ref{sec:auxright}
with signed line $M_\rho$: over each affine it is the
module tensor over the finite algebra,
by~\eqref{eq:auxexterior}, compatibly with
the remaining scalars. So
no additional twist $c$ occurs in
\eqref{eq:auxcornersolution}.

This can also be seen on
the finite equations. Suppose the
original entries on $N_*$ are sought
in degree $h\ge0$, including any extra
twist and the twist $t$ of the right
presentation. Write $Y$ for the column
with $w$ such entries. We allow an
additional right test on a separate
matrix index, commuting with this
one since the actions use the
commutative algebra $\mathscr E$.
The lifted entries $X_i$ are in
degree $h+c$ and the first equations
on them are
\begin{equation}\label{eq:auxliftsection}
          z_i^c \phi(E_j)X_j=z_j^{2c}X_i
                                        \qquad(0\le i,j\le5).
\end{equation}

This follows from the upper left entries
of the matrices in~\eqref{eq:auxliftpair}.
There is a bijection of the simultaneous
solutions given by
\[
                            X_i=z_i^c Y .
\]
It takes $\phi(E_j)Y=z_j^c Y$ into
\eqref{eq:auxliftsection}. Conversely
on $z_k\ne0$ let $Y=z_k^{-2c}\phi(E_k)X_k$.
Then~\eqref{eq:auxliftsection} gives
$X_i=z_i^cY$ for each $i$, determining
$Y$ uniquely there, so the local sections
glue; the product rule for the $E_j$
gives $\phi(E_j)Y=z_j^c Y$ on that
open even where $z_j$ vanishes, and
the second test commutes with these
formulas. By goodness in
nonnegative degrees all equations and the glued
section lie in the prescribed graded
terms of $N_*$. This proves
the bijection on kernels,
with no assumption on higher
cohomology.

\subsection{A general left module}\label{sub:generic160-2}

\sectionopening{In this subsection, we use Lemma~\ref{lem:auxliftmodule} and
the resolution of $\mathscr E$ to account for both the kernel and the
cokernel of multiplication by $e_{12}$.}

For a coherent left module $N$ on
this component we extend the notation
$e_{N(l)}$ by the same Euler formula
as in Section~\ref{sec:readproduct} (no sample bound is used):
the solution tensor is coherent by
local splitting, with finite cohomology by
\cite[Lemma 14.1(3), tag 01YS, p.~35]{COH}.
Let $T_1,T_0$ be
the kernel and cokernel
of
\[
                       e_{12}:e_{22}N\longrightarrow e_{11}N .
\]
These are $\mathscr E$-modules.
For $a\in\mathscr I$, the action of
$a$ on $e_{11}N$ factors through
$e_{12}$ by the allowed lower left
entry $ae_{21}$.

On $e_{22}N$ it
is $ae_{21}$ after $e_{12}$, hence
kills the kernel. Via $\phi$ view
$T_i$ also as coherent sheaves on
$X_{\rm a}$, using the affine module
identification for $\iota$.
\begin{lemma}\label{lem:auxleftEuler}
Let $N$ be any coherent left $\mathscr L$-module on the
chosen component. With $T_1,T_0$ as above, for every
$l\in\mathbf Z$ and every $\|v\|\le1$ one has
\begin{equation}\label{eq:auxgeneraleuler}
         e_{N(l)}(\mathcal W(v))=
             \chi_{X_{\rm a}}\big((T_0-T_1)(lH_X)
                                          \Theta(-a(v))\big).
\end{equation}
\end{lemma}
\begin{proof}
The complex $P_2\to P_1$ resolves the right
module $\mathscr E$; tensored with
$N$ its homology is $T_1,T_0$ in
degrees $1,0$. The action of a
scalar of $\mathscr E$ on this homology is defined on the resolution by
local lifts to $\mathscr D$ acting on $P_2$ and $P_1$; different lifts give the same action
by the calculation with $\mathscr I$.

Hence the tensor homology of
$\Pi_E$ with $N$ consists of
$\Pi_E\otimes_{\mathscr E} T_i$ in
these degrees and vanishes otherwise:
on a chart $\Pi_E$ is
a summand of a finite free
$\mathscr E$-module, on which tensor homology
is the corresponding
sum of $T_i$ with every matrix acting by the matrix on $T_i$
(scalar calculation); taking a summand gives the assertion
naturally, and the identifications
glue.

Homology computed
by different locally projective
resolutions agrees, by lifting
comparison maps locally, degree by
degree through the surjections onto
kernels; two such
lifts are homotopic (lift
the difference in degree zero
into the preceding term, subtract, and repeat),
so comparison for the identity
has an inverse on homology.

Compute this alternating homology
also by~\eqref{eq:auxliftimage}; the $P_2(t)^w$ terms
cancel in the signed sum for $\mathcal W(v)$,
even with the common twist $l$.
Since
$\Pi_E\otimes_{\mathscr E}T_i=\Pi\otimes_{\mathscr R} T_i$,
finite projection and~\eqref{eq:auxround}
prove~\eqref{eq:auxgeneraleuler}.
\end{proof}
For arbitrary $N$ the term $T_1$ in
Lemma~\ref{lem:auxleftEuler} must be retained; for the upper left
action~\eqref{eq:auxcornersolution} already suffices.

\section{The signed identities on the distinguished modules}\label{sec:auxidentities}

\sectionopening{In this section, we combine Proposition~\ref{prop:auxzero}
and Proposition~\ref{prop:auxmixed} to obtain the two numerical identities
in~\eqref{eq:twonumerical}.}

Fix the constants in~\eqref{eq:auxrightcost}
and~\eqref{eq:auxomegal}. We may take
\begin{equation}\label{eq:auxfixedchoice}
      D=36d_H,\qquad l\ge 5C_R-t_R=86d_H+1,\qquad
                     \lambda=1/e_* .
\end{equation}
Here $l$ is any fixed integer in the
indicated range, common to the tests.
The scale $\lambda$ is for real lengths,
including when the integer $e_*$
vanishes in $k$.

\subsection{Single and mixed solutions}\label{sub:generic161-1}

\sectionopening{In this subsection, we justify replacing section dimensions
by Euler characteristics for the solutions of Section~\ref{sec:auxcolumns}.}

The sheaf $N_*$ satisfies~\eqref{eq:auxtail}
by Section~\ref{sec:auxalgebras}.
By~\eqref{eq:auxsolutionhigh}, so does
$N_{\rho,l}$ for each
right test of a unit direction. Its $j$-th section space,
$j\ge0$, is the kernel of the
homogeneous equations on $w_R$ copies
of $(N_*)_{l+j+t_R}$ with equation
targets at index $l+j+t_R+C_R$,
by~\eqref{eq:auxsolutionkernel}.

For mixed tests we use Euler
values, but the section
calculation is also exact.
On $X_{\rm a}$, $H^{>2}$ of
quasi-coherent modules vanishes: use the three coefficients
of
\[
                   (t+Wt\,T)(Z_H+Y_H T)
\]
in a new variable $T$ (product of exterior sections),
linear forms
in~\eqref{eq:auxsix} on the right
with no common zero, as
over any residue field both factors
are nonzero; their nonvanishing opens and intersections
are affine by the finite map to
$\mathbf P^5$, giving a
three-open \v Cech complex.

For two right tests tensor the two
locally split resolutions of
Lemma~\ref{lem:testresolution}
over the commutative component algebra.
On $X_{\rm a}$ this gives a resolution
of the tensor of the corresponding
bundles, locally split (tensor the two local contractions
of the augmented resolutions), hence exact after tensoring by
$M_X((l+j)H_X)$. Its first two terms,
in homological degrees zero and one,
are sums of twists of $M_X$ with
twist coefficients
\[
                   l+j+2t_R-2C_R,\qquad l+j+2t_R-3C_R
\]
respectively.

These are
nonnegative, so both terms have no
higher cohomology by the finite
description of $N_*$, and dimension
shifting twice gives $H^{>0}=0$ for the mixed
solution. On each coordinate chart the two
commuting solution projectors give
their simultaneous image, so left
exactness of sections and the graded
bijection of Section~\ref{sec:auxcolumns}
identify the mixed Euler value
with the dimension of the mixed solution space
at this twist, including after the
first column is lifted.

\subsection{One common normalization}\label{sub:generic161-2}

\sectionopening{In this subsection, we normalize the mixed Euler pairing by
the common factor in~\eqref{eq:auxsignedpair} and check that the same
normalization works for every $j\ge0$ with $l$ fixed as
in~\eqref{eq:auxfixedchoice}.}

\begin{theorem}\label{th:auxidentities}
Identify an $n$-dimensional real space
$V$ with $\mathbf R^n$ using an
orthonormal basis. For unit-ball
vectors $v,w$ take the representatives
$a_{v,\rho}$ of $\vartheta(v)$ in
Section~\ref{sec:auxright} and the
left combination $\mathcal W(w)$ of
Section~\ref{sec:auxleft}. At the choices
\eqref{eq:auxfixedchoice}, for every
$j\ge0$,
\begin{equation}\label{eq:auxidentities}
 \begin{aligned}
           \sum_\rho a_{v,\rho}\dim (N_{\rho,l})_j &=0,\\
  \lambda\sum_\rho a_{v,\rho}\,
         e_{N_{\rho,l+j}}\big(\mathcal W(w)\big)
                      &=\langle v,w\rangle .
 \end{aligned}
\end{equation}
The weighted width bounds are those in
\eqref{eq:auxomegar} and~\eqref{eq:auxomegal},
independent of $n$, $v$ and $w$.
\end{theorem}
\begin{proof}
By the single solution vanishing
and~\eqref{eq:auxcolumnbundle}, the
first sum equals
\[
          \chi_{X_{\rm a}}\big(M_X((l+j)H_X)\Theta(a(v))\big)=0
\]
by~\eqref{eq:auxround} and Proposition~\ref{prop:auxzero}.
By~\eqref{eq:auxcornersolution} and
the definition of the signed left
lift, before multiplication by
$\lambda$ the second sum equals
\[
       \chi_{X_{\rm a}}\big(M_X((l+j)H_X)
                            \Theta(a(v))\Theta(-a(w))\big)
\]
(apply the two finite signed
sums independently to the two indices
and the projection formula for
$\iota$), which is
$e_*\langle v,w\rangle$ by
\eqref{eq:auxsignedpair}.
\end{proof}

In particular choose $V$ as in
Proposition~\ref{prop:pairingcriterion}, set $v=v_h$ and apply
Theorem~\ref{th:auxidentities}
to each value $u_i$ of
the direction function
by setting $w_i=\mathcal W(u_i)$.
For a zero value take the zero
combination. This proves both
requirements of~\eqref{eq:twonumerical}
and the representative hypotheses
of Corollary~\ref{cor:chargereading}.
For dimension zero one may use the
construction for dimension one with
only the zero vector and no basis
tests. There is no assertion that
the zero in~\eqref{eq:auxidentities}
continues to hold after taking an
arbitrary further kernel.

For instance,
fix a unit $w$ and add a second column
of the mixed system just considered.
If the first signed sum on its kernels
were always zero, every left combination
would give zero for the mixed section
dimension after summing over the
first signed input. This contradicts
the second line with $v=w$, by the
mixed section calculation above.
What persists on arbitrary inputs
is the additivity on the classes of
the tests where the evaluation is
additive.

\subsection{Bounds on the prescribed sections}\label{sub:generic161-3}

\sectionopening{In this subsection, we bound the scaled dimensions of the
section spaces in Theorem~\ref{th:auxidentities} uniformly in the number of
directions.}

After the same length scaling there are bounds independent
of $n$. The cut being reduced, pullback
of sections to its normalization is
injective, and on a smooth component a
line of degree $s d_\alpha\ge0$
has $\le s d_\alpha+1$ sections
(subtract $s d_\alpha+1$ points). Therefore
\[
              \dim C_s\le\dim F_s\le
                \sum_\alpha(s d_\alpha+1)
                         \le d_H|G|(s+1).
\]
The inverse scalar twist preserves
dimensions, so for $s\ge q$
the $a$-layers of $E_s=E'_s$ give
\[
         \dim E_s=\sum_{i=0}^{r_0-1}\dim C_{r_0s-i}
              \le d_H|G|r_0(r_0s+1)
              \le d_H e_*(s+1).
\]

By the monic basis,
$s+1\le\dim(K_H)_s\le d_H(s+1)$. Combining with~\eqref{eq:auxsectionlower}
gives, for $j\ge0$,
\begin{equation}\label{eq:auxdim}
        j(j+q+1)\le\lambda\dim(N_*)_j
                                \le d_H^2(j+q+1)^2 .
\end{equation}
By the kernel inclusion and
\eqref{eq:auxomegar}, for $J,b'\ge0$
and $\|v\|\le1$ we have
\begin{equation}\label{eq:auxdimtested}
     \lambda\sum_\rho |a_{v,\rho}|
             \sum_{j=0}^{b'}\dim(N_{\rho,l})_{J+j}
           \le6d_H^3(b'+1)(q+l+t_R+J+b'+1)^2 .
\end{equation}
The same bound with $t_R$
replaced by $t_R+C_R$ and a
further factor $6$ holds for the
equation targets. These bounds concern
the prescribed graded pieces only; free tests on
other ordered objects need
a separate comparison.

\section{Local modules of bounded precision}\label{sec:auxlocal}\label{part:generic26}

\sectionopening{In this section, we construct local modules for the finite
systems of Section~\ref{sec:auxglue} and prove the regularity needed for
their use as graded modules.}

We use \emph{constantterm}'s presentation \cite{CT} of the distinguished
graded module, bounding separately the number of permutations
in the equations, the dimensions at one vertex and the
number of evaluations representing multiplication
by elements of the right algebra.
The injection and kernel tests hold
on prescribed intervals, but all
maps and identities between their
composites must exist on the entire
graded module to which
Section~\ref{sec:testgraded} is applied.

\subsection{The interval and a short sequence}\label{sub:generic162-1}

\sectionopening{In this subsection, we choose the truncation orders to cover
all degrees and shifts in the range used in Lemma~\ref{lem:auxglue}.}

Keep the auxiliary construction for
$n$, let $b',J\ge0$, and test
$0\le \nu\le b'$ with shifts
$0\le j\le J$. Set
\begin{equation}\label{eq:auxprecision}
     B_0=b'+J+q,\qquad d'=B_0+1,\qquad
              M=r_0d',\qquad n_0=d_H M .
\end{equation}
Thus if $s=\nu+j+q$ in this rectangle
then
\begin{equation}\label{eq:auxprecise}
              M>r_0 s+3c_0,\qquad
                      n_0>d_H(r_0s+c_0)
\end{equation}
by~\eqref{eq:triangularpower}. For
both entries of the following left
columns use the original Hermitian
ring in each degree,
\[
             K'=\binom{I_*}{I_*}(q),
                    \qquad M'=\binom{D_*}{I_*}(q).
\]

In particular
\[
                   (I_*)_s=\mathfrak a D'_{s-1}
                                      \otimes_k (K_H)_s
\]
for $s\ge0$, with $D'_{-1}=0$ (Hermitian degree still $s$), by~\eqref{eq:thicksequence}
and exactness of $\otimes_k$. Both columns have the
left action of~\eqref{eq:auxorder}
by matrix multiplication, and
\begin{equation}\label{eq:auxshort}
                0\longrightarrow K'\longrightarrow M'
                     \xrightarrow{\pi}N_*\longrightarrow0
\end{equation}
is short exact after restriction to
nonnegative degrees and on sheaves,
using reduction of the upper entry, by
surjectivity
from degree three before the shift
($q\ge8$). All three modules are
good from zero by
Section~\ref{sec:auxalgebras}; as graded modules we use their
nonnegative pieces.

\subsection{One vertex and its edges}\label{sub:generic162-2}

\sectionopening{In this subsection, we describe the local restrictions at a
vertex and the overlaps on which the differences in~\eqref{eq:auxglue} are
computed.}

First give graded modules for the
coordinates $t,W't,\mathfrak a t$,
acting on the truncated lists as
in Section~\ref{sec:triangularbranches}.
A vertex is an index
$g\in G$; at every vertex take the
same types of spaces, before any
matching equations.
\begin{itemize}
\item The centre space $\mathcal C$
is constant in nonnegative degrees,
with basis $X^i T^h$ for
$0\le h\le i<n_0$. It is a subalgebra
of $k[X,T]/(X^{n_0})$.
\item For each $z^{d_H}=1$ the side
$\mathcal V_z$ in degree $s\ge0$ is
the subspace of $k[U,Y]/(Y^M)$ of
elements with
\[
           \deg_U [Y^l]\le L(r_0 s+ql)
                                   \qquad (0\le l<M),
\]
where $Y$ is the side parameter, not $Y_H$.
\item The node space $\mathcal B_z$ is
$k[U,Y]/(U^{n_0},Y^M)$ in each
nonnegative degree, with the indicated
$z$ used for substitution $T=z+Y$.
\end{itemize}
In each case $t$ acts
by inclusion into the next degree, and
$[D']$ by multiplication
by the restricted entry at the vertex used; on the box this is well defined since
the exact list has equal centre and side values. Set
\[
            R_0=k[X,T]/(X^{n_0},T^{r_0}),
                  \qquad T_0=\operatorname{im}(\mathcal C\to R_0),
\]
taking $T_0$ constant in nonnegative
degrees. Before the Hermitian factor
use
\[
         U^0=\mathcal C\oplus\bigoplus_z\mathcal V_z,\qquad
         U^1=\ker(U^0\to T_0),\qquad
         V^0_{z,c}=\mathcal V_z\oplus\mathcal B_z
                               \quad(c\in\mathbf F_L).
\]
The kernel uses only the centre
projection followed by reduction.

\subsection{Regularity of these modules}\label{sub:generic162-3}

\sectionopening{In this subsection, we prove regularity over the
three-coordinate ring before taking the diagonal products
in~\eqref{eq:auxvertices}.}

\begin{lemma}\label{lem:auxlocalgood}
Each of these graded modules, in
particular $U^0,U^1,V^0_{z,c}$, is
finite over the three-coordinate
ring and good from one.
\end{lemma}
\begin{proof}
For a constant space,
$t$ alone gives finite
generation and isomorphisms between
successive degrees from zero.
For a side let $\mathcal V_s$ be
its degree $s$ space and
\[
                 w=(z^{r_0}+Y^{r_0})P(U)^{r_0}
\]
for the action of $\mathfrak a t$.
For $s\ge1$ one has
\begin{equation}\label{eq:auxsidestep}
     \mathcal V_{s+2}=\mathcal V_{s+1}+w\mathcal V_{s+1},
     \qquad
     \{v\in\mathcal V_{s+1}:wv\in\mathcal V_{s+1}\}
                                =\mathcal V_s .
\end{equation}

For the first, divide each
coefficient of a member of
$\mathcal V_{s+2}$ by $z^{r_0}P(U)^{r_0}$
(degree $L r_0$): the quotients
form a member of $\mathcal V_{s+1}$,
the remainders have degree $<L r_0$, and on multiplying the
quotients by $w$ the
contribution of $Y^{r_0}$ lies in
$\mathcal V_{s+1}$, as the side
allowance grows by $L q r_0$
under this shift.
For the second assertion, if $wv$
has the stated bound, examine its
coefficients in increasing index $l$.
Subtract the contribution from index
$l-r_0$, already bounded at weight
$s$ in $v$ by induction, taking zero
for negative indices. Dividing by
$z^{r_0}P(U)^{r_0}$ gives exactly the
weight $s$ bound for index $l$.
The converse follows from multiplication.
The first assertion gives finite
generation by the spaces up to
degree two.

Consequently in degrees $s\ge1$
the positive multiplication complex
\[
       0\to\mathcal V_s
           \xrightarrow{(1,w)}\mathcal V_{s+1}^2
           \xrightarrow{(w,-1)}\mathcal V_{s+2}\to0
\]
is exact, with $1$ the first
coordinate acting by inclusion. Here a positive multiplication
complex has one term for each subset
of the chosen coordinates, in degree $s$ plus the sum of their degrees, and the alternating
multiplication differential. Exactness
persists on adding a further
coordinate (cone of its map
between the old complexes at the two
starts), and on replacing
a coordinate by a positive power: removing that coordinate,
exactness for the full
list says that the induced map between
the shorter complexes is a
quasi-isomorphism at
every start, hence so is the composite. Repeat for
other coordinates.

Pass to the direct limit over simultaneous
powers, multiplying on the term for
a subset by the product of its
coordinates in each transition. The
complex becomes the augmented coordinate
\v Cech complex in degree $s$ by
the description of fractions, so is
exact. This proves the assertion for
the constant spaces as well by starting
with $t$ alone. Kernels for the
surjective reduction to $T_0$ now
give the assertion for $U^1$ by
the short sequence of augmented
complexes and noetherianity.
\end{proof}

\subsection{The two entries at each vertex}\label{sub:generic162-4}

\sectionopening{In this subsection, we combine the local modules of
Lemma~\ref{lem:auxlocalgood} with the Hermitian coordinate ring and check the
action of the lower left ideal.}

Write $Q_*=Q\mathbin{\#}K_H$ for
the diagonal product here. Put
\begin{equation}\label{eq:auxvertices}
       U_g=\binom{U^0_*}{U^1_*}(q),\qquad
       V_g=\bigoplus_{z,c}
              \binom{V^0_{z,c,*}}{V^0_{z,c,*}}(q).
\end{equation}
These are good from zero on
$\mathbf P^5$ by the diagonal product
argument of Section~\ref{sec:auxalgebras}.
On $U_g$ use the restricted left
action at $g$, well defined
since $T^{r_0}\mid\mathfrak a$ on the centre, so the lower left ideal
maps the upper entry into
the kernel (imposed before any Hermitian
jet calculation). For each summand
of $V_g$ use the action on the side
and node at $\pi_{z,c}g$.

\section{Gluing and jet evaluation}\label{sec:auxglue}

\sectionopening{In this section, we recover the terms of~\eqref{eq:auxshort}
by imposing compatibility along the edges and evaluating at finite jets.}

\subsection{The difference map}\label{sub:generic163-1}

\sectionopening{In this subsection, we identify the compatible families in
the modules of~\eqref{eq:auxvertices} with the middle term
of~\eqref{eq:auxshort} in the prescribed degrees.}

For shifts $j\ge0$ restrict at the
vertices and form
\begin{equation}\label{eq:auxglue}
       0\longrightarrow M'(j)\xrightarrow{\iota_G}
                \bigoplus_g U_g(j)
         \xrightarrow{d_G}\bigoplus_g V_g(j) .
\end{equation}
The first map takes
truncations. For the second, before
the common Hermitian factor, write
$c_g(X,T)$ for a centre and
$s_{g,z}(U,Y)$ for a side, in either
of the two entries. At $(g,z,c)$ put
$g'=\pi_{z,c}g$ and take
\[
 \begin{aligned}
       &s_{g',z}(U,Y)-s_{g,z}(U+c,Y),\\
       &c_{g'}(U,z+Y)-s_{g,z}(U+c,Y)
                                    \pmod{(U^{n_0},Y^M)}
 \end{aligned}
\]
as the side and box differences; the translation is applied to the
side polynomial before projecting to
the box (for $c\ne0$ it does not
descend modulo $U^{n_0}$).

These maps are left linear in all
degrees: for a restricted
entry of $D_*$ the positive and
negative evaluations
agree by~\eqref{eq:triangularlists},
also on the box, so the
multiplier of each difference is
the evaluation at $g'$ of
Section~\ref{sec:auxlocal}. The same
calculation gives $d_G\iota_G=0$.
At $g$ the difference map
uses only its own entry and its
$d_H L$ translates: it is a sum of maps along permutations
from the sources indexed by $g'$ to
the target at $g$, and a single map
from $g$ accounting for all negative
terms by its different components.

\begin{lemma}\label{lem:auxglue}
The sequence~\eqref{eq:auxglue} is
exact through its middle term in
degree $\nu$ for $0\le\nu\le b'$,
$0\le j\le J$.
\end{lemma}
\begin{proof}
Use a basis of $(K_H)_s$,
$s=\nu+j+q$, and take one coefficient
in each entry. The side equations
are the translation
equations, and the box equations for
$c=0$ the node equalities
at all vertices; conversely these imply that all
differences vanish. Apply
Proposition~\ref{prop:triangulartrunc}
at weight $r_0s$ with~\eqref{eq:auxprecise}
to obtain unique lifts in $D'_s$ for
both entries.

Every retained centre coefficient
of the lower lift is divisible by
$T^{r_0}$ by the definition of
$U^1$, so the divisibility test
of Section~\ref{sec:triangulartrunc}
and the second inequality
of~\eqref{eq:auxprecise} put that
lift in $\mathfrak a S\cap D'_s
=\mathfrak a D'_{s-1}$. Reassembling
the Hermitian factors gives
the column $M'(j)_\nu$.
\end{proof}

\subsection{Jet values}\label{sub:generic163-2}

\sectionopening{In this subsection, we represent multiplication in the right
algebra by matrices on the jet spaces at the precision fixed
in~\eqref{eq:auxprecision}.}

Use the following finite algebras
and module at each vertex,
\begin{equation}\label{eq:auxjetboxes}
 \begin{aligned}
      H'&=k[U_H,Y_H]/(U_H^{d_H}-Y_H^q-Y_H,Y_H^{d'}),\\
      J_g&=R_0\otimes_k H',\\
      A_g&=k[V]/(V^{d_H d'})\otimes_k H'.
 \end{aligned}
\end{equation}
Take $J_g$ in every degree, with the order acting by the value
of the upper left entry at the centre
in $R_0$ and $Z_H=1$
in the other factor; this is a
left action since
$I_*$ evaluates to zero. Here
$z_0$ acts by the identity
between successive degrees, so the
nonnegative graded module is good from zero
by the constant-space case of
Lemma~\ref{lem:auxlocalgood}. In all
degrees, also after shifts, $J_g$ denotes the displayed
space.

There is a $k$-algebra injection
$A_g\to J_g$, $V\mapsto X^{r_0}$,
since $n_0=r_0d_Hd'$ (monomial bases). Every
right multiplier has a value in
$A_g$: for the first factor of
$\mathcal R_n$ evaluate an element
of $F_s$ on its cut branch, say
$\sum_{i\ge0} c_iX^i$. Send it to
\[
                       \sum_{i<d_H d'} c_i^{r_0} V^i .
\]
Indeed a lift to $S$ has this cut
value at $T=0$, and its $r_0$-th power
kills the terms divisible by $T$
in $R_0$, giving
the image under $V\mapsto X^{r_0}$;
this is $k$-linear by the
inverse scalar twist in $O$. Evaluating
the second factor by $Z_H=1$ in
$H'$ (and projecting the full right algebra to the chosen
component) gives a unital algebra
map $y\mapsto\overline y_g$ to $A_g$ with $\overline z_{0,g}=1$.

Choose a basis $b_\mu$, $1\le\mu\le m_{\rm jet}$,
of $A_g$ with $b_1=1$. Monic division
and the first polynomial factor give
\begin{equation}\label{eq:auxrowcount}
       m_{\rm jet}=d_H^2(d')^2,\qquad
                      b_\mu\overline y_g
                             =\sum_\tau \rho_g(y)_{\mu\tau}b_\tau .
\end{equation}
With this convention for the multiplication matrices,
$\rho_g(yy')=\rho_g(y)\rho_g(y')$ by associativity, and
$\rho_g(z_0)=1_{m_{\rm jet}}$.

There are maps of left modules, for
each $j\ge0$,
\[
       Z_{\mu,g,j}:N_*(j)\longrightarrow J_g,\qquad
       f_{\mu,g,j}:U_g(j)\longrightarrow J_g .
\]
For the first, use the indicated
centre evaluation on $S/\mathfrak a S$
and the Hermitian reduction, followed
by multiplication by $b_\mu$. This is
well-defined in all degrees since the
ideal $\mathfrak a S$ evaluates to zero,
independently of the filtration. In
the second take the same value on
the upper entry of the vertex.
The lower entry evaluates to zero
already by the defining first-factor
kernel in~\eqref{eq:auxvertices}.
Thus the upper right entry in a left
multiplication contributes zero and
both maps are left linear.

For all $i,j\ge0$ and homogeneous
right $y$ of degree $i$, we have
\begin{equation}\label{eq:auxjetall}
 \begin{aligned}
        Z_{\mu,g,j}\pi&=f_{\mu,g,j}
                                   \operatorname{pr}_g\iota_G,\\
        Z_{\mu,g,j+i}(y x)
                    &=\sum_\tau \rho_g(y)_{\mu\tau}
                                                 Z_{\tau,g,j}(x).
 \end{aligned}
\end{equation}
The first follows by evaluation
before and after the quotient; for
the second, the multiplier acts
on the jet by $\overline y_g$ (calculation of the power), and use
\eqref{eq:auxrowcount}. These
identities hold on the whole graded
domains, with no action of the right
algebra on $M'$. After extending coefficients
they hold for the scalar extensions
of the displayed matrices over $k$ (with Laurent coefficients
the parameter is fixed); the power
defining $\overline y_g$
is taken before this extension.

\subsection{Joint injectivity of the evaluations for the unit element}\label{sub:generic163-3}

\sectionopening{In this subsection, we combine evaluation at the basis
element $b_1=1$ with Lemma~\ref{lem:auxglue} to recover the kernel
in~\eqref{eq:auxshort}.}

Put
\[
  \zeta_j=(Z_{1,g,j})_g,\qquad f_j=\bigoplus_g f_{1,g,j}.
\]

\begin{lemma}\label{lem:auxjetexact}
For $0\le\nu\le b'$ and $0\le j\le J$, both $\zeta_j$ and
$\iota_G|_{K'(j)}$ are injective in degree $\nu$. The second sequence is also exact at
$\bigoplus_g U_g(j)$ in that degree.
\begin{equation}\label{eq:auxjetstrings}
 \begin{gathered}
            0\longrightarrow N_*(j)
                      \xrightarrow{\zeta_j}\bigoplus_g J_g,\\
            0\longrightarrow K'(j)
               \xrightarrow{\iota_G|_{K'(j)}}\bigoplus_g U_g(j)
               \xrightarrow{(d_G,f_j)}
                           \bigoplus_g(V_g(j)\oplus J_g).
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Set $s=\nu+j+q$. As $s\ge q$, an element
of $E_s$ lifts to $D'_s$; if its evaluations into
all $R_0$ vanish, the lift
lies in $\mathfrak a S$ by the
divisibility argument of
Lemma~\ref{lem:auxglue}. So the
joint centre test on $E_s$ is
injective. A homogeneous form of
degree $s$ in $K_H$ has a unique
expression on the basis $U_H^i$,
$0\le i<d_H$, with homogeneous
coefficients in $Y_H,Z_H$; setting
$Z_H=1$ gives polynomials in $Y_H$ of degree
$\le s<d'$, which determine
the coefficients by
homogeneity. With the same monic basis over
$k[Y_H]/(Y_H^{d'})$, 
reduction into $H'$ is injective in
this degree. Tensoring the two
injections gives the first claim of
\eqref{eq:auxjetstrings}. Combine
Lemma~\ref{lem:auxglue} with the
first identity of~\eqref{eq:auxjetall}
and the short sequence~\eqref{eq:auxshort}
to obtain the second claim.
\end{proof}

The other basis elements of~\eqref{eq:auxrowcount}
compute products. Consider a matrix with
entries of degree $i$ in the right
algebra, between finite sums of
$N_*(j)$ and $N_*(j+i)$. Its equations
on each degree $\nu$ in the rectangle
with $j+i\le J$ are equivalent, by Lemma~\ref{lem:auxjetexact},
to the vanishing of $Z_{1,g,j+i}$ on every output for every
$g$. Formula~\eqref{eq:auxjetall} computes these values from
the evaluations $Z_{\mu,g,j}$ of the left modules. The bound $j+i\le J$ is needed for
injectivity in the target; outside this range there is no uniform injectivity.
The equivalence concerns evaluations of elements of the
left modules, not arbitrary tuples
in the jet spaces.

\section{The size and the range of the finite systems}\label{sec:auxsize}

\sectionopening{In this section, we estimate the dimensions of the systems in
Section~\ref{sec:auxglue} and determine which shifts must be included for the
equations to detect their outputs.}

We retain the bounds $b',J$ of Section~\ref{sec:auxlocal}.

\subsection{A bound per vertex}\label{sub:generic164-1}

\sectionopening{In this subsection, we bound the scaled dimensions of the
local modules in~\eqref{eq:auxvertices} and of the jet spaces
in~\eqref{eq:auxjetboxes}.}

In the notation of~\eqref{eq:auxprecision}
take
\begin{equation}\label{eq:auxsize}
 \begin{aligned}
       l_{\rm net}&=1+d_H L,\qquad m_{\rm jet}=d_H^2(d')^2,\\
       S_0&=d_H d'(d_Hd'+1)
                 +(d_H+1)d'\{L(B_0+qd')+1\}
                    +d_H(d')^2+d_Hd',\\
       S_{\rm net}&=2l_{\rm net}\, d_H d' S_0 .
 \end{aligned}
\end{equation}
\begin{lemma}\label{lem:auxvertexdimension}
With the precision in~\eqref{eq:auxprecision} and
$\lambda=1/e_*$, for every $g\in G$, $0\le j\le J$
and $0\le\nu\le b'$ one has
\begin{equation}\label{eq:auxsmall}
   \lambda\dim Q_g(j)_\nu\le\frac{S_{\rm net}}{|G|}
                  \quad (Q_g=U_g,V_g,J_g).
\end{equation}
\end{lemma}
\begin{proof}
Before taking the Hermitian factor,
the dimensions of the centre, a side,
a box, and $R_0$ are bounded respectively
by
\[
     n_0(n_0+1)/2,\qquad M\{L(r_0 B_0+qM)+1\},
                       \qquad n_0M,\qquad n_0r_0 .
\]
Divide by $r_0^2$: the first is
bounded by the first term of $S_0$,
one side by $d'\{L(B_0+qd')+1\}$,
and the last two give the last two
terms. This accounts for a centre
with all its sides, or one side with
its box. The difference map uses at most $l_{\rm net}$
summands. The two entries give a factor of two, and the
Hermitian factor contributes at most $d_Hd'$.
By \eqref{eq:auxjetboxes}, $\dim J_g=r_0^2 m_{\rm jet}$; division
by $e_*=r_0^2|G|$ gives~\eqref{eq:auxsmall}.
\end{proof}
There are at most $l_{\rm net}$ distinct permutations,
including the identity.

Summing Lemma~\ref{lem:auxvertexdimension} over $\nu$
gives the scaled bound $(b'+1)S_{\rm net}/|G|$ per vertex;
via the injections into the vertex sums, $(b'+1)S_{\rm net}$
for $M'(j)$ and $K'(j)$, and via $\zeta_j$, $(b'+1)m_{\rm jet}$
for $N_*(j)$. These bounds are independent of $n$ and $r_0$. Retaining separate copies for all basis
elements $b_\mu$ multiplies the bound by at most $m_{\rm jet}$.

\subsection{Failure beyond the interval}\label{sub:generic164-2}

\sectionopening{In this subsection, we exhibit a nonzero element in degree
$B_0+1$ that escapes detection at the precision of~\eqref{eq:auxprecision}.}

The element $1\otimes Y_H^{d'}\in E_{d'}\otimes_k(K_H)_{d'}$
is nonzero by monic division and $1\in E_{d'}$, and is killed
by the jets; so injectivity fails in degree $B_0+1$
before the shift.

Moreover neither $\iota_G$ nor $\zeta_j$
gives an injection of the corresponding
ordinary auxiliary sheaves with this
fixed precision. For the former,
in $D'_s$ the monomials $B^u a^v$
with $u+v\le r_0 s$ are independent
by Lemma~\ref{lem:oneindex}, and the
Hermitian factor has dimension
$\ge s+1$, so the source has
at least cubic growth in $s$, while each
vertex at the fixed truncation has
at most quadratic growth, by the
linear side bounds for fixed $M$
and the monic basis.

For the latter
map,~\eqref{eq:auxdim} gives unbounded
growth of the source while the target
has constant dimension in each degree.
In both cases injectivity on sheaves
would imply injectivity on all
sufficiently high sections, contradicting
these inequalities by goodness.
Hence the exactness statements
in Section~\ref{sec:auxglue} are
used only via the finite interval
in Proposition~\ref{prop:testprefix}.

\subsection{Selecting the rectangle}\label{sub:generic164-3}

\sectionopening{In this subsection, we use Lemma~\ref{lem:extrapolaux} to
choose the degree bound and include the source and target shifts of the
equations tested by jets in the range of Lemma~\ref{lem:auxjetexact}.}

For the first numerical operation use
$b_L$ from Section~\ref{sec:incoperation},
$D$ from~\eqref{eq:auxfixedchoice} and
\begin{equation}\label{eq:auxfirstwindow}
                           b'=\max(b_L,32D).
\end{equation}
Indeed, for auxiliary dimension five
the sample offsets in
Lemma~\ref{lem:extrapolaux} are
$5iD$ ($1\le i\le6$), and the
twist and equation exponent are $\le D$;
so this lemma gives
\[
       |e_N(w_i)|\le63D\sum_{\nu=0}^{b'}\dim N_\nu
\]
for the good modules of
Section~\ref{sec:readproduct}. Applied
to $N_{\rho,l}(j)$ this uses the
unknowns in degree at most
$b'+j+l+t_R$ of $N_*$, with targets
at most $b'+j+l+t_R+C_R$.

More generally list the auxiliary
shifts $j$ at which the gluing and
jet tests are to be used. Include
$j+i$ for each required output of a
homogeneous map of degree $i$. If
right equations are to be checked
by the jets as well, include
$j+l+t_R$ and $j+l+t_R+C_R$ at the
desired translates $j$. Take $J$ at least the maximum
of this list and $0$. The degree $q$ of the
common graded module is added exactly once
in~\eqref{eq:auxprecision}. Taking
higher arithmetic twists alone does
not change the auxiliary shift.

For example, the two arithmetic positions in the
construction of Section~\ref{sec:secondkernel}
at a common auxiliary $j$ both use
that same $j$. Taking the maximum
of a shift and an exponent separately
without their sum would not in
general cover the corresponding
equation target. For the least $l$
in~\eqref{eq:auxfixedchoice} one has
$l+t_R=90d_H$ and $l+t_R+C_R=108d_H$.
These are shifts of an input to the
first operation. On the final right
evaluation the literal twist includes
$l$, as in~\eqref{eq:orderedchargecost}.

\section{Transport of the finite equations}\label{sec:auxtransport}

\sectionopening{In this section, we show how the finite range of exactness
established in Section~\ref{sec:auxglue} suffices for simultaneous
realization.}

Since injectivity fails beyond the prescribed range
(Section~\ref{sec:auxsize}), we specify
which exact sequences enter the realization.

\subsection{Before the realization}\label{sub:generic165-1}

\sectionopening{In this subsection, we specify the short exact sequences to
which Proposition~\ref{prop:testprefix} applies and distinguish them from
identities of maps in every degree.}

Make the first numerical choice of
Section~\ref{sec:incoperation} for
the common algebra $\mathcal L$ of
Section~\ref{sec:auxalgebras}, with
the bound $D$ in~\eqref{eq:auxfixedchoice}.
Use one prescription, including the
scale, the events with the combinations
$\mathcal W(u_i)$, and the parameters
of the positive operation, on the
whole diagram. Once these choices
are made the lengths and short
sequences below refer to that same
prescription in every occurrence.
Use~\eqref{eq:auxfirstwindow} and
choose $J$ to cover the required
shifts and targets. The bounds below
are independent of the directions
and of the event list.

Denote the high datum
of~\eqref{eq:incopinput} associated
to a good left module $Q$ by
$\mathcal D(Q)$ at a fixed arithmetic
twist $g$ sufficiently far in the
high range. It is regular and nilpotent
in the required sense by
Section~\ref{sec:incoperation} for
every pair and receiver at every
level. In a map of these systems
the degree $\nu$ term uses a fixed
first factor tensored with the map
on $Q_\nu$. Thus any exactness on
these $k$-spaces through a specified
place is preserved, since exact
sequences of finite-dimensional
$k$-spaces split.

The composites and
commutative squares used here hold
at all degrees by
\eqref{eq:auxshort},~\eqref{eq:auxglue}
and~\eqref{eq:auxjetall}. All maps
are maps of the left systems.
Homogeneous right multiplication
uses the indicated shifts. Matrices
for the left tests are used in the
evaluation of the functor, without
requiring that left multiplication
by a noncentral entry be left linear.

Each initial exact sequence
$0\to Q_0\to Q_1\to Q_2$ on
$0\le\nu\le b_L$ with zero composite
on the whole system gives an exact
sequence through the middle after
the operation, by
Proposition~\ref{prop:testprefix}.
Specifically in the heart take the
cokernel of the first injection
and then the cokernel of the induced
injection into the third object.
After applying $\Psi$ the first
cokernel gives the quotient by the
first map and identifies with the
image of the second map in the
third object.

Its quotient map has
kernel the image of the
first map, i.e.\ the kernel at
the middle. These constructions
give the successive short triples
of operations of
Proposition~\ref{prop:multioperation}.
We include both short exact sequences in the realization.
For an isolated injection we include only its short exact
sequence. All the cokernels
used as operations are formed with
the common choices just specified.

For a shift $j$ write $U=\bigoplus_g U_g(j)$,
$V=\bigoplus_g V_g(j)$ and
$J^\circ=\bigoplus_g J_g$ in this
list only, and use the name of each
input for its operation.
\begin{enumerate}
\item Include~\eqref{eq:auxshort} shifted by $j$.
\item For~\eqref{eq:auxglue} include
\[
       0\to M'(j)\to U\to C_0\to0,\qquad
       0\to C_0\to V\to C_1\to0 .
\]
\item For~\eqref{eq:auxjetstrings} include
\[
 \begin{gathered}
       0\to N_*(j)\to J^\circ\to C_2\to0,\\
       0\to K'(j)\to U\to C_3\to0,\qquad
         0\to C_3\to V\oplus J^\circ\to C_4\to0 .
 \end{gathered}
\]
Retain the component restrictions,
edge maps and all of~\eqref{eq:auxjetall}
with the evaluations at all $b_\mu$. In particular
the map $N_*(j)\to J^\circ$ is $\zeta_j$.
\item For~\eqref{eq:auxsolutionkernel}
use the same two successive triples
at all needed translates. As observed
in Section~\ref{sec:auxsolution}, here
the sheaf image with its nonnegative
sections can be used for the intermediate
operation. For the preceding truncated
tests use the actual $C_i$ just specified.
\end{enumerate}

We also include the positive multiplication
complexes on $N_*(j)$ and on $N_{\rho,l}(j)$
for the six coordinates with any
prescribed positive powers. Indeed
they are exact on sections at every
nonnegative start. The sheaf complexes
contract locally using an invertible
coordinate, and each term is acyclic
in positive degrees by goodness, so
computing with the affine coordinate
complex proves exactness on sections.
Include the successive short exact sequences by the
same argument. These complexes keep
their own maps and cokernels.

\subsection{Localization at high arithmetic twists}\label{sub:generic165-2}

\sectionopening{In this subsection, we pass from the exact sequences at high
arithmetic twists to sheaves on the generic fibre by the localization of
Section~\ref{sec:realizedcompact}.}

Use the list for all high arithmetic
twists and the scalar arrows between
them. For the ambient system write
$F(Q)=E_\alpha(Q)$ on the generic
fibre $B$ as in
Section~\ref{sec:realizedcompact}.
\begin{lemma}\label{lem:auxtransportexact}
Use the common choices and the short exact sequences
specified above, with $b'$ as in~\eqref{eq:auxfirstwindow}
and $J$ covering every auxiliary shift at which we use gluing
or injectivity of jet evaluation, including the output shift
of each equation tested by jets. For~\eqref{eq:auxsolutionkernel}
use the section modules of Section~\ref{sec:auxsolution}. Their
shifts need be included in this choice of $J$ only when the
equations are tested by jets. Include
all sufficiently high arithmetic twists and the scalar maps
between them.

Then $F$ preserves the short exact sequence
\eqref{eq:auxshort} at the prescribed shifts and the
initial exactness of~\eqref{eq:auxglue},
\eqref{eq:auxjetstrings} and~\eqref{eq:auxsolutionkernel}.
These assertions persist under the ordinary changes of
Section~\ref{sec:realizedgerms}. For a compact coefficient,
include also both kernel sequences of
Proposition~\ref{prop:highpresentation}, their lifted maps
and the inclusion and retraction for the projection.
Then~\eqref{eq:auxshort} remains short exact on the compact
sheaves. The other sequences retain their indicated initial
exactness.

The same conclusions hold for the images of
compatible projections at the source, with the same continued
choice of sheet and event along the auxiliary maps.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:multioperation}
and Theorem~\ref{th:Laurentrealization}
the specified short sequences are exact at each
high twist. Thus the indicated initial
exactness holds after realization at
each of these twists. Ordinary changes
on the finite projectives preserve
these short triples by splitting.
In forming the arithmetic sheaves
we localize the sequences of
realized terms: on a
coordinate chart each degree-zero
localization uses the filtered direct
limit of the high terms along that
coordinate, so exactness passes
to that localization. The parameter
relations put these sheaves on the
fibre as in Section~\ref{sec:realizedranges},
and passing to the ordinary sheaves on
$B$ over the field extension preserves
exactness by affine restriction of
scalars.
Thus $F$ applied to~\eqref{eq:auxshort} is short exact
at these shifts, and $F$ applied to~\eqref{eq:auxglue},
\eqref{eq:auxjetstrings} and
\eqref{eq:auxsolutionkernel} is initially exact.
The finite degree interval in the
auxiliary direction is used only before
these arithmetic localizations.

For each compact coefficient $U$
also include the two kernel triples
of Proposition~\ref{prop:highpresentation}
on all sufficiently high terms.
This uses the whole compact datum
before passing to the chosen sending
projection. Include the lifted maps
of those presentations for the
compact arrows, and the actual
inclusion and retraction for the
sending projection as in
Section~\ref{sec:realizedcompact}.
The auxiliary equations apply to
each such high system by the same
fixed-factor calculation, so the
corresponding initial sequences stay
exact on the resulting compact sheaves,
including the projected ones. By
Proposition~\ref{prop:realizedcompact}
the unprojected middle terms are
$F(Q)\otimes_{\mathcal O_B}U_B$ with
the stated arrows.

No flatness of $U_B$ is used.
For~\eqref{eq:auxshort} the last surjection also follows from
right exactness of tensoring with $U_B$ and
Proposition~\ref{prop:realizedcompact}. The compatible
idempotents decompose the sequence as the direct sum of
two complexes, so exactness passes to their images.
\end{proof}

\subsection{Taking germs and estimating the terms}\label{sub:generic165-3}

\sectionopening{In this subsection, we apply Theorem~\ref{th:realizedgerms}
to the kernels in Lemma~\ref{lem:auxtransportexact} and estimate the
contribution of one vertex.}

Apply a fixed arithmetic twist $g_0$
and take germs along $Y$ in the sense
of Section~\ref{sec:realizedgerms}.
This preserves all the initial kernels
and injections just proved (take
sections on each neighbourhood and
then the exact filtered direct limit).
For instance the kernel of the edge
difference on the germs is precisely
the germ space of $F(M'(j))(g_0)$, and
on this kernel evaluation at $b_1=1$ factors through
the image in $F(N_*(j))(g_0)$. The joint kernel of this
evaluation and the differences is the germ space of
$F(K'(j))(g_0)$. The assertions commute
with ordinary changes of the realization
by Theorem~\ref{th:realizedgerms}.
We do not claim surjectivity from the lifted germs to
the quotient germs; instead we
allow sufficiently positive arithmetic
offsets for lifting.

For any fixed finite list of arithmetic
twists and compact coefficients the
following estimates are uniform. For
the term at one vertex with module
$Q_g(j)$ in~\eqref{eq:auxsmall}, on
a sending event $A$, the sum of all
cohomology lengths for the compact
coefficient $U$ at twist $g_0$ is at
most
\begin{equation}\label{eq:auxvertexprice}
              D'(U,g_0)\mu(A)
                       \frac{(b'+1)S_{\rm net}}{|G|} .
\end{equation}
Here $\mu(A)=1$ in the
unprojected case; this is
\eqref{eq:fibrelengthbound}
with~\eqref{eq:auxsmall}.
For the germ space itself
\eqref{eq:germbound} gives at most
$D_{g_0}(b'+1)S_{\rm net}/|G|$,
with $D_{g_0}$ the constant for that
twist.

The corresponding bounds for
the whole $M',K',N_*$ use
Section~\ref{sec:auxsize}, omitting
the divisor $|G|$. For signed direction
representatives use~\eqref{eq:auxdimtested}
for the sum with absolute coefficients.
An ordinary change of multiplier $c$
adds that factor to all these bounds.
For a finite list we sum the
bounds with repetitions. No estimate
on unsigned lengths is deduced
from a cancellation of Euler values.

\section{A common compact lift for the jet evaluations}\label{sec:compactreading}

\sectionopening{In this section, we use~\eqref{eq:auxretract} to represent
the germs of Section~\ref{sec:auxtransport} on a fixed thickening. We impose
divisibility there to descend from the higher twist.}

We use sections on a thickening without assuming
that they extend to germs of sections of the lifted column.

\subsection{The positions and the common point}\label{sub:generic166-1}

\sectionopening{In this subsection, we choose a common jet on which the
evaluations of Lemma~\ref{lem:auxjetexact} jointly distinguish the required
germs.}

Fix finitely many pairs $(Z,j)$ of
lines $Z$ on $P$ and auxiliary shifts
$0\le j\le J$. Use the evaluated lines
on $B$ for ordered graph positions,
as in Section~\ref{sec:orderedgraph}.
Include all positions at which
an evaluation or an equation is needed
(e.g.\ both $b+A$ and $b+3A$ with the same $j$
in~\eqref{eq:secondkernel}). The finite list
and $J$ at this step are fixed before
the family of arithmetic tuples,
the events and the dimension of the
direction space. We continue to
write $F(Q)=E_\alpha(Q)$, with $Q$
an auxiliary module, suppressing
the tuple. For a compact coefficient
$U$ and line $Z$ use
\[
            [Q,U]_Z=H^0(B,F(Q)(Z)\otimes_{\mathcal O_B}U_B),
       \qquad
            M_{Z,j}=\Gamma_{(Y)}(B,F(N_*(j))(Z)).
\]
For compact schemes in the coefficient
position this notation uses the
structure sheaf.

Fix one closed detecting point $x$
of $Y$ as in Theorem~\ref{th:realizedgerms}.
For all the indicated offsets take
a common sufficiently high order
$n_x$ and then $m_x\ge n_x$ sufficiently
large in that theorem. Write
$\mathfrak j=J_x[n_x]$ and
$C=Y[m_x]$, identifying these compact
schemes with their chosen spreads on
$P$ when used in the second position.
We take the spreads with the inclusion
$\mathfrak j\subset C$, increasing the
order of the defining ideal in the
spread of $C$ if necessary: the jet
is supported on $Y$, its closure may be
taken with support in $Y_P$, and a power
of the ideal of $Y_P$ kills it. The
stabilized image at $n_x$ persists
if $m_x$ is enlarged by~\eqref{eq:germretract}.

With $N=N_*(j)$ for a position we have
\begin{equation}\label{eq:auxretract}
             q_C:[N,C]_Z\twoheadrightarrow M_{Z,j},
             \qquad q_C r_{m_x}=1,\qquad
                   (q_C v)|_{\mathfrak j}=v|_{\mathfrak j},
\end{equation}
by~\eqref{eq:germretract}, where $r_i$
is the indicated restriction of a
germ; the last equality
uses only the lower restriction, and
the image in $[N,\mathfrak j]_Z$ detects
the germ.

By the first sequence of~\eqref{eq:auxjetstrings}
and Lemma~\ref{lem:auxtransportexact} of Section~\ref{sec:auxtransport} for the compact
coefficient $\mathcal O_{\mathfrak j}$, the joint evaluation
\begin{equation}\label{eq:auxarithunit}
               M_{Z,j}\longrightarrow
                    \bigoplus_g[J_g,\mathfrak j]_Z,
       \qquad v\longmapsto
                     \big(Z_{1,g,j}(v|_{\mathfrak j})\big)_g
\end{equation}
is injective, by
left exactness of sections on the
jet after the injection of compact
sheaves; this uses all vertices together.

\subsection{One section for divisibility}\label{sub:generic166-2}

\sectionopening{In this subsection, we lift sections after a common increase
of the twist and use a regular section to recover the original twist
in~\eqref{eq:auxdivide}.}

Choose a positive integer $a$ so
large that for each position at
$Z^+=Z+aH$ the map
\begin{equation}\label{eq:auxhighlift}
               [M'(j),C]_{Z^+}\xrightarrow{\pi}
                                [N_*(j),C]_{Z^+}
\end{equation}
is surjective, uniformly before
choosing $n$, the arcs or the coefficient
changes. Indeed~\eqref{eq:auxshort}
gives short exactness with compact
coefficient $\mathcal O_C$ by
Section~\ref{sec:auxtransport}. On
this fixed coefficient the high
terms are the actual section spaces
and are acyclic in positive degrees
by Section~\ref{sec:realizedcompact}
with its common threshold; so
$H^1$ of the first term of this
short sequence vanishes at
all these twists. No other new compact
coefficients have to be chosen before
$a$ for this assertion.

Choose $c\in H^0(P,aH)$ nonvanishing
at $x$ and regular on $\mathcal O_C$
over $B$. For existence, the
$k$-span of the $a$-th powers of
embedding coordinates generates
at every point. Over a finite set of
trivializing affine opens covering
$C$ take prime filtrations of its
structure module. For such a filtration,
in each successive nonzero quotient
choose an element with annihilator
maximal among annihilators of nonzero
elements; it is prime, since
multiplying by a factor outside it
cannot enlarge the annihilator, and the
process terminates by noetherianity.

On these prime factors we need only
avoid the subspaces of sections
vanishing at their generic points,
and also the subspace for $x$. All
are proper $k$-linear subspaces,
even over the extension fields,
so the infinite field $k$ permits
one simultaneous choice, and
multiplication by $c$ is injective
on all the factors, hence on
$\mathcal O_C$ over $B$.

Let $C_0$ be the compact scheme cut
out by $c$ on the spread of $C$,
with generic restriction understood.
By Corollary~\ref{cor:realizedfactors}
the sheaf $F(N)$ is flat near $Y$,
so we have an exact sequence on $B$
\begin{equation}\label{eq:auxdivide}
     0\longrightarrow F(N)(Z)|_C
             \xrightarrow{c} F(N)(Z^+)|_C
                   \longrightarrow F(N)(Z^+)|_{C_0}
                         \longrightarrow0 .
\end{equation}
The same $c$ serves all positions in the fixed
list. On
$\mathfrak j$ multiplication by $c$
is an isomorphism of the corresponding
lines, since $c(x)\ne0$ makes $c$ invertible
on the local Artinian ring there.

\subsection{Keeping the named pieces}\label{sub:generic166-3}

\sectionopening{In this subsection, we use the presentation
of~\eqref{eq:irreduciblepresentation} to test restriction to the divisor of
$c$ by finitely many jet evaluations.}

Apply the construction of
\eqref{eq:irreduciblepresentation}
to embed $\mathcal O_{C_0}$ into
a finite sum $\bigoplus_{\rho\in I_0}A_\rho$
of named compact coefficients.
Now form such an initial presentation
for $\mathcal O_C$,
\begin{equation}\label{eq:auxnamed}
         0\longrightarrow\mathcal O_C
           \xrightarrow{\iota}\bigoplus_{\rho\in I}A_\rho
           \xrightarrow{\partial}\bigoplus_{\delta\in I'} B_\delta .
\end{equation}
Append in the first map the reduction
to $C_0$ followed by the chosen embedding
and also the restriction to the point
jet $A_0=\mathcal O_{\mathfrak j}$
with a fixed name there. Thus $I\supseteq I_0\sqcup\{0\}$. Use the enlarged
map when presenting its cokernel.
All these maps are maps of the spreads,
as in Section~\ref{sec:realizedcompact}.
This retains nonreduced structure.

\begin{lemma}\label{lem:auxcompactdivisibility}
Fix a pair $(Z,j)$ in the chosen list and let $N=N_*(j)$.
Use the regular section $c$ of~\eqref{eq:auxdivide} and
the presentation~\eqref{eq:auxnamed}, with $I_0$ indexing
the components obtained by restriction to $C_0$. For each
$z\in[N,C]_{Z^+}$ one has
\begin{equation}\label{eq:auxdividetest}
 \begin{aligned}
        z=c v\ \text{for some }v\in[N,C]_Z
              \quad\Longleftrightarrow\quad
           Z_{1,g,j}(\iota_\rho z)=0
                       \quad(g\in G,\ \rho\in I_0).
 \end{aligned}
\end{equation}
If $v$ exists, it is unique.

Here $\iota_\rho$ is the
$\rho$-th component after tensoring and taking sections.
\end{lemma}
\begin{proof}
The forward implication is immediate
since $c$ kills these image terms.
Conversely, apply Lemma~\ref{lem:auxtransportexact} to the
first sequence of~\eqref{eq:auxjetstrings} for each $A_\rho$.
Left exactness of sections at $Z^+$ shows that vanishing for
all $g$ implies $\iota_\rho z=0$ for every $\rho\in I_0$.
The lemma uses the high twists for the individual $A_\rho$
before localization; surjectivity on sections at $Z^+$ is
not needed. By flatness of $F(N)$ near $Y$
the embedding of $\mathcal O_{C_0}$
remains injective after tensoring,
so $z|_{C_0}=0$.
Left exactness of sections in
\eqref{eq:auxdivide} now gives a
unique $v$ as claimed.
\end{proof}

\section{Measured equations on the compact lift}\label{sec:compactmeasured}

\sectionopening{In this section, we combine the compact presentation of
Section~\ref{sec:compactreading} with the edge equations to realize each germ
space as a quotient of a kernel.}

We now give a finite measured diagram,
with one common output for all the
positions of Section~\ref{sec:compactreading}.
Let $(\Omega,\mu)$ be the probability space of the
first operation, and take its product with the finite
set $G$ of branches with uniform
probability. An event $A$ on the
product has components $A_g$ and
measure
\[
              \mu_G(A)=|G|^{-1}\sum_{g\in G}\mu(A_g).
\]
Use the convention for the translated
event $\gamma A_g$ from~\eqref{eq:translatedarrow}.
All sums run over all of $G$.

\subsection{The equation map and its jet evaluations}\label{sub:generic167-1}

\sectionopening{In this subsection, we impose the presentation, gluing and
divisibility conditions in one map and prove that all jet evaluations factor
through~\eqref{eq:auxmeasuredquot}.}

For a position $(Z,j)$ put
\begin{equation}\label{eq:auxmeasuredterms}
 \begin{aligned}
     \mathsf U_{Z,j}&=\bigoplus_{g\in G,\,\rho\in I}
                                 [U_g(j),A_\rho]_{Z^+},\\
     \mathsf V_{Z,j}&=
               \bigoplus_{g\in G,\,\delta\in I'}[U_g(j),B_\delta]_{Z^+}
                \ \oplus\
               \bigoplus_{g\in G,\,\rho\in I}[V_g(j),A_\rho]_{Z^+}
\\
        &\hspace{1.2cm}{}\oplus
               \bigoplus_{g\in G,\,\rho\in I_0}[J_g,A_\rho]_{Z^+},\\
     \mathsf J&=\bigoplus_g[J_g,\mathfrak j]_0 .
 \end{aligned}
\end{equation}
Take the event projection on each
term to be the direct sum of the
projections of $A_g$ on its named
pieces.

Define the equation
$d_{Z,j}:\mathsf U_{Z,j}\to\mathsf V_{Z,j}$
by the three blocks
\begin{equation}\label{eq:auxmeasuredarrow}
       (\partial u_g)_g,\qquad
       (d_G u_\rho)_\rho,\qquad
       (f_{1,g,j}u_{g\rho})_{g,\,\rho\in I_0}.
\end{equation}
Here
\[
  u_g=(u_{g\rho})_\rho,\qquad u_\rho=(u_{g\rho})_g.
\] The first
block uses~\eqref{eq:auxnamed},
the second~\eqref{eq:auxglue} with
the same compact coefficient at every vertex. The last block
tests the evaluations for $b_1=1$ only on the summands
obtained by restriction to the divisor.

At the jet take finite lists of
scalar sections $\varphi$ of $-Z$,
including a trivialization there.
These may differ for different arithmetic
translations; $\varphi$ is used only as a map of lines
on that jet. For each such scalar
and $1\le\mu\le m_{\rm jet}$ take
the evaluation map on the entire source
\begin{equation}\label{eq:auxmeasuredreading}
        h_{\varphi,\mu}(u)=
           \big(\varphi c^{-1} f_{\mu,g,j}u_{g0}\big)_g
                                      \quad\text{in }\mathsf J .
\end{equation}
The factor $c^{-1}$ uses only the
jet of Section~\ref{sec:compactreading},
and the source is the appended coordinate
with coefficient $A_0$.

All the
maps of lines on this fixed jet
are available with their named
projection. Indeed they are arrows
of the compact coefficient over
$B$, and the denominator argument
of Section~\ref{sec:realizedcompact}
gives them after scalar localization
with their identities. A trivialization
exists since each line on the jet is
free over its local ring.

\begin{prop}\label{prop:auxmeasured}
There is a surjection of finite
projectives
\begin{equation}\label{eq:auxmeasuredquot}
             Q_{Z,j}:\ker d_{Z,j}
                           \twoheadrightarrow M_{Z,j}
\end{equation}
such that
\[
       h_{\varphi,\mu}|_{\ker d_{Z,j}}
               =j_{\varphi,\mu} Q_{Z,j},
      \qquad
       j_{\varphi,\mu}(v)=
           \big(\varphi Z_{\mu,g,j}(v|_{\mathfrak j})\big)_g .
\]
For any trivializing $\varphi$ the
map $j_{\varphi,1}$ is injective.
The assertions persist under the
ordinary changes of projectives in
Section~\ref{sec:realizedgerms}.
\end{prop}
\begin{proof}
Let $u\in\ker d_{Z,j}$. The first
block and~\eqref{eq:auxnamed} give
unique $u'_g\in[U_g(j),C]_{Z^+}$
mapping to the prescribed $u_g$.
Indeed $F(U_g(j))$ is flat near
$Y$ by Corollary~\ref{cor:realizedfactors},
all terms of the compact presentation
are supported there, and sections
are left exact. The same injection
for $F(V_g(j))$ and commutation
of the maps with the scalar
presentation show from the second
block that $d_G(u'_g)_g=0$ on $C$.
Now use the compact sequence from
\eqref{eq:auxglue} on $\mathcal O_C$
as established in Lemma~\ref{lem:auxtransportexact} of Section~\ref{sec:auxtransport}.
It gives a unique
$y\in[M'(j),C]_{Z^+}$ with
$\iota_G y=(u'_g)_g$.

Put $z=\pi y$. By~\eqref{eq:auxjetall}
the last block is precisely the right
side of~\eqref{eq:auxdividetest}. By
Lemma~\ref{lem:auxcompactdivisibility}, $z=cv$ uniquely with
$v\in[N_*(j),C]_Z$. Define
$Q_{Z,j}(u)=q_C v$. By
\eqref{eq:auxretract} and again
\eqref{eq:auxjetall} this gives the
displayed identities for every $\varphi$ and $\mu$.
Conversely for any given germ take
its restriction $v$ to $C$ and lift
$cv$ through~\eqref{eq:auxhighlift}.
Its restrictions by $\iota_G$ and
then $\iota$ give a solution of the
three blocks, mapping to
the given germ by~\eqref{eq:auxretract};
this proves surjectivity. Injectivity of
$j_{\varphi,1}$ is~\eqref{eq:auxarithunit}
followed by a trivialization.

For the change of projectives the
whole computation uses finite sums,
kernels, images, arrows and inverses
on images. This includes the division
in~\eqref{eq:auxdivide}, computed as
the inverse of the given injection
on its image, and the germ retraction
by Section~\ref{sec:realizedmatrix}.
The short exact sequences for these
finite projectives split in the
regular ring category, so the stated
changes preserve them; no chosen lift
of a section need be sent to a
prescribed lift.
\end{proof}

\subsection{Permutations, translations and projected lengths}\label{sub:generic167-2}

\sectionopening{In this subsection, we count the branch permutations and
arithmetic translations in~\eqref{eq:auxmeasuredarrow} and
apply~\eqref{eq:auxvertexprice} to its projected terms.}

Call a pair $(\pi,\gamma)$ consisting of a branch permutation
and an arithmetic translation a move. It represents a map if
the map intertwines the event projections with their transforms
by this pair. The first block of
\eqref{eq:auxmeasuredarrow} is a sum
over the fixed finite set $\Delta_0$
of~\eqref{eq:translatedarrow}, using
the entries of $\partial$ and no
branch permutation. The second has
the identity translation and the
permutations of~\eqref{eq:auxglue}.

The map with target $g$ and source
$\pi_{z,c}g$ uses the forward permutation
$\pi_{z,c}^{-1}$. The last block and
the evaluations use the identity pair by naturality on the
same compact coefficient with its fixed projection. Thus
$1+|\Delta_0|+l_{\rm net}$ pairs suffice for the equation,
and one for each evaluation. The maps are defined
on the full terms; we impose no event
projection on the kernel or on
$M_{Z,j}$.

For the constants in
\eqref{eq:auxvertexprice}, let
\[
 \begin{aligned}
       D_Z={}&2\sum_{\rho\in I}D'(A_\rho,Z^+)
                  +\sum_{\delta\in I'}D'(B_\delta,Z^+)
                  +\sum_{\rho\in I_0}D'(A_\rho,Z^+),\\
       C_{\rm col}={}&
        1+(b'+1) S_{\rm net}
                 \big(D'(\mathfrak j,0)+\max_{(Z,j)}D_Z\big).
 \end{aligned}
\]
All density constants are taken
$\ge0$ and $\max\emptyset=0$. Each of the
three terms in~\eqref{eq:auxmeasuredterms}
then satisfies
\begin{equation}\label{eq:auxmeasureddensity}
                      \ell(P_A V)\le C_{\rm col}\,\mu_G(A).
\end{equation}
Indeed sum~\eqref{eq:auxvertexprice}
over the indicated summands; the
$\mathsf U$ summands and the middle
block of $\mathsf V$ account for the factor
$2$ in $D_Z$. $C_{\rm col}$ depends
only on the fixed geometric data and
numerical choices through the list
of positions, the rectangle and
its scalar presentations.

For fixed auxiliary module, scale and signed
prescription the projected lengths on $\mathsf J$
are the same for all tuples of the first realization.
Indeed the point support is finite on $B$,
so every projected sheaf there has
zero higher cohomology and its section
length equals its Euler value.
By~\eqref{eq:fibrelengths} and
\eqref{eq:incopweight} this value
is independent of the arc. Sum over
the common vertices, using the same
name of the point and the same
events. This applies to
every event, including its restrictions
to individual branches. All these
equalities and bounds persist for
the simultaneous means of
\eqref{eq:projectivemean} with the
same weights on the full diagram.

\section{Cells of controlled mass and degree}\label{sec:packcolours}\label{part:generic27}

\sectionopening{In this section, we refine Proposition~\ref{prop:colour}. We
bound the maximal mass times the number of cells and the number of cells met
under each fixed move, independently of the auxiliary finite set.
Section~\ref{sec:measuredmeans} uses both estimates.}

We strengthen the last assertion
of Proposition~\ref{prop:colour}, where
the number of intersections per
piece could depend on the discarded mass:
we also bound the largest mass
times the number of pieces.

\begin{lemma}\label{lem:packcolours}
Fix a finite symmetric set $\Delta$
of left translations on the space
$\Omega$ of Section~\ref{sec:colours},
including the identity. There exist
integers $C_{\rm pack},D_{\rm pack}\ge1$
with the following properties.
Take any nonempty finite index set
$\mathcal I$, give it uniform probability
and consider the product with $\Omega$.
Use moves consisting of an element
of $\Delta$ and an arbitrary permutation
of $\mathcal I$.

Given finitely many
events and $0<\eps<1$ there are $N\ge1$
disjoint Borel cells on this product
with the following properties.
\begin{enumerate}
\item They cover mass greater than
$1-\eps$. Every event on the list
is constant on each cell, up to
null sets for completed events.
\item Each cell has mass at most
$C_{\rm pack}/N$.
\item Under each move a cell meets
at most $D_{\rm pack}$ cells, and
the same holds in reverse.
\end{enumerate}
The cells are the products of one
family on $\Omega$ with all singletons
in $\mathcal I$.
\end{lemma}
\begin{proof}
If the matrix order is zero, take
$C_{\rm pack}=D_{\rm pack}=1$ and use the
singletons of the product with the
one-point quotient. Otherwise use
the arithmetic matrix model and
measures of Section~\ref{sec:model}.

Write $\nu$ for the counting lift
of $\mu$ to $\mathcal G$; it is
left and right invariant.
For relatively compact open $U\subset\mathcal G$
and $\omega=x\Lambda$ we have
\[
                   \mu(U\omega)\le\nu(Ux)=\nu(U),
\]
with equality if the orbit
map is injective on $U$ (count
at least one lift at
each point of the image).

\proofstep{Uniform covers}
Take arbitrarily small symmetric
relatively compact open neighbourhoods
$U$ of the identity such that $U^2$
and, for every $g\in\Delta$,
\begin{equation}\label{eq:packproducts}
                       U^3gU^2g^{-1}
\end{equation}
are covered respectively by $C_{\rm pack}$
and $D_{\rm pack}$ left translates
of $U$.

At the infinite places use the maximum
of the Euclidean operator norms, on
the full matrix products for all
these places. Take real coordinates
on the entries, splitting complex
entries into real and imaginary parts.
Write $d_\infty$ for their number
and $L_\infty\ge1$ for a bound for
the norm by $L_\infty$ times the
largest absolute coordinate; each
absolute coordinate is at most the
norm. Put
\[
      A_\infty=\max_{g\in\Delta}
                   \|g_\infty\|\|g_\infty^{-1}\|,\qquad
      0<u\le (20A_\infty)^{-1}.
\]
Require $\|x-1\|,\|x^{-1}-1\|<u$ at
these places. The products are within
$10A_\infty u$ of $1$ since
$(1+A_\infty u)^5-1\le 10A_\infty u$.
A grid of side $u/(4L_\infty)$ gives
at most
\[
             C_{\rm pack}=
             (2+\lceil80A_\infty L_\infty\rceil)^{d_\infty}
\]
boxes. The two relative quotients
of points in one box satisfy the
required inequalities, since the
inverse norms are at most two.

At a finite place $w$ let $m_w$ be
the maximum over $g\in\Delta$ of the
sum of the least nonnegative exponents
clearing denominators in $g_w$ and
$g_w^{-1}$ respectively, in terms of
the local uniformizer; these
exponents vanish almost everywhere.
Outside a finite list containing
the exceptions take the integral
matrix group, and on the list impose
congruence to $1$ at arbitrarily
deep levels $k_w>m_w$. The square
preserves all these conditions.
For~\eqref{eq:packproducts} the
conjugated factors preserve at
least level $k_w-m_w$, by multiplying
the difference from the identity
on the two sides.

If $d_{\rm mat}$
is the size of the matrices and
$q_w$ the residue field size, take
\[
             D_{\rm pack}= C_{\rm pack}
                         \prod_{w\text{ finite}}q_w^{m_w d_{\rm mat}^2}.
\]
This includes the number of choices for
entries in the coarser level modulo
the finer one. Two points with the
same residue class have relative quotients
of the required level. Intersect all
conditions with $\mathcal G$ and
choose one occurring representative
per simultaneous box and residue class in
the product under consideration.
The relative quotient calculation
gives the asserted covers, and the
neighbourhoods so obtained can be
taken inside any prescribed identity
neighbourhood by the restricted
product topology.

\proofstep{Selection}
Choose Borel representatives and
collect all the finitely many event
sections on $\Omega$. Choose a
compact $C_0\subset\Omega$ of mass
greater than $1-\eps$ on which each
of their indicators is continuous.
Indeed opens in this locally compact
second countable Hausdorff space
are increasing unions of compacts.
Approximation between closed and
open sets with arbitrarily small
measure difference passes to
complements and to countable
unions by summable errors and
finite truncation of the inner
union. Intersect a large compact
with the unions of closed inner
approximants to each section and
its complement, with small total
loss.

For $U$ sufficiently small each
$U^2\omega\cap C_0$, $\omega\in C_0$,
has constant section indicators.
Otherwise one could take
$\omega_i\to\omega\in C_0$ on a
subsequence and $u_i\to1$ with
$\omega_i,u_i\omega_i\in C_0$
differing in some fixed indicator,
contrary to continuity. Also all
the orbit maps at these centres
are injective on $U$: lift $C_0$ into a compact set of
$\mathcal G$ using a finite cover
by images of relatively compact
quotient charts. For all such lifts
$x$ we have
\[
                 x^{-1}U^{-1}Ux\cap\Lambda=\{1\}
\]
once $U$ is sufficiently small, by
compactness and discreteness.

Select greedily disjoint $U\omega_i$
with centres in $C_0$ until maximal.
There are at most
$1/\nu(U)$ of them, since each has mass
$\nu(U)>0$. The $U^2\omega_i$ cover
$C_0$ by maximality. Disjointize
this cover inside $C_0$ using the
order of selection. Each part has
mass at most $C_{\rm pack}\nu(U)$.
If $gU^2\omega_i$ meets $U^2\omega_j$,
then
\[
                U\omega_j\subset U^3gU^2g^{-1}g\omega_i .
\]
The right side has mass
$\le D_{\rm pack}\nu(U)$, so by
disjointness of the $U\omega_j$
there are at most $D_{\rm pack}$ such $j$. Use $g^{-1}$ for
the reverse count. Omitting empty
parts leaves the same bounds.
Finally cross with all singletons
of $\mathcal I$. This multiplies
the number of cells and divides
the largest mass by $|\mathcal I|$,
with each move using exactly one
permutation.
\end{proof}

\section{Subspaces with simultaneous intersection bounds}\label{sec:simulinter}

\sectionopening{In this section, we bound the intersections of a single
subspace with a finite family of prescribed subspaces.
Section~\ref{sec:simulbudget} will apply this estimate successively to
several projectors.}

The next
arguments implement the method of
\textit{constantterm} \cite{CT} with operator
rings.

Use an operator ring $R$ in the sense
of Section~\ref{sec:operatorrings},
write $W=R_R$ and use $\ell$ on its
finite projectives. Subspaces mean summands. Write
\[
       e(X,Y)=\ell X-\ell(X\cap Y),\qquad
       \partial(X,Y)=e(X,Y)+e(Y,X)
\]
in any one ambient module $W^m$; thus $e(X,Y)$
is the rank of $X\to W^m/Y$. Intersecting with
an intermediate subspace $Z\subset W^m$ gives
$e(X,Y)\le e(X,Z)+e(Z,Y)$, since
the part already in that subspace
has excess at most its excess over
$Y$. The contraction properties
at the start of Section~\ref{sec:flagmetric}
apply also to $e$, by first replacing
the second input in the distance by
the common intersection and using
monotonicity in it.

\subsection{Closed lattices and support}\label{sub:generic169-1}

\sectionopening{In this subsection, we explain how disjoint supports give the
product formula~\eqref{eq:simulproduct} needed in
Lemma~\ref{lem:simulinter}.}

For a fixed number of variables the space of subspaces
is complete for $\partial$. Given a projector onto $X$, postcompose
with a projection in $X$ onto $X\cap Y$,
losing rank $e(X,Y)$. The kernel
of the result meets $Y$ in a complement
of $X\cap Y$ in $Y$. Add a projection
onto that complement within the
kernel, extended by zero on $X\cap Y$.
This changes the operator by rank $e(Y,X)$ and gives a
projector onto $Y$. So a subsequence
with summable successive distances
can be lifted to Cauchy projectors.
They converge to a projector by
the matrix completeness in
Lemma~\ref{lem:operatorlength}.
Its image is the desired limit
since images differ by distance
at most twice the rank of the
difference. Monotone sequences
converge since their distances
are the differences of lengths.

A subspace is supported on a
countable set if permutations of the
sites fixing it pointwise preserve
the subspace. Any support of a
defining projector suffices. If $S,S'$ are supports, so is
$S\cap S'$. Let $\sigma$ fix
$S\cap S'$. Move $S'\setminus S$
off $S\cup\sigma S$ by a permutation
fixing $S$, giving another
support. Extend the action of $\sigma$
on $S$ to a permutation fixing this
new support pointwise. It preserves
the subspace and has the same action
on it as $\sigma$.

\emph{Off $S$} means admitting a countable
support disjoint from $S$.
These subspaces form a closed
sublattice: for sequences take the
union of their supports and use
isometry of the permutation action.
For finitely or countably many
projections or other choices of
splittings, any extra sites can
be moved off a prescribed countable
set by fixing the supports of the
objects and maps being split, as
long as these supports avoid the
set.

If $U\subset W$ and $X\subset W^m$
have disjoint supports then
\begin{equation}\label{eq:simulproduct}
                      \ell(X\cap U^m)=\ell X\,\ell U .
\end{equation}
Choose a projector onto $U$ and
a description of $X$ by a projector
and a splitting into cyclic summands,
with disjoint supports between these
two sets of data (possible
by the preceding observation, choosing
the projector onto $U$ first off
the support of $X$). Commutation
identifies the intersection with
the restriction of $X$ to the
diagonal projector for $U$.
Each cyclic length is multiplied by
$\ell U$, proving~\eqref{eq:simulproduct}.
For a finite configuration the same
restriction preserves sums, intersections,
images and the chosen splittings by
using disjoint data for the entire
configuration.

In particular for $D\subset W^a$
choose matrix units $F_{ij}$ of
order $a>0$ off its support.
Restrict to $(F_{11}W)^a$ and
identify this with $W$ by
\[
                (x_i)_i\longmapsto\sum_i F_{i1}x_i,\qquad
                x\longmapsto(F_{1i}x)_i
                   \quad\text{in reverse}.
\]
This \emph{packing} of the $a$
coordinates divides lengths
and excesses by $a$ in any specified
finite configuration with supports
disjoint from the units. Diagonal
operators supported off the units
are intertwined exactly.

\subsection{The simultaneous bound}\label{sub:generic169-2}

\sectionopening{In this subsection, we use the surplus
in~\eqref{eq:simulsurplus} to bound all the intersections
in~\eqref{eq:simulupper} with the same choice of subspace.}

\begin{lemma}\label{lem:simulinter}
Let $S_0,S_1$ be disjoint countable
sets of sites. Fix $0<g\le1$, and
finitely many $K_t\subset W^{m_t}$.
Put
\begin{equation}\label{eq:simulsurplus}
     s_t=\max_{X\ {\rm off}\ S_1}
           \{\ell(K_t\cap X)-(1-g)\ell X\},
                 \qquad X\subset W^{m_t}.
\end{equation}
For every $\eta>0$ there exists
one $G'\subset W$ off $S_0$, of
length $g$, such that for every $t$
\begin{equation}\label{eq:simulupper}
                  \ell(K_t\cap (G')^{m_t})\le s_t+\eta.
\end{equation}
\end{lemma}
\begin{proof}
Discard the $K_t$ with $m_t=0$ and enlarge
$S_0$ to $R_0$ by adjoining supports
of all the $K_t$ outside $S_1$.

The maximum exists with a greatest
maximizer: the function in
\eqref{eq:simulsurplus} is Lipschitz
and supermodular on the closed
sublattice specified there, by
\[
       (K_t\cap X)+(K_t\cap X')\subset K_t\cap(X+X')
\]
and modularity of length. Apply
the summable-deficit proof in
Section~\ref{sec:flagmetric}. Uniqueness
of the greatest maximizer shows
it has support $R_0\cup S_1$, and, being
off $S_1$, support $R_0$ by intersection of
supports.

For $U\subset W$ off $R_0\cup S_1$,
and $Z\subset U^{m_t}$ off $S_1$,
we have
\begin{equation}\label{eq:simulrestrict}
       \ell(K_t\cap Z)-(1-g)\ell Z\le \ell U\,s_t .
\end{equation}
Choose a complement of $U$ off
$R_0\cup S_1$. Restrict the greatest
maximizer to this complement. By
\eqref{eq:simulproduct} its value
there is $(1-\ell U)s_t$. Adjoining
it to $Z$ gives a competitor in
\eqref{eq:simulsurplus} of value at
least the sum.

Call $\delta>0$ feasible if a
common $G'$ of length $g$ off
$R_0$ works with upper bounds
$A_t=s_t+\delta m_t$.
Initially $\delta=1$ is feasible
by Lemma~\ref{lem:operatorlength}
and permutation of sites. Fix a
feasible $\delta$. For any integer
$a\ge0$ we construct
\[
  H\subset W^a,\quad\ell H=ag,\qquad
  L:W^a\to W,\qquad U\subset W,\quad\ell U=g^a ,
\]
with $H,L$ off $R_0$ and $U$
off $R_0\cup S_1$. Suppress $t$
and write $K,m,A$ for a test.
Let $D$ be the subspace of
$m\times a$ arrays $(x_{ij})$ with $(x_{ij})_j\in H$
and $(x_{ij})_i\in K$ for all $i,j$, and
$O=L^m D$ its rowwise image.
The requirements for each test are
\begin{equation}\label{eq:simulinvariant}
 \begin{gathered}
 d=aA-\ell D\ge0,\qquad
 \exists\,Z\subset O\cap U^m\text{ off } S_1,\qquad
                \ell Z\ge a g^a\delta m-d .
 \end{gathered}
\end{equation}
At $a=0$ take $U=W$ and $Z=0$,
with the unique $H,L$.

Choose a feasible subspace $G'$ and
move its extra support away from
$U$ and all $Z$ by a permutation
fixing $R_0\cup S_1$; this preserves
the test bounds. Define
\[
       H'=\{(z,x): z\in H,\ Lz+x\in G'\},
       \qquad L_0(z,x)=Lz+x .
\]
Projection $H'\to H$ is onto with
kernel $G'$, so $\ell H'=(a+1)g$. With the new column in $K$,
an old array extends exactly when
its image belongs to $K+(G')^m$.
A fibre of the projection on
extendible arrays is a translate
of $K\cap(G')^m$, so
the new deficit is
\[
 d'=d+b+c,\quad
 b=A-\ell(K\cap(G')^m)\ge0,\quad
 c=e(O,K+(G')^m)\ge0 .
\]

The images under $L_0$ contain
\[
           Z^0=(G')^m\cap\big((K\cap U^m)+Z\big),
\]
since $Z\subset O$. Restriction
to $U^m$ respects the sum of $K$
and $(G')^m$, by the disjoint
supports. Compute inside $U^m$,
using the dimension formula first
before and then after adjoining $Z$
to $K\cap U^m$. This gives
\begin{align*}
   \ell Z^0
    &=g^a(A-b)+e(Z,K)-e(Z,K+(G')^m)\\
    &\ge g^a(\delta m-b)+g\ell Z-c\\
    &\ge (a+1)g^{a+1}\delta m-d' .
\end{align*}
Here the first line uses~\eqref{eq:simulproduct},
the second
\eqref{eq:simulrestrict} and $Z\subset O$,
and the last~\eqref{eq:simulinvariant}
and $0<g\le1$.

Exchange $S_1$ with a set of unused
sites by a permutation $\sigma$
fixing $R_0$ and all other relevant
sites outside $S_1$. A single unit
$\theta$ supported off $R_0$
implements this permutation by
conjugation on projections onto
all $Z^0$, by the operator ring
axiom. Set
\[
         L'=\theta L_0,\qquad
         U'=\sigma(G'\cap U),\qquad Z'=\sigma Z^0 .
\]
Left multiplication on the
image takes each image to the image
of the conjugate projector, so
$Z'\subset(U')^m$ lies in the new image for
the \emph{same} column test $K$ and is off
$S_1$; and $U'$ is off $R_0\cup S_1$
with $\ell U'=g^{a+1}$ by
\eqref{eq:simulproduct}. This completes
the induction.

At $a=N>0$, inclusion in $U^m$
forces $d\ge g^N(N\delta-1)m$.
Pack $H$ using matrix units of
order $N$ off all data including
$R_0\cup S_1$. The resulting
subspace of $W$ is off $R_0$
of length $g$, and the intersection
in~\eqref{eq:simulupper} for it
has length $\ell D/N$: unpack the $m$ entries.
Membership in the packed space
imposes the horizontal conditions, together
with restriction of the whole
array to $F_{11}$. The projector
onto $K$ commutes with the units,
so its condition is exactly the
column condition in every column.
Restriction divides length only
once by $N$. We obtain feasibility
of
\[
                    \delta-g^N(\delta-1/N).
\]
Take $\delta_*>0$ with $\delta_*m_t\le\eta$
for every $t$. Fix $N$ with $N\delta_*\ge2$.
While $\delta\ge\delta_*$ the
improvement is $\ge g^N/N$, so
finitely many repetitions suffice.
\end{proof}

\section{Simultaneous bounds for lengths}\label{sec:simulbudget}\label{sub:generic170-1}

\sectionopening{In this section, we apply Lemma~\ref{lem:simulinter} to
choose subspaces of prescribed maximum lengths independently of the test. The
auxiliary subspaces in~\eqref{eq:simulbudget} may depend on the test.}

\begin{lemma}\label{lem:simulbudget}
Let $S_0,S_1$ be disjoint countable
sets of sites. Let $p_i\in R$ be
projectors supported on $S_1$ for
$i$ in a finite list $J$, and
$r_i\ge0$ real. Give finitely many
tests $Y_t\subset W$, $J_t\subset J$,
and $\eta>0$.
There exist common $B_i\subset p_i W$
off $S_0$, $\ell B_i\le r_i$,
satisfying the following assertion.
For each test there exist $X_{ti}\subset W$
off $S_1$ for $i\in J_t$, and
$Z_t\subset W$ containing $p_i X_{ti}$
for all such $i$, with
\begin{equation}\label{eq:simulbudget}
 \sum_{i\in J_t} r_i(1-\ell X_{ti})+e(Z_t,Y_t)
       \le e\left(\sum_{i\in J_t}B_i,Y_t\right)+\eta .
\end{equation}
\end{lemma}
\begin{proof}
First suppose $r_i=\rho\in(0,1]$.

Choose matrix units $F_{ab}$ of
order $N=1+|J|$ indexed by $\{0\}\sqcup J$,
supported off both sets and all the
tests. Enlarge $S_1$ by their
supports. For each test set
\[
     P:W^{J_t}\to W,\quad
       P x=\sum_{i\in J_t}p_i F_{0i}x_i,\qquad
       K_t=P^{-1}Y_t .
\]
Lemma~\ref{lem:simulinter} with
$g=\rho/N$ and error $\eta/N$
gives $G'$ for every
test. For the greatest maximizer
$X\subset W^{J_t}$ in
\eqref{eq:simulsurplus} the inequality
rearranges to
\begin{equation}\label{eq:simulrearrange}
        g(|J_t|-\ell X)+e(X,K_t)
                 \le e((G')^{J_t},K_t)+\eta/N .
\end{equation}
Put
\[
   B_i=\sum_a p_i F_{ai}G',\qquad
   Z_t=\sum_a F_{a0}P X,\qquad
   X_{ti}=\operatorname{pr}_i X .
\]

Here $a\in\{0\}\sqcup J$. Then
$\ell B_i\le Ng=\rho$, with the
prescribed containment and support.
The maximizer $X$ is off the
enlarged $S_1$, hence so are the $X_{ti}$,
and for $x\in X$ we have
$(F_{ia}x_j)_j\in X$ by commutation
with a projector onto $X$ chosen
off the supports of the units.
Applying $F_{a0}P$ and summing over $a$
gives $\sum_a p_i F_{aa}x_i=p_i x_i\in Z_t$.

For any $V\subset W^{J_t}$ we have
\[
              e\left(\sum_a F_{a0}P V,Y_t\right)
                 =N e(PV,Y_t)=N e(V,K_t).
\]
Indeed $PV\subset F_{00}W$, the
copies lie in distinct diagonal
parts, and $Y_t$ is preserved by
all the units, so the same direct
sum holds modulo $Y_t$; the second
equality computes the rank into the
quotient. For $V=(G')^{J_t}$ the
sum on the left is
$\sum_{i\in J_t}B_i$.
Multiply~\eqref{eq:simulrearrange}
by $N$ and use
$\ell X\le\sum_{i\in J_t}\ell X_{ti}$
to conclude for equal length bounds.

For arbitrary length bounds choose
$0<\rho\le1$ with $|J|\rho\le\eta/2$.
Repeat each index $\lfloor r_i/\rho\rfloor$
times and include all its repeats in
each test using it. Apply the equal
case at error $\eta/2$. Sum the
$B$ spaces over the repeats of each
index, and do the same with the
$X$ spaces for each test. Keep $Z_t$
unchanged. Then $\ell(B_i)\le r_i$ and $\ell(X_{ti})\ge\ell(X)$ for
each summand $X$ of $X_{ti}$ (empty sums being
$0$), and rounding changes the left
side of~\eqref{eq:simulbudget} by at most $|J|\rho$.
\end{proof}

\proofstep{The desired comparison of units}
We state the comparison proved in
Section~\ref{sec:unitend}. Its threshold~\eqref{eq:unitthreshold} is
independent of the number of vertices.

Use finite projectives $\mathcal P$
over $R$ with a central coefficient
field $K$. By a \emph{mean} over
a nonempty finite set $A$ we mean
an exact $K$-linear functor
$P:\mathcal P^A\to\mathcal P$
such that
\[
                  \ell P X=\sum_{a\in A} p_a\ell X_a,
            \qquad p_a\ge0,\quad\sum_a p_a=1.
\]
A pair of means with weights $p_a,p'_a$
is disjoint if $p_ap'_a=0$ for all $a\in A$. A constant tuple
is denoted by boldface. For an
arrow $u$ write
\[
         E(u)=\ell\ker u+\ell\operatorname{coker}u .
\]
Use uniform averages on all finite
sets unless other weights are
specified.

\begin{theorem}\label{th:unitcomparison}
Assume $R$ admits the finite flags of
Theorem~\ref{th:wideflags} with constant
$K_0\ge1$ at unbounded levels.
For $j\ge1$ and $\alpha>0$ put
\begin{equation}\label{eq:unitthreshold}
 b(j,\alpha)=\max\left\{1,\left\lceil
                (1024 j^2 K_0^3/\alpha)^2\right\rceil\right\},
                \qquad H(j,\alpha)=2^{b(j,\alpha)}.
\end{equation}
Take nonempty finite sets $A,T$,
involutions $\tau_l$ of $T$, and
units $U_l(a,v)$ of $R$ for
$1\le l\le j$, $a\in A$, $v\in T$,
with
\[
           U_l(a,\tau_l v)=U_l(a,v)^{-1}.
\]

If $|A|\ge H(j,\alpha)$, there
exist disjoint means $P_+,P_-$
over $A$ and maps
$\phi_v:P_+\mathbf W\to P_-\mathbf W$
such that
\begin{equation}\label{eq:unitcomparison}
 \begin{aligned}
      \mathbb E_v E(\phi_v)&\le\alpha,\\
      \mathbb E_v\operatorname{rk}
        \big(\phi_{\tau_l v}P_+U_l(\cdot,v)
                     -P_-U_l(\cdot,v)\phi_v\big)&\le\alpha
                              &&(1\le l\le j).
 \end{aligned}
\end{equation}
\end{theorem}

The means are defined on the
whole product as in
Section~\ref{sec:orderedmean};
the estimates concern only
the displayed objects and
arrows, and~\eqref{eq:unitthreshold} does not
involve $|T|$.
Corollary~\ref{cor:actualoperators}
and persistence in
Theorem~\ref{th:wideflags} provide
the hypotheses for all subsequent
extensions of the arithmetic ring.

\section{A bounded function separating two pivot means}\label{sec:comparisonwidth}

\sectionopening{In this section, we order the coordinates in two ways.
The two pivot means have the same average, but their sums on the classes
in~\eqref{eq:slotmargin} differ. We use these sums to choose a coordinate
in Section~\ref{sec:oneslot}.}

\subsection{Orders of the coordinates}\label{sub:generic171-1}

\sectionopening{In this subsection, we express the width of a flag by
ordering its coordinates and bound the change of width in the metric of
Section~\ref{sec:flagmetric}.}

We use the pair laws, normalized
brackets and flag metric of
Section~\ref{sec:flagmetric}, using
$\ell$ for dimension and always
dividing by the total length for
the probability law. For a
decomposition into blocks of relative
length $\rho_p>0$ and an ordering,
write $x_p$ for the flag induced by
$x$ on the $p$th successive quotient
of the filtration by initial sums; a cut of $x_p$
is obtained by intersecting with the
sum of the blocks through $p$ and projecting
to block $p$. Call these the pivot
flags and write $\bar x_p$ for
their means.

The calculation before
Lemma~\ref{lem:metricprojection} gives
\begin{equation}\label{eq:comparepivot}
 \begin{aligned}
        [x,y]&\le\sum_p\rho_p[x_p,y_p],&
        d(x,y)^2&\ge\sum_p\rho_p d(x_p,y_p)^2,\\
        [x,D_f]&=\min_{\text{orders}}\sum_p\rho_p\bar x_p f(p) .
 \end{aligned}
\end{equation}
Indeed when $y=D_f$ is scalar on
each block and the order is decreasing
in $f$, all its cuts are initial sums of blocks,
for which the intersection masses
agree by telescoping the
successive dimensions.

In particular, for weights on one direct sum decomposition,
$[x,D_f]$ is superadditive
in $f$ and $W_x(f)$ is subadditive.
For every finite flag $w$ we also have
\begin{equation}\label{eq:comparelipschitz}
             |[x,w]-[y,w]|\le d(x,y)\|w\|.
\end{equation}
Split $w$, use its decreasing
order for both brackets, and apply
Cauchy--Schwarz and the second
inequality in~\eqref{eq:comparepivot},
the difference of means being
bounded by the corresponding distance.

For finite flags let $m(x,y)$ be the midpoint
in~\eqref{eq:flagconvex}. Its mean is the average of the means,
it is fixed by any symmetry
interchanging the flags, and
\[
             d(m(x,z),m(y,z))\le d(x,y)/2.
\]
Indeed apply~\eqref{eq:flagconvex}
at the midpoint of $x,z$ against
the midpoint of $y,z$, then at the
latter against $x$. Use
$d(m(y,z),z)=d(y,z)/2$ and cancel.
So taking the midpoint with an
isometric translate is nonexpansive.
If both flags are split with respect
to a given decomposition, so is
the midpoint, since its cuts are
sums of intersections.

\subsection{A split flag on words}\label{sub:generic171-2}

\sectionopening{In this subsection, we arrange the coordinates of
Theorem~\ref{th:wideflags} by words and approximate the resulting flag by one
with dyadic cuts, controlling the change by~\eqref{eq:comparelipschitz}.}

Use the data in
Theorem~\ref{th:unitcomparison}
and put $b=b(j,\alpha)$. Enlarge
$T$ to cardinality $2^r$ with
$r=\lceil\log_2 |T|\rceil$ by adding
fixed vertices with identity units.
On restricting back to the original vertices, the average of a nonnegative
quantity increases by a factor of at most two.
Continue to denote the enlarged
index set by $T$. Choose a level
of~\eqref{eq:wideflags} with
\begin{equation}\label{eq:slotlevel}
            n\ge\max\{20b,16384(r+1)^2 K_0^4\}.
\end{equation}
Fix a countable support $S_0$ of
the given units. Move the finite
flag $Y$ of that level to sites
$T_0$ disjoint from $S_0$.

Repeat the flag over the permutations $\theta$ of $\Sigma$.
The enlarged index set is
\[
       \Lambda_{\rm old}\times\operatorname{Sym}(\Sigma),
       \qquad (\lambda,\theta)\longmapsto\pi_\lambda\circ\theta .
\]
For the uniform product measure, the permutation on the right
is uniform even conditionally on $\lambda$. In what follows
$\Lambda$ and $\pi_\lambda$ refer to this enlarged family.

In each copy the extra permutation of the output coordinates
fixes the repeated reference flag, so the binary displacement
bound is unchanged. For the expected width, permute the independent
signs separately in the expectation of each summand.
Norms squared and brackets here
are averages over the copies.

Put $h=|\Sigma|$. Use coordinates
$p=(t,\lambda)\in T^\Sigma\times\Lambda$,
write $u$ for the repeat of $Y$
over all words $t$, and decompose
by the \emph{read word}
$t\circ\pi_\lambda$; a block for a read word contains
one coordinate per $\lambda$.
Let $P$ denote the projection of
Lemma~\ref{lem:metricprojection}
to flags split by these blocks
(it applies by completeness in
Section~\ref{sec:simulinter}). Subspaces
stable under the block projections
form a closed sublattice by the
contraction for images and continuity
of excess. The projection commutes
with all symmetries permuting the
blocks, by the greatest maximizer
description.

Choose an integer $B>0$ above
all absolute weights of $u$.
Follow $P$ by rounding weights
down to a dyadic grid on $[-B,B]$
of mesh $\lambda_0\le K_0/(50\sqrt n)$.
Write $P_0$ for this operation.
It is exactly equivariant, has
finite image and satisfies
\begin{equation}\label{eq:slotprojection}
              d(P_0 x,Px)\le\lambda_0,\qquad
              d(P_0 x,P_0 x')\le d(x,x')+2\lambda_0
\end{equation}
for weights in this range: 
projection retains the bounds,
the grid cut construction of
Section~\ref{sec:flagmetric} gives
the first estimate, and contraction
the second.

Put $y=P_0u$; it has support $T_0$
and is invariant under simultaneously
permuting $T$ at all positions.
The permutation $t\mapsto t\circ\pi_\lambda$
is a product of $r$ permutations, one per binary coordinate,
each displacing $u$ by at most
$K_0/\sqrt n$ by~\eqref{eq:wideflags}
and repetition over all other binary coordinates.
The inverse permutation applied to $u$
is split, since $u$ splits by the
original word. Hence by
\eqref{eq:projpyth} and rounding,
\[
             d(u,y)\le(r+1)K_0/\sqrt n\le 1/(128K_0).
\]

\subsection{Truncation of the signed sums}\label{sub:generic171-3}

\sectionopening{In this subsection, we truncate the signed sums in blocks of
length at most $b$. The threshold~\eqref{eq:unitthreshold} allows us to
index the words in each block by distinct elements of $A$.}

\begin{lemma}\label{lem:truncatedwidth}
With $b$ as in~\eqref{eq:unitthreshold}, $|A|\ge 2^b$ and the flag $y$
constructed above at level~\eqref{eq:slotlevel}, partition the $n$ sign
positions into $\lceil n/b\rceil$ blocks of size at most $b$.
There are signs $\xi_{i,l}$, a block $J$ and an injection from
the set of distinct words $(w_{k,l})_{l\in J}$ into $A$ with the
following property. Write $a(k)$ for the image of the word at $k$.
Set $L=2K_0\sqrt b$ and put
\[
    F_i(a(k))=\max\left\{-L,\min\left\{L,
                        \sum_{l\in J}\xi_{i,l}w_{k,l}\right\}\right\},
\]
extending $F_i$ by zero on the unused elements of $A$. Then
\[
    f_*(p)=h^{-1/2}\sum_{i\in\Sigma}F_i(a(\pi_\lambda(i)))
    \qquad\text{satisfies}\qquad W_y(f_*)>\frac{b}{2K_0\sqrt n}.
\]
The pivot means $\omega_+$ and $\omega_-$ of $y$ for increasing
and decreasing order of $f_*$, respectively, satisfy~\eqref{eq:slotmargin}.
Ties may be resolved in any fixed order.
\end{lemma}
\begin{proof}
Partition the $n$ sign positions
into $\lceil n/b\rceil\le21n/(20b)$
blocks of size at most $b$.
In the function of
Theorem~\ref{th:wideflags} truncate the
sum in each coordinate $i\in\Sigma$ and
each block at the two endpoints
$\pm2K_0\sqrt b$ before division
by $\sqrt h$. Write $f_\xi=f+g$
for the truncated sum and remainder,
repeating also over $t$.

\proofstep{Truncation error}
For fixed $p$, the sums indexed by distinct pairs of coordinates
and blocks are independent and centred. The same holds separately
for the truncated sums and for the remainders.
A sum of $a$ fair independent signs
has second moment $a$ and fourth
moment $a+6\binom a2=3a^2-2a$
by pairing equal indices. By
$(x-L)_+\le x^2/(4L)$ for $x\ge0$,
$L>0$, and $\sum a^2\le bn$ over
the blocks in a coordinate, we obtain
\[
       \mathbb E_\xi\|f\|_2^2\le n,\qquad
       \mathbb E_\xi\|g\|_2^2
                   \le\frac{3n}{64K_0^2}.
\]
Here $\|\cdot\|_2$ uses uniform
probability on the coordinates.
In passing from $W_u(f_\xi)$ to
$W_y(f)$, subadditivity gives an error of at
most $2\|g\|_2$ since $\|u\|\le1$,
and~\eqref{eq:comparelipschitz}
gives an error of at most $2d(u,y)\|f\|_2$. Hence
\[
   \mathbb E_\xi W_y(f)\ge
    (1-\sqrt3/4-1/32)\sqrt n/K_0>
                    (21/40)\sqrt n/K_0 .
\]
\proofstep{Choice of a block}
By subadditivity there are signs and a block $J$ whose truncated sum
$f_*$ satisfies
\[
 W_y(f_*)>\frac{21\sqrt n}{40K_0}\cdot\frac{20b}{21n}
          =\frac{b}{2K_0\sqrt n}.
\]

For this $J$, choose an injection from the set of words
$(w_{k,l})_{l\in J}$ into $A$, which is possible since $|A|\ge2^b$.
With $a(k)$ as in the statement,
\[
             f_*(p)=h^{-1/2}\sum_{i\in\Sigma}
                    F_i(a(\pi_\lambda(i))),\qquad
                     |F_i|\le 2K_0\sqrt b .
\]
Here the truncation defining $F_i$ depends only on $a(k)$.
Let $\omega_+(p)$ and $\omega_-(p)$ be the pivot means for the
orders of increasing and decreasing $f_*$. Both have average
$\bar y$. By~\eqref{eq:comparepivot},
\[
                  W_y(f_*)=\mathbb E_p
                             (\omega_+-\omega_-)f_* .
\]
Taking absolute values after grouping
by the values in $A$ gives
\begin{equation}\label{eq:slotmargin}
 \begin{aligned}
 \Delta_i&=\sum_{a'\in A}\left|
     \mathbb E_p\big[\one_{a(\pi_\lambda(i))=a'}
                         (\omega_+(p)-\omega_-(p))\big]\right|,\\
           \sum_i\Delta_i&>\frac{\sqrt{bh}}{4K_0^2\sqrt n}.
 \end{aligned}
\end{equation}
\end{proof}
The orders are now fixed, before
the tests are chosen.

\section{One coordinate for all the tests}\label{sec:oneslot}

\sectionopening{In this section, we pass from a block of the $n$ sign
positions to one of the $h$ coordinates in $\Sigma$. Comparing the sum
in~\eqref{eq:slotmargin} with the total displacement and the two sums of
suprema gives a coordinate that works for all the tests of
Section~\ref{sec:comparisonstack}.}

\subsection{Simultaneous displacements}\label{sub:generic172-1}

\sectionopening{In this subsection, we use commutation at distinct
coordinates to obtain the bound~\eqref{eq:slotmoves} for the displacements of
one flag.}

For every $k\in\Sigma$ choose
disjoint copies $S_k'$ of $S_0$
off $S_0\cup T_0$. Write
$V_*=T_0\cup\bigcup_k S_k'$.
Use a permutation exchanging
$S_0$ and $S_k'$ to copy the
original units to the $k$th set.
For $1\le l\le j$ let $G_{lk}$
move $t_k$ to $\tau_l t_k$,
applying on the outgoing coordinate
the copy of $U_l(a(k),t_k)$.
It fixes $u$, acting on words
independently of $\lambda$, with
coefficients commuting with the
flag projectors chosen off these
copies. On each $\lambda$-slice put
\[
                   g_{li}=G_{l,\pi_\lambda(i)} .
\]
These are involutions by the unit
condition and permute the read
blocks via the $i$th
letter of the read word. Operators
at distinct coordinates commute even
for different $l$, by disjoint
supports and the separate changes
of letters.

For fixed $l$ and a uniform random
subset $J\subset\Sigma$,
\begin{equation}\label{eq:slotproduct}
     \mathbb E_J d\left(u,\left(\prod_{i\in J}g_{li}\right)u
                  \right)^2\le 4K_0^2/n .
\end{equation}
To see this, repeat $u$ over
$w\in\{0,1\}^{\Sigma}$ and act on the copy $w$ by
$\prod_{k:\,w_k=1}G_{lk}$;
this fixes the repeated flag.
Conjugate by the permutation of binary indices
$w\mapsto w'=w\circ\pi_\lambda$,
so the resulting product uses
$g_{li}$ for exactly the coordinates
with $w'_i=1$. The displacement
on the whole repetition is at
most $2K_0/\sqrt n$ by the binary
estimate in both directions.
Squaring gives~\eqref{eq:slotproduct}.

Starting at $u$, for this $l$
replace the current flag by its
midpoint with its $g_{li}$-translate,
once for each coordinate. The endpoint
$v_l$ is fixed by all these
involutions, by commutation, and $d(u,v_l)^2$
is at most the left side of
\eqref{eq:slotproduct}: expand the successive midpoints
as a binary tree, using isometry
and uniqueness to push each
translate to the leaves. Apply
\eqref{eq:flagconvex} against $u$
down the tree, dropping the
nonpositive terms; the leaves
use the uniform products.
So $x_l=P_0v_l$ is fixed by
these involutions and satisfies
\[
          d(y,x_l)\le\delta,\qquad
          \delta=(2+1/25)K_0/\sqrt n
\]
by~\eqref{eq:slotprojection}.

Now start at $y$ and make all
$j$ passes of the midpoint construction
in order, writing $b_{li}$ for the
length of the step at coordinate $i$ in
pass $l$; all flags remain split
by the read word. In pass $l$ the
squared distance to $x_l$ decreases
by at least $b_{li}^2$ per step
by~\eqref{eq:flagconvex}. By induction
the distance to $y$ is at most
$2(l-1)\delta$ at the start of
this pass and at most $2l\delta$
at the end, by the triangle
inequality through $x_l$.
Hence
$\sum_i b_{li}^2\le(2l-1)^2\delta^2$.
Immediately after the step for
$g_{li}$ the $g_{li}$-displacement is $0$;
steps at other coordinates do not increase
it, by commutation
and nonexpansiveness, and later
steps at the same coordinate increase it
by at most twice the step length.

Consequently the final flag $z$
has support $V_*$ and satisfies
\begin{equation}\label{eq:slotmoves}
 \begin{gathered}
       \bar z=\bar y,\qquad d(z,y)\le2j\delta,\qquad
                     m_i=\max_l d(z,g_{li}z),\\
             \sum_i m_i\le2\sum_{l,i}b_{li}
                          \le2j^2\delta\sqrt h .
 \end{gathered}
\end{equation}
The last bound is Cauchy--Schwarz
in each pass. All weights of $z$
are in $[-B,B]$ and on a common
dyadic grid, since each midpoint
needs at most one halving of the
mesh.

\subsection{Taking the suprema first}\label{sub:generic172-2}

\sectionopening{In this subsection, we separate the additional supports of
the tests before summing over the coordinates. This
gives~\eqref{eq:slotsupsum} even when each coordinate has its own test.}

For fixed $i$ consider all lists
$X_{ikv}\subset W$, $k\in\Sigma$,
$v\in T$, supported in
$S_k'\cup V_*^c$, i.e.\
each has a countable support
in this set.
At $p=(t,\lambda)$ let
$k_i=\pi_\lambda(i)$ and use
the diagonal subspace $P_i$
whose component there is
$X_{i k_i t_{k_i}}$. Write
\[
          r_{ikv}=\ell X_{ikv},\qquad
          R_i(p)=r_{i k_i t_{k_i}},\qquad
          \bar R_i=\mathbb E_p R_i(p).
\]
For a subspace $D$ let
$I_D$ be the flag with weight $1$
on $D$ and $0$ on the quotient.
Set for each sign $s$
\begin{equation}\label{eq:slotsup}
   \eps_{si}=\sup_{(X_{ikv})_{k,v}}
        \left\{[z,I_{P_i}]
            -\mathbb E_p\left(\omega_s(p)
                       \mathbb E_{v\in T} r_{i k_i v}\right)\right\}.
\end{equation}

These are finite by boundedness
and $\ge0$ by the zero test.
\begin{lemma}\label{lem:simultaneousindex}
For the flag $z$ of~\eqref{eq:slotmoves} and the tests
of~\eqref{eq:slotsup}, each sign $s$ satisfies
\begin{equation}\label{eq:slotsupsum}
                   \sum_i\eps_{si}\le 2j\delta\sqrt{2h}.
\end{equation}
For the pivot means of Lemma~\ref{lem:truncatedwidth} there is a single
$i\in\Sigma$ with $\Delta_i>0$ satisfying~\eqref{eq:slotchosen}.
\end{lemma}
\begin{proof}
Choose arbitrary lists for
all $i$. By permutations fixing
$V_*$ we can move their extra sites
apart for distinct $i$, preserving
each individual bracket and all
the lengths.

Fix $p=(t,\lambda)$. The indices $k_i=\pi_\lambda(i)$ are
distinct, so the prescribed supports of
$X_{i k_i t_{k_i}}$ are disjoint after the preceding
permutations. Choose projections onto these subspaces as
in Section~\ref{sec:simulinter}, moving the extra sites of
each projection off $T_0$, the prescribed supports at $p$
and the extra sites of the projections already chosen.
The resulting idempotents commute, and their simultaneous
decomposition gives independent indicator functions, since
ranks multiply on disjoint supports: for
$\varepsilon_i\in\{0,1\}$ the summand on which the $i$th
idempotent acts by $\varepsilon_i$ has relative length
\[
       \prod_{i:\,\varepsilon_i=1} R_i(p)
       \prod_{i:\,\varepsilon_i=0} \bigl(1-R_i(p)\bigr).
\]
Let $D'$ be the flag whose weights
on this splitting are the sum
of the indicators minus the
constant $M=\sum_i\bar R_i$. Then
\[
 \|D'\|^2=\sum_i(\bar R_i-\bar R_i^2)
       +\sum_{i\ne i'}\big(\mathbb E_p(R_i R_{i'})
                                 -\bar R_i\bar R_{i'}\big)
                 \le2h .
\]

Indeed for $h>1$ the expectation
in a cross term is $\le
h\bar R_i\bar R_{i'}/(h-1)$:
average independently in
$t_{k_i},t_{k_{i'}}$ for fixed
$\lambda$, then sample the two
distinct indices uniformly without
replacement, and drop the restriction
that they differ in the numerator. For $h=1$
the cross sum is empty.

By superadditivity on the common
splitting,~\eqref{eq:comparelipschitz}
and~\eqref{eq:slotmoves},
\[
   \sum_i [z,I_{P_i}]-M\bar z\le [z,D']
                 \le [y,D']+2j\delta\sqrt{2h} .
\]
Order the blocks $p$ by decreasing
$\sum_i R_i(p)$. The pivots of
$y$ are supported on $T_0$ because
the coordinate filtration is
unchanged by all site permutations.
At each block the cuts of $D'$
have support disjoint from $T_0$,
so the corresponding pair laws are
products by
\eqref{eq:simulproduct}. Since the
local mean of $D'$ is $\sum_i R_i(p)-M$,
the pivot inequality gives
\[
                    [y,D']\le [y,D_{\sum_i R_i}]-M\bar y .
\]
In fact its upper bound is exactly
the pivot expression for the scalar
diagonal in decreasing order,
less $M\bar y$.

The last scalar bracket is unchanged
when all $t_k$ undergo the same permutation of $T$,
since this preserves $y$. For each permutation
bound the bracket above using the
\emph{same} order giving $\omega_s$
in~\eqref{eq:slotmargin}, and average
over the permutations of $T$:
\[
        [y,D_{\sum_i R_i}]\le
        \sum_i\mathbb E_p\left(\omega_s(p)
                             \mathbb E_{v\in T} r_{i k_i v}\right).
\]
Here averaging the sum needs only
the uniform marginal at each letter.
Cancelling $M\bar y=M\bar z$ bounds the sum of the expressions
in~\eqref{eq:slotsup} for any
simultaneously chosen lists;
taking separate approximate
maximizers gives~\eqref{eq:slotsupsum}.

By~\eqref{eq:slotmargin},
\eqref{eq:slotmoves} and~\eqref{eq:slotsupsum}
there is one index $i$ with
\begin{equation}\label{eq:slotchosen}
            m_i+\eps_{+i}+\eps_{-i}<C_*\Delta_i,
                \qquad C_*=\frac{64j^2K_0^3}{\sqrt b}.
\end{equation}
Indeed the sum of the left sides is
$\le(2j^2+4\sqrt2\,j)\delta\sqrt h
<16j^2 K_0\sqrt{h/n}$, a
lower bound for the sum of the
right sides. In particular $\Delta_i>0$.
\end{proof}
All tests here are
in the current ring; no
persistence of a supremum in
a larger ring is needed.

\section{A single family of cuts at each vertex}\label{sec:comparisonstack}

\sectionopening{In this section, we fix $i$ as in~\eqref{eq:slotchosen}
and pass from the tests at $i$ to the original units. We obtain the
common family of projectors used at every vertex in Section~\ref{sec:unitend}.}

\subsection{Undoing the copies}\label{sub:generic173-1}

\sectionopening{In this subsection, we group the summands by the selected
vertex and reverse the changes of variables to obtain~\eqref{eq:unpackedtest}
for the units of Theorem~\ref{th:unitcomparison}.}

Group the direct sum by $v=t_{k_i}$,
where $k_i=\pi_\lambda(i)$ as before.
The flag $z$ splits by $v$ since
it splits by the read word, and each
group has the multiplicity
list
\[
   \mathcal B=\{(\lambda,(t_k)_{k\ne\pi_\lambda(i)}):
                  \lambda\in\Lambda,\ t_k\in T\}.
\]
The move $g_{li}$ sends $v\mapsto
\tau_l v$ and fixes this list. Put $a_\beta=a(k_i)$. The map $p\mapsto(v,\beta)$
is a bijection onto $T\times\mathcal B$ and hence carries uniform
measure to product measure. Since $k_i$ is uniform on $\Sigma$,
\[
 e_{a'}=\frac{|\{\beta\in\mathcal B:a_\beta=a'\}|}{|\mathcal B|}
     =\Pr_p(a(k_i)=a')=\frac{|\{k\in\Sigma:a(k)=a'\}|}{h}.
\]

For each $k$ choose a unit $\theta_k$
implementing on all given units
the copying permutation to $S_k'$,
with support off $V_*\setminus S_k'$
(possible since the permutation
exchanging $S_0$ and $S_k'$ fixes
that set). Applying $\theta_{k_i}^{-1}$
on each coordinate of $z$ gives a flag
$\widetilde z$ that
splits over $v$, and the letter
on the component $(v,\beta)$ is
exactly $U_l(a_\beta,v)$, outgoing
to $(\tau_l v,\beta)$, with the same
displacement bound.

Consider subspaces $X_{a,v}\subset W$
off $V_*$. A diagonal test with
component $X_{a_\beta,v}$ in the new
coordinates has old component
$\theta_{k_i}X_{a(k_i),v}$. This
is an allowed test in~\eqref{eq:slotsup}
since it has support in $S_{k_i}'\cup V_*^c$,
and has length $\ell X_{a(k_i),v}$.
Thus for this new
diagonal test $P_X$,
\begin{equation}\label{eq:unpackedtest}
    [\widetilde z,I_{P_X}]
       \le\sum_a \mathbb E_p\big(\one_{a(k_i)=a}\omega_s(p)\big)
                          \mathbb E_v\ell X_{a,v}+\eps_{si} .
\end{equation}

\subsection{Exact averages of cuts}\label{sub:generic173-2}

\sectionopening{In this subsection, we average the cuts over a common dyadic
subdivision. The weights in~\eqref{eq:stackweights} then give the length and
intersection estimates in~\eqref{eq:stackbounds}.}

Set $L=2B$ and
\[
    w_{sa}=L^{-1}\mathbb E_p
                    \big(\one_{a(k_i)=a}(\omega_s(p)+B)\big).
\]
They satisfy
\begin{equation}\label{eq:stackweights}
    0\le w_{sa}\le e_a,\qquad
    \sum_a w_{sa}=(\bar z+B)/L,\qquad
    \sum_a|w_{+a}-w_{-a}|=\Delta_i/L.
\end{equation}
Indeed each pivot mean is in $[-B,B]$,
both overall means equal $\bar z$,
and the difference is
that in~\eqref{eq:slotmargin}.

Take one uniform dyadic grid on
$[-B,B]$ containing all weights of
$\widetilde z$. Form the direct sum
of its cuts at all the right endpoints
of the grid intervals, with the same
multiplicity list at each endpoint.
This is the same for every vertex
as regards the indexing. The cuts
are constant on the left-open,
right-closed intervals. All uniform
averages of lengths at these endpoints
are exactly the integrals divided
by $L$, including lengths after
intersecting with a fixed test or
taking excess over a translated cut
at the same level.

Pack the coordinates of this sum
at every $v$ into $W$ by the same
matrix units, as in
Section~\ref{sec:simulinter}. Use
units off $V_*\cup S_0$ and off the
supports of all $\theta_k$ and the
fixed flag data. Enlarge $V_*$
by these matrix unit supports to
form $S_1$, disjoint from $S_0$.
Write $Y_v\subset W$ for the packed
sum at $v$, and $p_a$ for the sum
of the diagonal units with index $a$.
They form orthogonal projectors
of lengths $e_a$ summing to one.
The packed letter and the packed
test, now taking $X_{a,v}$ off
$S_1$, are
\[
        \mathcal U_l(v)=\sum_a p_a U_l(a,v),
                   \qquad D_v=\sum_a p_a X_{a,v} .
\]

Indeed by the inverse packing
formula, testing membership in
$p_a X_{a,v}$ on that part amounts
to testing the corresponding entries
against $X_{a,v}$ restricted to the
first diagonal unit. The chosen
projections for these tests may
be taken off the matrix unit
supports. Commutation with the
letters gives the first formula
and $\mathcal U_l(\tau_l v)=\mathcal U_l(v)^{-1}$.

Put
\begin{equation}\label{eq:stackerror}
    \epsilon=(m_i+\eps_{+i}+\eps_{-i})/L
                 < C_*\sum_a |w_{+a}-w_{-a}| .
\end{equation}
\begin{lemma}\label{lem:commoncuts}
For the index of Lemma~\ref{lem:simultaneousindex}, take $Y_v,p_a$
as above, with weights~\eqref{eq:stackweights} and error~\eqref{eq:stackerror}.
Then
\begin{equation}\label{eq:stackbounds}
 \begin{aligned}
       \mathbb E_v\ell Y_v &=\sum_a w_{sa},\\
       \mathbb E_v e(\mathcal U_l(v)Y_v,Y_{\tau_l v})&\le\epsilon,\\
        \sum_a(e_a-w_{sa})\mathbb E_v\ell X_{a,v}
                    &\le\mathbb E_v e(Z_v',Y_v)+\epsilon
 \end{aligned}
\end{equation}
for both signs $s$, every $1\le l\le j$, every family of test subspaces
$X_{a,v}\subseteq W$ supported off $S_1$ and every family
$Z_v'\supseteq D_v=\sum_a p_a X_{a,v}$.
\end{lemma}
\begin{proof}
The first equality is the mean
calculation~\eqref{eq:stackweights}
by integration of the upper tails.
For the second apply the pair law
to the entire direct sum, with weights
$X,Y$ of the transformed and original
flags. The integral of the normalized
directed excess of the cuts is
\[
         \int_{-B}^B\Pr(X\ge t,\ Y<t)\,dt
                  =\mathbb E(X-Y)_+\le m_i ,
\]
by Cauchy--Schwarz and~\eqref{eq:slotmoves}.
Split by the target vertex; after
packing, the average of the directed
excesses in the second line is this
integral divided by $L$.

For the third, integrating the fixed
test intersections gives
\[
 \begin{aligned}
   \mathbb E_v\ell(D_v\cap Y_v)
      &= L^{-1}\left([\widetilde z,I_{P_X}]
                         +B\sum_a e_a\mathbb E_v\ell X_{a,v}\right)\\
      &\le \sum_a w_{sa}\mathbb E_v\ell X_{a,v}
                                     +\eps_{si}/L
 \end{aligned}
\]
by~\eqref{eq:signedmass} with
normalized length, and~\eqref{eq:unpackedtest}.
The average length of $D_v$ itself
is $\sum_a e_a\mathbb E_v\ell X_{a,v}$
by~\eqref{eq:simulproduct}. Subtract
and use $e(D_v,Y_v)\le e(Z_v',Y_v)$.
This proves~\eqref{eq:stackbounds}.
\end{proof}

\section{Two disjoint means and their comparison maps}\label{sec:unitend}

\sectionopening{In this section, we complete the proof of
Theorem~\ref{th:unitcomparison} by combining Lemma~\ref{lem:simulbudget}
with~\eqref{eq:stackbounds} and comparing two subspaces modulo a third.}

\begin{lemma}\label{lem:quotientcomparison}
Let $B_+,B_-\subseteq W$ be summands of equal length $\sigma$ and
let $Z_v\subseteq W$ be subspaces indexed by $v\in T$. Put
\[
  d_v^s=\ell(W/(Z_v+B_s)),\qquad k_v^s=\ell(Z_v\cap B_s).
\]
There are maps $\psi_v:B_+\to B_-$ with $E(\psi_v)\le 2(d_v^-+k_v^+)$
such that, for all $v,w\in T$ and every unit $U$ with $UB_s=B_s$
for both signs,
\[
 \operatorname{rk}(\psi_w U|_{B_+}-U\psi_v)
 \le d_v^-+d_w^-+e(UZ_v,Z_w)+k_w^- .
\]
\end{lemma}
\begin{proof}
On $B_+\cap(Z_v+B_-)$ define
$\psi_v$ by projection modulo $Z_v$
followed by a section into $B_-$
of its map to its image there.
Extend by zero on a complement in
$B_+$. Here $\ell B_\pm=\sigma$, the indicated
domain has codimension $\le
d_v^-$ in $B_+$, and the kernel
there has length $k_v^+$; hence
\[
                 E(\psi_v)\le2(d_v^-+k_v^+).
\]
For any such $v,w,U$, impose the indicated domain conditions
on $x$ at $v$ and on $Ux$ at $w$.
On this intersection require also
$U(x-\psi_v x)\in Z_w$.
Since $x-\psi_v x\in Z_v$, the total
codimension in $B_+$ is at most
$d_v^-+d_w^-+e(U Z_v,Z_w)$.
There $\psi_w Ux-U\psi_v x$
lies in $B_-\cap Z_w$, because
$\psi_w Ux-Ux\in Z_w$. Thus
\[
      \operatorname{rk}\big(\psi_w U|_{B_+}-U\psi_v\big)
           \le d_v^-+d_w^-+e(U Z_v,Z_w)+k_w^- .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:unitcomparison}]
Use the subspaces and weights of Lemma~\ref{lem:commoncuts}.
For each $a\in A$ put
\[
       M_a=\max_s w_{sa},\quad r_{0a}=e_a-M_a,\quad
             r_{sa}=M_a-w_{sa}\quad(s=+,-).
\]
All are $\ge0$ and
$r_{+a}r_{-a}=0$. By~\eqref{eq:stackweights}, for both $s$,
\[
         \sigma=\sum_a r_{sa}
               =\tfrac12\sum_a|w_{+a}-w_{-a}|>0.
\]
By~\eqref{eq:stackerror} choose
$\eta>0$ so small that
$\epsilon+\eta<2C_*\sigma$.

\proofstep{Common subspaces}
Apply Lemma~\ref{lem:simulbudget}
with the two disjoint sets $S_0,S_1$,
indices $(q,a)$ for $q=0,+,-$,
projectors $p_a$ and lengths
$r_{qa}$. Use tests indexed by
$(s,v)$ with target $Y_v$ and
the two lists $q=0,s$ over all $a$.
We obtain $B_{qa}\subset p_a W$ off
$S_0$. Enlarge each $B_{sa}$ ($s=\pm$)
in $p_aW$ to length exactly
$r_{sa}$, by
Lemma~\ref{lem:operatorlength} on
a complement in $p_a W$, moving
the extra sites off $S_0$ while
fixing supports off $S_0$ of the
original subspace and projector;
this can only increase
the right side of~\eqref{eq:simulbudget}.
Put $B_q=\sum_a B_{qa}$.

For fixed $s$ use~\eqref{eq:stackbounds}
with $X_{a,v}$ the sum of the two
spaces given in~\eqref{eq:simulbudget}
at $(0,a),(s,a)$ for the test $(s,v)$.
They are off $S_1$, their sum
has length at least each separate
length, and $Z_t$
for this test serves as $Z_v'$.
Since $r_{0a}+r_{sa}=e_a-w_{sa}$,
averaging~\eqref{eq:simulbudget}
gives
\begin{align*}
 \mathbb E_v e(B_0+B_s,Y_v)
 &\ge\sum_a(e_a-w_{sa})(1-\mathbb E_v\ell X_{a,v})
               +\mathbb E_v e(Z_v',Y_v)-\eta\\
 &\ge\sum_a(e_a-w_{sa})-\epsilon-\eta .
\end{align*}
Let
\[
     Z_v=Y_v+B_0,\qquad
     d_v^s=\ell(W/(Z_v+B_s)),\qquad
     k_v^s=\ell(Z_v\cap B_s).
\]
Then
\[
 \mathbb E_v\ell Z_v\le\sum_a(w_{sa}+r_{0a})=1-\sigma,\qquad
       d_v^s=1-\ell Y_v-e(B_0+B_s,Y_v),
\]
so by modularity and the last
estimate of excess,
\begin{equation}\label{eq:unitdefect}
       \mathbb E_v k_v^s\le\mathbb E_v d_v^s
                             \le\epsilon+\eta<2C_*\sigma.
\end{equation}
The letter $\mathcal U_l(v)$ preserves
each $B_q$ bijectively. On $B_{qa}$
it acts by $U_l(a,v)$, which is supported on
$S_0$ and so commutes with
a projector onto $B_{qa}$ chosen
off $S_0$. Hence
\begin{equation}\label{eq:unitmotion}
          \mathbb E_v e(\mathcal U_l(v) Z_v,Z_{\tau_l v})\le\epsilon
\end{equation}
by contraction on adjoining the
common subspace $B_0$.

\proofstep{Maps through the quotients}
Apply Lemma~\ref{lem:quotientcomparison} to $B_\pm$ and $Z_v$
with $w=\tau_l v$ and $U=\mathcal U_l(v)$; the same $\psi_v$
work for every $l$.
By~\eqref{eq:unitdefect} and~\eqref{eq:unitmotion}
the average vertex error and each
average letter error are at most
$8C_*\sigma$.

\proofstep{Scaling on the entire category}
Choose a projection $\widetilde q_{sa}$ onto $B_{sa}$ with
support disjoint from $S_0$ and put
\[
 q_{sa}=\widetilde q_{sa}p_a .
\]
Since $B_{sa}\subset p_aW$, $q_{sa}$ has image
$B_{sa}$ and is the identity there, so
\[
  q_{sa}^2=q_{sa},\qquad
  p_aq_{sa}=q_{sa}p_a=q_{sa},\qquad
  q_{sa}q_{sb}=0\quad(a\ne b),
\]
the last since $p_ap_b=0$. The supports of
the $q_{sa}$ avoid $S_0$. Choose one injection of the
sites fixing $S_0$ pointwise and missing these supports. In
the $a$th factor apply the injection and restrict the diagonal
action to the image of $q_{sa}$ as in
Section~\ref{sec:operatorrings}.
Summing over $a$ gives an
exact $K$-linear functor on the
entire product with weights $r_{sa}$. The image of
$\mathbf W$ identifies with $B_s$
by the sum of the inclusions, since
the projectors indexed by $a$ are orthogonal.
The images of the marked letters
are precisely the restrictions of
$\mathcal U_l(v)$ under this
identification, since the injection
fixes their input entries.

Finally apply the \emph{same}
functor scaling lengths by $1/\sigma$
to both outputs and to all comparison
maps. We obtain means with weights
$r_{sa}/\sigma$ and maps $\phi_v$
between their values on $\mathbf W$;
the weights are disjoint. The
errors in~\eqref{eq:unitcomparison}
are bounded by $8C_*$ on the padded
set and by
\[
               16C_*=\frac{1024j^2 K_0^3}{\sqrt b}\le\alpha
\]
on the original one, by~\eqref{eq:unitthreshold}.
\end{proof}

\section{Total error on a finite graph}\label{sec:graphmeans}\label{part:generic28}

\sectionopening{In this section, we reduce a finite graph to five involutions
and use Theorem~\ref{th:unitcomparison} to bound the sum of the vertex and
arrow errors in~\eqref{eq:grapherror}.}

Retain $R$ and the central field $K$ of
Theorem~\ref{th:unitcomparison}. In particular,
\eqref{eq:wideflags} holds with the same $K_0$ at unbounded levels.
To bound the sum of all discrepancies
on a finite diagram we use only five
involutions and additional copies
of the vertex set.

\begin{theorem}\label{th:graphmeans}
Let $(V,\mathcal E)$ be a finite
directed multigraph, allowing loops
and parallel arrows, with indegree
and outdegree at most $d\ge1$ an
integer. For each $a\in A$ take a
diagram of finite projectives with
vertices $X_{a,v}$ of length at
most $m$ and arrows $f_{a,e}$.
Take $B\ge |V|m$, $B>0$, $z>0$.
Set
\begin{equation}\label{eq:graphthreshold}
 \begin{gathered}
       j=12d+2,\qquad a_0=\lceil\log_2 j\rceil,\qquad
       t=2^{a_0},\\
       H_{\rm gr}(d,B,z)=
                H\left(5,\frac{z}{4B t(2+4a_0)}\right)
 \end{gathered}
\end{equation}
with $H$ from~\eqref{eq:unitthreshold}.

If $|A|\ge H_{\rm gr}(d,B,z)$, there
exist disjoint means $P_+,P_-$ and
maps $\psi_v:P_+X_{\cdot,v}\to P_-X_{\cdot,v}$
satisfying
\begin{equation}\label{eq:grapherror}
       \sum_v E(\psi_v)+
          \sum_{e:v\to w}\operatorname{rk}\big(
            \psi_w P_+f_{\cdot,e}-P_-f_{\cdot,e}\psi_v\big)
                       \le z .
\end{equation}
\end{theorem}
\begin{proof}
Assume $V\ne\varnothing$
and $m>0$; otherwise two
distinct evaluations suffice.

\proofstep{A summed bound for $j$ unit letters}
In the situation of
Theorem~\ref{th:unitcomparison} with
$T=V$ take $t$ copies indexed by
binary sequences of length $a_0$. Assign the $j$
letters to the copies, padding with
identities. On the enlarged vertex
set take one involution acting by
the assigned letter within each
copy. For the other four involutions
keep $v$ unchanged and use identity
units; in pairs they implement the
two permutations $\rho_e$ of words
given by cyclic rotation to the
left and then adding $e$ modulo two
to the last binary coordinate, $e=0,1$. Each
$\rho_e$ is a product of two
involutions, as is seen on each
cycle by first applying $i\mapsto-i$
and then $i\mapsto 1-i$ with cyclic
numbering.

Apply Theorem~\ref{th:unitcomparison}
to these five at tolerance
$\beta=z/(4B t(2+4a_0))$.
Let $u_{v,k}$ be the resulting
maps at word $k$. For each $e$,
\[
          \mathbb E_{v,k}\operatorname{rk}
                   (u_{v,k}-u_{v,\rho_e k})\le 2\beta
\]
by the triangle inequality and
uniformity after the first involution.
Beginning at uniform $k$, take
$a_0$ steps with independent fair
choices of $e$. Each intermediate
word is uniform and the last word
$k'$ is uniform independently of
$k$, since the added binary coordinates change
different original positions, each once. Therefore
\[
          \mathbb E_{v,k,k'}\operatorname{rk}
                         (u_{v,k}-u_{v,k'})\le 2a_0\beta .
\]

Choose one $k_0$ by averaging so
that $\phi_v=u_{v,k_0}$ satisfies
\[
       \mathbb E_v E(\phi_v)
         +2\mathbb E_{v,k}\operatorname{rk}(\phi_v-u_{v,k})
                              \le(1+4a_0)\beta .
\]
For the letter assigned to $k$,
changing from $u_{v,k}$ to $\phi_v$
increases the discrepancy by at most the sum of the two endpoint changes. The
endpoint vertices are uniformly
distributed at both ends for that
letter. Summing and using the
estimate for the first involution
on the sum of the original letter
discrepancies, we get
\begin{equation}\label{eq:summedletters}
 \begin{aligned}
  &\mathbb E_v E(\phi_v)+
     \sum_{l=1}^j\mathbb E_v\operatorname{rk}
       \big(\phi_{\tau_l v}P_+U_l(\cdot,v)
                        -P_-U_l(\cdot,v)\phi_v\big)\\
  &\hspace{4cm}\le t\beta+t(1+4a_0)\beta
                          = t(2+4a_0)\beta .
 \end{aligned}
\end{equation}

\proofstep{Representing arbitrary morphisms}
First take $m=1$. Represent each
$X_{a,v}$ as the image of a
projector $p_{a,v}$ on $W$, by
Lemma~\ref{lem:operatorlength}.
Extend each arrow by zero on the
chosen complement. We now choose
the $j$ letters to which the last
construction is applied.
Take matrix units of order two off
the supports of all entries. We
write two by two matrices using
these units inside $R$, so that
$\diag(f,f)$ is precisely $f$ for
each of the given entries.

Colour the nonloops greedily by
$4d-1$ matchings ignoring orientation
(each endpoint has at most $2d-1$ other
incidences).
For each matching take two letters
exchanging the endpoints of each
pair. For $e:v\to w$ in that
matching and $f=f_{a,e}$ use
outgoing units at $v$ given by
\[
           \begin{pmatrix}f&1\\1&0\end{pmatrix},
              \qquad
           \begin{pmatrix}0&1\\1&-f\end{pmatrix}.
\]
Use their inverses on return and
identity at unused vertices. These
matrices are mutual inverses with
difference $\diag(f,f)$, so the rank
of the discrepancy for $f$ is at most the sum of the ranks of the
two outgoing discrepancies.

Use $d+1$ lists of endomorphisms
at all vertices, the loops padded
by zeros and one list for the
projectors $p_{a,v}$.
For each list take four further
letters fixing the vertices with
involutions
\[
   S(f)=\begin{pmatrix}1&f\\0&-1\end{pmatrix},\quad
   T(f)=\begin{pmatrix}1&0\\f&-1\end{pmatrix},\quad
   D=S(0),\quad J=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Indeed $f=(S(f)+T(f)-2D)J$, also
in characteristic two. To bound a
discrepancy of a product insert the
intermediate comparison between the
factors and use subadditivity and
the rank inequalities for composition.
So the error for $f$ is at most
the sum of the errors for $S(f),T(f),J$ and
twice that for $D$. Counting
letters with these separate positions
for each list gives
$2(4d-1)+4(d+1)=12d+2=j$.

\proofstep{Returning to the vertices}
Write $u=\phi_v$ at one vertex and
$p,q$ for the images of its retract
projector under the two means.
The change on replacing $u$ by
$u'=qup+(1-q)u(1-p)$ has rank
at most that of $qu-up$, since
\[
                     u-u'=(2q-1)(qu-up).
\]
This increases $E$ by at most twice
the rank of this change, by the
identity
$E(u)=\ell\operatorname{dom}u+
\ell\operatorname{codom}u-2\operatorname{rk}u$.
Take for $\psi_v$ the desired block of $u'$;
$E(\psi_v)\le E(u')$ by direct sum additivity.
For each extended arrow the new
discrepancy is simply a block of
the old one, since the extension
was zero on the complement and has
image in the target retract.

So the projector discrepancy
occurs once per vertex. The vertex
term and the nonloop terms each
are bounded by their corresponding
sums in~\eqref{eq:summedletters},
the loops at most twice and the
projector corrections at most four
times. Multiplying the total there
by $4|V|$ suffices for the left
side of~\eqref{eq:grapherror}.

For general $m>0$, first apply
the common scaling functor by
$1/m$ to every input, then use
the argument just given for vertex
lengths at most one. Finally apply
one common scaling functor by $m$
to both means and all comparison
maps. Composition gives means on
the original product with the same
disjoint weights, since the two
scalings cancel in lengths. The
total error is at most
$4|V|m t(2+4a_0)\beta\le z$.
\end{proof}

\section{A comparison in successive directions}\label{sec:measuredmeans}

\sectionopening{In this section, we apply Theorem~\ref{th:graphmeans} in
successive directions. In~\eqref{eq:allmatcherrors} we include each square in
the estimate for its larger index.}

The entries
of a diagram may mix different
cells and different branches. Its
size here counts the displayed
objects and arrows, treating a
direct sum over the branches as
one object when that is how the
measure is assigned.

\subsection{Data, choices and conclusion}\label{sub:generic176-1}

\sectionopening{In this subsection, we specify the order in which the sizes
in~\eqref{eq:matchingsizes} and the tolerances are chosen.
Section~\ref{sec:matchlimit} completes the proof for all events.}

Fix a number $s\ge1$ of directions,
a finite directed graph with $v_*$
vertices and $x_*$ arrows, a positive
integer $h_*$ and $c_*\ge1$. Use the
arithmetic probability of
Lemma~\ref{lem:packcolours} with a
fixed finite symmetric set $\Delta$
containing $1$, and write $C,D$ for its
two bounds. For $1\le i\le s$
let $\zeta_i>0$ be a desired error,
possibly depending on
$R_1,\ldots,R_{i-1}$.

Make the following choices in increasing
order of $i$. Put $e'_0=0$,
$e'_r=r2^{r-1}$ for $r>0$, and
\begin{equation}\label{eq:matchingnumbers}
 \begin{aligned}
   v_i'&=2^{i-1}v_*,&
   x_i'&=2^{i-1}x_*+e'_{i-1}v_*,
                   &p_i'&=\prod_{j<i} R_j,\\
   d_i'&=\max\{1,x_* h_* D+\sum_{j<i}R_j\},&
   B_i'&=\max\{1,v_i'p_i' c_* C\}.
 \end{aligned}
\end{equation}
Use the omitted mass allowance
$\epsilon_i$ and size $R_i$ given by
\begin{equation}\label{eq:matchingsizes}
 \epsilon_i=\min\left\{\tfrac12,
           \frac{\zeta_i}{4(1+v_i'+x_i')(1+c_*)}\right\},
 \qquad
 R_i=2^{\sum_{j<i}R_j} H_{\rm gr}(d_i',B_i',\zeta_i/2).
\end{equation}
Each $R_i\ge2$ is an integer. These choices are independent
of the finite auxiliary index set
$\mathcal I$ in Lemma~\ref{lem:packcolours}.

Set
\[
  A_i=[R_i],\qquad \mathcal T=\prod_i A_i.
\]
Let $R$ with central field $K$ satisfy the hypotheses of
Theorem~\ref{th:unitcomparison} with constant $K_0$ at unbounded
levels. For every $a\in\mathcal T$ take a diagram of vertex
objects $X_{a,v}$ and arrows $f_{a,e}$ as in
Theorem~\ref{th:graphmeans}. Assume the following.
\begin{enumerate}
\item Each vertex has Boolean event
projections on $\Omega\times\mathcal I$,
written $P_{a,v}(U)$, unital,
multiplicative for intersections
and additive for disjoint unions.
With product probability $\mu_{\mathcal I}$,
assume
\begin{equation}\label{eq:matchdensity}
      \ell\big(P_{a,v}(U)X_{a,v}\big)
                           \le c_*\,\mu_{\mathcal I}(U)
\end{equation}
for all $a,v,U$.
\item Each arrow type $e:v\to w$
has a list of at most $h_*$ moves
as in Lemma~\ref{lem:packcolours},
common to all tuples. For each
$a$ the arrow is a sum of maps
$F$ with
\[
          F P_{a,v}(U)=P_{a,w}(\gamma U)F
\]
for moves $\gamma$ in this list.
If separate component discrepancies
are required, include those components
as separate arrows in $x_*$.
\end{enumerate}
Write $X_v=(X_{a,v})_a$, and likewise
$f_e$ and $P_v(U)$, as objects and
arrows in the product category.

\begin{theorem}\label{th:measuredmeans}
Under these assumptions one can
take, in a single extension of the
operator ring, a mean $J_\sigma$
on the full product for each
$\sigma\in\{+,-\}^s$ and maps
\[
          T_{i,\sigma,v}:J_\sigma X_v
                      \longrightarrow J_{\sigma^i}X_v
                  \qquad(\sigma_i=+)
\]
where $\sigma^i$ changes sign at
$i$ alone.

The following assertions
hold simultaneously.
\begin{enumerate}
\item There are partitions
$A_i=A_i^+\sqcup A_i^-$
such that every tuple of positive
weight for $J_\sigma$ lies in
$\prod_i A_i^{\sigma_i}$. Both
parts are nonempty for every $i$.
\item Each comparison intertwines
the two images of $P_v(U)$ for
every event $U$. It also intertwines
the images of multiplication on
$X_v$ by every function
$a\mapsto u(a)\in K$ independent
of $a_i$.
\item For any fixed $i$ and any
fixed choice of later signs, use
all $\sigma$ with these later signs,
$\sigma_i=+$ and earlier signs
arbitrary. Then
\begin{equation}\label{eq:allmatcherrors}
 \begin{aligned}
 &\sum_{\sigma,v} E(T_{i,\sigma,v})\\
 &+\sum_{\sigma,\,e:v\to w}
      \operatorname{rk}\big(T_{i,\sigma,w}J_\sigma f_e
                  -J_{\sigma^i} f_e\,T_{i,\sigma,v}\big)\\
 &+\sum_{\substack{\sigma,v,\,j<i\\ \sigma_j=+}}
      \operatorname{rk}\big(T_{i,\sigma^j,v}T_{j,\sigma,v}
                   -T_{j,\sigma^i,v}T_{i,\sigma,v}\big)
                  \le \zeta_i .
 \end{aligned}
\end{equation}
\item The means can be taken in
the form of~\eqref{eq:projectivemean},
using a common injection of the
input sites, with multiplicity
projectors supported off its image.
\end{enumerate}
\end{theorem}

In particular each square discrepancy in~\eqref{eq:allmatcherrors}
enters the bound for the larger index of the pair. The earlier tolerances
need no adjustment for the number
of subsequent candidates. Even for
a single comparison the exact
intertwining of events in (2) is
different from the rank control of
marked arrows in (3).

\subsection{Finite event requests}\label{sub:generic176-2}

\sectionopening{In this subsection, we choose partitions in decreasing order
of the indices so that the subsequent construction of means in increasing
order preserves the required event projections of
Theorem~\ref{th:measuredmeans}.}

\proofstep{Proof for a finite family of events}
First require (2) only on a finite family of events, retaining
all transverse scalar conditions.
Construct partitions as in
Lemma~\ref{lem:packcolours} with
omitted mass $<\epsilon_i$ in
\emph{decreasing} order of $i$.
For each $i$ include in the requests
all the cells from every later
partition as well as the original
finite list. Each partition is
common to all candidate tuples,
and no comparison maps have been chosen
yet.

Proceed in \emph{increasing} order
of $i$. At the start of step $i$
and for every fixed tail of entries
$a_i,\ldots,a_s$ we have a mean
for each choice of signs on the
first $i-1$ indices, and comparison
maps for their edges.
These are means on the product
over the earlier entries, equivalently
on the full tuple product composed with restriction to the
specified tail. We maintain signed partitions
of each earlier list common to all
these corners at that tail, containing
the supports of the corresponding
means on the specified sides. At
$i=1$ we have the identity on the
single position with the given tail,
and no earlier partitions or
comparisons.

Fix now $a_{i+1},\ldots,a_s$. As
$a_i$ varies there are at most
$2^{\sum_{j<i}R_j}$ lists of the
earlier signed partitions; an index used by neither
sign is assigned to one part. By
\eqref{eq:matchingsizes} we may
retain $H_{\rm gr}(d_i',B_i',\zeta_i/2)$
choices of $a_i$ with a common
earlier list, before any choice of mean in
direction $i$.

For every retained candidate form
one diagram with all the $2^{i-1}$
earlier signed copies of the original
diagram and the comparison arrows
for all earlier edges at every
vertex. Here and below the original
diagram at a signed corner means
its image by the corresponding
mean. The numbers of vertices and
arrows are at most $v_i',x_i'$,
since an $r$-cube has $e'_r$ edges.
Theorem~\ref{th:graphmeans} is applied
once to a graph of blocks of this
whole diagram, with one pair of
means for every earlier corner and
all its arrows.

\subsection{The common graph of blocks}\label{sub:generic176-3}

\sectionopening{In this subsection, we use Lemma~\ref{lem:packcolours} to
control the size of each summand in the finite graph to which we apply
Theorem~\ref{th:graphmeans}.}

Split each such vertex by the
projections associated to the full
initial tuple $(a_1,\ldots,a_{i-1})$. These
are the images by the corresponding
mean of the coordinate projections
in the input product, one for
each of $p_i'$ initial tuples; they are
orthogonal, sum to $1$ and commute
with the event projections. Split
further by the current cells, for
now keeping only their union.
Retain zero blocks in the indexing.
With $N$ the number of cells,
every block has length $\le
c_* C/N$ for every candidate,
since~\eqref{eq:matchdensity} persists
after any earlier mean by convexity.
The graph has at most $v_i'p_i'N$
vertices, and $v_i'p_i'N\cdot c_*C/N\le B_i'$.

Use a common graph of all possibly
nonzero blocks of each arrow, with
zeros for blocks absent in a
particular candidate. Directed degrees:
\begin{enumerate}
\item Original arrows preserve the
initial tuple by the componentwise identities
in the input product. For each such
arrow a given source cell meets at
most $h_*D$ possible target cells,
by the move list, and likewise in
reverse, since a target
projection disjoint from the moved
source kills each component
of the arrow. These identities pass
through earlier means, so the same
list works across all candidates.
\item A comparison in a preceding
direction $j<i$ preserves the current
cells and every earlier coordinate
except possibly $j$, by induction with the construction
below. At step $j$ the selected
cells distinguished every current
cell and the comparison was extended
by zero outside their union, and was
diagonal on all earlier indices
then present. Indices between $j$
and $i$ were then fixed in the tail,
and subsequent means applied to
these comparisons preserve the
resulting identities entrywise.
Thus this comparison can meet at
most $R_j$ initial tuples of the opposite sign, in
the same cell, in either direction.
At a given signed vertex there
is only one incident such edge
per $j$.
\end{enumerate}
Together these bounds give $d_i'$
in~\eqref{eq:matchingnumbers}; here it is used that the possible
moves are common to the tuples.

Apply Theorem~\ref{th:graphmeans}
at error $\zeta_i/2$ to the retained
candidates. Use the resulting two
means on the product over these
candidates, precomposed with the
earlier means and the restriction
to this sublist, to get an
exact mean at each new corner,
with weights the products of the
new and previous weights for the
successive choices. The two new
supports are disjoint in coordinate
$i$, and the common earlier
partitions respect all the previous
signs. Extend to partitions as
above. Apply each new mean also
to all preceding comparisons on
the corresponding side.

\subsection{Reassembly}\label{sub:generic176-4}

\sectionopening{In this subsection, we add the errors on the retained cells
and bound the contribution of the omitted set by its measure,
obtaining~\eqref{eq:allmatcherrors} for finitely many events.}

For the new comparisons take the
direct sum of the block maps over
cells and initial tuples, using the
canonical isomorphisms for images
of sums by additive functors.
Extend by zero on the omitted
source and into the covered target.
These maps intertwine the requested events and the later cell
projections. Each such projection preserves the omitted summand
and acts by zero or the identity on a covered cell. Indeed,
\eqref{eq:matchdensity} and faithfulness of length give
\[
            \mu_{\mathcal I}(U)=0\quad\Longrightarrow\quad
                  P_{a,v}(U)=0 .
\]
So events equal up to a null set have equal projections.
The new maps intertwine every scalar
function of the transverse indices.
For fixed initial tuple and remaining tail
it is a single scalar in $K$ on
the moving list and both means
are $K$-linear. This
applies to transverse tuple
projections, taking $\{0,1\}$-valued functions.
All earlier comparison identities
with the indicated events and
transverse scalars persist under
the new mean, by applying it to
the corresponding equalities on
the retained candidate list.

On the covered blocks the vertex
errors add. Each discrepancy of
an entire arrow between covered
parts has rank at most the sum of
its block discrepancies, by inserting
the source and target projections,
so the total there is $\le
\zeta_i/2$. At each unsplit vertex
the omitted source and target contribute
at most $2c_*\epsilon_i$ together
by~\eqref{eq:matchdensity}, which also bounds the extra rank
at each unsplit arrow: for
an arrow $f$ of the diagram before
splitting, write $f^\pm$ for its
two new images and $p_\pm,q_\pm$
for the covered projections at
source and target. With $T_v,T_w$
the new comparisons, we have
$T_v=p_- T_v p_+$, $T_w=q_- T_w q_+$.

The two remaining terms in the
discrepancy are
\[
        T_w f^+(1-p_+),\qquad -(1-q_-) f^- T_v.
\]
Their ranks are bounded by the
omitted positive input and negative
output lengths, also for the earlier comparison
arrows. Overall the error is at most
\[
             \zeta_i/2+2(v_i'+x_i')c_*\epsilon_i\le\zeta_i .
\]
For an earlier comparison arrow the
discrepancy is precisely the square
in~\eqref{eq:allmatcherrors}, so all terms of that
bound are obtained for the current $i$ and the
chosen later tail.

At any earlier index, for each
fixed choice of subsequent signs
so far, applying a further mean
takes the weighted average of its
previous error sums. This holds
since kernels, cokernels and images
are split and the \emph{same} weights
apply throughout the earlier diagram.
So the earlier bounds persist,
also after the choices of each
new sign, and induction gives (1)--(3)
for the finite request.

\section{The common realization for all events}\label{sec:matchlimit}

\sectionopening{In this section, we complete the proof of
Theorem~\ref{th:measuredmeans} by realizing the finite constructions with a
common embedding and passing to a dense algebra of events.}

\subsection{One copy of the input matrices}\label{sub:generic177-1}

\sectionopening{In this subsection, we put the means of
Section~\ref{sec:measuredmeans} in the form~\eqref{eq:projectivemean} with
the same embedding of the input matrices for every finite list.}

\begin{lemma}\label{lem:commoninjection}
For any countable collection of finite lists of events with the same
data in Theorem~\ref{th:measuredmeans}, the constructions
of Section~\ref{sec:measuredmeans} can be made in one ring with a
common injection $\lambda:\Xi\to\Xi$ for all final means, where
$|\Xi\setminus\lambda(\Xi)|=|\Xi|$. Each mean has the
form~\eqref{eq:projectivemean} with multiplicity projectors supported
off $\lambda(\Xi)$. The identifications preserve all the rank
estimates in~\eqref{eq:allmatcherrors}.
\end{lemma}
\begin{proof}

Take any countable collection of
finite requests for the same input
data. At a fixed step of
Section~\ref{sec:measuredmeans}
we can perform all its applications
of Theorem~\ref{th:graphmeans}
in parallel in the same ring, with
the same site injection at each
scaling operation for all requests,
tails and signs: after the step each mean, viewed
on the entire tuple product by
restriction to its tail, can be
taken to be a direct sum of terms
\begin{equation}\label{eq:injectedterm}
                    e_b\,\lambda(X_{a(b)}).
\end{equation}
Here $\lambda$ denotes both one
injection $\Xi\to\Xi$ whose image
has complement of cardinality
$|\Xi|$ and the corresponding
copying map on matrices, and the
projector $e_b\in R$ has support
disjoint from $\lambda(\Xi)$.
The product in~\eqref{eq:injectedterm}
means diagonal restriction of the
copied idempotent presentation
and the same for all arrows;
different summands get their
own coordinates.

For a family of preliminary scalings
in Theorem~\ref{th:graphmeans},
choose their multiplicity projections
first as in Section~\ref{sec:operatorrings}.
Choose one injection missing the countable union of their supports,
with complement of full
cardinality. It need not fix any
noncentral coefficient at this stage.
After choosing the retracts and
indices, take $S_0$ in the proof of
Theorem~\ref{th:unitcomparison} large
enough for the units in \emph{all}
these instances; it is still countable.
Perform the subspace choices separately
with this $S_0$. Their defining
projectors at the scaling step of
Section~\ref{sec:unitend} have a
countable union of supports disjoint
from $S_0$.

Thus we may use a single
injection fixing $S_0$ and avoiding
this union, again with complement of
full cardinality. For the remaining
common scalings within each instance,
including the factor $1/\sigma$
there, apply the first construction
with the required factors, which can
differ across instances. The same operations apply also to
a step giving only zero vertex
objects, by retaining the ordinary
construction with a positive upper
cap. With empty graph and no vertex
conditions use distinct evaluations
followed by the same copying map.

All these maps fix central scalars, and
\eqref{eq:injectedterm} is preserved
under composition: an inner term
$e\,\lambda_0(X)$ followed by an
outer restriction with $f,\lambda_1$
gives
\[
              f\,\lambda_1(e)\,(\lambda_1\lambda_0)(X).
\]
The projectors commute, the
support of their product avoids
the composed image, and all multiplicities
are finite within each request.
Restriction to a chosen sublist
of candidates or to a tail simply
changes the tuple indices. Induction
gives one common $\lambda$ for
all final means for the countable
collection. The products of the
projections here are internal to the
construction of the means. The
comparisons are transported by
functoriality and by the identifications
of their source and target terms.

For a final mean we have
$\sum_b\ell(e_bW)=1$ by evaluation
on the tuple of units.
Identify $\bigoplus_b e_bW$ with
$W$ by Lemma~\ref{lem:operatorlength}.
This isomorphism and its inverse
can be chosen supported off
$\lambda(\Xi)$, by moving their extra
countably many sites into the
complement while fixing the supports
of the $e_b$; so their entries
commute with \emph{every} copied
matrix entry. Grouping the summands by $a(b)=a$
gives orthogonal projections $p_a$
on $W$ with $\sum_ap_a=1$, whose lengths
are the corresponding probabilities
(evaluate on the tuple supported
at $a$).

On each group of summands
the same identification, used in
all free coordinates, identifies
the pieces of~\eqref{eq:injectedterm}
with the restriction of the copied
entry to $p_a$, naturally on
all matrices; this is the form
\eqref{eq:projectivemean}. Use these
identifications at both ends of
every comparison. The operation
conjugates every square by the
same change at each occurrence of
a vertex and preserves all rank
estimates.
\end{proof}

\subsection{Passage to all events}\label{sub:generic177-2}

\sectionopening{In this subsection, we pass to the ultraproduct for a
countable algebra and extend the intertwining identities of
Theorem~\ref{th:measuredmeans} by continuity in the measure of the symmetric
difference.}

\begin{proof}[Completion of the proof of Theorem~\ref{th:measuredmeans}]
The Boolean algebra generated by
a countable base of the arithmetic
space and the auxiliary singletons
is dense for the distance
$\mu_{\mathcal I}(U\triangle U')$:
the sets approximable
to every accuracy form a sigma
algebra, by truncating countable
unions in the finite measure and
first handling finite unions.
This contains all Borel events,
and the assertion extends to the
completion by null approximation.
Take increasing finite lists
exhausting the algebra, including
the auxiliary singleton conditions.
Apply Lemma~\ref{lem:commoninjection} to these lists
and, by finiteness
of the tuple table, pass to an infinite
subsequence on which all the signed
partitions of all the $A_i$ are
constant.

Use the rank quotient of copies
of $R$ along a nonprincipal
ultrafilter on this subsequence;
Proposition~\ref{prop:oplimit}
gives one extension
with the constant embedding.
Take the sequences of multiplicity
projectors and use the constant copy
by $\lambda$ of every given entry.
Their supports are still disjoint
from $\lambda(\Xi)$ by taking a
countable union. The projectors are
orthogonal with sum $1$ at each
corner, and the new weights are
the ultralimits of the old ones.
This defines exact $K$-linear
means of the required form on the
full product category. Each
individual matrix computation has
fixed size: a presentation
of a fixed tuple of objects needs
at most the sum of the sizes of the idempotent
matrices presenting the tuple entries, using one projector
per tuple entry after the preceding
identification, and so the comparison
maps have fixed matrix sizes.
All identities and ranks pass to
the quotient, by the fixed-size
calculation of Section~\ref{sec:operatorrings}.
This includes the vertex errors,
by expressing $E$ in terms of the
two lengths and image rank.
Hence~\eqref{eq:allmatcherrors}
holds. Positive limiting weights
obey the selected sign restrictions.
Nonemptiness of both sets follows
by taking a positive weight at a
corner of each sign.

Every event identity on the dense
algebra holds from some index
onwards, hence exactly in the
quotient. For arbitrary events,
\[
         \operatorname{rk}(P_{a,v}(U)-P_{a,v}(U'))
                  \le c_*\mu_{\mathcal I}(U\triangle U')
\]
since this difference is supported
on the symmetric difference, and the
bound persists after any mean.
So the two endpoint errors in extending
the intertwining identity total at most twice
this bound, which is arbitrarily small. Faithfulness
proves equality for every event.
Every transverse scalar identity
passes directly, since it holds
for every finite request.
\end{proof}

In particular restriction to each
auxiliary singleton gives separate
comparison maps there. Intertwining a scalar which
distinguishes the two moving lists cannot be required:
the indicator of the positive list
is $1$ at the
positive end and $0$ at the negative
end, which would force the comparison to
vanish.

\section{Two line bundles and a curve in each direction}\label{sec:edgecurves}

\sectionopening{In this section, we construct a curve in each direction and
choose sections whose restrictions to the full generic jet define the arrows
of Section~\ref{sec:edgegraph}.}

We follow \emph{constantterm} \cite{CT} in using
a curve for each moving root to construct
the face diagram. For the comparison
with the jet of Section~\ref{sec:compactreading},
the tests in each direction come from
sections on one projective curve, and a
functional on the intersection of two
opens describes the data on an edge.
We use the whole jet, including
its nilpotents. The ordinary scalar choices are made before
any table of arithmetic parameters
or choice of direction vectors.

\subsection{The fixed rectangle}\label{sub:generic178-1}

\sectionopening{In this subsection, we specify the finite family of line
bundles in~\eqref{eq:edgetwopos} needed for the multiplication maps of
Section~\ref{sec:frameprices}.}

Use $X,h_X,\theta=\ell_0 h_X$ from
\eqref{eq:orderedgraph}, including
the choice of the graph forms in
Section~\ref{sec:scalarpole}, and
the product $\mathcal Y$ with
auxiliary projective space as in
Section~\ref{sec:generatedproduct}.
Its line $h$ has components
$(\theta,1)$. Keep the constants
of Section~\ref{sec:chartsubs},
writing $c_{\rm box}$ for $c$ in
\eqref{eq:chartinequalities}, and take the whole rectangle
\[
       \mathcal B_*=\{(b,j):0\le b,j\le b_1\},
                  \qquad t_*=|\mathcal B_*|.
\]

It includes the diagonal $b=j$
from $c_{\rm box}$ to $c_{\rm box}+r$
in~\eqref{eq:largesections}. For
$\beta=(b,j)$ we need the two lines
on $X$ in~\eqref{eq:secondkernel}
for $G=0$ there. Write
\begin{equation}\label{eq:edgetwopos}
 \begin{aligned}
   L_{\beta,0}&=b\theta+A_f,& L_{\beta,1}&=b\theta+3A_f,\\
   Z_{\beta,0}&=b\ell_0 H^\#+A_f,&
   Z_{\beta,1}&=b\ell_0 H^\#+3A_f .
 \end{aligned}
\end{equation}
In defining $L_{\beta,\nu}$, line bundles from $P$
are pulled back by $\varpi$.

The $Z_{\beta,\nu}$ are their
evaluated lines on $B$, as
$H^\#=(1+\lambda_g)H$. In both
positions the auxiliary degree is
$j$, unaffected by the base shift.
Use all pairs $(Z_{\beta,\nu},j)$,
$\nu=0,1$, to choose the common
point, orders, compact lift and
named pieces in Sections~\ref{sec:compactreading}
and~\ref{sec:compactmeasured}.
We require the auxiliary jet
presentation there for $0\le j\le b_1$.
Any extra requested auxiliary jet
test must be included with its
\emph{output} shift as in
Section~\ref{sec:auxlocal}. The
right tests of
Section~\ref{sec:orderedtests} on
the positive object have their own
good module calculation.

\subsection{A schematic closure}\label{sub:generic178-2}

\sectionopening{In this subsection, we take the schematic closure over $F_i$
so that the restrictions in~\eqref{eq:edgefraction} retain the nilpotent
structure of the jet.}

Use the ordered extension
$L_o=k(w_1,\ldots,w_s)$ of $\kappa$
from Section~\ref{sec:orderedmean}.
Put $\mathfrak j_o=\mathfrak j\times_\kappa L_o$
and view it on the graph $\iota$
in $X_\eta$ of
Section~\ref{sec:orderedgraph}.
For direction $i$ put
\[
          F_i=k(w_l:l\ne i),\qquad L_o=F_i(w_i).
\]
Take the base change of $X$ to
the generic point of the other
$s-1$ pencils, leaving the $i$th
pencil projective. This is projective
over $F_i$, with generic fibre over
that last pencil the ordered generic
scheme $X_\eta$, since the ordered
roots give a finite map to the
parameter space with a single generic
point above the generic point by
Section~\ref{sec:orderedmean}. Take
the schematic closure $\mathcal C_i$
of the graph of $\mathfrak j_o$ in
this projective scheme.

Concretely on an affine chart
over an affine parameter line
take the inverse image under
localization of the generic ideal;
these ideals agree on overlaps, and
the coordinate ring on each chart
of the closure injects into its
generic localization. Thus on any
open containing the generic jet,
restriction of sections of an
invertible sheaf to that jet is
injective (use local
trivializations); this retains all
nilpotents.

Every component is
the closure of a point of the
generic jet, since the injection
implies topological density and
there are only finitely many such
points. Its function field is
finite over $F_i(w_i)$, hence of
transcendence degree $1$ over $F_i$.
The components have dimension one
by \cite[Lemma 116.1, tag 00P0,
p.~276]{CA} on their integral
affine opens. No smoothness or
separability of a jet point is
used. Throughout $\mathcal C_i$
the other ratios have their fixed
values, and $x_l$ for $l\ne i$
trivializes the corresponding line.

\subsection{Two affine opens and a finite spanning list}\label{sub:generic178-3}

\sectionopening{In this subsection, we prove Lemma~\ref{lem:jetcover} by
choosing a common twist for the line bundles in~\eqref{eq:edgetwopos}.
Vanishing of first cohomology gives the description of sections on the
overlap used in Section~\ref{sec:edgeall}.}

\begin{lemma}\label{lem:jetcover}
For every $i$ and every very ample line bundle $H_i'$ on $\mathcal C_i$
there are sections $a_i',b_i'$ of $H_i'$ generating individually at the
generic jet whose principal opens cover $\mathcal C_i$. For one common
$n_i'$ and every $L=L_{\beta,\nu}$ in~\eqref{eq:edgetwopos}, the sheaf
$\mathcal E_{i,L}=\OO_{\mathcal C_i}(n_i'H_i'-L)$ is globally generated
and has $H^1=0$. Its space of sections has a finite $F_i$-basis
containing a section generating on the entire generic jet.

Every section of $\mathcal E_{i,L}$ on the overlap is a difference of
restrictions from the two opens, uniquely up to adding the same global
section to both terms.
\end{lemma}
\begin{proof}
A section of $H_i'$
in the coordinate span avoiding all
the generic points has only finitely
many zeros since each component is
a curve; choose the second section
also avoiding these zeros. Each
excluded condition is a proper
linear subspace over the infinite
field $F_i$, and finitely many such
subspaces cannot cover, as is seen
by multiplying nonzero linear forms
vanishing on them. The principal
opens $U_i',V_i'$ and their
intersection are affine by the
projective embedding.

For every line $L$ on $X$ write
\[
       \mathcal E_{i,L}=\OO_{\mathcal C_i}(n_i' H_i'-L).
\]
Take $n_i'$ large enough that for
all the line bundles $L_{\beta,\nu}$ of
\eqref{eq:edgetwopos}, $\mathcal E_{i,L}$
is generated by its global sections
and has vanishing positive cohomology.
The spaces of these sections are
finite-dimensional over $F_i$:
take the coherent direct
image of the inverse line under the
closed embedding in projective space
over $F_i$. Apply \cite[Lemmas 2.4
and 14.1(1),(3),(4), tags 089W and
01YS, pp.~3,35]{COH}. Twisting a
finite presentation by a sufficiently
large power makes each of the finitely many
lines generated by homogeneous forms.

Choose for each of these spaces
a basis $\mathcal R_{i,L}$ including
an element generating on the whole
generic jet; it exists by generation and the
same finite avoidance argument, since a nonzero value
in every residue field suffices.
Use the fractions
\begin{equation}\label{eq:edgefraction}
             \varphi_i(r)=r/(a_i')^{n_i'}
                  \quad (r\in\mathcal R_{i,L})
\end{equation}
restricted to $\mathfrak j_o$.
These are sections of $-Z_{\beta,\nu}$, with $Z_{\beta,\nu}$ as in~\eqref{eq:edgetwopos}, and the
distinguished fraction is a
trivialization there. The same
fraction notation is used on
the generic jet for sections over
either open or their intersection.

Let $A_{i,L},B_{i,L},D_{i,L}$
be the sections of
$\mathcal E_{i,L}$ on $U_i'$, $V_i'$, $U_i'\cap V_i'$,
intersected via the
inclusions in the generic jet. For any
$L$ the complex of this cover gives
\begin{equation}\label{eq:edgesum}
 \begin{aligned}
    A_{i,L}\cap B_{i,L}
                &=H^0(\mathcal C_i,\mathcal E_{i,L}),\\
    D_{i,L}/(A_{i,L}+B_{i,L})
                &\simeq H^1(\mathcal C_i,\mathcal E_{i,L}).
 \end{aligned}
\end{equation}
Indeed the map to the overlap
is the difference of restrictions, and
the cover computes cohomology by
\cite[Lemma 2.6, tag 01XD,
p.~3]{COH}; both right sides are finite-dimensional by
the same closed pushforward
argument. For our two positions
$H^1=0$, so a linear
map out of $D_{i,L}$ is specified
by two maps on the opens agreeing
on $\mathcal R_{i,L}$.
\end{proof}

\subsection{Scalar substitution in a jet evaluation}\label{sub:generic178-4}

\sectionopening{In this subsection, we describe scalar substitution in a jet
evaluation and apply the balancing identity~\eqref{eq:orderedbalance} used in
Section~\ref{sec:edgegraph}.}

A section of $-Z_{\beta,\nu}$ on
$\mathfrak j_o$ is a finite sum
of products of elements of $L_o$
and sections on $\mathfrak j$,
since the jet is finite and so extension of scalars to $L_o$
commutes with taking sections of the line bundle on
$\mathfrak j$. The latter
sections give the
arrows of~\eqref{eq:auxmeasuredreading}
by the scalar presentations there.
A tuple in~\eqref{eq:orderedarc}
supplies the action of every
coefficient in $L_o$. Multiply by
the indicated values in $K_1$ and
add \emph{at the tuple};
by~\eqref{eq:orderedbalance} this is independent of the
expansion. The base change in
the definition of the curve concerns only
the scalar criterion: the actual jet
module already carries
the ordered action, and tensoring it
again along $\kappa\to L_o$ could
multiply lengths by $s!$.

A trivializing fraction induces
an isomorphism of the jet modules
with and without the line twist
(apply the same prescription to
its inverse); after
a mean both identities of inverse
maps persist. Hence every
direction has a jet evaluation with
$\mu=1$ which is injective on the
germs at each of the two positions,
each with
its own line. This gives no
commutation rule between a mean
comparison and multiplication by
the moving ratio.

\section{A common graph for all jet evaluations}\label{sec:edgegraph}

\sectionopening{In this section, we apply Theorem~\ref{th:measuredmeans} to a
single graph so that all the jet evaluations of Section~\ref{sec:edgecurves}
use the same comparison on their common target.}

Use $\mathcal B_*$ from
Section~\ref{sec:edgecurves}.
For each $\beta$ and $\nu=0,1$
keep the two data
\[
 \mathsf M_{\beta,\nu}=M_{Z_{\beta,\nu},j},
       \qquad
 \mathsf j^{i,\beta,\nu}_{r,\mu}
                  =j_{\varphi_i(r),\mu}:
         \mathsf M_{\beta,\nu}\longrightarrow\mathsf J
\]
of Section~\ref{sec:compactmeasured},
with $r\in\mathcal R_{i,L_{\beta,\nu}}$
and $1\le\mu\le m_{\rm jet}$.
Keep all their scalar multiplication
rules on the ordered fibre, including multiplication from $\nu=0$
to $\nu=1$ by each section of $H$
on $P$.

\subsection{The measured graph}\label{sub:generic179-1}

\sectionopening{In this subsection, we specify the vertices and arrows
in~\eqref{eq:edgefull} and count the parameters needed in
Theorem~\ref{th:measuredmeans}.}

At $\nu=0$ abbreviate the full
presentation by
\begin{equation}\label{eq:edgefull}
 \begin{gathered}
   d_\beta:\mathsf U_\beta\longrightarrow
                           \mathsf V_\beta,\qquad
   Q_\beta:\ker d_\beta\twoheadrightarrow
                           \mathsf M_{\beta,0},\\
   h^{i,\beta}_{r,\mu}:\mathsf U_\beta
                            \longrightarrow\mathsf J,\qquad
   h^{i,\beta}_{r,\mu}|_{\ker d_\beta}
                   =\mathsf j^{i,\beta,0}_{r,\mu}Q_\beta .
 \end{gathered}
\end{equation}
Take precisely the vertices
$\mathsf U_\beta,\mathsf V_\beta$
for each $\beta$, and a \emph{single}
vertex $\mathsf J$.

The arrows
are all $d_\beta$ and all
$h^{i,\beta}_{r,\mu}$. In particular
neither $Q_\beta$ nor a map on
$\mathsf M_{\beta,0}$ is required
as a measured arrow.
Use the numbers
\begin{equation}\label{eq:edgeparameters}
 \begin{aligned}
       m_{i,\beta}&=m_{\rm jet}|\mathcal R_{i,L_{\beta,0}}|,
       &m&=\max\big(\{1\}\cup\{m_{i,\beta}:i,\beta\}\big),\\
       v_*&=1+2t_*,&
       x_*&=t_*+\sum_{i,\beta}m_{i,\beta}
                                    \le t_*(1+s m),\\
       h_*&=1+|\Delta_0|+l_{\rm net},&
       c_*&=C_{\rm col}.
 \end{aligned}
\end{equation}
Use the symmetric enlargement of
$\{1\}\cup\Delta_0$ for $\Delta$,
with branch index set $G$. These are data for
Theorem~\ref{th:measuredmeans}.

Indeed the last subsection of
Section~\ref{sec:compactmeasured}
gives~\eqref{eq:matchdensity} and
the move lists. The extra scalar
coefficients of Section~\ref{sec:edgecurves}
preserve the identity move of
a jet evaluation at each tuple. The
same $G$ and permutations are
used at all tuples. The bounds
in~\eqref{eq:edgeparameters} are
fixed before choosing the steps,
including before the auxiliary
branch set is given;
e.g.\ $\mathcal R_{i,L_{\beta,0}}$
uses the arithmetic jet
$\mathfrak j_o$ on the fixed
curve and no basis indexed by the auxiliary
branches.

\subsection{Forming the table}\label{sub:generic179-2}

\sectionopening{In this subsection, we choose the sizes of the sets of
substitutions and the algebraically independent scalars before selecting a
column, as required by~\eqref{eq:matchingsizes}.}

Take the successive errors $\zeta_i$
and use~\eqref{eq:matchingnumbers}
and~\eqref{eq:matchingsizes} to give
$R_i$ in order, the errors being
arbitrary functions of
earlier sizes as there. For the
indices $[R_i]$ take
$a_{i,l}\in xk[[x]]$ algebraically
independent jointly over $k$, as
in Section~\ref{sec:oneLaurent}.
Write $\tau=(l_1,\ldots,l_s)$
for a tuple, using $w_i\mapsto a_{i,l_i}$.
At this point take the step column, its partition
and the resulting signed left prescription. Use this
one prescription at every tuple.

Now realize the
corresponding ordered arcs together by
Theorem~\ref{th:Laurentrealization} and the constructions
of Sections~\ref{sec:realizedranges}--\ref{sec:realizedgerms},
with $K_1$ as the common external field. The sizes and
the scalar substitutions above precede
the column; the realizing coefficient category and
its maps may depend on the column.
In addition to all the high
arithmetic twists with their
scalar matrices, take the following
tests simultaneously.
\begin{enumerate}
\item Use the short triples on
the successive images and cokernels,
and the good left tests in
Section~\ref{sec:auxtransport}.
Use the auxiliary modules of
\eqref{eq:auxjetall} on the stated
range for exactness, retaining the
maps and their identities in all
the other degrees that occur.
\item Include compact tensors with
the coefficient presentations,
images and kernels from
Section~\ref{sec:compactreading},
their named pieces and event maps.
Include all the compact tensors
and arrows for the restriction of
the word action and the positive
corner calculation. Take the
originals and every auxiliary
module there appearing in a
matrix equation, with the tested
shifts, as in Section~\ref{sec:auxtransport}.
\end{enumerate}
Only the indicated short triples
require a marked
exactness test; the auxiliary
module identities are
preserved by additivity and
composition. In particular, in
degrees above the exactness range
the second equality
in~\eqref{eq:auxjetall} still holds.

Apply Theorem~\ref{th:measuredmeans}
to~\eqref{eq:edgefull}, obtaining
means on all these objects, their
arrows and the other finite
projectives at the tuples. Denote
these means by $\mathbb P_\sigma$
for sign vectors $\sigma$, reserving
$J_\sigma$ as used in
Section~\ref{sec:dividedsheaf}
for the separate operator change
there. Write $V^\sigma=\mathbb P_\sigma V$.
For $\sigma_i=+$ write
\[
 \begin{aligned}
    a_{i,\sigma,\beta}&:
        \mathsf U_\beta^\sigma\longrightarrow
                              \mathsf U_\beta^{\sigma^i},&
    b_{i,\sigma,\beta}&:
        \mathsf V_\beta^\sigma\longrightarrow
                              \mathsf V_\beta^{\sigma^i},\\
    T_{i,\sigma}&:
        \mathsf J^\sigma\longrightarrow\mathsf J^{\sigma^i}
 \end{aligned}
\]
for the comparisons; they satisfy
\eqref{eq:allmatcherrors}, with the
three terms counted for this graph.

\subsection{Exact identities on the common vertex}\label{sub:generic179-3}

\sectionopening{In this subsection, we deduce exact intertwining of the right
action in~\eqref{eq:auxrowcount} from the scalar and event identities of
Theorem~\ref{th:measuredmeans}.}

\begin{lemma}\label{lem:commonjetaction}
For $\sigma_i=+$ the comparison $T_{i,\sigma}$ on $\mathsf J$
intertwines every event projection, including those on individual
branches, and the two actions of $F_i$. Its direct sum on $m_{\rm jet}$
copies intertwines all the right action matrices
$\bigoplus_g\rho_g(y)$ of~\eqref{eq:auxrowcount}, without a degree
bound on $y$. These identities persist under an additive functor
applied to the entire diagram.
\end{lemma}
\begin{proof}
The assertion for events follows from Theorem~\ref{th:measuredmeans}.
For $F_i$ the same theorem applies because the
value of every element as a
function of $\tau$ is in $K_1$
and independent of $l_i$; in
particular it intertwines the
external $k$.

So on $m_{\rm jet}$
copies, using the \emph{same}
comparison each time, it intertwines
each of the right action matrices
$\bigoplus_g\rho_g(y)$ of
\eqref{eq:auxrowcount}. Each entry
on a branch is a scalar in $k$,
using the $k$-linearity of the
first prescription and the
external scalar identification
of Section~\ref{sec:oneLaurent}.
The argument also applies to matrices of transverse scalars and event
projections. An additive functor preserves these matrix identities.
\end{proof}

\paperpart{The face diagram and the main theorem}\label{part:generic29}

\section{Extending compatible tuples from either half}\label{sec:faceextensions}\label{sub:generic180-1}

\sectionopening{In this section, we bound the kernels and cokernels of the
two restriction maps for tuples satisfying~\eqref{eq:faceequal}.
Section~\ref{sec:frameprices} uses these bounds after imposing multiplication
equations.}

A face $\xi\in\{0,+,-\}^s$ has
vertices the sign vectors obtained
by filling the zeros independently.
Its oriented edges change a single
free sign from $+$ to $-$.
At $\beta$ and $\nu=0,1$ let
$P_{\beta,\nu}(\xi)$ be the
subobject of
$\bigoplus_{\sigma\in\xi}\mathsf M_{\beta,\nu}^\sigma$
specified by
\begin{equation}\label{eq:faceequal}
     T_{l,\sigma}(\mathsf j^{l,\beta,\nu}_{r,\mu})^\sigma
                                      x_\sigma
       =(\mathsf j^{l,\beta,\nu}_{r,\mu})^{\sigma^l}x_{\sigma^l}
      \quad (\sigma\longrightarrow\sigma^l\text{ in }\xi)
\end{equation}
for every indicated $r,\mu$.
Projections to subfaces
forget coordinates and
compose exactly; there is no square constraint on the
$T$'s.

\proofstep{A face with last free direction $i$}
We estimate the obstruction to extending
a tuple across direction $i$ using the arrow and square errors
of~\eqref{eq:allmatcherrors}.

Fix $i$ and the later signs, and
an earlier face $F\in\{0,+,-\}^{i-1}$.
We use arguments $F0,F+,F-$
with the same suppressed later
signs. At fixed $\beta$ write
\[
 \begin{aligned}
   v_\pm &: P_{\beta,0}(F0)
                         \longrightarrow P_{\beta,0}(F\pm),\\
   w_\pm &: P_{\beta,1}(F0)
                         \longrightarrow P_{\beta,1}(F\pm).
 \end{aligned}
\]
Index the new edges by vertices
$p$ of $F$, and the old edges
of $F$ by $e:p\to p'$ with
direction $l(e)<i$. Suppress
$\beta$ in the comparison maps
$a_p,b_p$ on the presentation.
Use $T_p$ for the new comparison
on $\mathsf J$ and $\Theta_e^\pm$
for the two old comparisons on
that vertex on the respective
halves.

At $p$ let superscripts
$\pm$ denote the
two means at the ends of
its new edge. Put
\begin{equation}\label{eq:faceranks}
 \begin{aligned}
   D_{p\beta}&=\operatorname{rk}(d_\beta^- a_p-b_p d_\beta^+),\\
   H_{p\beta}&=\sum_{l,r,\mu}
           \operatorname{rk}\big((h^{l,\beta}_{r,\mu})^- a_p
                         -T_p(h^{l,\beta}_{r,\mu})^+\big),\\
   S_e&=\operatorname{rk}(\Theta_e^- T_p-T_{p'}\Theta_e^+).
 \end{aligned}
\end{equation}
Thus $H_{p\beta}$ includes
\emph{all} directions. Write
\[
  k(u)=\ell\ker u,\qquad c(u)=\ell\operatorname{coker}u,\qquad E(u)=k(u)+c(u).
\] Put
$m_e=\max_{\beta\in\mathcal B_*}m_{l(e),\beta}$
and
\begin{equation}\label{eq:faceprices}
 \begin{aligned}
      A_F&=\sum_{p,\beta}(D_{p\beta}+H_{p\beta})
                             +\sum_e m_e S_e,\\
      Y_F&=\sum_{p,\beta}(c(a_p)+k(b_p)),\\
      K_F&=\sum_p k(T_p),&
      I_F&=\sum_{e:p\to p'}m_e k(T_{p'}).
 \end{aligned}
\end{equation}
Here $\beta$ runs over all of $\mathcal B_*$, giving
common bounds for all positions.

\begin{lemma}\label{lem:faceprices}
For every $\beta\in\mathcal B_*$,
\begin{equation}\label{eq:faceproj}
 \begin{gathered}
       k(v_+)=k(w_+)=0,\qquad k(v_-), k(w_-)\le K_F,\\
       c(v_+)\le A_F,\qquad
       c(v_-)\le A_F+Y_F+I_F .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
At either position if the positive
entries vanish, then all the negative
entries have zero evaluations on the
new edges. The injective evaluations of
Section~\ref{sec:edgecurves} give
zero entries. If the negative entries
vanish, send the positive entries
to their injective evaluations on the
new edges. This gives an injection
into $\bigoplus_p\ker T_p$.

For the cokernels we use full
preimages, working in finite projectives over
the common regular ring. Imposing the vanishing of an additional map
lowers the rank by the rank of its restriction to the remaining
subobject, which is at most its full rank.
Taking preimages, or images under a
surjection, can only decrease
a codimension (by injection, resp.\ surjection, of
quotients).

Take the preimage of the entire
positive tuple object under the
product of the $Q_\beta^+$ on
$\ker d_\beta^+$; it surjects onto
the positive tuple object. Impose
$d_\beta^- a_p u_p=0$ on these lifts
in codimension at most $D_{p\beta}$ at
each $p$, since $d_\beta^+u_p=0$.
Impose
\begin{equation}\label{eq:facelift}
     (h^{l,\beta}_{r,\mu})^- a_p u_p
                    =T_p(h^{l,\beta}_{r,\mu})^+u_p
                       \quad\text{for all }l,r,\mu
\end{equation}
in codimension at most $H_{p\beta}$.
Thus $x_p^+=Q_\beta^+u_p$ and
$x_p^-=Q_\beta^- a_p u_p$ satisfy
all new edges by~\eqref{eq:edgefull}.

For an old edge $e:p\to p'$ denote
the corresponding evaluation at
the four vertices by
$j_p^\pm,j_{p'}^\pm$. Its missing
negative equation has residual
\[
 \Theta_e^- j_p^- x_p^--j_{p'}^- x_{p'}^-
       =(\Theta_e^-T_p-T_{p'}\Theta_e^+)j_p^+ x_p^+ ,
\]
by~\eqref{eq:facelift} and the
old positive equation. Impose
vanishing in codimension at most $m_e S_e$
for that edge, including every
evaluation on it. The image of the
surviving lifts lies in the image
of $v_+$, proving $c(v_+)\le A_F$.

In the other direction take all
lifts through the $Q_\beta^-$ of
the negative tuple object. Require
each lift to belong to the image of
$a_p$, in codimension at most $c(a_p)$,
and take the whole preimage by the
product of these $a_p$, which maps
onto the remaining lifts. On the
preimage $d_\beta^-a_p u_p=0$,
so $\operatorname{rk}(b_p d_\beta^+u_p)\le D_{p\beta}$, and hence
$\operatorname{rk}(d_\beta^+u_p)\le
D_{p\beta}+k(b_p)$ by restriction
of $b_p$ to that image.
Require its vanishing and
impose~\eqref{eq:facelift} at the
same bound on the codimension as before. In
the two images under the $Q$'s
all the new edges hold.

On the
old edges the negative equations
now give only
\[
 T_{p'}\big(\Theta_e^+j_p^+ x_p^+
                           - j_{p'}^+ x_{p'}^+\big)
       =(T_{p'}\Theta_e^+-\Theta_e^-T_p)j_p^+ x_p^+ ,
\]
so each
old positive equation imposes codimension $\le
S_e+k(T_{p'})$. Project through
the successive surjections onto
the allowed negative lifts and
then to the negative tuples.
The losses sum to at most
$A_F+Y_F+I_F$, proving the claim.
\end{proof}

The equality after
$T_{p'}$ alone does not suffice
if the two evaluations differ by a
nonzero element of $\ker T_{p'}$;
this accounts for the incoming
edges in $I_F$.

\section{Passing the errors through the transposed equations}\label{sec:frameprices}

\sectionopening{In this section, we use Lemma~\ref{lem:faceprices} to
estimate the effect of imposing the transposed multiplication equations on
both restriction maps.}

Write $D_{\rm fr}=|\mathcal I|$ for
the number of sections $s_i$
in Lemma~\ref{lem:uniformframes}
for $G=0$ in~\eqref{eq:secondkernel};
$D_{\rm fr}>0$ is independent of
the Frobenius index $e$.

\subsection{Multiplication with the two positions}\label{sub:generic181-1}

\sectionopening{In this subsection, we use the scalar identities of
Lemma~\ref{lem:commonjetaction} to show that multiplication respects the
compatibility equations for the two line bundles of~\eqref{eq:edgetwopos}.}

For fixed $\beta$ multiplication by
$t\in H^0(P,\OO_P(H))$ gives an arrow
\begin{equation}\label{eq:faceframearrow}
          P_{\beta,0}(\xi)\longrightarrow P_{\beta,1}(\xi).
\end{equation}
In fact for a jet evaluation in direction
$i$ at position $1$, multiplication
on the curve gives
\[
  tr\in H^0(\mathcal C_i,\mathcal E_{i,L_{\beta,0}}),
       \qquad
  tr=\sum_{u\in\mathcal R_{i,L_{\beta,0}}} c_u u,
                     \quad c_u\in F_i ,
\]
since $L_{\beta,1}=L_{\beta,0}+H$.
At each endpoint the evaluation of
$tx_\sigma$ using $r,\mu$ equals
that of $x_\sigma$ using
$tr,\mu$ (on the whole
jet by~\eqref{eq:edgefraction} and
multiplication of sections, then by
functoriality of the mean). The
comparison of the edge intertwines
the two actions of every $c_u$, so
summing~\eqref{eq:faceequal} with
these coefficients proves the
assertion; $t$ itself
is not commuted with a
comparison.

Apply~\eqref{eq:faceframearrow}
entry by entry to~\eqref{eq:transposedframes}.
For any face set
\begin{equation}\label{eq:faceframekernel}
 \begin{aligned}
   K_{\beta,e}(\xi)
     &=\ker\left(P_{\beta,0}(\xi)^{D_{\rm fr}r_e}
          \xrightarrow{\mathcal D}
                    P_{\beta,1}(\xi)^{D_{\rm fr}^2 r_e}\right),\\
   (\mathcal D x)_{\alpha\gamma}
           &= C_{\alpha\gamma}x_\alpha-s_\alpha x_\gamma .
 \end{aligned}
\end{equation}
All projections to subfaces
intertwine these maps. For a
signed vertex this kernel is
the mean of the
corresponding section kernels of
Proposition~\ref{prop:secondkernel}.
Use the shift $b\ell_0 H^\#$ and
auxiliary module $N_*(j)$, since
the mean is exact and the entries
act on each tuple separately.

For a general face and for the
signed vertices alike one has
\begin{equation}\label{eq:faceframebound}
     \ell K_{\beta,e}(\xi)
            \le |\operatorname{Vert}\xi| D_{\rm fr} r_e c_* .
\end{equation}
Indeed~\eqref{eq:edgefull}
and~\eqref{eq:matchdensity} at the
full event give length $\le
c_*$ for a corner at position
$0$; use the inclusion into the
product of these corners.

\begin{prop}\label{prop:faceframeerror}
With $F,i$ and later signs as in
Section~\ref{sec:faceextensions},
denote the projections on the
kernels by
$\pi_\pm:K_{\beta,e}(F0)\to K_{\beta,e}(F\pm)$.
Then
\begin{equation}\label{eq:faceframeerror}
 \begin{aligned}
    r_e^{-1}E(\pi_+)&\le D_{\rm fr} A_F,\\
    r_e^{-1}E(\pi_-)&\le D_{\rm fr}(A_F+Y_F+I_F+K_F)
                                     +D_{\rm fr}^2 K_F .
 \end{aligned}
\end{equation}
In particular for all $\beta,e$
both errors after division are
at most
\begin{equation}\label{eq:faceframetotal}
   B_i^{\rm fr}\zeta_i,\qquad
      B_i^{\rm fr}=
         D_{\rm fr}\max\{1,m,1+(i-1)m\}+D_{\rm fr}^2 .
\end{equation}
\end{prop}
\begin{proof}
For either sign let $v=v_\pm$,
$w=w_\pm$, $n=D_{\rm fr}r_e$ and $n'=D_{\rm fr}^2 r_e$.
Then $k(\pi_\pm)\le n k(v)$. The elements of
$K_{\beta,e}(F\pm)$ in the image of
$v^{\oplus n}$ have codimension
at most $n c(v)$. Take their
full preimage. Its $\mathcal D$
lies in $(\ker w)^{n'}$ by the
commuting square, so requiring zero
imposes codimension at most $n' k(w)$,
and projecting the remaining subobject
through the surjection to the
liftable elements can lose no more
codimension. Thus
\[
          E(\pi_\pm)\le n E(v)+n' k(w).
\]
Lemma~\ref{lem:faceprices} gives
\eqref{eq:faceframeerror}; no estimate of
$c(w)$ is needed.

Every vertex has at most $i-1$
old incoming edges, so
$I_F\le(i-1)m K_F$. The unweighted
sum
\[
    \sum_{p,\beta}(D_{p\beta}+H_{p\beta})
                    +\sum_{\text{old edges}} S_e
                    +Y_F+K_F
\]
is at most $\zeta_i$ by
\eqref{eq:allmatcherrors}, where
the edge subscript in $S_e$ has
its meaning from~\eqref{eq:faceranks}:
the vertex errors for
$\mathsf U_\beta,\mathsf V_\beta$
include $Y_F$, those for $\mathsf J$
include $K_F$, and the old edge
errors use just the squares at
$\mathsf J$. This proves
\eqref{eq:faceframetotal}, with no
factor for the number of scalar
shifts and none growing in the
Frobenius index.
\end{proof}

\subsection{After division}\label{sub:generic181-2}

\sectionopening{In this subsection, we normalize the two restriction
estimates of Proposition~\ref{prop:faceframeerror} to
obtain~\eqref{eq:faceframetotal} uniformly in the Frobenius index.}

Apply the length preserving change
of Section~\ref{sec:secondsubstitution}
to all vertices and arrows together
and take the divided realization
$\mathfrak F_e$ with divisor $r_e$
as in Section~\ref{sec:dividedsheaf}.
For the presentations in
\eqref{eq:faceframekernel} the two
terms have length $O(r_e)$.
For position $1$ use the analogous
fixed compact presentation at
that position in
Section~\ref{sec:compactmeasured}
or its finite length individually.
So the kernels are the actual
kernels after the operation, by
Lemma~\ref{lem:lengthquot} and
exactness of the change.

On the
copies of a fixed object this is
$J_c$ of Section~\ref{sec:dividedsheaf}
with the common change after the
means, applied to the whole
diagram there. The entries of
the divided equations are the
natural matrices of that section.
By~\eqref{eq:faceframebound}
and~\eqref{eq:faceframetotal},
the divided kernels have length
$\le|\operatorname{Vert}\xi|D_{\rm fr} c_*$
and the two projections have
$E\le B_i^{\rm fr}\zeta_i$.
It remains to identify these
objects, with their actions, with the sections of the
required diagram.

\section{The full edge with two prescribed restrictions}\label{sec:edgeall}

\sectionopening{In this section, we characterize which pairs of jet maps
extend to a triple satisfying~\eqref{eq:edgefunctional} and describe the
freedom in the overlap functional.}

We work
after the means in
Section~\ref{sec:edgegraph}, before
the second substitution and division.
An edge has \emph{jet}
endpoints, and corner germs are
attached by their restrictions to
these endpoints; this allows sections defined
only on a curve.

\subsection{The coefficient and the argument}\label{sub:generic182-1}

\sectionopening{In this subsection, we distinguish the scalar multiplying a
functional from the scalar acting on its argument
in~\eqref{eq:edgefunctional}. This distinction is needed because the
comparison is only $F_i$-linear.}

Fix an oriented edge
$\sigma\to\sigma^i$, writing
superscripts $+,-$ for these two
vertices. Use the whole ordered
jet with ring
\[
     R_o=\Gamma(\mathfrak j_o,\OO_{\mathfrak j_o}),\qquad
     \mathbf J^\pm=(\mathsf J^\pm)^{m_{\rm jet}},\qquad
     T_*=(T_{i,\sigma})^{\oplus m_{\rm jet}} .
\]
The two $\mathbf J^\pm$ have
$R_o$-actions, by multiplication
on the jet before the means,
with the two ordered substitutions.
$T_*$ intertwines the
$F_i$-actions; no further
$R_o$-linearity of $T_*$ is used.

For a coherent module $W$ on
$\mathcal C_i$, write
$W_o=\Gamma(\mathfrak j_o,W|_{\mathfrak j_o})$.
Write $A_i(W),B_i(W),D_i(W)$ for
the sections of $W(n_i'H_i')$ on
the first open, second open and
overlap in Section~\ref{sec:edgecurves}.
For $r$ in any of the three spaces
write $\bar r\in W_o$ for its generic
restriction divided by $(a_i')^{n_i'}$.
For a test finite projective $P_0$
let $V^\pm=\Hom(P_0,\mathbf J^\pm)$.
Use the same $T_*$ for postcomposition.

The endpoint objects $\mathcal J^\pm(W)$
will represent the two spaces of
$R_o$-linear maps $u^\pm:W_o\to V^\pm$.
The edge object $\mathcal L_i(W)$
will represent the triples consisting
of two such maps and an $F_i$-linear map
$\lambda:D_i(W)\to V^-$ with
\begin{equation}\label{eq:edgefunctional}
 \begin{aligned}
   \lambda(r|_{U_i'\cap V_i'})
       &=T_*u^+(\bar r)-u^-(\bar r)
                                    &&(r\in A_i(W)),\\
   \lambda(r|_{U_i'\cap V_i'})
       &=0                           &&(r\in B_i(W)).
 \end{aligned}
\end{equation}
Both restrictions use the actual
maps to the overlap, which for
general $W$ need not be injective.
The edge index is suppressed.

\begin{lemma}\label{lem:edgerepresent}
The three functors of $P_0$ are
represented by finite projectives.
They are contravariant in $W$ and
send a right exact sequence
$W'\to W\to W''\to0$ to a sequence
exact through the middle starting
with zero at the $W''$ end.
The two endpoint projections
from $\mathcal L_i$ are natural.
\end{lemma}
\begin{proof}
For the endpoints use a finite
presentation over $R_o$, which
exists since the ring is finite
over $L_o$, and take the kernel of
the corresponding matrix between
finite powers of $\mathbf J^\pm$.

For the edge, put
$\partial(r,s)=r|_{U_i'\cap V_i'}-s|_{U_i'\cap V_i'}$
on $A_i(W)\oplus B_i(W)$.
Its kernel and cokernel are finite
over $F_i$ by the cohomology
calculation of~\eqref{eq:edgesum}
applied now to this coherent twist.
For $\lambda$ to be prescribed
consistently on the image, it is
necessary and sufficient that
\[
              T_*u^+(\bar r)-u^-(\bar r)=0
                         \qquad ((r,s)\in\ker\partial).
\]
For a basis of $\ker\partial$
these are finitely many equations
on the endpoint objects, since
evaluation at each $w\in W_o$
is an arrow by the same presentation
(express $w$ in the chosen generators
and use the $R_o$-action on the
output); the equations for the
basis suffice by $F_i$-linearity.
Having imposed them, take representatives
of a basis of $\operatorname{coker}\partial$,
each supplying one independent value
of $\lambda$ in $V^-$. This identifies
the functor with the one represented
by the finite kernel and the finite
sum of free choices of $\mathbf J^-$.
Every identification is natural in
$P_0$, with the choices just made
independent of $P_0$.

A morphism of the arguments acts
by precomposition on all the data.
The endpoint assertions follow
from right exactness of restriction
to the generic jet and left
exactness of Hom. For the edge,
sections on each of the three
affine opens take the given sequence
to a right exact sequence, so
the endpoint maps and the overlap
functional annihilating the image
of $W'$ factor uniquely through the
corresponding spaces for $W''$.
The two rules on the opens hold on
the quotient because sections there
lift. This proves the assertion on
all $P_0$ and hence on the objects.
\end{proof}

\subsection{Multiplication and changes}\label{sub:generic182-2}

\sectionopening{In this subsection, we use Lemma~\ref{lem:edgerepresent} to
express multiplication by changing the argument of the functional
in~\eqref{eq:edgefunctional}.}

By precomposition, a section $t$
of a line $L$ on the curve acts
from $\mathcal L_i(W)$ to
$\mathcal L_i(W(-L))$, with full
functional $r\mapsto\lambda(tr)$.
The two endpoint actions use the
two restrictions of $t$, so
\eqref{eq:edgefunctional}
extends even when $t$ is a moving
scalar, with that scalar \emph{inside}
the argument at the positive end.

An endomorphism on each coefficient
$\mathbf J^\pm$, linear over $R_o$
and intertwined by $T_*$, acts by
postcomposition on the endpoints
and by its negative member on
$\lambda$. This action commutes
with all the argument maps and
with endpoint projection in the
indicated sense. The same applies
between two such pairs of coefficients.
In particular take all the matrices
$\bigoplus_g\rho_g(y)$ from
Section~\ref{sec:edgegraph}; they
are $R_o$-linear since the branch
pieces are stable under this ring.
Use these maps with the indicated
auxiliary shifts, repeating the
edge and the endpoints unchanged
at every auxiliary degree. Thus
$z_0$ with its shift is an isomorphism.
Products act in the order of
\eqref{eq:auxrowcount} on all values
of the functional, including its
free values.

An additive change on the finite
projectives preserves this description,
with the same $W$: use the
chosen finite presentations, the
kernel and the basis representatives
in the proof of Lemma~\ref{lem:edgerepresent}.
For the value at $d\in D_i(W)$, write
$d=\partial(r,s)$ plus a finite
linear combination of the chosen
representatives; its evaluation
uses only the prescribed arrow on
$r$ and that finite combination.
So the change carries all the
evaluation maps, which determine
also the maps for morphisms of
arguments and coefficients.

\subsection{The power equalizers}\label{sub:generic182-3}

\sectionopening{In this subsection, we prove exactness
of~\eqref{eq:edgepower} at the first two terms following zero before
restricting the Frobenius maps in Section~\ref{sec:edgeframe}.}

Suppose $t_1,\ldots,t_h$ generate
a line $L$ on $\mathcal C_i$.
For $a\ge1$ the sequence
\[
 \bigoplus_{l<l'}W(-2aL)
     \longrightarrow\bigoplus_l W(-aL)
                   \xrightarrow{(t_l^a)_l} W\longrightarrow0
\]
with the usual pairwise Koszul
relations is exact: locally some
$t_l^a$ is a unit; eliminate
that coordinate.
Thus, for $\mathcal D\in\{\mathcal L_i,\mathcal J^+,\mathcal J^-\}$,
\begin{equation}\label{eq:edgepower}
 0\longrightarrow\mathcal D(W)
   \xrightarrow{(t_l^a)_l}\bigoplus_l\mathcal D(W(-aL))
       \longrightarrow\bigoplus_{l<l'}\mathcal D(W(-2aL))
\end{equation}
is exact at the first two places
by Lemma~\ref{lem:edgerepresent}.
The last map uses
$t_l^a x_{l'}-t_{l'}^a x_l$.
In the auxiliary direction the
same conclusion holds for the
coordinates $z_l$, since one
coordinate acts invertibly.
The equalizers thus obtained use
the actual generating systems on
both projective factors.

\section{Frobenius and the overlap functional}\label{sec:edgeframe}

\sectionopening{In this section, we apply the presentation of
Lemma~\ref{lem:uniformframes} to the edge functor of
Section~\ref{sec:edgeall}. We prove that division by the Frobenius rank makes
the internal multiplication maps invertible.}

Throughout, we retain all the functionals in~\eqref{eq:edgefunctional},
including the values not determined by the endpoints.

\subsection{Restriction of the bundle maps to the curve}\label{sub:generic183-1}

\sectionopening{In this subsection, we show that the curve factors through
the subscheme used in Section~\ref{sec:compactreading}. This allows us to
evaluate bundle maps on the whole curve.}

Let $C_x\subset P$ be the spread of $\mathfrak j$ with the
choice of name used for $A_0$ in Section~\ref{sec:compactreading}.
The morphism $\mathcal C_i\to P$ factors through $C_x$:
the ideal of $C_x$ vanishes on the generic jet, hence
on all of $\mathcal C_i$ by the injectivity on affine charts
proved in Section~\ref{sec:edgecurves}. The image lies in
$Y_P$, so the opens of Lemma~\ref{lem:uniformframes} cover the
curve and its generic jet. We use the external presentation of
$D_{e,G}$ on $P$ throughout. On the curve we take the ordinary
pullbacks of bundles and lines from $P$ or $C_x$.

For the three choices $\mathcal D$
in~\eqref{eq:edgepower} write
\[
       \mathcal D_L=\mathcal D(\OO_{\mathcal C_i}(-L)),\qquad
       \mathcal D^G_{e,L}=
                  \mathcal D\big(D_{e,G}(-L)|_{\mathcal C_i}\big).
\]
Here $L$ is a line on $X$ or on $\mathcal C_i$, and we twist after pullback. A section on $C_x$ acts on the edge
by pullback and on the endpoints by the corresponding
restrictions; in particular, external sections in the ideal of
$C_x$ annihilate the edge.

\begin{prop}\label{prop:edgeframe}
For $\mathcal D=\mathcal L_i,\mathcal J^+$ or $\mathcal J^-$,
the presentation of Lemma~\ref{lem:uniformframes} gives
\begin{equation}\label{eq:edgeframe}
 \begin{gathered}
   \mathcal D^G_{e,L}=\ker\left(
             \bigoplus_\alpha \mathcal D_{L+A}^{r_e}
                    \longrightarrow
             \bigoplus_{\alpha,\gamma}\mathcal D_{L+3A}^{r_e}
                                         \right),\\
        (m_\alpha)_\alpha\longmapsto
                  ( C_{\alpha\gamma}m_\alpha-s_\alpha m_\gamma
                                                )_{\alpha,\gamma}
 \end{gathered}
\end{equation}
with shift $A$.

This identification commutes with the two
endpoint projections, and for fixed data (including $L$ and $G$)
all terms have length $O(r_e)$.
Precomposition with a bundle map
\[
               R:D_{e,G'}\longrightarrow D_{e,G}(N)
                                      \quad\text{on }C_x
\]
acts from $\mathcal D^G_{e,L}$
to $\mathcal D^{G'}_{e,L+N}$.
In the two systems of generating sections it is characterized by
\begin{equation}\label{eq:edgebundle}
    s_\alpha m'_{\gamma,\rho}
       =\sum_\mu
             (l_{\alpha,\mu} R v'_{\gamma,\rho}) m_{\alpha,\mu}.
\end{equation}
\end{prop}
\begin{proof}
The columns $v_{\alpha,\mu}$ generate the pullback of the
module subject to the relations
\[
     s_\alpha v_{\gamma,\rho}
        =\sum_\mu l_{\alpha,\mu}(v_{\gamma,\rho})v_{\alpha,\mu}.
\]

Indeed where $s_\alpha$ is a unit
in a trivialization these relations
eliminate every other block and
the remaining columns are a basis;
no flatness of the map to $P$ is used. Apply Lemma~\ref{lem:edgerepresent}
to this presentation twisted by
$-L$ to obtain~\eqref{eq:edgeframe}.
The fixed number of summands in~\eqref{eq:edgeframe},
each of length $r_e$ times a fixed length, give the
asserted bound, including all the values of the overlap functional
arising from $H^1$ in Lemma~\ref{lem:edgerepresent}.

The relation $v_\alpha l_\alpha=s_\alpha 1$
applied to $R v'_{\gamma,\rho}$
gives~\eqref{eq:edgebundle} by
precomposition. Both sides have twist $L+N+2A+A'$,
where $A'$ is the shift for the second presentation.
The $s_\alpha$ are jointly injective by
\eqref{eq:edgepower}, so these equations
characterize the resulting arrow; with the same restrictions
of $R$ the argument intertwines the endpoint projections.
\end{proof}

At either endpoint we recover the description of
Section~\ref{sec:secondkernel} on the jet. Before imposing
the transposed equations, $\mathcal J^\pm_L$ is the twist
of each summand of $\mathbf J^\pm$ by $L$, since
$R_o$-linear Hom from the inverse line is tensor product
with the line (trivialize it on the finite jet). Changing the trivialization acts by the corresponding
unit of $R_o$ on $\mathbf J^\pm$.
By~\eqref{eq:edgebundle} this identification respects
precomposition and restriction of bundle maps. The argument
requires no intertwining of the two actions of the moving
coordinate.

\subsection{Dividing internal sections}\label{sub:generic183-2}

\sectionopening{In this subsection, we extend the estimates of
Proposition~\ref{prop:dualdenominators} to the functionals
in~\eqref{eq:edgefunctional}, even when the divisor contains the reduced
image of the curve.}

\begin{lemma}[Internal multiplication on the edge]\label{lem:edgeinternal}
For $\mathcal D$ as in Proposition~\ref{prop:edgeframe} and
$0\ne t\in H^0(P,T')$, let $R_t$ denote precomposition by
internal multiplication by $t$. Then
\begin{equation}\label{eq:edgeprec}
 \begin{aligned}
    R_t&:\mathcal D^G_{e,L}\longrightarrow
                                    \mathcal D^{G+T'}_{e,L},\\
    k(R_t)&\le w_e\,\ell\mathcal D_{L+A},\\
    c(R_t)&\le w_e h^0(P,2A)\,\ell\mathcal D_{L+3A}
 \end{aligned}
\end{equation}
with the common shift $A$ and $w_e$ of
Proposition~\ref{prop:dualdenominators}.

In particular $[R_t]$
is an isomorphism after division by $r_e$.
\end{lemma}
\begin{proof}
We verify the two estimates for arbitrary overlap functionals.
For a section $y\in V_{e,G}(a)$
there, a solution $h$ gives
$h_a(y)$ by precomposition with
the column of $y$. For a section
$f$ of a line $A'$ the value on
$f^{q_e}y$ in the shifted space is
$f h_a(y)$, since these are
identical column composites.
The columns of the presentation generate and an element of the kernel
vanishes on $t$-multiples, so it is determined by its evaluations on the complementary
space $W_e$ of Proposition~\ref{prop:dualdenominators}; this gives the kernel bound.

For the cokernel, let $h'$ be a solution in the target vanishing
on the space $V_e'$ of that proposition. Use the decompositions
$v_{\alpha,\mu}=t z_{\alpha,\mu}+w_{\alpha,\mu}$
in the ambient section space.
Then for $y=tz+w$, $w\in W_e$,
\[
     \sum_\mu l_{\alpha,\mu}(y)
                       h'_A(z_{\alpha,\mu})
                            =s_\alpha h'_A(z)
\]
by evaluating the relation in
$V_e'$ with the scalar rule just
proved.
Taking $y$ to be each column of the chosen system
gives~\eqref{eq:edgeframe} and so a
solution $h$ with columns
$h'_A(z_{\alpha,\mu})$.

Then taking
$w=0$ gives $s_\alpha h_A(tz)=s_\alpha h'_A(z)$.
Cancelling the $s_\alpha$ by
\eqref{eq:edgepower} and taking for $z$ the
chosen columns of the other bundle gives $R_t h=h'$.
All the maps just constructed are defined on the subobject
of solutions whose evaluations on $V_e'$ vanish.
The codimension estimate of Proposition~\ref{prop:dualdenominators}
therefore gives the cokernel bound in~\eqref{eq:edgeprec}.
In estimating $\dim V_e'$ we used injectivity on the
ambient spaces of sections on $P$. The divisor of $t$ may
contain the reduced image of the curve.

Both bounds in~\eqref{eq:edgeprec} are $o(r_e)$, so $[R_t]$
is invertible after division by $r_e$. An exact length-preserving
change applied to the whole diagram before division preserves
both bounds.
\end{proof}

The proof uses a common shift for the two internal twists.
At $G=0$ we may return to the shift $A_f$, since before
division both presentations identify their kernels by evaluation
with the same object, and both have length $O(r_e)$.

\section{The word action and restriction to the jets}\label{sec:edgewords}

\sectionopening{In this section, we construct the word action on the edge and
prove that it commutes with the maps to the two jets. This equivariance gives
the action on the incidence kernel in Section~\ref{sec:facesheaves}.}

The bundle maps occurring in a word may be defined only on
the compact subscheme $C_x$ with its prescribed name.
The factorization through $C_x$ in Section~\ref{sec:edgeframe}
therefore matters. We distinguish the common external scalar
action from the action of the word coefficients after the
second substitution.

\subsection{The two coefficient changes}\label{sub:generic184-1}

\sectionopening{In this subsection, we show that the coefficient action
in~\eqref{eq:secondsigma} preserves the relations defining the overlap
functional in~\eqref{eq:edgefunctional}.}

After taking the means, apply the same exact length-preserving
change $J_\sigma$ of Section~\ref{sec:secondsubstitution} to
the whole diagram. Write $J_{\rm op}$ for this change. At each $e$ use the
actions $\rho_{e,V}$ of~\eqref{eq:secondsigma} on the jet
coefficients.
Use the same name on $C_x$ for $\mathsf J^+$ and $\mathsf J^-$.
For each arithmetic event $A$ take $A\times G$ and retain all
individual branch projections. The means preserve the density
bound~\eqref{eq:auxmeasureddensity} for these events.
As in Section~\ref{sec:auxright}, the right auxiliary tests act
through a left $\mathcal R$-action on the coefficient object.

\begin{lemma}[Coefficient action on the overlap]\label{lem:edgecoeffaction}
For each $e$ the $B_\sigma$-actions on $J_{\rm op}\mathbf J^\pm$
induce actions on $J_{\rm op}\mathcal D(W)$ for every coherent
$W$ on $\mathcal C_i$ and every $\mathcal D$ in~\eqref{eq:edgepower}.
These actions are natural in $W$, commute with the right auxiliary
action and respect the endpoint projections.
\end{lemma}
\begin{proof}
We first verify the required intertwining for the identity
translation on arithmetic events.
\begin{enumerate}
\item Multiplication by an element of $R_o$ at either end is
a sum of ordered scalar multiples of maps on the same jet with
the same name. These commute with the event projections by
Section~\ref{sec:compactmeasured} and the ordered scalar action.
\item The maps $T_{i,\sigma}$
and the branch projections
intertwine by
Section~\ref{sec:edgegraph}.
\end{enumerate}
Consequently the representations of $B_\sigma$ on
$J_{\rm op}\mathbf J^\pm$ commute with the respective
$R_o$-actions and are intertwined by $J_{\rm op}T_*$.

We use the same representation on every copy of the jet.
The matrices for the auxiliary action have entries given by
external $k$-multiples of the branch projections, so these
matrices also commute with the coefficient action.
Formula~\eqref{eq:secondsigma} is used here on the jets alone;
no event projections on the corner germs are required.

Fix $e$ and $v\in B_\sigma$. In the finite presentation of
Section~\ref{sec:edgeall} after the additive change, postcompose
$u^\pm$ by $\rho_{e,\pm}(v)$ and $\lambda$ by $\rho_{e,-}(v)$.
The first equation in~\eqref{eq:edgefunctional} is preserved since
\[
    \rho_{e,-}(v)\,J_{\rm op}T_*
                      =J_{\rm op}T_*\,\rho_{e,+}(v).
\]
The second equation is preserved since its right-hand side
is $0$. This defines the action on the triple independently
of the basis chosen for the undetermined values of $\lambda$.
Composition gives the representation law on each value.
Precomposition in $W$ commutes with this action, as do the
endpoint projections and the auxiliary matrices just considered.

At the endpoints these operators agree with those in
Section~\ref{sec:secondsubstitution}, first on the untwisted jet
and then in any trivialization of a line on it. A change of
trivialization is an $R_o$-unit and commutes with the operators.
For the bundle argument apply~\eqref{eq:edgeframe}.
\end{proof}

\subsection{Substitution and division}\label{sub:generic184-2}

\sectionopening{In this subsection, we use the denominator
estimate~\eqref{eq:edgeprec} to pass from homogeneous numerators to the
action of the word algebra of Section~\ref{sec:wordalgebra}.}

For a homogeneous array $\beta$
of word length $j$ and external
degree $n$ as in
Section~\ref{sec:secondsubstitution},
restrict to $C_x^{[q_e]}$ with the fixed name.
Using~\eqref{eq:secondnumerator} and Lemma~\ref{lem:edgecoeffaction},
form the map
\begin{equation}\label{eq:edgeword}
 \begin{gathered}
   J_{\rm op}\mathcal D^G_{e,L}\longrightarrow
        J_{\rm op}\mathcal D^{G+\Delta}_{e,L+nH},\\
            \sum_\xi \rho_e(v_\xi)\,
      J_{\rm op}\mathcal D\big(T_{a_\xi}(-L-nH)\big),
           \qquad \Delta=6tjH .
 \end{gathered}
\end{equation}
\begin{prop}[The word action on edges and endpoints]\label{prop:edgewordaction}
After division by $r_e$ and composition with $[R_{c^j}]^{-1}$
at $L+nH$, the maps~\eqref{eq:edgeword} define a graded action
of the word algebra. For~\eqref{eq:widewords} the analogous
assertion holds with the numerator containing $(c')^j$
as in Section~\ref{sec:secondsubstitution} and with $[R_a]^{-1}$
for the fixed denominator $a$.

Both endpoint projections are
equivariant. These actions commute with external scalar sections
and with the right auxiliary action.
\end{prop}
\begin{proof}
By~\eqref{eq:froborder}, $T_{a_\xi}$ is defined on $C_x$.
Its pullback gives~\eqref{eq:edgebundle}.
Multiplying $a_\xi$ by $z\in k$ multiplies the precomposition
by the external scalar $z^{1/q_e}$. This is also the factor in
\eqref{eq:secondsigma} when $v_\xi$ is replaced by $zv_\xi$.
Thus the sum is balanced and independent of the expansion.
Its rank is $O(r_e)$ by the length of its source, even if the
number of summands grows with $e$.

The bounds~\eqref{eq:edgeprec} of Lemma~\ref{lem:edgeinternal}
give the required inverse maps in the divided realization, also
for the fixed denominator of~\eqref{eq:widewords} as in
Section~\ref{sec:secondsubstitution}.
The numerator identities on the Frobenius thickening give the
compositions of the bundle maps with their indicated twists.
Precomposition reverses their order, but these bundle maps are
internal scalar multiplications, which commute with one another
and with postcomposition. The order of the postcompositions
therefore gives the word coefficients in their prescribed order.
The same calculation commutes each scalar denominator past
a numerator with the corresponding shift. Clearing denominators
proves the product formula, and cross multiplication proves
independence of the denominator. The unit acts by the identity.

For $y\in k$, or
more generally for a homogeneous
scalar section $y$ on $P$ of
degree $nH$, the internal
representative $y^{q_e}$ gives
the usual external action of $y$,
with its shift. The common central
Laurent field acts separately.

The endpoint projections commute with the resulting operators
by Proposition~\ref{prop:edgeframe} and Lemma~\ref{lem:edgecoeffaction}.
External sections in Section~\ref{sec:edgeall}, including graph
and pencil coordinates, act by precomposition with scalar maps,
hence commute with the word operators. The same holds
for the right auxiliary action by Lemma~\ref{lem:edgecoeffaction},
since we use the same bundle maps on every copy.
\end{proof}

\subsection{The corner maps}\label{sub:generic184-3}

\sectionopening{In this subsection, we compare the action on the corner germs
of Section~\ref{sec:dividedsheaf} with the action on each incident jet.}

Let $L$ be an integral linear combination of lines from $P$, the graph line and the
pencil lines on $X$. On each corner use its restriction
$L^\circ$ to the ordered graph. Lines from $P$ retain their
degrees, the graph line gives $\lambda_g H$, and the first
pencil gives $T$ with $x_1$ evaluated at $u_0$. For $l>1$
evaluate $x_l$ at $1$ as in~\eqref{eq:orderedcomponents}.
In each auxiliary degree $j'\ge0$, use the germs on $N_*(j')$,
the presentation for $G$ and the divided operators of
Sections~\ref{sec:secondkernel}--\ref{sec:dividedsheaf}.
Apply the corresponding mean before $J_{\rm op}$.

The map to
the endpoint of an incident edge
uses the full restriction to
$\mathfrak j_o$ followed by all
$Z_{\mu,g,j'}$ of
\eqref{eq:auxjetall}. This is a
map on the finite objects in
each degree. For a column with shift $A$, restrict the germs at
$L^\circ+A$ and apply the indicated coordinate maps.
Restriction preserves all relations, so the target is the
kernel~\eqref{eq:edgeframe} at the endpoint.

\begin{cor}[Equivariance of restriction to a jet]\label{cor:edgecorneraction}
In every auxiliary degree $j'\ge0$, the restriction from a
corner to its endpoint on each incident edge commutes with external
sections, the right auxiliary action and the word action of
Proposition~\ref{prop:edgewordaction}.
\end{cor}
\begin{proof}
For the right auxiliary action apply~\eqref{eq:auxjetall}
in each degree before the common changes.
For the word action, first take the compact restrictions in
Section~\ref{sec:secondevent}.

For each word choose a lower order containing the jet and
detecting the finitely many twists of the unknowns and equations
on both sides. An upper order as in Section~\ref{sec:secondkernel}
computes the stable image there uniformly in the number of
copies. At index $e$ take the internal restrictions to the
corresponding Frobenius thickenings.
On these restrictions the compact
naturality from
Section~\ref{sec:secondevent} applies
to the arrow to $C_x$, with the
name change on each piece as
in~\eqref{eq:secondraw}. It applies
also to all the left linear maps
$Z_{\mu,g,j'}$ of the auxiliary
modules, with translation one for
a fixed name.

Thus the restriction
from the corner image intertwines
the numerator with~\eqref{eq:edgeword}
on the endpoint. The denominator
maps have the same compatibility
by precomposition, and after
division so do their inverses.
This proves equivariance on the image of restriction from
the larger order to the smaller one. We use no extension of
arbitrary endpoint operators to germs.

Finally scalar sections on $X$ act
by evaluation on this same graph.
Their restrictions to $\mathfrak j_o$
in the corner maps are the ones
used for the endpoint: this
holds for the graph sections by
\eqref{eq:graphrelation}, for the
ordered variables by
\eqref{eq:orderedcomponents} and for
the base by the compact restriction
calculation. For any additional twist the assertion follows
by evaluation in local trivializations as in
Section~\ref{sec:orderedgraph}.
\end{proof}

\section{Attaching the corners to the jets}\label{sec:facesheaves}\label{part:generic30}

\sectionopening{In this section, we glue the divided objects of
Section~\ref{sec:edgewords} along the jets and identify the global sections
of the resulting sheaves.}

We work in the category of Section~\ref{sec:largecuts} and take
$G=0$ in the internal twist of Section~\ref{sec:edgewords}.
Choose a single realization in finite projectives for the whole
diagram. In the notation of Section~\ref{sec:orderedgraph},
take $\mathscr D=\mathcal P(S_{\rm f})$ over the final ring
before forming any cuts. On the finite terms, the functor
in~\eqref{eq:lasttensor} uses the constant representables of
Section~\ref{sec:measuretwists} for sheafification and preserves
finite kernels. Lemma~\ref{lem:lengthfunctors} computes the lengths
of these objects and of the kernels and cokernels of their maps
after localization.

\subsection{The incidence kernel}\label{sub:generic185-1}

\sectionopening{In this subsection, we impose equality of the two maps to
each jet and show that the resulting sheaves carry the algebra action of
Section~\ref{sec:chartsubs}.}

Let $L$ run over the offsets of
Section~\ref{sec:edgewords} and let
$j\ge0$ denote auxiliary degree.
Use $\mathcal P_\sigma(L,j)$ for
the divided corner germs on
$N_*(j)$ there. For an edge $a$
write $\mathcal E_a(L,j)$ for
its divided edge and
$\mathcal J_{a,\sigma}(L,j)$
for its endpoint at $\sigma$.
The objects at an edge and its
ends are repeated in $j$, with
the shifted action of
Section~\ref{sec:edgeall}. Write
$\partial a$ for its two vertices.

For a face $\xi$ define
$\mathcal H_\xi(L,j)$ to be the
kernel of
\begin{equation}\label{eq:faceincidence}
 \begin{split}
     \bigoplus_{\sigma\in\xi}\mathcal P_\sigma(L,j)
       \ \oplus\!
          \bigoplus_{a\subset\xi}\mathcal E_a(L,j)
        &\longrightarrow
           \bigoplus_{a\subset\xi}\ \bigoplus_{\sigma\in\partial a}
                                         \mathcal J_{a,\sigma}(L,j),\\
   (x,y)&\longmapsto
     \big(\operatorname{pr}_{a,\sigma}y_a-
                \operatorname{res}_{a,\sigma}x_\sigma\big)_{a,\sigma}.
 \end{split}
\end{equation}
Here $\operatorname{res}$ includes the auxiliary coordinate maps
of Section~\ref{sec:edgewords}.

For $\xi=\{\sigma\}$, $\mathcal H_\xi(L,j)=\mathcal P_\sigma(L,j)$.
Projection to a subface deletes summands; in particular, it
retains all allowed values of the overlap functionals on the
remaining edges, without choosing an extension of the two
endpoint values.

\begin{prop}[Sheaves associated to faces]\label{prop:faceincidencesheaf}
Sheafification of the kernels~\eqref{eq:faceincidence} in degrees
$(b\theta,j)$ gives a quasi-coherent $\mathcal D$-module $N_\xi$
on $\mathcal Y$, with $\mathcal D$ as in Section~\ref{sec:chartsubs}.
For every offset $L$ of Section~\ref{sec:edgewords} and every
$j\ge0$, the system beginning at $(L,j)$ gives $N_\xi(L,j)$.
The projections to subfaces are $\mathcal D$-linear and compose
as the inclusions of subfaces dictate.
\end{prop}
\begin{proof}
By Proposition~\ref{prop:edgewordaction} and
Corollary~\ref{cor:edgecorneraction} of Section~\ref{sec:edgewords},
both maps to each jet commute with scalar multiplication, the right
auxiliary action and the word action. Hence so does the kernel,
and deleting summands respects these actions and is transitive.

Choose a
finite system of sections of the
very ample $\theta$ giving an
embedding of $X$, and the coordinates
of $\mathbf P^5$ in the auxiliary
factor. On a product of their
principal opens with chart coordinates $p,z$,
use the double homogeneous
localization of the system,
that is the colimit over $b,j\ge0$
under multiplication by the chart coordinates.
The coordinates act by ratios.

The
relations vanish since the actions
are by scalar sections, and the
chart coordinate ring is generated
by these ratios by the closed
embedding. The same calculation
with additional inverted ratios
gives the intersections and thus
quasi-coherent sheaves. It holds
at every coefficient argument and
commutes with the indicated kernels
by exactness of filtered colimits.
One may use products of the
original embeddings and take the
corresponding Veronese coordinates,
as powers give cofinal systems of
chart coordinates.

The system starting at $(L,j)$
instead gives the twist by
$(L,j)$. In the auxiliary degree
this is the usual shift and
localization, using $j\ge0$ so
that the system is defined. In the
base degree use sections of
$L+b\theta$ and $-L+b\theta$ for
large $b$, which generate these
lines by the projective embedding
argument of Section~\ref{sec:edgecurves}.
They act in the two directions on
the shifted systems. After division
by $p^b$ the two compositions act
by the products as regular functions.

Indeed for a scalar of degree
$2b\theta$ its ratio by $p^{2b}$
acts as the corresponding function
in the chart ring. Express that
function by coordinate ratios and
clear denominators. Equality on the
open implies equality after a further
power of $p$, by a finite affine cover
and ordinary localization on each
chart. This gives equality on our
modules. Thus on any smaller open
where a product of generators of
opposite twists is a unit, one is
an isomorphism to the shifted system
with inverse the other divided by
that product. Such opens cover.
The transition functions are the
ordinary line ratios by multiplication
by the opposite generator, proving
the twist assertion.

In particular the homogeneous word
maps with their shifts by multiples
of $H$ on $P$ give a sheaf action
of $\varpi^*\mathcal B$ on the
base factor, with the same conclusion
for~\eqref{eq:widewords}. On the
inverse image of a principal open
of $H$ divide a homogeneous map by
the corresponding power of the
chart coordinate. This is permitted by the
twist assertion. The identities for
products and external scalars prove
agreement on overlaps and independence
of fractions. These fractions give
the sheaf by the construction in
Section~\ref{sec:wordalgebra}.

The same argument with the right
auxiliary algebra uses its homogeneous
maps in nonnegative degrees, since
every local fraction may be written
in arbitrarily high degrees on a
principal open by multiplying by further
powers of its chart coordinate. For this
assertion a section on the principal
open extends after multiplication
by such a power, first on a finite
affine cover and then, by raising
the power to clear the finitely many
differences, over the overlaps.
Thus the two actions commute and make $N_\xi$ a module over
$\mathcal D$ of Section~\ref{sec:chartsubs}. The same localization
carries the projections to module homomorphisms.
\end{proof}

\subsection{The section identity}\label{sub:generic185-2}

\sectionopening{In this subsection, we recover the incidence
kernel~\eqref{eq:faceincidence} from the sections of each twisted sheaf in
nonnegative auxiliary degree.}

\begin{prop}[Global sections for a face]\label{prop:faceallsections}
For each offset $L$ of Proposition~\ref{prop:faceincidencesheaf},
there is a natural identification
\begin{equation}\label{eq:faceallsections}
           \Gamma(\mathcal Y,N_\xi(L,j))
                          =\mathcal H_\xi(L,j)
                                   \qquad(j\ge0)
\end{equation}
where we regard the right hand side as a constant representable.
The identification commutes with projection to every subface.

For the positive mean, the sheaf
at the all-positive vertex is isomorphic as a $\mathcal D$-module
to $N^+$ of Section~\ref{sec:generatedproduct}.
\end{prop}
\begin{proof}
For a corner this is the argument
of~\eqref{eq:orderedfullsections}
and~\eqref{eq:productfullsections}
with the offset. In detail, for
any common positive power of the
base chart coordinates, finitely many compatible
germs are defined and agree after
multiplication on a common
neighbourhood of $Y_o$. The
evaluated chart coordinates generate their
line there. Dividing and gluing
gives existence and uniqueness of
the germ with the given multiples.

As in Section~\ref{sec:orderedgraph}
this is a finite kernel comparison
on the unlocalized terms. Verification
in the ordinary realization suffices
by faithfulness and exactness. The
auxiliary equalizer is the one of
Section~\ref{sec:generatedproduct}
using the short tests for the
successive Koszul images at $j\ge0$.
Indeed, the tests in high marked degrees give exact sequences
of sheaves on the base before imposing the presentation relations.
Taking the kernel of those relations and passing to germs are
left exact, and tensoring by the fixed base line is exact.
Thus the first term is still the kernel of the map out
of the middle term, that is, the augmented equalizer is exact
in the middle for every base twist; for $L=b\theta$
this is~\eqref{eq:productfullsections}.

On edges and endpoints use
\eqref{eq:edgepower} before division
with the bundle argument, and the
auxiliary equalizer there. These
are kernels among terms of lengths
$O(r_e)$ at every fixed choice of
powers, so persist by exactness
under division. All the equalizers
in question are identifications
with kernels. Passing to constant
representables preserves them
already on the original functors. Finite limits commute, so the
augmented equalizers also hold for~\eqref{eq:faceincidence}.
Take the filtered colimit over the powers. The transition maps
are multiplication by the chosen sections and by their pairwise
products, as in~\eqref{eq:productfullsections}.

The two equalizers commute with
one another and with the filtered
colimits, which proves
\eqref{eq:faceallsections} naturally for the projections, since
deleting summands commutes with all the transition maps. The
argument requires $j\ge0$. At the all-positive vertex with the
positive mean, we recover the full sections of $N^+$ of
Section~\ref{sec:generatedproduct} in every degree $(b\theta,j)$,
with the same multiplications and actions. Sheafifying gives the
asserted isomorphism.
\end{proof}

\section{The sections and pencils of the face diagram}\label{sec:faceidentity}\label{sub:generic186-1}

\sectionopening{In this section, we use the section formula of
Section~\ref{sec:facesheaves} to bound the errors of restriction to subfaces
and verify the pencil relations needed for Lemma~\ref{lem:rootcuts}.}

\begin{theorem}\label{th:faceidentity}
For $\beta=(b,j)\in\mathcal B_*$
the sections
$\Gamma(\mathcal Y,N_\xi(b\theta,j))$
are the divided kernels of
\eqref{eq:faceframekernel}, naturally
for all subface projections. In
particular the lengths of the
sections are at most
$|\operatorname{Vert}\xi|D_{\rm fr} c_*$
and, for each of the two projections
in Proposition~\ref{prop:faceframeerror},
the sum of kernel and cokernel
lengths on these sections is at
most $B_i^{\rm fr}\zeta_i$.
\end{theorem}
\begin{proof}
Apply Proposition~\ref{prop:faceallsections} in~\eqref{eq:faceallsections}.
First fix the index $e$ before
division.

Every term in the
incidence kernel in~\eqref{eq:faceincidence}
is the kernel of the transposed presentation, by
Proposition~\ref{prop:secondkernel}
on the corners and
Proposition~\ref{prop:edgeframe}
on the edges and endpoints. The
maps to endpoints are given by
the maps at the two column
positions: on an edge they select the two prescribed
components of the triple, and at a corner they restrict each column
and apply the prescribed auxiliary linear forms. Both maps
intertwine the scalar entries of the transposed equations.
We may therefore impose the incidence condition in each position
before imposing the transposed equations. The two kernels commute
inside the direct sum of the column spaces. Equivalently, we
may compute these kernels before applying the exact functor
$J_{\rm op}$.

At position $\nu$ the bundle $W$ on the edge before imposing
the equations is
$\OO_{\mathcal C_i}(-L_{\beta,\nu})$.
By~\eqref{eq:edgesum} the overlap
functional has no free value,
and it exists if and only if the prescriptions agree
on the basis $\mathcal R_{i,L_{\beta,\nu}}$.
The endpoint values already equal
the specified restrictions of
the two corner germs, so on each
auxiliary coordinate $\mu$ the conditions are
exactly~\eqref{eq:faceequal}. This
uses the whole ordered jet, with
the two scalar substitutions made
on their own ends as in
Section~\ref{sec:edgecurves}.

Consequently projection to the
corner entries identifies the
incidence kernel before the transposed equations with
$P_{\beta,\nu}(\xi)$. The identification
holds on every test object, hence
as an isomorphism of finite
projectives. It respects the
entries from position $0$ to
position $1$, since in both
descriptions multiplication on the
corner entries is the actual
scalar multiplication and these
entries determine the rest.

We obtain~\eqref{eq:faceframekernel}
at each index. The identification
commutes with deletion because
agreement is checked on the
retained corners. All terms in
the two finite kernel calculations
have length $O(r_e)$ by the presentations, so the identifications
pass to the exact divided realization.
The assertions on lengths now
follow from
Section~\ref{sec:frameprices}
and Lemma~\ref{lem:lengthfunctors}.
\end{proof}

\proofstep{The two root lists}
We prove that the polynomial associated
to a fixed sign annihilates the corresponding pencil ratio on the entire
face, including the overlap functionals of Section~\ref{sec:edgeall}.

Retain $K_1$ as a central field.
The means are linear over this
field, $J_{\rm op}$ is linear
for the external embedding, and
the diagonal action persists in
the divided realization by
Proposition~\ref{prop:lengthrealize}.
The variable embedding of $B_\sigma$ in~\eqref{eq:secondsigma}
enters only through the coefficients of the substitution.
Thus the roots below use the external embedding of $K_1$.
Put
\[
    T_i^\pm=\{a_{i,l}:l\in A_i^\pm\},\qquad
    P_i^\pm(t)=\prod_{u\in T_i^\pm}(t-u).
\]
Here $T_i^+\cap T_i^-=\varnothing$ and $|T_i^+|+|T_i^-|=R_i$.

\begin{prop}\label{prop:facepencils}
If $\xi_i=\pm$, then
$x_i:N_\xi\to N_\xi(U_i)$ is an
isomorphism and
$P_i^\pm(x_i^{-1}y_i)=0$.
\end{prop}
\begin{proof}
On each corner with the specified
sign, $x_i$ is invertible with
its shift by~\eqref{eq:orderedcomponents}.
The ratio acts before the means
by $a_{i,l_i}$ on the indicated
tuple. Every component whose
$i$th entry lies outside the chosen
part has weight zero and hence
zero image on these finite objects.
The polynomial identity follows,
also on the jet endpoints, with
the given mean and the same signs.
The two conclusions persist under
the exact changes of coefficients, on taking the kernels of the
transposed equations and after division.

For every edge present the moving
direction is $l\ne i$. On $\mathcal C_l$
the section $x_i$ is invertible and
the ratio is $w_i\in F_l$. On the
full triple in~\eqref{eq:edgefunctional},
precomposition by $w_i$ acts on the
values by the corresponding endpoint
scalar, since the endpoint maps
are $R_o$-linear and the overlap
functional is $F_l$-linear with
values on the negative side. Both
sides have the same prescribed sign
at $i$, so the polynomial annihilates
all these values. In particular the
assertion on free functionals does
not require projection to the pair
of endpoints to be injective.
The result holds for every argument
and persists through the two changes
as before.

All arrows intertwine these scalar
actions, so the conclusions persist on the incidence kernels.
The shift by $U_i$ gives the sheaf
twist by Proposition~\ref{prop:faceincidencesheaf} of Section~\ref{sec:facesheaves}.
This proves both assertions on the
sheaves, and they pass to the
category after localization.
\end{proof}

\section{Uniform choices and the common lower object}\label{sec:uniformdiagram}

\sectionopening{In this section, we choose the constants in
Theorem~\ref{th:angleorder} independently of the dimension of the step
function. The estimates of Theorem~\ref{th:faceidentity} then give a single
truncation for the entire diagram.}

Fix the chamber test, the marked linear forms for $\mathcal J$
and the finite verification of Section~\ref{sec:stepnorm},
including any additional zero symbols. All scalar choices below
may depend on this test and its verification.

\subsection{Constants before the step data}\label{sub:generic187-1}

\sectionopening{In this subsection, we specify the twists at which the
presentations must be tested and the constants needed to apply
Theorem~\ref{th:largecuts}.}

We make the choices in the following order.
\begin{enumerate}
\item Use the two full auxiliary
algebras of Section~\ref{sec:auxalgebras}.
The high vanishing thresholds $q$
and $2q+3$ there for the left and
right algebras are uniform. Fix
\[
      D=36d_H,\qquad \Omega_R=6d_H,\qquad
      (t_R,C_R)=(4d_H-1,18d_H),\qquad l=86d_H+1 .
\]
Here $t_R$ now denotes the test
twist. It also dominates $2q+3$.
The left coefficients have weighted
width at most $D$ by~\eqref{eq:auxomegal},
and $t_L=t_R+C_R\le D$,
$C_L=2C_R\le D$.
Take the first numerical system
of Section~\ref{sec:incoperation}
with its fixed bound $b_L$ on the twists.
The scale $\lambda=1/e_*$ on the
particular auxiliary component
will be used as in~\eqref{eq:auxfixedchoice}.
No bound on $e_*$ is needed.
\item Retain $H=2A_f$ and the presentations of
Lemma~\ref{lem:uniformframes} already made for
the first operation. Here
$D_{\rm fr}=D_f$ of
Section~\ref{sec:scalarpole}. Determine
$r$ by~\eqref{eq:graphsize} and
the slope by Section~\ref{sec:chartsubs}
before selecting the graph forms.
Use those forms and the second
choices through~\eqref{eq:chartwindows}.
The generation bounds hold simultaneously for all required
inputs satisfying the vanishing hypotheses and for their twists.
In particular
$b_1$ and the degree $c_{\rm box}$
are fixed. Use
\eqref{eq:orderedchargecost} for
$b_\alpha$ at every tested symbol.
The formula uses only the fixed
scalar resolutions, the angle
constants, $\Omega_R$ and the one
pair $(t_R,C_R)$. The pencil mass
constant $c$ of~\eqref{eq:pencilcost}
can be fixed for the same second
choice by Corollary~\ref{cor:algtwist}.
\item Use $b'=\max(b_L,32D)$ and
$J=b_1$ for the jet presentations,
since only the two positions of
\eqref{eq:edgetwopos} with $j\le b_1$
need to be detected. The solutions in~\eqref{eq:auxsolutionkernel}
satisfy their own vanishing hypotheses. In particular, no jet
test for a right equation is needed in degree
$j+l+t_R+C_R=j+108d_H$. For the last free twist $-18d_H$
we use the vector bundle estimate on finite objects. The identities
for the auxiliary linear forms define the action in all degrees,
without requiring exactness of the jet test in every degree.
Fix the common point, finite orders,
lifts and presentations of
Section~\ref{sec:compactreading}.
Choose the curves and spanning
lists of Section~\ref{sec:edgecurves}.
This fixes~\eqref{eq:edgeparameters}
and $B_i^{\rm fr}$ of
\eqref{eq:faceframetotal}. Use
Lemma~\ref{lem:packcolours} with
the indicated finite set of moves.
Its constants are independent of
the finite set of branches.
\end{enumerate}

Let $\delta_{\rm a}$ be the angle $\delta$ of
Theorem~\ref{th:largecuts}.
Use $C'$ of~\eqref{eq:largeerr}
for this second choice. Put
\begin{equation}\label{eq:actualwindow}
  M=\max\{1,(\sec\delta_{\rm a}) C'D_{\rm fr}c_*\},
 \qquad C_2=\frac{2C'}{1-\cos(9/4-2\delta_{\rm a})}.
\end{equation}
The unprimed constants of the
two numerical systems may differ; for the
face category we always use those
of the second system.

\subsection{The successive choices}\label{sub:generic187-2}

\sectionopening{In this subsection, we use the projection bounds of
Section~\ref{sec:faceidentity} to choose the accuracy of each matching in the
order required by Theorem~\ref{th:angleorder}.}

Given $\epsilon>0$, take $\tau$
of Theorem~\ref{th:angleorder}
with~\eqref{eq:actualwindow}.
At step $i$ determine $\eta_i$
by~\eqref{eq:angrequest} and set
\begin{equation}\label{eq:actualmatchrequest}
         \zeta_i=
          \frac{\eta_i}{(1+5\pi) C_2 B_i^{\rm fr}}.
\end{equation}
Choose $R_i$ by~\eqref{eq:matchingsizes} and then use
\eqref{eq:angreply}. These choices are finite since
\eqref{eq:matchingnumbers} uses only the earlier $R_j$.
They are independent of both the number of branches and the
sizes of the families of events to be compared. Now choose the
full table of Section~\ref{sec:edgegraph}.
This fixes $P_{s+1}$ of
Theorem~\ref{th:angleorder}.

\subsection{The diagram attached to a step function}\label{sub:generic187-3}

\sectionopening{In this subsection, we construct the diagram for an arbitrary
step function and identify its all-positive vertex with the truncation used
in Theorem~\ref{th:retainedcharge}.}

Take $b\ge1$ and a column $f$ of $\C^b$-valued step functions
as in Section~\ref{sec:stepnorm}, and put $n=\dim_\R\C^b=2b$. On the arithmetic
probability space use the function
$u$ from Proposition~\ref{prop:pairingcriterion}.
It is a step function since
$a_*$ has finite support and we
take only finitely many translates
of finite-valued functions before
the pointwise normalization. Take
the finite partition $C_j$ by its
values $u_j$, including zero if
present. Use the auxiliary module
for this $n$ and the respective
left combinations $\mathcal W(u_j)$,
with the single scale $1/e_*$ of
this component.

All large auxiliary
levels required for that component
may now be taken. The common bounds
of Sections~\ref{sec:auxidentities}--\ref{sec:compactmeasured}
apply by the weighted estimates.
In particular the branchwise
density in~\eqref{eq:auxmeasureddensity}
uses $1/|G|$ once and the event
measure, prior to the choice of
comparisons.

Take the simultaneous realizations,
means, changes and sheaves
$N_\xi$ of
Sections~\ref{sec:edgegraph}--\ref{sec:facesheaves}.
The same column $f$, left
prescription and table are used
at all faces. By Theorem~\ref{th:measuredmeans}
the matching intertwines all event projections on the
complete measured vertices, including their restrictions
to individual branches. On the compact test of the
retained positive object the right tests recover the
Boolean action. The same events index the operators of
the other finite objects, where the argument uses
additivity and the variation bounds for arbitrary
endomorphisms, as in Remark~\ref{rem:colourcharge}.
For equivariance on compact subsets we use the given names
throughout. In particular, the charges are computed separately
for each assignment of names.

\begin{prop}\label{prop:actualcut}
There is a single $t\in[2/5,3/5]$
such that
\[
                    E_\xi=(B_{N_\xi})_{\le t}
\]
is a diagram as in
Theorem~\ref{th:angleorder} with
$m(E_*)\le M$ and~\eqref{eq:angtotal}.
Here $E_*$ is the all-positive
corner, exactly $A_t$ of
\eqref{eq:horiztriangle} for the
full positive mean.
\end{prop}
\begin{proof}
Use Theorem~\ref{th:algslicing}
and Corollary~\ref{cor:algtwist}
on the finite category for
$\mathcal D$. The high vanishing
condition and angle choices were
checked in Section~\ref{sec:chartsubs}.
The sheaves $N_\xi$ need only the
finite lengths~\eqref{eq:largesections},
which are given by
Theorem~\ref{th:faceidentity}
with $b=j=c_{\rm box},\ldots,c_{\rm box}+r$
in the rectangle, since
$h=(\theta,1)$. Thus
Theorem~\ref{th:largecuts} applies
to them and their projections.
The finite approximations form a
commuting diagram by functoriality and
satisfy the signed root
conditions by
Proposition~\ref{prop:facepencils}
and the pencil calculation at the
end of Section~\ref{sec:largecuts}.
At the all-positive face the section
bound is $D_{\rm fr} c_*$. By
\eqref{eq:largeapprox} the whole
finite approximation there has
mass at most $M$ and thus so does
any lower cut of it.

For each selected projection $f'$
in direction $i$, the earlier
coordinates form a face $F$,
and all the later signs are
positive. Hence
\[
      e(f')\le B_i^{\rm fr}\zeta_i
              =\frac{\eta_i}{(1+5\pi)C_2}
\]
by Theorem~\ref{th:faceidentity}
and~\eqref{eq:largeerr}. For its
induced arrow of finite
approximations, the low part of
the cone has mass bounded by
$C_2 e(f')$ by~\eqref{eq:largelowcone}.
These are precisely
\eqref{eq:lowcost}--\eqref{eq:angularerror}.
The common cut argument in
Section~\ref{sec:angorder} gives
the required $t$. In particular
the weights in its single average
are $d_i^*$ on the
$2\cdot3^{i-1}$ projections of
that family. Thus $t$ is independent of the event.
Lemma~\ref{lem:rootcuts} gives the root conditions after truncation.
The identification of the all-positive vertex follows from
Proposition~\ref{prop:faceallsections} of Section~\ref{sec:facesheaves}
and the definition of $A_t$.
\end{proof}

\section{The step estimate at a fixed test}\label{sec:stepclosed}

\sectionopening{In this section, we evaluate the charges at the all-positive
vertex of Proposition~\ref{prop:actualcut} and deduce the norm bound from
Proposition~\ref{prop:pairingcriterion}.}

We retain the arithmetic setting and the choices of
Section~\ref{sec:uniformdiagram}. The marked relations use the
two Euler operations of Section~\ref{sec:twoeuler}.

\begin{lemma}\label{lem:fixedtestcheck}
Fix a test as in Theorem~\ref{th:stepequivalence}, that is, the
following data: (a) the universal pair~\eqref{eq:universalpair} over
$A=\C[\Gamma]$ and an invariant class with~\eqref{eq:markedclass};
(b) the arithmetic action of Proposition~\ref{prop:colour} with an
operator ring as in Corollary~\ref{cor:actualoperators}, so that
Theorems~\ref{th:coloursymbol} and~\ref{th:colouraction} apply to this
action; (c) the incidence with~\eqref{eq:readpoint}, $\lambda_*\ne0$,
the lift $\widetilde\zeta=\sum_i\alpha_i\otimes m_i$ and $a_*$ of
Section~\ref{sub:generic81-3} with one finite verification, the
adjoined zero symbols of Section~\ref{sec:stepnorm}, and one
polarization $H=2A_f$ in both numerical systems.
Make the following choices in this order.

(C1) The constants of Section~\ref{sub:generic187-1}:
$D,\Omega_R,(t_R,C_R),l$ of its item~1; $r$, $b_1$, $c_{\rm box}$, the
second angle choice and the mass multiplier $c\ge1$ of
Corollary~\ref{cor:algtwist} for the lines $U_i^{\pm1}$ of the $s$
pencils, of item~2; the data~\eqref{eq:edgeparameters}, $C,D$ of
Lemma~\ref{lem:packcolours} and $B_i^{\rm fr}$ of item~3; then $M\ge1$
and $C_2$ given after item~3. For every symbol $\alpha$ among the
$\alpha_i$, the $\beta_l$ and the adjoined zero symbols, let $b_\alpha$
be given by the formula of Proposition~\ref{prop:orderedcharge} with
$\mathcal T_R,\Omega_R$ of~\eqref{eq:auxomegar} and this $l$.

(C2) Given $\epsilon>0$, put $\tau=\min\{1,\epsilon/(M+1)\}$. For
$i=1,\ldots,s$ in increasing order take $P_i,w_i,g_i,d_i^*,\eta_i$
by~\eqref{eq:angrequest}, $\zeta_i$ by~\eqref{eq:actualmatchrequest},
$R_i$ by~\eqref{eq:matchingsizes}, and $n_i,k_i$ by~\eqref{eq:angreply}.
Then fix the table of Section~\ref{sec:edgegraph} and
$P_{s+1}=\prod_i2n_i$.

(C3) Given $b\ge1$ and a column $f$ as in Section~\ref{sec:stepnorm},
take $u$, the partition $\{C_j\}$ with values $u_j$, the auxiliary
module for $n=2b$ with $\lambda=1/e_*$, the sheaves $N_\xi$, and the
$t\in[2/5,3/5]$, $E_\xi=(B_{N_\xi})_{\le t}$ and $E_*$ of
Proposition~\ref{prop:actualcut}.

Let $\mathcal K$ be the real group of classes of finite objects of the
category of Theorem~\ref{th:algslicing} modulo triangles, and let
$S_E(\alpha)$ be the charges~\eqref{eq:orderedcharge} on finite $E$,
for the orthonormal basis of $V=\mathbb R^{2b}$ and the representatives
of Section~\ref{sec:auxright}. Then:
\begin{enumerate}
\item The twists $U_i$ induce commuting automorphisms of $\mathcal K$
satisfying~\eqref{eq:orderedtwists}.
\item Conditions (1) and (2) of Proposition~\ref{prop:pairingcriterion}
hold on every finite object, with the $b_\alpha$ of (C1). These
$b_\alpha$ depend only on the data (C1), not on $\epsilon$, $b$ or $f$.
\item Condition (3) of Proposition~\ref{prop:pairingcriterion} holds at
$E_*=A_t$ of~\eqref{eq:horiztriangle}.
\item The functional $\Lambda$ of Proposition~\ref{prop:pairingcriterion}
is real, additive on triangles and satisfies~\eqref{eq:angtwo} on all
finite objects, with $A_0,A_1$ of~\eqref{eq:chargepair}.
\item $E_\xi$ is a diagram on $s$ pencils as in Theorem~\ref{th:angleorder}
for $s,c,M$ of (C1) and $\epsilon,R_i$ of (C2), with $m(E_*)\le M$
and~\eqref{eq:angtotal}.
\end{enumerate}
Consequently~\eqref{eq:angfinal} holds for $\Lambda$, and
$W_\epsilon=(M+\tau/(10(1+c)^s))P_{s+1}$ is determined by (C1) and
(C2) alone.
\end{lemma}
\begin{proof}
\emph{Order of the choices.} The choices (C1) are those of
Section~\ref{sub:generic187-1}, made before $\epsilon$; the formula
for $b_\alpha$ uses only the fixed scalar resolutions, the angle
constants, $\Omega_R$ and the single pair $(t_R,C_R)$ (item~2 there).
By Lemma~\ref{lem:auxrightmatrices} and~\eqref{eq:auxomegar} one has
$\mathcal T_R=\{(t_R,C_R)\}$ and $\Omega_R=6d_H$ for every $n$, with
$d_H=q+1$ depending only on $p$; the even integer $u$ of that lemma
depends on $n$ but enters neither $\mathcal T_R$ nor $\Omega_R$.
The choices (C2) are those of Section~\ref{sub:generic187-2}:
$\zeta_i$ uses $\eta_i$, $C_2$ and $B_i^{\rm fr}$; $R_i$
in~\eqref{eq:matchingsizes} uses~\eqref{eq:matchingnumbers}, hence
only $v_*,x_*,h_*,c_*$ of~\eqref{eq:edgeparameters}, $C,D$, $\zeta_i$
and $R_j$ for $j<i$, as allowed in Theorem~\ref{th:measuredmeans}; each
$R_i\ge2$ is an integer. Thus $R_i$ is chosen after $\eta_i$, as
required in Theorem~\ref{th:angleorder}. The data~\eqref{eq:edgeparameters}
are fixed before the auxiliary branch set (Section~\ref{sec:edgegraph});
$c_*=C_{\rm col}$ is the constant of~\eqref{eq:auxmeasureddensity}. It is
independent of $n$ and $r_0$: $b'=\max(b_L,32D)$ and $J=b_1$ are fixed in
item~3 of Section~\ref{sub:generic187-1}; $S_{\rm net}$ in~\eqref{eq:auxsize}
depends only on $d_H,L,q,b',J$, and~\eqref{eq:auxsmall} holds with
$\lambda=1/e_*$ for every $n$ (Section~\ref{sec:auxsize}); the constants
$D'(U,G)$ do not depend on the auxiliary module by
Proposition~\ref{prop:fibrelengths}; and the positions $(Z,j)$, the jet
$\mathfrak j$, the thickening $C$, the twist $a$, the section $c$ and the
presentation~\eqref{eq:auxnamed} are fixed before the dimension of the
direction space (Section~\ref{sec:compactreading}, with
Theorem~\ref{th:realizedgerms} for the orders). Hence no choice in (C1) or (C2) depends
on $b$ or $f$. The choices (C3) are those of
Section~\ref{sub:generic187-3} and Proposition~\ref{prop:actualcut}.

\emph{Part (1).} By Corollary~\ref{cor:algtwist} tensor by
$U_i^{\pm1}$ is exact and preserves finiteness, and the twist
assumptions of Section~\ref{sec:pencilestimate} hold; so the $U_i$
induce commuting automorphisms of $\mathcal K$. The two sections
$x_i,y_i$ generate $U_i$, so the augmented Koszul complex of the pencil (see \cite[Chapter~17]{Eis95}),
with terms of twists $0,1,2$, is locally split. Its tensor product with
a finite $E$ is locally contractible, hence zero in the derived
category also with the algebra action, as for $P_x$ in
Section~\ref{sec:pencilestimate}. The two triangles of its filtration
by degree give $[E]-2[U_iE]+[U_i^2E]=0$, that is $(1-U_i)^2=0$
on $\mathcal K$. The first relation in~\eqref{eq:orderedtwists} is the
identity of lines from the multidegrees in~\eqref{eq:orderedmap}. The
third follows from the second by the expansion after~\eqref{eq:orderedtwists},
which uses only commuting square-zero elements $1-U_i$.

\emph{Part (2).} Proposition~\ref{prop:orderedcharge} gives
conditions (1) and (2) on the finite category, for any $\alpha$, with
$b_\alpha$ as in (C1), provided the representatives
satisfy~\eqref{eq:directionrepresentative} with fixed $\mathcal T_R$
and $\Omega_R$. This holds by Section~\ref{sec:auxright}, with the
linear map $\vartheta$ and~\eqref{eq:auxomegar}. Additivity in the
class of $E$ is additivity of $Q_E$ on triangles,
by~\eqref{eq:rankchi}. The evaluation is defined on every finite
object, with a separate representative for each event of a disjoint
family, so neither the truncation nor the cone needs a realization as
a compact coefficient. For the adjoined zero symbols the charges and
$b_\alpha$ vanish. Independence of $b_\alpha$ from $\epsilon,b,f$ was
shown above.

\emph{Part (3).} By Proposition~\ref{prop:actualcut} the corner
$E_*$ is $A_t$ of~\eqref{eq:horiztriangle} for $N^+$, and
$t\in[2/5,3/5]\subset[1/40,3]$. The hypotheses of
Theorem~\ref{th:retainedcharge} hold: the symbols carry the preferred
names~\eqref{eq:preferredsheet}, as in Section~\ref{sub:generic81-3},
with the right translations in the relations; the only auxiliary
normalization is $\lambda=1/e_*$ in the first operation; the projective
means sum the tuple lengths with their probabilities
by~\eqref{eq:projectivemean}, with total weight one and the same signed
left data on every tuple; the second operation repeats $r_e$ times with
divisor $r_e$; all other changes preserve lengths; and the events $C_j$
and combinations $w_j=\mathcal W(u_j)$ are the same for all auxiliary
shifts. So~\eqref{eq:retainedcharge} holds at $A_t$ for all $\rho,l$.
Only this corner uses Theorem~\ref{th:allcompactcuts}; nothing is
asserted about such derived restrictions of the edge modules. For
Corollary~\ref{cor:chargereading}: the representatives are those of
Section~\ref{sec:auxright}; since $l+t_R=90d_H=5C_R$,
\eqref{eq:auxsolutionhigh} holds and the individual solutions
satisfy~\eqref{eq:auxtail} after the shift $l$; and
Theorem~\ref{th:auxidentities}, at~\eqref{eq:auxfixedchoice} with the
$D,l,\lambda$ of (C1) and (C3), gives~\eqref{eq:twonumerical}: its
first identity at $0\le j\le r_L=d+5$, its second at $j=0$ with
$v=v_h$ and $w=u_j$, the zero combination for $u_j=0$. Hence
Corollary~\ref{cor:chargereading} gives~\eqref{eq:chargeentry} at
$E_*$, with $I=I^{\mathcal J}$ and the same charges as in part (2).

\emph{Part (4).} $\Lambda(E)=\sum_i\int\langle\Psi_f(m_i),dS_E(\alpha_i)\rangle$
is real and additive on triangles by part (2). By parts (1)--(3) and
Proposition~\ref{prop:pairingcriterion},~\eqref{eq:chargepair} holds on
every finite object. The cuts, cones and twists in
Theorem~\ref{th:angleorder} and Section~\ref{sec:pencilestimate} stay
among finite objects, by Theorem~\ref{th:algslicing} and
Corollary~\ref{cor:algtwist}. So~\eqref{eq:angtwo} holds where it is
used.

\emph{Part (5).} Proposition~\ref{prop:actualcut} states that $E_\xi$
is a diagram as in Theorem~\ref{th:angleorder} with $m(E_*)\le M$
and~\eqref{eq:angtotal}. Its data agree with (C1)--(C3): the slicing is
that of Theorem~\ref{th:algslicing}, linear over the central field $K_1$
of Section~\ref{sec:faceidentity}; $c$ is that of
Corollary~\ref{cor:algtwist}; the root sets
$T_i^\pm=\{a_{i,l}:l\in A_i^\pm\}$ satisfy
$T_i^+\cap T_i^-=\varnothing$ and $|T_i^+|+|T_i^-|=R_i$ with $R_i$ of
(C2), by Theorem~\ref{th:measuredmeans}(1) and the algebraic independence
of the $a_{i,l}$ in Section~\ref{sec:edgegraph}, and the signed conditions~\eqref{eq:rootann} hold by
Proposition~\ref{prop:facepencils}, after finite approximation and after
the cut by Lemma~\ref{lem:rootcuts}. The corner bound uses
$m(B_{N^+})\le(\sec\delta_{\rm a})C'D_{\rm fr}c_*\le M$
by~\eqref{eq:largeapprox} and Theorem~\ref{th:faceidentity}, and
additivity of mass under the cut. For~\eqref{eq:angtotal}, the single
initial cut of Section~\ref{sec:angorder} applies with
$e(f')\le B_i^{\rm fr}\zeta_i=\eta_i/((1+5\pi)C_2)$ by
Theorem~\ref{th:faceidentity}, \eqref{eq:largeerr}
and~\eqref{eq:actualmatchrequest}, and with
$m((C_f)_{\le3/4})\le C_2e(f)$ by~\eqref{eq:largelowcone}. The cut
$t$ depends on $f$, but part (3) holds for every $t\in[1/40,3]$.

Finally Theorem~\ref{th:angleorder}, with parts (4) and (5),
gives~\eqref{eq:angfinal}; $W_\epsilon$ involves only $M,\tau,c,s$ and
$P_{s+1}$, which are fixed in (C1) and (C2).
\end{proof}

\begin{theorem}\label{th:stepclosed}
For the fixed test the estimate
\eqref{eq:steprequired} holds with
$K_\delta$ independent of the
dimension and of the column of step functions.
Consequently the marked norm
condition~\eqref{eq:markednorm}
holds for that test.
\end{theorem}
\begin{proof}
Make the choices of Lemma~\ref{lem:fixedtestcheck}. By its parts
(1)--(3) the hypotheses of Proposition~\ref{prop:pairingcriterion} hold
for the diagram of Proposition~\ref{prop:actualcut}, with the
charges~\eqref{eq:orderedcharge} on all finite objects, the constants
$b_\alpha$ fixed before $\epsilon$ and $f$, and $E_*=A_t$. In particular
the twist relations~\eqref{eq:orderedtwists} hold on the triangle
classes of finite objects: the twists $U_i^{\pm1}$ are exact and
preserve finiteness by Corollary~\ref{cor:algtwist}, and the locally
split Koszul complex of each pencil, tensored with a finite object, is
zero, which gives $(1-U_i)^2=0$; the other two relations are the
identity of lines from~\eqref{eq:orderedmap} and the expansion
after~\eqref{eq:orderedtwists}. Part (3) is, for every tested
$\alpha_i$ and event $A$,
\[
 S_{E_*}(\alpha_i,A)=
       \sum_{\gamma}I_{\alpha_i}(\gamma)
                   \sum_j\mu(C_j\cap\gamma A)u_j ,
\]
that is~\eqref{eq:chargeentry} for the direction of the \emph{whole}
$\Psi_f(a_*)$, including its zero set.

Apply Proposition~\ref{prop:pairingcriterion}
and Theorem~\ref{th:angleorder}, using parts (4) and (5) of
Lemma~\ref{lem:fixedtestcheck}.
Writing
$W_\epsilon=(M+\tau/(10(1+c)^s))P_{s+1}$,
we obtain
\begin{equation}\label{eq:actualsteps}
 \|\Psi_f(a_*)\|_1
    \le \epsilon\sum_i b_{\alpha_i}\|\Psi_f(m_i)\|_\infty
         +\frac{W_\epsilon}{s!}
                       \sum_l b_{\beta_l}\|\Psi_f(r_l')\|_\infty .
\end{equation}
The factorial enters just once,
from the product of the ordered
differences in~\eqref{eq:orderedtwists}.
It is a real factor even if the
auxiliary characteristic divides it.
The marked coefficient in
\eqref{eq:readpoint} is unchanged.

Given $\delta>0$, put
\[
  b_+=\max(\{1\}\cup\{b_{\alpha_i}\}_i),\qquad
  b_-=\max(\{1\}\cup\{b_{\beta_l}\}_l),\qquad
  \epsilon=\delta/b_+,\qquad
  K_\delta=W_\epsilon b_-/s! .
\]
Since $\epsilon$ is chosen before the successive matchings,
$K_\delta<\infty$ is independent of $b$ and $f$, and
\eqref{eq:actualsteps} proves
\eqref{eq:steprequired}.
Theorem~\ref{th:stepequivalence}
gives~\eqref{eq:markednorm}.
\end{proof}

\section{A missing value and the deep estimate}\label{sec:deepclosed}

\sectionopening{In this section, we use Theorem~\ref{th:stepclosed} to
exclude a positive value of controlled size. The interval supplied by the two
auxiliary factors then yields a norm estimate by
Proposition~\ref{prop:singleomit}.}

We return to the original groups and the doubled product of
\emph{constantterm} \cite{CT}. Since the regular tests of
Section~\ref{sec:interval} fill an interval down to zero, it
suffices to bound one omitted value uniformly in the field.
The uniformity in Section~\ref{sec:stepclosed} concerns columns
of step functions at a fixed test.

\begin{theorem}\label{th:deepclosed}
Let $G_0$ be a Chevalley model
with connected diagram of rank
at least two. Write $L_0=|\Phi^+(G_0)|$.
Then Hypothesis~\ref{hyp:single} holds
with $M=4L_0+1$, and
Hypothesis~\ref{hyp:deep} holds with
\begin{equation}\label{eq:deepexponent}
             N_{\rm deep}=\left\lfloor\frac{L_0}{2}\right\rfloor+1 .
\end{equation}
\end{theorem}
\begin{proof}
Fix the full tuning element $z$
and length $J$ of
Hypothesis~\ref{hyp:single}.
Fix a rational prime $p$ and a full
element $w$ of the affine Weyl
group of $G_0$. On $G=G_0^4$ use
\[
         y=(w^{-1},z,w^{-1},z),\qquad
             m=\ell(y),\qquad h=4L_0+1 .
\]

The first numerical choices are
those in the proof of
Theorem~\ref{th:realized}, including
a word bound $R>J+m$. In particular
take the common integral height
data of Corollary~\ref{cor:profiledegree}
in the four factors, the
bounds $S_i$ for the endpoints of initial subwords,
precision, step and radius bounds,
and $K=2K_*$. The two measures of
Lemma~\ref{lem:profiles} are fixed
at this stage, and their first nonzero
moments have the required signs.
Thus $C,c$ in Lemma~\ref{lem:small}
are independent of the number field.

Now impose the lower bound for $Q$,
including $Q=p^f$ with $f\ge4$
and~\eqref{eq:leadscale}, and
then the ramification bound of
\eqref{eq:emark} for this $Q$.
An integer $Q$ not attainable as
the residue cardinality contributes
no case. Take \emph{any} number
field and finite place in this
range. Theorem~\ref{th:realized}
gives parts (1) and (2) of
Corollary~\ref{cor:geometric}.
In particular the finite chamber
quotient uses the very group
$\Gamma$ acting on the probability
space of Proposition~\ref{prop:colour},
and the coefficient action for
occurrences is the restriction to
$\Gamma$ of the sequence action.

The scale inequalities use
\[
      a_0/s=2K_*(Q-1),\qquad
      a_1/s=2K_*(1-Q^{-1})
\]
with the scale $s$ of~\eqref{eq:scale}.
Fix the slopes of Lemma~\ref{lem:small}
and a side-zero site. Use a
sufficiently large permitted dilation
$N$ of Theorem~\ref{th:simring},
also with $NA\ge C Q$. We may raise
this multiple to meet any of the
fixed lower bounds in the test
construction. This gives
\begin{equation}\label{eq:deepchosen}
                0<t_N=r_0r_1\le c Q^{4L_0+1}
\end{equation}
by~\eqref{eq:critical}--\eqref{eq:small}.
The constant $c$ is independent of both $N$ and the number
of chambers.

We verify that the data (a), (b), (c) of Lemma~\ref{lem:fixedtestcheck}
are defined at this fixed test, in items (1), (2), (3) respectively.
\begin{enumerate}
\item The equations~\eqref{eq:chamberrows}
and the universal pair used in
Proposition~\ref{prop:markedrow}
are defined over $\C[\Gamma]$
before evaluating them in any
Hilbert space. In particular use
$b_0=Q^{-m/2}\sqrt{t_N}$ and
$b_1=Q^{m/2}\sqrt{t_N}$ there.
The proposition gives the invariant class~\eqref{eq:markedclass}
even if $[q_*]=0$ in the quotient by the relations.
\item The two systems on the sheets are defined on this model by
Theorems~\ref{th:orderedcut}
and~\ref{th:restriction}.
Corollary~\ref{cor:actualoperators} supplies the operator tests
for the probability action.
Thus Theorems~\ref{th:coloursymbol}
and~\ref{th:colouraction} apply to
the same action used in the
coefficient comparison.
\item Take the finite cover of
Proposition~\ref{prop:freecover}
and the incidence of
Section~\ref{sec:incidencerow}.
Propositions~\ref{prop:twistrow}
and~\ref{prop:incidencemark} give
the twist and marked restriction
on this incidence. With the two
Euler operations the marked scalar
is $\lambda_*=(-1)^{m+1}e_V r_0 b_0$
by~\eqref{eq:readpoint}. It is
nonzero by the positive cover
degree and~\eqref{eq:deepchosen}.
Take~\eqref{eq:freerows}, with the lift $\widetilde\zeta$, $a_*$ and the
adjoined zero symbols of Section~\ref{sec:stepnorm}, and fix
its finite verification here.
Use one polarization $H=2A_f$
of Lemma~\ref{lem:uniformframes}
in both numerical systems.
\end{enumerate}
By Lemma~\ref{lem:fixedtestcheck} for this test,
Theorem~\ref{th:stepclosed}
gives~\eqref{eq:markednorm}
for this field and this test.
Explicitly, the scalar element
$q_*C_{\rm occ}^{2n}q_*^*$ of the
group algebra has norm tending to
zero on the arithmetic probability
space.

By Proposition~\ref{prop:colour}(1)
the same holds in the sequence
action. This is the square of the
norm of $\rho(q_*)\rho(C_{\rm occ})^n$.
An occurrence at $(y,J)$ of the
value $t_N$ would give a column
fixed by $\rho(C_{\rm occ})$ with
nonzero image under $\rho(q_*)$,
by Proposition~\ref{prop:markednorm}.
This contradicts the norm limit. We use Hilbert norms only
in the representations. The quotient of the universal module
by the chamber relations enters solely in the algebraic
construction of the class. We take the limit at a fixed place
and test, so its rate does not enter~\eqref{eq:deepchosen}.

For every place in the specified range we have an omitted value
in the required interval, proving Hypothesis~\ref{hyp:single}
with exponent $h$. We only used the marked class, so we do
not need the general vanishing assertion in
Corollary~\ref{cor:geometric}(3). The argument works separately
at each sufficiently large permitted dilation, and one
such dilation per place suffices.

Finally $l_0=\ell(w_0)=L_0$ for the
longest element of the finite Weyl
group in one factor. Substituting
$M=4L_0+1$ in
Proposition~\ref{prop:singleomit}
gives the exponent
\[
 \left\lceil\max\left\{\frac{L_0}2,
          \frac{4L_0+1}4-\frac{L_0}2\right\}\right\rceil
     =\left\lceil\frac{L_0}2+\frac14\right\rceil
     =\left\lfloor\frac{L_0}2\right\rfloor+1 .
\]
For a given target word take the full words of length at most
its length. Each uses its own value, dilation and finite
verification. Only after taking the norm limit in each test
do we compare the numerical bounds. Maximize the finitely
many residue thresholds and then, at each eligible $Q$, the
depth thresholds. Lemma~\ref{lem:triangular} on this same length
ball has a constant independent of $Q$. This proves the deep
estimate, with exponent fixed before $p$, the dimension
and the word.
\end{proof}

\subsection{Removing the dimension restriction}\label{sub:generic189-1}

\sectionopening{In this subsection, we transfer the marked norm limit of
Theorem~\ref{th:deepclosed} to actions dominated on finite sums and deduce an
estimate on the closed Hecke span of the sign space.}

We retain the norm limit before passing to individual coefficients.
Fix a place in the deep range and let $\rho$ denote the ordinary
local action on the adelic probability space. Write $L$ for
the local group. Consider an arbitrary unitary action $\sigma$
on a Hilbert space, subject only to
\begin{equation}\label{eq:discdom}
   \bigg\|\sum_{g\in D} a_g\sigma(g)\bigg\|
   \le \bigg\|\sum_{g\in D} a_g\rho(g)\bigg\|
   \qquad(D\subset L\text{ finite},\ a_g\in\C).
\end{equation}
For example any Hilbert amplification of $\rho$ has this
property, as does any bounded sequence construction from
actions with the property. In particular the ultrafilters
at different stages can differ. The action need not be
continuous. On its pointwise fixed space for $I$, all Hecke
operations are defined by finite sums as in
Section~\ref{sec:interval}. Set
\[
        \mathcal V_\sigma=\overline{\HH V_-(\sigma)}
                        \ \subseteq\ H_\sigma^I .
\]

\begin{cor}\label{cor:deepall}
In the setting of Theorem~\ref{th:deepclosed}, for each prime
$p$ and word $w$, with the same order of the two thresholds,
\begin{equation}\label{eq:deepall}
    \|\sigma(N_w)|_{\mathcal V_\sigma}\|
                  \le C(p,w) Q^{N_{\rm deep}}
\end{equation}
simultaneously for all actions satisfying~\eqref{eq:discdom}.
Here $N_{\rm deep}$ is given by~\eqref{eq:deepexponent}.
For a product of such diagrams this holds with the sum of
their exponents. Consequently~\eqref{eq:deep} holds without
a cyclic dimension restriction.
\end{cor}
\begin{proof}
We first verify the comparison needed for the four factors.
Inequality~\eqref{eq:discdom} holds also for finite matrices
over $\C[L]$.

For a matrix $A$ with $n$ columns, apply the
scalar inequality to every entry of $(A^*A)^j$. Each such
entry on the right has norm at most $\|\rho(A)\|^{2j}$, so
$\|\sigma(A)\|^{2j}\le n\|\rho(A)\|^{2j}$. Take $2j$-th roots and
let $j\to\infty$. Now one can tensor both actions by the
same unitary action of another group. Indeed on a finite sum of
products compress the second Hilbert factor at the source and
target to arbitrary finite-dimensional subspaces. This gives
just the matrix comparison, and vectors of finite tensor rank
are dense. Replacing factors one at a time gives the required
comparison with $\rho^{\otimes4}$. The comparison also applies
if any of the four actions has been replaced by its bounded
sequence quotient since it still satisfies~\eqref{eq:discdom}.

For a full element $u$, use the test constructed in
Theorem~\ref{th:deepclosed} with $u$ in place of $w$ and omitted
value $t_N$.
On the product of any four actions satisfying~\eqref{eq:discdom}
restrict to its arithmetic subgroup $\Gamma$. For every $n$
we have the comparison for the single element
$q_* C_{\rm occ}^{2n}q_*^*$ by the preceding paragraph,
since $\Gamma$ acts through $L^4$. Thus~\eqref{eq:markednorm}
holds for this action as well. The column
$(\sigma_{\rm prod}(g_c)h_b)_{b,c}$ in the proof of
Proposition~\ref{prop:markednorm} is supplied by
Lemma~\ref{lem:occcolumn}(4) with $\sigma=\sigma_{\rm prod}$; it uses only the finite panel
sums on fixed vectors and the relations among the coefficients.
Thus $t_N$ cannot occur in the span generated from the product
sign space by words of length at most $J$.

We claim
\begin{equation}\label{eq:deepcc}
   \|\sigma(C_u)|_{\mathcal V_\sigma}\|
                    \le K,\qquad K=t_N^{1/4}/\sqrt{B_{\max}} .
\end{equation}
A strict violation would hold on one vector $a h$,
$a\in\HH$, $h\in V_-(\sigma)$. Indeed take first a violating
finite sum $\sum_i a_i h_i$. Successively project each $h_i$
off the closed cyclic Hecke spaces already formed, and take
the closed Hecke span of the resulting vector. Each space
reduces the Hecke algebra by the adjoint rule, so the new
generator is still sign. The orthogonal sum contains the
original vector. At least one summand gives a strict violation,
and we can approximate there by a single $a h$.

On the sign space the self-adjoint element
\[
        D=\sg a^*(C_u^*C_u-K^2\one_I)a\sg
\]
therefore satisfies $\sup_{\|x\|=1}\langle Dx,x\rangle>0$.
It lies in the commutative sign corner. As in
Lemma~\ref{lem:norm}, shift by a scalar on sign to make
it positive, maximize, and impose simultaneous approximate
eigenvalues for the central coefficients of the orbit
polynomials of a basis of the cocharacter lattice (compare \cite{Lu89}, \cite{HKP}). More
explicitly, the maximizing sequence gives a unit eigenvector
of $D$ at the positive supremum in a sequence quotient.
Inside this eigenspace take a maximizing sequence for the
first self-adjoint part of the central list, and continue
with the remaining parts.

The sign and all earlier equations
are retained since the new operator and its adjoint commute
with the earlier ones. There are finitely many steps. In each
passage one may use the closed simultaneous eigenspace in the
pointwise sign space, since all its defining operators there
are bounded. The ultralimit of the maximizing sequence solves
the new equation by positive-form Cauchy--Schwarz.

Denote the final action by $\widetilde\sigma$ and the resulting
unit vector by $\eta$. Its Hecke span is finite dimensional
by the monic orbit polynomials with invertible constant term,
as in Lemma~\ref{lem:dim}. It lies in $U_{j_*}$ by
Lemma~\ref{lem:signspan} for this action. The strict violation
holds on $a\eta$ by the retained equation for $D$.
The top eigenvalue $B$ of $C_u^* C_u$ on this finite reducing
space therefore satisfies $B>K^2$. In particular
\[
                  0<\sqrt{t_N}/B<B_{\max}.
\]
Use its top eigenvector in the first and third factors and
the tuning vectors for $\sqrt{t_N}/B$ from
Lemma~\ref{lem:zero} in the second and fourth.

These are
vectors for
\[
  \widetilde\sigma\otimes\rho^\natural
              \otimes\widetilde\sigma\otimes\rho^\natural .
\]
Their tensor has the forbidden eigenvalue $t_N$ at
length at most $2(j_*+j_0)=J$. This contradiction proves
\eqref{eq:deepcc}. The argument needed no eigenvector
attaining the norm on $\mathcal V_\sigma$.

Now $B_{\max}>2Q^{L_0}$ and~\eqref{eq:deepchosen} give
$K\le(c/4)^{1/4} Q^{(4L_0+1)/4-L_0/2}$.
Use a separate marked test for each full element of length
at most $\ell(w)$. Lemma~\ref{lem:triangular} with
$V=\mathcal V_\sigma$ and the two finite maxima
of thresholds in Theorem~\ref{th:deepclosed} prove
\eqref{eq:deepall}.

For a product, restriction to each component satisfies
\eqref{eq:discdom} there by the product formula for the
ordinary quotient. The whole subspace $\mathcal V_\sigma$
lies in the corresponding closed span for each component,
since applying the operators from the other components to
a product sign vector preserves sign for this one.
The component operators preserve $\mathcal V_\sigma$.
Multiply the bounds and take the maxima of the thresholds
in the same order. Finally apply~\eqref{eq:cell} to obtain
the asserted coefficient estimate.
\end{proof}

\subsection{Exact transfer at one fixed place}
\label{subsec:gaptransfer}

\sectionopening{In this subsection, we use Lemma~\ref{lem:gapI} to
approximate the Iwahori projection in operator norm. This transfers finite
systems of Hecke equations to the sequence representation without increasing
the word bound.}

Here the place may be outside the range of
Theorem~\ref{th:deepclosed}. The spectral gap in
Lemma~\ref{lem:gapI} may depend on the field.

\begin{prop}\label{prop:gaptransfer}
Fix a Chevalley model, a number field and a finite place.
For $\sigma$ as in~\eqref{eq:discdom} and every $b\in\HH$,
\begin{equation}\label{eq:gaptransfer}
     \|\sigma(b)|_{\mathcal V_\sigma}\|
                      \le \|\rho(b)|_{\mathcal V_\rho}\| .
\end{equation}
Let $A,B$ be finite matrices over $\HH$ with the same number
of columns. If there is a column $x$ of pointwise sign vectors
in $\sigma$ with
\[
                       Ax=0,\qquad Bx\ne0 ,
\]
then there is such a column in $\rho^\natural$ represented
by columns of ordinary sign vectors.

In particular, for a
given $y$ and $j$ the set of values occurring at $(y,j)$
in $\rho^\natural$ is the union of those occurring at exactly
that word bound over all $\sigma$ satisfying~\eqref{eq:discdom}.
\end{prop}
\begin{proof}
Let $\mu_\Omega$ and $a<1$ be as in the proof of
Lemma~\ref{lem:gapI}. On the ordinary action we have
$\|\rho(\mu_\Omega)^n-P_I^\rho\|\le a^n$ by the
intertwining with translation on $I$, with $P_I^\rho$ the
orthogonal projection onto fixed vectors. In rank zero take
the identity average. The comparison for differences of
powers makes $\sigma(\mu_\Omega)^n$ norm Cauchy. Its limit
is self-adjoint and is the identity on all pointwise fixed
vectors. For each $i\in I$,
\[
  \|(\sigma(i)-1)\sigma(\mu_\Omega)^n\|
       \le\|(\rho(i)-1)\rho(\mu_\Omega)^n\|\le2a^n .
\]
Thus the image lies in $H_\sigma^I$, and the limit equals
$P_I^\sigma$. This argument needs no integration of $\sigma$.

Each Hecke operator on the fixed space, extended by zero
on the orthogonal complement, is a finite sum of translates
followed on the right by this projection. Replace the
projection by the powers above and pass to the norm limit.
The matrix comparison proved at the beginning of the proof
of Corollary~\ref{cor:deepall} now holds for Hecke matrices.
It also preserves positivity from $\rho$ to $\sigma$ for
self-adjoint matrices. Indeed $0\le T\le c$ is equivalent to
$\|T-c/2\|\le c/2$ on the fixed space, with identity given
by the Hecke identity matrix.

Take $c=\|\rho(b)|_{\mathcal V_\rho}\|$ and any $1\times n$ matrix
$F=(f_1,\ldots,f_n)$ over the Hecke algebra. Write
$E=\diag(\sg,\ldots,\sg)$. The matrix
\[
                E F^*(c^2\one_I-b^*b) F E
\]
is positive on the ordinary fixed space by definition of
$c$. Transfer this inequality and vary $F$ and the column
of sign vectors. Taking the closure gives~\eqref{eq:gaptransfer}.
For the second assertion normalize $x$ to length one and
take $0<\delta<\|Bx\|^2$. For each $n\ge1$ the matrix
\[
                  E(B^*B-n A^*A)E
\]
has quadratic form greater than $\delta$ on some unit vector
in $\sigma$.

If it were bounded above by
$\delta$ times the identity in $\rho$, positivity transfer would
give the same bound in $\sigma$, a contradiction. Project a corresponding
ordinary unit column by $E$ to get a sign column $x_n$ of norm
at most one with
\[
                  \|Bx_n\|^2>\delta+n\|Ax_n\|^2 .
\]
Since $B$ is bounded, $Ax_n\to0$. Taking the
sequence class proves the claim.

Finally take $F$ to be the $1\times n$ matrix consisting of all the products of at
most $j$ panel operators defining $U_j$, including the empty
product. Take
\[
  A=(C_y C_y^*-t\one_I)F,\qquad B=F.
\]
The conclusion gives the desired occurrence at the same
bound. The reverse inclusion follows since $\rho^\natural$
satisfies~\eqref{eq:discdom}. This proof also works on any
finite product of Chevalley diagrams.
\end{proof}

\subsection{Omissions in every interval by varying the slopes}\label{sub:generic189-3}

\sectionopening{In this subsection, we vary the slopes in the proof of
Theorem~\ref{th:deepclosed} to place an omitted value in any prescribed open
interval above a common threshold.}

The first nonzero moment controls the common threshold in
Section~\ref{sec:interval}. As in Theorem~\ref{th:deepclosed}, the field thresholds
are fixed before we choose the slopes and the resulting test.

\begin{prop}\label{prop:directgap}
For $G_0$ as in Theorem~\ref{th:deepclosed},
Hypothesis~\ref{hyp:gap} holds with $M=4L_0+1$.
The thresholds can be taken independent of $j$.
At a given place and for a given interval the same number
is omitted for every $j$ and every unitary action of
$G_0(E_v)^4$ satisfying~\eqref{eq:discdom} relative to
the ordinary action on the fourfold quotient.
\end{prop}
\begin{proof}
Fix a prime and two full elements $u,v'$ in the one-factor
affine Weyl group. Put
\[
   y=(u,v',u,v'),\qquad m=\ell(y),\qquad
         J'=4j_*,\qquad h=4L_0+1 .
\]
On the product $U_{J'}$ already equals the entire algebraic
Hecke span of sign. Indeed, in each of the four commuting
factors $\HH\sg=R\sg$ and the dominant monomials of
$\mathcal F$ generate over the invariant algebra, as in the
proof of Lemma~\ref{lem:signspan}. The central operators in any
factor preserve product sign. The four lengths left after
central reduction sum to at most $4j_*$. This argument uses
just the finite coset action on pointwise fixed vectors.

Run the construction of Theorem~\ref{th:realized} with
this word and $R>J'+m$, with the following changes. Fullness
of the two elements ensures occurrence of every type in
the product word. We still use its reversal on the other
side. In Corollary~\ref{cor:profiledegree} use the list
$u,v'$, giving the identical quarter multiplicities for
the four copies. Each orientation gives the square under
convolution of a pair of one-factor measures. Thus its
first nonzero order is at most $4L_0$, with positive first
nonzero moment. The bounds $S_i$ for initial subwords, ordinary precision,
wall and radius bounds and $K_*$ are fixed for these data.
Use~\eqref{eq:leadscale} and~\eqref{eq:emark} as before.
All these choices precede any interval. Neither the
ordinary galleries nor the two incidence comparisons use
the auxiliary eigenvalues of Lemma~\ref{lem:zero}.

Let $c_1$ be the constant in the interval calculation
after~\eqref{eq:criticalrange}, using $K=2K_*$. Now take
any allowed field and place and a nonempty open interval
in $(c_1 Q^h,\infty)$. Choose the rational slopes there,
and clear denominators. Since the two strict inequalities
of Lemma~\ref{lem:small} hold, the proof of~\eqref{eq:slopes}
gives precisely the bounds required by
Theorem~\ref{th:simring}. Choose the side-zero mark and a
permitted $N$ sufficiently large for that theorem,
Lemma~\ref{lem:divide} and the interval calculation.
We have $t_N=r_0r_1$ inside the interval, hence $t_N>0$.

Form the chamber matrices with $J'$ in place of $J$.
In~\eqref{eq:universalpair} the resulting depths are
$J'$ and $J'+m$. Thus the proof of
Proposition~\ref{prop:markedrow} applies by the same
supported vanishing, since $h$ exceeds the number of
positive roots on the product. The marked scalar in
\eqref{eq:readpoint} is nonzero as $r_0 r_1>0$ and
$b_0=Q^{-m/2}\sqrt{t_N}$. For this fixed test the
verification in Theorem~\ref{th:deepclosed} now gives
\eqref{eq:markednorm} by Theorem~\ref{th:stepclosed}.
The scalar elements $q_* C_{\rm occ}^{2n}q_*^*$ transfer
the limit to every action in the statement. An occurrence
in any $U_j$ would occur in $U_{J'}$ and contradict
the first assertion of Proposition~\ref{prop:markednorm}.
We use only the column argument there,
Lemma~\ref{lem:occcolumn}(4). The placement of
$t_N$ follows here from the new slopes.

In particular the sequence quotient is among these actions.
The slopes and dilation, hence also the graded ring,
character, sections, cover and verification of the resulting
test, may depend on the interval. The field thresholds and
$c_1$ are fixed before that choice. No estimate on the
rate of the marked norm limit is needed.
\end{proof}

\subsection{The deep bound for restrictions from other Chevalley groups}\label{sub:generic189-4}

\sectionopening{In this subsection, we use Lemma~\ref{lem:changequotient} to
vary the ambient quotient while keeping the chamber equations and the omitted
value of Proposition~\ref{prop:directgap} fixed.}

The Iwahori subgroup, sign space and Hecke operators are
defined using the source group throughout. The ambient group
supplies the probability space.

\begin{theorem}\label{th:ambientdeep}
Let $G_0$ be as in Theorem~\ref{th:deepclosed}.
In Proposition~\ref{prop:directgap} the omitted number can
be taken simultaneously for all Chevalley models $H$ and
all homomorphisms
\[
              j:G_0(F)^4\longrightarrow H(F),
\]
using actions satisfying~\eqref{eq:discdom} relative to
$\rho_H\circ j$. Here $\rho_H$ is the ordinary action of
$H(F)$ on $L^2(\Omega_H)$ from Lemma~\ref{lem:changequotient}.

In Corollary~\ref{cor:deepall} one can likewise use any
\[
              j_0:G_0(F)\longrightarrow H(F)
\]
and an action $\sigma$ satisfying~\eqref{eq:discdom}
relative to $\rho_H\circ j_0$. Both conclusions keep the
same exponents and allow the constants and field thresholds
to be chosen independently of the ambient model and
homomorphism. The bound on the Hecke span holds for products
of the indicated source diagrams with the sum of their
exponents.
\end{theorem}
\begin{proof}
Fix the data of a four-factor test, either for
Theorem~\ref{th:deepclosed} or for
Proposition~\ref{prop:directgap},
including the slopes,
mark and permitted dilation. Keep the lattice pair,
chambers and sites for $G=G_0^4$. We prove
\begin{equation}\label{eq:ambientmark}
   \lim_{n\to\infty}
   \big\|U_j(q_*C_{\rm occ}^{2n}q_*^*)\big\|=0,\qquad
   (U_j(\gamma)f)(x)=f((T^j_\gamma)^{-1}x),
\end{equation}
on the new probability space. This requires checking the
measured argument for $U_j$. We have assumed no norm
comparison between the two ordinary quotient actions.

First, the matrices in~\eqref{eq:panelmatrix} and
\eqref{eq:chamberrows} and all the coefficient relations for
Proposition~\ref{prop:markedrow} are over $\C[\Gamma]$.
The entries use the original $\gamma$, even if two such
elements have the same image under $j$. Every separation,
transition and incidence assertion, in particular
\eqref{eq:near}, therefore concerns the original group and
its original matrices. There is no new choice of a
congruence level or of the dilation. The universal
class~\eqref{eq:markedclass}, its restriction and
\eqref{eq:readpoint} are unchanged.

Next, use the Borel events on $\Omega_H$ and the
translations $T^j_\gamma$ for the coefficient action.
Lemma~\ref{lem:changequotient} supplies the rational
cocycle, compact separation and finite coordinate lists of
Section~\ref{sec:digits}. Their sizes and the denominators of
the rational transformations may now depend on $H,j$.
They are fixed before the choice of digit depth in each
finite test. Thus Theorem~\ref{th:digitmass} and
Corollary~\ref{cor:actualoperators} give the state and flag
tests for this action. Theorems~\ref{th:coloursymbol}
and~\ref{th:colouraction} apply with these projections and
this representation of the same $\Gamma$. The two systems
of sheaves use the same motions of the scalar sheets.
Their actions on coefficients now use $U_j$. The
commuting symmetries needed for simultaneous averaging
in Section~\ref{sec:stepnorm} are supplied by the away
translations of $H$ in Lemma~\ref{lem:changequotient}.

Finally use Lemma~\ref{lem:packcolours} for the finite
symmetric set in $H(\A_E)$ obtained by sending $\gamma$
to $T^j_\gamma$ for the equation supports, including all
the changes of local trivialization in $\Delta_0$ from the compact
presentations, and adjoining inverses and the identity.
In the covers of $U^2$ and
\eqref{eq:packproducts} the boxes are now in the ambient
matrix spaces for $H$. Representatives are chosen in the
occupied boxes, so relative products remain in $H(\A_E)$.
The local injectivity used in packing follows from
discreteness of $H(E)$ in $H(\A_E)$. No discreteness of
$j(\Gamma)$ is required. Both packing constants are fixed
before the error, event lists, value dimensions and branch
choices in the step estimate.

These are all the changes to the measured comparison in
Theorem~\ref{th:stepclosed}. It gives~\eqref{eq:ambientmark}
separately for each $H,j$. Each norm in that limit dominates
the corresponding norm for any of the stated actions by
applying~\eqref{eq:discdom} to the single group algebra
element displayed there. The first assertion of
Proposition~\ref{prop:markednorm} then rules out $t_N$
in those actions. Its column test,
Lemma~\ref{lem:occcolumn}(4) for the action composed with $j$, uses
the Iwahori subgroup of the source and the same finite
sums~\eqref{eq:panelmatrix}. In particular even if the
constants in the proof of the limit vary, the number
excluded is independent of $H,j$. This proves the first
assertion.

For the second take the ambient group
$H\times G_0\times H\times G_0$ with the homomorphism
$(j_0,\mathrm{id},j_0,\mathrm{id})$ on the four factors.
Use the product of the four probability spaces. The finite
matrix and tensor comparison in Corollary~\ref{cor:deepall}
applies to the four ordinary actions composed with these
maps. Domination persists in each successive sequence
quotient since the inequalities concern finite sums.
A violation of~\eqref{eq:deepcc} would therefore give the
same eigenvalue $B>K^2$ in the first and third factors by
the maximizing argument there. In the other two factors
Lemma~\ref{lem:zero} still supplies $\sqrt{t_N}/B$ since
$0<\sqrt{t_N}/B<B_{\max}$. Their tensor gives the excluded
$t_N$ at the allowed length.

This proves~\eqref{eq:deepcc}
with its original constant. Lemma~\ref{lem:triangular}
with $V=\mathcal V_\sigma$ gives
\eqref{eq:deepall}. For a product source compose the given
homomorphism with the inclusion of each factor. The
componentwise Hecke span argument of the same corollary
then gives the product bound.
\end{proof}

This proof concerns pointwise sign for the source. It
does not require an analogue of the separate compact gap
argument in Proposition~\ref{prop:gaptransfer} for an
arbitrary homomorphism.

\begin{cor}[Squares for a product of diagrams]\label{cor:allsquares}
Let $G=\prod_{i=1}^r G_i$ have connected factors of ranks
at least two and put $L_i=|\Phi_i^+|$. For any prime $p$
and full element $w$ of its affine Weyl group, put $y=(w,w)$.
For $Q$ sufficiently large and then ramification index
sufficiently large, at every such place above $p$ we have
\begin{equation}\label{eq:allsquares}
 \big\|\sigma(C_y C_y^*)|_{\mathcal V_\sigma}\big\|
            \le c(p,w)\,Q^{\sum_i(2L_i+1)} .
\end{equation}
Here $\sigma$ is any unitary action of $G(F)^2$ satisfying
\eqref{eq:discdom} with respect to the ordinary action of
any Chevalley model $H$ composed with any homomorphism
$G(F)^2\to H(F)$.

The same constants and thresholds work
for all these actions. Hence every number strictly above
the displayed upper bound is omitted at $(y,j)$ for every
$j$, also in the sequence quotients.
\end{cor}
\begin{proof}
Write $w=(w_i)$. Each $w_i$ is full, since a proper
standard parabolic in one component would give one in the
product. Use Theorem~\ref{th:ambientdeep} for each component
in each copy, composing the given homomorphism with the
individual inclusions. The proof of~\eqref{eq:deepcc}
before rounding the exponent gives on its closed Hecke
span of sign $\mathcal V_i$
\[
                   \|\sigma(C_{w_i})|_{\mathcal V_i}\|
                         \le A_i(p,w_i)Q^{L_i/2+1/4}.
\]

Each component span contains $\mathcal V_\sigma$ and the
latter reduces the component operators. Take the maxima of
the first thresholds, and for each $Q$ the maxima of the
second thresholds. The product rule for $C_y$ gives
\eqref{eq:allsquares} with $c=\prod_i A_i^4$. Every $U_j$
lies in $\mathcal V_\sigma$, and the finite-sum domination
persists on sequence quotients. This proves the last
assertion.
\end{proof}

This deduction uses the four-factor estimate already
proved. In particular it supplies no premise for the
omission used in proving~\eqref{eq:deepcc}. For two
identical source factors its exponent is $4L_1+2$,
whereas the direct interval construction for a repeated
pair in Proposition~\ref{prop:directgap} uses $4L_1+1$.

\section{Generic temperedness in the two realizations}\label{sec:fulltheorem}\label{sub:generic190-1}

\sectionopening{In this section, we combine ascent in
Theorem~\ref{th:cyclicall} with the bound of Theorem~\ref{th:deepclosed} and
apply the local criterion of Theorem~\ref{th:criterion}.}

\begin{theorem}\label{th:fulltheorem}
Let $E$ be a number field, $v$ a finite place and $G$ a group in
either matrix realization of Section~\ref{sec:model}. As in
Problem~\ref{prob}, put
\[
    L=G(E_v),\qquad X_E=G(\A_E)/G(E),\qquad
    I=\{g\in G(\OO):\bar g\in B(k)\}.
\]
Let $m$ be a $G(\A_E)$-invariant Borel measure on $X_E$, a probability
in the Chevalley case \cite[Theorems 5.6(i) and 5.8, pp.~21--22]{Bo} and $\sigma$-finite in the split case. Write
$\rho_{X_E}$ for the action of $L$ by left translation on $L^2(X_E,m)$
and $\lambda$ for the left regular representation on $L^2(L,dg)$,
where $dg$ is left Haar measure.

Let $(\pi,H)$ be an irreducible unitary representation of $L$
admitting a nonzero Whittaker functional on $H^\infty$
as in~\eqref{eq:whit}. Then
\[
            H^I\ne0,\qquad \pi\prec\rho_{X_E}
               \quad\Longrightarrow\quad \pi\prec\lambda .
\]
Both weak containment relations are understood in the sense
of~\eqref{eq:weak}.
\end{theorem}
\begin{proof}
\proofstep{Connected diagrams}
Suppose first that the Chevalley diagram is connected of rank
$r\ge2$. Theorem~\ref{th:cyclicall} proves Hypothesis~\ref{hyp:asc}
for the sign spectrum in the indicated cyclic extensions.
Theorem~\ref{th:deepclosed} proves Hypothesis~\ref{hyp:deep}.
By Theorem~\ref{th:slow}, for each fixed $(E,v)$ and every
dominant $\mu$,
\[
             \|\rho_{E,v}(\Theta_\mu\sg)\|
               \le C_{E,v}(1+\ell(t_\mu))^{r|W|}.
\]

Lemma~\ref{lem:tower} uses the
freedom to increase ramification
after fixing each residue cardinality.
The bound in Theorem~\ref{th:deepclosed}
has the same exponent at all
these places. In eliminating roots of modulus greater
than one, separation need only hold for the individual sign
character under consideration. The power bound after that
elimination uses a common degree bound and roots of modulus
at most one, with repetitions allowed.

One can also use the estimate on the full cyclic modules. At each upper
support point, pass the approximate sign eigenvectors of
Lemma~\ref{lem:norm} to the sequence quotient. As in the proof of
Lemma~\ref{lem:dim}, the resulting unit sign eigenvector generates a
Hecke module of dimension at most $|W|$. Apply
Corollary~\ref{cor:deepall} on this module to $w=t_{B\nu}$ for
each fixed $B$ and ray $\nu$.
Alternatively, in the proof of Proposition~\ref{prop:singleomit}
take this very Hecke span for $R_0$ and keep the operator
estimate before taking a coefficient. In either case we get
\[
       \|\Theta'_{B\nu}|_{V_{\chi'}}\|
                       \le C_{p,B,\nu}Q^{N_{\rm deep}}
\]
on every such module at the prescribed thresholds.
Corollary~\ref{cor:powerrate} now gives $a_p(\nu)=0$
on every ray at the prime $p$ below $v$. The argument
following Proposition~\ref{prop:rate} gives the same
polynomial bound, using only the recurrence for roots
in the closed unit disk.

\proofstep{Rank one and products}
We use Theorem~\ref{th:reduction} in the form of
Corollary~\ref{cor:onlydeep}. For $D=\SL_2$ in the upper left
block of $G=\SL_3$, take
\[
           \nu=(n,-n,0),\qquad \mu=(2n,0,-2n),\qquad n\ge0 .
\]
By~\eqref{eq:cover} and the calculation with the unipotent column
in Section~\ref{sub:generic8-3},
\[
    \frac{P_{W_D}(q^{-1})}{P_{W_G}(q^{-1})}
       \|\rho^D_{E,v}(\Theta_\nu^D\sg^D)\|
       \le \|\rho^G_{E,v}(\Theta_\mu^G\sg^G)\|.
\]
The ratio is positive and independent of $n$, which gives the
estimate for $\SL_2$. For products, Section~\ref{sec:split}
identifies the operator with the tensor product of the operators
for the components. The norms multiply and the lengths add, so the
bound remains polynomial.

\proofstep{The split realization}
Let $S$ denote the split model, $G$ the associated Chevalley model
and $p:G\to S$ the projection to the original block in
Section~\ref{sub:generic8-4}.
By Lemma~\ref{lem:splitembed},
\[
     p^{-1}(I_S)=I_G,\qquad I_S=p(I_G)T_S(\OO),\qquad
     J\rho_S(p(g))=(1\otimes\rho_G(g))J \quad(g\in G(F)),
\]
where $J$ is the isometric embedding in~\eqref{eq:splitembed}.
The torus parameter in the construction of $J$ is central at $v$.
By the coset bijection in Lemma~\ref{lem:splitembed}, for each element of
the common affine Weyl group the normalized Hecke sums on $I_G$ and on
$I_S$ agree on $I_S$-fixed vectors, and the lengths agree. The norm
comparison $\|A_S\|\le\|A_G\|$ following the proof of
Lemma~\ref{lem:splitembed}, with $A=\Theta_\nu\sg$, and the bound already
proved for $G$ give, for every dominant coroot-lattice cocharacter $\nu$,
\[
   \|\rho_S(\Theta^S_\nu\sg^S)\|\le\|\rho_G(\Theta^G_\nu\sg^G)\|
     \le C_{E,v}(1+\ell(t_\nu))^{D_G},
\]
where $D_G$ is the exponent obtained for $G$. Every
$\nu=\sum_in_i\nu_i$ with $\nu_i$ as in the last paragraph of the proof
of Lemma~\ref{lem:reg} is of this kind. Lemma~\ref{lem:compress}\textup{(ii)}
gives polynomial growth of $\|\rho_S(\Theta^S_\mu\sg^S)\|$ for all dominant $\mu$.
This argument applies to the
whole quotient even when its invariant measure is infinite. If
the measure vanishes, \eqref{eq:weak} fails at the identity for
every nonzero vector.

In either realization Lemma~\ref{lem:compress}\textup{(i)}
now gives~\eqref{eq:D}. The sufficient
direction of Theorem~\ref{th:criterion} now applies. Indeed, the
automorphism in Lemma~\ref{lem:sign} preserves automorphic weak
support and gives a nonzero vector on which the finite Hecke algebra
acts by the sign character. The polynomial estimate on this vector
gives weak containment in the regular representation. Applying the
inverse automorphism amounts to a change of Haar measure in the
regular representation.

Corollary~\ref{cor:torus} treats the empty root system. This proves
both assertions.
\end{proof}

\proofstep{Comparison with a spherical test}
We distinguish the spectral restriction
in Theorem~\ref{th:arthursph} from the construction of auxiliary vectors in
Lemma~\ref{lem:zero}.

In Theorem~\ref{th:arthursph} an upper restriction on the
parameters of a spherical representation forces its triple
to be trivial in the generic case. In
Lemmas~\ref{lem:interval} and~\ref{lem:zero} we need a
supply of vectors in auxiliary factors. Finite pieces of
the regular action inside the quotient give the required
unitary parameters by the translated boxes. This is a
lower inclusion in the spectrum. No hypothesis about its
other points enters that construction.

The geometric comparison of the two sites is useful for
both kinds of spectral question. The parts used here are
the identification of the two completions and their lines,
the sections separating points outside the cores with
a uniform lower bound on their orders at all cores on
the same side, the incidence formula with coefficients, and
the estimate of the two integrals
in~\eqref{eq:critical} by the total variations and supports
of their measures. None requires an upper bound on a
Satake parameter. In particular the scale contributes at most
one factor of $Q$ before taking the $h$-th power, since
\[
    \frac{a_0a_1}{s^2}
     =4K_*^2\frac{(Q-1)^2}{Q}\le 4K_*^2 Q .
\]

The choices of classes and the verification of the occurrence
equations are essential. Here the weights come from the
two finitely supported signed measures of Corollary~\ref{cor:profiledegree}.
Theorem~\ref{th:stepclosed} applies to the distinguished linear
form in the chamber presentation. A trace bound for a
spherical Hecke operator alone gives no such estimate.

In fact let $B>0$ be the eigenvalue used in
Proposition~\ref{prop:singleomit}. Two auxiliary factors fill
\eqref{eq:filled}, so omission of the one number $t_N$ gives
\[
     4B^2Q^{2L_0}\le t_N,\qquad
     \sqrt B\le (c/4)^{1/4} Q^{h/4-L_0/2}.
\]
This is the norm bound needed before Lemma~\ref{lem:triangular}.
It uses finite translates of sign vectors. The original
$I$-fixed vector need never have a nonzero projection to
$K$-invariants.

\section{Scope and dependencies of the argument}\label{sec:range}\label{part:generic31}

\sectionopening{In this section, we trace the proposed proof of
Problem~\ref{prob} through Theorem~\ref{th:fulltheorem}. We distinguish the
estimates used to prove temperedness from consequences such as the removal of
the level restriction by Theorem~\ref{th:alllevel}.}

The deep estimate uses neither the converse direction of
Theorem~\ref{th:criterion} nor the spherical Arthur hypothesis
nor the classification of cuspidal exponents. In particular,
the implication from bounds on the sign space to the conclusion
of Problem~\ref{prob} suffices in Theorem~\ref{th:fulltheorem}.

\subsection{The local and arithmetic estimates}\label{sub:scope68003}

\sectionopening{In this subsection, we first recall the role of the local
sign space in Theorems~\ref{th:criterion} and~\ref{th:cyclicall}.}

The fixed-place criterion of Theorem~\ref{th:criterion}
identifies the problem at $(E,v)$ with the polynomial
bound~\eqref{eq:D} on the sign space $V_-(\rho)$ for the finite Hecke algebra. For a connected
Chevalley diagram, Theorem~\ref{th:fixedbox} gives an
equivalent condition on the product intervals for powers
of fundamental translations. Theorem~\ref{th:exactproducts}
determines the eigenvalues at lengths $j\ge4(|W|-1)$
for four factors. Corollary~\ref{prop:ordinarynorm} isolates
the consequence of one omission in the ordinary action.

Corollary~\ref{cor:torus} settles the torus case.
For $\SL_2$ and $\GL_2$, Theorem~\ref{th:tree} gives the classical
temperedness assertion (compare \cite{Bor76}, \cite{FTN91}) for irreducible unitary representations
with Iwahori invariants but no fixed vectors under $\SL_2(\OO)$
and $\GL_2(\OO)$, respectively. Here one needs neither automorphic weak
support nor genericity.

For irreducible unitary spherical representations, genericity excludes the coroot
value $q$ (Theorem~\ref{th:arthursph}). For types
$A_1,A_2$ every irreducible generic unitary Iwahori representation with
some coroot value $q$ is tempered (Proposition~\ref{prop:small}). This
local statement fails in type $A_3$ (remark after that proposition).

Theorem~\ref{th:cyclicall} gives ascent of the sign
spectrum for simply connected Chevalley groups in the extensions
of Hypothesis~\ref{hyp:asc}. It uses the arithmetic matching
of Theorem~\ref{th:loops} and the twisted trace comparison.
For $\GL_n$ and $\SL_n$ the norm inequality holds for all cyclic
extensions and any prolongation, by Theorem~\ref{th:list}.

Theorems~\ref{th:exponent} and~\ref{th:SLblocks} give
the exponent identity at a fixed place for $\GL_n$ and $\SL_n$.
Theorem~\ref{th:defect} bounds the defect uniformly for both
groups. Combining these statements with the published estimates
toward the Ramanujan conjecture \cite{LRS99}, \cite{MS}, \cite{Ki}, \cite{BB} gives, for the representations
of $\GL_n$ in Problem~\ref{prob}, complementary exponents at most
$1/2-1/(n^2+1)$, and at most $7/64$, $5/14$, $9/22$ for $n=2,3,4$
(Corollary~\ref{cor:uncond}). The last three bounds use
the modified finite-place argument in
Subsection~\ref{subsec:twosquares}, independent of the later
geometric construction.

With the choice of twist and sign vector $y$ of
Corollary~\ref{cor:Lp}, the absolute values of coefficients between
vectors in the dense space $\spanC\pi(G_n(F))y$ lie in
$L^p(G_n(F)/Z(F))$ for every $p>p_n$, with $p_2\le64/25$,
$p_3\le28/9$, $p_4\le44/13$. The tensor square restricted to
$\SL_n(F)$ is weakly contained in the regular representation
by the same corollary. For $\SL_n$ the
exponent bounds and the tensor statement also hold, by the remarks after
Theorem~\ref{th:SLblocks}. So does the $L^p$ statement, for the dense
$\pi(\SL_n(F))$-invariant subspace $\spanC\pi(\SL_n(F))y$, where $y$ is a
sign vector of the twist $\pi\circ\tau$. Every
representation in Problem~\ref{prob} for $\SL_n$ is a subrepresentation
of the restriction of an irreducible unitary generic Iwahori
representation of $\GL_n(F)$ (Theorem~\ref{th:SLblocks}(i)). Its exponent
is intrinsic to it (Lemma~\ref{lem:SLspec}) and obeys the same bounds.

\subsection{Arithmetic charts and sections with coefficients}\label{sub:scope68056}

\sectionopening{In this subsection, we indicate how the gallery calculation
of Section~\ref{sec:graded} leads to the operator systems in
Corollary~\ref{cor:actualoperators}.}

The geometric argument uses the algebraic and geometric
statements of Sections~\ref{sec:graded}--\ref{sec:ring}
under their stated hypotheses. For Theorem~\ref{th:high} one
takes the indicated cocycle and works in degree $d>L$.
Theorem~\ref{th:localK} uses the conventions of
Sections~\ref{sec:opposite}--\ref{sec:localclasses} and the geometric
lemmas of Sections~\ref{sec:galleries}--\ref{sec:opposite}.
Section~\ref{sec:arithmetic} proves existence of the two
compatible arithmetic subgroups, a rational reachability test
and comparison of the chosen lifts under the stated path
hypotheses.

Proposition~\ref{prop:colour} gives the norm,
symmetry and partition properties of the coefficient action of
the same subgroup. Sections~\ref{sec:wittlift}--\ref{sec:marked}
give compatible lifts on the completed loop chart, the flag
equations for the prescribed short intervals, and a projective parametrization
of geometric orbits of the associated lattice pairs.
Sections~\ref{sec:formaldisplay}--\ref{sec:row} construct
the formal scheme for the short locus, prove interpolation
there and give sections separating arithmetic galleries
with an order bound uniform relative to their weight
(Theorem~\ref{th:cutsections} and
Proposition~\ref{prop:ordposition}).
Sections~\ref{sec:localgerms}--\ref{sec:mixedoverlap}
construct the projective model, identify both completed
ordinary charts and the linearized lines, and prove
the incidence and overlap comparisons and compatibility of pushforward with coefficients.
In particular Theorem~\ref{th:realized} gives
parts (1)--(2) of Corollary~\ref{cor:geometric}.

\proofstep{Sections with coefficients}
Theorems~\ref{th:orderedcut} and~\ref{th:restriction}
supply a regular immersion with a conormal filtration
on the locus of at most two moves and the restriction
isomorphism for formal sections with coefficients.
Theorem~\ref{th:rankeval} gives generation at every
closed sheet over that locus for the two systems
with coefficients in a regular rank ring.
Theorem~\ref{th:rankfactor} gives factorization
of a scalar form through these systems with
nonvanishing at any chosen point of that locus.

Theorem~\ref{th:jetinverse} gives a common scalar
denominator for the matrix operations on sections
with unit values there.
Sections~\ref{sec:operatorrings}--\ref{sec:centralfield}
construct the two actions on the sheets for the
arithmetic data, including a simultaneous family
of finite flags satisfying~\eqref{eq:wideflags}
and the Gaussian realization
(Corollary~\ref{cor:actualoperators}). The actions
are on admissible categories, which can be chosen
with prescribed central field by
Corollary~\ref{cor:centraladmissible}. This
uses the spectral flat theorem of \cite[Theorem 1.2, p.~4]{OAI}
in Section~\ref{sec:exchange}.

\subsection{The incidence scheme and the distinguished class}\label{sub:scope68111}

\sectionopening{In this subsection, we follow the class of
Section~\ref{sec:markedrow} through the two Euler calculations of
Section~\ref{sec:twoeuler}.}

Sections~\ref{sec:lengthlimits}--\ref{sec:coveredgraph}
treat the length quotients and construct the marked
class on one incidence, with the full boundary
comparison, the twist~\eqref{eq:twistrow} and
the distinguished relation~\eqref{eq:incidencemark}.
Theorem~\ref{th:scalargraph} gives the scalar
formal comparison and Theorem~\ref{th:uniformfactors}
gives the finite-order test under~\eqref{eq:uniformfactors}.
For the ordinary generic fibre
Theorem~\ref{th:cohfactor} gives these factorizations
from the two estimates~\eqref{eq:pairvanish}.

Theorem~\ref{th:singleden} transfers the two
operator systems to the incidence, with one
form for all scalar powers and global invariant
products on single letters. Sections~\ref{sec:frobframe}--\ref{sec:wordalgebra}
give the uniform Frobenius presentations of Lemma~\ref{lem:uniformframes},
the compact and parameter
cohomology comparisons, the first action and the
rank identity~\eqref{eq:firstcolourrank}.
Proposition~\ref{prop:rowclosure}
characterizes the vanishing required on the images
of the universal class in the full sequence quotient.
Section~\ref{sec:twoeuler} obtains both Euler
normalizations and ordinary scalar rank convergence.
Section~\ref{sec:receiving} gives the joint formula for the event
projections on the derived restriction and the finite system of
relations~\eqref{eq:freerows}.

\subsection{Bounds for step functions and the first operation}\label{sub:scope68139}

\sectionopening{In this subsection, we describe how the estimates in
Section~\ref{sec:angorder} depend on the choice of a truncation and on the
length formula~\eqref{eq:incoplen}.}

Theorem~\ref{th:stepequivalence} reduces the chamber
estimate~\eqref{eq:requiredcolumn} to the equivalent
dimension-independent estimate~\eqref{eq:steprequired}.
Sections~\ref{sec:stepmeasures}--\ref{sec:angorder}
prove the finite angular comparison under the
slicing and twist assumptions.
Sections~\ref{sec:lcompletion}--\ref{sec:orderedroots}
give the real-length convergence estimates and
the transfer to finite section diagrams.
Sections~\ref{sec:heartbounds}--\ref{sec:fixedanglewindow}
construct the binary diagram slicing, prove
the uniform twist estimate and give the
fixed interval of section degrees.
Sections~\ref{sec:freeadjunction}--\ref{sec:largecuts}
construct cuts on finite algebra modules under
the stated positive cohomology hypothesis,
and prove the lower cone bound on finite
approximations from ordinary section tests.

\proofstep{The first operation and the simultaneous realization}
Sections~\ref{sec:paramheart}--\ref{sec:testgraded}
construct the additive operation for a bounded
signed test on the parameter fibre, with its
finite exactness test from the first injection.
Sections~\ref{sec:colourcharge}--\ref{sec:readproduct}
construct such a signed test from arbitrary
event operators and auxiliary matrices satisfying the stated
product relations and bounds, and evaluate it on products.
Sections~\ref{sec:compactchange}--\ref{sec:incoperation}
prove the first arithmetic length formula
\eqref{eq:incoplen} on high twists, with the
intrinsic marked test on the special layer,
the comparison after exact coefficient changes
and the uniform bound~\eqref{eq:incopcost}.

Sections~\ref{sec:highpresentation}--\ref{sec:Laurentextension}
prove the two presentation tests, the product
length in separate arguments and the common
Laurent realization in a regular ring.
Sections~\ref{sec:realizedranges}--\ref{sec:realizedgerms}
prove the two cohomology bounds on the generic
fibre, the tensor comparison on compact
coefficients, the Euler and size formulas at
all twists, and the comparison of germs by
finite images under further ordinary changes.
Sections~\ref{sec:realizedmatrix} and~\ref{sec:namedgluing}
give finitely many translated morphisms with prescribed
evaluations and the restrictions to closed subschemes needed
for gluing.

\subsection{The second operation and the auxiliary tests}\label{sub:scope68190}

\sectionopening{In this subsection, we describe the passage from the
Frobenius calculation of Section~\ref{sec:secondkernel} to the identities of
Theorem~\ref{th:auxidentities}.}

Sections~\ref{sec:secondkernel}--\ref{sec:secondevent}
prove the second Frobenius kernel calculation,
the dual Euler formula, the denominator
estimate and the word action on compact
terms and germs.
Sections~\ref{sec:dividedsheaf}--\ref{sec:orderedgraph}
identify the compact restriction of
the divided sheaf and its ordered graph,
including all compact orders and the event
action. Sections~\ref{sec:scalarpole}--\ref{sec:generatedproduct}
construct the graph with a prescribed pole
slope, prove generation through the required powers on the
charts and show that the higher cohomology of the generated
product vanishes for nonnegative twists. The proof uses
\eqref{eq:auxtail} on the auxiliary projective space.
Sections~\ref{sec:chartsubs}--\ref{sec:allcompactcuts}
give the comparison of Theorem~\ref{th:allcompactcuts} for every
$t\in[1/40,3]$ under the stated positivity and algebra hypotheses.
For each such $t$ the same truncation works for all supported tests.

\proofstep{Auxiliary tests}
Sections~\ref{sec:auxsolution}--\ref{sec:retainedcharge}
compute the right tests there and reduce the
charge requirements to the additive auxiliary
representatives and two numerical identities.
Sections~\ref{sec:triangularbranches}--\ref{sec:auxalgebras}
construct the two auxiliary algebras
and their common module. This includes
the finite truncation isomorphism,
the uniform cohomology bounds, and
the rank and section bounds
\eqref{eq:auxrank}--\eqref{eq:auxsectionlower}.
Sections~\ref{sec:auxmanymaps}--\ref{sec:auxgeneration}
construct the maps and graph classes,
prove the cancellation~\eqref{eq:auxzero},
the mixed value~\eqref{eq:auxsignedpair}
and the uniform rounded estimates.
Sections~\ref{sec:auxright}--\ref{sec:auxidentities}
give matrix tests of uniformly
bounded weighted width, prove
\eqref{eq:twonumerical} at the single
scale $1/e_*$ and bound the prescribed
graded pieces.

This verifies the
auxiliary numerical requirements in
Corollary~\ref{cor:chargereading}.
Sections~\ref{sec:auxlocal}--\ref{sec:compactmeasured}
give the finite equations on the
required intervals, the marked
exact sequences after the first
operation and a single compact
presentation for evaluating germs,
with a bounded number of moves and
uniform projected lengths.

\subsection{Comparison on the faces}\label{sub:scope68248}

\sectionopening{In this subsection, we explain how the simultaneous subspace
estimates of Section~\ref{sec:simulinter} enter the proof of
Theorem~\ref{th:stepclosed}.}

For $0<\eps<1$, Lemma~\ref{lem:packcolours} gives $N$ disjoint
cells covering mass greater than $1-\eps$. Each cell has mass
at most $C_{\rm pack}/N$ and, under each fixed move, meets
at most $D_{\rm pack}$ cells.
Sections~\ref{sec:simulinter}--\ref{sec:unitend}
prove the simultaneous subspace
bounds and the disjoint comparison
of units, Theorem~\ref{th:unitcomparison}.
Sections~\ref{sec:graphmeans}--\ref{sec:matchlimit}
prove the summed graph estimate and the matching theorem for
measured morphisms, with the exact identities for event
projections and transverse scalars in Theorem~\ref{th:measuredmeans}.

\proofstep{Edges, faces and the common cut}
Sections~\ref{sec:edgecurves}--\ref{sec:frameprices}
specify the positions in the presentations and bound the
projections to subfaces after division. The reverse estimate
includes the contribution of the incoming edge.
Section~\ref{sec:edgeall} constructs the edge functor on every
coherent argument and proves the equalizer identities for powers.
Sections~\ref{sec:edgeframe}--\ref{sec:faceidentity} give the
transposed equations and the word action on the whole edge.
Propositions~\ref{prop:faceincidencesheaf} and~\ref{prop:faceallsections}
construct the face sheaves and identify their global sections.
Theorem~\ref{th:faceidentity} bounds the resulting projection errors.
In Sections~\ref{sec:uniformdiagram}--\ref{sec:stepclosed},
Proposition~\ref{prop:actualcut} supplies the common truncation
and Theorem~\ref{th:stepclosed} yields~\eqref{eq:steprequired}
and~\eqref{eq:markednorm} at the fixed test.

\subsection{From the operator bound to temperedness}\label{sub:scope68281}

\sectionopening{In this subsection, we compare the two ways of returning to
the original place in Theorem~\ref{th:slow} and
Corollary~\ref{cor:powerrate}.}

In Sections~\ref{sec:deepclosed} and~\ref{sec:fulltheorem},
Theorem~\ref{th:deepclosed} deduces the deep estimate from
one omitted value and Theorem~\ref{th:fulltheorem} concludes
the proposed proof in both realizations.
Corollary~\ref{cor:deepall} also controls the entire closed
Hecke span generated by the pointwise sign vectors, including
for actions satisfying~\eqref{eq:discdom}.
Theorem~\ref{th:slow} uses only scalar criteria on vectors
of bounded cyclic dimension. The second return argument,
Corollary~\ref{cor:powerrate}, uses operator bounds on the
finite cyclic spaces.

Proposition~\ref{prop:gaptransfer}
gives a separate fixed-place transfer with a compact
spectral gap. Neither proof of the return requires this gap.
Theorem~\ref{th:ambientdeep} permits the ordinary action to come
from another Chevalley group via a local homomorphism, keeping the
Iwahori subgroup in the source. Let $G=\prod_i G_i$ be a product
of connected Chevalley diagrams of ranks at least two, $w$ a full
element of the affine Weyl group and $y=(w,w)$. For every action
$\sigma$ satisfying~\eqref{eq:discdom} relative to the ambient
action, Corollary~\ref{cor:allsquares} gives, for sufficiently
large $Q$ and then sufficiently large ramification index depending
on $Q$,
\[
 \big\|\sigma(C_y C_y^*)|_{\mathcal V_\sigma}\big\|
      \ll_{p,w} Q^{\sum_i(2|\Phi_i^+|+1)} .
\]
This application uses the fourfold estimate already proved in
Theorem~\ref{th:deepclosed}.

\subsection{Reduction to the discrete and cuspidal spectra}\label{sub:scope68300}

\sectionopening{In this subsection, we distinguish the reductions in
Theorems~\ref{th:cusp} and~\ref{th:discrete} from the estimates used in the
proof of Theorem~\ref{th:fulltheorem}.}

For $\GL_n$ and $\SL_n$, Problem~\ref{prob} at $(E,v)$ is
equivalent to temperedness at $v$ of all unitary cuspidal
representations of $\GL_d$, $d\le n$, with Iwahori invariants at
$v$ (Theorem~\ref{th:cusp}). The same holds for products of special
linear groups, with $d$ up to the largest $n_j$
(Corollary~\ref{cor:products}). For any model with a standard Levi
factor $\GL_d\times T'$, Problem~\ref{prob} at $(E,v)$ implies
temperedness at $v$ of the Iwahori cusps of $\GL_d$
(Theorem~\ref{th:levi}). For $\mathrm{Sp}_{2n}$ and the split models of
types $B_n$ and $D_n$ given there this covers all $d\le n$, so
Problem~\ref{prob} for any of them at $(E,v)$ implies it for $\GL_d$ and
$\SL_d$ at $(E,v)$, $d\le n$. It also implies Problem~\ref{prob} at $(E,v)$ for the model
of the same type in every smaller rank, at least two in type $D$
(Corollary~\ref{cor:descend}).

More generally, for every model and every standard Levi factor $M$,
Problem~\ref{prob} at $(E,v)$ implies $\sigma_v\prec\lambda_M$ for every
unitary cuspidal $\sigma$ of $M$ with $\sigma_v$ generic and Iwahori
spherical (Theorem~\ref{th:levigen}), and indeed Problem~\ref{prob} for
$M$ at $(E,v)$ (Theorem~\ref{th:levifull}). Conversely, Problem~\ref{prob}
for $G$ at $(E,v)$ holds if and only if, for every standard Levi factor
$M$ including $G$, the irreducible unitary generic Iwahori
representations weakly contained
in the discrete spectrum of $M$ modulo $A_M^\infty$ are weakly contained
in $\lambda_M$ (Theorem~\ref{th:discrete}).

For $\GL_n$ and $\PGL_n$ the reductions below involve only
cuspidal data. For the classical models one retains the discrete
spectra of the groups $H_m$ (Corollary~\ref{cor:classdisc}),
and for $\mathsf G_2$ the discrete spectrum of $\mathsf G_2$
itself (Corollary~\ref{cor:g2}).

For $\PGL_2$ the problem at
$(E,v)$ is equivalent to weak containment in the regular representation
for the Iwahori cusps of $\GL_2$ with trivial central character
(Corollary~\ref{cor:pgl2}). For $\PGL_n$, $n\ge3$, it is equivalent to condition~(iii) of
Theorem~\ref{th:cusp} in degrees below $n$ together with the same bound
for Iwahori cusps of degree $n$ with trivial central character
(Corollary~\ref{cor:pgln}).

For the models of types $B_n$, $C_n$ and $D_n$ the two conditions
of Corollary~\ref{cor:classdisc} are condition~\textup{(iii)} for
$2\le d\le n$ and temperedness of the generic Iwahori local factors
at $v$ of the discrete spectra of the groups of the same type and
rank $1\le m\le n$, with $m\ge2$ in type $D$.

For the model of type $\mathsf G_2$, Corollary~\ref{cor:g2} gives
an equivalence with condition~\textup{(iii)} in degree two together
with the following implication for every irreducible unitary generic
representation $\pi$ of $G(F)$,
\[
       \pi^I\ne0,\qquad \pi\prec D_G
       \quad\Longrightarrow\quad \pi\prec\lambda_{G(F)} .
\]

For the models of types $\mathsf F_4$,
$\mathsf E_6$, $\mathsf E_7$ and $\mathsf E_8$ it implies condition~(iii) for
$n=3$, $5$, $6$ and $7$, respectively, and is equivalent to that together with the condition
of Theorem~\ref{th:discrete} for four, seven, twenty-one and seventeen
explicit standard Levi factors (Corollaries~\ref{cor:f4} and~\ref{cor:erem}),
the others being of general linear or central general linear type.

Theorem~\ref{th:derived} gives a second equivalence, with the
problem for the actual derived group. For a Chevalley model it
suffices to treat the discrete spectra on connected subdiagrams,
taking the simply connected groups. In particular the cuspidal
degrees for $\mathsf E_6,\mathsf E_7,\mathsf E_8$ can be raised to
$6,7,8$ with respectively three, five and seven simple discrete
conditions (Corollary~\ref{cor:subdiagrams}).
For every model, the conditions
of Theorem~\ref{th:discrete} for the Levi factors of general linear type
reduce to condition~(iii) in the degrees of their general linear factors
(Corollary~\ref{cor:glred}).

For $\GL_n$ and $\SL_n$, over
all number fields and all places $v\mid p$, the problem is
equivalent to finite-place Ramanujan above $p$ in degrees at most
$n$, with no level restriction (Theorem~\ref{th:alllevel}). In
degree two the equivalence with arbitrary level holds at each
field and place. This follows for $\SL_2$ by Theorem~\ref{th:tree} together with
Corollary~\ref{cor:rankall}, and hence for $\GL_2$ by
Theorem~\ref{th:cusp}.

\subsection{The exponent in the omission argument}\label{sub:scope68369}

\sectionopening{In this subsection, we compare the exponent used in
Theorem~\ref{th:deepclosed} with the optimal value deduced from
Theorem~\ref{th:sharp}.}

For a fixed Chevalley group and prime $p$, the problem
over all number fields and places above $p$ is equivalent to
the deep Hecke estimate there, even in the restricted form of
Lemma~\ref{lem:dim} (Corollary~\ref{cor:onlydeep}). For the
full result in both matrix realizations it suffices to prove
the deep estimate for connected diagrams of rank at least two
(Theorem~\ref{th:reduction}). A single omitted value in the
specified product spectrum suffices by
Proposition~\ref{prop:singleomit}. On connected diagrams,
the least exponent $M$ in Hypotheses~\ref{hyp:gap}
and~\ref{hyp:single} is $4|\Phi^+|$ by Theorem~\ref{th:sharp}
applied after Theorem~\ref{th:fulltheorem}. In the forward
direction Theorem~\ref{th:deepclosed} uses
$M=4|\Phi^+|+1$ in rank at least two.

The same exponent
also works directly for Hypothesis~\ref{hyp:gap} by
Proposition~\ref{prop:directgap}, without passing through
the automorphic conclusion. The use of
Corollary~\ref{cor:geometric} is confined to the test
construction in parts (1) and (2). The specified value is
excluded by the estimate for the distinguished linear form
in the chamber presentation.

\subsection{The consequence at arbitrary level}\label{sub:scope68391}

\sectionopening{In this subsection, we apply Theorem~\ref{th:alllevel}
simultaneously over all number fields at places above a fixed prime.}

\begin{cor}[Conditional consequence at arbitrary level]\label{cor:scopealllevels}
Fix a rational prime $p$ and $n\ge2$. Assume Theorem~\ref{th:fulltheorem}
for $\GL_n$ over every number field $E$ at every $v\mid p$. Then the
common exponent supremum for $\GL_n$ and $\SL_n$ is $\theta_n(E,v)=0$.
For every $1\le d\le n$ and every unitary cuspidal representation of
$\GL_d(\A_E)$, the factor at $v$ is tempered at arbitrary level.
\end{cor}
\begin{proof}
For each $(E,v)$ with $v\mid p$, take a nonzero invariant measure
on the quotient for $\GL_n$. By Theorems~\ref{th:cusp},
\ref{th:exponent} and~\ref{th:SLblocks}, the hypothesis gives
$\theta_n(E,v)=0$ and the Iwahori cuspidal assertion through degree
$n$. Since this holds for all such pairs, Theorem~\ref{th:alllevel}
removes the level restriction.
\end{proof}

The proof of Theorem~\ref{th:fulltheorem} is independent of
Corollary~\ref{cor:scopealllevels}. The quantitative estimates in
Corollary~\ref{cor:uncond} use only the cited bounds and the earlier
reductions.

We treat the two split models of Section~\ref{sec:model} at finite places.
The example following Proposition~\ref{prop:small} shows the need for
automorphic weak support. The bound~\eqref{eq:markednorm} uses the chamber
relations and the arithmetic action. For general coefficients, smoothness
along a test and positivity alone do not suffice
(Proposition~\ref{prop:failure}).

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}